\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[top=.975in,bottom=.975in,left=1in,right=1in,headsep=13pt,footskip=12pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{needspace}
\usepackage{booktabs,array}
\usepackage{xcolor}
\definecolor{citeink}{rgb}{1,0,1}
\usepackage[colorlinks=true,linktoc=page,linkcolor=blue,citecolor=citeink,urlcolor=blue,
  pdftitle={From the Holtsmark law to short-time fluctuations about Vlasov characteristics},
  pdfauthor={Matthew Rosenzweig}]{hyperref}
\renewcommand{\eqref}[1]{\hyperref[#1]{\textup{(\ref*{#1})}}}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\Ent}{\operatorname{Ent}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\loc}{\mathrm{loc}}

\newcommand{\ee}{\mathrm e}
\newcommand{\proj}{\operatorname{proj}}

\makeatletter
\renewcommand{\l@subsection}{\@tocline{2}{0pt}{2.35pc}{5pc}{}}
\makeatother
\hypersetup{bookmarksdepth=2}

\newcommand{\K}{\mathsf K}
\newcommand{\law}{\operatorname{Law}}
\newcommand{\T}{\mathcal T}
\newcommand{\F}{\mathcal F}
\newcommand{\B}{\mathcal B}
\newcommand{\hmin}{h_{\min}}
\newcommand{\M}{\mathcal M}
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{.33\linespacing\@plus.12\linespacing}{-.5em}{\normalfont\bfseries}}
\makeatother
\title[The Holtsmark law and Vlasov characteristics]
{From the Holtsmark law to short-time\\ fluctuations about Vlasov characteristics}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\thanks{I am an ``author'' in the armchair sense: I directed the work, but OpenAI's ChatGPT wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and DMS-2342349. This work was supported in part by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program.}
\address{Matthew Rosenzweig, Carnegie Mellon University, Department of Mathematical Sciences, Pittsburgh, PA}
\email{mrosenz2@andrew.cmu.edu}
\allowdisplaybreaks[1]

\providecommand{\etalchar}[1]{\textsuperscript{#1}}
\begin{document}
\begin{abstract}
\setlength{\abovedisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{3pt plus 1pt minus 1pt}
\setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}
We prove quantitative propagation of chaos for~$N$ particles with repulsive Coulomb mean-field interaction and no cutoff in dimensions~$\mathsf d=1,2,3$. The initial data are independent with a common density of suitable regularity and decay. On every fixed interval~$[0,T]$, we compare the joint law~$\mathcal L_{N,k}$ of~$k$ trajectories with the law of~$k$ independent Vlasov characteristics of the same velocity diffusivity~$\nu_N$, which may vanish with~$N$. For~$1\le k\le N$, we obtain
{\renewcommand{\theequation}{\arabic{equation}}
\begin{equation}\label{abs:paths}
 W_1(\mathcal L_{N,k},\mathcal L_{\nu_N}^{\otimes k})\le C_T k s_{N,\mathsf d}\,,\qquad
 (s_{N,1},s_{N,2},s_{N,3})=\bigg(N^{-1/2},\sqrt{\frac{\log N}{N}},N^{-1/3}\bigg)\,,
\end{equation}}
where~$\mathcal L_{\nu_N}$ is the law of one such characteristic and the cost is the sum of the uniform distances between paths. On the line, we allow~$0\le\nu_N\le1$, while in dimensions two and three we assume
{\renewcommand{\theequation}{\arabic{equation}}
\begin{equation}
 N^{-2/\mathsf d}\exp\!\big(L_0(\log(e+N))^{1/3}\big)\le\nu_N\le1
\end{equation}}
for~$L_0$ sufficiently large. In these two dimensions, the $k$-particle marginal~$F_{N,k}^t$ and the solution~$f_0^t$ of the deterministic Vlasov--Poisson equation satisfy
{\renewcommand{\theequation}{\arabic{equation}}
\begin{equation}\label{abs:marginals}
 \sup_{0\le t\le T}W_1\big(F_{N,k}^t,(f_0^t)^{\otimes k}\big)
 \le C_T k\big(s_{N,\mathsf d}+\nu_N\big)\,.
\end{equation}}
Thus, for fixed~$k$ and~$\nu_N=N^{-\delta}$, we retain the rate~$\sqrt{\log N/N}$ in the plane for~$1/2\le\delta<1$ and~$N^{-1/3}$ in three dimensions for~$1/3\le\delta<2/3$.

Under the hypotheses of~\eqref{abs:paths}, we couple each particle~$(x_i,v_i)$ to the characteristic~$(\bar x_i,\bar v_i)$ with the same initial data and Brownian motion and prove the sharp estimate
{\renewcommand{\theequation}{\arabic{equation}}
\begin{equation}\label{abs:tracking}
 \E[S_N]\asymp s_{N,\mathsf d}\,,\qquad
 S_N=\sup_{0<t\le T}\frac1{Nt}
 \sum_{i=1}^N\big(|v_i^t-\bar v_i^t|+|x_i^t-\bar x_i^t|\big)\,.
\end{equation}}
On the line, we may replace the particle average by the maximum in the upper bound and the supremum over time by the infimum in the lower bound.

The lower bound in~\eqref{abs:tracking} holds down to zero diffusivity, giving a sharp threshold for locally uniform tracking relative to the noise. For~$\nu_N=N^{-\delta}$ with fixed~$\delta\ge0$ and every~$T>0$,
{\renewcommand{\theequation}{\arabic{equation}}
\begin{equation}\label{abs:threshold}
 \frac{\log N}{\sqrt{\nu_N}}\,\E[S_N]\xrightarrow[N\to\infty]{}
 \begin{cases}
 0 & \delta<\min\{1,2/\mathsf d\}\,,\\
 +\infty & \delta\ge\min\{1,2/\mathsf d\}\,.
 \end{cases}
\end{equation}}
At and above the threshold, even the weaker estimate~$\E[S_N]=o(\sqrt{\nu_N})$ fails.

The three rates reflect the initial force fluctuations. On the line, the force depends only on how many particles lie to either side, and a single Brownian bridge describes the limit. In the plane, the limit at a given point is again Gaussian, and comparable contributions from successive dyadic annuli account for the logarithm. In three dimensions, a single neighbor at the typical spacing exerts a force comparable to the entire fluctuation. At~$x$, the fluctuation multiplied by~$N^{1/3}$ converges in law to~$\rho(x)^{2/3}H$, where~$\rho$ is the initial spatial density and~$H$ has the \emph{Holtsmark law}, the isotropic~$3/2$-stable law of the electric field of a Poisson process of unit intensity in three dimensions. For fixed positive diffusivity, we recover this law at each positive time with the current spatial density and the mean field evaluated at the actual particle positions.

In three dimensions, even without diffusion~($\delta=\infty$), an initial force discrepancy~$A$ predicts velocity and position errors~$tA$ and~$t^2A/2$ to leading order, uniformly on~$0<t\le h$ and on average over particles, precisely when~$h=o(N^{-1/3})$. For~$hN^{1/3}\to\lambda$ with~$\lambda>0$, we identify the limiting empirical law of the rescaled deviations by integrating the centered field of freely moving Poisson particles. The field retains its law, yet the limiting velocity error has almost surely unequal increments over the two halves of the interval.
\end{abstract}

\maketitle
\clearpage
{\hypersetup{linkcolor=red}\fontsize{9}{9.72}\selectfont\tableofcontents}

\clearpage
\section{Introduction}\label{sec:model}

We consider a particle initially at~$x$ in a system of~$N$ particles with repulsive Coulomb mean-field interaction in three dimensions. We sample the other~$N-1$ positions independently with probability density~$\rho$. How does the force they exert on this particle differ from the field produced at~$x$ by the continuous charge distribution~$\rho$?

The latter field depends on~$\rho$ throughout space. For the fluctuation about it, one expects only~$\rho(x)$ to enter the limiting law. In his study of spectral line broadening, Holtsmark~\cite{Holtsmark1919} was led to the distribution of the field of randomly placed charges. For a homogeneous medium, this is the isotropic~$3/2$-stable distribution known as the \emph{Holtsmark law}. For an inhomogeneous stellar system, Kandrup~\cite[Section~V, (124)--(125)]{Kandrup1981} subtracted the mean field and used the homogeneous law with the local number density. In our setting, this amounts to taking number density~$N\rho(x)$ and coupling~$1/N$ (see also Chavanis~\cite[p.~19, point~(ii) of the arXiv version]{Chavanis}).

We justify this prediction at the initial time. To study the subsequent motion, we follow the particle and the Vlasov characteristic with the same initial position, velocity, and Brownian motion. If the force discrepancy remained constant, the velocity difference would grow linearly and the position difference quadratically. \emph{For how long can we predict both differences from the initial force discrepancy alone? Once this prediction fails, what can we still say about the size of the error on a fixed time interval?}

In three dimensions, the prediction breaks down on the time scale on which two neighbors typically move one spacing relative to each other. This holds even without diffusion. Provided the diffusivity does not vanish too rapidly, the initial force discrepancy still gives the order of the largest average error per unit elapsed time on every fixed interval. On such intervals, we prove quantitative propagation of chaos in dimensions one, two, and three.

\subsection{The model}
In~$\R^{\mathsf d}$, $\mathsf d\ge1$, we set~$\K(0)=0$ and, for~$x\ne0$, define the Coulomb force by
\begin{equation}\label{eq:coulomb}
 {\mathsf K}(x)=\frac{x}{|x|^{\mathsf d}}=-\nabla {\mathsf g}(x),\qquad
 {\mathsf g}(x)=\begin{cases}
  -|x|,&{\mathsf d}=1,\\
  -\log|x|,&{\mathsf d}=2,\\
  \dfrac{|x|^{2-{\mathsf d}}}{{\mathsf d}-2},&{\mathsf d}\ge3.
 \end{cases}
\end{equation}
We sample the initial phases~$z_i^\circ=(x_i^\circ,v_i^\circ)$ independently with common probability density~$f^\circ$ on~$\R^{2\mathsf d}$. Let~$W_1,\ldots,W_N$ be independent standard Brownian motions in~$\R^{\mathsf d}$, independent of the initial data. We denote their joint law with the data by~$P_N$ and use the same notation for its initial marginal~$(f^\circ)^{\otimes N}$. With~$X=(x_1,\ldots,x_N)$ and velocity diffusivity~$\nu=\nu_N\ge0$, the equations of motion are
\begin{equation}\label{eq:particles}
 \dd x_i=v_i\dd t,\qquad
 \dd v_i=F_i(X)\dd t+\sqrt{2\nu}\dd W_i,\qquad
 F_i(X)=\frac1N\sum_{j\ne i}\K(x_i-x_j).
\end{equation}
We impose no cutoff. The corresponding Vlasov--Poisson--Fokker--Planck equation is
\begin{equation}\label{eq:vpfp}
 \partial_t f_{\nu}+v\cdot\nabla_x f_{\nu}+({\mathsf K}*\rho_{\nu})\cdot\nabla_v f_{\nu}
  =\nu\Delta_v f_{\nu},\qquad
 \rho_{\nu}^{t}(x)=\int_{\R^{\mathsf d}} f_{\nu}^{t}(x,v)\dd v,\qquad
 f_{\nu}^{\circ}=f^\circ.
\end{equation}
For~$\nu=0$, we recover Vlasov--Poisson. We set~$E_\nu=\K*\rho_\nu$. For particle~$i$, we take the characteristic
\begin{equation}\label{eq:reference}
 \dd\overline x_i=\overline{v}_i\dd t,\qquad
 \dd\overline v_i=E_{\nu}^{t}(\overline{x}_i)\dd t+\sqrt{2\nu}\dd W_i,\qquad
 (\overline{x}_i^{\circ},\overline{v}_i^{\circ})=(x_i^{\circ},v_i^{\circ}).
\end{equation}
We call this the \emph{synchronous coupling}. Under the hypotheses used below for tracking, the characteristics are independent with common density~$f_\nu^t$ at time~$t$, and the field~$E_\nu^t(\bar x_i^t)$ is continuous at~$t=0$.

\paragraph{The prediction from the initial force.}
We set~$\Delta v_i(t)=v_i^t-\bar v_i^t$, $\Delta x_i(t)=x_i^t-\bar x_i^t$, and~$\rho=\rho^\circ=\rho_\nu^0$. The Brownian motions cancel when we subtract~\eqref{eq:reference} from~\eqref{eq:particles}. The initial positions are almost surely distinct, so~$F_i(X(t))$ is also continuous at~$t=0$. Thus, for fixed~$N$,
\begin{equation}\label{eq:initial-tangent}
 \lim_{t\downarrow0}\frac{\Delta v_i(t)}t
 =\lim_{t\downarrow0}\frac{2\Delta x_i(t)}{t^2}
 =F_i(X^\circ)-(\K*\rho)(x_i^\circ)\eqqcolon A_i .
\end{equation}
For the particle whose motion we follow (the \emph{tagged particle}), we thus predict
\begin{equation}
 \Delta v_i(t)\approx tA_i,\qquad \Delta x_i(t)\approx \tfrac12 t^2A_i\,.
\end{equation}

In three dimensions, two particles with relative speed of order one traverse a typical spacing in time of order~$N^{-1/3}$. This time scale already appears in Chandrasekhar and von Neumann's estimate of the lifetime of a gravitational force fluctuation~\cite[Section~9, (172)]{ChandrasekharVonNeumann1942}. In Section~\ref{ssec:fluctuations}, we shall see precisely how the prediction breaks down on this scale.

\paragraph{The size of the error.}
To measure the error over a fixed interval~$[0,T]$ while retaining the linear dependence on time of the velocity error near zero, we set
\begin{equation}\label{eq:tracking}
 R_N(t)=\frac1{Nt}\sum_{i=1}^N\big(|\Delta v_i(t)|+|\Delta x_i(t)|\big),\qquad
 S_N=\sup_{0<t\le T}R_N(t)\,.
\end{equation}
By~\eqref{eq:initial-tangent}, the initial force discrepancy gives the lower bound
\begin{equation}\label{eq:intro-lower}
 S_N\ge\lim_{t\downarrow0}R_N(t)=\frac1N\sum_i|A_i|.
\end{equation}
Why divide both errors by~$t$? Since the initial positions agree, integrating the velocity difference gives
\begin{equation}
 \frac1{Nt}\sum_i|\Delta x_i(t)|
 \le \frac1t\int_0^t\frac1N\sum_i|\Delta v_i(s)|\dd s
 \le\frac t2\sup_{0<s\le t}\frac1{Ns}\sum_i|\Delta v_i(s)|\,.
\end{equation}
Thus, the velocity term controls both errors on a bounded interval. We also have
\begin{equation}\label{eq:position-elapsed}
 \sup_{0<t\le T}\frac1{Nt}\sum_i|\Delta x_i(t)|
 \le\sup_{t\le T}\frac1N\sum_i|\Delta v_i(t)|\,.
\end{equation}

\subsection{Sharp tracking bounds}
We show that the lower bound~\eqref{eq:intro-lower} gives the correct order of~$S_N$ in the moment ranges below. On the line, this holds even in the absence of noise. In dimensions two and three, we allow the diffusivity to tend to zero at the rate specified below.

In both Theorems~\ref{thm:tracking-main} and~\ref{thm:paths}, we assume
\begin{equation}\label{eq:initial-data-stretched-gaussian-envelope}
 f^\circ(x,v)\le C\exp(-c|x|^{\gamma_0}-c|v|^2),\qquad c,C,\gamma_0>0.
\end{equation}
In dimensions two and three, we also assume~$\langle v\rangle^{m_0}f^\circ\in W^{4,1}\cap W^{4,\infty}(\R^{2\mathsf d})$ for some~$m_0>\mathsf d$, where~$\langle y\rangle=(1+|y|^2)^{1/2}$. We give weaker hypotheses in Section~\ref{ssec:hypotheses}. On the line, for each~$N\ge2$ and~$0\le\nu\le1$, the data and Brownian motions almost surely determine a unique global solution of~\eqref{eq:particles} (Proposition~\ref{prop:line-particles}). We write~$L_N=\log(e+N)$.

\Needspace{12\baselineskip}
\begin{theorem}[Tracking on a fixed interval]\label{thm:tracking-main}
Let $T>0$. On the line, we take $0\le\nu\le1$. In dimensions two and three, we assume
\begin{equation}
 N^{-2/\mathsf d}\exp(L_0 L_N^{1/3})\le\nu\le1
\end{equation}
for $L_0$ sufficiently large depending only on the data, the dimension and $T$.
For $N\ge N_p$, with $N_p$ sufficiently large,
\begin{equation}\label{eq:intro-low-dimensional-rate}
 c_{p,T}s_{N,\mathsf d}\le\|S_N\|_{L^p(P_N)}\le C_{p,T}s_{N,\mathsf d},\qquad
 s_{N,\mathsf d}=
 \begin{cases}
 N^{-1/2}&\mathsf d=1,\\
 (\log N/N)^{1/2}&\mathsf d=2,\\
 N^{-1/3}&\mathsf d=3 .
 \end{cases}
\end{equation}
Here, $0<p<\infty$ on the line and $0<p<\mathsf d/(\mathsf d-1)$ in dimensions two and three.
The lower bound holds down to $\nu=0$ in every case. On the line, the upper bound also holds with the maximum over the particles in place of their average.
\end{theorem}

In this range of diffusivities, the supremum over the entire interval has the same order in~$L^p$ as the initial lower bound~\eqref{eq:intro-lower}. Even for fixed~$N\ge2$, the possibility of a single arbitrarily close neighbor makes the~$p$th moment of the force discrepancy infinite for~$p\ge\mathsf d/(\mathsf d-1)$ in dimensions two and three (Proposition~\ref{ext:holtsmark-unbounded-finite-moments}). We prove Theorem~\ref{thm:tracking-main} in Theorems~\ref{thm:low-dimensional-absolute} and~\ref{thm:one-dimensional-sharp}.

On the line, Theorem~\ref{thm:one-dimensional-sharp} also gives the order of the error simultaneously at every positive time. For each~$0<\eta<1$, there are~$a_\eta,b_\eta>0$ depending only on~$f^\circ,T,\eta$ such that, for all~$N\ge2$ and~$0\le\nu\le1$,
\begin{equation}
 P_N\left(\frac{a_\eta}{\sqrt N}\le R_N(t)\le\frac{b_\eta}{\sqrt N}
          \ \text{for every }0<t\le T\right)\ge1-\eta\,.
\end{equation}
Thus, we may choose the time after observing the trajectories. In particular, taking~$\eta=1/2$ gives $\E[\inf_{0<t\le T}R_N(t)]\ge a_{1/2}/(2\sqrt N)$.

\paragraph{Comparison with the noise.}
Each component of the Brownian increment in velocity over one unit of time has standard deviation~$\sqrt{2\nu_N}$. How small is~$S_N$ compared with this scale? For~$\nu_N=N^{-\delta}$ with~$0\le\delta<\infty$ fixed, \eqref{eq:intro-low-dimensional-rate} gives, on every fixed interval~$[0,T]$ with~$T>0$,
\begin{equation}\label{tab:exact-summary}
 \E[S_N]=o\big(\sqrt{\nu_N}/\log N\big)
 \quad\Longleftrightarrow\quad
 \delta<\min\{1,2/\mathsf d\}.
\end{equation}
Indeed, below the threshold, $s_{N,\mathsf d}/\sqrt{\nu_N}$ decays faster than any negative power of~$\log N$. At and above it, $s_{N,\mathsf d}\ge\sqrt{\nu_N}$ for all sufficiently large~$N$, so $\E[S_N]/\sqrt{\nu_N}\ge c_T>0$. Thus, even~$\E[S_N]=o(\sqrt{\nu_N})$ fails, and the ratio in~\eqref{abs:threshold} tends to infinity.

The threshold concerns the comparison with the noise. On the line, the error remains of order~$N^{-1/2}$ even at~$\nu_N=0$. In dimensions two and three, we leave open whether the upper bound in~\eqref{eq:intro-low-dimensional-rate} holds below the stated range of diffusivities, in particular at~$\nu_N=0$.

\paragraph{Why does the Holtsmark law appear in dimension three?}
For~$\mathsf d=1,2,3$, the kernels in~\eqref{eq:coulomb} give, up to constants, the three-dimensional electric fields of an infinite uniformly charged sheet, an infinite uniformly charged straight line and a point charge, respectively. In the first two cases, we use coordinates perpendicular to the sheet or line. See Chavanis~\cite[Sections~2--4]{Chavanis} for the gravitational counterparts.

At a point of positive density, the typical distance to the nearest neighbor is of order~$N^{-1/\mathsf d}$. On the line, each neighbor exerts a force of magnitude~$1/N$, however close it comes. The fluctuation comes from the difference between the numbers of particles to the left and to the right. In the plane, a neighbor at the typical spacing contributes order~$N^{-1/2}$. From this spacing up to a fixed small radius, successive annuli with radii~$r$ and~$2r$ contribute comparable amounts to the variance of the truncated force. Summing over these distances accounts for the additional factor~$\sqrt{\log N}$ in~\eqref{eq:intro-low-dimensional-rate}. In both cases, the limiting force fluctuation at a given initial position is Gaussian. What if we observe all particles in the same sample? On the line, the same fluctuation of the counting function enters every force. The limiting empirical distribution is random (Proposition~\ref{ext:one-dimensional-force-law}). In the plane and in three dimensions, it is deterministic (Theorem~\ref{ext:holtsmark-integrable-density}).

In three dimensions, a single neighbor at the typical spacing already exerts a force of the order of the entire fluctuation. Its motion relative to the tagged particle can therefore affect the leading term. We give the calculation comparing the three dimensions at the beginning of Section~\ref{sec:initial-fluctuations}.

\subsection{From the Holtsmark law to the motion of the particles}\label{ssec:fluctuations}
In three dimensions, we set~$\ell=N^{-1/3}$. If we fix~$x_i^\circ=x$ with~$\rho(x)>0$, the typical distance to the nearest particle is of order~$(N\rho(x))^{-1/3}$. This neighbor exerts a force of order
\begin{equation}
 \frac1N\big(N\rho(x)\big)^{2/3}=\ell\rho(x)^{2/3}\,.
\end{equation}
This calculation gives the scale. To find the distribution, we must take into account all the particles. Conditionally on~$x_i^\circ=x$, the rescaled discrepancy~$Q_i=A_i/\ell$ converges in law to~$\rho(x)^{2/3}H$, where~$H$ has the Holtsmark law of unit intensity,
\begin{equation}\label{eq:unit-Holtsmark}
 \E[e^{i\xi\cdot H}]=\exp\left(-\tfrac4{15}(2\pi)^{3/2}|\xi|^{3/2}\right).
\end{equation}
For this assertion alone, any spatial probability density and any Lebesgue point~$x$ of finite density suffice (Theorem~\ref{ext:holtsmark-integrable-density}).

We can also sample a single configuration and record~$Q_i$ for every particle. The resulting empirical distribution converges in probability to the mixture of the preceding laws over the initial position. Thus, we sample~$(x,v)$ with density~$f^\circ$, independently of~$H$, and put
\begin{equation}
 Q=\rho(x)^{2/3}H,\qquad m_{3,\rho}=\E[|Q|]
 =8\Gamma(1/3)(4/15)^{2/3}\int_{\R^3}\rho^{5/3}\,.
\end{equation}

\paragraph{Two increments of the velocity error.}
Suppose we measure~$A_i$ at time zero and use this single measurement to predict the motion of particle~$i$ up to time~$h=h_N$. If the discrepancy remained constant, the two increments
\begin{equation}
 \Delta v_i(h/2)\qquad\text{and}\qquad \Delta v_i(h)-\Delta v_i(h/2)
\end{equation}
would both equal~$hA_i/2$. How large can~$h$ be for this prediction to hold to leading order?

Even under free motion, two particles with relative speed of order one move by one spacing in a time of order~$\ell$. A neighbor initially at distance~$\ell$ can then change its contribution to the force by order~$1/(N\ell^2)=\ell$. For~$h=o(\ell)$, we show that the prediction is accurate throughout the interval. For~$h/\ell\to\lambda>0$, the two increments divided by~$h\ell$ are almost surely unequal under the limiting law, although the force fluctuation retains its initial law at every rescaled time.

\paragraph{The empirical distribution of the paths.}
At time~$uh$, we rescale the two differences according to~\eqref{eq:initial-tangent} and put
\begin{equation}\label{eq:intro-path}
 Z_{i,h}(u)=\left(\frac{\Delta v_i(uh)}{h\ell},\frac{\Delta x_i(uh)}{h^2\ell}\right),
 \quad 0\le u\le1,\qquad \mu_{N,h}=\frac1N\sum_i\delta_{Z_{i,h}} .
\end{equation}
The prediction for particle~$i$ is the path~$\T(Q_i)$, where~$\T(q)(u)=(uq,u^2q/2)$. We use the norm~$\sup_{0\le u\le1}(|V(u)|+|X(u)|)$ on pairs of continuous paths~$(V,X)$, and~$W_1$ denotes the associated $1$-Wasserstein distance between probability measures on paths.

\paragraph{How the neighbors move.}
To describe the limit when $h/\ell\to\lambda\in[0,\infty)$, we first condition on the initial phase~$(x,v)$ of the tagged particle. For a particle initially at~$y$ with velocity $w$, we write~$z=(x-y)/\ell$. Since~$N\ell^3=1$, the expected number of other particles with~$z$ in a bounded ball~$D$ is
\begin{equation}
 (N-1)\ell^3\int_D\rho(x-\ell z)\dd z\longrightarrow \rho(x)|D|\,.
\end{equation}
The conditional density of the velocity at~$x$ is~$f^\circ(x,w)/\rho(x)$. This leads us to a Poisson random measure~$\Pi_x$ on~$\R^3\times\R^3$ of intensity
\begin{equation}
 \sigma_x(\dd z\dd w)=\rho(x)\dd z\,\frac{f^\circ(x,w)}{\rho(x)}\dd w
 =\dd z\, f^\circ(x,w)\dd w\,.
\end{equation}
Here,~$\rho(x)>0$ almost surely under the choice of~$(x,v)$. We subtract the intensity to center the force and write~$\widetilde\Pi_x=\Pi_x-\sigma_x$.

Under free motion, the initial velocities change the relative position in units of~$\ell$ by~$u(h/\ell)(v-w)$. The displacement in each coordinate due to the Brownian motion of one particle has second moment
\begin{equation}
 2\nu\,\E\bigg|\int_0^{uh} W(s)\dd s\bigg|^2
 =2\nu\int_0^{uh}\!\!\int_0^{uh}\min(s,r)\dd r\dd s
 =\tfrac23\nu(uh)^3=o(\ell^2)
\end{equation}
for~$h=O(\ell)$, where~$W$ is a standard real Brownian motion. The limiting relative position is therefore~$z+\lambda u(v-w)$. The same relative motion occurs in the random fields of freely moving Poisson sources studied by Nota, Vel\'azquez and Winter~\cite[(2.1), (2.2) and (2.6)]{NotaVelazquezWinter}. We use the \emph{same} realization of~$\Pi_x$ at all times, and integrate the resulting force once for velocity and twice for position,
\begin{align}
 \F_\lambda(u)&=\int_{\R^3\times\R^3}\K(z+\lambda u(v-w))\,\widetilde\Pi_x(\dd z\,\dd w),\label{field}\\
 V_\lambda(u)&=\int_0^u\F_\lambda(s)\dd s,\qquad
 X_\lambda(u)=\int_0^u V_\lambda(s)\dd s.\label{pair}
\end{align}
Section~\ref{sec:paths} defines~\eqref{field} by truncation. In the law of~$(V_\lambda,X_\lambda)$, we first sample~$(x,v)$ with density~$f^\circ$ and then~$\Pi_x$ conditionally on this phase. For~$\lambda=0$, the field is constant in time and the path has law~$\law(\T(Q))$.

For joint convergence, we test the empirical measure against bounded continuous functions of the path, the initial phase, and the rescaled force discrepancies at finitely many times. Weak convergence in probability means that the integral of each such function converges in probability to its integral against the limiting law. We retain the hypotheses on~$f^\circ$ stated before Theorem~\ref{thm:tracking-main}.

\Needspace{19\baselineskip}
\begin{theorem}[Holtsmark fluctuations along the trajectories]\label{thm:paths}
\label{ext:holtsmark-first-path-law}
Let $\mathsf d=3$ and $0\le\nu_N\le1$. For $h=h_N>0$ with $h/\ell\to\lambda\in[0,\infty)$,
\begin{equation}\label{eq:critical-weak}
 \mu_{N,h}\longrightarrow\law(V_\lambda,X_\lambda)
 \quad\text{weakly in probability}.
\end{equation}
The convergence holds jointly with the initial phase and the values of
$[F_i(X(uh))-E_\nu^{uh}(\bar x_i^{uh})]/\ell$ at any finite list of $u\in[0,1]$, with limits $(x,v)$ and the corresponding values of $\F_\lambda$.
\begin{enumerate}
\item[(i)] If $\lambda=0$, then
\begin{align}
 &\E\bigg[\frac1N\sum_i\sup_{0<t\le h}
 \bigg(\bigg|\frac{\Delta v_i(t)}{t\ell}-Q_i\bigg|
       +\bigg|\frac{2\Delta x_i(t)}{t^2\ell}-Q_i\bigg|\bigg)\bigg]\longrightarrow0,\label{uniform}\\
 &\E[W_1(\mu_{N,h},\law(\T(Q)))]\longrightarrow0,\qquad
 \E\bigg[\sup_{0<t\le h}\bigg|\frac{R_N(t)}{\ell}-m_{3,\rho}\bigg|\bigg]\longrightarrow0.\label{eq:path-R}
\end{align}
\item[(ii)] If $\lambda>0$, then $V_\lambda(1)\ne 2V_\lambda(1/2)$ a.s. For any $0<\eta<1$, there exists $\epsilon>0$ with
\begin{equation}\label{fract}
 P_N\left(\frac1N\#\left\{i:\frac{|\Delta v_i(h)-2\Delta v_i(h/2)|}{h\ell}>\epsilon\right\}>1-\eta\right)\longrightarrow1.
\end{equation}
\end{enumerate}
\end{theorem}

\paragraph{Why the force law persists while the prediction fails.}
At a fixed time~$u$, the translation~$z\mapsto z+\lambda u(v-w)$ preserves Lebesgue measure for each velocity~$w$, hence preserves~$\sigma_x$. Consequently,
\begin{equation}\label{onepoint}
 \E[e^{i\xi\cdot\F_\lambda(u)}\mid x,v]
 =\exp\left(-\tfrac4{15}(2\pi)^{3/2}\rho(x)|\xi|^{3/2}\right).
\end{equation}
For two times~$u_1,u_2$, translating away the displacement at~$u_1$ leaves a displacement~$\lambda(u_2-u_1)(v-w)$ at~$u_2$. So the translation that yields~\eqref{onepoint} at one time cannot remove the motion of the sources at both times.

In fact, for~$\lambda>0$, the joint empirical distribution of~$\Delta v_i(h/2)/(h\ell)$ and~$\Delta v_i(h)/(h\ell)$ fails to converge weakly in probability to the law of~$(Q/2,Q)$. To see this, consider the bounded continuous function on paths
\begin{equation}
 \Phi(V,X)=\min\{1,|V(1)-2V(1/2)|\}\,.
\end{equation}
It vanishes on every predicted path~$\T(q)$. By~\eqref{eq:critical-weak} and part~(ii) of Theorem~\ref{thm:paths},
\begin{equation}
 \int\Phi\dd\mu_{N,h}\longrightarrow
 \E[\min\{1,|V_\lambda(1)-2V_\lambda(1/2)|\}]>0
 \quad\text{in probability}\,.
\end{equation}
By part~(ii), the limiting law for~$\lambda>0$ assigns probability zero to the set of all paths~$\T(q)$. A constant force discrepancy predicts equal increments. For each particle counted in~\eqref{fract}, the two increments differ by more than~$\epsilon h\ell$. Thus, even if we fit a constant force discrepancy to the observed trajectory, the error in at least one increment exceeds~$\epsilon h\ell/2$.

Using the same test function, we see that $h=o(\ell)$ is necessary for the approximation in~\eqref{uniform}, where we take the supremum in time for each particle before averaging over the particles. Otherwise,~$h\ge c\ell$ along a subsequence for some~$c>0$. Applied at times~$c\ell/2$ and~$c\ell$, \eqref{uniform} would give~$\E\int\Phi\dd\mu_{N,c\ell}\to0$ by the triangle inequality. This contradicts the preceding limit with~$\lambda=c$. Since we have considered only a subinterval, this argument leaves open the behavior of paths rescaled by the full length of intervals for which~$h/\ell\to\infty$.

\paragraph{The tracking lower bound at a shrinking time.}
By~\eqref{eq:path-R}, for every deterministic sequence~$0<h=o(\ell)$,
\begin{equation}
 \E S_N\ge\E\Big[\sup_{h\le t\le T}R_N(t)\Big]
 \ge \E R_N(h)=\ell\big(m_{3,\rho}+o(1)\big)\,.
\end{equation}
Thus, even if we omit all times before~$h$, we recover the lower bound of order~$\ell$ and hence the threshold~$2/3$ in~\eqref{tab:exact-summary}, since~$\ell/\sqrt{\nu_N}=N^{\delta/2-1/3}$. For~$h/\ell\to\lambda>0$, we make no assertion of convergence of first moments. Theorem~\ref{thm:paths} identifies the leading deviation when~$h/\ell\to\lambda\in[0,\infty)$, even at zero diffusion. Theorem~\ref{thm:tracking-main} bounds the size of the error on a fixed interval in the stated range of diffusivities.

\Needspace{9\baselineskip}
\subsection{Weaker hypotheses and further results}\label{ssec:hypotheses}

\paragraph{Which assumptions on the initial data do we need?}
In dimensions two and three, the hypotheses preceding Theorem~\ref{thm:tracking-main} serve two purposes. They control the tails of the initial distribution and guarantee regularity of the Vlasov solution uniformly in the diffusivity. We can separate these requirements. For the first, it suffices to assume
\begin{equation}\label{eq:initial-data-polynomial-gaussian-envelope}
 f^\circ(x,v)\le C\langle x\rangle^{-m}e^{-\kappa|v|^2},
 \qquad m>\mathsf d,\quad\kappa>0.
\end{equation}
We call~$f_\nu$ a \emph{classical probability solution} of~\eqref{eq:vpfp} on~$[0,T]$ if the equation and initial condition hold pointwise, the field is bounded and
\begin{align}
 &f_\nu^t\ge0\,,\qquad \int f_\nu^t\dd x\dd v=1\qquad(0\le t\le T)\,,\\
 &f_\nu\,,\ \partial_t f_\nu\,,\ \nabla_{x,v}f_\nu
 \quad\text{and, if } \nu>0\,,\ D_v^2 f_\nu
 \quad\text{are continuous on }[0,T]\times\R^{2\mathsf d}\,.
\end{align}
At~$\nu=0$, we omit the diffusion term. We take one-sided time derivatives at the endpoints. We use the same convention on each compact interval of existence and for a prescribed or regularized field.

\begin{assumption}[Regular reference interval]\label{ass:reference}
For each diffusivity~$\nu$ under consideration, \eqref{eq:vpfp} has a classical probability solution on~$[0,T]$, $T>0$, satisfying
\begin{equation}
 \sup_{0\le t\le T}
 \left(
 \norm{E_{\nu}^{t}}_{C_b^4}
 +\norm{\partial_tE_{\nu}^{t}}_\infty
 +\norm{\rho_{\nu}^{t}}_{W^{1,\infty}}
 \right)\le C,
\end{equation}
\begin{equation}
 f_\nu^t(x,v)\le C\langle x\rangle^{-m}e^{-c|v|^2}
 \quad (0\le t\le T),
\end{equation}
where~$C,c>0$ and~$m>\mathsf d$ are independent of~$\nu$.
\end{assumption}

For the tracking bounds of Theorem~\ref{thm:tracking-main} in dimensions two and three, \eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference} for the family of diffusivities in question suffice (Theorem~\ref{thm:low-dimensional-absolute}). For the path limits of Theorem~\ref{thm:paths}, we take the whole family~$0\le\nu\le1$ and assume in addition that~$\nabla_x^{\otimes 2}f^\circ$ is bounded. We may decrease~$m$ to use the same exponent in both bounds.

Under~\eqref{eq:initial-data-polynomial-gaussian-envelope}, the weighted four-derivative hypothesis preceding Theorem~\ref{thm:tracking-main} ensures all these conditions on every finite interval, by Lemma~\ref{lem:reference-gaussian-envelope} and Proposition~\ref{prop:low-dim-reference-regularity}. On the line, it suffices that~$f^\circ(x,v)\le g(v)$ a.e.\ for some~$g\in L^1(\R)$ (Theorem~\ref{thm:one-dimensional-sharp}).

\paragraph{The initial force.}
For the initial fluctuations alone, we can dispense with all conditions on the velocities. In dimensions~$\mathsf d\ge2$, let~$\rho$ be any spatial probability density and fix a particle at a Lebesgue point~$x$ of finite density. In the plane, $\sqrt{N/\log N}\,A_i$ converges in law to a centered Gaussian with covariance~$\pi\rho(x)I_2/2$. For~$\mathsf d\ge3$, $N^{1/\mathsf d}A_i$ converges in law to an isotropic stable vector of index~$\alpha=\mathsf d/(\mathsf d-1)$. Both limits vanish when~$\rho(x)=0$. In either case, the empirical distribution converges weakly in probability to the mixture over~$x$ with density~$\rho$. We set~$\alpha=2$ in the plane. For~$0<p<\alpha$, the mixture has a finite $p$th moment precisely when~$\rho\in L^{1+p/\alpha}$. In this case, the empirical moment converges in~$L^1$ (Theorem~\ref{ext:holtsmark-integrable-density}).

On the line, any atomless spatial law suffices. At a fixed quantile~$u$, $\sqrt N A_i$ converges in law to~$2B(u)$, where~$B$ is a standard Brownian bridge. All quantiles use the same bridge. Consequently, the empirical distribution of~$\sqrt N A_i$ converges in distribution to the \emph{random} measure~$\int_0^1\delta_{2B(u)}\dd u$ (Proposition~\ref{ext:one-dimensional-force-law}).

\paragraph{The force at a fixed positive time.}
In dimension three, we fix~$\nu>0$ and~$t>0$ independently of~$N$. Although the positions at time~$t$ are dependent, we recover the empirical Holtsmark law with the density at time~$t$ in place of the initial density. More precisely, under~\eqref{eq:initial-data-polynomial-gaussian-envelope}, the pairs
\begin{equation}
 \big(x_i^t,N^{1/3}(F_i(X(t))-E_\nu^t(x_i^t))\big)
\end{equation}
have limiting empirical law~$\rho_\nu^t(x)\dd x\,\law(\rho_\nu^t(x)^{2/3}H)$, weakly in probability (Corollary~\ref{cor:positive-time-holtsmark}). By Lemma~\ref{lem:force-entropy-input}, the joint law of all~$N$ particles is within~$o(1)$ in total variation of an auxiliary law. Using a relative entropy estimate of Jiang and Wu~\cite{JW} and Marton's argument~\cite{Marton1986}, we couple this law to an independent sample from~$f_\nu^t$ so that the expected number of differing positions is~$o(N^{2/3})$. With high probability, each changed source alters the sum of a bounded Lipschitz test function over the unchanged particles by at most~$C N^{1/3}$ (see~\eqref{eq:force-source-cost}). After division by~$N$, this suffices to transfer the limit from Theorem~\ref{ext:holtsmark-integrable-density}.

Here, we evaluate the mean field at the particle's \emph{actual} position. The force driving the velocity deviation in Theorem~\ref{thm:paths} involves~$E_\nu^t(\bar x_i^t)$ instead. Can we replace one by the other? Under the hypotheses of Theorem~\ref{thm:tracking-main}, we obtain only
\begin{equation}
 \frac{N^{1/3}}N\sum_i\E\big|E_\nu^t(x_i^t)-E_\nu^t(\bar x_i^t)\big|
 \le\|\nabla E_\nu^t\|_\infty\,tN^{1/3}\E S_N\le C_T,\qquad 0<t\le T.
\end{equation}
Thus, Theorem~\ref{thm:tracking-main} alone does not allow us to discard this term. At fixed positive time the law with the second centering remains open, as do both laws for vanishing or zero diffusion.

\paragraph{Tracking in probability.}
Let~$\mathsf d\in\{1,2,3\}$ and~$\nu_N=N^{-\delta}$ with~$0\le\delta<\infty$ fixed. Assume~\eqref{eq:one-dimensional-data} on the line and, in dimensions two and three, \eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference} uniformly in~$N$. Then the condition in~\eqref{tab:exact-summary} is also necessary and sufficient for
\begin{equation}
 P_N(S_N>CN^{-\beta})\le CN^{-c}
 \quad\text{for some }\beta>\delta/2,\quad c,C>0.
\end{equation}
Indeed, below the threshold we apply Markov's inequality to the upper bounds of Theorems~\ref{thm:low-dimensional-absolute} and~\ref{thm:one-dimensional-sharp} with~$\delta/2<\beta<\min\{1/2,1/\mathsf d\}$. At and above it, we use the lower bounds in probability of Corollary~\ref{prop:necessity} and Theorem~\ref{thm:one-dimensional-sharp}.

\paragraph{The error without division by time.}
The lower bound~\eqref{eq:intro-lower} uses the division by elapsed time. What happens if we omit it? For~$0<h\le T$, put
\begin{equation}\label{eq:undivided-tracking}
 D_N(h)=\sup_{0<t\le h}\frac1N\sum_i\big(|\Delta v_i(t)|+|\Delta x_i(t)|\big)
 =\sup_{0<t\le h}tR_N(t).
\end{equation}
Then~$S_N=\sup_{0<h\le T}D_N(h)/h$, by taking~$h=t$ in one direction and using~$t\le h$ in the other. Also, $D_N(T)$ bounds the right-hand side of~\eqref{eq:position-elapsed}.

On the line, by Theorem~\ref{thm:one-dimensional-sharp}, for~$N\ge2$, $0\le\nu\le1$, and~$0<\eta<1$,
\begin{equation}
 P_N\left(a_\eta\frac h{\sqrt N}\le D_N(h)\le b_\eta\frac h{\sqrt N}
 \ \text{for every }0<h\le T\right)\ge1-\eta\,.
\end{equation}
Indeed, $hR_N(h)\le D_N(h)\le hS_N$. For every~$p>0$, the same theorem gives
\begin{equation}
 c_{p,T}\frac h{\sqrt N}\le h\|R_N(h)\|_p
 \le\|D_N(h)\|_p\le C_{p,T}\frac h{\sqrt N}
 \qquad(0<h\le T)\,.
\end{equation}

In three dimensions, for~$0<h=o(\ell)$, we have~$D_N(h)/(h\ell)\to m_{3,\rho}$ in~$L^1$ even at zero diffusivity (Remark~\ref{rem:smaller-normalizations}). For~$0<H\le T$ and~$0<p<3/2$, we obtain by Corollary~\ref{cor:three-dimensional-shorter-observation} two-sided bounds of order~$\ell$ on~$\|\sup_{0<h\le H}D_N(h)/h\|_p$ under a condition on the diffusivity that weakens as~$H$ decreases.

For fixed~$T>0$ and each~$N\ge2$, $D_N(T)$ has finite positive moments precisely below order six (Proposition~\ref{prop:moment-threshold}). In the range of diffusivities of Theorem~\ref{thm:tracking-main},
\begin{equation}
 c_{p,T}N^{-1/2}\le\|D_N(T)\|_p\le T\|S_N\|_p\le C_{p,T}N^{-1/3},
 \qquad 0<p<3/2 .
\end{equation}
For the lower bound, we sum the velocity differences over the particles. The pair forces cancel by antisymmetry, so
\begin{equation}
 \frac1N\sum_i\Delta v_i(t)=-\frac1N\sum_i\int_0^t E_\nu^s(\bar x_i^s)\dd s.
\end{equation}
The right-hand side is an average of independent centered random vectors. For some~$t\in(0,T]$, its magnitude is at least~$c_T N^{-1/2}$ with probability bounded away from zero (Proposition~\ref{prop:fixed-horizon-momentum}). The optimal order of~$D_N(T)$ in three dimensions remains open.

\paragraph{Consequences for the mean-field limit.}
Under the hypotheses of Theorem~\ref{thm:tracking-main}, we obtain~\eqref{abs:paths} for~$1\le k\le N$. On the line, we use the synchronous coupling and sum the bound~$C_T/\sqrt N$ from~\eqref{eq:one-dimensional-optimal} over the first~$k$ paths. In dimensions two and three, we take~$p=1$ in Corollary~\ref{cor:tracking-path-laws}. Evaluation at~$t$ gives the same bound for~$W_1(F_{N,k}^t,(f_{\nu_N}^t)^{\otimes k})$.

In dimensions two and three, \eqref{eq:low-dim-ref-vanishing-noise} gives~$W_1(f_{\nu_N}^t,f_0^t)\le C_T\nu_N$ uniformly in~$t$. Taking the $k$-fold product of a coupling multiplies its cost by~$k$, so the triangle inequality gives~\eqref{abs:marginals}. The lower bound on~$S_N$ does not preclude convergence of the marginals for smaller diffusivities.

In three dimensions, $\E[\sup_{t\le T}W_1(\mu_N^t,f_{\nu_N}^t)]$ is of order~$N^{-1/6}$, where~$\mu_N^t$ is the empirical phase distribution. Approximating a bounded density in six dimensions by~$N$ points already costs this much (Remark~\ref{rem:phase-quantization}). Replacing~$f_{\nu_N}^t$ by~$f_0^t$ adds at most~$C_T\nu_N$ to the upper bound (Corollary~\ref{cor:three-dimensional-chaos}).

\paragraph{Higher dimensions.}
Under Assumption~\ref{ass:reference}, Section~S2 of the supplement treats the exact force and independent initial data. In dimension four, Theorem~S2.1 gives~$\E[S_N]=o(\sqrt{\nu_N}/\log N)$ for~$\delta<4/9$. Theorem~S2.2 gives the comparison in probability for~$\delta<1/2$. Indeed, for $\delta<2\beta<1/2$, it bounds $P_N(S_N>CN^{-\beta})$ by a negative power of~$N$. In dimensions~$\mathsf d\ge5$, the expectation bound holds for~$\delta<4/[\mathsf d(\mathsf d-2)]$. Section~S3 reaches~$\delta<2/\mathsf d$ by changing the dynamics or the initial law.

\Needspace{9\baselineskip}
\subsection{Related work}\label{ssec:related-work}

\paragraph{From the distribution of the force to that of the velocity.}
Chandrasekhar and von Neumann~\cite[(1)--(4) and Section~9, (167)--(173)]{ChandrasekharVonNeumann1942} studied the joint distribution of the gravitational force and its time derivative. To estimate how long a given force persists, they divided its magnitude by the root mean square of its derivative conditional on the force. For a Maxwellian velocity distribution with number density~$n$ and root mean square speed~$v_{\rm rms}$, their unit of time in (172) is
\begin{equation}
 t_0=\frac{1}{30^{1/6}\sqrt\pi\,n^{1/3}v_{\rm rms}}.
\end{equation}
Taking~$n=N\rho(x)$ with speeds of order one, we obtain the order of~$\ell$ at each~$x$ of positive density. In their second paper~\cite[(143)--(145)]{ChandrasekharVonNeumann1943}, they consider a star of prescribed speed. Here, the relative velocities enter~\eqref{field}. We test the persistence of the initial force discrepancy by comparing the two increments of the velocity deviation in Theorem~\ref{thm:paths}.

Chaffi, Casta, and Brenig~\cite[(20)--(21)]{CCB} studied the distribution of the velocity~$v_i^t$. Here, we study the distribution of the deviation~$v_i^t-\bar v_i^t$. Why does the same stable law appear in both problems? In the first Picard iterate, one adds to the initial velocity the initial force times~$t$. For a spatially homogeneous system, we obtain a convolution of the initial velocity distribution with a stable law.

We can compare the constants explicitly. In the formula of Brenig, Chaffi, and Rocha Filho \cite[p.~10, (12)]{BCR}, let~$n$ denote the number density and~$\gamma/m$ the coefficient of the inverse-square force per unit mass. Formally substituting~$n=N\rho(x)$ and~$\gamma/m=1/N$, the coefficient of~$|\xi|^{3/2}$ in the negative logarithm of the characteristic function of their convolution kernel becomes
\begin{equation}
 \frac{4n}{15}\left(\frac{2\pi\gamma}{m}\right)^{3/2}t^{3/2}
 =\frac4{15}(2\pi)^{3/2}\rho(x)(t\ell)^{3/2}.
\end{equation}
By~\eqref{eq:unit-Holtsmark}, this is precisely the coefficient for~$t\ell\,\rho(x)^{2/3}H$. In our inhomogeneous system, this is the prediction for the \emph{velocity deviation} of a particle initially at~$x$. Theorem~\ref{thm:paths} justifies the approximation by the initial force discrepancy for~$t=o(\ell)$ and explains its failure for~$t$ of order~$\ell$. It gives no convolution formula for the velocity distribution.

\paragraph{The force at a given time.}
For the classical theory of stellar forces, we refer to Chandrasekhar~\cite{Chandrasekhar1943}. For independent homogeneous sources, Chavanis~\cite[Sections~2--5]{Chavanis} obtains a Gaussian distribution for typical forces in the plane with an algebraic tail for large forces, and a stable law in higher dimensions. For Poisson sources, see~\cite[Theorem~2.6]{NotaSimonellaVelazquez2018} on the joint distributions of the compensated field and~\cite[Sections~3.2--3.3]{PayerneRossetto2026} on nearest-neighbor statistics. Correlations between the sources can change the tail~\cite[Sections~V--VII]{GabrielliEtAl2006}.

In the plane, how often does a large fluctuation coincide with a large force from the nearest neighbor? Under suitable tail and normalization assumptions, Rozovskii's theorem for scalar sums gives a Gaussian tail plus the contribution of one large summand (see Berger, Birkner, and Yuan~\cite[Theorem~2.1 and Example~2.2]{BergerBirknerYuan2024}). By Theorem~\ref{ext:critical-force-crossover}, we obtain the corresponding asymptotic for~$\sqrt{N/\log N}\,|A_i|$. At a finite Lebesgue point~$x$ with~$\rho(x)>0$, the transition threshold is asymptotic to~$\sqrt{\pi\rho(x)\log\log N}$. In the transition window, we obtain by Corollary~\ref{ext:critical-force-window} the conditional probability that the magnitude of the rescaled force from the nearest neighbor exceeds the threshold, given that the rescaled total fluctuation does.

Reversing the sign of the force leaves the isotropic limiting laws of the initial force fluctuations unchanged. Both the comparison with free motion in Theorem~\ref{thm:paths} and the entropy estimate used in Corollary~\ref{cor:positive-time-holtsmark} use repulsion. Neither result addresses kinetic relaxation.

\paragraph{Convergence of trajectories.}
Braun and Hepp~\cite[Theorem~3.5, (3.10)--(3.12)]{BraunHepp} considered the following fluctuation of a Vlasov characteristic. The two characteristics start at the same prescribed phase. An initial probability measure generates the field for the first characteristic, and the empirical measure of~$N$ independent samples from this measure generates the field for the second. For an even interaction potential with bounded, uniformly~continuous derivatives through order four, the difference multiplied by~$\sqrt N$ has Gaussian finite-dimensional limits. In Theorem~\ref{thm:paths}, we start the characteristics at the sampled phases themselves and determine the empirical distribution of the deviations as paths on shrinking time intervals for the Coulomb interaction.

For Lipschitz interactions, Dobrushin~\cite{Dobrushin1979} obtained stability in Wasserstein distance. For deterministic forces of order~$|x|^{-\alpha}$ in dimensions at least three, Hauray and Jabin~\cite[Theorems~1--4]{HJ2015} prove mean-field convergence and propagation of chaos under derivative bounds for~$\alpha<1$ without a cutoff and for~$\alpha<\mathsf d-1$ with a cutoff.

For three-dimensional Coulomb and Newton forces, Lazarovici and Pickl~\cite[Theorems~4.2 and~4.4]{LP2017} cut off the interaction at~$N^{-\beta}$, $\beta<1/3$. They bound the maximum trajectory error for the same sample of initial data and compare the empirical measure with the solution of the unregularized equation. Gra\ss{}~\cite[Theorem~2.0.1(i)]{Grass} treats the cutoff~$N^{-7/18+\varepsilon}$. Feistl-Held and Pickl~\cite[Theorem~2.1]{FHP2026} further reduce the cutoff radius to~$N^{-5/12+\varepsilon}$. Under their regularity and velocity decay assumptions, the maximum phase error relative to the deterministic Vlasov flow on a fixed interval is at most~$N^{-1/6}$ except on an event of probability~$O(N^{-k})$ for any fixed~$k$. In the plane, they treat cutoff radii down to~$N^{-2}$~\cite[Theorem~1.4]{FHPplane}. With velocity diffusion, Huang, Liu, and Pickl~\cite[Theorems~1.1--1.3]{HLP} compare the regularized particles with characteristics driven by the same Brownian motions. Theorem~\ref{thm:tracking-main} treats the exact interaction in dimensions two and three by estimating the error averaged over the particles.

On the line, the exact force is bounded. Hauray~\cite[Theorem~1.9 and Corollaries~1.11--1.12]{Hauray} derives propagation of chaos on the torus without noise from a weak--strong stability estimate in~$W_1$. Hauray and Salem~\cite[Theorem~3]{HS} treat the whole space with linear friction and velocity diffusion. They allow chaotic initial data and obtain an expected path error of order~$N^{-1/2}$ for one particle under independent sampling. Our frictionless estimate gives the same order after division by elapsed time and maximization over all particles.

\paragraph{Convergence of marginals.}
Even exact knowledge of the law of the particles at time~$t$ leaves unspecified their coupling with the Vlasov characteristics. In Theorem~\ref{thm:tracking-main}, we prescribe the initial phases and Brownian motions common to the two systems and estimate the resulting errors over the whole interval, allowing the diffusivity to tend to zero.

For regularized particles Chen, Jung, Pickl, and Wang~\cite[Theorems~1.1--1.3]{CJPW2025} obtain strong convergence of marginals by entropy estimates, including a comparison with the deterministic solution for sufficiently rapidly vanishing noise. For the exact force at fixed positive diffusion, Bresch, Jabin, and Soler~\cite[Theorem~2 and Corollary~4]{BJS} use energy-weighted marginals to prove short-time weak convergence of fixed-order marginals in space-time on the torus. This includes planar repulsion under their weight and entropy solution hypotheses. Their quantitative strong convergence result~\cite[Theorem~3]{BJS} requires, in particular, a square-integrable force.

For the repulsive Coulomb force in~$\R^3$ with fixed positive diffusion, Feng and Wang~\cite[Theorems~1.2--1.3]{FW2026} pass from modulated Gibbs data to product data. For entropy solutions, they obtain weak convergence of fixed-order marginals at each sufficiently small time. They assume that the initial density is smooth and bounded, with bounded spatial density and a Gaussian phase moment, and that the limiting equation has a unique smooth solution on the interval considered.

For the exact repulsive force in~$\R^3$ and fixed~$\nu>0$, Jiang and Wu~\cite[Theorem~2.2, (2.4)]{JW} bound the total variation distance between the $k$-particle marginal and~$(f_\nu^t)^{\otimes k}$ by~$C_{T,\varepsilon}kN^{-1+\varepsilon}$ on every finite interval~$[0,T]$ under~\eqref{eq:initial-data-polynomial-gaussian-envelope}, for each~$0<\varepsilon<1$. For smooth compactly supported product data, Jiang, Qiao, Wu, and Zhang~\cite[Theorem~2.1, (2.2)]{JQWZ} obtain the same order uniformly for~$t\ge0$. In both estimates, the constant depends on the diffusivity.

Wu and Zhang~\cite[Theorem~2.1 and Corollary~2.2]{WZfunctional} prove a functional central limit theorem for the repulsive Coulomb force in~$\R^3$ with fixed~$\nu>0$. They take independent initial phases with common density satisfying~\eqref{eq:initial-data-polynomial-gaussian-envelope}. They show that $\sqrt N$ times the difference between the empirical phase distribution and the Vlasov solution converges in law to a Gaussian process in $C([0,T];H^{-s}(\R^6))$ for every $T>0$ and $s>7$. Evaluating the Coulomb field at a particle requires testing against a kernel singular at the observation point. One particle at distance~$N^{-1/3}$ already contributes a force of order~$N^{-1/3}$, which explains why this central limit theorem does not give the fluctuations in Theorem~\ref{thm:paths}.

Duerinckx and Jabin~\cite[Theorem~1.1]{DJ} treat the exact planar Coulomb force of either sign for fixed~$\nu\ge0$. For symmetric global weak duality solutions, they prove narrow convergence of fixed-order marginals at each prescribed time under an initial~$\chi^2$ bound relative to product data and weighted regularity of the reference solution. They also identify the joint limits of the fluctuations of the empirical phase distribution at finitely many times~\cite[Theorem~1.4]{DJ}. For this, they further assume convergence in law of the initial fluctuations, condition~(1.19) of that work on the Hoeffding components of the initial law, and a consistent extension of the weak duality solution to several times.

For deterministic dynamics on the torus, Duerinckx and Jabin~\cite[Theorem~1.1]{DJEquilibrium} identify the limiting marginals of a signed perturbation of Gibbs equilibrium in terms of the linearized Vlasov equation. The convergence holds in the sense of distributions in space and time, at every temperature for the repulsive logarithmic interaction in the plane and at high temperature for the three-dimensional Coulomb interaction.

For diffusivities~$N^{-\delta}$ with~$1/2<\delta<1$, Nam and Nguyen~\cite[Theorem~1.1]{NN2026} prove weak convergence in space-time~$L^2$ of fixed-order marginals to products of the deterministic solution. They assume that the common initial density is smooth and compactly supported, that it satisfies their power-gradient bound, and that the limiting equation admits a smooth, compactly supported solution on the interval in question. Their force singularities of order~$1+\alpha$, $0\le\alpha<(\mathsf d-1)/2$, include planar Coulomb and exclude three-dimensional Coulomb.

Independence of the initial phases matters even when the marginals of each fixed order are asymptotically independent. For the deterministic repulsive Coulomb system in dimension three, Rosenzweig~\cite[Theorem~1.1, (1.6)--(1.8)]{RieszChaos} gives two sequences with the same first marginal and vanishing relative entropy of every fixed marginal with respect to its product limit. One sequence propagates chaos. For the other, the Vlasov prediction fails already for a function of the position of one particle at time one.

\paragraph{Energy estimates and the velocity distribution.}
Serfaty's modulated energy method applies to first-order Coulomb dynamics and, in the appendix with Duerinckx, to Newtonian dynamics for monokinetic data~\cite[Theorems~1 and~2]{Serfaty2020}. In the derivation of the Lake equation, Rosenzweig and Serfaty~\cite[Sections~1 and~5]{RSLake} combine monokinetic preparation with confinement and supercritical scaling. Here, particles starting near the same point may have different velocities even in the limit, as is apparent in~\eqref{field}. For first-order diffusive systems, Bresch, Jabin, and Wang~\cite{BJWModulated} combine relative entropy with modulated potential energy. Our comparison of initial laws also requires moment estimates for the tracking error.

\paragraph{Uniform estimates for the Vlasov solution.}
For the deterministic equation in dimension three, the density criterion of Lions and Perthame~\cite{LionsPerthame} uses a velocity moment above six and a free transport bound. See also~\cite[Theorem~3.1(b)]{LP2017}. For positive diffusivity, see Bouchut~\cite[Theorem~1]{Bouchut}. Pulvirenti and Simeoni~\cite{PulvirentiSimeoni} obtained bounds on the spatial density uniform in the diffusion parameters by a probabilistic argument. In Appendix~\ref{sec:reference-regularity}, we give a common proof for~$0\le\nu\le1$. We adapt the decomposition of Pallard~\cite{Pallard2012} and Rege~\cite[Section~3.1, (3.36)--(3.37)]{Rege2023} to estimate the integral of the field along a characteristic. We fix the path driving this characteristic and average over the paths of the particles generating the field. The resulting bound gives Assumption~\ref{ass:reference} under~\eqref{eq:initial-data-polynomial-gaussian-envelope} and~\eqref{eq:reference-finite-regularity-data}, with~$m_0>\mathsf d$ and no further spatial moment assumption.

\Needspace{13\baselineskip}
\subsection{Method of proof}

\paragraph{How much does the force change?}
For fixed~$N$, \eqref{eq:initial-tangent} follows by continuity at time zero. As~$N$ increases, even a small displacement can change the force appreciably. To isolate the effect of the initial velocities in three dimensions, we suppress the interaction and keep the noise, obtaining the free trajectories
$Y_i(t)=x_i^\circ+tv_i^\circ+\sqrt{2\nu}\int_0^t W_i(s)\,ds$.
Adding and subtracting the force along these trajectories, we obtain
\begin{align}
 \Delta v_i(t)
 &=\int_0^t\big(F_i(Y(s))-E_\nu^s(\bar x_i^s)\big)\,ds\notag\\
 &\quad+\int_0^t\big(F_i(X(s))-F_i(Y(s))\big)\,ds .
\end{align}
For the first integral, the sources move independently. Each~$Y_i$ stays within~$O(h^2)$ of~$\bar x_i$ up to time~$h$, since the Vlasov field is bounded. This allows us to center the free force by its conditional mean at a cost~$o(\ell)$ in the force for~$h=O(\ell)$ (see~\eqref{centering}). To pass to the Poisson limit in Section~\ref{sec:paths}, we estimate the first moment of the force from nearby particles and the second moment of the centered force from distant ones.

For the second integral, we need two estimates (Section~\ref{sec:comparisons}). For weak convergence, we may select a particle uniformly at random and allow the comparison to fail with probability tending to zero. We can then set aside particles undergoing very close encounters once we have controlled their influence on the others. For~\eqref{uniform}, these particles still contribute to the expectation. We group particles that approach one another and use repulsion and the energy of each group to control the change in velocity. It is important here to integrate the force before taking its absolute value.

\Needspace{9\baselineskip}
\paragraph{Why introduce an auxiliary system?}
On a fixed interval, we compare the particles directly with the Vlasov characteristics. In dimensions two and three, estimating the joint density of several particles requires control of the field produced by the others. To control this field, we need estimates on the very same densities.

We split~$\K$ into a smooth part and a singular part supported in a ball of radius~$a$ (Section~\ref{ssec:auxiliary}). We leave the singular part unchanged. At each particle, we compare the smoothed particle field with the smoothed Vlasov field at the same point. In an auxiliary system, whenever the length of their difference exceeds~$B$, we reduce it to~$B$ without changing its direction. We call this operation \emph{clipping}. We prove that with high probability the difference stays below~$B$ throughout~$[0,T]$. On this event, the auxiliary and original trajectories coincide.

We first condition on a bound for the initial potential at each particle. We then estimate the joint densities of the auxiliary particles with weights depending on their energy (Proposition~\ref{prop:hierarchy}). For these two steps, see the conditioning argument of Jiang and Wu~\cite[Section~2]{JWshort} and the weighted estimates of Bresch, Jabin, and Soler~\cite[Proposition~5]{BJS}. Here, velocity diffusion controls the velocity derivatives in the equations for the densities. By~\eqref{eq:flux-young}, the price of this control for the clipped force involves~$B^2/\nu$. This is why we need~$B$ small compared with~$\sqrt\nu$.

To show that the discrepancy stays below~$B$, we compute it at a given time~$t$ and point by evolving the smoothed force kernel backwards under the prescribed smoothed Vlasov field. The local forces enter through the signed sum~\eqref{eq:signed-observable}. In estimating the exponential moment of its time integral, we multiply each marginal by a weight depending on the backward test function. For a pair of labels retained in the marginal, transport acting on the weight cancels the contribution of the pair to the signed sum. For each remaining pair, we can integrate the singularity in at least one position variable (see~\eqref{eq:tilted-hierarchy}). There remains a term depending on the clipped discrepancy at earlier times.

A change~$\Delta v$ of velocity at time~$s$ shifts the free position at time~$t$ by~$(t-s)\Delta v$. The velocity derivative of the backward solution retains the factor~$t-s$. This factor determines the condition on the diffusivity.

\Needspace{8\baselineskip}
\paragraph{How small can the diffusivity be?}
We take $a=(AL_N/N)^{1/\mathsf d}$ with $A$ large. We need a bound on the spatial density of the auxiliary particles smoothed at radius~$a$. From their phases at time~$s$, we start fresh characteristics in the smoothed Vlasov field. We need the same bound on the average of their position laws at each~$t\ge s$, smoothed at the same radius. With high probability, both bounds hold by~\eqref{eq:general-concentration-occupation}, and~\eqref{eq:larger-terminal-remainder} bounds the remainder by~$r=C_1aL_N$ uniformly in time and space.

For~$2\le m<\infty$, we write~$C_m(t)$ for the normalized~$\ell^m$ norm over the particles of the clipped field discrepancies. With these bounds, the proof of Proposition~\ref{prop:label-response} gives
\begin{equation}
 C_m(t)\le r+Cm\int_0^t(t-s)C_m(s)\dd s .
\end{equation}
The factor~$m$ comes from the $L^m$ bound for convolution with~$D\K$. Each iteration integrates twice in time. Thus, $C_m(t)\le r\cosh(t\sqrt{Cm})$. Passing to the maximum of the smoothed discrepancy in space introduces a factor~$a^{-\mathsf d/m}$. On an interval of length~$H$, the total factor is bounded by
\begin{equation}
 C\exp\!\left(\frac{\mathsf d\log(1/a)}m+CH\sqrt m\right).
\end{equation}
Balancing the two terms, we obtain $m$ of order $(\log(2/a)/H)^{2/3}$ and an exponent of order $(H^2\log(2/a))^{1/3}$. This also explains the improvement on shorter intervals in Corollary~\ref{cor:three-dimensional-shorter-observation}.

For $H=T$, we can therefore take $B=r\exp(L_* L_N^{1/3})$ with $L_*$ sufficiently large. The density estimates require control of $L_NB^2T/\nu$. In the range of Theorem~\ref{thm:tracking-main},
\begin{equation}
 \frac{L_N B^2 T}{\nu}\le C_T L_N^{3+2/\mathsf d}
 \exp\!\big(-(L_0-2L_*)L_N^{1/3}\big),
\end{equation}
which tends to zero for $L_0>2L_*$. We use this choice of~$B$ only to show that clipping stays inactive.

\paragraph{Where does the sharp rate come from?}
The bound by~$B$ is too large to give~\eqref{eq:intro-low-dimensional-rate}. We now compare the particle field with the field of the independent Vlasov characteristics. At the same radius~$a$, we can bound the number of particles in every ball of radius~$a$ by~$CNa^{\mathsf d}$ with high probability. This allows us to estimate the change in the smooth field due to the displacement of the particles in terms of the displacements themselves, by the transport estimate~\eqref{eq:direct-transport}.

Two terms determine the rate. For the local interaction, the scale is suggested by
\begin{equation}
 \int_{|x|\le a}|\K(x)|\dd x=|\mathbb S^{\mathsf d-1}|a.
\end{equation}
The joint density bounds give this order for the mean absolute local force, even after taking the supremum of its time averages down to times that are a negative power of~$N$ (see~\eqref{eq:positive-prefix}). For the independent characteristics, let~$I(t)$ be their empirical field smoothed at radius~$a$ with its expectation subtracted. We prove in~\eqref{eq:free-prefix} that
\begin{equation}
 \bigg(\E\sup_{t\le T}\|I(t)\|_{L^2(\R^{\mathsf d})}^2\bigg)^{1/2}
 \le C_T\begin{cases}
 (\log(2/a)/N)^{1/2},&\mathsf d=2,\\
 (Na)^{-1/2},&\mathsf d=3.
 \end{cases}
\end{equation}
In the plane, both errors are of order at most~$(\log N/N)^{1/2}$. In three dimensions, the local estimate loses a factor of order~$(\log N)^{1/3}$. Taking~$a=\ell$ would remove this loss, but a ball of radius~$\ell$ can contain arbitrarily many particles as~$N$ grows, even though the expected number is bounded.

We keep the auxiliary dynamics unchanged. In estimating the force, we average at radius~$\ell$ and enlarge this radius only near particles with unusually many neighbors. The joint density bounds control how frequently such enlargements are needed (Section~\ref{ssec:adaptive}). The estimate for the closest initial pairs from Section~\ref{sec:close-pairs} will allow us to include arbitrarily short times in this bound.

\Needspace{12\baselineskip}
\paragraph{The line.}
Here, a change in the ordering of the particles is the only way the force can change. If each position differs from its reference position by at most~$r$, two particles whose reference positions differ by more than~$2r$ are still in the same order. For particle~$i$, we can therefore bound the force by counting the reference particles to the left of~$\bar x_i^t-2r$ and of~$\bar x_i^t+2r$, taking the left limit in the first count. A bound on the empirical distribution function uniform in time and space (Lemma~\ref{lem:path-cdf}) then gives the estimate for the maximum over all particles, even at zero diffusivity.

For the lower bound, we allow the time to be chosen after observing the trajectories. The signed velocity errors may then average to zero. This average is the derivative of~$N^{-1}\sum_i\Delta x_i(t)$. By~\eqref{eq:line-average}, a small value of~$R_N(t)$ requires both this function and its derivative to be small at the same time (see Section~\ref{ssec:line-conclusion}).

\paragraph{Organization of the proofs.}
We begin in Section~\ref{sec:initial-fluctuations} with the distribution of the force at a given time. At time zero, we obtain the lower bound in Theorem~\ref{thm:tracking-main}.
Section~\ref{sec:paths} answers the first question, proving Theorem~\ref{thm:paths} by comparing the interacting trajectories with free trajectories (Proposition~\ref{comp}, proved in Section~\ref{sec:comparisons}) and treating the earliest times separately (Lemma~\ref{lem:three-dimensional-small-time}, proved in Section~\ref{sec:close-pairs}).

For the fixed-interval question, we use Lemma~\ref{lem:three-dimensional-small-time} again, together with Corollary~\ref{cor:exceptional-tracking}, to control close initial pairs in three dimensions. In Section~\ref{sec:hierarchy}, we show that the auxiliary and original dynamics agree with high probability. This allows us to prove the upper bounds in dimensions two and three in Section~\ref{sec:low-dimensions} (Theorem~\ref{thm:low-dimensional-absolute}). The independent argument on the line in Section~\ref{sec:line} (Theorem~\ref{thm:one-dimensional-sharp}) completes the proof of Theorem~\ref{thm:tracking-main}.

\paragraph{Notation.}
We write~$z_i^t=(x_i^t,v_i^t)$ for the phase of particle~$i$ and use uppercase letters for full configurations. A circle denotes initial time, a bar the Vlasov characteristic, and a tilde the auxiliary dynamics. The subscript in~$f_\nu^t$ denotes diffusivity, so that~$f_0^t$ is the deterministic solution. We write~$\mathsf H$ for energies and~$\mathcal H_\rho$ for a probability law.
We use $\lesssim$ and $\sim$ for one- and two-sided bounds up to constants,
$\simeq$ for ratio tending to one, and $\operatorname{Law}(Y)=\mu$ for a
distribution. We write $\nabla^{\otimes j}$ for the full derivative tensor,
$D_x,D_v$ for Jacobians and $C_b^j$ for bounded continuous classical
derivatives through order $j$.

\subsubsection*{Use of artificial intelligence}
OpenAI's ChatGPT was used extensively for this project. I set the research agenda and directed the work through feedback. ChatGPT developed the mathematical arguments, drafted the manuscript, and revised it following feedback from me. My contribution to the technical execution of this project was minimal.

\section{The distribution of the Coulomb force at a given time}\label{sec:initial-fluctuations}
The initial force discrepancy plays two roles. Its mean absolute value over the particles bounds~$S_N$ from below by~\eqref{eq:intro-lower}. In three dimensions, its distribution also determines the limiting paths in Theorem~\ref{thm:paths}(i).

\subsection{The scale of the fluctuations and the Brownian bridge on the line}\label{ext:holtsmark-section}
What is the law of the discrepancy if we prescribe the position of one particle? What distribution do we see if we fix a realization of the system and vary the particle? The second question requires information on the joint fluctuations at different positions.

Let $x_i^\circ$ be independent with common spatial law. For the initial configuration, we abbreviate $F_i(X^\circ)$ to $F_i$ and write
\begin{equation}\label{initial-path:initial-force}
 F_i=N^{-1}\sum_{j\ne i}\mathsf K(x_i^\circ-x_j^\circ),\qquad
 E=\E[\mathsf K(\cdot-x_1^\circ)],\qquad Q_i=(F_i-E(x_i^\circ))/s_{N,\mathsf d},
\end{equation}
where $s_{N,1}=N^{-1/2}$, $s_{N,2}=(N^{-1}\log N)^{1/2}$ and
$s_{N,\mathsf d}=N^{-1/\mathsf d}$ for $\mathsf d\ge3$.\label{ext:holtsmark-normalization}
When we condition on the positions of the tagged particles, we leave all the other inputs independent.

\paragraph{Which distances contribute to the force?}
For~$\mathsf d\ge2$, let~$\rho$ be the common spatial density. We fix the position of the tagged particle at a Lebesgue point~$x$ with~$0<\rho(x)<\infty$. The force from a single source~$X$ of density~$\rho$, before division by~$N$, satisfies
\begin{equation}
 \Pp\big(|\K(x-X)|>u\big)
 =\int_{B_{u^{-1/(\mathsf d-1)}}(x)}\rho(y)\dd y
 \simeq |B_1|\rho(x)u^{-\mathsf d/(\mathsf d-1)}
 \qquad (u\to\infty)\,.
\end{equation}
Thus, the inverse-square force in three dimensions gives the exponent~$3/2$ of the Holtsmark law. In higher dimensions, the same calculation gives the other stable indices in Theorem~\ref{ext:holtsmark-integrable-density}. The plane is the borderline case of exponent two.

To see the distinction, we restrict the sum in~\eqref{initial-path:initial-force} to sources at distance between~$r$ and~$2r$, and denote this part of~$F_i$ by~$F_{i,r}$. With~$D_r=\{z:r<|z|\le2r\}$ and~$\E_x$ denoting conditional expectation given the position of the tagged particle, independence gives
\begin{align}
 \E_x|F_{i,r}-\E_x F_{i,r}|^2
 &=\frac{N-1}{N^2}\left(
 \int_{D_r}\frac{\rho(x-z)}{|z|^{2(\mathsf d-1)}}\dd z
 -\left|\int_{D_r}\K(z)\rho(x-z)\dd z\right|^2\right)\notag\\
 &=\frac{N-1}{N^2}r^{2-\mathsf d}\left(
 |\mathbb S^{\mathsf d-1}|\rho(x)\int_1^2 s^{1-\mathsf d}\dd s+o(1)\right)
 \qquad(r\downarrow0)\,.
\end{align}
Indeed, denoting the rescaled annulus by~$D_1$, we have
\begin{align}
 \left|\int_{D_1}\frac{\rho(x-ry)-\rho(x)}{|y|^{2(\mathsf d-1)}}\dd y\right|
 &\le r^{-\mathsf d}\int_{B_{2r}(x)}|\rho(z)-\rho(x)|\dd z=o(1)\,,\\
 \int_{D_r}|\K(z)|\rho(x-z)\dd z
 &\le r^{1-\mathsf d}\int_{B_{2r}(x)}\rho(z)\dd z=O_x(r)\,.
\end{align}

In the plane, each sufficiently small dyadic annulus contributes the same order to the first integral in the variance formula. We have to subtract the square of the mean for the \emph{whole} region, since the numbers of particles in disjoint annuli are dependent. For this computation, fix~$r_0>0$ small and write
\begin{equation}
 F_{i,D}=\frac1N\sum_{j\ne i}\K(x_i^\circ-x_j^\circ)\1_D(x_i^\circ-x_j^\circ)\,,\qquad
 D=\{z:N^{-1/2}<|z|\le r_0\}\,.
\end{equation}
Summing over the dyadic annuli between the two radii, we obtain
\begin{align}
 \int_D\frac{\rho(x-z)}{|z|^2}\dd z&\sim_{x,r_0}\log N\,,&
 \int_D|\K(z)|\rho(x-z)\dd z&\le C_x\sum_{j\ge0}2^{-j}r_0\le C_xr_0\,,\\
 \E_x\big[|F_{i,D}-\E_x F_{i,D}|^2\big]&\sim_{x,r_0}\frac{\log N}{N}\,.
\end{align}
At the two ends, we use different moments. By the second annular estimate above and independence, respectively,
\begin{align}
 \E_x\big[|F_{i,B_{N^{-1/2}}}|\big]
 &\le C_x\sum_{j\ge0}2^{-j}N^{-1/2}\le C_xN^{-1/2}\,,\\
 \E_x\big[|F_{i,B_{r_0}^c}-\E_x F_{i,B_{r_0}^c}|^2\big]
 &\le\frac{1}{N}\int_{|z|\ge r_0}\frac{\rho(x-z)}{|z|^2}\dd z\le\frac1{Nr_0^2}\,.
\end{align}
Thus, neither end contributes to the Gaussian limit, although the full force has infinite second moment and a sufficiently close neighbor accounts for the far tail (Theorem~\ref{ext:critical-force-crossover}).

In three dimensions, taking~$r=N^{-1/3}$ in the annular variance gives
\begin{equation}
 \left(\E_x|F_{i,r}-\E_x F_{i,r}|^2\right)^{1/2}
 \sim_x (Nr)^{-1/2}=N^{-1/3}\,.
\end{equation}
The limiting field takes account of all the sources, whereas its large values are explained by the nearest one (Proposition~\ref{ext:holtsmark-nearest-neighbor}). On the line,~$|\K|=1$ away from the origin. The counts at different tagged particles come from a single empirical distribution function. Their dependence persists in the limit through a common Brownian bridge.

\begin{proposition}[Dimension one]\label{ext:one-dimensional-force-law}\label{ext:one-dimensional-force-section}
Suppose that~$\mathsf d=1$ and that $x_1^\circ,\ldots,x_N^\circ$ are independent and have a common atomless law with distribution function~$F_0$. Let~$B$ be a standard Brownian bridge on~$[0,1]$. Then for every~$1\le p<\infty$,
\begin{equation}
 \frac1N\sum_{i=1}^N\delta_{Q_i}
 \xrightarrow[N\to\infty]{\mathrm{law}}
 \int_0^1\delta_{2B(u)}\dd u
 \qquad\text{in }(\mathcal P_p(\R),W_p)\,.
\end{equation}
\label{ext:one-dimensional-force-occupation}We fix~$k\ge1$ and prescribe positions~$x_1,\ldots,x_k$ with pairwise distinct~$u_j=F_0(x_j)$. Then
\begin{align}
 \law\big((Q_j)_{j=1}^k\mid x_j^\circ=x_j,\ 1\le j\le k\big)
 &\underset{N\to\infty}{\rightharpoonup}\law\big((2B(u_j))_{j=1}^k\big)
 =\mathcal N(0,\Sigma)\,,\\
 \Sigma_{ij}&=4\big(\min(u_i,u_j)-u_i u_j\big)\,,\qquad 1\le i,j\le k\,.
\end{align}
\label{ext:one-dimensional-force-covariance}\par
\Needspace{10\baselineskip}
For the unconditioned sample, let~$q>0$ and put
\begin{equation}
 M_{N,q}=\frac1N\sum_{i=1}^N|Q_i|^q\,,\qquad M_q=2^q\int_0^1|B(u)|^q\dd u\,.
\end{equation}
Then
\begin{equation}
 M_{N,q}\xrightarrow[N\to\infty]{\mathrm{law}} M_q\,,\qquad
 \lim_{N\to\infty}\E[M_{N,q}^r]=\E[M_q^r]\quad\text{for every }r>0\,.
\end{equation}
In particular,
\begin{equation}\label{ext:one-dimensional-force-moment-coefficients}
 \lim_{N\to\infty}\E[M_{N,q}]=\E[M_q]
 =\frac{2^{3q/2}\Gamma((q+1)/2)\Gamma(1+q/2)^2}{\sqrt\pi\,\Gamma(q+2)}\,.
\end{equation}
The limiting measure is random. Its barycenter and first absolute moment satisfy, for every~$L,\eta>0$,
\begin{equation}
 \law\left(2\int_0^1 B(u)\dd u\right)=\mathcal N(0,1/3)\,,\qquad
 \Pp(M_1>L)>0\,,\qquad \Pp(M_1<\eta)>0\,.
\end{equation}
\end{proposition}

\begin{proof}
Since the spatial law is atomless, the random variables~$U_i=F_0(x_i^\circ)$ are independent and uniform on~$[0,1]$, and the ordering of the~$U_i$ is almost surely the same as that of the~$x_i^\circ$. We denote by~$G_N$ their empirical distribution function. There are~$NG_N(U_i)-1$ particles to the left of~$x_i^\circ$ and~$N-NG_N(U_i)$ to its right. Recalling that the kernel on the line is the sign function, we find
\begin{equation}
 F_i=\frac{(NG_N(U_i)-1)-(N-NG_N(U_i))}{N}
 =2G_N(U_i)-1-\frac1N\,,\qquad E(x_i^\circ)=2U_i-1\,.
\end{equation}
Hence,
\begin{equation}\label{ext:one-dimensional-force-bridge}
 Q_i=2\sqrt N(G_N(U_i)-U_i)-N^{-1/2}\,.
\end{equation}

Observe that in~\eqref{ext:one-dimensional-force-bridge} we evaluate the empirical process at the very points used to define it. To account for this dependence, we order the points. We write
\begin{equation}
 B_N(u)=\sqrt N(G_N(u)-u)\,,\qquad
 G_N^{-1}(v)=\inf\{u\in[0,1]:G_N(u)\ge v\}\,,\qquad 0<v<1\,.
\end{equation}
Since~$G_N^{-1}$ equals the~$j$th order statistic on~$((j-1)/N,j/N]$, we have for any Borel function~$\varphi\ge0$,
\begin{align}
 \frac1N\sum_{i=1}^N\varphi(Q_i)
 &=\int_0^1\varphi\big(2B_N(u)-N^{-1/2}\big)\dd G_N(u)\notag\\
 &=\int_0^1\varphi\big(2B_N(G_N^{-1}(v))-N^{-1/2}\big)\dd v\,.
\end{align}

By Donsker's theorem~\cite{Donsker}, $B_N$ converges in law to~$B$ in the Skorokhod topology (see also Billingsley~\cite[Theorem~14.3, p.~149, (14.8)]{Billingsley}). We check continuity at a continuous limit~$f$. Along any sequence with~$B_N\to f$ in this topology, we have uniform convergence, and
\begin{equation}
 \sup_{0<v<1}|G_N^{-1}(v)-v|
 \le\|G_N-\mathrm{id}\|_\infty=N^{-1/2}\|B_N\|_\infty\longrightarrow0\,.
\end{equation}
Indeed, if~$u=G_N^{-1}(v)$ then~$G_N(u-)\le v\le G_N(u)$. Denoting the modulus of continuity of~$f$ by~$\omega_f$, we obtain
\begin{align}
 \sup_{0<v<1}\left|2B_N(G_N^{-1}(v))-N^{-1/2}-2f(v)\right|
 &\le 2\|B_N-f\|_\infty+N^{-1/2}\notag\\
 &\quad+2\omega_f\big(N^{-1/2}\|B_N\|_\infty\big)\longrightarrow0\,.
\end{align}
Using the same~$v$ in the two measures, we obtain a coupling. In particular,
\begin{align}
 W_p\left(\frac1N\sum_i\delta_{Q_i},\int_0^1\delta_{2f(v)}\dd v\right)^p
 &\le\int_0^1\left|2B_N(G_N^{-1}(v))-N^{-1/2}-2f(v)\right|^p\dd v\longrightarrow0\,,\\
 M_{N,q}&=\int_0^1\left|2B_N(G_N^{-1}(v))-N^{-1/2}\right|^q\dd v
 \longrightarrow 2^q\int_0^1|f(v)|^q\dd v\,.
\end{align}
The map applied to~$B_N$ depends on~$N$ through both~$G_N=\mathrm{id}+N^{-1/2}B_N$ and the shift~$N^{-1/2}$. We have verified convergence along every sequence converging to a continuous~$f$. Since~$B$ is almost surely continuous, the extended continuous mapping theorem gives both convergences in law.

If the first~$k$ positions are prescribed as in the statement, we separate their contribution in~\eqref{ext:one-dimensional-force-bridge}. For~$1\le i\le k$,
\begin{align}
 Q_i&=\frac2{\sqrt N}\sum_{j=k+1}^N(\1_{U_j\le u_i}-u_i)
    +\frac2{\sqrt N}\sum_{j=1}^k(\1_{u_j\le u_i}-u_i)-\frac1{\sqrt N}\,,\\
 \left|Q_i-\frac2{\sqrt N}\sum_{j=k+1}^N(\1_{U_j\le u_i}-u_i)\right|
 &\le\frac{2k+1}{\sqrt N}\,.
\end{align}
For~$U$ uniform on~$[0,1]$,
\begin{equation}
 4\E[(\1_{U\le u_i}-u_i)(\1_{U\le u_j}-u_j)]
 =4\big(\Pp(U\le\min(u_i,u_j))-u_i u_j\big)=\Sigma_{ij}\,.
\end{equation}
The assertion at the prescribed positions now follows from the multivariate central limit theorem, since~$(N-k)/N\to1$.

It remains to prove convergence of the moments. Returning to the unconditioned sample, put~$T_N=\|B_N\|_\infty$. Let~$(U_j')_j$ be an independent copy of~$(U_j)_j$ and~$(\varepsilon_j)_j$ independent random signs, independent of both samples. By Jensen's inequality, followed by exchange of~$U_j$ and~$U_j'$ whenever~$\varepsilon_j=-1$,
\begin{align}
 \E[T_N]
 &\le\frac1{\sqrt N}\E\left[\sup_u\left|\sum_{j=1}^N(\1_{U_j\le u}-\1_{U_j'\le u})\right|\right]\notag\\
 &=\frac1{\sqrt N}\E\left[\sup_u\left|\sum_{j=1}^N\varepsilon_j(\1_{U_j\le u}-\1_{U_j'\le u})\right|\right]\notag\\
 &\le\frac2{\sqrt N}\E\left[\sup_u\left|\sum_{j=1}^N\varepsilon_j\1_{U_j\le u}\right|\right]
 =\frac2{\sqrt N}\E\left[\max_{0\le k\le N}\left|\sum_{j=1}^k\varepsilon_j\right|\right]\le4\,.
\end{align}
For the last equality, we ordered the~$U_j$ conditionally on the sample, and for the last inequality we used Doob's~$L^2$ inequality. Changing one point changes~$T_N$ by at most~$N^{-1/2}$. Thus, by the bounded differences inequality~\cite{McDiarmid},
\begin{equation}
 \Pp(T_N>4+t)\le e^{-2t^2}\quad(t>0)\,,\qquad
 \sup_{N\ge2}\E[T_N^s]\le4^s+s\int_4^\infty u^{s-1}e^{-2(u-4)^2}\dd u<\infty\quad(s>0)\,.
\end{equation}
\label{ext:one-dimensional-force-ui}It follows from~\eqref{ext:one-dimensional-force-bridge} that, for every~$q,r>0$,
\begin{equation}
 \sup_{N\ge2}\E[(M_{N,q}^r)^2]\le\sup_{N\ge2}\E[(2T_N+1)^{2qr}]<\infty\,.
\end{equation}
Hence,~$(M_{N,q}^r)_N$ is uniformly integrable, giving the asserted convergence of expectations. For a standard normal random variable~$Z$, we have
\begin{align}
 \E[M_q]&=2^q\E[|Z|^q]\int_0^1u^{q/2}(1-u)^{q/2}\dd u\notag\\
 &=2^q\frac{2^{q/2}\Gamma((q+1)/2)}{\sqrt\pi}\,
      \frac{\Gamma(1+q/2)^2}{\Gamma(q+2)}\,.
\end{align}
This proves~\eqref{ext:one-dimensional-force-moment-coefficients}, in particular~$\E[M_1]=\sqrt{2\pi}/4$.\label{ext:one-dimensional-force-mean-coefficient}

Finally, the limiting measure is random. Indeed, its mean is the centered Gaussian~$2\int_0^1 B(u)\dd u$, whose variance is
\begin{equation}
 4\int_0^1\int_0^1\big(\min(u,v)-uv\big)\dd u\dd v
 =8\int_0^1(1-v)\int_0^v u\dd u\dd v=\frac13\,.
\end{equation}
Thus, for every~$L,\eta>0$,
\begin{equation}
 \Pp(M_1>L)\ge\Pp\left(\left|2\int_0^1B(u)\dd u\right|>L\right)>0\,,\qquad
 \Pp(M_1<\eta)\ge\Pp(\|B\|_\infty<\eta/2)>0\,,
\end{equation}
where the last inequality is the small-ball property of the Brownian bridge.\label{ext:one-dimensional-absolute-force-law}
\end{proof}

\subsection{Tagged and empirical force laws in dimensions two and higher}
On the line, a single Brownian bridge describes the fluctuations at all the tagged particles. In higher dimensions, the fluctuations at distinct tagged particles become independent in the limit. This difference accounts for the deterministic empirical limit below.

For $\mathsf d\ge2$, assume only a probability density $\rho\in L^1$.
We set $\alpha=\mathsf d/(\mathsf d-1)$ and $b_N=Ns_{N,\mathsf d}$.
For $\lambda\ge0$, we define $H_{\mathsf d,\lambda}$ by its characteristic function.
The constant $\kappa_{\mathsf d}$ below is used only for $\mathsf d\ge3$.
\begin{equation}\label{ext:holtsmark-stable-law}
 \E e^{i\xi\cdot H_{\mathsf d,\lambda}}=
 \begin{cases}
 e^{-\kappa_{\mathsf d}\lambda|\xi|^\alpha},&\mathsf d\ge3,\\
 e^{-\pi\lambda|\xi|^2/4},&\mathsf d=2,
 \end{cases}\quad
 \kappa_{\mathsf d}=\frac{\pi^{(\mathsf d+1)/2}\Gamma((\alpha+1)/2)}
 {(\mathsf d-1)\Gamma((\mathsf d+\alpha)/2)\Gamma(1+\alpha)\sin(\pi\alpha/2)}.
\end{equation}
We denote the mixture of these laws and its first absolute moment by
\begin{equation}
 \mathcal H_\rho=\int_{\R^{\mathsf d}}\law(H_{\mathsf d,\rho(x)})\,\rho(x)\dd x,
 \qquad m_{\mathsf d,\rho}=\int_{\R^{\mathsf d}}|q|\dd\mathcal H_\rho(q).
\end{equation}
We call~$x$ a finite Lebesgue point of~$\rho$ with value~$\rho(x)$ if
\begin{equation}
 0\le\rho(x)<\infty\,,\qquad
 \lim_{r\downarrow0}\frac1{|B_r|}\int_{B_r(x)}|\rho(y)-\rho(x)|\dd y=0\,.
\end{equation}
At such points, the integral defining~$E(x)$ converges absolutely, as we verify below.
We may set~$E=0$ elsewhere. For bounded~$\rho$, we use the convolution everywhere.

For a fixed number of independent sources, Figueiredo, da Rocha Filho and Amato~\cite[Sections~IV--V, (66) and (69)]{Figueiredo} study the fluctuation about the mean field under a power law assumption on the density near the observation point. Here, a finite Lebesgue point suffices. We also determine the empirical law obtained by varying the choice of tagged particle within a single sample and give a criterion for convergence of the empirical moments of orders~$0<p<\alpha$.

\begin{theorem}[Tagged and empirical limits]\label{ext:holtsmark-integrable-density}%
\label{ext:holtsmark-maximal-density}%
\label{ext:holtsmark-maximal-inner}%
\label{ext:holtsmark-maximal-outer}%
\label{ext:holtsmark-maximal-field}%
\label{ext:holtsmark-finite-mean}%
\label{ext:holtsmark-constant}%
\label{ext:critical-force-law}%
\label{ext:critical-force-moments}%
\label{ext:holtsmark-maximal-input-tail}%
\label{ext:holtsmark-uniform-tail}%
\label{ext:critical-force-uniform-tail}%
\label{ext:critical-force-rough-covariance}%

\label{ext:holtsmark-bounded-density}
Let~$\mathsf d\ge2$ and let~$x_1^\circ,\ldots,x_N^\circ$ be independent with common probability density~$\rho$ on~$\R^{\mathsf d}$. At every finite Lebesgue point~$x$ of~$\rho$, for~$1\le p<\alpha$,
\begin{equation}
 \lim_{N\to\infty}W_p\big(\law(Q_1\mid x_1^\circ=x),\law(H_{\mathsf d,\rho(x)})\big)=0\,.
\end{equation}
\label{ext:holtsmark-tagged-Wp}More generally, for fixed~$k\ge1$ and pairwise distinct finite Lebesgue points~$x_1,\ldots,x_k$,
\begin{equation}
 \law\big((Q_j)_{j=1}^k\mid x_j^\circ=x_j,\ 1\le j\le k\big)
 \underset{N\to\infty}{\rightharpoonup}
 \bigotimes_{j=1}^k\law(H_{\mathsf d,\rho(x_j)})\,.
\end{equation}
For~$0<p<\alpha$, we have the bound
\begin{equation}\label{ext:holtsmark-maximal-moments}
 \sup_{N\ge2}\E\big[|Q_1|^p\mid x_1^\circ=x\big]\le C_{\mathsf d,p}(\mathcal M\rho(x))^{p/\alpha}\,,
\end{equation}
where~$\mathcal M$ is the centered ball maximal function.

Without conditioning, we have, weakly in probability,
\begin{equation}
 \frac1N\sum_{i=1}^N\delta_{(x_i^\circ,Q_i)}
 \underset{N\to\infty}{\longrightarrow}\rho(x)\dd x\,\law(H_{\mathsf d,\rho(x)})\,.
\end{equation}
More precisely, for every bounded measurable~$\Phi\colon\R^{\mathsf d}\times\R^{\mathsf d}\to\R$ with~$\Phi(x,\cdot)$ continuous for each~$x$,
\begin{equation}\label{eq:force-bounded-test}
 \frac1N\sum_{i=1}^N\Phi(x_i^\circ,Q_i)
 \xrightarrow[N\to\infty]{L^2}
 \int_{\R^{\mathsf d}}\E[\Phi(x,H_{\mathsf d,\rho(x)})]\rho(x)\dd x\,.
\end{equation}
\label{ext:holtsmark-integrable-weak}Let~$\mu_N=N^{-1}\sum_{i=1}^N\delta_{Q_i}$. For each~$0<p<\alpha$,
\begin{equation}
 \int_{\R^{\mathsf d}}|q|^p\dd\mathcal H_\rho(q)<\infty
 \quad\Longleftrightarrow\quad \rho\in L^{1+p/\alpha}(\R^{\mathsf d})\,.
\end{equation}
\label{ext:holtsmark-density-integrability}If these conditions hold, then for every bounded measurable~$a\colon\R^{\mathsf d}\to\R$,
\begin{align}
 \frac1N\sum_{i=1}^N a(x_i^\circ)|Q_i|^p
 &\xrightarrow[N\to\infty]{L^1} \int_{\R^{\mathsf d}} a(x)\E[|H_{\mathsf d,\rho(x)}|^p]\rho(x)\dd x\,,
 \label{ext:holtsmark-weighted-moments}\\
 \lim_{N\to\infty}\E\big[W_p(\mu_N,\mathcal H_\rho)^p\big]&=0
 \qquad(1\le p<\alpha)\,.\label{ext:holtsmark-empirical-Wp}
\end{align}
If~$\rho\notin L^{1+p/\alpha}(\R^{\mathsf d})$, then for every~$L>0$,
\begin{equation}
 \lim_{N\to\infty}\Pp\left(\int|q|^p\dd\mu_N(q)>L\right)=1\,,
 \qquad
 \lim_{N\to\infty}\E\left[\int|q|^p\dd\mu_N(q)\right]=\infty\,,
\end{equation}
and for~$1\le p<\alpha$,
\begin{equation}
 \Pp\big(W_p(\mu_N,\mathcal H_\rho)=\infty\big)=1\qquad\text{for every }N\ge2\,.
\end{equation}
\label{ext:holtsmark-infinite-mixture-moment}

In particular, $\rho\in L^2(\R^{\mathsf d})$ suffices for~\eqref{ext:holtsmark-weighted-moments} and~\eqref{ext:holtsmark-empirical-Wp} throughout their respective ranges. The moments of the limiting fields are given by
\begin{equation}\label{ext:holtsmark-all-moment-coefficients}
 \E|H_{\mathsf d,\lambda}|^p=
 \begin{cases}
 \dfrac{2^p\Gamma((\mathsf d+p)/2)\Gamma(1-p/\alpha)}
 {\Gamma(\mathsf d/2)\Gamma(1-p/2)}(\kappa_{\mathsf d}\lambda)^{p/\alpha},
       &\mathsf d\ge3,\quad 0<p<\alpha,\\[2pt]
 (\pi\lambda)^{p/2}\Gamma(1+p/2),&\mathsf d=2,\quad p>0 .
 \end{cases}
\end{equation}
\end{theorem}

\begin{proof}
We first obtain a bound uniform in $N$ at one prescribed position. To identify the
joint limit at several positions, we shall replace the number of sources by a
Poisson random variable. The contributions of disjoint neighborhoods of the
prescribed positions are then independent.

\emph{Integrability at one position.}
We fix a finite Lebesgue point~$x$ of~$\rho$, and let~$X$ have density~$\rho$. By differentiation at~$x$ and the finiteness of the mass,
\begin{equation}
 0<A\coloneqq\mathcal M\rho(x)=\sup_{r>0}\frac1{|B_r|}\int_{B_r(x)}\rho(y)\dd y<\infty\,.
\end{equation}
Using this bound on successive annuli inside and outside~$B_r(x)$, we obtain
\begin{subequations}\label{eq:force-annuli}
\begin{align}
 \int_{B_r(x)}|\K(x-y)|\rho(y)\dd y
 &\le C_{\mathsf d} A\sum_{j\ge0}(2^{-j}r)^{1-\mathsf d}(2^{-j}r)^{\mathsf d}
 \le C_{\mathsf d}Ar\,,\\
 \int_{B_r(x)^c}|\K(x-y)|^2\rho(y)\dd y
 &\le C_{\mathsf d}A\sum_{j\ge0}(2^jr)^{2-\mathsf d}
 \le C_{\mathsf d}Ar^{2-\mathsf d}\qquad(\mathsf d\ge3)\,.
\end{align}
\end{subequations}
In particular, taking~$r=A^{-1/\mathsf d}$ and bounding~$|\K|$ by~$r^{1-\mathsf d}$ outside the ball gives, also in the plane,
\begin{equation}
 |E(x)|\le\E[|\K(x-X)|]\le C_{\mathsf d}Ar+r^{1-\mathsf d}
 \le C_{\mathsf d}A^{1/\alpha}\,.
\end{equation}
For~$Y=\K(x-X)-E(x)$ and~$t>2|E(x)|$, it follows that
\begin{equation}
 \Pp(|Y|>t)\le\Pp(|\K(x-X)|>t/2)
 \le A|B_{(2/t)^{1/(\mathsf d-1)}}|\le C_{\mathsf d}At^{-\alpha}\,.
\end{equation}
For~$0<t\le2|E(x)|$, we have~$t^\alpha\le 2^\alpha |E(x)|^\alpha\le C_{\mathsf d}A$. Increasing the constant, we thus obtain
\begin{equation}\label{eq:force-one-source}
 \Pp(|Y|>t)\le C_{\mathsf d}\min\{1,At^{-\alpha}\}
 \qquad(t>0)\,.
\end{equation}
With~$Y_j=\K(x-x_j^\circ)-E(x)$ for~$j\ne i$, we have conditionally on~$x_i^\circ=x$,
\begin{equation}
 Q_i=\frac1{b_N}\left(\sum_{j\ne i}\K(x-x_j^\circ)-NE(x)\right)
 =\frac1{b_N}\sum_{j\ne i}Y_j-\frac{E(x)}{b_N}\,.
\end{equation}
The last term is due to division by~$N$ in the definition of~$F_i$, although there are only~$N-1$ sources.

To make the dependence on~$A$ explicit, observe that
\begin{equation}
 \Pp\big(A^{-1/\alpha}|Y|>t\big)
 \le C_{\mathsf d}\min\{1,A(A^{1/\alpha}t)^{-\alpha}\}
 =C_{\mathsf d}\min\{1,t^{-\alpha}\}\,,\qquad A^{-1/\alpha}|E(x)|\le C_{\mathsf d}\,.
\end{equation}
Thus, we may divide~$Q_i$, $Y$, $Y_j$, and~$E(x)$ by~$A^{1/\alpha}$, keeping the same notation until we restore this factor. For~$u\ge2$, we discard the summands with~$|Y_j|>ub_N$. The probability of discarding at least one summand is at most
\begin{equation}
 \sum_{j\ne i}\Pp(|Y_j|>ub_N)\le CNb_N^{-\alpha}u^{-\alpha}\,.
\end{equation}
Since~$\E[Y]=0$, the mean of the truncated sum satisfies
\begin{align}
 \frac{N-1}{b_N}\left|\E[Y\1_{|Y|\le ub_N}]\right|
 &\le\frac{N}{b_N}\left(ub_N\Pp(|Y|>ub_N)+\int_{ub_N}^\infty\Pp(|Y|>t)\dd t\right)\notag\\
 &\le CNb_N^{-\alpha}u^{1-\alpha}\,.
\end{align}
Since~$Nb_N^{-\alpha}$ is bounded, the last bound together with~$|E(x)|/b_N$ is at most~$u/2$ for all sufficiently large~$u$, uniformly in~$N$. By independence, the variance of the remaining sum after division by~$b_N$ is bounded by
\begin{align}
 \frac{N}{b_N^2}\E[|Y|^2\1_{|Y|\le ub_N}]
 &\le\frac{2N}{b_N^2}\int_0^{ub_N}t\,\Pp(|Y|>t)\dd t\notag\\
 &\le C\begin{cases}
 u^{2-\alpha},&\mathsf d\ge3\,,\\
 (1+\log(ub_N))/\log N,&\mathsf d=2\,.
 \end{cases}
\end{align}
In the plane, $\log b_N=(\log N+\log\log N)/2$, so the last quotient is bounded by~$C\log(eu)$. By Chebyshev's inequality, for all sufficiently large~$u$,
\begin{align}
 \Pp(|Q_i|>u\mid x_i^\circ=x)
 &\le N\Pp(|Y|>ub_N)+\frac{4N}{u^2b_N^2}\E[|Y|^2\1_{|Y|\le ub_N}]\notag\\
 &\le C_{\mathsf d}\begin{cases}
 u^{-\alpha},&\mathsf d\ge3\,,\\
 u^{-2}\log(eu),&\mathsf d=2\,.
 \end{cases}
\end{align}
Restoring the factor~$A^{1/\alpha}$ and increasing the constant to cover bounded~$u$, we obtain
\begin{equation}\label{ext:holtsmark-maximal-uniform-tail}
 \Pp(|Q_i|>A^{1/\alpha}u\mid x_i^\circ=x)\le
 C(\mathsf d)u^{-\alpha}
 \begin{cases}1,&\mathsf d\ge3,\\ \log(eu),&\mathsf d=2,\end{cases}
 \qquad u\ge1 .
\end{equation}
Integrating this estimate, we obtain, for~$0<p<\alpha$,
\begin{equation}
 \sup_{N\ge2}\E_x[|Q_i|^p]
 \le A^{p/\alpha}\left(1+C_{\mathsf d}p\int_1^\infty u^{p-1-\alpha}\log(eu)\dd u\right)
 \le C_{\mathsf d,p} A^{p/\alpha}\,.
\end{equation}
This proves~\eqref{ext:holtsmark-maximal-moments}. If~$\rho$ is bounded, the argument applies at every~$x$ with~$A\le\|\rho\|_\infty$.

\emph{Independence at distinct positions.}
Even for two distinct tagged particles, the forces depend on the same sources. We first explain how to reduce the joint convergence to a computation at a single tagged particle.

We prescribe~$k$ pairwise distinct finite Lebesgue points~$x_1,\ldots,x_k$ and put~$n=N-k$. We take an independent Poisson random variable~$P$ of mean~$n$. On the same sequence of independent positions~$X_j$ with density~$\rho$, replace the first~$n$ sources by the first~$P$ sources. At a prescribed position~$x$, we subtract~$nE(x)$ from both sums. Since the first~$\min(n,P)$ terms agree, the cost of this replacement is at most
\begin{equation}
 \frac1{b_N}\E\left|\sum_{j=1}^P\K(x-X_j)-\sum_{j=1}^n\K(x-X_j)\right|
 \le\frac{\E|P-n|}{b_N}\E|\K(x-X)|
 \le\frac{\sqrt n}{b_N}\E|\K(x-X)|\,.
\end{equation}
At~$x=x_i$, the difference between~$Q_i$ and the compensated sum with~$n$ sources is
\begin{equation}
 \frac1{b_N}\left(\sum_{\substack{1\le j\le k\\j\ne i}}\K(x_i-x_j)-kE(x_i)\right)=O_{x_1,\ldots,x_k}(1/b_N)\,.
\end{equation}
Both errors tend to zero, since even in the plane~$\sqrt N/b_N\to0$.

Let~$\Pi_n=\sum_{j=1}^P\delta_{X_j}$ and choose~$r>0$ such that the balls~$B_r(x_i)$ are pairwise disjoint. For each~$i\le k$, set
\begin{equation}
 Z_i(D)=\frac1{b_N}\int_D\K(x_i-y)\big(\dd\Pi_n(y)-n\rho(y)\dd y\big)\,,\qquad
 Z_i=Z_i(B_r(x_i))\,.
\end{equation}
The variance formula for a Poisson integral gives
\begin{equation}
 \E\big[|Z_i(B_r(x_i)^c)|^2\big]
 =\frac{n}{b_N^2}\int_{B_r(x_i)^c}|\K(x_i-y)|^2\rho(y)\dd y
 \le\frac{n}{b_N^2}r^{2-2\mathsf d}\longrightarrow0\,.
\end{equation}
Collecting the three errors, we obtain
\begin{align}
 \E|Q_i-Z_i|
 &\le\frac{\sqrt n}{b_N}\E|\K(x_i-X)|
 +\frac1{b_N}\left|\sum_{\substack{j\le k\\j\ne i}}\K(x_i-x_j)-kE(x_i)\right|
 +\frac{\sqrt n}{b_N}r^{1-\mathsf d}\longrightarrow0\,.
\end{align}
The~$Z_i$ are independent since they depend on the restrictions of~$\Pi_n$ to disjoint balls. To identify each marginal, we first compute the limit of the full compensated integral at a single prescribed position~$x$ with~$N-1$ sources on average. We shall then return to the~$Z_i$.

In the next two computations, we take~$n=N-1$ and put
\begin{equation}
 \widehat Z^x=\frac1{b_N}\int_{\R^{\mathsf d}}\K(x-y)\big(\dd\Pi_n(y)-n\rho(y)\dd y\big)\,.
\end{equation}

\emph{The limiting field in dimensions $\mathsf d\ge3$.}
We set~$\epsilon=N^{-1/\mathsf d}$ and~$\lambda=\rho(x)$. Under the change of variables~$z=(x-y)/\epsilon$, we have~$\K(x-y)/b_N=\K(z)$ and
\begin{equation}
 n\rho(y)\dd y=(1-1/N)\rho(x-\epsilon z)\dd z\eqqcolon g_N(z)\dd z\,.
\end{equation}
We denote by~$\Pi_h$ a Poisson measure with intensity~$h(z)\dd z$ and write
\begin{equation}
 I_h(D)=\int_D\K(z)\big(\dd\Pi_h(z)-h(z)\dd z\big)\,,\qquad I_h=I_h(\R^{\mathsf d})\,.
\end{equation}
The change of variables above gives~$\law(\widehat Z^x)=\law(I_{g_N})$.
For~$h=g_N,\lambda$, the integral is defined in~$L^1$ on~$B_1$ and in~$L^2$ on~$B_1^c$. We couple the two measures by taking three independent Poisson measures of intensities~$\min(g_N,\lambda)$, $(g_N-\lambda)_+$, and~$(\lambda-g_N)_+$, respectively, and adding the first measure to each of the other two. The first integral cancels, so for each~$D$,
\begin{equation}
 I_{g_N}(D)-I_\lambda(D)=I_{(g_N-\lambda)_+}(D)-I_{(\lambda-g_N)_+}(D)\,.
\end{equation}
On~$B_R$, we estimate the sum and its compensator separately. On~$B_R^c$, we use independence of the two excesses. Thus,
\begin{align}
 \E|I_{g_N}(B_R)-I_\lambda(B_R)|&\le2\int_{B_R}|\K|\,|g_N-\lambda|\,,\\
 \E|I_{g_N}(B_R^c)-I_\lambda(B_R^c)|^2&=\int_{B_R^c}|\K|^2|g_N-\lambda|\,.
\end{align}
Combining these estimates, we obtain
\begin{equation}\label{ext:holtsmark-local-coupling-error}
 \E|I_{g_N}-I_\lambda|
 \le 2\int_{B_R}|\K|\,|g_N-\lambda|
 +\left(\int_{B_R^c}|\K|^2|g_N-\lambda|\right)^{1/2}\,.
\end{equation}
For~$r>0$, we have
\begin{equation}
 \int_{B_r}g_N(z)\dd z
 =(N-1)\int_{B_{\epsilon r}(x)}\rho(y)\dd y\le A|B_r|\,,\qquad \lambda\le A\,.
\end{equation}
Applying the second estimate in~\eqref{eq:force-annuli} at the origin to~$g_N$ and to the constant~$\lambda$, we find
\begin{equation}
 \int_{B_R^c}|\K|^2|g_N-\lambda|
 \le\int_{B_R^c}|\K|^2(g_N+\lambda)\le C_{\mathsf d}A R^{2-\mathsf d}\,.
\end{equation}

For the first term, we need to use the Lebesgue point property in the presence of the singular weight~$|\K|$. We set~$D_x(t)=\int_{B_t}|\rho(x-z)-\lambda|\dd z=o(t^{\mathsf d})$. Undoing the change of scale, we obtain
\begin{equation}
 \int_{B_R}|\K(z)|\,|g_N(z)-\lambda|\dd z
 \le \frac{|\mathbb S^{\mathsf d-1}|\lambda R}{N}
 +\frac1\epsilon\int_0^{\epsilon R}r^{1-\mathsf d}\dd D_x(r)\,.
\end{equation}
Integrating by parts and using that~$r^{1-\mathsf d}D_x(r)\to0$ as~$r\downarrow0$, we find
\begin{align}
 \int_0^t r^{1-\mathsf d}\dd D_x(r)
 &=t^{1-\mathsf d}D_x(t)+(\mathsf d-1)\int_0^t\frac{D_x(r)}{r^{\mathsf d}}\dd r\notag\\
 &\le\mathsf d t\sup_{0<r\le t}\frac{D_x(r)}{r^{\mathsf d}}=o(t)\,.
\end{align}
With~$t=\epsilon R$, the factor~$1/\epsilon$ thus leaves an error of size~$R\,o(1)$ for fixed~$R$. In particular,
\begin{equation}
 \limsup_{N\to\infty}\E|I_{g_N}-I_\lambda|
 \le C\sqrt A R^{(2-\mathsf d)/2}\underset{R\to\infty}{\longrightarrow}0\,.
\end{equation}

It remains to identify the law of the homogeneous compensated field. By the Poisson formula, its characteristic exponent is
\begin{align}
 \lambda\int_{\R^{\mathsf d}}\big(e^{i\xi\cdot\K(z)}-1-i\xi\cdot\K(z)\big)\dd z
 &=-\lambda\int_{\mathbb S^{\mathsf d-1}}\int_0^\infty
 \big(1-\cos(r^{1-\mathsf d}\xi\cdot\omega)\big)r^{\mathsf d-1}\dd r\dd\omega\notag\\
 &=-\frac{\lambda|\xi|^\alpha}{\mathsf d-1}I(\alpha)
 \int_{\mathbb S^{\mathsf d-1}}|\omega_1|^\alpha\dd\omega\,.
\end{align}
Indeed, the integrand on the left is bounded by~$C_\xi|\K|$ near the origin and by~$C_\xi|\K|^2$ at infinity, so the imaginary part integrates to zero by oddness. For the second equality, we have set~$t=r^{1-\mathsf d}|\xi\cdot\omega|$ and used the rotational invariance of surface measure. Here, for~$0<p<2$,
\begin{equation}\label{ext:holtsmark-cosine-integral}
 I(p)=\int_0^\infty(1-\cos t)t^{-1-p}\dd t
 =\frac1{\Gamma(1+p)}\int_0^\infty\frac{u^{p-1}}{1+u^2}\dd u
 =\frac\pi{2\Gamma(1+p)\sin(\pi p/2)}.
\end{equation}
In the second expression for~$I(p)$, we used the Laplace integral for~$t^{-1-p}$, Tonelli's theorem and~$\int_0^\infty e^{-ut}(1-\cos t)\dd t=1/(u(1+u^2))$. Denoting normalized surface measure by~$\dd\bar\sigma$, we have by the beta integral
\begin{equation}
 \int_{\mathbb S^{\mathsf d-1}}|\omega_1|^p\dd\bar\sigma(\omega)
 =\frac{\Gamma(\mathsf d/2)\Gamma((p+1)/2)}
 {\sqrt\pi\,\Gamma((\mathsf d+p)/2)}\,.
\end{equation}
In particular, using~$|\mathbb S^{\mathsf d-1}|=2\pi^{\mathsf d/2}/\Gamma(\mathsf d/2)$, the coefficient of~$-\lambda|\xi|^\alpha$ in the exponent is
\begin{equation}
 \frac{|\mathbb S^{\mathsf d-1}|}{\mathsf d-1}I(\alpha)\int|\omega_1|^\alpha\dd\bar\sigma(\omega)
 =\frac{\pi^{(\mathsf d+1)/2}\Gamma((\alpha+1)/2)}
 {(\mathsf d-1)\Gamma((\mathsf d+\alpha)/2)\Gamma(1+\alpha)\sin(\pi\alpha/2)}
 =\kappa_{\mathsf d}\,.
\end{equation}
This identifies~$\law(I_\lambda)=\law(H_{\mathsf d,\lambda})$. In dimension three, $\alpha=3/2$ and
\begin{equation}\label{eq:holtsmark-kappa-three}
 \kappa_3=\frac{\pi^2\Gamma(5/4)}{2\Gamma(9/4)\Gamma(5/2)\sin(3\pi/4)}
 =\frac{\pi^2}{2\cdot\frac54\cdot\frac{3\sqrt\pi}4\cdot\frac1{\sqrt2}}
 =\frac4{15}(2\pi)^{3/2}\,,
\end{equation}
as in~\eqref{eq:unit-Holtsmark}.

To compute the moments, observe first that~\eqref{ext:holtsmark-cosine-integral} allows us to recover the absolute moment of any projection of the field from its characteristic function. We recover the moment of its length by averaging over the direction of projection. Indeed, for~$0<p<\alpha$, we obtain by Tonelli's theorem
\begin{align}
 \int_0^\infty\frac{1-e^{-\kappa_{\mathsf d}\lambda t^\alpha}}{t^{1+p}}\dd t
 &=\E\left[\int_{\mathbb S^{\mathsf d-1}}\int_0^\infty
 \frac{1-\cos(t\omega\cdot H_{\mathsf d,\lambda})}{t^{1+p}}\dd t\dd\bar\sigma(\omega)\right]\notag\\
 &=I(p)\,\E\left[\int_{\mathbb S^{\mathsf d-1}}|\omega\cdot H_{\mathsf d,\lambda}|^p\dd\bar\sigma(\omega)\right]\notag\\
 &=I(p)\,\E[|H_{\mathsf d,\lambda}|^p]\int_{\mathbb S^{\mathsf d-1}}|\omega_1|^p\dd\bar\sigma(\omega)\,.
\end{align}
In particular, finiteness of the moment follows from that of the integral on the left. For~$\lambda>0$, integration by parts and the change of variables~$s=\kappa_{\mathsf d}\lambda t^\alpha$ give
\begin{equation}
 \int_0^\infty\frac{1-e^{-\kappa_{\mathsf d}\lambda t^\alpha}}{t^{1+p}}\dd t
 =\frac{\alpha \kappa_{\mathsf d}\lambda}{p}\int_0^\infty t^{\alpha-p-1}e^{-\kappa_{\mathsf d}\lambda t^\alpha}\dd t
 =\frac{(\kappa_{\mathsf d}\lambda)^{p/\alpha}}p\Gamma(1-p/\alpha)\,.
\end{equation}
By the duplication and reflection formulas for the gamma function,
\begin{align}
 \frac1{pI(p)\int|\omega_1|^p\dd\bar\sigma(\omega)}
 &=\frac{2\Gamma(p)\sin(\pi p/2)}{\sqrt\pi\,\Gamma((p+1)/2)}
   \frac{\Gamma((\mathsf d+p)/2)}{\Gamma(\mathsf d/2)}\notag\\
 &=\frac{2^p\Gamma((\mathsf d+p)/2)}{\Gamma(1-p/2)\Gamma(\mathsf d/2)}\,.
\end{align}
This proves the first line of~\eqref{ext:holtsmark-all-moment-coefficients}. When~$\lambda=0$, the field vanishes almost surely.

\emph{The planar limit.}
We return to the compensated Poisson sum at a single prescribed position~$x$. In dimension two, the second moment of the force from one source may be infinite. We first show that we can truncate this force at~$b_N=\sqrt{N\log N}$ at a vanishing cost. We shall then compute the contribution of its truncated second moment to the characteristic exponent.

We set~$U_R=\K(x-X)\1_{|\K(x-X)|\le R}$, where~$X$ has density~$\rho$. Since~$|\K(x-X)|=|x-X|^{-1}$ almost surely, replacing~$\K(x-X)$ by~$U_{b_N}$ in both the Poisson sum and its compensator costs in~$L^1$ at most
\begin{equation}
 \frac{2n}{b_N}\int_{B_{1/b_N}(x)}|\K(x-y)|\rho(y)\dd y
 \le C A\frac{n}{b_N^2}\le\frac{C A}{\log N}\,.
\end{equation}
We next compute~$\E[U_R^{\otimes2}]$ as~$R\to\infty$. We fix~$r_0>0$ and take~$R>1/r_0$. The contribution of~$|x-X|>r_0$ is bounded by~$r_0^{-2}$. On the remaining annulus, we add and subtract~$\lambda=\rho(x)$ in the density. The contribution of the constant is
\begin{equation}
 \lambda\int_{1/R\le |z|\le r_0}\frac{z^{\otimes2}}{|z|^4}\dd z
 =\lambda\int_{1/R}^{r_0}\frac{\dd r}r\int_{\mathbb S^1}\omega^{\otimes2}\dd\omega
 =\pi\lambda\log(Rr_0)I_2\,.
\end{equation}
With~$D_x$ as above, the error has norm at most
\begin{equation}
 \int_{1/R}^{r_0}r^{-2}\dd D_x(r)
 \le\frac{D_x(r_0)}{r_0^2}+2\int_{1/R}^{r_0}\frac{D_x(r)}{r^2}\frac{\dd r}r
 =o(\log R)\,.
\end{equation}
Indeed, given~$\delta>0$ choose~$0<r_\delta<r_0$ so that~$D_x(r)\le\delta r^2$ for~$r\le r_\delta$. For~$R>1/r_\delta$,
\begin{equation}
 \frac1{\log R}\int_{1/R}^{r_0}\frac{D_x(r)}{r^2}\frac{\dd r}r
 \le \delta\frac{\log(Rr_\delta)}{\log R}
 +\frac1{\log R}\int_{r_\delta}^{r_0}\frac{D_x(r)}{r^3}\dd r
 \underset{R\to\infty}{\longrightarrow}\delta\,.
\end{equation}
We conclude by the arbitrariness of~$\delta$.

Notice that the logarithm we have obtained is that of the truncation level. Substituting~$R=b_N$, we find
\begin{equation}
 \frac{n}{b_N^2}\E[U_{b_N}^{\otimes2}]
 =\frac nN\left(\pi\lambda\,\frac{\log N+\log\log N}{2\log N}I_2+o(1)\right)
 \longrightarrow\frac{\pi\lambda}{2}I_2\,.
\end{equation}
This is the covariance of the truncated compensated Poisson sum after normalization. Indeed, the compensation cancels the linear term in the exponent, leaving the \emph{second moment} of the individual summand in the quadratic term. By Taylor's formula,
\begin{align}
 n\E\left[e^{i\xi\cdot U_{b_N}/b_N}-1-\frac{i\xi\cdot U_{b_N}}{b_N}\right]
 &=-\frac{n}{2b_N^2}\E[(\xi\cdot U_{b_N})^2]
 +O_\xi\left(\frac{n}{b_N^3}\E[|U_{b_N}|^3]\right)\notag\\
 &\longrightarrow-\frac{\pi\lambda}{4}|\xi|^2\,,
\end{align}
where we used
\begin{equation}
 \E[|U_R|^3]\le 3\int_0^R t^2\Pp(|\K(x-X)|>t)\dd t\le C A R\,.
\end{equation}
Thus, the remainder is~$O_{x,\xi}(1/\log N)$. Returning to the untruncated integral, we obtain
\begin{align}
 &\left|\E[e^{i\xi\cdot\widehat Z^x}]
 -\exp\left(n\E\left[e^{i\xi\cdot U_{b_N}/b_N}-1-\frac{i\xi\cdot U_{b_N}}{b_N}\right]\right)\right|\notag\\
 &\qquad\le\frac{2n|\xi|}{b_N}\E\left[|\K(x-X)|\1_{|\K(x-X)|>b_N}\right]
 \le\frac{C A|\xi|}{\log N}\longrightarrow0\,.
\end{align}
Consequently,
\begin{equation}
 \lim_{N\to\infty}\E[e^{i\xi\cdot\widehat Z^x}]
 =e^{-\pi\lambda|\xi|^2/4}=\E[e^{i\xi\cdot H_{2,\lambda}}]\,.
\end{equation}
When~$\lambda=0$, this is the characteristic function of the point mass at zero. For~$\lambda>0$, the two coordinates are independent centered Gaussians of variance~$\pi\lambda/2$. Using polar coordinates and then setting~$s=r^2/(\pi\lambda)$, we obtain, for~$p>0$,
\begin{equation}
 \E[|H_{2,\lambda}|^p]
 =\frac2{\pi\lambda}\int_0^\infty r^{p+1}e^{-r^2/(\pi\lambda)}\dd r
 =(\pi\lambda)^{p/2}\int_0^\infty s^{p/2}e^{-s}\dd s
 =(\pi\lambda)^{p/2}\Gamma(1+p/2)\,.
\end{equation}

\emph{Conclusion at the prescribed positions.}
We return to the~$k$ tagged particles and~$n=N-k$. To pass from~$Z_j$ to~$\widehat Z^{x_j}$, we restore the exterior integral and add an independent Poisson measure~$\Pi'_{k-1}$ of intensity~$(k-1)\rho(y)\dd y$. With~$\Pi_{N-1}=\Pi_n+\Pi'_{k-1}$, we have
\begin{align}
 \widehat Z^{x_j}-Z_j
 &=Z_j(B_r(x_j)^c)
 +\frac1{b_N}\int\K(x_j-y)\big(\dd\Pi'_{k-1}(y)-(k-1)\rho(y)\dd y\big)\,,\\
 \E|\widehat Z^{x_j}-Z_j|
 &\le\frac{\sqrt n}{b_N}r^{1-\mathsf d}
 +\frac{2(k-1)}{b_N}\E|\K(x_j-X)|\longrightarrow0\,.
\end{align}
Only the integrals~$Z_j$ over disjoint balls are used for the factorization. Indeed, by their independence and then by telescoping the difference of the two products,
\begin{align}
 &\left|\E\left[e^{i\sum_{j=1}^k\xi_j\cdot Q_j}\right]
      -\prod_{j=1}^k\E\left[e^{i\xi_j\cdot\widehat Z^{x_j}}\right]\right|\notag\\
 &\quad\le\left|\E\left[e^{i\sum_{j=1}^k\xi_j\cdot Q_j}-e^{i\sum_{j=1}^k\xi_j\cdot Z_j}\right]\right|
   +\left|\prod_{j=1}^k\E[e^{i\xi_j\cdot Z_j}]
       -\prod_{j=1}^k\E[e^{i\xi_j\cdot\widehat Z^{x_j}}]\right|\notag\\
 &\quad\le\sum_{j=1}^k|\xi_j|\left(\E|Q_j-Z_j|+\E|Z_j-\widehat Z^{x_j}|\right)\longrightarrow0\,.
\end{align}
For each~$j$, the computation at a single tagged particle gives
\begin{equation}
 \lim_{N\to\infty}\E[e^{i\xi_j\cdot\widehat Z^{x_j}}]
 =\E[e^{i\xi_j\cdot H_{\mathsf d,\rho(x_j)}}]\,.
\end{equation}
L\'evy's continuity theorem therefore yields
\begin{equation}\label{eq:force-tags-joint}
 \law\big((Q_j)_{j=1}^k\mid x_j^\circ=x_j,\ 1\le j\le k\big)
 \underset{N\to\infty}{\rightharpoonup}
 \bigotimes_{j=1}^k\law(H_{\mathsf d,\rho(x_j)})\,.
\end{equation}

\emph{From prescribed positions to the empirical measure.}
For a test function~$\Phi$ as in the statement, put
\begin{equation}
 M_N(\Phi)=\frac1N\sum_{i=1}^N\Phi(x_i^\circ,Q_i)\,,\qquad
 \overline\Phi(x)=\E[\Phi(x,H_{\mathsf d,\rho(x)})]\,,\qquad
 m(\Phi)=\int\overline\Phi(x)\rho(x)\dd x\,.
\end{equation}
We condition on the positions before using the convergence in law. In this way, we only need continuity of~$\Phi$ in the second variable. For almost every~$x$ and almost every pair~$(x,y)$, respectively, \eqref{eq:force-tags-joint} with~$k=1,2$ gives
\begin{align}
 \E[\Phi(x,Q_1)\mid x_1^\circ=x]&\longrightarrow\overline\Phi(x)\,,\\
 \E[\Phi(x,Q_1)\Phi(y,Q_2)\mid x_1^\circ=x,x_2^\circ=y]
 &\longrightarrow \overline\Phi(x)\overline\Phi(y)\,.
\end{align}
Here, we used that~$x\ne y$ off a set of measure zero. Integrating the first line against~$\rho(x)\dd x$, we obtain~$\E[M_N(\Phi)]\to m(\Phi)$. By exchangeability and dominated convergence in the second line,
\begin{align}
 \E[M_N(\Phi)^2]
 &=\frac1N\E[\Phi(x_1^\circ,Q_1)^2]
   +\frac{N-1}{N}\E[\Phi(x_1^\circ,Q_1)\Phi(x_2^\circ,Q_2)]\notag\\
 &\longrightarrow\iint\overline\Phi(x)\overline\Phi(y)\rho(x)\rho(y)\dd x\dd y=m(\Phi)^2\,.
\end{align}
Consequently,
\begin{equation}
 \E\big[|M_N(\Phi)-m(\Phi)|^2\big]
 =\E[M_N(\Phi)^2]-2m(\Phi)\E[M_N(\Phi)]+m(\Phi)^2\longrightarrow0\,.
\end{equation}
This proves~\eqref{eq:force-bounded-test} and in particular weak convergence in probability, in the sense of Section~\ref{ssec:fluctuations}.

\emph{The bounded Lipschitz distance.}
In the proof of Corollary~\ref{cor:positive-time-holtsmark}, we shall take the supremum over test functions before estimating the probability of a deviation. For probability measures on a Euclidean space, put
\begin{equation}
 d_{\mathrm{BL}}(\mu,\nu)
 =\sup_{\|\varphi\|_\infty,\Lip(\varphi)\le1}\left|\int\varphi\dd(\mu-\nu)\right|.
\end{equation}
We show how to pass from a fixed test function to this supremum. Suppose that~$\gamma_N$ are random probability measures, $\gamma$ is deterministic and
\begin{equation}
 \E\left|\int\varphi\dd(\gamma_N-\gamma)\right|\longrightarrow0
 \qquad\text{for every bounded continuous }\varphi\,.
\end{equation}
We fix~$\delta>0$ and choose~$R$ so that~$\gamma(B_R^c)<\delta$. With~$K=\overline B_{R+1}$ and~$\chi(z)=\min\{1,(|z|-R)_+\}$, we have
\begin{equation}
 \limsup_{N\to\infty}\E[\gamma_N(K^c)]
 \le\lim_{N\to\infty}\E\int\chi\dd\gamma_N
 =\int\chi\dd\gamma\le\gamma(B_R^c)<\delta\,.
\end{equation}
By the Arzel\`a--Ascoli theorem, we can choose finitely many functions~$\varphi_1,\ldots,\varphi_J$ in the above class whose restrictions form a~$\delta$-net in the uniform norm on~$K$. Approximating on~$K$ and bounding the difference by two on~$K^c$, we obtain
\begin{subequations}\label{eq:force-bl-net}
\begin{align}
 d_{\mathrm{BL}}(\gamma_N,\gamma)
 &\le\max_{1\le j\le J}\left|\int\varphi_j\dd(\gamma_N-\gamma)\right|
    +2\delta+2(\gamma_N+\gamma)(K^c)\,,\\
 \limsup_{N\to\infty}\E[d_{\mathrm{BL}}(\gamma_N,\gamma)]
 &\le\limsup_{N\to\infty}\sum_{j=1}^J\E\left|\int\varphi_j\dd(\gamma_N-\gamma)\right|
      +6\delta=6\delta\,.
\end{align}
\end{subequations}
Taking the union of nets of mesh~$1/m$ on~$\overline B_m$ for~$m\ge1$, we obtain a countable family with the same supremum, which proves measurability. Letting~$\delta\downarrow0$, we obtain the desired convergence. This argument also applies to deterministic weakly convergent sequences.

By Cauchy--Schwarz, we obtain from~\eqref{eq:force-bounded-test} the hypothesis for the joint empirical measure. Thus,
\begin{equation}\label{eq:force-joint-bl}
 \lim_{N\to\infty}\E\left[d_{\mathrm{BL}}\left(\frac1N\sum_{i=1}^N\delta_{(x_i^\circ,Q_i)},
 \rho(x)\dd x\,\law(H_{\mathsf d,\rho(x)})\right)\right]=0\,.
\end{equation}
Taking test functions independent of~$x$, we obtain the same conclusion for~$\mu_N$ and~$\mathcal H_\rho$.

\emph{Convergence of moments.}
We fix~$0<p<\alpha$ and set~$s=p/\alpha$. By~\eqref{ext:holtsmark-all-moment-coefficients}, including at points where~$\rho$ vanishes,
\begin{align}
 \int |q|^p\dd\mathcal H_\rho(q)
 &=\int \E[|H_{\mathsf d,\rho(x)}|^p]\rho(x)\dd x
 =\E[|H_{\mathsf d,1}|^p]\int\rho(x)^{1+s}\dd x\,.
\end{align}
The coefficient belongs to~$(0,\infty)$. This proves the asserted equivalence. In particular, since~$\int\rho=1$, H\"older's inequality gives~$\int\rho^{1+s}\le(\int\rho^2)^s$.

Suppose first that $\rho\in L^{1+s}$. To pass from~\eqref{eq:force-bounded-test} to the moment of order $p$, we need to control the contribution of large $|Q_i|$ uniformly in $N$. By~\eqref{ext:holtsmark-maximal-moments}, the conditional moment of order $p$ is bounded by $C_{\mathsf d,p}(\mathcal M\rho(x))^s$. We first check that this bound is integrable against $\rho(x)\dd x$.
\begin{equation}\label{ext:holtsmark-global-maximal-moment}
 \int\rho(\mathcal M\rho)^s\le\|\rho\|_{1+s}\|\mathcal M\rho\|_{1+s}^s
 \le C_{\mathsf d,s}\int\rho^{1+s}.
\end{equation}
Indeed, since~$\mathcal M(\rho\1_{\rho\le t/2})\le t/2$, the weak~$(1,1)$ maximal inequality gives
\begin{equation}
 |\{\mathcal M\rho>t\}|\le|\{\mathcal M(\rho\1_{\rho>t/2})>t/2\}|
 \le\frac{C_{\mathsf d}}t\int_{\{\rho>t/2\}}\rho(x)\dd x\,.
\end{equation}
Thus, by Tonelli's theorem,
\begin{align}
 \int(\mathcal M\rho)^{1+s}
 &=(1+s)\int_0^\infty t^s|\{\mathcal M\rho>t\}|\dd t\notag\\
 &\le C_{\mathsf d}(1+s)\int\rho(x)\int_0^{2\rho(x)} t^{s-1}\dd t\dd x
 =\frac{C_{\mathsf d}(1+s)2^s}{s}\int\rho^{1+s}\,,
\end{align}
which proves the second inequality in~\eqref{ext:holtsmark-global-maximal-moment}. The first is H\"older's inequality with exponents~$1+s$ and~$(1+s)/s$.

To see why the exponent in~\eqref{ext:holtsmark-global-maximal-moment} suffices, we choose~$p<r<\alpha$. At each finite Lebesgue point~$x$, we have by~\eqref{ext:holtsmark-maximal-moments}, applied first with~$p$ and then with~$r$,
\begin{align}
 \sup_{N\ge2}\E\big[|Q_1|^p\1_{|Q_1|\ge R}\mid x_1^\circ=x\big]
 &\le C_{\mathsf d,p,r}\min\big\{(\mathcal M\rho(x))^{p/\alpha},
 R^{p-r}(\mathcal M\rho(x))^{r/\alpha}\big\}\notag\\
 &\underset{R\to\infty}{\longrightarrow}0\,.
\end{align}
We use the second bound for convergence at~$x$ and the first for domination in~$x$. In particular, we never have to integrate the conditional moment of order~$r$. By exchangeability and dominated convergence,
\begin{align}
 \sup_{N\ge2}\E\left[\int_{|q|\ge R}|q|^p\dd\mu_N(q)\right]
 &\le\int\sup_{N\ge2}\E\big[|Q_1|^p\1_{|Q_1|\ge R}\mid x_1^\circ=x\big]\rho(x)\dd x
 \underset{R\to\infty}{\longrightarrow}0\,.
\end{align}

Let~$\Phi(x,q)=a(x)|q|^p$ and~$\Phi_R(x,q)=a(x)(|q|^p\wedge R^p)$. For fixed~$R$, \eqref{eq:force-bounded-test} applies to~$\Phi_R$. Adding and subtracting the two truncated averages, we obtain
\begin{align}
 \E|M_N(\Phi)-m(\Phi)|
 &\le\|M_N(\Phi_R)-m(\Phi_R)\|_{L^2}\notag\\
 &\quad+\|a\|_\infty\left(\E\int_{|q|\ge R}|q|^p\dd\mu_N(q)
             +\int_{|q|\ge R}|q|^p\dd\mathcal H_\rho(q)\right).
\end{align}
The first term tends to zero at fixed~$R$. Hence,
\begin{align}
 \limsup_{N\to\infty}\E|M_N(\Phi)-m(\Phi)|
 &\le\|a\|_\infty\left(\sup_{N\ge2}\E\int_{|q|\ge R}|q|^p\dd\mu_N(q)
             +\int_{|q|\ge R}|q|^p\dd\mathcal H_\rho(q)\right)\notag\\
 &\underset{R\to\infty}{\longrightarrow}0\,,
\end{align}
where we have used the uniform tail estimate for the first integral and the finiteness of the~$p$th moment of~$\mathcal H_\rho$ for the second. This proves~\eqref{ext:holtsmark-weighted-moments}.

\emph{Convergence in~$W_p$.}
For~$1\le p<\alpha$, we give the elementary coupling estimate that allows us to use the preceding bounds both at a prescribed position and for the empirical measure. Let~$\mu,\nu$ be probability measures on~$\R^{\mathsf d}$ with finite~$p$th moments. We fix~$R,\delta>0$, and partition~$B_R$ into finitely many Borel sets~$C_1,\ldots,C_J$ of diameter at most~$\delta$. In each~$C_j$, we couple a mass~$m_j=\min\{\mu(C_j),\nu(C_j)\}$ by setting
\begin{equation}
 \pi_j=m_j\frac{\mu|_{C_j}}{\mu(C_j)}\otimes\frac{\nu|_{C_j}}{\nu(C_j)}
 \quad\text{if }m_j>0\,,\qquad \pi_j=0\quad\text{if }m_j=0\,.
\end{equation}
We denote by~$\mu',\nu'$ the measures remaining after subtracting the first and second marginals of~$\sum_j\pi_j$, respectively. The unmatched masses \emph{inside} the ball satisfy
\begin{equation}
 \mu'(B_R)+\nu'(B_R)
 =\sum_{j=1}^J\big(\mu(C_j)+\nu(C_j)-2m_j\big)
 =\sum_{j=1}^J|\mu(C_j)-\nu(C_j)|\,.
\end{equation}
To account also for the mass outside the ball, we set
\begin{equation}
 m=\mu'(\R^{\mathsf d})=\nu'(\R^{\mathsf d})=1-\sum_{j=1}^Jm_j\,,
 \qquad \pi'=\begin{cases}
 m^{-1}\mu'\otimes\nu'&\text{if }m>0\,,\\
 0&\text{if }m=0\,.
 \end{cases}
\end{equation}
Then~$\sum_j\pi_j+\pi'$ is a coupling of~$\mu$ and~$\nu$. Using~$|q-q'|^p\le2^{p-1}(|q|^p+|q'|^p)$ only for~$\pi'$, we find
\begin{align}
 W_p(\mu,\nu)^p
 &\le\sum_{j=1}^J\delta^p m_j+\int|q-q'|^p\dd\pi'(q,q')\notag\\
 &\le\delta^p+2^{p-1}\int|q|^p\dd(\mu'+\nu')(q)\notag\\
 &\le\delta^p+2^{p-1}R^p\sum_{j=1}^J|\mu(C_j)-\nu(C_j)|
     +2^{p-1}\int_{B_R^c}|q|^p\dd(\mu+\nu)(q)\,.
\end{align}

We apply this estimate with~$\mu=\mu_N$ and~$\nu=\mathcal H_\rho$. We take~$R$ such that~$\nu(\partial B_R)=0$ and cut the ball by coordinate hyperplanes of zero~$\nu$-mass, which is possible since only countably many parallel hyperplanes have positive mass. In particular, $\nu(\partial C_j)=0$ for each~$j$. To apply~\eqref{eq:force-bounded-test} to the cell masses, we approximate the indicator from both sides. For~$h>0$, put
\begin{align}
 \varphi^-_h(q)&=\min\{1,h^{-1}\operatorname{dist}(q,C_j^c)\}\,,&
 \varphi^+_h(q)&=(1-h^{-1}\operatorname{dist}(q,C_j))_+\,.
\end{align}
Then~$\varphi^-_h\le\1_{C_j}\le\varphi^+_h$ and~$\varphi^+_h-\varphi^-_h$ tends to zero off~$\partial C_j$. Hence, for fixed~$h$,
\begin{align}
 \E|\mu_N(C_j)-\nu(C_j)|
 &\le \int(\varphi^+_h-\varphi^-_h)\dd\nu
 +\sum_{\pm}\left(\E\left|\int\varphi^\pm_h\dd(\mu_N-\nu)\right|^2\right)^{1/2}\,,\\
 \limsup_{N\to\infty}\E|\mu_N(C_j)-\nu(C_j)|
 &\le\int(\varphi^+_h-\varphi^-_h)\dd\nu
 \underset{h\downarrow0}{\longrightarrow}0\,.
\end{align}
Since the partition is finite, we conclude that
\begin{align}
 \limsup_{N\to\infty}\E[W_p(\mu_N,\nu)^p]
 &\le\delta^p+2^{p-1}\left(\sup_{N\ge2}\E\int_{B_R^c}|q|^p\dd\mu_N(q)
                   +\int_{B_R^c}|q|^p\dd\nu(q)\right)\notag\\
 &\underset{R\to\infty}{\longrightarrow}\delta^p\,.
\end{align}
Here,~$R$ tends to infinity through the admissible radii. Sending~$\delta\downarrow0$ proves~\eqref{ext:holtsmark-empirical-Wp}.

At a prescribed finite Lebesgue point~$x$, put~$\mu_{N,x}=\law(Q_1\mid x_1^\circ=x)$ and~$\nu_x=\law(H_{\mathsf d,\rho(x)})$. We have already shown~$\mu_{N,x}\rightharpoonup\nu_x$. By~\eqref{ext:holtsmark-maximal-moments} and~\eqref{ext:holtsmark-all-moment-coefficients}, for~$p<r<\alpha$,
\begin{equation}
 \sup_{N\ge2}\int_{B_R^c}|q|^p\dd(\mu_{N,x}+\nu_x)(q)
 \le C_{\mathsf d,r}R^{p-r}\big((\mathcal M\rho(x))^{r/\alpha}+\rho(x)^{r/\alpha}\big)\,.
\end{equation}
Using the coupling estimate with a partition into~$\nu_x$-continuity sets now, we obtain
\begin{equation}
 \limsup_{N\to\infty}W_p(\mu_{N,x},\nu_x)^p
 \le\delta^p+C_{x,p,r}R^{p-r}
 \underset{R\to\infty}{\longrightarrow}\delta^p\,.
\end{equation}
This proves the tagged assertion upon letting~$\delta\downarrow0$. In particular, it requires no global integrability hypothesis beyond~$\rho\in L^1$.

\emph{Divergence of the empirical moments.}
Finally, suppose that~$\int\rho^{1+s}=\infty$. Given~$L>0$, choose~$R$ such that
\begin{equation}
 m_R\coloneqq\int (|q|^p\wedge R^p)\dd\mathcal H_\rho(q)>2L\,.
\end{equation}
By~\eqref{eq:force-bounded-test} at this fixed~$R$,
\begin{align}
 \Pp\left(\int|q|^p\dd\mu_N(q)\le L\right)
 &\le L^{-2}\E\left[\left|\int (|q|^p\wedge R^p)\dd\mu_N(q)-m_R\right|^2\right]\longrightarrow0\,,\\
 \liminf_{N\to\infty}\E\int|q|^p\dd\mu_N(q)
 &\ge\lim_{N\to\infty}\E\int (|q|^p\wedge R^p)\dd\mu_N(q)=m_R>2L\,.
\end{align}
Since~$L$ is arbitrary, this proves both assertions. For~$p\ge1$, every coupling~$\pi$ of~$\mu_N$ and~$\mathcal H_\rho$ satisfies
\begin{equation}
 \infty=\int |q'|^p\dd\mathcal H_\rho(q')
 \le 2^{p-1}\left(\int |q|^p\dd\mu_N(q)+\int |q-q'|^p\dd\pi(q,q')\right).
\end{equation}
The first term on the right is finite almost surely for each~$N$, so every such coupling has infinite cost.
\end{proof}

\Needspace{13\baselineskip}
\begin{remark}[A local comparison with a Poisson process]\label{rem:force-local-poisson}
In dimensions~$\mathsf d\ge3$, the proof of Theorem~\ref{ext:holtsmark-integrable-density} compared the full force with a Poisson integral. If we restrict the comparison to a ball, we can use the small probability that a given source falls in the ball. We quantify the gain and the cost of omitting the exterior.

We fix a finite Lebesgue point~$x$ and put
\begin{equation}
 A=\mathcal M\rho(x)\,,\quad \lambda=\rho(x)\,,\quad \epsilon=N^{-1/\mathsf d}\,,\quad
 g_N(z)=(1-1/N)\rho(x-\epsilon z)\,.
\end{equation}
For~$z_j=(x-x_j^\circ)/\epsilon$, $j\ne i$, the centered contribution from a set~$D$ in the rescaled variables is
\begin{equation}
 S(D)=\sum_{j\ne i}\K(z_j)\1_{z_j\in D}-\int_D\K(z)g_N(z)\dd z\,,
 \qquad Q_i=S(\R^{\mathsf d})-\frac{E(x)}{b_N}
\end{equation}
under the conditioning~$x_i^\circ=x$. Independence and~\eqref{eq:force-annuli} give
\begin{equation}
 \E|S(B_R^c)|^2\le\int_{B_R^c}|\K|^2g_N
 =\E|I_{g_N}(B_R^c)|^2\le C A R^{2-\mathsf d}\,.
\end{equation}
The probability of a hit in~$B_R$ is
\begin{equation}
 q=\frac1N\int_{B_R}\rho(x-\epsilon z)\dd z\le\frac{CAR^{\mathsf d}}N\,.
\end{equation}
Let~$P$ be Poisson of mean~$q$. We set~$J=1$ if~$P\ge1$ and, on~$\{P=0\}$, choose~$J\in\{0,1\}$ so that~$\Pp(J=1,P=0)=q-1+e^{-q}$. This is possible since~$0\le q-1+e^{-q}\le e^{-q}$. We obtain
\begin{align}
 \Pp(J=1)&=1-e^{-q}+q-1+e^{-q}=q\,,\\
 \E|P-J|&=\E[P]-\Pp(P\ge1)+\Pp(J=1,P=0)
 =2(q-1+e^{-q})\le q^2\,.
\end{align}
When both counts are positive, we use the same first point. Conditional on the counts, each point has the law of a source conditioned to lie in the ball. Summing over the~$N-1$ independent comparisons, we bound the expected total absolute force of the unmatched points, for~$q>0$, by
\begin{equation}
 (N-1)q^2\,\frac1{Nq}\int_{B_R}|\K(z)|\rho(x-\epsilon z)\dd z
 \le CAqR\le\frac{CA^2R^{\mathsf d+1}}N\,.
\end{equation}
For~$q=0$, there are no points to compare. The compensators for~$S(B_R)$ and~$I_{g_N}(B_R)$ agree. Thus, the local comparison and the comparison of the full sums in the proof of Theorem~\ref{ext:holtsmark-integrable-density} give, respectively,
\begin{align}
 W_1\big(\law(S(\R^{\mathsf d})),\law(I_{g_N})\big)
 &\le \E|S(B_R)-I_{g_N}(B_R)|+\E|S(B_R^c)|+\E|I_{g_N}(B_R^c)|\notag\\
 &\le C A^2 R^{\mathsf d+1}/N+C\sqrt A R^{(2-\mathsf d)/2}\,,\\
 W_1\big(\law(S(\R^{\mathsf d})),\law(I_{g_N})\big)
 &\le \frac{\sqrt{N-1}}{b_N}\E|\K(x-X)|\le C A^{1/\alpha}\frac{\sqrt N}{b_N}\,.
\end{align}
Taking the better of these bounds and using~\eqref{ext:holtsmark-local-coupling-error} for the passage to~$I_\lambda$, we conclude that
\begin{align}
 &W_1\big(\law(Q_i\mid x_i^\circ=x),\law(I_\lambda)\big)\notag\\
 &\quad\le C\min\left\{\frac{A^{1/\alpha}\sqrt N}{b_N},\frac{A^2R^{\mathsf d+1}}N\right\}
 +\frac{|E(x)|}{b_N}+C\sqrt A R^{(2-\mathsf d)/2}
 +2\int_{B_R}|\K|\,|g_N-\lambda|\,.
 \label{ext:holtsmark-general-coupling}
\end{align}
For disjoint balls of radius~$\epsilon R$ about $k$ prescribed positions, we count a hit whenever the source belongs to their union. We denote by~$q_i$ the probability of the $i$th ball and set $A_i^*=\mathcal M\rho(x_i)$. By the same calculation, we bound the sum of the errors for the forces restricted to their respective balls by
\begin{equation}
 C\left(\sum_{i=1}^k q_i\right)\left(\sum_{i=1}^k A_i^* R\right)
 \le\frac{CR^{\mathsf d+1}}N\left(\sum_{i=1}^k A_i^*\right)^2\,.
\end{equation}
\end{remark}

\Needspace{10\baselineskip}
\begin{remark}[A fixed number of sources in the plane]\label{rem:force-fixed-sample-plane}
We can also obtain the planar limit directly, without changing the number of sources. We fix a finite Lebesgue point~$x$, let~$n=N-1$ and set
\begin{equation}
 K=\K(x-X)\,,\quad Y=K-E(x)\,,\quad U_R=K\1_{|K|\le R}\,,\quad
 V_R=Y\1_{|Y|\le R}\,,\quad\lambda=\rho(x)\,.
\end{equation}
The cutoffs on~$Y=K-E(x)$ and~$K$ can differ only if~$\big||K|-R\big|\le |E(x)|$. Hence, for~$R>2|E(x)|$,
\begin{align}
 \big|\E[V_R^{\otimes2}]-\E[U_R^{\otimes2}]\big|
 &\le 2|E(x)|\E|K|+|E(x)|^2+2R^2\Pp(|K|>R/2)=O_x(1)\,,\\
 \big|\E[V_R]\big|^2&\le(\E|Y|)^2=O_x(1)\,.
\end{align}
With~$V=V_{b_N}-\E[V_{b_N}]$, the cost of truncating the sum of~$n$ centered variables is bounded in~$L^1$ by
\begin{equation}
 \frac n{b_N}\E|Y-V|\le \frac{2n}{b_N}\E\big[|Y|\1_{|Y|>b_N}\big]
 \le C_x\frac{n}{b_N^2}\le\frac{C_x}{\log N}\,,
\end{equation}
by~\eqref{eq:force-one-source}. In view of the computation of~$\E[U_{b_N}^{\otimes2}]$ in the proof of Theorem~\ref{ext:holtsmark-integrable-density},
\begin{equation}
 \frac n{b_N^2}\E[V^{\otimes2}]
 =\frac n{b_N^2}\big(\E[U_{b_N}^{\otimes2}]+O_x(1)\big)
 \longrightarrow\frac{\pi\lambda}2 I_2\,.
\end{equation}
We write~$1+w_N=\E[e^{i\xi\cdot V/b_N}]$. Since~$\E V=0$,
\begin{align}
 |w_N|&\le\frac{|\xi|^2}{2b_N^2}\E|V|^2\le C_{x,\xi}\frac{\log b_N}{b_N^2}=O_{x,\xi}(N^{-1})\,,\\
 n\log(1+w_N)
 &=-\frac n{2b_N^2}\E[(\xi\cdot V)^2]
 +O_\xi\left(\frac{n\E|V|^3}{b_N^3}+n|w_N|^2\right)
 \longrightarrow-\frac{\pi\lambda}4|\xi|^2\,.
\end{align}
Here,~$\E|V|^3\le C\E|V_{b_N}|^3\le C_x b_N$ by integrating the tail of~$Y$. Returning to the untruncated force gives
\begin{align}
 \left|\E[e^{i\xi\cdot Q_i}\mid x_i^\circ=x]-(1+w_N)^n\right|
 &\le \frac{|\xi|}{b_N}\big(|E(x)|+n\E|Y-V|\big)\longrightarrow0\,,\\
 (1+w_N)^n&\longrightarrow e^{-\pi\lambda|\xi|^2/4}\,.
\end{align}
\end{remark}

\begin{remark}[Covariance at two distinct positions in the plane]\label{rem:force-covariance-plane}
We condition on~$x_1^\circ=x$ and~$x_2^\circ=x'$ for distinct finite Lebesgue points~$x,x'$. With~$Y_x(y)=\K(x-y)-E(x)$, one has
\begin{equation}
 Q_1-\E Q_1=\frac1{b_N}\sum_{j=3}^N Y_x(x_j^\circ)\,,\qquad
 Q_2-\E Q_2=\frac1{b_N}\sum_{j=3}^N Y_{x'}(x_j^\circ)\,.
\end{equation}
In each ball of radius~$|x-x'|/3$ about the position of a tagged particle, one factor in~$|Y_x|\,|Y_{x'}|$ is bounded and the other is integrable against~$\rho$. Outside both balls the product is bounded. Keeping only the common indices in the expectation therefore gives
\begin{equation}
 \E\big[(Q_1-\E Q_1)\otimes(Q_2-\E Q_2)\big]
 =\frac{N-2}{b_N^2}\int Y_x(y)\otimes Y_{x'}(y)\rho(y)\dd y
 =O_{x,x'}(1/\log N)\,.
\end{equation}
This estimate holds even when the individual second moments are infinite. The independence in the limit was proved in~\eqref{eq:force-tags-joint} by restricting the Poisson measure to disjoint balls.
\end{remark}

\Needspace{19\baselineskip}
\subsection{Moments and the lower bound for the tracking error}\label{ssec:force-moments}
To use~\eqref{eq:intro-lower}, we need the mean of the absolute force discrepancy. We first examine which moments exist, then estimate the rate of convergence under an additional regularity hypothesis on~$\rho$. The qualitative lower bound requires no such hypothesis.

\begin{proposition}[Finite-sample moments]\label{ext:holtsmark-unbounded-finite-moments}
We fix~$\mathsf d\ge2$, $N\ge2$, and~$p>0$. Let~$x_1^\circ,\ldots,x_N^\circ$ be independent with common probability density~$\rho$ on~$\R^{\mathsf d}$. We write~$\Pp_x$ and~$\E_x$ for probability and expectation given~$x_i^\circ=x$. At every Lebesgue point~$x$ with~$0<\rho(x)<\infty$,
\begin{equation}
 \E_x[|Q_i|^p]<\infty\quad\Longleftrightarrow\quad p<\alpha\,.
\end{equation}
Without conditioning, for every~$p>0$,
\begin{equation}\label{ext:holtsmark-finite-sample-criterion}
 \E[|Q_i|^p]<\infty
 \quad\Longleftrightarrow\quad
 \begin{cases}
 \displaystyle\int |E(x)|^p\rho(x)\dd x<\infty\,,\\[3pt]
 \displaystyle\iint\frac{\rho(x)\rho(y)}{|x-y|^{p(\mathsf d-1)}}\dd x\dd y<\infty\,.
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
The conditional upper bound for~$p<\alpha$ follows from~\eqref{ext:holtsmark-maximal-moments}. To prove necessity, fix~$j\ne i$ and choose~$L<\infty$ so large that
\begin{equation}
 c_x\coloneqq\Pp_x\left(\left|\sum_{k\ne i,j}\K(x-x_k^\circ)-NE(x)\right|\le L\right)>0\,.
\end{equation}
This event is independent of~$x_j^\circ$. Thus, with~$X$ of density~$\rho$,
\begin{align}
 \Pp_x(|Q_i|>t)&\ge c_x\Pp(|\K(x-X)|>b_Nt+L)
 \simeq c_x|B_1|\rho(x)b_N^{-\alpha}t^{-\alpha}\qquad(t\to\infty)\,,\\
 \E_x[|Q_i|^p]&=p\int_0^\infty t^{p-1}\Pp_x(|Q_i|>t)\dd t=\infty\qquad(p\ge\alpha)\,.
\end{align}
Integrating in~$x$, we obtain~$\E[|Q_i|^p]=\infty$ for~$p\ge\alpha$, in particular for~$p=2$ in the plane.

We turn to~\eqref{ext:holtsmark-finite-sample-criterion}. The implication from right to left follows from
\begin{equation}
 b_N^p\E[|Q_i|^p]\le C_{N,p}\left(\int |E|^p\rho+
 \iint|\K(x-y)|^p\rho(x)\rho(y)\dd x\dd y\right).
\end{equation}
For~$p\ge1$, Jensen's inequality bounds the first integral by the second.

For the converse, we must rule out cancellations. By absolute continuity of the integral, choose~$r>0$ such that~$\sup_x\int_{B_r(x)}\rho\le1/2$. With conditional probability at least $2^{1-N}$, all the other particles lie outside~$B_r(x)$, in which case~$|F_i|\le r^{1-\mathsf d}$. Thus, writing~$a_+=\max(a,0)$,
\begin{align}
 2^{1-N}\big(|E(x)|-r^{1-\mathsf d}\big)_+^p
 &\le\E_x[|F_i-E(x)|^p]=s_{N,\mathsf d}^p\E_x[|Q_i|^p]\,,\\
 \int|E|^p\rho&\le C_{N,p}\big(r^{p(1-\mathsf d)}+s_{N,\mathsf d}^p\E[|Q_i|^p]\big)<\infty\,.
\end{align}
In particular,~$\E[|F_i|^p]<\infty$. Now, leave the particle~$j$ free and keep only the other~$N-2$ particles outside~$B_r(x)$. On this event, $N|F_i|\ge|\K(x-x_j^\circ)|-(N-2)r^{1-\mathsf d}$. By independence,
\begin{equation}
 2^{2-N}\int\big(|\K(x-y)|-(N-2)r^{1-\mathsf d}\big)_+^p\rho(y)\dd y
 \le N^p\E_x[|F_i|^p]\,.
\end{equation}
Integration against~$\rho(x)\dd x$ gives the second condition in~\eqref{ext:holtsmark-finite-sample-criterion}.
\end{proof}

\Needspace{12\baselineskip}
\begin{remark}[Conditional and unconditional moments]\label{rem:force-power-density}
The conditional moment can be finite at almost every position of the tagged particle while its average is infinite. Indeed, let~$0<p<\alpha$ and take
\begin{equation}
 \rho(x)=c_\gamma|x|^{-\gamma}\1_{B_1}(x)\,,\qquad
 \frac{\mathsf d+p}{1+p}\le\gamma<\mathsf d\,,\qquad \int\rho=1\,.
\end{equation}
By Gauss's law, for~$0<|x|<1$,
\begin{equation}
 |E(x)|=|x|^{1-\mathsf d}\int_{B_{|x|}}\rho=|x|^{1-\gamma}\,,\qquad
 \int|E|^p\rho=c_\gamma|\mathbb S^{\mathsf d-1}|\int_0^1r^{\mathsf d-1+p-\gamma(1+p)}\dd r=\infty\,.
\end{equation}
The divergence is logarithmic at the left endpoint. Proposition~\ref{ext:holtsmark-unbounded-finite-moments} thus gives
\begin{equation}
 \E_x[|Q_i|^p]<\infty\quad(0<|x|<1)\,,\qquad \E[|Q_i|^p]=\infty\,.
\end{equation}
\end{remark}

\begin{corollary}[Quantitative Holtsmark estimates]\label{ext:holtsmark-holder-rate}%
\label{ext:holtsmark-holder-empirical}
Let~$\mathsf d\ge3$ and let~$x_1^\circ,\ldots,x_N^\circ$ be independent with common probability density~$\rho$ on~$\R^{\mathsf d}$. Suppose~$[\rho]_{C^\beta(\R^{\mathsf d})}<\infty$ for some~$0<\beta\le1$. Let~$\mu_N=N^{-1}\sum_{i=1}^N\delta_{Q_i}$ and put
\begin{equation}
 t_N=\begin{cases}
 N^{-\beta(\mathsf d-1)/[\mathsf d(\mathsf d+\beta)]},&\mathsf d>2+\beta\,,\\
 N^{-1/6}\sqrt{\log(2N)},&\mathsf d=3,\ \beta=1\,,
 \end{cases}\qquad
 a_0=\min\left\{\frac1{\mathsf d},\frac12-\frac1{\mathsf d}\right\}.
\end{equation}
There exists~$C=C(\mathsf d,\beta,[\rho]_{C^\beta})$ such that for every~$N\ge2$,
\begin{gather}
 \sup_{x\in\R^{\mathsf d}}W_1\big(\law(Q_1\mid x_1^\circ=x),\law(H_{\mathsf d,\rho(x)})\big)
 +\E\left|\int |q|\dd\mu_N(q)-m_{\mathsf d,\rho}\right|
 \le Ct_N\,,\label{ext:holtsmark-holder-tagged}\\
 \E[W_1(\mu_N,\mathcal H_\rho)]
 \le C\big(t_N+N^{-a_0/[1+\mathsf d(\mathsf d+1)]}\big)\,.\label{eq:quantitative-empirical-Holtsmark}
\end{gather}
For independent, identically distributed phases, one may also prescribe the velocity of the tagged particle in~\eqref{ext:holtsmark-holder-tagged}. The estimates require neither bounded support nor spatial or velocity moment bounds.
\end{corollary}

\begin{proof}
Integrating the H\"older bound on~$B_1(x)$ gives
\begin{equation}
 \rho(x)\le\frac1{|B_1|}\int_{B_1(x)}\big(\rho(y)+[\rho]_{C^\beta}|x-y|^\beta\big)\dd y
 \le |B_1|^{-1}+[\rho]_{C^\beta}\,.
\end{equation}
With~$\epsilon=N^{-1/\mathsf d}$ and~$g_N$ as in the proof of Theorem~\ref{ext:holtsmark-integrable-density}, we thus have
\begin{equation}
 |g_N(z)-\rho(x)|\le C\big(N^{-1}+\min(1,\epsilon^\beta|z|^\beta)\big)\,.
\end{equation}
In~\eqref{ext:holtsmark-local-coupling-error}, the interior error is estimated in~$L^1$ and the exterior error in~$L^2$. To choose~$1\le R\le1/\epsilon$, we therefore compare the \emph{square} of the first bound below with the second. By polar coordinates,
\begin{align}
 \int_{B_R}|\K|\,|g_N-\rho(x)|
 &\le C\left(\frac R N+\epsilon^\beta R^{1+\beta}\right)\,,\\
 \int_{B_R^c}|\K|^2|g_N-\rho(x)|
 &\le C\left(\frac{R^{2-\mathsf d}}N+
 \epsilon^\beta\int_R^{1/\epsilon}r^{1-\mathsf d+\beta}\dd r+\epsilon^{\mathsf d-2}\right).
\end{align}
For~$\mathsf d>2+\beta$, the integral multiplied by~$\epsilon^\beta$ is bounded by~$C\epsilon^\beta R^{2-\mathsf d+\beta}$. Equating the two principal contributions, we obtain
\begin{equation}
 \epsilon^{2\beta}R^{2+2\beta}=\epsilon^\beta R^{2-\mathsf d+\beta}
 \quad\Longleftrightarrow\quad R=\epsilon^{-\beta/(\mathsf d+\beta)}\,.
\end{equation}
With this choice, for~$\mathsf d>2+\beta$,
\begin{equation}
 \epsilon^\beta R^{1+\beta}
 =\big(\epsilon^\beta R^{2-\mathsf d+\beta}\big)^{1/2}
 =\epsilon^{\beta(\mathsf d-1)/(\mathsf d+\beta)}=t_N\,.
\end{equation}
For~$\mathsf d=3$ and~$\beta=1$, the same choice gives
\begin{equation}
 R=\epsilon^{-1/4}\,,\qquad \epsilon R^2=\epsilon^{1/2}\,,\qquad
 \epsilon\int_R^{1/\epsilon}\frac{\dd r}r
 =\frac34\epsilon\log(1/\epsilon)\le Ct_N^2\,.
\end{equation}
It remains to compare the errors from the finite number of sources with~$t_N$. Since~$1\le R\le1/\epsilon$ and~$N=\epsilon^{-\mathsf d}$, we have
\begin{equation}
 \frac RN\le\epsilon^{\mathsf d-1}\,,\qquad
 \left(\frac{R^{2-\mathsf d}}N\right)^{1/2}\le\epsilon^{\mathsf d/2}\,,
 \qquad \frac{\sqrt N}{b_N}=\epsilon^{(\mathsf d-2)/2}\,.
\end{equation}
We also compare~$N^{-a_0}$ with~$t_N$ for use below. When~$\mathsf d>2+\beta$, we write~$t_N=N^{-e}$ with~$e=\beta(\mathsf d-1)/[\mathsf d(\mathsf d+\beta)]$ and find
\begin{align}
 \frac{\mathsf d-2}{2\mathsf d}-e
 &=\frac{(\mathsf d-2)(\mathsf d+\beta)-2\beta(\mathsf d-1)}{2\mathsf d(\mathsf d+\beta)}
 =\frac{\mathsf d-2-\beta}{2(\mathsf d+\beta)}>0\,,\\
 \frac1{\mathsf d}-e
 &=\frac{\mathsf d(1-\beta)+2\beta}{\mathsf d(\mathsf d+\beta)}>0\,.
\end{align}
When~$\mathsf d=3$ and~$\beta=1$, $a_0=1/6$ and~$t_N=N^{-1/6}\sqrt{\log(2N)}$. Thus, in both cases
\begin{equation}\label{eq:force-rate-comparison}
 \epsilon^{(\mathsf d-2)/2}=N^{-(\mathsf d-2)/(2\mathsf d)}
 \le N^{-a_0}\le t_N\qquad(N\ge2)\,.
\end{equation}
Combining the comparison of the full sums with~\eqref{ext:holtsmark-local-coupling-error}, we conclude that
\begin{align}
 W_1\big(\law(Q_1\mid x_1^\circ=x),\law(H_{\mathsf d,\rho(x)})\big)
 &\le C\left(\frac{\sqrt N}{b_N}+\frac RN+
 \sqrt{\frac{R^{2-\mathsf d}}N+\epsilon^{\mathsf d-2}}+t_N\right)\notag\\
 &\le C\big(\epsilon^{(\mathsf d-2)/2}+t_N\big)\le Ct_N\,.
\end{align}
This bound is uniform in~$x$. Prescribing~$v_1^\circ$ as well leaves the law of the other particles unchanged.

We turn to the empirical average~$M=\int g\dd\mu_N$, where~$g$ is~$1$-Lipschitz and~$g(0)=0$. By exchangeability and the tagged bound just proved,
\begin{equation}
 \left|\E M-\int g\dd\mathcal H_\rho\right|
 \le\int W_1\big(\mathcal L(Q_1\mid x_1^\circ=x),\mathcal L(H_{\mathsf d,\rho(x)})\big)\rho(x)\dd x
 \le Ct_N\,.
\end{equation}
It remains to estimate~$\E|M-\E M|$. For~$g(q)=|q|$, the individual summands have infinite second moment by Proposition~\ref{ext:holtsmark-unbounded-finite-moments}. We therefore first remove the contribution of pairs at distance less than~$b$, where~$0<b\le1$ will be chosen below.

We set~$\K^b=\K\1_{|\cdot|\ge b}$ and~$E^b=\K^b*\rho$, and denote by~$Q_i^b$ and~$M^b$ the corresponding discrepancy and average. Since~$\int_{B_b}|\K(z)|\dd z=|\mathbb S^{\mathsf d-1}|b$, we have
\begin{equation}
 \E|M-M^b|\le\E|Q_1-Q_1^b|
 \le\frac{2N}{b_N}\|\rho\|_\infty\int_{B_b}|\K(z)|\dd z
 \le C N^{1/\mathsf d}b\,.
\end{equation}
On the other hand, uniformly in~$x$,
\begin{equation}
 \E|\K^b(x-X)|\le C\,,\qquad
 \E|\K^b(x-X)|^2\le 1+\|\rho\|_\infty|\mathbb S^{\mathsf d-1}|
 \int_b^1 r^{1-\mathsf d}\dd r\le Cb^{2-\mathsf d}\,.
\end{equation}
Conditionally on~$x_1^\circ=x$, the mean of~$Q_1^b$ is~$-E^b(x)/b_N$. By independence of the other positions,
\begin{equation}
 \E[|Q_1^b|^2\mid x_1^\circ=x]
 =\frac{N-1}{b_N^2}\E|\K^b(x-X)-E^b(x)|^2+\frac{|E^b(x)|^2}{b_N^2}
 \le C\frac{Nb^{2-\mathsf d}+1}{b_N^2}\,.
\end{equation}

We replace~$a=x_1^\circ$ by an independent copy~$a'$ and denote by a prime the quantities computed after this replacement. There are two effects to take into account. For the first particle, we have changed the point at which we evaluate the force. For each of the remaining particles, we have changed only one source. In particular, for~$i\ne1$, the centering cancels and
\begin{equation}
 Q_i^b-(Q_i^b)'=\frac1{b_N}\big(\K^b(x_i^\circ-a)-\K^b(x_i^\circ-a')\big)\,.
\end{equation}
Consequently, putting~$R_b(a)=\sum_{i=2}^N|\K^b(x_i^\circ-a)|$, we obtain
\begin{equation}
 |M^b-(M^b)'|
 \le\frac{|Q_1^b|+|(Q_1^b)'|}{N}+\frac{R_b(a)+R_b(a')}{Nb_N}\,.
\end{equation}
The summands in~$R_b(a)$ are independent conditionally on~$a$. Since we have taken absolute values, we must keep the cross terms when we square the sum. In fact, for~$X$ of density~$\rho$ independent of~$a$,
\begin{align}
 \E[R_b(a)^2\mid a]
 &=(N-1)\E[|\K^b(X-a)|^2\mid a]
 +(N-1)(N-2)\big(\E[|\K^b(X-a)|\mid a]\big)^2\notag\\
 &\le C\big(Nb^{2-\mathsf d}+N^2\big)\,.
\end{align}
The same bound holds with~$a'$ in place of~$a$. Thus, by the Efron--Stein inequality~\cite{ES} in its independent-copy form~\cite[Theorem~3.1]{BoucheronLugosiMassart} and symmetry,
\begin{align}
 \Var(M^b)
 &\le\frac N2\E|M^b-(M^b)'|^2\notag\\
 &\le C\left(\frac{\E|Q_1^b|^2}{N}+\frac{Nb^{2-\mathsf d}+N^2}{Nb_N^2}\right)\notag\\
 &\le C\left(N^{-2+2/\mathsf d}b^{2-\mathsf d}+N^{-1+2/\mathsf d}\right).
\end{align}
Combining this estimate with the error due to truncation, we find
\begin{align}
 \E|M-\E M|
 &\le 2\E|M-M^b|+\sqrt{\Var(M^b)}\notag\\
 &\le C\left(N^{1/\mathsf d}b+N^{-1+1/\mathsf d}b^{(2-\mathsf d)/2}
 +N^{-1/2+1/\mathsf d}\right).
\end{align}
Choosing~$b=N^{-2/\mathsf d}$ makes the first two terms equal. More precisely,
\begin{align}
 N^{1/\mathsf d}b&=N^{-1+1/\mathsf d}b^{(2-\mathsf d)/2}=N^{-1/\mathsf d}\,,\\
 \E|M-\E M|&\le C\big(N^{-1/\mathsf d}+N^{-1/2+1/\mathsf d}\big)\le CN^{-a_0}\,.
\end{align}
It is the cross terms in~$\E[R_b(a)^2]$ that give the larger term~$N^{-1/6}$ in dimension three. In particular, for~$g(q)=|q|$, adding the bias and using~\eqref{eq:force-rate-comparison} gives
\begin{equation}
 \E\left|\int|q|\dd\mu_N(q)-m_{\mathsf d,\rho}\right|
 \le\E|M-\E M|+|\E M-m_{\mathsf d,\rho}|
 \le C(N^{-a_0}+t_N)\le Ct_N\,.
\end{equation}

To prove~\eqref{eq:quantitative-empirical-Holtsmark}, we need the supremum over~$g$ \emph{inside} the expectation. We write~$\Delta_N(g)=\int g\dd\mu_N-\E\int g\dd\mu_N$. Since~$\Delta_N$ vanishes on constants, the estimate just proved gives
\begin{equation}
 \E|\Delta_N(g)|\le CN^{-a_0}\Lip(g)
 \qquad\text{for every Lipschitz }g\,.
\end{equation}
We approximate all~$g$ with~$g(0)=0$ and~$\Lip(g)\le1$ by linear combinations of the same finite family of functions. First, let~$P_D$ be the projection onto~$[-D,D]^{\mathsf d}$, with~$D\ge1$. By~\eqref{ext:holtsmark-maximal-uniform-tail},
\begin{align}
 \E\sup_g|\Delta_N(g)-\Delta_N(g\circ P_D)|
 &\le 2\E[|Q_1-P_DQ_1|]\le 2\int_D^\infty\Pp(|Q_1|>u)\dd u\notag\\
 &\le C\int_D^\infty u^{-\alpha}\dd u=CD^{-1/(\mathsf d-1)}\,.
\end{align}
Here, we used~$|q-P_Dq|\le (|q|-D)_+$.

On the cube, we take a regular grid of mesh between~$h/2$ and~$h$, where~$0<h\le1$. We denote the vertices by~$q_j$ and the associated multilinear hat functions by~$\psi_j$. Since the~$\psi_j$ are nonnegative, sum to one and vanish for~$|q-q_j|>\sqrt{\mathsf d}\,h$, we have
\begin{equation}
 \sup_{q\in[-D,D]^{\mathsf d}}
 \left|g(q)-\sum_j g(q_j)\psi_j(q)\right|
 \le\sup_{q\in[-D,D]^{\mathsf d}}\sum_j|q-q_j|\psi_j(q)\le\sqrt{\mathsf d}\,h\,.
\end{equation}
There are at most~$C(D/h)^{\mathsf d}$ vertices. Using~$|g(q_j)|\le\sqrt{\mathsf d}D$ and~$\Lip(\psi_j\circ P_D)\le C/h$, we find
\begin{align}
 \E\sup_g|\Delta_N(g\circ P_D)|
 &\le 2\sqrt{\mathsf d}\,h+\sqrt{\mathsf d}D\sum_j\E|\Delta_N(\psi_j\circ P_D)|\notag\\
 &\le C\left(h+\left(\frac D h\right)^{\mathsf d}D\,\frac{N^{-a_0}}h\right).
\end{align}
Taking~$D=h^{1-\mathsf d}$, we obtain by Wasserstein duality~\cite{VillaniKR},
\begin{align}
 \E[W_1(\mu_N,\mathcal H_\rho)]
 &\le\E\sup_g|\Delta_N(g)|
   +\sup_g\left|\E\int g\dd\mu_N-\int g\dd\mathcal H_\rho\right|\notag\\
 &\le C\big(h+N^{-a_0}h^{-\mathsf d(\mathsf d+1)}+t_N\big)\,.
\end{align}
Choosing~$h=N^{-a_0/[1+\mathsf d(\mathsf d+1)]}$, we obtain~\eqref{eq:quantitative-empirical-Holtsmark}.
\end{proof}

\begin{corollary}[Optimal deterministic centering and tracking obstruction]
\label{ext:holtsmark-sharp-initial}\label{ext:holtsmark-integrable-centering}%
\label{ext:holtsmark-sharp-initial-mean}%
\label{ext:holtsmark-centering-all-N}%
\label{ext:holtsmark-centering-small-ball}%
\label{ext:holtsmark-centering-test-concentration}%
\label{eq:initial-force-probability}%
\label{eq:tracking-lower}%
\label{eq:planar-initial-lower}%
\label{eq:planar-exact-initial-asymptotic}\label{prop:necessity}
Suppose that~$\mathsf d\ge2$ and that~$x_1^\circ,\ldots,x_N^\circ$ are independent with common probability density~$\rho$ on~$\R^{\mathsf d}$. We set~$m=m_{\mathsf d,\rho}\in(0,\infty]$. For a deterministic measurable function~$b\colon\R^{\mathsf d}\to\R^{\mathsf d}$, set
\begin{equation}
 A_N(b)=\frac1{Ns_{N,\mathsf d}}\sum_{i=1}^N|F_i-b(x_i^\circ)|\,.
\end{equation}
Then, allowing a different choice of~$b$ for each~$N$,
\begin{align}
 \lim_N\inf_b \E A_N(b)&=m,\label{ext:holtsmark-optimal-predictor}\\
 \lim_N\inf_b\Pp(A_N(b)\ge c)&=\begin{cases}1,&0<c<m,\\0,&m<c.\end{cases}\label{ext:holtsmark-centering-probability-one}
\end{align}
Moreover, there exist~$c,c'>0$ depending only on~$\mathsf d,\rho$ such that
\begin{equation}
 \inf_{N\ge2}\inf_b\Pp(A_N(b)\ge c)\ge c'\,.
\end{equation}
For~$m<\infty$, the choice~$b=E$ satisfies~$\lim_{N\to\infty}\E|A_N(E)-m|=0$. In dimensions two and three,
\begin{equation}\label{initial-path:m0}
 m_{2,\rho}=\tfrac\pi2\int\rho^{3/2},\qquad
 m_{3,\rho}=8\Gamma(1/3)(4/15)^{2/3}\int\rho^{5/3}.
\end{equation}

For the synchronous dynamics, we write~$S_N(\nu)$ for the supremum in~\eqref{eq:tracking} at diffusivity~$\nu$. For each~$N\ge2$ and every~$\nu\ge0$ for which~\eqref{eq:initial-tangent} holds almost surely,
\begin{equation}
 S_N(\nu)\ge s_{N,\mathsf d}A_N(E)\quad\text{almost surely}\,,\qquad
 \Pp\big(S_N(\nu)\ge c s_{N,\mathsf d}\big)\ge c'\,.
\end{equation}
In particular, for every~$K>0$,
\begin{equation}\label{eq:necessary-noise-scale}
 \E[S_N(\nu)]\le K\frac{\sqrt{\nu}}{\log N}
 \quad\Longrightarrow\quad
 \nu\ge\left(\frac{cc'}K\right)^2
 \begin{cases}
 N^{-1}(\log N)^3&\text{if }\mathsf d=2\,,\\
 N^{-2/\mathsf d}(\log N)^2&\text{if }\mathsf d\ge3\,.
 \end{cases}
\end{equation}
For every sequence~$(\nu_N)_{N\ge2}$ of nonnegative diffusivities for which~\eqref{eq:initial-tangent} holds almost surely at each~$N$,
\begin{equation}
 \liminf_{N\to\infty}\frac{\E[S_N(\nu_N)]}{s_{N,\mathsf d}}\ge m\,,\qquad
 \lim_{N\to\infty}\Pp\big(S_N(\nu_N)\ge a s_{N,\mathsf d}\big)=1\quad(0<a<m)\,.
\end{equation}
If in addition~$\mathsf d=3$ and~$\rho$ is Lipschitz, then for every~$N\ge2$ and every~$\nu\ge0$ for which~\eqref{eq:initial-tangent} holds almost surely,
\begin{equation}
 \E[S_N(\nu)]\ge N^{-1/3}\big(m_{3,\rho}-CN^{-1/6}\sqrt{\log(2N)}\big)\,,
 \qquad C=C(\Lip(\rho))\,.
\end{equation}
In dimension one, for independent initial positions with a common atomless law and every such sequence,
\begin{equation}
 \liminf_{N\to\infty}\sqrt N\,\E[S_N(\nu_N)]\ge\frac{\sqrt{2\pi}}4\,.
\end{equation}
\end{corollary}

\begin{proof}
We write~$z=(b-E)/s_{N,\mathsf d}$, so that~$A_N(b)=N^{-1}\sum_i|Q_i-z(x_i^\circ)|$. We would like to use the symmetry of the limiting law at each prescribed position to minimize the average absolute discrepancy. There are two points to take into account. The centering may vary with~$N$, and the limiting first moment may be infinite.

We first explain the uniformity in the centering. Given a bounded Lipschitz function~$g$, put
\begin{equation}
 B_N(z)=\frac1N\sum_i g\big(Q_i-z(x_i^\circ)\big)\,,\qquad
 B(z)=\int\E\big[g\big(H_{\mathsf d,\rho(x)}-z(x)\big)\big]\rho(x)\dd x\,.
\end{equation}
We claim that
\begin{equation}
 \sup_z\E\big[|B_N(z)-B(z)|^2\big]\longrightarrow0\,,
\end{equation}
where the supremum ranges over deterministic measurable~$z$. The position of the supremum is essential. Indeed, take~$g(q)=|q|\wedge 2M$ with~$M>0$. On each realization with distinct positions, the function
\begin{equation}
 z_*(x)=\sum_{i=1}^N Q_i\1_{\{x_i^\circ\}}(x)
\end{equation}
cancels the force discrepancy at every sampled position and vanishes~$\rho(x)\dd x$-almost everywhere. Consequently,
\begin{equation}
 B_N(z_*)=0\,,\qquad B(z_*)=B(0)=\int (|q|\wedge 2M)\dd\mathcal H_\rho(q)>0\,.
\end{equation}
A supremum taken separately on each realization would include this choice.

For~$k=1,2$ and pairwise distinct finite Lebesgue points~$x_1,\ldots,x_k$, applying~\eqref{eq:force-bl-net} to the deterministic laws in~\eqref{eq:force-tags-joint} gives
\begin{equation}
 d_{N,k}(x_1,\ldots,x_k)
 \coloneqq d_{\mathrm{BL}}\left(\law\big((Q_j)_{j=1}^k\mid x_j^\circ=x_j,\ 1\le j\le k\big),
       \bigotimes_{j=1}^k\law(H_{\mathsf d,\rho(x_j)})\right)\longrightarrow0\,.
\end{equation}

The point is that translation of~$g$ does not affect either norm in this distance. In fact, if~$\varphi(q,q')=g(q-a)g(q'-a')$, then
\begin{equation}
 \|\varphi\|_\infty\le\|g\|_\infty^2\,,\qquad
 \Lip(\varphi)\le 2\|g\|_\infty\Lip(g)
 \qquad\text{for all }a,a'\in\R^{\mathsf d}\,.
\end{equation}
Taking~$a=z(x)$ and~$a'=z(y)$ in the first- and second-moment computations of Theorem~\ref{ext:holtsmark-integrable-density}, we obtain
\begin{align}
 \sup_z|\E[B_N(z)]-B(z)|
 &\le C_g\int d_{N,1}(x)\rho(x)\dd x\longrightarrow0\,,\\
 \sup_z\big|\E[B_N(z)^2]-B(z)^2\big|
 &\le\frac{2\|g\|_\infty^2}N+C_g\iint d_{N,2}(x,y)\rho(x)\rho(y)\dd x\dd y\longrightarrow0\,.
\end{align}
Both limits follow by dominated convergence since~$d_{N,k}\le2$. Consequently,
\begin{align}
 \sup_z\E[|B_N(z)-B(z)|^2]
 &\le\sup_z\big|\E[B_N(z)^2]-B(z)^2\big|
 +2\|g\|_\infty\sup_z|\E[B_N(z)]-B(z)|\longrightarrow0\,.
\end{align}
A bounded measurable weight depending on the position of the tagged particle only multiplies the two bounds by its supremum norm and the square thereof, respectively.

We now take~$g(q)=|q|\wedge2M$. The reason for truncating at~$2M$ is the inequality
\begin{equation}
 \frac12\big(g(q-a)+g(q+a)\big)\ge |q|\wedge M\,.
\end{equation}
Indeed, if either summand equals~$2M$ the inequality is immediate. Otherwise, it follows from the triangle inequality. By symmetry of the limiting law at each~$x$, writing~$H=H_{\mathsf d,\rho(x)}$ in the following computation, we have
\begin{align}
 \E[g(H-z(x))]
 &=\tfrac12\E[g(H-z(x))+g(H+z(x))]\ge\E[|H|\wedge M]\,,\\
 B(z)&\ge\int (|q|\wedge M)\dd\mathcal H_\rho(q)\eqqcolon m_M\,.
\end{align}
Since~$A_N(b)\ge B_N(z)$, we obtain
\begin{equation}
 \inf_b\E[A_N(b)]\ge m_M-\sup_z|\E[B_N(z)]-B(z)|
 \underset{N\to\infty}{\longrightarrow}m_M\,.
\end{equation}
Letting~$M\uparrow\infty$, we obtain the lower bound in~\eqref{ext:holtsmark-optimal-predictor}. For~$0<c<m$, choose~$M$ so large that~$m_M>c$. At this fixed~$M$, we find
\begin{align}
 \sup_b\Pp(A_N(b)<c)
 &\le\sup_z\Pp\big(|B_N(z)-B(z)|>m_M-c\big)\notag\\
 &\le\frac{\sup_z\E[|B_N(z)-B(z)|^2]}{(m_M-c)^2}\longrightarrow0\,.
\end{align}
This argument applies also when~$m=\infty$. When~$m<\infty$, taking~$p=1$ and~$a\equiv1$ in~\eqref{ext:holtsmark-weighted-moments} gives
\begin{equation}
 A_N(E)=\frac1N\sum_{i=1}^N|Q_i|\xrightarrow[N\to\infty]{L^1}m\,.
\end{equation}
Consequently,
\begin{align}
 \limsup_{N\to\infty}\inf_b\E[A_N(b)]&\le\lim_{N\to\infty}\E[A_N(E)]=m\,,\\
 \inf_b\Pp(A_N(b)\ge c)&\le\frac{\E|A_N(E)-m|}{c-m}\longrightarrow0
 \qquad(c>m)\,.
\end{align}
This proves~\eqref{ext:holtsmark-optimal-predictor} and~\eqref{ext:holtsmark-centering-probability-one}. In dimensions two and three,~\eqref{ext:holtsmark-all-moment-coefficients} with~$p=1$ and~\eqref{eq:holtsmark-kappa-three} give
\begin{align}
 \E|H_{2,\lambda}|&=\sqrt{\pi\lambda}\,\Gamma(3/2)=\frac\pi2\lambda^{1/2}\,,\\
 \E|H_{3,\lambda}|&=\frac{2\Gamma(2)\Gamma(1/3)}{\Gamma(3/2)\Gamma(1/2)}
 \left(\frac4{15}(2\pi)^{3/2}\lambda\right)^{2/3}
 =8\Gamma(1/3)(4/15)^{2/3}\lambda^{2/3}\,.
\end{align}
Taking~$\lambda=\rho(x)$ and integrating against~$\rho(x)\dd x$, we obtain~\eqref{initial-path:m0}.

To obtain constants valid for every~$N$, we choose~$0<c_0<m$ and~$N_0\ge3$ such that
\begin{equation}
 \inf_{N\ge N_0}\inf_b\Pp(A_N(b)\ge c_0)\ge\tfrac12\,.
\end{equation}
For~$2\le N<N_0$, the conditional law of~$F_1$ given~$x_1^\circ=x$ has a density, since~$\K$ is a diffeomorphism off the origin. By absolute continuity of the integral and dominated convergence, we may choose~$r>0$ such that
\begin{align}
 \max_{2\le N<N_0}\sup_b\Pp(|F_1-b(x_1^\circ)|\le r)
 &\le\max_{2\le N<N_0}\int\sup_{z\in\R^{\mathsf d}}\Pp(|F_1-z|\le r\mid x_1^\circ=x)\rho(x)\dd x\le\tfrac12\,.
\end{align}
The first summand alone then gives
\begin{equation}
 \inf_{N\ge2}\inf_b\Pp(A_N(b)\ge c)\ge\tfrac12\,,\qquad
 c=\min\left\{c_0,\min_{2\le N<N_0}\frac r{Ns_{N,\mathsf d}}\right\}>0\,.
\end{equation}

Finally, in the synchronous coupling, the Brownian terms cancel in the velocity difference. Thus, we obtain from~\eqref{eq:intro-lower}, for each realization for which the initial derivative exists,
\begin{equation}
 S_N(\nu)\ge\lim_{t\downarrow0}R_N(t)
 =\frac1N\sum_i|F_i-E(x_i^\circ)|=s_{N,\mathsf d}A_N(E)\,.
\end{equation}
The same limit holds for~$D_N(h)/h$ as~$h\downarrow0$, since by~\eqref{eq:undivided-tracking},
\begin{equation}
 R_N(h)\le\frac{D_N(h)}h\le\sup_{0<t\le h}R_N(t)\,.
\end{equation}
The initial positions have the same law at every diffusivity. For~$\mathsf d\ge2$, we thus have, for every~$a>0$,
\begin{align}
 \Pp\big(S_N(\nu)\ge a s_{N,\mathsf d}\big)
 &\ge\Pp\big(A_N(E)\ge a\big)\ge\inf_b\Pp\big(A_N(b)\ge a\big)\,,\\
 \frac{\E[S_N(\nu)]}{s_{N,\mathsf d}}
 &\ge \E[A_N(E)]\ge\inf_b\E[A_N(b)]\,.
\end{align}
Taking~$a=c$, we obtain the probability bound for every~$N\ge2$. For~$0<a<m$, we obtain from~\eqref{ext:holtsmark-centering-probability-one} and~\eqref{ext:holtsmark-optimal-predictor}
\begin{align}
 1\ge\liminf_{N\to\infty}\Pp\big(S_N(\nu_N)\ge a s_{N,\mathsf d}\big)
 &\ge\lim_{N\to\infty}\inf_b\Pp\big(A_N(b)\ge a\big)=1\,,\\
 \liminf_{N\to\infty}\frac{\E[S_N(\nu_N)]}{s_{N,\mathsf d}}
 &\ge\lim_{N\to\infty}\inf_b\E[A_N(b)]=m\,.
\end{align}

For~$\mathsf d=3$ and Lipschitz~$\rho$, we can estimate the error in the lower bound for the expectation. Indeed, by~\eqref{eq:intro-lower} and~\eqref{ext:holtsmark-holder-tagged} with~$\beta=1$,
\begin{align}
 N^{1/3}\E[S_N(\nu)]&\ge\E[A_N(E)]
 \ge m_{3,\rho}-\E|A_N(E)-m_{3,\rho}|\notag\\
 &\ge m_{3,\rho}-CN^{-1/6}\sqrt{\log(2N)}\,.
\end{align}

To prove~\eqref{eq:necessary-noise-scale}, suppose that~$\E[S_N(\nu)]\le K\sqrt{\nu}/\log N$. Then
\begin{align}
 K\frac{\sqrt{\nu}}{\log N}
 &\ge \E[S_N(\nu)]\ge c s_{N,\mathsf d}\Pp\big(S_N(\nu)\ge c s_{N,\mathsf d}\big)
 \ge cc's_{N,\mathsf d}\,,\\
 \nu&\ge\left(\frac{cc'}K\right)^2s_{N,\mathsf d}^2(\log N)^2
 =\left(\frac{cc'}K\right)^2
 \begin{cases}
 N^{-1}(\log N)^3&\text{if }\mathsf d=2\,,\\
 N^{-2/\mathsf d}(\log N)^2&\text{if }\mathsf d\ge3\,.
 \end{cases}
\end{align}
Thus, for a fixed~$K$ the assumed upper bound cannot hold for all large~$N$ when~$\nu_N=N^{-\delta}$ and~$\delta\ge\nobreak 2/\mathsf d$. In dimension four, $S_N(\nu_N)\ge cN^{-1/4}$ with probability at least $c'$. For $\delta\ge1/2$, we have $\sqrt{\nu_N}\le N^{-1/4}$, so $S_N(\nu_N)/\sqrt{\nu_N}$ cannot tend to zero in probability. Thus, the range $\delta<1/2$ in Theorem~S2.2 of the higher-dimensional supplement is sharp.

On the line, applying Proposition~\ref{ext:one-dimensional-force-law} to~\eqref{eq:intro-lower} gives
\begin{equation}
 \liminf_{N\to\infty}\sqrt N\,\E[S_N(\nu_N)]\ge
 \lim_{N\to\infty}\E\left[\frac1N\sum_i |Q_i|\right]=\frac{\sqrt{2\pi}}4\,.\qedhere
\end{equation}
\end{proof}

\subsection{Large forces and the nearest neighbor}\label{ssec:force-tails}

In the plane, the typical fluctuation is Gaussian in the limit, yet a single neighbor can account for a large force. At what threshold does this change occur? We first consider dimensions three and higher, where the nearest neighbor already contributes at the scale of the typical fluctuation.

Let~$\mathsf d\ge2$ and fix a finite Lebesgue point~$x$ of~$\rho$. We write
\begin{equation}
 \Pp_x=\Pp(\,\cdot\mid x_i^\circ=x)\,,\quad n=N-1\,,\quad b=b_N\,,\quad
 \lambda=\rho(x)\,,\quad L=\frac1b\max_{j\ne i}|\K(x-x_j^\circ)|\,.
\end{equation}
The event~$\{L\le u\}$ is the event that no other particle lies in the open ball of radius~$(bu)^{-1/(\mathsf d-1)}$ about~$x$. Thus,
\begin{equation}\label{ext:holtsmark-nearest-exact}
 \Pp_x(L>u)=1-\left(1-\int_{B_{(bu)^{-1/(\mathsf d-1)}}(x)}\rho(y)\dd y\right)^n\,.
\end{equation}
We shall need the asymptotic for this probability uniformly in~$N$. Given~$t>0$, put~$r=(btu)^{-1/(\mathsf d-1)}$ and~$p_r=\int_{B_r(x)}\rho$. Since~$\inf_{N\ge2}b_N>0$, Lebesgue differentiation gives
\begin{equation}
 p_r=r^{\mathsf d}\big(|B_1|\lambda+o(1)\big)
 =(btu)^{-\alpha}\big(|B_1|\lambda+o(1)\big)
 \qquad(u\to\infty)
\end{equation}
uniformly for~$N\ge2$ and~$t$ in compact subsets of~$(0,\infty)$. Using~$\sup_{N\ge2}nb^{-\alpha}<\infty$, we obtain
\begin{subequations}\label{eq:force-nearest-asymptotic}
\begin{align}
 0\le np_r-\Pp_x(L>tu)&\le\tbinom n2p_r^2\le C_{x,t}nb^{-\alpha}u^{-2\alpha}\,,\\
 \Pp_x(L>tu)&=nb^{-\alpha}u^{-\alpha}\big(|B_1|\lambda t^{-\alpha}+o(1)\big)\,.
\end{align}
\end{subequations}
The same expansion with~$t$ in the leading term holds along~$N,u\to\infty$ with~$t$ replaced on the left by any~$t_N\to t>0$.

\begin{proposition}[Nearest neighbor in dimension at least three]\label{ext:holtsmark-nearest-neighbor}%
\label{ext:holtsmark-nearest-tail}%
\label{ext:holtsmark-stable-tail}%
\label{ext:holtsmark-nearest-prelimit}%
\label{ext:holtsmark-tail-array-bounds}
Let~$\mathsf d\ge3$ and let~$x_1^\circ,\ldots,x_N^\circ$ be independent with common probability density~$\rho$ on~$\R^{\mathsf d}$. We fix a finite Lebesgue point~$x$ of~$\rho$ and put
\begin{equation}
 \Pp_x=\Pp(\,\cdot\mid x_i^\circ=x)\,,\qquad
 L=b_N^{-1}\max_{j\ne i}|\K(x-x_j^\circ)|\,.
\end{equation}
Then, with~$x$ fixed,
\begin{subequations}\label{ext:holtsmark-nearest-event}
\begin{align}
 \lim_{u\to\infty}\sup_{N\ge2}u^\alpha
 \Pp_x\big(\{|Q_i|>u\}\triangle\{L>u\}\big)&=0\,,\\
 \lim_{u\to\infty}\sup_{N\ge2}
 \left|u^\alpha\Pp_x(|Q_i|>u)-\frac{N-1}{N}|B_1|\rho(x)\right|&=0\,.
\end{align}
\end{subequations}
For the limiting field, at every intensity~$\lambda_0>0$,
\begin{equation}
 \lim_{u\to\infty}u^\alpha\Pp(|H_{\mathsf d,\lambda_0}|>u)=|B_1|\lambda_0\,.
\end{equation}
\end{proposition}
\begin{proof}
We show that the largest summand determines whether the force exceeds $u$,
except when that summand is close to the threshold or when the remaining sum is large.

We write~$\E_x$ for expectation under~$\Pp_x$, and set
\begin{equation}
 n=N-1\,,\qquad b=b_N\,,\qquad\lambda=\rho(x)\,,\qquad
 Z_j=\frac{\K(x-x_j^\circ)-E(x)}b\quad(j\ne i)\,.
\end{equation}
We truncate the centered summands~$Z_j$. In comparing the resulting sum with~$L$, we have to account both for the omission of the tagged particle from the sum and for the fact that~$L$ is defined using the uncentered forces. Indeed,
\begin{equation}
 Q_i=\sum_{j\ne i}Z_j-\frac{E(x)}b\,,\qquad
 \left|L-\max_{j\ne i}|Z_j|\right|\le\frac{|E(x)|}b\,.
\end{equation}
Both corrections are bounded uniformly in~$N$. We fix~$0<\delta<1/4$ and~$0<\eta<\delta/4$, and put~$v=\eta u$. We delete a summand if~$|Z_j|>v$. In what follows, $u$ is sufficiently large depending on~$x,\eta,\delta$ only.

By~\eqref{eq:force-one-source} and the identity~$nb^{-\alpha}=n/N$, we have
\begin{equation}
 \sum_{j\ne i}\Pp_x(|Z_j|>t)\le C_x t^{-\alpha}\qquad(t>0)\,.
\end{equation}
Let~$J_v=\{j\ne i:|Z_j|>v\}$. By independence,
\begin{equation}
 \Pp_x(|J_v|\ge2)\le\sum_{\substack{j<k\\j,k\ne i}}\Pp_x(|Z_j|>v)\Pp_x(|Z_k|>v)
 \le\frac12\left(\sum_{j\ne i}\Pp_x(|Z_j|>v)\right)^2\le C_xv^{-2\alpha}\,.
\end{equation}
To estimate the contribution of the remaining summands, we set~$S=\sum_{j\ne i}Z_j\1_{|Z_j|\le v}$. Since~$\E_x Z_j=0$ and the~$Z_j$ are independent,
\begin{align}
 |\E_x S|&\le\sum_{j\ne i}\E_x[|Z_j|\1_{|Z_j|>v}]
 \le C_x\left(v^{1-\alpha}+\int_v^\infty t^{-\alpha}\dd t\right)\le C_xv^{1-\alpha}\,,\\
 \E_x|S-\E_x S|^2&\le\sum_{j\ne i}\E_x[|Z_j|^2\1_{|Z_j|\le v}]
 \le C_x\int_0^v t^{1-\alpha}\dd t\le C_xv^{2-\alpha}\,.
\end{align}
The same estimates hold for~$S^{(j)}$ obtained by omitting the~$j$th term in~$S$.

If there is no deletion, then~$L\le v+|E(x)|/b<u$ and~$Q_i=S-E(x)/b$. Hence, the probability that there is no deletion and~$|Q_i|>u$ is at most
\begin{equation}
 \Pp_x(|S-\E_x S|>u/2)\le C_x\frac{v^{2-\alpha}}{u^2}
 =C_x\eta^{2-\alpha}u^{-\alpha}\,.
\end{equation}
\par\needspace{9\baselineskip}
Suppose next that exactly one summand, say~$Z_j$, is deleted. On this event, the remainder is~$S^{(j)}$. To estimate the probability that it exceeds~$\delta u$ in magnitude, we retain the condition~$|Z_j|>v$ and drop the restrictions on the other summands. Since~$Z_j$ and~$S^{(j)}$ are independent, summing over the possible choices of~$j$ gives the upper bound
\begin{align}
 \sum_{j\ne i}\Pp_x\big(|Z_j|>v,\ |S^{(j)}|>\delta u\big)
 &=\sum_{j\ne i}\Pp_x(|Z_j|>v)\Pp_x(|S^{(j)}|>\delta u)\notag\\
 &\le C_x v^{-\alpha}\frac{v^{2-\alpha}}{\delta^2u^2}
 =C_x\delta^{-2}\eta^{2-2\alpha}u^{-2\alpha}\,.
\end{align}
Here, we used~$|\E_x S^{(j)}|\le\delta u/2$. On the remaining event with one deletion, $|Z_j|=\max_{k\ne i}|Z_k|$ and~$Q_i=Z_j+S^{(j)}-E(x)/b$. Consequently,
\begin{equation}
 \big||Q_i|-L\big|
 \le\big||Q_i|-|Z_j|\big|+\big||Z_j|-L\big|
 \le\delta u+\frac{2|E(x)|}b\le2\delta u\,.
\end{equation}
The two indicators can therefore differ only if~$(1-2\delta)u<L\le(1+2\delta)u$.

By~\eqref{eq:force-nearest-asymptotic} with~$t=1-2\delta$ and~$t=1+2\delta$,
\begin{align}
 &u^\alpha\Pp_x\big((1-2\delta)u<L\le(1+2\delta)u\big)\notag\\
 &\qquad=\frac nN|B_1|\lambda\big((1-2\delta)^{-\alpha}-(1+2\delta)^{-\alpha}\big)+o(1)\,.
\end{align}
Collecting the estimates for~$|J_v|=0$, $|J_v|=1$, and~$|J_v|\ge2$, we obtain
\begin{align}
 u^\alpha\Pp_x\big(\{|Q_i|>u\}\triangle\{L>u\}\big)
 &\le C_x\eta^{2-\alpha}
 +C_x\big(\delta^{-2}\eta^{2-2\alpha}+\eta^{-2\alpha}\big)u^{-\alpha}\notag\\
 &\quad+u^\alpha\Pp_x\big((1-2\delta)u<L\le(1+2\delta)u\big)\,.
\end{align}
In particular, we must keep~$\eta,\delta$ fixed as we let~$u\to\infty$. Taking the supremum over~$N$ first and using~$n/N\le1$, we conclude that
\begin{align}
 &\limsup_{u\to\infty}\sup_{N\ge2}u^\alpha
 \Pp_x\big(\{|Q_i|>u\}\triangle\{L>u\}\big)\notag\\
 &\qquad\le C_x\eta^{2-\alpha}
 +|B_1|\lambda\big((1-2\delta)^{-\alpha}-(1+2\delta)^{-\alpha}\big)\,.
\end{align}
Since~$\alpha<2$, we may first send~$\eta$ to zero and then~$\delta$ to zero. This proves the first assertion of~\eqref{ext:holtsmark-nearest-event}. For the second, use
\begin{align}
 \left|u^\alpha\Pp_x(|Q_i|>u)-\frac nN|B_1|\lambda\right|
 &\le u^\alpha\Pp_x\big(\{|Q_i|>u\}\triangle\{L>u\}\big)
 +\left|u^\alpha\Pp_x(L>u)-\frac nN|B_1|\lambda\right|
\end{align}
together with~\eqref{eq:force-nearest-asymptotic} at~$t=1$ and the identity~$b^\alpha=N$.

Finally, let~$\lambda>0$ and take for~$\rho$ the uniform probability density on a ball of volume~$1/\lambda$ centered at~$x$. By~\eqref{ext:holtsmark-stable-law},
\begin{equation}
 \int_{\R^{\mathsf d}}\left|\E[e^{i\xi\cdot H_{\mathsf d,\lambda}}]\right|\dd\xi
 =|\mathbb S^{\mathsf d-1}|\int_0^\infty e^{-\kappa_{\mathsf d}\lambda r^\alpha}r^{\mathsf d-1}\dd r<\infty\,.
\end{equation}
By Fourier inversion, the field has a continuous density. In particular, for every fixed~$u>0$ the sphere of radius~$u$ is a null set for its law, so Theorem~\ref{ext:holtsmark-integrable-density} gives
\begin{equation}
 \lim_{N\to\infty}\Pp_x(|Q_i|>u)=\Pp(|H_{\mathsf d,\lambda}|>u)\,.
\end{equation}
It is here that we use the uniformity in~$N$ of~\eqref{ext:holtsmark-nearest-event}. We estimated the tail as~$u\to\infty$ for the finite system, but to compute the tail of the limiting field we must first send~$N$ to infinity. Since~$n=N-1$, we have
\begin{align}
 \left|u^\alpha\Pp(|H_{\mathsf d,\lambda}|>u)-|B_1|\lambda\right|
 &=\lim_{N\to\infty}\left|u^\alpha\Pp_x(|Q_i|>u)-\frac nN|B_1|\lambda\right|\notag\\
 &\le\sup_{N\ge2}\left|u^\alpha\Pp_x(|Q_i|>u)-\frac nN|B_1|\lambda\right|\,.
\end{align}
By~\eqref{ext:holtsmark-nearest-event}, the last expression tends to zero as~$u\to\infty$, as desired.
\end{proof}

The normalization $\kappa_3$ agrees with Chavanis~\cite[Section~2, (10) and (15)]{Chavanis}.
For the physical nearest-neighbor interpretation, see also~\cite[Section~VI, item~4]{VezzaniBarkaiBurioni2019}.

In the plane, we fix a finite Lebesgue point~$x$ with~$\rho(x)>0$ and let~$0<\varepsilon<1$. In the normalization~$|Q_i|=\sqrt{N/\log N}\,|F_i-E(x)|$ of~\eqref{initial-path:initial-force}, the conditional probability~$\Pp_x(L>u\mid |Q_i|>u)$ tends to one uniformly for~$u\ge(1+\varepsilon)\sqrt{\pi\rho(x)\log\log N}$. It tends to zero if~$u\to\infty$ and~$u\le(1-\varepsilon)\sqrt{\pi\rho(x)\log\log N}$. See~\eqref{eq:planar-conditional-neighbor} in Appendix~\ref{app:planar-tails} and Corollary~\ref{ext:critical-force-window}, which locates the transition up to~$o(1)$ in~$u^2/(\pi\rho(x))$.

\subsection{The Holtsmark law at a fixed positive time}\label{ssec:force-positive-time}
At time~$t>0$, the particles are no longer independent. Do we still obtain the joint empirical limit of Theorem~\ref{ext:holtsmark-integrable-density} with~$\rho_\nu^t$ in place of~$\rho$? As we shall see, applying the two-particle estimate of Jiang and Wu directly to a ball of radius~$RN^{-1/3}$ gives too large an error even for the mean number of neighbors. For fixed positive diffusion, we use their estimate~\cite{JW} on the relative entropy of the \emph{full} law of an auxiliary system.

\begin{corollary}[The Holtsmark law at a fixed time]\label{cor:positive-time-holtsmark}
Let~$\mathsf d=3$, assume~\eqref{eq:initial-data-polynomial-gaussian-envelope}, and fix~$\nu>0$ independently of~$N$. For every fixed~$t>0$, put
\begin{equation}
 Q_i^t=N^{1/3}\big(F_i(X(t))-E_\nu^t(x_i^t)\big).
\end{equation}
Then, weakly in probability,
\begin{equation}\label{eq:positive-time-holtsmark}
 \frac1N\sum_{i=1}^N\delta_{(x_i^t,Q_i^t)}
 \longrightarrow
 \rho_\nu^t(x)\dd x\,\law\big(\rho_\nu^t(x)^{2/3}H\big),
\end{equation}
where~$H$ has law~\eqref{eq:unit-Holtsmark}.
\end{corollary}

We write~$f=f_\nu^t$, $\rho=\rho_\nu^t$, $E=E_\nu^t$ and denote the law of all~$N$ phases at time~$t$ by~$\mathcal P_N^t$. By~\cite[Proposition~A.6 and Lemma~A.3, (A.7)]{JW}, $\rho\in L^\infty$. We use
\begin{equation}
 d_{\rm TV}(P,Q)=\sup_A|P(A)-Q(A)|\,,\qquad
 \Ent(P\mid Q)=\int\log\left(\frac{\mathrm dP}{\mathrm dQ}\right)\dd P\quad(P\ll Q)\,,
\end{equation}
with~$\Ent(P\mid Q)=\infty$ otherwise.

To see the difficulty with a direct comparison of the two-particle laws, we count the neighbors of the first particle at distance at most~$RN^{-1/3}$. On a configuration of phases, set
\begin{equation}
 K_N=\sum_{j=2}^N\1_{\{|x_1-x_j|\le RN^{-1/3}\}}\,,\qquad
 D=\{(x_1,v_1,x_2,v_2):|x_1-x_2|\le RN^{-1/3}\}\,.
\end{equation}
If~$\mathcal P_{N,2}^t$ is the two-particle marginal, then by exchangeability
\begin{align}
 \E_{f^{\otimes N}}K_N
 &=(N-1)\int\rho(x)\int_{B_{RN^{-1/3}}(x)}\rho(y)\dd y\dd x
 \le |B_1|R^3\|\rho\|_\infty\,,\\
 \left|\E_{\mathcal P_N^t}K_N-\E_{f^{\otimes N}}K_N\right|
 &=(N-1)\left|\mathcal P_{N,2}^t(D)-f^{\otimes2}(D)\right|\notag\\
 &\le(N-1)d_{\rm TV}(\mathcal P_{N,2}^t,f^{\otimes2})\,.
\end{align}
Applying~\cite[Theorem~2.2, (2.4)]{JW} with~$k=2$, we obtain, for~$0<\varepsilon<1$,
\begin{equation}
 (N-1)d_{\rm TV}(\mathcal P_{N,2}^t,f^{\otimes2})
 \le (N-1)C_{t,\varepsilon}N^{-1+\varepsilon}\le C_{t,\varepsilon}N^\varepsilon\,.
\end{equation}
Even for the mean number of neighbors this estimate gives no error tending to zero. We shall use the following consequence of their proof to couple the full configuration to an independent sample.

\begin{lemma}[Approximation of the joint law]\label{lem:force-entropy-input}
Under the hypotheses of Corollary~\ref{cor:positive-time-holtsmark}, there are a probability law $G_N$ of $N$ phases and an absolutely continuous one-particle probability law $\mu_N$ such that
\begin{equation}\label{eq:force-entropy-input}
 d_{\rm TV}(\mathcal P_N^t,G_N)=o(1),\qquad
 d_{\rm TV}(\mu_N,f)\le\frac1{N+1},\qquad
 \Ent(G_N\mid\mu_N^{\otimes N})=o(N^{1/3}).
\end{equation}
\end{lemma}
\begin{proof}
We fix $T>t$. We take $(d,s)=(3,1)$, $c_{3,1}=1$, and $\sigma=\nu$ in~\cite{JW}. Their hypothesis (2.1) is precisely~\eqref{eq:initial-data-polynomial-gaussian-envelope}. Proposition~A.6 and Lemma~A.3, (A.7), of that work give existence and uniqueness for~\eqref{eq:vpfp} in the class with bounded field on finite intervals and give $\rho\in L^\infty$.

In the notation of~\cite[Section~5.6]{JW}, we have $\lambda_*=1$, $m_*=2$. We choose
\begin{equation}
 b=\tfrac34\,,\qquad p=\tfrac{12}5\,,\qquad \theta=\tfrac45\,,\qquad b_p=\tfrac45\,.
\end{equation}
These choices satisfy
\begin{equation}
 2<\frac{12}5<\frac83=\frac2b\,,\qquad
 3-p=\frac35<\theta<1\,,\qquad
 b=\frac34<b_p=\frac45<\frac56=\frac2p\,.
\end{equation}
Let~$P_N$ and~$\widetilde P_N$ be the path laws on~$[0,T]$ of the original dynamics and of the modified dynamics of~\cite[(3.18)]{JW}, respectively, with the radius of their Proposition~5.11. We denote evaluation at time~$u$ by~$e_u$. By~\cite[(3.19), (6.1)]{JW}, with~$m$ as in~\eqref{eq:initial-data-polynomial-gaussian-envelope}, set
\begin{align}
 M_1&=\frac{m+9}4>3\,,\qquad
 g_u(x,v)=c_g\la x-uv\ra^{-M_1}\la v\ra^{-7}\,,\qquad \int g_u=1\,,\\
 G_N^u&=(e_u)_\#\widetilde P_N\,,\qquad
 \mu_N^u=\frac{N f_\nu^u+g_u}{N+1}\,.
\end{align}
For these laws, we use the total variation estimate in~\cite[Proposition~5.11, (5.41)]{JW} and the entropy estimate in~\cite[p.~33, proof of Theorem~2.1 following (6.7)]{JW}. More precisely, we have
\begin{align}
 d_{\rm TV}(P_N,\widetilde P_N)
 &\le C_T\big(N^{-b_p}+N^{-1}\big)\,,\\
 \sup_{0\le u\le T}\Ent\big(G_N^u\mid(\mu_N^u)^{\otimes N}\big)
 &\le C_T\big(1+N^{1-b_p}\sqrt{\log(eN)}\big)\,.
\end{align}
For~$(d,s)=(3,1)$, the conditioning error in~\cite[(5.41)]{JW} is~$N^{2-d/s}=N^{-1}$. Their total variation norm is twice our distance. The second line holds for the original initial density by the passage to the limit in the smooth approximations in~\cite[Proposition~6.2]{JW}.

We take~$G_N=G_N^t$ and~$\mu_N=\mu_N^t$. Since~$\mathcal P_N^t=(e_t)_\#P_N$, we obtain
\begin{align}
 d_{\rm TV}(\mathcal P_N^t,G_N)
 &=\sup_A\big|P_N(e_t^{-1}(A))-\widetilde P_N(e_t^{-1}(A))\big|\notag\\
 &\le d_{\rm TV}(P_N,\widetilde P_N)\le C_T(N^{-4/5}+N^{-1})=o(1)\,,\\
 d_{\rm TV}(\mu_N,f)&=\frac1{N+1}d_{\rm TV}(g_t,f)\le\frac1{N+1}\,.
\end{align}
For the entropy bound, we need~$b_p>2/3$. Indeed,
\begin{align}
 \frac{\Ent(G_N\mid\mu_N^{\otimes N})}{N^{1/3}}
 &\le C_T\left(N^{-1/3}+N^{2/3-b_p}\sqrt{\log(eN)}\right)\notag\\
 &= C_T\left(N^{-1/3}+N^{-2/15}\sqrt{\log(eN)}\right)\longrightarrow0\,.
\end{align}
The constants may depend on~$\nu$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:positive-time-holtsmark}]
We consider the laws of Lemma~\ref{lem:force-entropy-input}. We explain the power~$1/3$ in~\eqref{eq:force-entropy-input}. Moving one source can cause an arbitrarily large change in the force at a nearby particle. For a bounded Lipschitz test function, we can cap each such change. We shall show in~\eqref{eq:force-source-cost} that the capped changes due to one source sum to at most~$C_\rho N^{1/3}$ over all tagged particles, with probability tending to one.

If~$J$ is the set of positions at which two samples differ, it thus suffices to prove that
\begin{equation}
 \frac{|J|N^{1/3}}N=\frac{|J|}{N^{2/3}}\xrightarrow[N\to\infty]{\Pp}0\,.
\end{equation}
We first construct a coupling for which the entropy estimate gives precisely this convergence.

\emph{A coupling at time~$t$.}
We use Marton's argument~\cite{Marton1986} (see also~\cite[Theorem~1.4 and Proposition~1.9]{GozlanLeonard}). We sample the phases with law~$G_N$ successively, writing~$g_i$ for the conditional density of the~$i$th phase given its predecessors. These densities exist since~$G_N\ll\mu_N^{\otimes N}$ and~$\mu_N$ has a density. Given both samples through step~$i-1$, put~$h_i=\min(g_i,f)$ and~$\delta_i=1-\int h_i=d_{\rm TV}(g_i,f)$. We couple the next two phases by the conditional probability measure
\begin{equation}
 h_i(z)\dd z\,\delta_z(\dd z')+
 \frac{(g_i-h_i)(z)(f-h_i)(z')}{\delta_i}\dd z\dd z'\,,
\end{equation}
omitting the second term if~$\delta_i=0$. Since each remainder has mass~$\delta_i$ and $(g_i-h_i)(f-h_i)=0$ almost everywhere, the two marginals are~$g_i$ and~$f$ and the probability of disagreement is~$\delta_i$. In particular, the second conditional law is always~$f$, so the joint laws of the two samples are~$G_N$ and~$f^{\otimes N}$, respectively.

Let~$X=(x_i)_i$ and~$Y=(y_i)_i$ be the positions in the first and second samples, respectively, and set~$J=\{j:x_j\ne y_j\}$. By the triangle inequality, Pinsker's inequality, Cauchy--Schwarz and the chain rule for relative entropy,
\begin{align}
 \E|J|&\le\sum_i\E\,d_{\rm TV}(g_i,f)
 \le N d_{\rm TV}(\mu_N,f)+\sum_i\sqrt{\tfrac12\E\,\Ent(g_i\mid\mu_N)}\notag\\
 &\le 1+\sqrt{\tfrac N2\Ent(G_N\mid\mu_N^{\otimes N})}
 \,.
\end{align}
Dividing by~$N^{2/3}$ and applying~\eqref{eq:force-entropy-input}, we obtain
\begin{equation}
 \frac{\E|J|}{N^{2/3}}\le N^{-2/3}
 +\left(\frac{\Ent(G_N\mid\mu_N^{\otimes N})}{2N^{1/3}}\right)^{1/2}
 \longrightarrow0\,.
\end{equation}

\emph{Changing the sources.}
The rescaled force exerted by one particle at distance~$r$ has magnitude~$N^{-2/3}r^{-2}$. To test the empirical law against bounded Lipschitz functions, we set~$w_N(r)=\min\{1,N^{-2/3}r^{-2}\}$, with~$w_N(0)=1$. We claim that with probability tending to one,
\begin{equation}\label{eq:force-source-cost}
 \sup_{a\in\R^3}\sum_i w_N(|y_i-a|)\le C_\rho N^{1/3}.
\end{equation}
Indeed, splitting at distance one gives, uniformly in~$a$,
\begin{equation}
 \E w_N(|y_i-a|)
 \le N^{-2/3}\bigg(\|\rho\|_\infty\int_{B_1}|z|^{-2}\dd z+1\bigg)
 = C_0 N^{-2/3}.
\end{equation}
Conditioning on~$y_j$ and using~$e^s\le1+(e-1)s$ on~$[0,1]$, we get
\begin{equation}
 \E\bigg[\exp\bigg(\sum_{i\ne j}w_N(|y_i-y_j|)\bigg)\,\bigg|\,y_j\bigg]
 \le \big(1+(e-1)C_0N^{-2/3}\big)^{N-1}
 \le e^{(e-1)C_0 N^{1/3}}.
\end{equation}
By Markov's inequality and a union bound,
\begin{align}
 &\Pp\left(\max_{1\le j\le N}\sum_{i\ne j}w_N(|y_i-y_j|)>
       (1+(e-1)C_0)N^{1/3}\right)\notag\\
 &\qquad\le N\exp\big(-(1+(e-1)C_0)N^{1/3}+(e-1)C_0 N^{1/3}\big)=Ne^{-N^{1/3}}\,.
\end{align}
We need the estimate even at a point~$a$ chosen as a function of the entire sample. We choose~$y_j$ nearest to~$a$. Then
\begin{equation}
 |y_i-y_j|\le|y_i-a|+|a-y_j|\le2|y_i-a|
 \quad\Longrightarrow\quad w_N(|y_i-a|)\le4w_N(|y_i-y_j|)\,.
\end{equation}
Consequently,
\begin{equation}
 \sup_a\sum_i w_N(|y_i-a|)
 \le4\left(1+\max_{1\le j\le N}\sum_{i\ne j}w_N(|y_i-y_j|)\right),
\end{equation}
which proves~\eqref{eq:force-source-cost}.

We write~$q_i(X)=N^{1/3}(F_i(X)-E(x_i))$ and similarly for~$Y$. For~$i\notin J$, the two centering terms cancel. Thus, for~$\|\Phi\|_\infty,\Lip(\Phi)\le1$ and~$i\notin J$,
\begin{align}
 q_i(X)-q_i(Y)&=N^{-2/3}\sum_{j\in J}\big(\K(y_i-x_j)-\K(y_i-y_j)\big)\,,\\
 |\Phi(x_i,q_i(X))-\Phi(y_i,q_i(Y))|
 &\le \min\{2,|q_i(X)-q_i(Y)|\}\notag\\
 &\le 2\sum_{j\in J}\big(w_N(|y_i-x_j|)+w_N(|y_i-y_j|)\big)\,.
\end{align}
In the last line, we used~$\min\{2,\sum_j s_j\}\le 2\sum_j\min\{1,s_j\}$ for~$s_j\ge0$. Bounding the difference by~$2$ at the remaining particles, we obtain
\begin{align}
 &\bigg|\frac1N\sum_i\big(\Phi(x_i,q_i(X))-\Phi(y_i,q_i(Y))\big)\bigg|\notag\\
 &\quad\le\frac{2|J|}{N}+\frac2N\sum_{i\notin J}\sum_{j\in J}
 \big(w_N(|y_i-x_j|)+w_N(|y_i-y_j|)\big)\notag\\
 &\quad\le\frac{2|J|}{N}+\frac{4|J|}{N}\sup_a\sum_i w_N(|y_i-a|).
\end{align}
We denote the empirical measure of the pairs~$(x_i,q_i(X))$ by~$\Gamma_N(X)$ and similarly for~$Y$. By the preceding estimates and Markov's inequality, for every~$\eta>0$,
\begin{align}
 \Pp\big(d_{\mathrm{BL}}(\Gamma_N(X),\Gamma_N(Y))>\eta\big)
 &\le Ne^{-N^{1/3}}+\frac1\eta\left(\frac2N+\frac{4C_\rho}{N^{2/3}}\right)\E|J|
 \longrightarrow0\,.
\end{align}
In particular, no independence between~$J$ and the event in~\eqref{eq:force-source-cost} is needed. By~\eqref{ext:holtsmark-stable-law} and~\eqref{eq:holtsmark-kappa-three}, $\law(H_{3,\lambda})=\law(\lambda^{2/3}H)$. Since the~$y_i$ are independent with density~$\rho$, we obtain from~\eqref{eq:force-joint-bl}, for the measure~$\Gamma$ on the right-hand side of~\eqref{eq:positive-time-holtsmark},
\begin{equation}
 \Pp\big(d_{\mathrm{BL}}(\Gamma_N(Y),\Gamma)>\eta\big)
 \le\frac1\eta\E[d_{\mathrm{BL}}(\Gamma_N(Y),\Gamma)]\longrightarrow0\,.
\end{equation}
Finally, by~\eqref{eq:force-entropy-input},
\begin{align}
 \mathcal P_N^t\big(d_{\mathrm{BL}}(\Gamma_N,\Gamma)>2\eta\big)
 &\le d_{\rm TV}(\mathcal P_N^t,G_N)+G_N\big(d_{\mathrm{BL}}(\Gamma_N,\Gamma)>2\eta\big)\notag\\
 &\le d_{\rm TV}(\mathcal P_N^t,G_N)
 +\Pp\big(d_{\mathrm{BL}}(\Gamma_N(X),\Gamma_N(Y))>\eta\big)\notag\\
 &\quad+\Pp\big(d_{\mathrm{BL}}(\Gamma_N(Y),\Gamma)>\eta\big)\longrightarrow0\,.
\end{align}
\end{proof}

\begin{remark}
For smooth compactly supported data, one can take~$G_N=\mathcal P_N^t$ and~$\mu_N=f$ directly. To apply Jiang, Qiao, Wu, and Zhang~\cite[Theorem~2.2, (2.5)]{JQWZ}, we first match the coefficient of the force. We set
\begin{equation}
 a=(4\pi)^{-1/2}\,,\qquad
 \widetilde x_i^s=x_i^{as}\,,\qquad
 \widetilde v_i^s=av_i^{as}\,,\qquad
 \widetilde W_i^s=a^{-1/2}W_i^{as}\,.
\end{equation}
By Brownian scaling the~$\widetilde W_i$ are independent standard Brownian motions, and~\eqref{eq:particles} gives
\begin{align}
 \dd\widetilde x_i^s&=av_i^{as}\dd s=\widetilde v_i^s\dd s\,,\\
 \dd\widetilde v_i^s&=a^2 F_i(\widetilde X(s))\dd s+a\sqrt{2\nu}\dd W_i^{as}
 =\frac1{4\pi}F_i(\widetilde X(s))\dd s+\sqrt{2a^3\nu}\dd\widetilde W_i^s\,.
\end{align}
The same scaling in~\eqref{eq:vpfp} gives the density~$\widetilde f^s(x,v)=a^{-3}f_\nu^{as}(x,v/a)$ with the same force coefficient and diffusivity. We denote the law of the rescaled particles by~$\widetilde{\mathcal P}_N^s$. Applying their estimate with~$k=N$ at time~$t/a$ and using invariance of relative entropy under the common invertible change of velocities, we obtain for~$0<\varepsilon<1/3$,
\begin{equation}
 \Ent(\mathcal P_N^t\mid f^{\otimes N})
 =\Ent\big(\widetilde{\mathcal P}_N^{t/a}\mid(\widetilde f^{t/a})^{\otimes N}\big)
 \le C_\varepsilon\big(1+(a/t)^3\big)N^\varepsilon=o(N^{1/3})\,.
\end{equation}
\end{remark}

\section{Short-time deviations from Vlasov characteristics}\label{sec:paths}
For fixed positive diffusivity, we obtain by Corollary~\ref{cor:positive-time-holtsmark} the law of the force fluctuation at a fixed positive time, with the mean field evaluated at the position of the particle. To find the velocity error, we must instead evaluate the mean field along the Vlasov characteristic and integrate the difference of the forces in time. Even if we knew the law of this difference at each time, we would still have to determine how its values at different times are related.

We prove Theorem~\ref{thm:paths} by following the neighbors of a tagged particle for times of order the interparticle distance. Throughout this section and Section~\ref{sec:comparisons}, $\mathsf d=3$, $\ell=N^{-1/3}$, and $\nu=\nu_N\in[0,1]$.
We assume that \eqref{eq:initial-data-polynomial-gaussian-envelope} holds, that the spatial Hessian of~$f^\circ$ is bounded, and that Assumption~\ref{ass:reference} holds uniformly for~$0\le\nu\le1$.
Under the hypotheses of Theorem~\ref{thm:paths}, \eqref{eq:initial-data-polynomial-gaussian-envelope} follows from~\eqref{eq:initial-data-stretched-gaussian-envelope}, since~$\exp(-c|x|^{\gamma_0})\le C_m\la x\ra^{-m}$ for every~$m>3$. The weighted~$W^{4,\infty}$ bound gives the Hessian bound, and Lemma~\ref{lem:reference-gaussian-envelope} and Proposition~\ref{prop:low-dim-reference-regularity} give Assumption~\ref{ass:reference}.

We record a consequence of the hypotheses on~$f^\circ$ which we shall use twice. We fix~$1\le j\le3$ and set~$M=\|\partial_{x_j}^2 f^\circ\|_\infty$. If~$M>0$, then
\begin{align}
 0\le f^\circ(x+s e_j,v)
 &\le f^\circ(x,v)+s\partial_{x_j}f^\circ(x,v)+\tfrac12 Ms^2\qquad(s\in\R)\,,\\
 0&\le\inf_{s\in\R}\left(f^\circ(x,v)+s\partial_{x_j}f^\circ(x,v)+\tfrac12 Ms^2\right)
 =f^\circ(x,v)-\frac{|\partial_{x_j}f^\circ(x,v)|^2}{2M}\,.
\end{align}
Thus,~$|\partial_{x_j}f^\circ|^2\le 2M f^\circ$, also for~$M=0$ since a nonnegative affine function on~$\R$ is constant. By~\eqref{eq:initial-data-polynomial-gaussian-envelope},
\begin{equation}\label{initial-path:initial-derivative-envelope}
 \sup_{x,v}\la v\ra^8\big(f^\circ(x,v)+|\nabla_x f^\circ(x,v)|\big)<\infty\,.
\end{equation}
In particular,
\begin{equation}
 |\rho(x)-\rho(y)|\le |x-y|\int_{\R^3}\sup_z|\nabla_x f^\circ(z,w)|\dd w
 \le C|x-y|\int_{\R^3}\la w\ra^{-8}\dd w\,.
\end{equation}

\subsection{Reduction to free motion and the estimate at the earliest times}
We suppress the force in~\eqref{eq:particles}, keeping the same initial phases and Brownian motions. We write~$Y=(Y_i)_{i=1}^N$ for the resulting positions and~$B_i$ for the error in the impulse,
\begin{equation}
 Y_i(t)=x_i^\circ+tv_i^\circ+\sqrt{2\nu}\int_0^t W_i(s)\dd s\,,\qquad
 B_i(t)=\int_0^t\big(F_i(X(s))-F_i(Y(s))\big)\dd s\,.
\end{equation}
The point of introducing~$Y_i$ is that the paths are independent and, by~\eqref{eq:reference},
\begin{subequations}\label{eq:free-reference-displacement}
\begin{align}
 \bar x_i^t-Y_i(t)&=\int_0^t(t-r)E_\nu^r(\bar x_i^r)\dd r\,,\\
 \sup_{0\le t\le h}|\bar x_i^t-Y_i(t)|&\le\tfrac12 h^2\|E_\nu\|_\infty\qquad(0<h\le T)\,.
\end{align}
\end{subequations}
The difficulty lies in comparing the two empirical forces. For weak convergence of the paths, we can discard a fraction of the particles tending to zero. For the convergence in mean in~\eqref{uniform}, this would leave us with no estimate on the very particles that have undergone the closest encounters. We therefore make two comparisons. In the second, we keep the sign of the force until after time integration, so that we can use the change in velocity to estimate the impulse. Both comparisons are proved in Section~\ref{sec:comparisons}.

\Needspace{16\baselineskip}
\begin{proposition}[Comparison with free trajectories]\label{comp}
Let~$J$ be uniform on~$\{1,\ldots,N\}$ and independent of the initial phases and Brownian motions. We write~$\Pp$ for the joint law including~$J$ and put~$\hmin=N^{-67/100}$.
\begin{enumerate}
\item[(i)] For every~$L,\epsilon>0$,
\begin{align}
 \lim_{N\to\infty}\sup_{\substack{0\le\nu\le1\\0<h\le L\ell\wedge T}}
 \Pp\left(\frac1{h\ell}\int_0^h|F_J(X(t))-F_J(Y(t))|\dd t>\epsilon\right)&=0\,,\label{intforce}\\
 \lim_{N\to\infty}\sup_{\substack{0\le\nu\le1\\0\le t\le L\ell\wedge T}}
 \Pp\left(|F_J(X(t))-F_J(Y(t))|>\epsilon\ell\right)&=0\,.\label{fixedforce}
\end{align}
\item[(ii)] There exist~$0<c_*<1$ and~$C<\infty$, depending only on the initial data, $T$ and the bounds in Assumption~\ref{ass:reference}, such that for~$0\le\nu\le1$ and~$\hmin\le h\le c_*\ell\wedge T$,
\begin{equation}\label{freebound}
 \frac1{h\ell}\E\bigg[\frac1N\sum_i\sup_{0\le t\le h}|B_i(t)|\bigg]
 \le C\big(h/\ell+N^{-1/30}\big)\,.
\end{equation}
\end{enumerate}
\end{proposition}

The times in~\eqref{fixedforce} are deterministic. We will use this estimate at finitely many times and~\eqref{intforce} to control the entire path of the impulse.

In \eqref{uniform}, we take the supremum over arbitrarily small positive times. Below $\hmin$, we compare the interacting force directly with its initial value. The following lemma, proved in Section~\ref{sec:close-pairs}, also gives the estimate needed for Theorem~\ref{thm:tracking-main}. We state it under the weaker assumptions used in its proof.

\Needspace{15\baselineskip}
\begin{lemma}[Small-time tracking in dimension three]\label{lem:three-dimensional-small-time}
Let~$\mathsf d=3$ and~$H_*=N^{-2/3}$. For each~$0<p<3/2$, there exists~$k_p<\infty$ such that the following holds. Let the initial phases be independent with common density~$f^\circ$ satisfying
\begin{equation}
 \|\rho^\circ\|_\infty+\iint(1+|v|)^{k_p}f^\circ(x,v)\dd x\dd v<\infty\,.
\end{equation}
Suppose the prescribed fields in~\eqref{eq:reference} satisfy~$E_\nu^\circ=\K*\rho^\circ$ for~$0\le\nu\le1$ and
\begin{equation}
 \sup_{N\ge2}\ \sup_{\substack{0\le\nu\le1\\0\le t\le H_*\wedge T}}
 \big(\|E_\nu^t\|_\infty+\|D_x E_\nu^t\|_\infty+\|\partial_t E_\nu^t\|_\infty\big)<\infty\,.
\end{equation}
Then, uniformly for~$0\le\nu\le1$,
\begin{equation}\label{eq:three-dimensional-small-time}
 \left\|\sup_{0<h\le H_*\wedge T}\frac{D_N(h)}h\right\|_p
 \le \left\|\frac1N\sum_i\sup_{0<t\le H_*\wedge T}
 \frac{|\Delta x_i(t)|+|\Delta v_i(t)|}{t}\right\|_p
 \le C_pN^{-1/3}\,.
\end{equation}
The constant~$C_p$ depends only on~$p,T$, the density and moment bounds above and the common field bound. Moreover, for every deterministic sequence~$0<h_N=o(H_*)$, with~$A_i$ as in~\eqref{eq:initial-tangent},
\begin{equation}\label{eq:three-dim-individual-initial-tangent}
 \lim_{N\to\infty}\sup_{0\le\nu\le1}
 \frac1\ell\left\|\frac1N\sum_i\sup_{0<t\le h_N}
 \left(\left|\frac{\Delta v_i(t)}{t}-A_i\right|
 +\left|\frac{2\Delta x_i(t)}{t^2}-A_i\right|\right)\right\|_p=0\,.
\end{equation}
\end{lemma}

Under~\eqref{eq:initial-data-polynomial-gaussian-envelope}, the initial velocity has moments of every order, and Assumption~\ref{ass:reference} gives the field bounds. Since
\begin{equation}
 \frac{\hmin}{H_*}=N^{-67/100+2/3}=N^{-1/300}\longrightarrow0\,,
\end{equation}
we may use~\eqref{eq:three-dim-individual-initial-tangent} through~$\hmin$. We return to this estimate in Section~\ref{ssec:initial-prediction}. For weak convergence on the whole scale~$h=O(\ell)$, we need only Proposition~\ref{comp}(i).

\subsection{The limiting paths of a tagged particle}\label{ssec:tagged-limit}
Let~$h=h_N>0$ with~$h/\ell\to\lambda\in[0,\infty)$. We fix~$k\ge0$ and~$u_1,\ldots,u_k\in[0,1]$. We shall observe the force at these times and integrate it over the entire interval. For an integrable field~$U$ on~$[0,1]$ with specified values at the~$u_r$, put
\begin{equation}
 \mathcal J(U)(u)=\left(\int_0^u U(s)\dd s,\int_0^u(u-s)U(s)\dd s\right),\qquad
 \mathcal Y_i(U)=\big(z_i^\circ,\mathcal J(U),(U(u_r))_{r=1}^k\big)\,.
\end{equation}
We use the sum distance~$d$ on~$\R^6\times C([0,1];\R^6)\times(\R^3)^k$, with the path norm following~\eqref{eq:intro-path}. Since~$0\le u-s\le1$ for~$0\le s\le u\le1$,
\begin{align}
 \|\mathcal J(U)-\mathcal J(U')\|_\infty
 &\le \sup_{0\le u\le1}\int_0^u(1+u-s)|U(s)-U'(s)|\dd s\notag\\
 &\le 2\int_0^1|U(s)-U'(s)|\dd s\,.
\end{align}
Thus, an integral estimate suffices for the two paths. We must still estimate the force at the~$u_r$, since uniform convergence of the primitives gives no control of their derivatives at a given time. For instance,
\begin{equation}
 \sup_{0\le u\le1}\left|\int_0^u\cos(ns)\dd s\right|\le\frac1n\longrightarrow0\,,
 \qquad \left.\frac{\dd}{\dd u}\int_0^u\cos(ns)\dd s\right|_{u=0}=1\,.
\end{equation}

\paragraph{The two particle systems.}
We set
\begin{equation}
 G_i(s)=\frac{F_i(X(hs))-E_\nu^{hs}(\bar x_i^{hs})}{\ell}\,.
\end{equation}
The Brownian motions in~\eqref{eq:particles} and~\eqref{eq:reference} cancel. Thus,
\begin{align}
 \frac{\Delta v_i(uh)}{h\ell}&=\int_0^u G_i(s)\dd s\,,\\
 \frac{\Delta x_i(uh)}{h^2\ell}&=\int_0^u\frac{\Delta v_i(sh)}{h\ell}\dd s
 =\int_0^u(u-s)G_i(s)\dd s\,,
\end{align}
so~$Z_{i,h}=\mathcal J(G_i)$.
For the free motion, we center each summand conditionally on~$\mathcal I_i=(z_i^\circ,W_i)$. We denote conditional expectation and probability given~$\mathcal I_i$ by~$\E_i$ and~$\Pp_i$, respectively, and set
\begin{equation}
 D_{ij}(s)=\frac{Y_i(hs)-Y_j(hs)}{\ell}\,,\qquad
 U_i(s)=\sum_{j\ne i}\big(\K(D_{ij}(s))-\E_i[\K(D_{ij}(s))]\big)\,.
\end{equation}

\paragraph{Construction of the limiting field.}
In~\eqref{field}, the kernel is integrable near the origin and square-integrable at infinity. We first define the field at a fixed time, and then construct a version that we can also integrate in time.

Given~$(x,v)$ with density~$f^\circ$, let~$\Pi_x$ have Poisson law of intensity~$\sigma_x(\dd z\dd w)=\dd z\,f^\circ(x,w)\dd w$ and write~$\E_{x,v}$ for conditional expectation given~$(x,v)$. We use one realization of~$\Pi_x$ for all~$s\in[0,1]$. For instance, take a Poisson measure~$\Pi$ of intensity~$\dd z\dd w\dd a$ on~$\R^6\times[0,\infty)$ independent of~$(x,v)$ and set
\begin{equation}
 \Pi_x(B)=\int\1_B(z,w)\1_{\{a\le f^\circ(x,w)\}}\,\Pi(\dd z\dd w\dd a)\,.
\end{equation}
Given~$(x,v)$, the counts on disjoint measurable sets of finite~$\sigma_x$-measure are independent Poisson variables with means
\begin{equation}
 \E_{x,v}[\Pi_x(B)]=\iint_B\int_0^{f^\circ(x,w)}\dd a\dd z\dd w=\sigma_x(B)\,.
\end{equation}
For each~$s$, we translate~$z$ by~$\lambda s(v-w)$. For every nonnegative measurable~$b$,
\begin{equation}\label{eq:moving-source-translation}
 \iint b(z+\lambda s(v-w))\,\sigma_x(\dd z\dd w)
 =\int f^\circ(x,w)\dd w\int b(q)\dd q
 =\rho(x)\int b(q)\dd q\,.
\end{equation}
In particular, writing~$q_s=z+\lambda s(v-w)$, we have
\begin{align}
 \iint_{|q_s|\le1}|\K(q_s)|\dd\sigma_x
 &=4\pi\rho(x)\int_0^1 r^{-2}r^2\dd r=4\pi\rho(x)\,,\\
 \iint_{|q_s|>1}|\K(q_s)|^2\dd\sigma_x
 &=4\pi\rho(x)\int_1^\infty r^{-4}r^2\dd r=4\pi\rho(x)\,.
\end{align}
We therefore define~\eqref{field} on~$|q_s|\le1$ by subtracting the integral against~$\sigma_x$ from the absolutely convergent Poisson sum, and on~$|q_s|>1$ by the~$L^2$ compensated integral~\cite[Proposition~2.7, (12.6) and Proposition~12.4]{LastPenrose}.

For~$0<\epsilon<1<L$, we multiply~$\K$ by a continuous radial cutoff taking values in~$[0,1]$, equal to one on~$\epsilon\le|z|\le L$ and zero for~$|z|\le\epsilon/2$ or~$|z|\ge2L$. We denote the resulting kernel by~$K_{\epsilon,L}$ and set
\begin{equation}
 \F_\lambda^{\epsilon,L}(s)=\iint K_{\epsilon,L}(q_s)\,\widetilde\Pi_x(\dd z\dd w)\,.
\end{equation}
The compensator vanishes by~\eqref{eq:moving-source-translation} and oddness. To contribute at any time in~$[0,1]$, a source must satisfy~$|z|\le2L+\lambda|v-w|$. By~\eqref{eq:initial-data-polynomial-gaussian-envelope},
\begin{align}
 \sigma_x\big(\{(z,w):|z|\le2L+\lambda|v-w|\}\big)
 &=\frac{4\pi}3\int(2L+\lambda|v-w|)^3 f^\circ(x,w)\dd w<\infty\,.
\end{align}
Thus, the cutoff field is almost surely a finite sum of continuous functions on~$[0,1]$. Since it is measurable at each fixed time, approximation of~$s$ by dyadic times gives joint measurability in time and the random inputs.

To remove the cutoffs, we write
\begin{equation}
 \K-K_{\epsilon,L}=K^{\rm in}+K^{\rm out}\,,\qquad
 |K^{\rm in}(z)|\le |z|^{-2}\1_{\{|z|<\epsilon\}}\,,\qquad
 |K^{\rm out}(z)|\le |z|^{-2}\1_{\{|z|>L\}}\,,
\end{equation}
and denote the corresponding compensated integrals by~$\F_\lambda^{\rm in}$ and~$\F_\lambda^{\rm out}$. By Campbell's formula, the isometry for compensated Poisson integrals and~\eqref{eq:moving-source-translation},
\begin{align}
 \E_{x,v}|\F_\lambda^{\rm in}(s)|&\le 2\rho(x)\int|K^{\rm in}(q)|\dd q\le C\epsilon\,,\\
 \E_{x,v}|\F_\lambda^{\rm out}(s)|^2&=\rho(x)\int|K^{\rm out}(q)|^2\dd q\le C/L\,.
\end{align}
It follows that
\begin{equation}
 \sup_{s\le1}\E_{x,v}|\F_\lambda(s)-\F_\lambda^{\epsilon,L}(s)|
 \le C(\epsilon+L^{-1/2})\,.
\end{equation}
In particular, for~$\F_\lambda^n=\F_\lambda^{2^{-n},2^{2n}}$,
\begin{equation}
 \sum_{n=1}^\infty\sup_{0\le s\le1}
 \E_{x,v}|\F_\lambda^{n+1}(s)-\F_\lambda^n(s)|
 \le C\sum_{n=1}^\infty 2^{-n}<\infty\,.
\end{equation}
For each fixed~$s$, the series of differences therefore converges absolutely almost surely, and the~$L^1$ estimate identifies the limit of~$\F_\lambda^n(s)$ with~\eqref{field}. We take this pointwise limit where it exists and zero elsewhere. We thus obtain a jointly measurable version. By Tonelli's theorem and the bounds at radius one,
\begin{equation}
 \E_{x,v}\int_0^1|\F_\lambda(s)|\dd s
 \le 8\pi\rho(x)+(4\pi\rho(x))^{1/2}<\infty\,.
\end{equation}
Consequently,~\eqref{pair} defines continuous paths almost surely. We set
\begin{equation}
 \mathcal Y(U)=\big((x,v),\mathcal J(U),(U(u_r))_{r=1}^k\big)\,.
\end{equation}
If~$U,U'$ are any two jointly measurable versions of~\eqref{field} on the same space, then
\begin{align}
 \E_{x,v}d\big(\mathcal Y(U),\mathcal Y(U')\big)
 &\le 2\int_0^1\E_{x,v}|U(s)-U'(s)|\dd s
     +\sum_{r=1}^k\E_{x,v}|U(u_r)-U'(u_r)|=0\,.
\end{align}
Hence, the paths and the force values at any prescribed finite list of times agree almost surely.

\begin{remark}[Freely moving Poisson sources]\label{rem:moving-poisson-sources}
For the invariance of the law of the Poisson sources under free motion, see~\cite[Proposition~2.2]{NotaVelazquezWinter}. For a potential with a Coulomb tail, Proposition~2.3(iii) there assumes electroneutrality and~$\nabla\phi\in H^s(B_1)$ for some~$s>1/2$. Here,
\begin{equation}
 \int_{B_1}|\K(q)|^2\dd q=4\pi\int_0^1r^{-2}\dd r=\infty\,.
\end{equation}
This is why we use the first absolute moment for the contribution of the closest sources.
\end{remark}

\Needspace{12\baselineskip}
\begin{lemma}[Joint convergence for a tagged particle]\label{lem:tagged-path}
Let~$0\le\nu_N\le1$, $h=h_N>0$, and~$h/\ell\to\lambda\in[0,\infty)$. For each fixed label~$i$ and every finite list of deterministic times~$u_1,\ldots,u_k\in[0,1]$,
\begin{align}
 d\big(\mathcal Y_i(G_i),\mathcal Y_i(U_i)\big)&\longrightarrow0\quad\text{in }P_N\text{-probability}\,,\\
 \law\big(z_i^\circ,Z_{i,h},(G_i(u_r))_{r=1}^k\big)
 &\rightharpoonup\law\big((x,v),(V_\lambda,X_\lambda),(\F_\lambda(u_r))_{r=1}^k\big)\,.
\end{align}
Here,~$(x,v)$ has density~$f^\circ$. Conditionally on~$(x,v)$, the paths and all the force values are obtained from the same~$\Pi_x$ by~\eqref{field}--\eqref{pair}.
\end{lemma}

\begin{proof}
We first replace the interacting force by the centered free force. We then condition on the tagged input to identify the joint law for the free particles, first with cutoffs and then without them. We set~$\lambda_N=h/\ell$ and fix~$L_*>\lambda$. We take~$N$ large enough that~$\lambda_N\le L_*$ and~$h\le 1\wedge T$.

\emph{Reduction to free particles.}
Let~$\rho_Y^t$ denote the common spatial density of the free particles. By independence of the noise and the initial phase and by~\eqref{eq:initial-data-polynomial-gaussian-envelope},
\begin{equation}
 \rho_Y^t(y)=\int_{\R^3}\E\left[f^\circ\left(y-tw-\sqrt{2\nu}\int_0^t W(s)\dd s,w\right)\right]\dd w
 \le C\int_{\R^3}e^{-\kappa|w|^2}\dd w\,.
\end{equation}
Since~$\K(z/\ell)=\ell^2\K(z)$ and~$N\ell^3=1$, for~$t=hs$, we have
\begin{align}
 \ell U_i(s)
 &=\ell^3\sum_{j\ne i}\left(\K(Y_i(t)-Y_j(t))-(\K*\rho_Y^t)(Y_i(t))\right)\notag\\
 &=F_i(Y(t))-\frac{N-1}{N}(\K*\rho_Y^t)(Y_i(t))\,.
\end{align}
Subtracting this identity from the definition of~$\ell G_i(s)$, we obtain
\begin{align}
 \ell\big(G_i(s)-U_i(s)\big)
 &=F_i(X(t))-F_i(Y(t))\notag\\
 &\quad+\frac{N-1}{N}(\K*\rho_Y^t)(Y_i(t))-E_\nu^t(\bar x_i^t)\,.
\end{align}
Proposition~\ref{comp}(i) controls the first line. For the second, we claim that for every tagged input with a continuous Brownian path,
\begin{equation}\label{centering}
 \sup_{0\le t\le h}\left|\frac{N-1}{N}(\K*\rho_Y^t)(Y_i(t))-E_\nu^t(\bar x_i^t)\right|
 \le C\big(N^{-1}+h^2(1+|\log h|)\big)=o(\ell)\,.
\end{equation}

To compare the two convolutions, we must move both the point at which we evaluate the force and the particle exerting it. We take an independent copy of the initial phase and Brownian motion, use it for both~$Y'(t)$ and~$\bar x'{}^t$, and denote expectation with respect to this copy by~$\E'$. We set
\begin{equation}
 a=Y_i(t)-Y'(t)\,,\qquad b=\bar x_i^t-\bar x'{}^t\,,\qquad
 \delta=(1+\|E_\nu\|_\infty)h^2\,.
\end{equation}
By~\eqref{eq:free-reference-displacement} applied to the tagged particle and the independent copy, $|a-b|\le\delta$. With the tagged input fixed, $a$ and~$b$ have densities bounded by~$\|\rho_Y^t\|_\infty$ and~$\|\rho_\nu^t\|_\infty$, respectively. If~$|a|\le2\delta$, then~$|b|\le3\delta$. Otherwise, the segment from~$a$ to~$b$ stays at distance at least~$|a|/2$ from zero. Hence, for~$2\delta<1$,
\begin{align}
 \E'\big[|\K(a)-\K(b)|\1_{\{|a|\le2\delta\}}\big]
 &\le C\int_{|z|\le3\delta}|z|^{-2}\dd z\le C\delta\,,\\
 \E'\big[|\K(a)-\K(b)|\1_{\{|a|>2\delta\}}\big]
 &\le C\delta\,\E'\big[|a|^{-3}\1_{\{|a|>2\delta\}}\big]\notag\\
 &\le C\delta\left(\int_{2\delta}^1\frac{\dd r}{r}+1\right).
\end{align}
Splitting at radius one also, we obtain~$\E'|\K(a)|\le 4\pi\|\rho_Y^t\|_\infty+1$. Thus, uniformly for~$0\le t\le h$,
\begin{align}
 \left|\frac{N-1}{N}(\K*\rho_Y^t)(Y_i(t))-E_\nu^t(\bar x_i^t)\right|
 &=\left|\frac{N-1}{N}\E'\K(a)-\E'\K(b)\right|\notag\\
 &\le N^{-1}\E'|\K(a)|+\E'|\K(a)-\K(b)|\notag\\
 &\le C\big(N^{-1}+h^2(1+|\log h|)\big)\,.
\end{align}
After division by~$\ell$, this is at most~$C_{L_*}(\ell^2+\ell(1+|\log\ell|))$, which proves~\eqref{centering}.

We now use the decomposition of~$\ell(G_i-U_i)$. The path coordinates require an integral estimate, whereas the last~$k$ coordinates require estimates at the prescribed times. Indeed,
\begin{align}
 d\big(\mathcal Y_i(G_i),\mathcal Y_i(U_i)\big)
 &\le 2\int_0^1|G_i(s)-U_i(s)|\dd s+\sum_{r=1}^k|G_i(u_r)-U_i(u_r)|\notag\\
 &\le\frac{2}{h\ell}\int_0^h|F_i(X(t))-F_i(Y(t))|\dd t\notag\\
 &\quad+\frac1\ell\sum_{r=1}^k|F_i(X(hu_r))-F_i(Y(hu_r))|\notag\\
 &\quad+\frac{2+k}{\ell}\sup_{0\le t\le h}
 \left|\frac{N-1}{N}(\K*\rho_Y^t)(Y_i(t))-E_\nu^t(\bar x_i^t)\right|\,.
\end{align}
By exchangeability, each fixed label has the law of the uniform label in Proposition~\ref{comp}. The normalized integral tends to zero in probability by~\eqref{intforce}, as does each summand by~\eqref{fixedforce} with~$t=hu_r$. The last line tends to zero by~\eqref{centering}. This proves the first assertion under~$P_N$.

\emph{Truncation in the instantaneous separation.}
We now condition on~$\mathcal I_i$ and use~$K_{\epsilon,L},K^{\rm in},K^{\rm out}$ in place of~$\K$ in the definition of~$U_i$. We denote the resulting centered sums by~$U_i^{\epsilon,L},U_i^{\rm in},U_i^{\rm out}$, respectively. Given~$\mathcal I_i$, the~$D_{ij}(s)$, $j\ne i$, are independent with common density
\begin{equation}
 z\longmapsto\ell^3\rho_Y^{hs}(Y_i(hs)-\ell z)\le C\ell^3\,.
\end{equation}
For the interior sum, we take absolute values before summation. For the exterior sum, we first use independence to eliminate the cross terms. Thus,
\begin{align}
 \E_i|U_i^{\rm in}(s)|
 &\le 2\sum_{j\ne i}\E_i|K^{\rm in}(D_{ij}(s))|
 \le C(N-1)\ell^3\int_0^\epsilon r^{-2}r^2\dd r\le C\epsilon\,,\\
 \E_i|U_i^{\rm out}(s)|^2
 &\le\sum_{j\ne i}\E_i|K^{\rm out}(D_{ij}(s))|^2
 \le C(N-1)\ell^3\int_L^\infty r^{-4}r^2\dd r\le C/L\,.
\end{align}

Combining these estimates with the corresponding ones for the Poisson field and the bound on~$\mathcal J$, we obtain
\begin{subequations}\label{eq:joint-path-truncation}
\begin{align}
 \E_i d\big(\mathcal Y_i(U_i),\mathcal Y_i(U_i^{\epsilon,L})\big)
 &\le (2+k)\sup_{s\le1}\E_i|U_i(s)-U_i^{\epsilon,L}(s)|
 \le C_k(\epsilon+L^{-1/2})\,,\\
 \E_{x,v}d\big(\mathcal Y(\F_\lambda),\mathcal Y(\F_\lambda^{\epsilon,L})\big)
 &\le (2+k)\sup_{s\le1}\E_{x,v}|\F_\lambda(s)-\F_\lambda^{\epsilon,L}(s)|
 \le C_k(\epsilon+L^{-1/2})\,.
\end{align}
\end{subequations}
The constants are independent of the tagged input. In both estimates, the supremum over time is outside the conditional expectation.

\emph{Poisson convergence with cutoffs.}
We fix~$\mathcal I_i=((x,v),W_i)$ with a continuous path starting at zero, and fix~$\epsilon,L$. In the integral over the input of particle~$j$, change variables according to~$x_j^\circ=x-\ell z$, $v_j^\circ=w$. We obtain
\begin{align}
 D_{ij}(u)&=z+\lambda_N u(v-w)+R_{ij,N}(u)\,,\\
 R_{ij,N}(u)&=\frac{\sqrt{2\nu_N}}{\ell}\int_0^{hu}(W_i(s)-W_j(s))\dd s\,,\\
 \sup_{u\le1}|R_{ij,N}(u)|
 &\le\sqrt2 L_*\left(\sup_{s\le h}|W_i(s)|+\sup_{s\le h}|W_j(s)|\right)
 \longrightarrow0
\end{align}
for almost every pair of paths, using the same Brownian paths for all~$N$.

To keep track of the dependence between observations, we take arbitrary~$\xi_r,\eta_b\in\R^3$ and~$t_b\in[0,1]$, $1\le r\le k$, $1\le b\le m$. For a single source, put
\begin{align}
 a_N&=\sum_{r=1}^k\xi_r\cdot K_{\epsilon,L}(D_{ij}(u_r))
 +\sum_{b=1}^m\eta_b\cdot\int_0^{t_b}K_{\epsilon,L}(D_{ij}(s))\dd s\,,\\
 a(z,w)&=\sum_{r=1}^k\xi_r\cdot K_{\epsilon,L}(z+\lambda u_r(v-w))
 +\sum_{b=1}^m\eta_b\cdot\int_0^{t_b}K_{\epsilon,L}(z+\lambda s(v-w))\dd s\,.
\end{align}
The continuity and boundedness of~$K_{\epsilon,L}$ give~$a_N\to a(z,w)$. We write~$\E_{W_j}$ for integration in the source Brownian path. For~$G(r)=r$ or~$G(r)=e^{ir}-1$, we claim that
\begin{align}
 N\E_i[G(a_N)]
 &=N\ell^3\iint \E_{W_j}[G(a_N)]f^\circ(x-\ell z,w)\dd z\dd w\notag\\
 &\longrightarrow\iint G(a(z,w))\,\sigma_x(\dd z\dd w)\,.\label{bin}
\end{align}
Indeed, the integrand before averaging in~$W_j$ vanishes unless
\begin{equation}
 |z|\le 2L+L_*(|v|+|w|)+\sqrt2 L_*
 \left(\sup_{s\le1}|W_i(s)|+\sup_{s\le1}|W_j(s)|\right).
\end{equation}
The volume of this ball is bounded by~$C_{i,L,L_*}(1+|w|^3+\sup_{s\le1}|W_j(s)|^3)$ for the fixed tagged input. This bound is integrable against~$e^{-\kappa|w|^2}\dd w$ and the Brownian law, by the maximal inequality for Brownian motion. Thus,~\eqref{bin} follows from~\eqref{eq:initial-data-polynomial-gaussian-envelope}, continuity in~$x$ and dominated convergence.

Let~$P_i^{\epsilon,L}(t)=\int_0^t U_i^{\epsilon,L}(s)\dd s$. To see how the centering enters, put~$\zeta_N=\E_i[e^{ia_N}-1]$. By~\eqref{bin}, $\zeta_N=O(N^{-1})$, so
\begin{align}
 (N-1)\big(\log(1+\zeta_N)-i\E_i[a_N]\big)
 &=(N-1)\big(\zeta_N-i\E_i[a_N]\big)+O(N|\zeta_N|^2)\notag\\
 &\longrightarrow\iint(e^{ia}-1-ia)\dd\sigma_x\,.
\end{align}
Consequently, by conditional independence,
\begin{align}
 &\E_i\exp\left(i\sum_{r=1}^k\xi_r\cdot U_i^{\epsilon,L}(u_r)
                  +i\sum_{b=1}^m\eta_b\cdot P_i^{\epsilon,L}(t_b)\right)\notag\\
 &\qquad=\left(1+\E_i[e^{ia_N}-1]\right)^{N-1}\exp\big(-i(N-1)\E_i[a_N]\big)\notag\\
 &\qquad\longrightarrow\exp\left(\iint(e^{ia}-1-ia)\dd\sigma_x\right)\notag\\
 &\qquad=\E_{x,v}\exp\left(i\sum_{r=1}^k\xi_r\cdot\F_\lambda^{\epsilon,L}(u_r)
       +i\sum_{b=1}^m\eta_b\cdot\int_0^{t_b}\F_\lambda^{\epsilon,L}(s)\dd s\right).
\end{align}
For the last equality, the translation in~\eqref{eq:moving-source-translation} gives
\begin{equation}
 \int_0^1\iint |K_{\epsilon,L}(z+\lambda s(v-w))|\dd\sigma_x\dd s
 =\rho(x)\|K_{\epsilon,L}\|_1<\infty\,.
\end{equation}
Thus,~$a\in L^1(\sigma_x)$, and Campbell's formula and Fubini's theorem allow us to take the time integrals inside the compensated integral. The same source~$(z,w)$ enters every term of~$a(z,w)$, so that all the observations use the same realization of~$\Pi_x$.

The exponential formula used here follows directly from the independent Poisson counts~\cite[Definition~3.1]{LastPenrose}. For~$b=\sum_{j=1}^n c_j\1_{B_j}$ with real~$c_j$ and disjoint~$B_j$ of finite intensity,
\begin{align}
 \E_{x,v}\exp\left(i\int b\dd\widetilde\Pi_x\right)
 &=\prod_{j=1}^n\left(e^{-ic_j\sigma_x(B_j)}
   \sum_{m=0}^\infty e^{imc_j}\frac{\sigma_x(B_j)^m}{m!}e^{-\sigma_x(B_j)}\right)\notag\\
 &=\exp\left(\int(e^{ib}-1-ib)\dd\sigma_x\right)\,.
\end{align}
For such simple functions~$b_n\to a$ in~$L^1(\sigma_x)$, the two sides pass to the limit since
\begin{align}
 \E_{x,v}\left|\int (b_n-a)\dd\widetilde\Pi_x\right|
 &\le 2\int|b_n-a|\dd\sigma_x\,,\\
 \int|e^{ib_n}-e^{ia}-i(b_n-a)|\dd\sigma_x
 &\le 2\int|b_n-a|\dd\sigma_x\,.
\end{align}

\emph{Convergence of the paths and removal of the cutoffs.}
It remains to prove tightness of the primitives. By the conditional second moment bound,
\begin{align}
 \E_i\int_0^1|U_i^{\epsilon,L}(s)|^2\dd s
 &\le C(N-1)\ell^3\|K_{\epsilon,L}\|_2^2\le C_{\epsilon,L}\,,\\
 |P_i^{\epsilon,L}(t)-P_i^{\epsilon,L}(s)|
 &\le |t-s|^{1/2}\left(\int_0^1|U_i^{\epsilon,L}(r)|^2\dd r\right)^{1/2},\\
 \Pp_i\left([P_i^{\epsilon,L}]_{C^{1/2}}>M\right)&\le C_{\epsilon,L}/M^2\,.
\end{align}
Since~$P_i^{\epsilon,L}(0)=0$, the Arzel\`a--Ascoli theorem gives tightness in the uniform topology. The vector of the~$k$ force values is tight by the characteristic function calculation with~$m=0$. These give joint tightness. Every subsequential limit has the joint laws computed above at all rational path times~$t_b$ and the prescribed~$u_r$. Since rational evaluations determine a continuous path, this identifies the joint law. Finally,
\begin{equation}
 P\longmapsto\left(P,\int_0^\cdot P(s)\dd s\right)
 \quad\text{is continuous in the uniform norm}\,.
\end{equation}
Thus, for every bounded continuous~$\psi$ we have, for almost every tagged input,
\begin{equation}
 \E_i[\psi(\mathcal Y_i(U_i^{\epsilon,L}))]
 \longrightarrow \E_{x,v}[\psi(\mathcal Y(\F_\lambda^{\epsilon,L}))]\,.
\end{equation}
By bounded convergence, we may average over the tagged input. To remove the cutoffs, fix a bounded~$1$-Lipschitz function~$\psi$. By~\eqref{eq:joint-path-truncation},
\begin{align}
 &\left|\E[\psi(\mathcal Y_i(U_i))]-\E[\psi(\mathcal Y(\F_\lambda))]\right|\notag\\
 &\quad\le 2C_k(\epsilon+L^{-1/2})
 +\left|\E[\psi(\mathcal Y_i(U_i^{\epsilon,L}))]-\E[\psi(\mathcal Y(\F_\lambda^{\epsilon,L}))]\right|\,.
\end{align}
For fixed cutoffs, the last term tends to zero as~$N\to\infty$.
Letting~$\epsilon\downarrow0$ and~$L\uparrow\infty$ then, we obtain
\begin{equation}
 \law(\mathcal Y_i(U_i))\rightharpoonup\law(\mathcal Y(\F_\lambda))\,.
\end{equation}
By the first assertion of the lemma and~$\mathcal J(\F_\lambda)=(V_\lambda,X_\lambda)$, we conclude that
\begin{equation}
 \law(\mathcal Y_i(G_i))\rightharpoonup
 \law\big((x,v),(V_\lambda,X_\lambda),(\F_\lambda(u_r))_{r=1}^k\big)\,.\qedhere
\end{equation}
\end{proof}

\begin{proof}[Proof of~\eqref{onepoint}]
For a single time~$u$, \eqref{eq:moving-source-translation} removes the dependence on~$u$ from the characteristic exponent. For the cutoff kernel the imaginary part vanishes by oddness, so
\begin{equation}
 \E_{x,v}e^{i\xi\cdot\F_\lambda^{\epsilon,L}(u)}
 =\exp\left(-\rho(x)\int_{\R^3}(1-\cos(\xi\cdot K_{\epsilon,L}(q)))\dd q\right)\,.
\end{equation}
On the left, the estimate for the discarded kernels gives
\begin{align}
 \left|\E_{x,v}e^{i\xi\cdot\F_\lambda(u)}-\E_{x,v}e^{i\xi\cdot\F_\lambda^{\epsilon,L}(u)}\right|
 &\le|\xi|\E_{x,v}|\F_\lambda(u)-\F_\lambda^{\epsilon,L}(u)|\notag\\
 &\le C|\xi|(\epsilon+L^{-1/2})\,.
\end{align}
On the right, we use the bound
\begin{equation}
 0\le 1-\cos(\xi\cdot K_{\epsilon,L}(q))\le\min\{2,\tfrac12|\xi|^2|q|^{-4}\}\in L^1(\R^3)\,.
\end{equation}
Hence, dominated convergence and the calculation in~\eqref{ext:holtsmark-cosine-integral}--\eqref{eq:holtsmark-kappa-three} in the proof of Theorem~\ref{ext:holtsmark-integrable-density} give
\begin{equation}
 -\log\E_{x,v}[e^{i\xi\cdot\F_\lambda(u)}]
 =\rho(x)\int_{\R^3}(1-\cos(\xi\cdot\K(q)))\dd q
 =\tfrac4{15}(2\pi)^{3/2}\rho(x)|\xi|^{3/2}\,.\qedhere
\end{equation}
\end{proof}

\subsection{The empirical distribution of the paths}
By exchangeability, we can compute the expectation of an empirical average using just one particle. By Lemma~\ref{lem:tagged-path}, we obtain the limit of this expectation. In the proof of~\eqref{eq:force-bounded-test}, we prescribed the positions of two particles to compute the second moment. Here, we estimate the variance for the free particles by resampling the input of particle $j$, since for each $i\ne j$ this changes only one summand of $U_i$.

\begin{proof}[Proof of~\eqref{eq:critical-weak} and the joint convergence in Theorem~\ref{thm:paths}]
With the notation of Lemma~\ref{lem:tagged-path}, we set
\begin{equation}
 \gamma_N=\frac1N\sum_i\delta_{\mathcal Y_i(G_i)}\,,\qquad
 \gamma=\law(\mathcal Y(\F_\lambda))\,.
\end{equation}
For a bounded Lipschitz function~$g$ on the product space, let~$A_N$ denote its empirical mean for the free particles. By exchangeability and the two assertions of Lemma~\ref{lem:tagged-path},
\begin{align}
 A_N&=\frac1N\sum_i g(\mathcal Y_i(U_i))\,,\qquad
 \E A_N=\E[g(\mathcal Y_1(U_1))]\longrightarrow\int g\dd\gamma\,,\\
 \E\left|\int g\dd\gamma_N-A_N\right|
 &\le\E\big|g(\mathcal Y_1(G_1))-g(\mathcal Y_1(U_1))\big|\longrightarrow0\,.
\end{align}
Indeed, the integrand in the last line is bounded by
\begin{equation}
 \min\big\{2\|g\|_\infty,\Lip(g)\,d\big(\mathcal Y_1(G_1),\mathcal Y_1(U_1)\big)\big\}
 \longrightarrow0\quad\text{in probability}\,.
\end{equation} It remains to bound~$\Var A_N$.

\emph{Resampling one particle.}
We replace~$\mathcal I_j$ by an independent copy~$\mathcal I_j'$ and call the resulting average~$A_N^{(j)}$. The term of index~$j$ changes by at most~$2\|g\|_\infty/N$. For~$i\ne j$, the conditional centering depends only on~$\mathcal I_i$ and remains unchanged. In particular, if a prime denotes the resampled quantities, then
\begin{align}
 U_i(s)-U_i'(s)&=\K(D_{ij}(s))-\K(D_{ij}'(s))\,,\\
 d\big(\mathcal Y_i(U_i),\mathcal Y_i(U_i')\big)&\le 2(B_{ij}+B_{ij}')\,,\\
 B_{ij}&=\int_0^1|\K(D_{ij}(s))|\dd s+\sum_{r=1}^k|\K(D_{ij}(u_r))|\,.
\end{align}
Using both boundedness and Lipschitz continuity of~$g$, we obtain
\begin{equation}
 |A_N-A_N^{(j)}|\le\frac{C_g}{N}\left(1+\sum_{i\ne j}C_{ij}\right),\qquad
 C_{ij}=\min\{1,B_{ij}+B_{ij}'\}\,.
\end{equation}

It is the \emph{bounds}~$C_{ij}$ that are independent given~$\mathcal G_j=\sigma(\mathcal I_j,\mathcal I_j')$. Indeed, the only further input to~$C_{ij}$ is~$\mathcal I_i$. For~$a=Y_j(hs)$, we have
\begin{align}
 \E[|\K(D_{ij}(s))|\mid\mathcal G_j]
 &=\ell^2\int_{\R^3}|y-a|^{-2}\rho_Y^{hs}(y)\dd y\notag\\
 &\le\ell^2\left(4\pi\|\rho_Y^{hs}\|_\infty+1\right)\le C\ell^2\,.
\end{align}
This also holds with~$a=Y_j'(hs)$. Integrating in~$s$ and summing over the prescribed times, we obtain
\begin{equation}
 \E[C_{ij}^2\mid\mathcal G_j]\le \E[C_{ij}\mid\mathcal G_j]
 \le\E[B_{ij}+B_{ij}'\mid\mathcal G_j]\le C_k\ell^2\,.
\end{equation}
Using~$(1+b)^2\le2(1+b^2)$ and separating equal and distinct indices, we find
\begin{align}
 \E[|A_N-A_N^{(j)}|^2\mid\mathcal G_j]
 &\le\frac{2C_g^2}{N^2}\bigg(1+\sum_{i\ne j}\E[C_{ij}^2\mid\mathcal G_j]\notag\\
 &\hspace{27mm}+\sum_{\substack{i,l\ne j\\i\ne l}}
 \E[C_{ij}\mid\mathcal G_j]\E[C_{lj}\mid\mathcal G_j]\bigg)\notag\\
 &\le\frac{C_{g,k}}{N^2}\big(1+N\ell^2+N^2\ell^4\big)\,.
\end{align}
We apply the Efron--Stein inequality~\cite{ES} in its independent-copy form~\cite[Theorem~3.1]{BoucheronLugosiMassart}. Since~$A_N$ is a bounded function of the independent inputs~$\mathcal I_1,\ldots,\mathcal I_N$,
\begin{equation}
 \Var A_N\le\tfrac12\sum_{j=1}^N\E|A_N-A_N^{(j)}|^2
 \le C_{g,k}\big(N^{-1}+\ell^2+N\ell^4\big)\le C_{g,k}N^{-1/3}\,.
\end{equation}

\emph{Bounded continuous test functions.}
Combining the estimates, we have
\begin{equation}
 \E\left|\int g\dd(\gamma_N-\gamma)\right|
 \le\E\left|\int g\dd\gamma_N-A_N\right|+\sqrt{\Var A_N}
 +\left|\E A_N-\int g\dd\gamma\right|\longrightarrow0\,.
\end{equation}
Now, let~$\varphi$ be continuous with~$|\varphi|\le M$. To approximate it from below on the whole product space, put
\begin{equation}
 g_\Lambda(y)=\inf_z\{\varphi(z)+\Lambda d(y,z)\}\qquad(\Lambda>0)\,.
\end{equation}
By the triangle inequality~$g_\Lambda$ is~$\Lambda$-Lipschitz, and~$-M\le g_\Lambda\le\varphi$. We fix~$y$ and~$\delta>0$. We choose~$r>0$ so that~$\varphi(z)\ge\varphi(y)-\delta$ if~$d(y,z)<r$. Splitting the infimum at distance~$r$, we obtain
\begin{equation}
 \min\{\varphi(y)-\delta,\Lambda r-M\}\le g_\Lambda(y)\le\varphi(y)\,,
 \qquad g_\Lambda(y)\uparrow\varphi(y)\quad\text{as }\Lambda\uparrow\infty\,.
\end{equation}
For each fixed~$\Lambda$, by exchangeability and Lemma~\ref{lem:tagged-path},
\begin{equation}
 \E\int(\varphi-g_\Lambda)\dd\gamma_N
 =\E[(\varphi-g_\Lambda)(\mathcal Y_1(G_1))]
 \longrightarrow\int(\varphi-g_\Lambda)\dd\gamma\,.
\end{equation}
Since~$\varphi-g_\Lambda\ge0$, the Lipschitz case and dominated convergence give
\begin{align}
 \E\left|\int\varphi\dd(\gamma_N-\gamma)\right|
 &\le \E\left|\int g_\Lambda\dd(\gamma_N-\gamma)\right|
     +\E\int(\varphi-g_\Lambda)\dd(\gamma_N+\gamma)\,,\\
 \limsup_{N\to\infty}\E\left|\int\varphi\dd(\gamma_N-\gamma)\right|
 &\le 2\int(\varphi-g_\Lambda)\dd\gamma
 \xrightarrow[\Lambda\to\infty]{}0\,.
\end{align}
This proves convergence in~$L^1$, hence in probability, for each bounded continuous test function. Taking test functions of the path alone, we obtain~\eqref{eq:critical-weak}.
\end{proof}

\subsection{Unequal velocity increments at the critical scale}
A single observation of the limiting force cannot distinguish $\lambda>0$
from $\lambda=0$, by~\eqref{onepoint}. We instead subtract the impulses
over the two halves of the interval. The constant part of each distant
particle's force disappears. Its first variation will suffice to show that the
difference has no atom at zero.

\begin{proof}[Proof of Theorem~\ref{thm:paths}(ii)]
Let~$\lambda>0$ and fix a unit vector~$e$. With~$\Delta_\lambda=V_\lambda(1)-2V_\lambda(1/2)$, we have
\begin{equation}
 e\cdot \Delta_\lambda=\int_0^1\omega(u)\,e\cdot\F_\lambda(u)\dd u\,,\qquad
 \omega(u)=\1_{\{u>1/2\}}-\1_{\{u\le1/2\}}\,.
\end{equation}
For a relative velocity~$a$, write
\begin{equation}
 g(z,a)=\int_0^1\omega(u)\,e\cdot\K(z+\lambda ua)\dd u\,.
\end{equation}
For fixed~$a$, the exceptional set~$\{-\lambda u a:0\le u\le1\}$ of~$z$ for which the segment meets the origin has Lebesgue measure zero. We set~$g=0$ there.

\emph{The characteristic function.}
We claim that~$\phi_{x,v}(t)=\E_{x,v}[e^{it e\cdot \Delta_\lambda}]$ satisfies
\begin{equation}\label{four}
 |\phi_{x,v}(t)|=\exp\left(-\iint
       \big(1-\cos(tg(z,v-w))\big)f^\circ(x,w)\dd z\dd w\right).
\end{equation}
We use the cutoffs of Section~\ref{ssec:tagged-limit} and write~$g_{\epsilon,L}$ for the corresponding integral. With $q_u=z+\lambda u(v-w)$, it follows from~\eqref{eq:moving-source-translation} that $\int_0^1\iint |K_{\epsilon,L}(q_u)|\dd\sigma_x\dd u=\rho(x)\|K_{\epsilon,L}\|_1$. Thus, Fubini's theorem and the Poisson exponential formula give
\begin{align}
 \int_0^1\omega(u)e\cdot\F_\lambda^{\epsilon,L}(u)\dd u
 &=\iint g_{\epsilon,L}(z,v-w)\,\widetilde\Pi_x(\dd z\dd w)\,,\\
 \left|\E_{x,v}\exp\left(it\int_0^1\omega(u)e\cdot\F_\lambda^{\epsilon,L}(u)\dd u\right)\right|
 &=\exp\left(-\iint(1-\cos(tg_{\epsilon,L}))\dd\sigma_x\right)\,.
\end{align}
By the second estimate in~\eqref{eq:joint-path-truncation} with~$k=0$, the difference between the left side in the second line and~$|\phi_{x,v}(t)|$ is at most
\begin{equation}
 |t|\int_0^1\E_{x,v}|\F_\lambda^{\epsilon,L}(u)-\F_\lambda(u)|\dd u
 \le C|t|(\epsilon+L^{-1/2})\,.
\end{equation}

For the exponent, we need a bound independent of both cutoffs. We use the first power of the kernel near zero and its square at infinity. Indeed,
\begin{equation}
 1-\cos(a+b)\le|\cos b-\cos(a+b)|+1-\cos b\le |a|+\tfrac12 b^2\,.
\end{equation}
We take~$a$ and~$b$ to be the parts of~$tg_{\epsilon,L}(z,v-w)$ on~$|q_u|\le1$ and~$|q_u|>1$, respectively. Since~$|\omega|=1$, Jensen's inequality for the second part gives
\begin{align}
 0\le 1-\cos(tg_{\epsilon,L}(z,v-w))
 &\le |t|\int_0^1\frac{\1_{\{|q_u|\le1\}}}{|q_u|^2}\dd u
 +\frac{t^2}2\int_0^1\frac{\1_{\{|q_u|>1\}}}{|q_u|^4}\dd u\,.
\end{align}
By Tonelli's theorem and~\eqref{eq:moving-source-translation}, the integral of the right-hand side against~$\sigma_x$ is
\begin{equation}
 4\pi\rho(x)\left(|t|\int_0^1\dd r+\frac{t^2}2\int_1^\infty r^{-2}\dd r\right)
 =4\pi\rho(x)\big(|t|+t^2/2\big)\,.
\end{equation}
For each~$w$, outside the exceptional segment in~$z$ we have~$0<\min_u|q_u|\le\max_u|q_u|<\infty$. Hence,~$g_{\epsilon,L}=g$ there for all sufficiently small~$\epsilon$ and large~$L$. Dominated convergence proves~\eqref{four}.

\emph{Distant sources and decay of the characteristic function.}
For~$r>2\lambda|a|$ and~$\sigma\in\mathbb S^2$, all points on the segment from~$r\sigma$ to~$r\sigma+\lambda a$ have norm at least~$r/2$. Since~$|D^2\K(z)|\le C|z|^{-4}$, uniformly for~$0\le u\le1$, we have
\begin{equation}
 \K(r\sigma+\lambda ua)=\frac{\sigma}{r^2}
 +\frac{\lambda u}{r^3}(I-3\sigma\otimes\sigma)a+O(\lambda^2|a|^2r^{-4})\,.
\end{equation}
Integrating against~$\omega$ cancels the first term. More precisely,
\begin{align}
 \int_0^1\omega(u)\dd u&=0\,,\qquad
 \int_0^1 u\omega(u)\dd u=\int_{1/2}^1u\dd u-\int_0^{1/2}u\dd u=\tfrac14\,,\\
 g(r\sigma,a)&=\frac{\lambda}{4r^3}e\cdot(I-3\sigma\otimes\sigma)a
 +O(\lambda^2|a|^2r^{-4})\,.
\end{align}
This suggests the change of variables~$z=|t|^{1/3}y$ in~\eqref{four}. By evenness of cosine,
\begin{equation}
 \frac{-\log|\phi_{x,v}(t)|}{|t|}
 =\iint\left(1-\cos\big(|t|g(|t|^{1/3}y,v-w)\big)\right)f^\circ(x,w)\dd y\dd w\,.
\end{equation}
For each~$y\ne0$, with~$\hat y=y/|y|$,
\begin{equation}
 |t|g(|t|^{1/3}y,a)\longrightarrow
 b(y,a)\coloneqq\frac{\lambda}{4|y|^3}\,e\cdot(I-3\hat y\otimes\hat y)a\,.
\end{equation}
Fatou's lemma therefore gives
\begin{equation}
 \liminf_{|t|\to\infty}\frac{-\log|\phi_{x,v}(t)|}{|t|}
 \ge \iint \big(1-\cos b(y,v-w)\big)f^\circ(x,w)\dd y\dd w\,.
\end{equation}
To see why this gives decay of the characteristic function, we integrate first
in the radial variable. By~\eqref{ext:holtsmark-cosine-integral} with $p=1$,
\begin{equation}
 \int_0^\infty (1-\cos(c/r^3))r^2\dd r
 =\frac{|c|}{3}\int_0^\infty\frac{1-\cos s}{s^2}\dd s
 =\frac{\pi|c|}{6}.
\end{equation}
The lower bound is therefore
\begin{equation}
 \frac{\pi\lambda}{24}\int_{\R^3}\int_{\mathbb S^2}
 |e\cdot(I-3\sigma\otimes\sigma)(v-w)|\,f^\circ(x,w)\dd\sigma\dd w.
\end{equation}
For $a=v-w\ne0$, the integrand's angular factor is positive on an open set.
If $e\cdot a\ne0$, we take $\sigma\perp e$. Otherwise, we take $\sigma$ with nonzero
projections on both $e$ and $a$. Since $\{w=v\}$ has Lebesgue measure zero,
the lower bound is strictly positive whenever $\rho(x)>0$.

Consequently, for each such~$(x,v)$ there is~$c_{x,v}>0$ such that~$|\phi_{x,v}(t)|\le e^{-c_{x,v}|t|}$ for all sufficiently large~$|t|$. Fourier inversion gives a bounded continuous conditional density for~$e\cdot \Delta_\lambda$. Since~$\rho(x)>0$ almost surely,
\begin{equation}
 \Pp(\Delta_\lambda=0)\le\Pp(e\cdot \Delta_\lambda=0)
 =\iint\Pp(e\cdot \Delta_\lambda=0\mid x,v)f^\circ(x,v)\dd x\dd v=0\,.
\end{equation}

Given~$0<\eta<1$, we choose~$\epsilon>0$ so that~$\Pp(|\Delta_\lambda|>2\epsilon)>1-\eta$. For a continuous path~$(V,X)$, put
\begin{equation}
 \psi_\epsilon(V,X)=\min\left\{1,\left(\frac{|V(1)-2V(1/2)|}{\epsilon}-1\right)_+\right\}.
\end{equation}
By~\eqref{eq:intro-path} and~\eqref{eq:critical-weak},
\begin{align}
 \frac1N\#\left\{i:\frac{|\Delta v_i(h)-2\Delta v_i(h/2)|}{h\ell}>\epsilon\right\}
 &\ge\int\psi_\epsilon\dd\mu_{N,h}\,,\\
 \int\psi_\epsilon\dd\mu_{N,h}
 &\xrightarrow{\Pp}\E[\psi_\epsilon(V_\lambda,X_\lambda)]
 \ge\Pp(|\Delta_\lambda|>2\epsilon)>1-\eta\,.
\end{align}
The strict inequality gives~\eqref{fract}.
\end{proof}

\subsection{The initial force approximation on shorter intervals}\label{ssec:initial-prediction}
We now turn to~$h=o(\ell)$. By Proposition~\ref{comp}(ii), on the portion of this range above~$\hmin$ we need only estimate how much the free force and the reference force change from their initial values. The distinction between~$\log(1/h)$ and~$\log(\ell/h)$ will be important. For instance, if~$h=\ell/\log N$, then
\begin{equation}
 \frac h\ell\log\frac1h=\frac13+\frac{\log\log N}{\log N}\longrightarrow\frac13\,,
 \qquad
 \frac h\ell\log\frac\ell h=\frac{\log\log N}{\log N}\longrightarrow0\,.
\end{equation}
In~\eqref{centering}, the displacement was of order~$h^2$. Here, a free particle with speed of order one moves a distance of order~$h$. We shall see why only separations between~$h$ and~$2\ell$ contribute to the logarithm.

\Needspace{14\baselineskip}
\begin{lemma}[Force increments along independent paths]\label{initial-path:free-increment}
Assume~\eqref{initial-path:initial-derivative-envelope} and~$\E|v_i^\circ|^2<\infty$. Then, uniformly for~$0\le\nu\le1$ and~$0<h\le\ell$,
\begin{equation}\label{initial-path:free-increment-estimate}
 \E\bigg[\frac1N\sum_i\sup_{0\le t\le h}\left|\int_0^t\big(F_i(Y(s))-F_i(X^\circ)\big)\dd s\right|\bigg]
 \le Ch^2\left(1+\log\frac\ell h\right).
\end{equation}
Here,~$C$ depends only on the bound in~\eqref{initial-path:initial-derivative-envelope} and~$\E|v_i^\circ|^2$.

For the reference characteristics, assume~$\E|v_i^\circ|<\infty$ and suppose~$E_\nu,\partial_t E_\nu,D_xE_\nu$ are uniformly bounded on~$[0,T]\times\R^3$ for~$0\le\nu\le1$. Then for~$0\le\nu\le1$ and~$0<h\le T$,
\begin{equation}\label{initial-path:reference-increment}
 \E\bigg[\frac1N\sum_i\sup_{0\le t\le h}\left|\int_0^t\big(E_\nu^s(\bar x_i^s)-E_\nu^\circ(x_i^\circ)\big)\dd s\right|\bigg]
 \le C_T h^2\,.
\end{equation}
Here,~$C_T$ depends only on~$T$, $\E|v_i^\circ|$ and the three field bounds.
\end{lemma}

\begin{proof}
\emph{The distribution at a fixed time.}
We first verify that the independent phases~$(Y_i(s),\dot Y_i(s))$ have a common density~$p=p_s$ satisfying, uniformly for~$0\le s,\nu\le1$,
\begin{equation}\label{initial-path:moment-density}
 \sup_y\int(1+|w|^2)(p+|\nabla_y p|)(y,w)\dd w+
 \iint(1+|w|^2)p(y,w)\dd y\dd w\le C_*\,.
\end{equation}
For a single particle, set~$\eta_s=\sqrt{2\nu}W(s)$ and~$\zeta_s=\int_0^s \eta_r\dd r$. For each realization of the noise, the map from the initial to the free phase has Jacobian one. The map and its inverse are
\begin{equation}
 (y,w)=(x+sv+\zeta_s,v+\eta_s)\,,\qquad (x,v)=(y-s(w-\eta_s)-\zeta_s,w-\eta_s)\,.
\end{equation}
Averaging in the noise, we obtain
\begin{equation}
 p_s(y,w)=\E\big[f^\circ(y-s(w-\eta_s)-\zeta_s,w-\eta_s)\big]\,.
\end{equation}
We can differentiate in~$y$ under the expectation by~\eqref{initial-path:initial-derivative-envelope}. Changing variables~$u=w-\eta_s$ and using that bound again, we find
\begin{align}
 &\sup_y\int(1+|w|^2)(p_s+|\nabla_y p_s|)(y,w)\dd w\notag\\
 &\qquad\le \E\int(1+|u+\eta_s|^2)\sup_z(f^\circ+|\nabla_x f^\circ|)(z,u)\dd u\notag\\
 &\qquad\le C(1+\E|\eta_s|^2)\int_{\R^3}\la u\ra^{-6}\dd u\le C\,.
\end{align}
Here,~$\E|\eta_s|^2=6\nu s$. For the second integral in~\eqref{initial-path:moment-density}, we use the global second moment,
\begin{align}
 \iint(1+|w|^2)p_s(y,w)\dd y\dd w
 &=1+\E|v_i^\circ+\eta_s|^2
 \le 1+2\E|v_i^\circ|^2+12\nu s\,.
\end{align}
Under our standing hypotheses this moment is finite by~\eqref{eq:initial-data-polynomial-gaussian-envelope}, since
\begin{equation}
 \E|v_i^\circ|^2\le C\int_{\R^3}\la x\ra^{-m}\dd x
 \int_{\R^3}|v|^2e^{-\kappa|v|^2}\dd v<\infty\,.
\end{equation}

\Needspace{11\baselineskip}
\emph{The force and its derivative.}
For independent phases~$(y_i,w_i)$ with common density~$p$ satisfying~\eqref{initial-path:moment-density}, we take a smooth radial function~$0\le\chi\le1$ equal to one on~$B_1$ and zero off~$B_2$. We set
\begin{equation}
 \K^{\rm near}(z)=\chi(z/h)\K(z)\,,\qquad J(z)=(1-\chi(z/h))\K(z)\,.
\end{equation}
We claim that, uniformly in~$i$,
\begin{subequations}\label{initial-path:free-iid}
\begin{align}
  \E\left|\frac1N\sum_{j\ne i}\K^{\rm near}(y_i-y_j)\right|&\le Ch\,,\\
  \E\left|\frac1N\sum_{j\ne i}DJ(y_i-y_j)(w_i-w_j)\right|&\le C\left(1+\log\frac\ell h\right).
\end{align}
\end{subequations}
We condition on~$(y_i,w_i)=(y,w)$, writing~$\E_{y,w}$ for this conditional expectation. We set
\begin{equation}
 \rho_p(y)=\int p(y,u)\dd u\,,\qquad j_p(y)=\int u p(y,u)\dd u\,.
\end{equation}
For the first sum, we use
\begin{equation}
 \E_{y,w}\left|\frac1N\sum_{j\ne i}\K^{\rm near}(y-y_j)\right|
 \le\frac{N-1}{N}\int_{|z|\le2h}|z|^{-2}\rho_p(y-z)\dd z
 \le8\pi h\|\rho_p\|_\infty\,.
\end{equation}
In the second sum, the derivative falling on the cutoff is supported on~$h<|z|<2h$, where~$h^{-1}|z|^{-2}\le2|z|^{-3}$. Consequently,~$|DJ(z)|\le C|z|^{-3}\1_{\{|z|>h\}}$. Up to distance~$2\ell$ we again take absolute values term by term. By~\eqref{initial-path:moment-density},
\begin{align}
 &\E_{y,w}\left|\frac1N\sum_{j\ne i}\1_{\{|y-y_j|\le2\ell\}}DJ(y-y_j)(w-w_j)\right|\notag\\
 &\qquad\le C\int_{h<|z|\le2\ell}|z|^{-3}\int |w-u|p(y-z,u)\dd u\dd z\notag\\
 &\qquad\le C(1+|w|)\int_h^{2\ell}\frac{\dd r}{r}
 =C(1+|w|)\log\frac{2\ell}{h}\,.
\end{align}

\emph{The contribution from distances greater than~$2\ell$.}
For~$2\ell<1$, continuing the last estimate up to distance one would cost another~$\log(1/(2\ell))$. Instead, we estimate the conditional mean and the fluctuation about it separately. Since~$h\le\ell$, the remaining sum is
\begin{equation}
 S=\frac1N\sum_{j\ne i}\1_{\{|y-y_j|>2\ell\}}D\K(y-y_j)(w-w_j)\,.
\end{equation}
For the mean, let~$H=w\rho_p-j_p$. By~\eqref{initial-path:moment-density},
\begin{align}
 \|H\|_1&\le\iint(|w|+|u|)p(z,u)\dd u\dd z\le C(1+|w|)\,,\\
 \|\nabla H\|_\infty&\le\sup_z\int(|w|+|u|)|\nabla_zp(z,u)|\dd u\le C(1+|w|)\,.
\end{align}
For every~$r>0$, the spherical mean of~$D\K$ vanishes, since
\begin{equation}
 \int_{\mathbb S^2}D\K(r\sigma)\dd\sigma
 =r^{-3}\left(4\pi I-3\int_{\mathbb S^2}\sigma\otimes\sigma\dd\sigma\right)
 =r^{-3}\left(4\pi I-3\cdot\tfrac{4\pi}3 I\right)=0\,.
\end{equation}
Thus, if~$2\ell<1$, we can subtract~$H(y)$ on the annulus~$2\ell<|z|<1$ to obtain
\begin{align}
 \frac{N}{N-1}\E_{y,w}S
 &=\int_{|z|>2\ell}D\K(z)H(y-z)\dd z\notag\\
 &=\int_{2\ell<|z|<1}D\K(z)\big(H(y-z)-H(y)\big)\dd z
   +\int_{|z|\ge1}D\K(z)H(y-z)\dd z\,,\\
 |\E_{y,w}S|&\le C\|\nabla H\|_\infty\int_{2\ell}^1r^{-3}r\,r^2\dd r+C\|H\|_1
 \le C(1+|w|)\,.
\end{align}
For~$2\ell\ge1$, the bound by~$C\|H\|_1$ suffices.

For the fluctuation, the centered summands are conditionally independent and have mean zero. By~\eqref{initial-path:moment-density},
\begin{align}
 \E_{y,w}|S-\E_{y,w}S|^2
 &\le\frac{N-1}{N^2}\int_{|z|>2\ell}\int
       |D\K(z)(w-u)|^2 p(y-z,u)\dd u\dd z\notag\\
 &\le\frac{C(1+|w|^2)}{N}\int_{2\ell}^\infty r^{-6}r^2\dd r\notag\\
 &\le\frac{C(1+|w|^2)}{N\ell^3}=C(1+|w|^2)\,.
\end{align}
It is here that we use the choice~$\ell=N^{-1/3}$. Combining these estimates, we obtain
\begin{equation}
 \E_{y,w}|S|\le|\E_{y,w}S|+\big(\E_{y,w}|S-\E_{y,w}S|^2\big)^{1/2}\le C(1+|w|)\,.
\end{equation}
Adding the contribution up to distance~$2\ell$ and integrating in~$p(y,w)\dd y\dd w$ proves~\eqref{initial-path:free-iid}, since~$\iint(1+|w|)p(y,w)\dd y\dd w\le (2C_*)^{1/2}$.

\emph{Integration in time.}
We denote by~$F_i^{\rm near}$ and~$F_i^J$ the two parts of~$F_i$ obtained by replacing~$\K$ by~$\K^{\rm near}$ and~$J$, respectively. Since~$Y(0)=X^\circ$, the first bound in~\eqref{initial-path:free-iid} gives
\begin{align}
 &\E\sup_{0\le t\le h}\left|\int_0^t\big(F_i^{\rm near}(Y(s))-F_i^{\rm near}(X^\circ)\big)\dd s\right|\notag\\
 &\qquad\le\int_0^h\left(\E|F_i^{\rm near}(Y(s))|+\E|F_i^{\rm near}(Y(0))|\right)\dd s\le Ch^2\,.
\end{align}
The free positions are continuously differentiable. For the other part, integrating first in~$s$ over~$r\le s\le t$ gives
\begin{align}
 \int_0^t\big(F_i^J(Y(s))-F_i^J(X^\circ)\big)\dd s
 &=\int_0^t\int_0^s\frac{\dd}{\dd r}F_i^J(Y(r))\dd r\dd s\notag\\
 &=\int_0^t(t-r)\frac{\dd}{\dd r}F_i^J(Y(r))\dd r\,.
\end{align}
Thus, by the second bound in~\eqref{initial-path:free-iid},
\begin{align}
 &\E\sup_{0\le t\le h}\left|\int_0^t\big(F_i^J(Y(s))-F_i^J(X^\circ)\big)\dd s\right|\notag\\
 &\qquad\le\int_0^h(h-r)\E\left|\frac1N\sum_{j\ne i}
       DJ(Y_i(r)-Y_j(r))(\dot Y_i(r)-\dot Y_j(r))\right|\dd r\notag\\
 &\qquad\le C\left(1+\log\frac\ell h\right)\int_0^h(h-r)\dd r
 =\tfrac12 Ch^2\left(1+\log\frac\ell h\right).
\end{align}
Adding and averaging over~$i$ proves~\eqref{initial-path:free-increment-estimate}.

For the reference force, by~\eqref{eq:reference},
\begin{equation}
 \sup_{r\le T}\E|\bar v_i^r|\le\E|v_i^\circ|+T\|E_\nu\|_\infty+\sqrt{6T}\,.
\end{equation}
Differentiating the field along the characteristic now, we obtain
\begin{align}
 &\E\sup_{0\le t\le h}\left|\int_0^t\big(E_\nu^s(\bar x_i^s)-E_\nu^\circ(x_i^\circ)\big)\dd s\right|\notag\\
 &\qquad\le\int_0^h\int_0^s\big(\|\partial_rE_\nu^r\|_\infty
      +\|D_xE_\nu^r\|_\infty\E|\bar v_i^r|\big)\dd r\dd s
 \le C_T h^2\,.
\end{align}
Averaging over~$i$, we obtain~\eqref{initial-path:reference-increment}.
\end{proof}

\begin{remark}[Stopping the Brownian motions]\label{rem:stopped-free-noise}
Let~$\tau$ be a stopping time for the canonical Brownian filtration and put~$\tau_i=\tau(W_i)$. We estimate~\eqref{initial-path:free-increment-estimate} holds with the same constant if we replace each~$Y_i$ by
\begin{equation}
 Y_i^\tau(t)=x_i^\circ+tv_i^\circ+\sqrt{2\nu}\int_0^t W_i(r\wedge\tau_i)\dd r\,.
\end{equation}
Indeed, the stopped paths are independent and identically distributed and independent of the initial phases. By optional stopping applied to~$|W_i(s)|^2-3s$,
\begin{equation}
 \E|\sqrt{2\nu}\,W_i(s\wedge\tau_i)|^2=6\nu\,\E[s\wedge\tau_i]\le6\nu s\,.
\end{equation}
Thus, the change of variables giving~\eqref{initial-path:moment-density} yields the same bounds. We can apply~\eqref{initial-path:free-iid} at each time and integrate as before, since~$\dot Y_i^\tau$ is continuous.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:paths}(i)]
The cancellation of the noises gives the identity
\begin{align}
 \Delta v_i(t)-tA_i
 &=B_i(t)+\int_0^t \big(F_i(Y(s))-F_i(X^\circ)\big)\dd s\notag\\
 &\hspace{15mm}-\int_0^t\big(E^s_\nu(\bar x_i^s)-E^\circ_\nu(x_i^\circ)\big)\dd s\,.
\end{align}
By~\eqref{freebound}, \eqref{initial-path:free-increment-estimate}, and~\eqref{initial-path:reference-increment}, for~$\hmin\le h\le c_*\ell$ and~$N$ large enough that~$c_*\ell\le T$,
\begin{align}
 &\E\left[\frac1N\sum_i\sup_{0\le t\le h}|\Delta v_i(t)-tA_i|\right]\notag\\
 &\qquad\le Ch\ell\left(\frac h\ell+N^{-1/30}\right)
 +Ch^2\left(1+\log\frac\ell h\right)+C_T h^2\,.\label{eq:undivided-velocity-error}
\end{align}
Since~$Q_i=A_i/\ell$, we can divide by~$t\ell$ on the upper half of this interval to obtain
\begin{align}
 \E\bigg[\frac1N\sum_i\sup_{h/2<t\le h}
 \bigg|\frac{\Delta v_i(t)}{t\ell}-Q_i\bigg|\bigg]
 &\le\frac2{h\ell}\E\left[\frac1N\sum_i\sup_{0\le t\le h}|\Delta v_i(t)-tA_i|\right]\notag\\
 &\le C\left[\frac h\ell\left(1+\log\frac\ell h\right)+N^{-1/30}\right].
 \label{eq:half-interval}
\end{align}

\emph{The supremum down to time zero.}
We write~$b_i(t)=|\Delta v_i(t)/(t\ell)-Q_i|$. By~\eqref{eq:three-dim-individual-initial-tangent} with~$p=1$ and~$\hmin=o(N^{-2/3})$,
\begin{equation}
 \E\left[\frac1N\sum_i\sup_{0<t\le\hmin}b_i(t)\right]
 =\frac1\ell\E\left[\frac1N\sum_i\sup_{0<t\le\hmin}
 \left|\frac{\Delta v_i(t)}t-A_i\right|\right]=\frac{o(N^{-1/3})}{\ell}=o(1)\,.
\end{equation}
This suffices for the velocity estimate if~$h_N\le\hmin$. Otherwise, put
\begin{equation}
 q=\frac{h_N}{\ell}\,,\qquad
 K=\left\lfloor\log_2\frac{h_N}{\hmin}\right\rfloor,\qquad h_k=2^{-k}h_N\quad (0\le k\le K)\,.
\end{equation}
Since~$h_K/2<\hmin\le h_K$, we have
\begin{align}
 \sup_{0<t\le h_N}b_i(t)
 &\le\sup_{0<t\le\hmin}b_i(t)+\sum_{k=0}^K\sup_{h_k/2<t\le h_k}b_i(t)\,.
\end{align}
For large~$N$, we have~$q\le c_*$, so~\eqref{eq:half-interval} applies to every term of the sum. Using~$\sum_{k\ge0}2^{-k}=\sum_{k\ge0}k2^{-k}=2$ and~$K+1\le 1+\log_2(\ell/\hmin)$, we find
\begin{align}
 \E\left[\frac1N\sum_i\sup_{0<t\le h_N}b_i(t)\right]
 &\le o(1)+Cq\sum_{k=0}^K2^{-k}\left(1+\log\frac1q+k\log2\right)
       +C(K+1)N^{-1/30}\notag\\
 &\le o(1)+2Cq\left(1+\log\frac1q+\log2\right)
       +C'N^{-1/30}\log N\longrightarrow0\,.
\end{align}
For the position error, we have, for each label,
\begin{align}
 \frac{2\Delta x_i(t)}{t^2\ell}-Q_i
 &=\int_0^t\frac{2s}{t^2}\left(\frac{\Delta v_i(s)}{s\ell}-Q_i\right)\dd s\,,\\
 \sup_{0<t\le h_N}\left|\frac{2\Delta x_i(t)}{t^2\ell}-Q_i\right|
 &\le\sup_{0<s\le h_N}b_i(s)\,,
\end{align}
since~$\int_0^t 2s/t^2\dd s=1$. This proves~\eqref{uniform}.

\emph{The path law and the average error.}
We write~$h=h_N$ and set
\begin{equation}
 \mu_N=\frac1N\sum_i\delta_{Q_i}\,,\qquad M_N=\frac1N\sum_i|Q_i|\,,\qquad
 \mathcal E_{N,h}=\frac1N\sum_i\|Z_{i,h}-\T(Q_i)\|_\infty\,.
\end{equation}
By~\eqref{eq:intro-path} and the position estimate just proved,
\begin{align}
 \|Z_{i,h}-\T(Q_i)\|_\infty
 &\le\sup_{0<u\le1}\left(u b_i(uh)+\frac{u^2}2
 \left|\frac{2\Delta x_i(uh)}{(uh)^2\ell}-Q_i\right|\right)
 \le\tfrac32\sup_{0<t\le h} b_i(t)\,.
\end{align}
Thus,~$\E \mathcal E_{N,h}\to0$. The measure~$N^{-1}\sum_i\delta_{(Z_{i,h},\T(Q_i))}$ couples~$\mu_{N,h}$ and~$\T_\#\mu_N$. Since~$\|\T(q)-\T(q')\|_\infty=\tfrac32|q-q'|$ and~$\law(Q)=\mathcal H_\rho$,
\begin{align}
 W_1(\mu_{N,h},\law(\T(Q)))
 &\le W_1(\mu_{N,h},\T_\#\mu_N)+W_1(\T_\#\mu_N,\T_\#\mathcal H_\rho)\notag\\
 &\le \mathcal E_{N,h}+\tfrac32 W_1(\mu_N,\mathcal H_\rho)\,.
\end{align}
For~$R_N$, the reverse triangle inequality gives
\begin{align}
 \left|\frac{R_N(t)}\ell-\left(1+\frac t2\right)M_N\right|
 &\le\frac1N\sum_i\left(b_i(t)+\frac t2\left|\frac{2\Delta x_i(t)}{t^2\ell}-Q_i\right|\right),\\
 \sup_{0<t\le h}\left|\frac{R_N(t)}{\ell}-m_{3,\rho}\right|
 &\le\left(1+\frac h2\right)\frac1N\sum_i\sup_{0<t\le h} b_i(t)
   +|M_N-m_{3,\rho}|+\frac h2 M_N\,.
\end{align}
To pass to the limit, it suffices to use Theorem~\ref{ext:holtsmark-integrable-density}. Indeed,
\begin{equation}
 \int_{\R^3}\rho^{5/3}\le\|\rho\|_\infty^{2/3}\int_{\R^3}\rho<\infty\,.
\end{equation}
Since~$q\mapsto|q|$ is~$1$-Lipschitz, by~\eqref{ext:holtsmark-empirical-Wp} with~$p=1$,
\begin{align}
 \E|M_N-m_{3,\rho}|
 &=\E\left|\int |q|\dd(\mu_N-\mathcal H_\rho)(q)\right|
 \le\E[W_1(\mu_N,\mathcal H_\rho)]\longrightarrow0\,,\\
 h\,\E M_N&\le h\big(m_{3,\rho}+\E|M_N-m_{3,\rho}|\big)\longrightarrow0\,.
\end{align}
Taking expectations in the estimates for~$W_1$ and~$R_N$ proves~\eqref{eq:path-R}.
\end{proof}

There is a quantitative consequence of~\eqref{eq:undivided-velocity-error}. In the proof of~\eqref{uniform}, we had to divide by the elapsed time~$t$ even when~$t$ was much smaller than~$h$. For the rescaled paths, we divide by~$h$ throughout~$[0,h]$, so we can use~\eqref{eq:undivided-velocity-error} on a single interval.

\Needspace{19\baselineskip}
\begin{corollary}[Quantitative estimates on shorter intervals]\label{cor:quantitative-path}
Let~$c_*\in(0,1)$ be as in Proposition~\ref{comp}(ii) and put
\begin{equation}
 r_N(h)=\frac h\ell\left(1+\log\frac\ell h\right)\,,\qquad
 Z_i=Z_{i,h}=(Z_i^v,Z_i^x)\,.
\end{equation}
There exist~$C,N_0<\infty$, depending only on the initial data, $T$ and the bounds in Assumption~\ref{ass:reference}, such that for
\begin{equation}
 N\ge N_0\,,\qquad 0\le\nu\le1\,,\qquad N^{-67/100}=\hmin\le h\le c_*\ell\,,
\end{equation}
we have
\begin{align}
 \E\left[\frac1N\sum_i\|Z_i-\T(Q_i)\|_\infty\right]
 +\E\left|\frac{D_N(h)}{h\ell}-m_{3,\rho}\right|
 &\le C\big(r_N(h)+N^{-1/30}\big)\,,\label{initial-path:benchmark-error}\\
 \E[W_1(\mu_{N,h},\T_\#\mathcal H_\rho)]
 &\le C\big(r_N(h)+N^{-1/78}\big)\,.\label{ext:holtsmark-first-path-convergence}
\end{align}
Moreover,
\begin{align}
 \E\left[\sup_{0\le u\le1}\left|\frac1N\sum_i|Z_i^v(u)|-u m_{3,\rho}\right|\right]
 &\le C\big(r_N(h)+N^{-1/30}\big)\,,\\
 \E\left[\sup_{0\le u\le1}\left|\frac1N\sum_i|Z_i^x(u)|-\tfrac12 u^2m_{3,\rho}\right|\right]
 &\le C\big(r_N(h)+N^{-1/30}\big)\,.
\end{align}
In particular, for fixed~$c_0>0$ and~$h=c_0\ell/\sqrt{\log N}$, all four right-hand sides are bounded by~$C_{c_0}(1+\log\log N)/\sqrt{\log N}$ for~$N$ sufficiently large.
\end{corollary}

\begin{proof}
We choose~$N_0$ large enough that~$N^{101/300}\ge1/c_*$ and~$c_*\ell\le T$ for~$N\ge N_0$. Then~$\hmin\le c_*\ell\le T$. With~$d_i=\sup_{0\le u\le1}|Z_i^v(u)-uQ_i|$, we obtain from~\eqref{eq:undivided-velocity-error}
\begin{align}
 \E\left[\frac1N\sum_i d_i\right]
 &=\frac1{h\ell}\E\left[\frac1N\sum_i\sup_{0\le t\le h}|\Delta v_i(t)-tA_i|\right]\notag\\
 &\le C\left(\frac h\ell+N^{-1/30}\right)+Cr_N(h)+C_T\frac h\ell
 \le C'\big(r_N(h)+N^{-1/30}\big)\,.
\end{align}
Integrating once more, we obtain
\begin{align}
 Z_i^x(u)-\tfrac12u^2Q_i&=\int_0^u\big(Z_i^v(s)-sQ_i\big)\dd s\,,\\
 \sup_{0\le u\le1}|Z_i^x(u)-\tfrac12u^2Q_i|&\le d_i\,,\\
 \E\mathcal E_{N,h}
 =\E\left[\frac1N\sum_i\|Z_i-\T(Q_i)\|_\infty\right]
 &\le 2\E\left[\frac1N\sum_i d_i\right]\le C\big(r_N(h)+N^{-1/30}\big)\,.
\end{align}

We next estimate the error in replacing the initial empirical law by its limit. We recall that~$\rho$ is Lipschitz by~\eqref{initial-path:initial-derivative-envelope}. In Corollary~\ref{ext:holtsmark-holder-rate}, we therefore take~$\mathsf d=3$ and~$\beta=1$, so that
\begin{equation}
 t_N=N^{-1/6}\sqrt{\log(2N)}\,,\qquad
 a_0=\min\{1/3,1/2-1/3\}=1/6\,,\qquad
 \frac{a_0}{1+\mathsf d(\mathsf d+1)}=\frac1{78}\,.
\end{equation}
In particular, by~\eqref{ext:holtsmark-holder-tagged} and~\eqref{eq:quantitative-empirical-Holtsmark}, respectively,
\begin{equation}
 \E|M_N-m_{3,\rho}|\le Ct_N\,,\qquad
 \E[W_1(\mu_N,\mathcal H_\rho)]\le C\big(t_N+N^{-1/78}\big)\,.
\end{equation}
Since~$t_N=o(N^{-1/30})$, the coupling used in the proof of~\eqref{eq:path-R} yields
\begin{align}
 \E[W_1(\mu_{N,h},\T_\#\mathcal H_\rho)]
 &\le \E\mathcal E_{N,h}+\tfrac32\E[W_1(\mu_N,\mathcal H_\rho)]\notag\\
 &\le C\big(r_N(h)+N^{-1/30}+t_N+N^{-1/78}\big)
 \le C'\big(r_N(h)+N^{-1/78}\big)\,.
\end{align}
This proves~\eqref{ext:holtsmark-first-path-convergence}. For the averages of the lengths of the two components, only the first moment of the empirical law enters. Indeed, for each~$u\in[0,1]$,
\begin{align}
 \left|\frac1N\sum_i|Z_i^v(u)|-u m_{3,\rho}\right|
 &\le \mathcal E_{N,h}+u|M_N-m_{3,\rho}|\,,\\
 \left|\frac1N\sum_i|Z_i^x(u)|-\tfrac12u^2 m_{3,\rho}\right|
 &\le \mathcal E_{N,h}+\tfrac12u^2|M_N-m_{3,\rho}|\,.
\end{align}
Taking the supremum before expectation bounds each error by
\begin{equation}
 \E\mathcal E_{N,h}+\E|M_N-m_{3,\rho}|
 \le C\big(r_N(h)+N^{-1/30}+t_N\big)\le C'\big(r_N(h)+N^{-1/30}\big)\,.
\end{equation}

For~$D_N(h)$, we must account for the different normalizations of the two components. By~\eqref{eq:undivided-tracking} and~\eqref{eq:intro-path},
\begin{align}
 \frac{D_N(h)}{h\ell}&=\sup_{0\le u\le1}\frac1N\sum_i\big(|Z_i^v(u)|+h|Z_i^x(u)|\big)\,,\\
 \sup_{0\le u\le1}(u+hu^2/2)M_N&=(1+h/2)M_N\,.
\end{align}
Since~$h\le1$, we have
\begin{align}
 \left|\frac{D_N(h)}{h\ell}-(1+h/2)M_N\right|
 &\le\frac1N\sum_i\sup_{0\le u\le1}
 \left(|Z_i^v(u)-uQ_i|+h|Z_i^x(u)-\tfrac12u^2Q_i|\right)\notag\\
 &\le \mathcal E_{N,h}\,.
\end{align}
Consequently, since~$h\le h/\ell\le r_N(h)$,
\begin{align}
 \E\left|\frac{D_N(h)}{h\ell}-m_{3,\rho}\right|
 &\le \E\mathcal E_{N,h}+\E|M_N-m_{3,\rho}|+\tfrac h2\E M_N\notag\\
 &\le C\big(r_N(h)+N^{-1/30}\big)+Ct_N+\tfrac h2(m_{3,\rho}+Ct_N)\notag\\
 &\le C'\big(r_N(h)+N^{-1/30}\big)\,.
\end{align}
Together with the estimate for~$\E\mathcal E_{N,h}$ this proves~\eqref{initial-path:benchmark-error}.

When~$h=c\ell$ with~$0<c\le c_*$ fixed, $r_N(h)=c(1+\log(1/c))$ is independent of~$N$. Thus, these bounds alone give no convergence of first moments on the critical time scale. For~$h=c_0\ell/\sqrt{\log N}$,
\begin{align}
 \frac h{\hmin}&=\frac{c_0N^{101/300}}{\sqrt{\log N}}\longrightarrow\infty\,,\qquad
 \frac h\ell=\frac{c_0}{\sqrt{\log N}}\longrightarrow0\,,\\
 r_N(h)&=\frac{c_0}{\sqrt{\log N}}\left(1-\log c_0+\tfrac12\log\log N\right)\,.
\end{align}
The last assertion follows since~$N^{-1/30}+N^{-1/78}=o(1/\sqrt{\log N})$.
\end{proof}

\Needspace{12\baselineskip}
\begin{remark}[The undivided tracking error on shrinking intervals]\label{rem:smaller-normalizations}
For every deterministic sequence~$0<h_N=o(\ell)$, we have, uniformly for~$0\le\nu\le1$,
\begin{equation}\label{eq:uniform-undivided-short}
 \E\left[\sup_{0<s\le h_N}
 \left|\frac{D_N(s)}{s\ell}-m_{3,\rho}\right|\right]\longrightarrow0\,.
\end{equation}
Indeed, by~\eqref{eq:undivided-tracking} and~$m_{3,\rho}>0$,
\begin{align}
 \left|\frac{D_N(s)}{s\ell}-m_{3,\rho}\right|
 &=\left|\sup_{0<t\le s}\frac ts\frac{R_N(t)}\ell
      -\sup_{0<t\le s}\frac ts m_{3,\rho}\right|\notag\\
 &\le\sup_{0<t\le s}\frac ts\left|\frac{R_N(t)}\ell-m_{3,\rho}\right|
 \le\sup_{0<t\le h_N}\left|\frac{R_N(t)}\ell-m_{3,\rho}\right|
 \qquad(0<s\le h_N)\,.
\end{align}
Taking the supremum over~$s$ and then the expectation, we obtain~\eqref{eq:uniform-undivided-short} by~\eqref{eq:path-R}. In particular, no lower bound on~$h_N$ is needed.

For a smaller normalization~$0<b_N=o(\ell)$, take~$h=h_N$ and fix~$L>0$. For all sufficiently large~$N$, we have~$Lb_N/\ell\le m_{3,\rho}/2$, so
\begin{align}
 P_N\left(\frac{D_N(h)}{hb_N}\le L\right)
 &\le \frac{2}{m_{3,\rho}}\E\left|\frac{D_N(h)}{h\ell}-m_{3,\rho}\right|\longrightarrow0\,,\\
 \frac{\E D_N(h)}{hb_N}&=\frac{\ell}{b_N}\big(m_{3,\rho}+o(1)\big)\longrightarrow\infty\,.
\end{align}
For every~$\beta>1/3$, taking~$h=N^{-\beta}=o(\ell)$ yields the same divergences in probability and in expectation for the supremum on the left of
\begin{equation}
 \frac1{b_N}\sup_{N^{-\beta}\le t\le T}\frac{D_N(t)}t
 \ge\frac{D_N(N^{-\beta})}{N^{-\beta}b_N}\,.
\end{equation}
On the interval~$\hmin\le h\le c_*\ell$, we obtain from~\eqref{initial-path:benchmark-error} the quantitative estimate, valid for every deterministic~$b_N>0$,
\begin{equation}
 \E\left|\frac{D_N(h)}{hb_N}-m_{3,\rho}\frac{\ell}{b_N}\right|
 =\frac{\ell}{b_N}\E\left|\frac{D_N(h)}{h\ell}-m_{3,\rho}\right|
 \le C\frac{\ell}{b_N}\big(r_N(h)+N^{-1/30}\big)\,.
\end{equation}
\end{remark}

\section{Comparison with free trajectories}\label{sec:comparisons}\label{sec:short-time-comparison}
We prove Proposition~\ref{comp}, which we used in the proof of Theorem~\ref{thm:paths} to compare the interacting and free trajectories. When two particles pass very close to one another, each may exert a large force on the other for a short time. Even if we discard the two particles of this pair, we still have to estimate their effect on the motion of the others.

For part~(i), we first set aside the endpoints of the pairs which come close or exert a large integrated force along their free trajectories. We add any particle that subsequently approaches one of them along the interacting trajectories and repeat this procedure. We will show that only a vanishing fraction of the particles is thereby discarded, even when the time interval is a large fixed multiple of~$\ell$.

For part~(ii), we also need the impulse on the discarded particles themselves. Here, we work on a shorter interval and group the particles according to their encounters. We keep the sign of the force until after integration in time, so that we can estimate the impulse by the change in velocity. To sum these estimates, we shall count the possible groups containing a given pair, keeping the two free trajectories of that pair fixed.

\subsection{Energy and the contribution of exceptional particles}\label{ssec:energy-free}
We first estimate the energy of the entire system. We give the estimate in all dimensions~$\mathsf d\ge3$. The same cancellation of internal work will then allow us to follow a group of particles subject to the forces exerted by the other particles.

\Needspace{19\baselineskip}
\begin{lemma}[Energy and global trajectories]\label{lem:energy}
Let~$\mathsf d\ge3$, $0\le\nu\le1$, and~$Z_N=(x_i,v_i)_{i=1}^N$. For a pair potential~$V$, put
\begin{equation}\label{eq:full-energy}
 \mathsf H=\frac1{2N}\sum_i|v_i|^2+\frac1{N^2}\sum_{i<j}V(x_i-x_j)\,,\qquad
 \mathsf H_N=\mathsf H\big|_{V=\mathsf g}\,.
\end{equation}
\emph{(i)} We consider~\eqref{eq:particles} with the additional accelerations~$b_i$,
\begin{equation}
 \dd x_i=v_i\dd t\,,\qquad
 \dd v_i=\big(F_i(X)+b_i(t,Z_N)\big)\dd t+\sqrt{2\nu}\dd W_i\,.
\end{equation}
Suppose the~$b_i$ are uniformly bounded, measurable in time and locally Lipschitz in phase away from collisions, uniformly on compact time intervals. For distinct initial positions, there is a unique global strong solution without collisions. There is a continuous martingale~$M$, $M_0=0$, such that for~$t\le T$ and~$u>0$,
\begin{align}
 \sqrt{1+\mathsf H_N(t)}&\le\sqrt{1+\mathsf H_N(0)}+C_T+M_t\,,\qquad
 \langle M\rangle_T\le C_T\nu/N\,,\label{eq:sqrt-energy}\\
 \Pp\left(\sup_{t\le T}M_t>u\ \middle|\ Z_N^\circ\right)
 &\le \exp\left(-\frac{Nu^2}{C_T\nu}\right)\,.\label{eq:energy-martingale-tail}
\end{align}
Here,~$C_T$ depends only on~$\mathsf d,T$ and the common bound on the~$b_i$. For~$\nu=0$, $M=0$ and we interpret the exponential in~\eqref{eq:energy-martingale-tail} as zero.

\emph{(ii)} For~$b_i=0$ under Assumption~\ref{ass:reference}, let
\begin{equation}
 \sigma=\mathsf d-2\,,\qquad b_*=\frac{\sigma+1}{\sigma}\,,\qquad
 1<r<\frac{\mathsf d}{\mathsf d-1}\,,\qquad 1<p<\frac{\mathsf d}{\sigma}\,.
\end{equation}
Then
\begin{align}
 S_N&\le C_T\left(1+N^{2/\sigma}\sup_{t\le T}\mathsf H_N(t)^{b_*}\right)\,,\label{eq:coarse-tracking}\\
 \|S_N\|_{L^r(P_N)}&\le C_{T,r}N^{2/\sigma}\,,\qquad
 \E\left[\sup_{t\le T}(1+\mathsf H_N(t))^p+D_N(T)^{2p}\right]\le C_{T,p}\,.\label{eq:coarse-tracking-moment}
\end{align}
In particular, $\E D_N(T)^2\le C_T$. The constants in~(ii) may also depend on the bounds in Assumption~\ref{ass:reference} and the indicated moment exponents.
\end{lemma}
\begin{proof}
\emph{Local existence.}
The coefficients are locally Lipschitz in phase on the open set of configurations with distinct positions. Subtracting~$\sqrt{2\nu}W_i$ from each velocity, we obtain an ordinary integral equation with locally integrable Lipschitz bounds on compact subsets. Local existence and uniqueness, with adaptedness by successive approximation, therefore hold up to the increasing limit of the exit times
\begin{equation}
 \tau_m=\inf\left\{t\ge0:\max_i(|x_i(t)|+|v_i(t)|)\ge m
 \ \text{or}\ \min_{i<j}|x_i(t)-x_j(t)|\le m^{-1}\right\}.
\end{equation}

\emph{Cancellation of internal work.}
We first work up to~$\tau_m$. By oddness of~$\K$ and~$\K=-\nabla\mathsf g$,
\begin{align}
 \frac1N\sum_i v_i\cdot F_i(X)
 &=\frac1{N^2}\sum_{i<j}(v_i-v_j)\cdot\K(x_i-x_j)\notag\\
 &=-\frac{\mathrm d}{\mathrm dt}\left(\frac1{N^2}\sum_{i<j}\mathsf g(x_i-x_j)\right).
\end{align}
The It\^o correction to the kinetic energy is~$(2N)^{-1}\sum_i2\mathsf d\nu=\mathsf d\nu$. Consequently,
\begin{equation}\label{eq:energy-ito}
 \dd\mathsf H_N=\left(\frac1N\sum_i v_i\cdot b_i+\mathsf d\nu\right)\dd t+\dd L_t\,,
 \qquad \dd L_t=\frac{\sqrt{2\nu}}N\sum_i v_i\cdot\dd W_i\,.
\end{equation}
Since~$\mathsf g\ge0$, we have
\begin{align}
 \left|\frac1N\sum_i v_i\cdot b_i\right|
 &\le \max_i\|b_i\|_\infty\left(\frac1N\sum_i|v_i|^2\right)^{1/2}
 \le C\sqrt{\mathsf H_N}\,,\\
 \dd\langle L\rangle_t&=\frac{2\nu}{N^2}\sum_i|v_i|^2\dd t
 \le\frac{4\nu}N\mathsf H_N\dd t\,.
\end{align}

\emph{The square root of the energy.}
A second application of It\^o's formula gives
\begin{align}
 \dd M_t&=\frac{\dd L_t}{2\sqrt{1+\mathsf H_N}}\,,\qquad
 \dd\langle M\rangle_t=\frac{\dd\langle L\rangle_t}{4(1+\mathsf H_N)}
 \le\frac\nu N\dd t\,,\\
 \dd\sqrt{1+\mathsf H_N}
 &=\frac{N^{-1}\sum_i v_i\cdot b_i+\mathsf d\nu}{2\sqrt{1+\mathsf H_N}}\dd t
   -\frac{\dd\langle L\rangle_t}{8(1+\mathsf H_N)^{3/2}}+\dd M_t
 \le C\dd t+\dd M_t\,.
\end{align}
This proves~\eqref{eq:sqrt-energy} up to~$\tau_m$.

\emph{A one-sided martingale estimate.}
We will use the following estimate twice. Let~$L'$ be a continuous local martingale with respect to~$(\mathcal F_t)_{t\ge0}$ with~$L'_0=0$ and~$\langle L'\rangle_h\le v$ for some deterministic~$v>0$. Given~$u,a>0$, put
\begin{equation}
 \sigma_u=\inf\{t\ge0:L'_t\ge u\}\wedge h\,,\qquad
 \mathcal E_t=\exp\left(aL'_t-\tfrac12a^2\langle L'\rangle_t\right).
\end{equation}
By~\cite[Propositions~7.18 and~6.12(i)]{EtheridgeContinuous}, $\mathcal E$ is a nonnegative local martingale and hence a supermartingale. Since~$L'_{\sigma_u}=u$ on the event that~$L'$ reaches~$u$ by time~$h$, optional sampling gives
\begin{align}
 e^{au-a^2v/2}\Pp\left(\sup_{t\le h}L'_t\ge u\ \middle|\ \mathcal F_0\right)
 &\le\E[\mathcal E_{\sigma_u}\mid\mathcal F_0]\le\mathcal E_0=1\,.
\end{align}
Taking~$a=u/v$, we obtain
\begin{equation}\label{eq:conditional-martingale-maximum}
 \Pp\left(\sup_{t\le h}L'_t\ge u\ \middle|\ \mathcal F_0\right)
 \le\exp\left(-\frac{u^2}{2v}\right).
\end{equation}
When~$v=0$, the left-hand side vanishes, as follows by taking arbitrarily small positive upper bounds on the bracket.

\emph{Continuation.}
We apply~\eqref{eq:conditional-martingale-maximum} to~$M_{\cdot\wedge\tau_m}$ with~$h=T$ and~$v=\nu T/N$. The initial phases are~$\mathcal F_0$-measurable. Hence, conditionally on~$Z_N^\circ$,
\begin{equation}
 \Pp\left(\sup_{t\le T\wedge\tau_m}M_t\ge u\ \middle|\ Z_N^\circ\right)
 \le \exp\left(-\frac{Nu^2}{2\nu T}\right).
\end{equation}
For fixed initial phases of finite energy, we take~$H$ so large that
\begin{equation}
 u_H=\sqrt{1+H}-\sqrt{1+\mathsf H_N(0)}-C_T>0\,.
\end{equation}
By~\eqref{eq:sqrt-energy} up to~$\tau_m$,
\begin{align}
 \sup_m\Pp\left(\sup_{t\le T\wedge\tau_m}\mathsf H_N(t)>H
 \ \middle|\ Z_N^\circ\right)
 &\le\sup_m\Pp\left(\sup_{t\le T\wedge\tau_m}M_t\ge u_H\ \middle|\ Z_N^\circ\right)\notag\\
 &\le\exp\left(-\frac{Nu_H^2}{2\nu T}\right)\xrightarrow[H\to\infty]{}0\,.
\end{align}
On the event that the stopped energy is at most~$H$, for~$t\le T\wedge\tau_m$ and~$\sigma=\mathsf d-2$,
\begin{align}
 \max_i|v_i(t)|&\le\sqrt{2NH}\,,\qquad
 \max_i|x_i(t)|\le\max_i|x_i^\circ|+T\sqrt{2NH}\,,\\
 \frac1{\sigma N^2|x_i(t)-x_j(t)|^\sigma}&\le H
 \quad\Longrightarrow\quad |x_i(t)-x_j(t)|\ge(\sigma N^2H)^{-1/\sigma}\qquad(i\ne j)\,.
\end{align}
For fixed~$H$ and sufficiently large~$m$, these inequalities preclude exit by time~$T$. Writing~$\tau=\lim_m\tau_m$, we thus have
\begin{align}
 \Pp(\tau\le T\mid Z_N^\circ)
 &=\lim_{m\to\infty}\Pp(\tau_m\le T\mid Z_N^\circ)\notag\\
 &\le\sup_m\Pp\left(\sup_{t\le T\wedge\tau_m}\mathsf H_N(t)>H\ \middle|\ Z_N^\circ\right)
 \xrightarrow[H\to\infty]{}0\,.
\end{align}
Since~$T$ was arbitrary, $\tau=\infty$ almost surely. The bracket bound makes~$M$ a square-integrable martingale on every bounded interval. Applying~\eqref{eq:conditional-martingale-maximum} to~$M$ itself, we obtain~\eqref{eq:energy-martingale-tail}.

\emph{From energy to tracking.}
We take~$b_i=0$. Since~$|\K|=(\sigma\mathsf g)^{b_*}$ and~$2b_*-2=2/\sigma$, we have
\begin{align}
 \frac1N\sum_i|F_i(X)|
 &\le \frac1{N^2}\sum_{i\ne j}|\K(x_i-x_j)|
 \le \frac{2\sigma^{b_*}}{N^2}\left(\sum_{i<j}\mathsf g(x_i-x_j)\right)^{b_*}\notag\\
 &\le C N^{2/\sigma}\mathsf H_N^{b_*}\,.\label{eq:full-force-energy}
\end{align}
Subtracting~\eqref{eq:reference} from~\eqref{eq:particles} cancels the Brownian motions. Since the initial phases agree in the coupling,
\begin{align}
 \Delta v_i(t)&=\int_0^t\big(F_i(X(u))-E_\nu^u(\bar x_i^u)\big)\dd u\,,\\
 \Delta x_i(t)&=\int_0^t(t-u)\big(F_i(X(u))-E_\nu^u(\bar x_i^u)\big)\dd u\,,\\
 R_N(t)&\le\frac{1+T}{t}\int_0^t\left(\frac1N\sum_i|F_i(X(u))|+\|E_\nu^u\|_\infty\right)\dd u\notag\\
 &\le C_T\left(1+N^{2/\sigma}\sup_{u\le T}\mathsf H_N(u)^{b_*}\right)
 \qquad(0<t\le T)\,.
\end{align}
In the last line, we used~\eqref{eq:full-force-energy}. Taking the supremum in~$t$ proves~\eqref{eq:coarse-tracking}.

\emph{The moments.}
For~$1<p<\mathsf d/\sigma$, Jensen's inequality and independence give
\begin{align}
 \E\mathsf H_N(0)^p
 &\le C_p\left(\E|v_1^\circ|^{2p}+\E|x_1^\circ-x_2^\circ|^{-\sigma p}\right)\notag\\
 &\le C_p\left(\E|v_1^\circ|^{2p}+1+
 |\mathbb S^{\mathsf d-1}|\|\rho\|_\infty\int_0^1r^{\mathsf d-1-\sigma p}\dd r\right)\le C'_p\,.
\end{align}
The velocity moment and~$\|\rho\|_\infty$ are finite by Assumption~\ref{ass:reference} at time zero. By~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail},
\begin{align}
 \E\sup_{t\le T}(1+\mathsf H_N(t))^p
 &\le C_{T,p}\left(1+\E\mathsf H_N(0)^p+
 2p\int_0^\infty u^{2p-1}e^{-Nu^2/C_T}\dd u\right)\le C'_{T,p}\,.
\end{align}
Since~$b_*r<\mathsf d/\sigma$ exactly when~$r<\mathsf d/(\mathsf d-1)$, we may take~$p=b_*r$. By~\eqref{eq:coarse-tracking},
\begin{equation}
 \|S_N\|_{L^r(P_N)}
 \le C_T\left(1+N^{2/\sigma}\left(\E\sup_{t\le T}\mathsf H_N(t)^{b_*r}\right)^{1/r}\right)
 \le C_{T,r}N^{2/\sigma}\,.
\end{equation}

For~$D_N(T)$, we can estimate the velocities directly. Indeed, by~\eqref{eq:undivided-tracking} and the first equation in~\eqref{eq:reference},
\begin{align}
 D_N(T)&\le (1+T)\sup_{u\le T}\frac1N\sum_i|\Delta v_i(u)|\notag\\
 &\le (1+T)\left(\sqrt{2\sup_{u\le T}\mathsf H_N(u)}
     +\frac1N\sum_i\sup_{u\le T}|\bar v_i^u|\right),\\
 \sup_{u\le T}|\bar v_i^u|&\le|v_i^\circ|+T\|E_\nu\|_\infty+\sqrt2\sup_{u\le T}|W_i(u)|\,.
\end{align}
By Jensen's inequality, the~$2p$th moment of the average of the reference maxima is bounded by~$\E\sup_{u\le T}|\bar v_1^u|^{2p}\le C_{T,p}$. This proves~\eqref{eq:coarse-tracking-moment}.
\end{proof}

We return to dimension three, with the hypotheses stated at the beginning of Section~\ref{sec:paths}. In particular,~$\ell=N^{-1/3}$ and all estimates below are uniform for~$0\le\nu\le1$. For a set~$I$ of labels and positions~$Z=(Z_j)_{j=1}^N$, write
\begin{equation}
 F_i^I(Z)=\frac1N\sum_{j\in I\setminus\{i\}}\K(Z_i-Z_j)\,.
\end{equation}
The set of particles we want to follow may depend on their entire paths. We first estimate the energy for every fixed set and take the intersection of the corresponding events.

\Needspace{13\baselineskip}
\begin{lemma}[Energy of a group of particles]\label{lem:group-work}
Let~$\lambda>0$ and~$0<h\le\lambda\ell\wedge T$. We set
\begin{equation}
 \mathcal V_I=\sum_{i\in I}(1+|v_i^\circ|^2)\,,\qquad
 E_I(t)=\frac12\sum_{i\in I}|v_i(t)|^2+
 \frac1N\sum_{\substack{i<j\\ i,j\in I}}|x_i(t)-x_j(t)|^{-1}\,.
\end{equation}
Outside an event of probability at most~$C_\lambda N^{-12}$, simultaneously for every nonempty~$I\subset\{1,\ldots,N\}$ and~$0\le t\le h$, with~$s=|I|$,
\begin{equation}\label{eq:group-energy-bound}
 \sup_{u\le t}\sqrt{1+E_I(u)}\le\sqrt{1+E_I(0)}+Cst
 +C\sum_{i\in I}\int_0^t|F_i^{I^c}(X(u))|\dd u+\sqrt s\,.
\end{equation}
\end{lemma}
\begin{proof}
We fix a nonempty set~$I$ of~$s$ labels. We decompose~$F_i=F_i^I+F_i^{I^c}$. In~$E_I$, each kinetic energy has weight one. By It\^o's formula, we obtain
\begin{align}
 \dd\left(\frac12\sum_{i\in I}|v_i|^2\right)
 &=\sum_{i\in I}v_i\cdot F_i^I(X)\dd t
   +\sum_{i\in I}v_i\cdot F_i^{I^c}(X)\dd t\notag\\
 &\quad+\frac12\sum_{i\in I}3(2\nu)\dd t
   +\sqrt{2\nu}\sum_{i\in I}v_i\cdot\dd W_i\,.
\end{align}
We combine the two orientations of each pair in~$I$. By oddness of~$\K$ and~$\K=-\nabla\mathsf g$,
\begin{align}
 \sum_{i\in I}v_i\cdot F_i^I(X)
 &=\frac1N\sum_{\substack{i<j\\i,j\in I}}(v_i-v_j)\cdot\K(x_i-x_j)\notag\\
 &=-\frac{\mathrm d}{\mathrm dt}
 \left(\frac1N\sum_{\substack{i<j\\i,j\in I}}|x_i-x_j|^{-1}\right).
\end{align}
Adding the differential of the potential energy cancels this sum and leaves
\begin{equation}\label{eq:group-work-ito}
 \dd E_I=\left(3\nu s+\sum_{i\in I}v_i\cdot F_i^{I^c}(X)\right)\dd t
 +\sqrt{2\nu}\sum_{i\in I}v_i\cdot\dd W_i\,.
\end{equation}
We set~$M_I(0)=0$ and
\begin{align}
 \dd M_I(t)&=\frac{\sqrt{2\nu}}{2\sqrt{1+E_I}}\sum_{i\in I}v_i\cdot\dd W_i\,,\\
 \dd\langle M_I\rangle_t
 &=\frac{\nu\sum_{i\in I}|v_i|^2}{2(1+E_I)}\dd t
 \le\frac{\nu E_I}{1+E_I}\dd t\le\dd t\,.
\end{align}
By It\^o's formula,~\eqref{eq:group-work-ito} and~$|v_i|\le\sqrt{2E_I}$,
\begin{align}
 \dd\sqrt{1+E_I}
 &=\frac{3\nu s+\sum_{i\in I}v_i\cdot F_i^{I^c}(X)}{2\sqrt{1+E_I}}\dd t
   -\frac{\nu\sum_{i\in I}|v_i|^2}{4(1+E_I)^{3/2}}\dd t+\dd M_I(t)\notag\\
 &\le\left(\frac32 s+\frac1{\sqrt2}\sum_{i\in I}|F_i^{I^c}(X)|\right)\dd t+\dd M_I(t)\,.
\end{align}
It suffices to bound~$M_I$ from above. By~\eqref{eq:conditional-martingale-maximum} with~$v=h$, followed by a sum over all sets of each size,
\begin{align}
 \Pp\left(\exists I\ne\varnothing:\sup_{t\le h}M_I(t)>\sqrt{|I|}\right)
 &\le\sum_{s=1}^N\binom Ns e^{-s/(2h)}\notag\\
 &\le\sum_{s=1}^N\left(Ne^{-N^{1/3}/(2\lambda)}\right)^s
 \le C_\lambda N^{-12}\,.
\end{align}
On the complementary event, we integrate the differential inequality up to~$u$ and take the supremum over~$u\le t$. We thus obtain~\eqref{eq:group-energy-bound} simultaneously for all~$I$.
\end{proof}

For the free particles, we can estimate the force even on an event which depends on all the trajectories. The event may specify that a given particle has made a close encounter, so conditioning on it could destroy independence.

\Needspace{10\baselineskip}
\begin{lemma}[Free forces restricted to an event]\label{lem:free-restricted-row}
Let~$J$ be as in Proposition~\ref{comp}, and let~$D$ be any event, possibly depending on~$J$. With~$p=\Pp(D)$, we have, for~$0\le t\le T$,
\begin{equation}\label{initial-path:restricted-row}
 \E\left[\1_D\frac1N\sum_{j\ne J}|Y_J(t)-Y_j(t)|^{-2}\right]\le C(p+\ell p^{1/3})\,.
\end{equation}
\end{lemma}
\begin{proof}
The free spatial density is bounded even conditionally on the Brownian path. Indeed, writing~$\zeta_t=\sqrt{2\nu}\int_0^t W(u)\dd u$, we obtain from~\eqref{eq:initial-data-polynomial-gaussian-envelope}
\begin{equation}
 \int f^\circ(y-tv-\zeta_t,v)\dd v\le C\int e^{-\kappa|v|^2}\dd v\le C'\,.
\end{equation}
Suppose~$p>0$ and set~$r=(p/N)^{1/3}$. Writing~$d_j=|Y_J(t)-Y_j(t)|$, split the sum in~\eqref{initial-path:restricted-row} into
\begin{equation}
 A=\frac1N\sum_{j\ne J}\frac{\1_{\{d_j<r\}}}{d_j^2}\,,\qquad
 B=\frac1N\sum_{j\ne J}\frac{\1_{\{d_j\ge r\}}}{d_j^2}\,.
\end{equation}
Given~$\mathcal G=\sigma(J,Y_J(t))$, the remaining free positions are independent with the common free density. Thus,
\begin{align}
 \E[A\mid\mathcal G]&\le C\int_0^r u^{-2}u^2\dd u=Cr\,,\qquad
 \E[B\mid\mathcal G]\le C\int_r^1\dd u+1\le C'\,,\\
 \Var(B\mid\mathcal G)&\le\frac{N-1}{N^2}C\int_r^\infty u^{-4}u^2\dd u\le \frac C{Nr}\,.
\end{align}
We center~$B$ before restricting to~$D$. By Cauchy--Schwarz,
\begin{align}
 \E[\1_D(A+B)]
 &\le\E A+\E[\1_D\E[B\mid\mathcal G]]+\E[\1_D(B-\E[B\mid\mathcal G])]\notag\\
 &\le Cr+Cp+\sqrt{p\,\E\Var(B\mid\mathcal G)}
 \le C'\left(r+p+\sqrt{p/(Nr)}\right).
\end{align}
Both~$r$ and~$\sqrt{p/(Nr)}$ equal~$\ell p^{1/3}$. For~$p=0$, the left side vanishes.
\end{proof}

\subsection{Comparison in probability}\label{ssec:weak-compare}
We fix~$\lambda>0$ and take~$h=\lambda\ell$, with~$N$ large enough that~$h\le T$. We shall control the force at deterministic times in~$[0,h]$ on the same event for all these times. This will also give the estimate for the time average on every shorter interval.

Throughout the rest of this section, we write~$[N]=\{1,\ldots,N\}$ and~$n=\log N$. We first bound the number of particles initially in a ball. We will also use this estimate in Section~\ref{ssec:mean-impulse}.

\Needspace{10\baselineskip}
\begin{lemma}[Initial positions in balls and annuli]\label{lem:initial-balls-free}
Outside an event of probability at most~$CN^{-12}$,
\begin{equation}\label{shell}
 \#\{i:x_i^\circ\in B(y,r)\}\le C(Nr^3+n)
 \qquad(y\in\R^3,\ N^{-132/100}\le r\le4)\,.
\end{equation}
On this event, for~$N^{-132/100}\le a\le1$ and~$q=1,2$,
\begin{equation}\label{eq:initial-annulus-free}
 \sup_y\frac1N\sum_{j:\,|x_j^\circ-y|\ge a}|x_j^\circ-y|^{-q}
 \le C\left(1+\frac{n}{Na^q}\right).
\end{equation}
Moreover, for the same~$a$, any~$R>0$ and any~$S\subseteq[N]$, let~$(y_j)_{j\in S}$ satisfy~$|y_j-x_j^\circ|\le a$ for~$j\in S$. Then
\begin{equation}\label{eq:displaced-exterior}
 \sup_{y\in\R^3}\frac1N\sum_{\substack{j\in S\\|y_j-y|\ge R}}|y_j-y|^{-2}
 \le C\left(\frac{Na^3+n}{NR^2}+1+\frac n{Na^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
Given~$x_i^\circ$, the number~$Z$ of other samples in~$B(x_i^\circ,r)$ is binomial with parameters~$N-1$ and~$p_i\le C r^3$, since~$\rho$ is bounded. For~$A>0$,
\begin{align}
 \Pp(Z>A(Nr^3+n)\mid x_i^\circ)
 &\le e^{-A(Nr^3+n)}(1+(e-1)p_i)^{N-1}\notag\\
 &\le e^{-(A-C')Nr^3}N^{-A}\,.
\end{align}
If~$x_i^\circ\in B(y,r)$, we choose a dyadic radius~$r'$ with~$2r\le r'<4r$. Then~$B(y,r)\subset B(x_i^\circ,r')$. Taking~$A$ large and summing over~$N$ centers and~$O(1+n)$ dyadic radii between~$N^{-132/100}$ and~$16$ proves~\eqref{shell}.

For~$r=2^ka\le1$, the contribution of distances in~$[r,2r)$ to the sum in~\eqref{eq:initial-annulus-free} is at most
\begin{equation}
 \frac{C(N(2r)^3+n)}{Nr^q}\le C'\left(r^{3-q}+\frac{n}{Nr^q}\right).
\end{equation}
The sum of the first terms over~$k\ge0$ with~$2^ka\le1$ is bounded since~$3-q>0$. The sum of the second terms is at most~$Cn/(Na^q)$ and distances beyond one contribute at most one.

To prove~\eqref{eq:displaced-exterior}, we fix~$y$ and separate the labels according to their initial distance from~$y$. For those starting within~$2a$, we use the restriction~$|y_j-y|\ge R$. For the others,
\begin{equation}
 |x_j^\circ-y|\ge2a
 \quad\Longrightarrow\quad
 |y_j-y|\ge|x_j^\circ-y|-a\ge\tfrac12|x_j^\circ-y|\,.
\end{equation}
Hence, by~\eqref{shell} at radius~$2a$ and~\eqref{eq:initial-annulus-free} at radius~$a$,
\begin{align}
 \frac1N\sum_{\substack{j\in S\\ |y_j-y|\ge R}}|y_j-y|^{-2}
 &\le\frac{\#\{j:|x_j^\circ-y|<2a\}}{NR^2}
   +\frac4N\sum_{j:\,|x_j^\circ-y|\ge a}|x_j^\circ-y|^{-2}\notag\\
 &\le C\left(\frac{Na^3+n}{NR^2}+1+\frac n{Na^2}\right).
\end{align}
\end{proof}

A particle may be approached in succession by many others. If we estimate the initial distance to each of them separately, we may count the entire distance traveled by that particle once for each encounter. We need to count it at most twice. To see how to do this, we first give a deterministic argument.

Let~$A$ be a set of~$m\ge1$ labels and let~$y_i\in\R^3$ for~$i\in A$. We order the labels and measure the length of the resulting path through their positions. More precisely, put
\begin{align}
 \mathcal O(A)&=\{(a_1,\ldots,a_m)\in A^m:\{a_1,\ldots,a_m\}=A\}\,,\\
 L(\mathbf a;y)&=\sum_{r=1}^{m-1}|y_{a_{r+1}}-y_{a_r}|
 \qquad\big(\mathbf a=(a_1,\ldots,a_m)\in\mathcal O(A)\big)\,.
\end{align}
In particular,~$L(\mathbf a;y)=0$ if~$m=1$. The labels remain distinct even when two of the points coincide.

\Needspace{15\baselineskip}
\begin{lemma}[Ordering labels along a tree of contacts]\label{lem:ordering-contacts}
Let~$\mathcal S$ be a tree on a finite set~$I$. For each~$i\in I$, let~$\gamma_i$ be a piecewise~$C^1$ curve in~$\R^3$ on a compact interval, possibly a singleton. For each edge~$e=\{i,j\}$, choose points~$\gamma_i(t_{i,e})$ and~$\gamma_j(t_{j,e})$ on the respective curves and put
\begin{equation}
 d_e=|\gamma_i(t_{i,e})-\gamma_j(t_{j,e})|\,.
\end{equation}
Let~$\varnothing\ne A\subseteq I$. For~$i\in A$, fix~$y_i\in\R^3$ and a parameter~$u_i$ in the domain of~$\gamma_i$. There exists~$\mathbf a\in\mathcal O(A)$ such that
\begin{equation}
 L(\mathbf a;y)\le 2\left(\sum_{i\in I}\int|\dot\gamma_i(u)|\dd u
                         +\sum_{e\in\mathcal S}d_e
                         +\sum_{i\in A}|y_i-\gamma_i(u_i)|\right).
\end{equation}
If~$|A|\ge2$, we may prescribe any two distinct labels of~$A$ as the first and last entries of~$\mathbf a$.

In particular, for any tree~$\mathcal T$ on~$I$, points~$(y_i)_{i\in I}$ in~$\R^3$ and distinct~$i,j\in I$,
\begin{equation}\label{eq:order-with-endpoints}
 \min_{\substack{\mathbf a\in\mathcal O(I)\\a_1=i,\ a_{|I|}=j}}
 L(\mathbf a;y)\le 2\sum_{\{k,l\}\in\mathcal T}|y_k-y_l|\,.
\end{equation}
\end{lemma}
\begin{proof}
For~$i\in I$, list in increasing order the distinct parameters consisting of the two endpoints, the~$t_{i,e}$ for~$e$ incident to~$i$ and, if~$i\in A$, the parameter~$u_i$. Join consecutive vertices
\begin{equation}
 (i,u_{i,1}),\ldots,(i,u_{i,m_i})
 \qquad\text{in the order}\qquad u_{i,1}<\cdots<u_{i,m_i}\,,
\end{equation}
placing~$(i,t)$ at~$\gamma_i(t)$. Several contacts at the same parameter use the same vertex of this path. For each~$e=\{i,j\}\in\mathcal S$, join~$(i,t_{i,e})$ to~$(j,t_{j,e})$. Finally, attach a new leaf~$w_i$ at~$y_i$ to~$(i,u_i)$ for each~$i\in A$. Edges of length zero are allowed.

The paths are joined according to~$\mathcal S$, so the resulting graph~$(V,E)$ is connected. It is a tree, since
\begin{align}
 |V|&=\sum_{i\in I}m_i+|A|\,,\\
 |E|&=\sum_{i\in I}(m_i-1)+(|I|-1)+|A|=|V|-1\,.
\end{align}
Writing~$|e|$ for the distance between the endpoints of an edge, we have
\begin{align}
 \sum_{e\in E}|e|
 &=\sum_{i\in I}\sum_{k=1}^{m_i-1}|\gamma_i(u_{i,k+1})-\gamma_i(u_{i,k})|
    +\sum_{e\in\mathcal S}d_e+\sum_{i\in A}|y_i-\gamma_i(u_i)|\notag\\
 &\le\sum_{i\in I}\int|\dot\gamma_i(u)|\dd u
    +\sum_{e\in\mathcal S}d_e+\sum_{i\in A}|y_i-\gamma_i(u_i)|\,.
\end{align}

Suppose~$m\ge2$ and prescribe~$i,j$ as the first and last labels. We give the traversal used in the proof of~\cite[Lemma~2]{MohanRamaniMishra}. Let~$P$ be the unique path from~$w_i$ to~$w_j$. Follow~$P$, visiting at each vertex all branches off~$P$ before proceeding to the next vertex. In each branch, return along the entering edge after visiting the branches issuing from its other endpoint. Thus, each edge off~$P$ is used once in each direction. The walk~$v_0=w_i,\ldots,v_q=w_j$ has length
\begin{equation}
 \sum_{e\in P}|e|+2\sum_{e\in E\setminus P}|e|\le2\sum_{e\in E}|e|\,.
\end{equation}
We keep only the visits to the leaves~$w_a$, $a\in A$. Each occurs exactly once, since each such leaf is either an endpoint of~$P$ or is reached and left along its sole edge. Writing~$k_r$ for the index of the $r$th such visit and~$z(v)$ for the position of~$v$, we obtain
\begin{align}
 0=k_1<\cdots<k_m=q\,,\qquad &v_{k_r}=w_{a_r}\,,\qquad a_1=i\,,\quad a_m=j\,,\\
 L(\mathbf a;y)&=\sum_{r=1}^{m-1}|z(v_{k_{r+1}})-z(v_{k_r})|\notag\\
 &\le\sum_{r=1}^{m-1}\sum_{k=k_r}^{k_{r+1}-1}|z(v_{k+1})-z(v_k)|
 \le 2\sum_{e\in E}|e|\,.
\end{align}
For~$m=1$, the list consists of the unique label in~$A$ and has length zero. Taking~$\mathcal S=\mathcal T$, $A=I$, and~$\gamma_i\equiv y_i$, we obtain~\eqref{eq:order-with-endpoints}.
\end{proof}

We now use~\eqref{eq:order-with-endpoints} to sum over ordered lists of distinct labels. Later, in Section~\ref{ssec:mean-impulse}, prescribing both endpoints will allow us to keep the inputs of a pair fixed.

Recall the particles we set aside in part~(i). During a short interval, each new addition can be traced through successive contacts to a particle already set aside at the start of the interval. We group the new labels according to this ancestor. For each group~$I$, we will construct a short tree on its \emph{free positions at the beginning of the interval}. Since~$|I|\le\mathcal V_I$, the next lemma bounds the number of particles in each group by~$Cn$ plus $C/\ell$ times the length of the corresponding tree.

\Needspace{11\baselineskip}
\begin{lemma}[Initial kinetic energy and length of a tree]\label{treelength}
Let~$t_1,\ldots,t_m\in[0,T]$ be deterministic. With probability at least~$1-CmN^{-3}$, for every~$k$, every nonempty set~$I\subseteq[N]$ and every tree~$\mathcal T$ on~$I$,
\begin{equation}\label{eq:tree-length-at-time}
 \mathcal V_I\le Cn+\frac C\ell L_{\mathcal T}(Y(t_k))\,,\qquad
 L_{\mathcal T}(y)=\sum_{\{i,j\}\in\mathcal T}|y_i-y_j|\,.
\end{equation}
The constants are independent of the number and choice of times.
\end{lemma}
\begin{proof}
We fix~$t=t_k$ and take~$0<\alpha<\kappa$ in~\eqref{eq:initial-data-polynomial-gaussian-envelope}. The measure of~$Y_i(t)$ weighted by~$e^{\alpha(1+|v_i^\circ|^2)}$ has a density~$p_t^\alpha$ of bounded mass and bounded supremum. With~$\zeta_t$ as in the proof of Lemma~\ref{lem:free-restricted-row},
\begin{align}
 p_t^\alpha(y)
 &=\E\int e^{\alpha(1+|v|^2)}f^\circ(y-tv-\zeta_t,v)\dd v
 \le C_\alpha\int e^{-(\kappa-\alpha)|v|^2}\dd v\,,\\
 \int p_t^\alpha(y)\dd y
 &=\iint e^{\alpha(1+|v|^2)}f^\circ(x,v)\dd x\dd v\le C_\alpha\,.
\end{align}
For distinct labels~$a_1,\ldots,a_s$, we set~$\mathbf a=(a_1,\ldots,a_s)$. By independence, we obtain, for~$B>0$,
\begin{align}
 &\E\exp\left(\alpha\sum_{r=1}^s(1+|v_{a_r}^\circ|^2)-B L(\mathbf a;Y(t))/\ell\right)\notag\\
 &\qquad=\int_{(\R^3)^s}\prod_{r=1}^s p_t^\alpha(y_r)
          \prod_{r=1}^{s-1}e^{-B|y_{r+1}-y_r|/\ell}\dd y_1\cdots\dd y_s\,.
\end{align}
We integrate successively in~$y_s,\ldots,y_2$. At each step, only one factor joining the variable of integration to its predecessor remains. Uniformly in~$y$,
\begin{equation}
 \int e^{-B|z-y|/\ell}p_t^\alpha(z)\dd z
 \le 4\pi\|p_t^\alpha\|_\infty\int_0^\infty r^2e^{-Br/\ell}\dd r
 =\frac{8\pi\|p_t^\alpha\|_\infty}{B^3 N}\,.
\end{equation}
Integrating~$y_1$ costs at most~$C_\alpha$. Thus, the expectation is at most~$C(C/(B^3N))^{s-1}$, including~$s=1$.

There are~$N$ choices of~$a_1$, then~$N-1$ choices of~$a_2$, and so on. Summing over all lengths and lists and applying Markov's inequality, we obtain
\begin{align}
 &\Pp\left(\exists\,\varnothing\ne I\subseteq[N],\ \mathbf a\in\mathcal O(I):
      \alpha\mathcal V_I>4n+B L(\mathbf a;Y(t))/\ell\right)\notag\\
 &\qquad\le N^{-4}\sum_{s=1}^N\frac{N!}{(N-s)!}\,C\left(\frac{C}{B^3N}\right)^{s-1}\notag\\
 &\qquad\le CN^{-3}\sum_{s=1}^\infty(C/B^3)^{s-1}\le C'N^{-3}
\end{align}
on fixing~$B$ sufficiently large. On the complement, given any~$\mathcal T$ on~$I$, use~\eqref{eq:order-with-endpoints} with~$y_i=Y_i(t)$, or the singleton list if~$|I|=1$. We get
\begin{equation}
 \alpha\mathcal V_I\le 4n+B L(\mathbf a;Y(t))/\ell\le 4n+2B L_{\mathcal T}(Y(t))/\ell\,.
\end{equation}
Taking a union bound over~$t_1,\ldots,t_m$ proves~\eqref{eq:tree-length-at-time}.
\end{proof}

We next estimate how often two free particles approach one another and how much force they exert on one another along their free trajectories. For distinct labels~$i,j$, write
\begin{align}
 z&=x_i^\circ-x_j^\circ\,,\qquad w=v_i^\circ-v_j^\circ\,,\\
 Y_i(t)-Y_j(t)&=z+a(t)\,,\qquad a(t)=tw+\beta(t)\,,\qquad
 \beta(t)=\sqrt{2\nu}\int_0^t(W_i(u)-W_j(u))\dd u\,.
\end{align}
We shall first fix the two Brownian paths and integrate over the initial phases. In Section~\ref{ssec:mean-impulse}, we will need the same integration with an exponential weight on the two initial velocities.

\Needspace{14\baselineskip}
\begin{lemma}[Two free trajectories]\label{lem:two-free-trajectories}
Let~$0<h\le T$.

\emph{(i)} For~$0\le2\eta<\kappa$, define the finite measure~$\mathfrak m_\eta$ on~$\R^3\times\R^3$ by
\begin{equation}
 \mathfrak m_\eta(B)=
 \E\left[e^{2\eta(|v_i^\circ|^2+|v_j^\circ|^2)}\1_{\{(z,w)\in B\}}\right]
 \qquad(B\subseteq\R^3\times\R^3\text{ Borel})\,.
\end{equation}
It has a density satisfying
\begin{equation}\label{eq:free-pair-density}
 \frac{\mathrm d\mathfrak m_\eta}{\mathrm dz\,\mathrm dw}(z,w)
 \le C_\eta e^{-c_\eta|w|^2}\,.
\end{equation}
For every nonnegative Borel function~$\Phi$ of the relative initial phase and the two Brownian paths,
\begin{align}
 &\E\left[e^{2\eta(|v_i^\circ|^2+|v_j^\circ|^2)}
        \Phi(z,w,W_i,W_j)\,\middle|\,W_i,W_j\right]\notag\\
 &\qquad=\iint\Phi(z',w',W_i,W_j)\,\mathfrak m_\eta(\dd z'\dd w')\,. \label{eq:relative-phase-conditioning}
\end{align}

\emph{(ii)} For any~$a\in C^1([0,h],\R^3)$ of length~$L=\int_0^h|\dot a(t)|\dd t$ and all~$r,d>0$,
\begin{align}
 \left|\left\{z:\min_{0\le t\le h}|z+a(t)|\le r\right\}\right|
 &\le C(r^3+Lr^2)\,,\label{eq:free-encounter-tube}\\
 \left|\left\{z:\int_0^h|z+a(t)|^{-2}\dd t>d^{-1}\right\}\right|
 &\le C(hd)^{3/2}\,.\label{eq:free-encounter-volume}
\end{align}
\end{lemma}
\begin{proof}
\emph{The weighted relative phase.}
The weight is integrable by~\eqref{eq:initial-data-polynomial-gaussian-envelope} since~$2\eta<\kappa$. In the product law of the two initial phases, take~$(x_j^\circ,v_j^\circ)=(y,v)$ and~$(x_i^\circ,v_i^\circ)=(y+z,v+w)$. The Jacobian is one. Since
\begin{equation}
 |v+w|^2+|v|^2=2|v+w/2|^2+|w|^2/2\,,
\end{equation}
the same bound on~$f^\circ$ gives
\begin{align}
 \frac{\mathrm d\mathfrak m_\eta}{\mathrm dz\,\mathrm dw}(z,w)
 &=\iint f^\circ(y+z,v+w)f^\circ(y,v)e^{2\eta(|v+w|^2+|v|^2)}\dd y\dd v\notag\\
 &\le C e^{-(\kappa-2\eta)|w|^2/2}\int\la y\ra^{-m}\dd y
 \int e^{-2(\kappa-2\eta)|v+w/2|^2}\dd v\notag\\
 &\le C_\eta e^{-c_\eta|w|^2}\,.
\end{align}
The initial phases are independent of~$(W_i,W_j)$. For~$\Phi(z,w,W_i,W_j)=\1_B(z,w)\1_A(W_i,W_j)$, the conditional expectation in~\eqref{eq:relative-phase-conditioning} therefore equals
\begin{equation}
 \1_A(W_i,W_j)\,
 \E\left[e^{2\eta(|v_i^\circ|^2+|v_j^\circ|^2)}\1_B(z,w)\right]
 =\1_A(W_i,W_j)\,\mathfrak m_\eta(B)\,.
\end{equation}
The monotone class theorem and monotone convergence give~\eqref{eq:relative-phase-conditioning} for every nonnegative Borel~$\Phi$.

\emph{Initial separations leading to a close encounter.}
The set of~$z$ in~\eqref{eq:free-encounter-tube} is the closed~$r$-neighborhood of~$-a([0,h])$. We mark the curve at arclengths~$kr$ for~$0\le k\le\lfloor L/r\rfloor$. Each point on the curve lies within~$r$ of a marked point. The balls of radius~$2r$ about the marked points therefore give
\begin{equation}
 \left|\left\{z:\min_{t\le h}|z+a(t)|\le r\right\}\right|
 \le (1+L/r)\frac{4\pi}3(2r)^3\le C(r^3+Lr^2)\,.
\end{equation}

\emph{Initial separations giving a large time integral.}
Intersect the set in~\eqref{eq:free-encounter-volume} with a ball~$B$ of finite radius and put
\begin{equation}
 A=B\cap\left\{z:\int_0^h|z+a(t)|^{-2}\dd t>d^{-1}\right\}\,,\qquad V=|A|\,.
\end{equation}
If~$V>0$, we split at distance~$V^{1/3}$ from~$-a(t)$. Then
\begin{align}
 \int_A|z+a(t)|^{-2}\dd z
 &\le 4\pi\int_0^{V^{1/3}}\dd r+V\,V^{-2/3}=(4\pi+1)V^{1/3}\,,\\
 V/d&\le\int_0^h\int_A|z+a(t)|^{-2}\dd z\dd t\le ChV^{1/3}\,.
\end{align}
For~$V>0$, we divide by~$V^{1/3}$ and obtain
\begin{equation}
 V^{2/3}\le Chd\qquad\Longrightarrow\qquad V\le C'(hd)^{3/2}\,.
\end{equation}
This also holds for~$V=0$. Letting the radius of~$B$ tend to infinity proves~\eqref{eq:free-encounter-volume}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{comp}(i)]
We first describe the choice of scales. We set
\begin{equation}
 h=\lambda\ell\,,\qquad \varrho=\ell^2 n^3\,,\qquad R=b\ell\,,\qquad M=\lceil N^{.52}\rceil\,,
\end{equation}
where~$b>0$ will be fixed sufficiently small. The expected number of labels involved in one of the free encounters below is~$O_\lambda(N^{1/2}n^{9/2})$. We allow~$N^{.51}$ such labels initially and stop if the number set aside ever reaches~$M$. Since~$N^{.51}n^m=o(N^{.52})$ for every fixed~$m$, a factor of~$n$ on each of a fixed number of intervals is admissible. To estimate the force of these particles, we distinguish displacements larger than~$\ell N^{1/10}$. The two inequalities we need are
\begin{equation}
 3/10<1/3\,,\qquad .52-2/10<1/3\,.
\end{equation}
The first controls how many particles can start in a ball of this radius. The second controls how many can enter from farther away under the energy bound.

\emph{Initial and free events.}
We work on the events of Lemmas~\ref{lem:group-work} and~\ref{lem:initial-balls-free}. We may also require
\begin{equation}
 \max_i|v_i^\circ|\le C\sqrt n\,,\qquad
 \max_i\sup_{t\le h}\sqrt{2\nu}|W_i(t)|\le1\,,\qquad
 \min_{i\ne j}|x_i^\circ-x_j^\circ|\ge N^{-.9}\,.
\end{equation}
Indeed, by~\eqref{eq:initial-data-polynomial-gaussian-envelope}, the reflection principle in each coordinate and the boundedness of~$\rho$, the probability that any of these conditions fails is at most
\begin{equation}
 C'N e^{-c C^2 n}+C'N e^{-c/h}+C'N^2N^{-2.7}=o(1)
\end{equation}
for~$C$ large. In particular, by~\eqref{eq:initial-annulus-free} with~$q=1$,
\begin{align}
 \max_i\frac1N\sum_{j\ne i}|x_i^\circ-x_j^\circ|^{-1}
 &\le C(1+nN^{-.1})\le C'\,,\\
 E_I(0)&\le\tfrac12\sum_{i\in I}|v_i^\circ|^2+\tfrac12 C'|I|\le C''\mathcal V_I
 \qquad\text{for all }I\,.
\end{align}

Let~$\mathcal B_0$ consist of both endpoints of every pair for which
\begin{equation}\label{seed}
 \min_{t\le h}|Y_i(t)-Y_j(t)|\le8\varrho
 \quad\text{or}\quad
 \int_0^h|Y_i(t)-Y_j(t)|^{-2}\dd t>\varrho^{-1}\,.
\end{equation}
For fixed~$w$, the expected length of~$t\mapsto tw+\beta(t)$ satisfies
\begin{equation}
 \E\int_0^h|w+\dot\beta(t)|\dd t
 \le h|w|+\int_0^h\sqrt{12\nu t}\dd t\le h|w|+Ch^{3/2}\,.
\end{equation}
We write~$L(w)=\int_0^h|w+\dot\beta(t)|\dd t$. By~\eqref{eq:relative-phase-conditioning} with~$\eta=0$, we may first hold both noises fixed. Applying~\eqref{eq:free-encounter-tube} with~$r=8\varrho$ and~\eqref{eq:free-encounter-volume} with~$d=\varrho$, we obtain, by~\eqref{eq:free-pair-density},
\begin{align}
 &\Pp\big(\text{\eqref{seed} holds for }i,j\mid W_i,W_j\big)\notag\\
 &\qquad\le C\int e^{-c|w|^2}
       \left(\varrho^3+L(w)\varrho^2+(h\varrho)^{3/2}\right)\dd w\,.
\end{align}
Averaging over the noises, we obtain
\begin{align}
 \Pp\big(\text{\eqref{seed} holds for }i,j\big)
 &\le C\int e^{-c|w|^2}\left(\varrho^3+(h|w|+h^{3/2})\varrho^2+(h\varrho)^{3/2}\right)\dd w\notag\\
 &\le C'\left(\varrho^3+h\varrho^2+(h\varrho)^{3/2}\right).
\end{align}
There are~$\binom N2$ pairs and each contributes at most two endpoints. Consequently,
\begin{align}
 \E|\mathcal B_0|&\le C_\lambda(n^9+N^{1/3}n^6+N^{1/2}n^{9/2})\,,\\
 \Pp(|\mathcal B_0|>N^{.51})&\le N^{-.51}\E|\mathcal B_0|=o(1)\,.
\end{align}
We henceforth require~$|\mathcal B_0|\le N^{.51}$.

\emph{Following the exceptional particles.}
Admit the labels of~$\B_0$ at time zero. From then on, we admit a label permanently at the first time its actual position is within distance~$R$ of an admitted particle. At any one time, including time zero, we add eligible labels one at a time in increasing order among those currently eligible, until there are no more or the size reaches~$M$. We write~$\B(t)$ for the set after these admissions. We write~$\B(t-)$ for the set before the admissions at time~$t$, with~$\B(0-)=\B_0$. We end the comparison at~$h$ or as soon as either of the following conditions holds.
\begin{equation}
 |\B(t)|=M\,,\qquad
 \max_{i\notin\B(t-)}|x_i(t)-Y_i(t)|\ge\varrho\,.
\end{equation}
The displacement criterion thus includes particles admitted at~$t$ itself. The two conditions may hold simultaneously. We denote the end of the comparison by~$t_*$ and the admission time of~$i$ by~$\tau_i$, with~$\tau_i=\infty$ if~$i$ has not been admitted by~$t_*$. This construction uses the complete free trajectories in~\eqref{seed}. We use~\eqref{eq:group-energy-bound} pathwise, after taking the intersection over all fixed sets of labels.

\emph{Two estimates for the force of the remaining particles.}
We need a bound at any center for sources at distance at least~$R$, and an integrated bound along a particle up to its admission. More precisely,
\begin{align}
 \sup_{\substack{0\le u\le t_*\\y\in\R^3}}
 \frac1N\sum_{\substack{j:\,u<\tau_j\\ |x_j(u)-y|\ge R}}|x_j(u)-y|^{-2}
 &\le C_{\lambda,b}\,,\label{eq:remaining-exterior}\\
 \max_i\frac1N\sum_{j\ne i}\int_0^{t_*\wedge\tau_i\wedge\tau_j}|x_i(u)-x_j(u)|^{-2}\dd u
 &\le C_\lambda h\,.\label{eq:remaining-integrated}
\end{align}
We choose~$a=C_\lambda\ell\sqrt n$ with~$C_\lambda$ large enough that, for large~$N$,
\begin{align}
 \max_i\sup_{u\le h}|Y_i(u)-x_i^\circ|&\le h(C\sqrt n+1)\le a/2\,,\\
 |x_i(u)-x_i^\circ|&\le\varrho+a/2\le a\qquad (0\le u\le t_*,\ u<\tau_i)\,.
\end{align}
Here, the second line follows from the displacement criterion and~$\varrho=o(a)$.

\emph{The force at an arbitrary point.}
We fix~$u\le t_*$. We apply~\eqref{eq:displaced-exterior} with~$S=\{j:u<\tau_j\}$ and~$y_j=x_j(u)$. Since~$R=b\ell$ and~$N\ell^3=1$, we obtain
\begin{align}
 \sup_y\frac1N\sum_{\substack{j:\,u<\tau_j\\|x_j(u)-y|\ge R}}|x_j(u)-y|^{-2}
 &\le C\left(\frac{Na^3+n}{NR^2}+1+\frac{n}{Na^2}\right)\notag\\
 &\le C_{\lambda,b}\left(\ell n^{3/2}+1+\ell\right).
\end{align}
This proves~\eqref{eq:remaining-exterior} uniformly in~$u$.

\emph{The time integral up to admission.}
For~\eqref{eq:remaining-integrated}, both particles move. We fix~$i$ and split the sum over~$j\ne i$ according to the \emph{initial} separation. We write
\begin{equation}
 d_{ij}=|x_i^\circ-x_j^\circ|\,,\qquad t_{ij}=t_*\wedge\tau_i\wedge\tau_j\,.
\end{equation}
If~$d_{ij}\ge4a$, then for~$0\le u<t_{ij}$,
\begin{align}
 |x_i(u)-x_j(u)|
 &\ge d_{ij}-|x_i(u)-x_i^\circ|-|x_j(u)-x_j^\circ|\notag\\
 &\ge d_{ij}-2a\ge\tfrac12d_{ij}\,.
\end{align}
We can thus use~\eqref{eq:initial-annulus-free} at the fixed center~$x_i^\circ$. It gives
\begin{align}
 \frac1N\sum_{j:\,d_{ij}\ge4a}\int_0^{t_{ij}}|x_i(u)-x_j(u)|^{-2}\dd u
 &\le\frac{4h}N\sum_{j:\,d_{ij}\ge4a}d_{ij}^{-2}\notag\\
 &\le Ch\left(1+\frac n{Na^2}\right)\le C_\lambda h\,.
\end{align}

If~$d_{ij}<4a$ and~$t_{ij}>0$, neither label belongs to~$\B_0$. Thus, both criteria in~\eqref{seed} failed. For~$0\le u<t_{ij}$, we obtain
\begin{align}
 |x_i(u)-x_j(u)|&\ge|Y_i(u)-Y_j(u)|-2\varrho\ge\tfrac34|Y_i(u)-Y_j(u)|\,,\\
 \int_0^{t_{ij}}|x_i(u)-x_j(u)|^{-2}\dd u
 &\le\tfrac{16}9\int_0^h|Y_i(u)-Y_j(u)|^{-2}\dd u\le\tfrac{16}{9\varrho}\,.
\end{align}
When~$t_{ij}=0$, the integral on the left vanishes. By~\eqref{shell} at radius~$4a$, we conclude that
\begin{align}
 \frac1N\sum_{\substack{j\ne i\\d_{ij}<4a}}\int_0^{t_{ij}}|x_i(u)-x_j(u)|^{-2}\dd u
 &\le\frac{16}{9N\varrho}\#\{j\ne i:d_{ij}<4a\}\notag\\
 &\le\frac{C(Na^3+n)}{N\varrho}
 \le C_\lambda\ell n^{-3/2}\le C'_\lambda h\,.
\end{align}
Adding the two bounds and taking the maximum over~$i$ proves~\eqref{eq:remaining-integrated}.

\emph{The energy of the admitted particles.}
We fix~$t\le t_*$ and keep the set~$I=\B(t)$ fixed throughout~$[0,t]$. Each~$j\notin I$ satisfies~$\tau_j>t$. For~$i\in I$,
\begin{align}
 0\le u<\tau_i&\quad\Longrightarrow\quad u<\tau_i\wedge\tau_j\,,\\
 \tau_i\le u<t&\quad\Longrightarrow\quad i\in\B(u)\,,\quad j\notin\B(u)
 \quad\Longrightarrow\quad |x_i(u)-x_j(u)|>R\,.
\end{align}
Indeed, all eligible labels have been admitted at~$u<t$. If~$t=t_*$ and the admissions stopped at size~$M$, a label outside~$I$ may lie within~$R$ of a label in~$I$ at~$t_*$ itself. This single instant does not affect the integrals. Using~\eqref{eq:remaining-integrated} before~$\tau_i$ and~\eqref{eq:remaining-exterior} afterwards, we obtain
\begin{align}
 \int_0^t|F_i^{I^c}(X(u))|\dd u
 &\le\frac1N\sum_{j\notin I}\int_0^{\tau_i}|x_i(u)-x_j(u)|^{-2}\dd u
 +\int_{\tau_i}^t\frac1N\sum_{j\notin I}|x_i(u)-x_j(u)|^{-2}\dd u\notag\\
 &\le C_\lambda h+C_{\lambda,b}h\,.
\end{align}
For~$1\le s=|I|\le M$, it follows from~\eqref{eq:group-energy-bound} that
\begin{align}
 \sup_{u\le t}\sqrt{1+E_I(u)}
 &\le C\sqrt{\mathcal V_I}+C_{\lambda,b}sh+\sqrt s\notag\\
 &\le \left(C+1+C_{\lambda,b}h\sqrt M\right)\sqrt{\mathcal V_I}\,.
\end{align}
Since~$h\sqrt M=O_\lambda(N^{-1/3+.26})=o(1)$, we have, also for the empty set,
\begin{equation}\label{simulE}
 \sup_{u\le t}E_{\B(t)}(u)\le C\mathcal V_{\B(t)}\,.
\end{equation}
For fixed~$\lambda,b$ and sufficiently large~$N$, the constant here can be chosen independently of~$b$. We will use this fact when we choose~$b$.

\emph{Displacement of a particle up to its admission.}
To estimate the force exerted by the admitted particles, we count how many lie in a small ball at time~$u\le t_*$. We take~$I=\B(u)$. By~\eqref{simulE},
\begin{align}
 \sum_{j\in I}|x_j(u)-x_j^\circ|^2
 &\le u\int_0^u\sum_{j\in I}|v_j(r)|^2\dd r
 \le 2h^2\sup_{r\le u}E_I(r)\le C_\lambda\ell^2Mn\,.
\end{align}
We set~$L=\ell N^{1/10}$. A particle in~$B(y,L)$ either started in~$B(y,2L)$ or moved at least~$L$. By~\eqref{shell},
\begin{align}
 \#\{j\in I:x_j(u)\in B(y,L)\}
 &\le C(NL^3+n)+L^{-2}\sum_{j\in I}|x_j(u)-x_j^\circ|^2\notag\\
 &\le C_\lambda(N^{3/10}+n+MnN^{-1/5})\,.
\end{align}
Consequently, uniformly in~$y$,
\begin{align}
 \frac1N\sum_{\substack{j\in I\\|x_j(u)-y|\ge R}}|x_j(u)-y|^{-2}
 &\le C_\lambda\frac{N^{3/10}+n+MnN^{-1/5}}{NR^2}+\frac{M}{NL^2}\notag\\
 &\le C_{\lambda,b}\left((N^{.30}+nN^{.32})N^{-1/3}+N^{.52-1/3-.20}\right)=o(1)\,.
\end{align}
The use of the \emph{current} set~$\B(u)$ is important here. A particle admitted later need not yet be at distance~$R$ from our particle. For~$u<t\le t_*\wedge\tau_i$, we have
\begin{equation}
 [N]\setminus\{i\}=\{j\ne i:u<\tau_j\}\sqcup\B(u)\,,\qquad
 j\in\B(u)\ \Longrightarrow\ |x_i(u)-x_j(u)|>R\,.
\end{equation}
By cancellation of the noises,~\eqref{eq:remaining-integrated} and the preceding bound at~$y=x_i(u)$,
\begin{align}
 |x_i(t)-Y_i(t)|
 &=\left|\int_0^t(t-u)F_i(X(u))\dd u\right|\notag\\
 &\le h\int_0^t\frac1N\sum_{\substack{j\ne i\\u<\tau_j}}|x_i(u)-x_j(u)|^{-2}\dd u
 +h\int_0^t\frac1N\sum_{\substack{j\in\B(u)\\j\ne i}}|x_i(u)-x_j(u)|^{-2}\dd u\notag\\
 &\le C_\lambda h^2+h^2o(1)<\varrho/2\,.
\end{align}
The last inequality uses~$h^2/\varrho=\lambda^2/n^3$. This rules out the displacement stop.

\emph{The number of particles admitted in one interval.}
We shall apply Lemma~\ref{treelength} to the free positions at the beginning of each interval. Since the times in that lemma must be deterministic, we partition~$[0,h]$ at
\begin{equation}
 t_k=\min\{k\tau\ell,h\}\quad(0\le k\le m)\,,\qquad m=\lceil\lambda/\tau\rceil\,,
\end{equation}
where $\tau>0$ will be chosen below. We work on the event of Lemma~\ref{treelength} for $t_0,\ldots,t_{m-1}$. The constants in~\eqref{eq:tree-length-at-time} are independent of the partition, so we can fix them before choosing $b$ and $\tau$.

We fix~$k$ with~$t_k<t_*$, including also~$k=0$ if~$t_*=0$. We compare the sets at the ends of this interval, shortening it at the first size crossing. We set
\begin{equation}
 t'=t_{k+1}\wedge t_*\,,\qquad
 I_{\rm old}=\begin{cases}\B_0 & k=0\,,\\ \B(t_k)& k\ge1\,,\end{cases}
 \qquad I=\B(t')\,,\qquad I_{\rm new}=I\setminus I_{\rm old}\,.
\end{equation}
Thus, a label added by contact at zero is new on the first interval. At a later partition point, the admissions there have already been counted on the preceding interval. Our aim on this interval is to prove
\begin{equation}
 |\B(t')|\le Cn|I_{\rm old}|\,.
\end{equation}
Since~$m$ is independent of~$N$, iteration will then exclude the size stop. To use~\eqref{eq:tree-length-at-time} at most once per old label, we trace each new admission back to the old label from which it arose.

List the~$q=|I_{\rm new}|$ new labels as~$j_1,\ldots,j_q$ in order of admission, retaining the order fixed above at simultaneous contacts. When~$j_r$ enters, at least one previously admitted particle is within distance~$R$. We take as its parent the smallest eligible label. Explicitly,
\begin{align}
 H_r&=I_{\rm old}\cup\{j_1,\ldots,j_{r-1}\}\,,\\
 \pi(j_r)&=\min\{i\in H_r:|x_i(\tau_{j_r})-x_{j_r}(\tau_{j_r})|\le R\}
 \qquad(1\le r\le q)\,.
\end{align}
We set~$\pi(a)=a$ for~$a\in I_{\rm old}$. A new parent has strictly smaller index in the list, even in the case of simultaneous admissions. Thus,
\begin{equation}
 \pi(j_r)=j_p\ \Longrightarrow\ p<r\,,\qquad
 \pi^q(j_r)=\pi^r(j_r)\in I_{\rm old}\quad(1\le r\le q)\,.
\end{equation}
If~$I_{\rm old}=\varnothing$, no first admission is possible. Otherwise, each new label belongs to exactly one of the sets
\begin{equation}
 A_a=\{j\in I_{\rm new}:\pi^q(j)=a\}\qquad(a\in I_{\rm old})\,.
\end{equation}
Grouping the labels and the parent edges according to this partition gives
\begin{align}
 I_{\rm new}&=\bigsqcup_{a\in I_{\rm old}} A_a\,,\qquad
 I=\bigsqcup_{a\in I_{\rm old}}\big(\{a\}\cup A_a\big)\,,\\
 \mathcal S_a&=\big\{\{j,\pi(j)\}:j\in A_a\big\}\,,\qquad
 |\mathcal S_a|=|A_a|=|\{a\}\cup A_a|-1\,.
\end{align}
Indeed, $\pi(j)\in A_a\cup\{a\}$ for~$j\in A_a$ and each edge has a different later endpoint. The parent paths connect every label of~$A_a$ to~$a$, so~$\mathcal S_a$ is a tree on~$\{a\}\cup A_a$.

\emph{From actual contacts to free positions.}
We want to apply~\eqref{eq:tree-length-at-time} at~$t_k$ to the labels of~$A_a$. We have no bound by~$\varrho$ for the distance between the actual and free positions of the old label~$a$. Its actual path can be used to join the new labels without using its free position.

Indeed, for~$A_a\ne\varnothing$ apply Lemma~\ref{lem:ordering-contacts} to~$\mathcal S_a$ with~$A=A_a$. We take
\begin{align}
 \gamma_i&=x_i\big|_{[t_k,t']}\qquad(i\in\{a\}\cup A_a)\,,\\
 d_{\{j,\pi(j)\}}&=|x_j(\tau_j)-x_{\pi(j)}(\tau_j)|\le R\qquad(j\in A_a)\,,\\
 y_j&=Y_j(t_k)\,,\qquad |y_j-\gamma_j(t_k)|\le\varrho\qquad(j\in A_a)\,.
\end{align}
The last inequality follows from~$t_k\le\tau_j$ and the displacement estimate up to admission. For the order~$\mathbf a\in\mathcal O(A_a)$ given by the lemma, join consecutive labels to obtain a tree on~$A_a$. Its length at the free positions satisfies
\begin{equation}
 L_a=L(\mathbf a;Y(t_k))\le2(R+\varrho)|A_a|+
 2\int_{t_k}^{t'}\sum_{i\in\{a\}\cup A_a}|v_i(u)|\dd u\,.
\end{equation}
If~$|A_a|=1$, the length is zero. We set~$L_a=0$ also for~$A_a=\varnothing$. In the sum over~$a$, each particle of~$I$ occurs just once in the integrals on the right. By~\eqref{simulE} for the fixed set~$I=\B(t')$,
\begin{align}
 \sum_{a\in I_{\rm old}}L_a
 &\le 2(R+\varrho)|I_{\rm new}|+2\int_{t_k}^{t'}\sum_{i\in I}|v_i(u)|\dd u\notag\\
 &\le 2(R+\varrho)|I_{\rm new}|+2\tau\ell\sqrt{2|I|\sup_{u\le t'}E_I(u)}\notag\\
 &\le 2(R+\varrho)|I_{\rm new}|+C\tau\ell\mathcal V_I\,.
\end{align}

\emph{Summing over the old labels.}
There is one term~$Cn$ in~\eqref{eq:tree-length-at-time} for each nonempty~$A_a$. Since~$\mathcal V_I=\mathcal V_{I_{\rm old}}+\mathcal V_{I_{\rm new}}$, we have
\begin{align}
 \mathcal V_{I_{\rm new}}
 &=\sum_{\substack{a\in I_{\rm old}\\A_a\ne\varnothing}}\mathcal V_{A_a}
 \le Cn\,\#\{a\in I_{\rm old}:A_a\ne\varnothing\}
     +\frac C\ell\sum_{a\in I_{\rm old}}L_a\notag\\
 &\le Cn|I_{\rm old}|+C(b+\varrho/\ell+\tau)\mathcal V_{I_{\rm new}}
                  +C\tau\mathcal V_{I_{\rm old}}\,.
\end{align}
We choose~$b,\tau$ so that~$C(b+\tau)\le1/4$ and then take~$N$ large enough that~$C\varrho/\ell\le1/4$. By the bound on the initial velocities,
\begin{align}
 \tfrac12\mathcal V_{I_{\rm new}}&\le Cn|I_{\rm old}|+C\tau\mathcal V_{I_{\rm old}}
 \le C'n|I_{\rm old}|\,,\\
 |\B(t')|&=|I_{\rm old}|+|I_{\rm new}|
 \le |I_{\rm old}|+\mathcal V_{I_{\rm new}}\le C''n|I_{\rm old}|\,.
\end{align}
Iterating from~$\B_0$ through at most~$m$ intervals yields
\begin{equation}
 |\B(t_*)|\le(C''n)^m|\B_0|\le(C''\log N)^m N^{.51}<M
\end{equation}
for sufficiently large~$N$, since~$m$ is fixed. This excludes the size stop and proves~$t_*=h$.

\emph{The force on the remaining particles.}
Let~$G$ be the intersection of the events imposed above. They depend only on the particle inputs, and~$\sup_{0\le\nu\le1}\Pp(G^c)=o(1)$. For~$i\notin\B(h)$, split the sources at time~$t$ according to membership in~$\B(t)$. By the triangle inequality,
\begin{align}
 |F_i(X(t))-F_i(Y(t))|
 &\le |F_i^{\B(t)^c}(X(t))-F_i^{\B(t)^c}(Y(t))|\notag\\
 &\quad+|F_i^{\B(t)}(X(t))|+|F_i^{\B(t)}(Y(t))|\,.
\end{align}
For~$j\notin\B(t)$, $j\ne i$, the two relative positions differ by at most~$2\varrho$ and~$|Y_i(t)-Y_j(t)|>8\varrho$. Along the joining segment the distance to zero is at least~$3|Y_i(t)-Y_j(t)|/4$. Thus, suppressing the time argument, we have on~$G$
\begin{equation}
 |\K(x_i-x_j)-\K(Y_i-Y_j)|
 \le C\varrho|Y_i-Y_j|^{-3}\1_{\{|Y_i-Y_j|>8\varrho\}}\,.
\end{equation}
We can now drop all event and label restrictions on the right. Independence and the bounded free spatial density give
\begin{align}
 &\E\left[\frac{\1_G}{N}\sum_{i\notin\B(h)}
 |F_i^{\B(t)^c}(X)-F_i^{\B(t)^c}(Y)|\right]\notag\\
 &\qquad\le\frac{C\varrho}{N^2}\sum_{i\ne j}
 \E\left[|Y_i-Y_j|^{-3}\1_{\{|Y_i-Y_j|>8\varrho\}}\right]\notag\\
 &\qquad\le C'\varrho\left(1+\int_{8\varrho}^1\frac{\dd r}r\right)=o(\ell)\,.\label{eq:free-force-log-integral}
\end{align}

For an admitted source, we sum first over the targets. The actual distances are at least~$R$ since all contacts were processed, so by~\eqref{eq:remaining-exterior}, on~$G$,
\begin{equation}
 \frac1N\sum_{i\notin\B(h)}|F_i^{\B(t)}(X)|
 \le\frac1N\sum_{j\in\B(t)}
 \left(\frac1N\sum_{i\notin\B(h)}|x_i-x_j|^{-2}\right)
 \le C_{\lambda,b}\frac MN=o(\ell)\,.
\end{equation}
There is no corresponding separation of the free positions. Enlarge the source set to~$\B(h)$ after taking absolute values. For~$D=G\cap\{J\in\B(h)\}$, the independent uniform label gives~$\Pp(D)=\E[\1_G|\B(h)|/N]\le M/N$. By~\eqref{initial-path:restricted-row},
\begin{align}
 \E\left[\frac{\1_G}N\sum_{i\notin\B(h)}|F_i^{\B(t)}(Y)|\right]
 &\le\E\left[\frac{\1_G}N\sum_{j\in\B(h)}
 \frac1N\sum_{i\ne j}|Y_j-Y_i|^{-2}\right]\notag\\
 &=\E\left[\1_D\frac1N\sum_{i\ne J}|Y_J-Y_i|^{-2}\right]
 \le C\left(\frac MN+\ell(M/N)^{1/3}\right)=o(\ell)\,.
\end{align}

\emph{Deterministic times and shorter intervals.}
We set~$G_J=G\cap\{J\notin\B(h)\}$ and~$A_t=|F_J(X(t))-F_J(Y(t))|$. Averaging over~$J$ in the three bounds just obtained yields
\begin{equation}
 a_N=\sup_{0\le\nu\le1}\sup_{0\le t\le h}\ell^{-1}\E[\1_{G_J} A_t]\longrightarrow0\,,\qquad
 \Pp(G_J^c)\le\Pp(G^c)+M/N\,.
\end{equation}
The same event~$G_J$ works on every shorter interval. For each~$\epsilon>0$ and~$0\le\nu\le1$, Markov's inequality gives
\begin{align}
 \sup_{0\le t\le h}\Pp(A_t>\epsilon\ell)
 &\le\Pp(G_J^c)+a_N/\epsilon\,,\\
 \sup_{0<u\le h}\Pp\left(\int_0^u A_t\dd t>\epsilon u\ell\right)
 &\le\Pp(G_J^c)+\sup_{0<u\le h}\frac1{\epsilon u\ell}\int_0^u\E[\1_{G_J} A_t]\dd t
 \le\Pp(G_J^c)+a_N/\epsilon\,.
\end{align}
Taking the supremum over~$\nu$ and recalling that~$\lambda>0$ was arbitrary proves~\eqref{fixedforce} and~\eqref{intforce}.
\end{proof}

\subsection{A comparison in mean for the impulse}\label{ssec:mean-impulse}
We turn to Proposition~\ref{comp}(ii). Throughout this subsection,
\begin{equation}
 \hmin=N^{-67/100}\le h\le c_*\ell\wedge T\,,\qquad
 R=b\ell\,,\qquad M=\lceil N^{33/100}\rceil\,.
\end{equation}
Here,~$0<b,c_*<1$ will be chosen sufficiently small. We join two labels if either their actual or their free trajectories come within~$R$ of each other at the same time. The energy of even a single pair at an exceptionally small initial distance may be large. We allow one such pair and estimate the contribution of its entire component separately.

We explain first how accurately we must estimate the probability of the event we discard. In~\eqref{freebound}, we take the supremum in time before averaging over the particles. If~$H^*=\sup_{t\le T}\mathsf H_N(t)$, then
\begin{equation}
 \sup_{t\le T}\frac1N\sum_i|v_i(t)|\le\sqrt{2H^*}\,,\qquad
 \frac1N\sum_i\sup_{t\le T}|v_i(t)|\le\sqrt{2NH^*}\,.
\end{equation}
The second bound follows from~$|v_i(t)|^2\le2N\mathsf H_N(t)$ separately for each~$i$. We have~$\|\sqrt{H^*}\|_5\le C_T$ by~\eqref{eq:coarse-tracking-moment} with~$p=5/2$. We shall show that the discarded event has probability $O(N^{-1.94})$. By H\"older's inequality and the second bound above, its contribution is at most
\begin{equation}
 CN^{1/2-(4/5)1.94}=CN^{-1.052}
\end{equation}
before division by~$h\ell$. This explains the choice of~$\hmin$. Indeed,
\begin{equation}
 .67>2/3\,,\qquad -1.052+.67+1/3=-73/1500<-1/30\,.
\end{equation}
The first inequality ensures overlap with Lemma~\ref{lem:three-dimensional-small-time}. The other two powers that enter the construction are chosen so that
\begin{equation}
 N^{.32}=o(M)\,,\qquad \frac{M}{N\ell^2}=O(N^{-1/300})\,.
\end{equation}
The first bound allows us to absorb the energy of the exceptional pair when ruling out a component of size~$M$. The second controls the force due to particles that have moved far from their initial positions.

\paragraph{Counting sets of labels with a short tree.}
A component is determined by all the paths. We will bound the probability of an encounter in a component by summing over candidate sets determined by the initial phases. For a set~$I$ of~$s$ labels and a constant~$C_0>0$, let~$T_I$ be the event that there exists a tree~$\mathcal T$ on~$I$ for which
\begin{equation}\label{tree}
 L_{\mathcal T}(X(0))=\sum_{\{i,j\}\in\mathcal T}|x_i^\circ-x_j^\circ|
 \le C_0(b+c_*)\ell\mathcal V_I\,.
\end{equation}
A singleton has a tree of length zero. We first count these sets, retaining the initial velocity weights. We then show why the components of interest satisfy~\eqref{tree} for a choice of~$C_0$ independent of~$b,c_*$.

\Needspace{15\baselineskip}
\begin{lemma}[Weighted count with one or two prescribed labels]\label{lem:free-weighted-trees}
We write~$\mathcal I_i=(z_i^\circ,W_i)$ for the input of particle~$i$. We fix
\begin{equation}
 C_0>0\,,\qquad 0<2\eta<\kappa\,,\qquad 0<\theta<1\,.
\end{equation}
There exist~$C=C(\eta)<\infty$ and~$\delta=\delta(C_0,\eta,\theta)>0$ such that for all~$b,c_*>0$ with~$b+c_*\le\delta$ and all distinct labels~$i,j$,
\begin{align}
 \E\left[\sum_{\substack{|I|=s\\i\in I}}
 e^{\eta\mathcal V_I}\1_{T_I}\right]
 &\le C\theta^{s-1}\qquad(1\le s\le N)\,,\label{eq:gaussian-component-energy-tail}\\
 \E\left[\sum_{\substack{|I|=s\\i,j\in I}}
 e^{\eta\mathcal V_I}\1_{T_I}\,\middle|\,\mathcal I_i,\mathcal I_j\right]
 &\le C\theta^{s-2} e^{2\eta(|v_i^\circ|^2+|v_j^\circ|^2)}
 \qquad(2\le s\le N)\,.\label{eq:gaussian-two-root-weight}
\end{align}
Here,~$C$ and~$\delta$ may also depend on the bounds in~\eqref{eq:initial-data-polynomial-gaussian-envelope}.
\end{lemma}
\begin{proof}

\emph{Prescribing the endpoints.}
For~$i\in I$ and, in the second line, $j\in I\setminus\{i\}$, we set
\begin{align}
 \mathcal O_i(I)&=\{\mathbf a\in\mathcal O(I):a_1=i\}\,,\\
 \mathcal O_{i,j}(I)&=\{\mathbf a\in\mathcal O(I):a_1=i,\ a_s=j\}\,.
\end{align}
On~$T_I$, by~\eqref{eq:order-with-endpoints}, we can find in each of these sets a list~$\mathbf a$ such that
\begin{equation}
 L(\mathbf a;X(0))\le 2C_0(b+c_*)\ell\mathcal V_I\,.
\end{equation}
For the first set and~$s\ge2$, we choose any last label other than~$i$. For~$s=1$, take the list~$(i)$. We set
\begin{equation}
 q=\frac{\eta}{2C_0(b+c_*)\ell}\,,\qquad
 w(v)=e^{2\eta(1+|v|^2)}\,.
\end{equation}
For the list just obtained,
\begin{equation}
 qL(\mathbf a;X(0))\le\eta\mathcal V_I
 \quad\Longrightarrow\quad
 \eta\mathcal V_I\le2\eta\mathcal V_I-qL(\mathbf a;X(0))\,.
\end{equation}
Writing~$\mathcal O$ for either prescribed set of lists, we deduce that
\begin{align}
 e^{\eta\mathcal V_I}\1_{T_I}
 &\le\sum_{\mathbf a\in\mathcal O}\exp\big(2\eta\mathcal V_I-qL(\mathbf a;X(0))\big)\notag\\
 &=\sum_{\mathbf a\in\mathcal O}
   \prod_{r=1}^s w(v_{a_r}^\circ)
   \prod_{r=1}^{s-1}e^{-q|x_{a_{r+1}}^\circ-x_{a_r}^\circ|}\,.
\end{align}
We sum over the possible orders of the labels only. The number of trees witnessing~$T_I$ plays no role.

\emph{Integration along a list.}
By~\eqref{eq:initial-data-polynomial-gaussian-envelope}, uniformly in~$y$,
\begin{align}
 \iint f^\circ(x,v)w(v)e^{-q|x-y|}\dd x\dd v
 &\le C_\eta\int e^{-q|x-y|}\dd x
 =\frac{8\pi C_\eta}{q^3}\le\frac{\theta}{N}\,,\\
 \iint f^\circ(x,v)w(v)\dd x\dd v
 &\le C_\eta\int\la x\ra^{-m}\dd x\int e^{-(\kappa-2\eta)|v|^2}\dd v<\infty\,.
\end{align}
Indeed, we choose~$\delta$ in the first line so that
\begin{equation}
 \frac{8\pi C_\eta}{q^3}
 =\frac{8\pi C_\eta}{N}\left(\frac{2C_0}{\eta}\right)^3(b+c_*)^3
 \le\frac{8\pi C_\eta}{N}\left(\frac{2C_0\delta}{\eta}\right)^3
 \le\frac{\theta}{N}\,.
\end{equation}

With only~$a_1=i$ prescribed, integrate successively over the inputs of~$a_s,\ldots,a_2$. At the step for~$a_r$, the only remaining exponential involving its position joins it to~$a_{r-1}$. Thus, for each fixed list,
\begin{align}
 &\E\left[\prod_{r=1}^s w(v_{a_r}^\circ)
         \prod_{r=1}^{s-1}e^{-q|x_{a_{r+1}}^\circ-x_{a_r}^\circ|}\right]\notag\\
 &\qquad\le\left(\frac{\theta}N\right)^{s-1}
      \iint f^\circ(x,v)w(v)\dd x\dd v
 \le C_\eta\left(\frac{\theta}N\right)^{s-1}.
\end{align}
For~$s=1$, only the integral over the input of~$i$ remains.

With both endpoints prescribed, we condition on~$\mathcal I_i,\mathcal I_j$. The intervening inputs retain their independent laws. We bound the exponential joining~$a_{s-1}$ to~$a_s=j$ by one, so that
\begin{align}
 &\prod_{r=1}^s w(v_{a_r}^\circ)\prod_{r=1}^{s-1}e^{-q|x_{a_{r+1}}^\circ-x_{a_r}^\circ|}\notag\\
 &\qquad\le w(v_i^\circ)w(v_j^\circ)
       \prod_{r=2}^{s-1}\big(w(v_{a_r}^\circ)e^{-q|x_{a_r}^\circ-x_{a_{r-1}}^\circ|}\big)\,.
\end{align}
Integrating over the inputs of~$a_{s-1},\ldots,a_2$, we obtain
\begin{align}
 &\E\left[\prod_{r=1}^s w(v_{a_r}^\circ)
 \prod_{r=1}^{s-1}e^{-q|x_{a_{r+1}}^\circ-x_{a_r}^\circ|}
 \,\middle|\,\mathcal I_i,\mathcal I_j\right]\notag\\
 &\qquad\le w(v_i^\circ)w(v_j^\circ)\left(\frac\theta N\right)^{s-2}
 = e^{4\eta}e^{2\eta(|v_i^\circ|^2+|v_j^\circ|^2)}
 \left(\frac\theta N\right)^{s-2}.
\end{align}
For~$s=2$, there are no intervening inputs and both endpoint weights remain.

\Needspace{11\baselineskip}
\emph{Counting the lists.}
Each list determines its set~$I$. With the first entry prescribed, there are~$s-1$ places to fill from~$[N]\setminus\{i\}$, without replacement. With both endpoints prescribed, there are~$s-2$ places to fill from~$[N]\setminus\{i,j\}$. Hence,
\begin{align}
 \sum_{\substack{|I|=s\\i\in I}}|\mathcal O_i(I)|
 &=\binom{N-1}{s-1}(s-1)!=\frac{(N-1)!}{(N-s)!}\le N^{s-1}\,,\\
 \sum_{\substack{|I|=s\\i,j\in I}}|\mathcal O_{i,j}(I)|
 &=\binom{N-2}{s-2}(s-2)!=\frac{(N-2)!}{(N-s)!}\le N^{s-2}\,.
\end{align}
Multiplying the two bounds for a single list by the respective counts gives
\begin{align}
 \E\left[\sum_{\substack{|I|=s\\i\in I}} e^{\eta\mathcal V_I}\1_{T_I}\right]
 &\le CN^{s-1}(\theta/N)^{s-1}=C\theta^{s-1}\,,\\
 \E\left[\sum_{\substack{|I|=s\\i,j\in I}}
 e^{\eta\mathcal V_I}\1_{T_I}\,\middle|\,\mathcal I_i,\mathcal I_j\right]
 &\le w(v_i^\circ)w(v_j^\circ)N^{s-2}(\theta/N)^{s-2}
 =w(v_i^\circ)w(v_j^\circ)\theta^{s-2}\,.
\end{align}
This proves~\eqref{eq:gaussian-component-energy-tail} and~\eqref{eq:gaussian-two-root-weight}.
\end{proof}

\paragraph{The graph of encounters.}
For each unordered pair~$e=\{i,j\}$, $i<j$, we set
\begin{equation}
 t_e=\inf\{u\in[0,h]:\min\{|x_i(u)-x_j(u)|,|Y_i(u)-Y_j(u)|\}\le R\}\,,
 \qquad\inf\varnothing=\infty\,.
\end{equation}
At time~$t$, the graph on~$[N]$ has edge set~$\{e:t_e\le t\}$. Thus, an edge is retained after the first contact. Call a pair exceptional if~$|x_i^\circ-x_j^\circ|<N^{-.99}$. A component containing no exceptional pair will be called ordinary. For each fixed~$b>0$ and all sufficiently large~$N$,
\begin{equation}
 |x_i^\circ-x_j^\circ|<N^{-.99}<b\ell=R
 \quad\Longrightarrow\quad t_{\{i,j\}}=0\,.
\end{equation}
Thus, the endpoints of every exceptional pair belong to the same component from time zero.

The event~$T_I$ depends only on the initial phases of the labels in~$I$. Membership in a component depends on the trajectories of all~$N$ particles. To pass from components to the sets counted in Lemma~\ref{lem:free-weighted-trees}, we need the implication
\begin{equation}
 I\text{ is an ordinary component at time }h
 \quad\Longrightarrow\quad T_I\text{ holds}
\end{equation}
simultaneously for all~$I$ on an event of large probability. The next proof will determine~$C_0$ from the geometry of the encounters. We then apply Lemma~\ref{lem:free-weighted-trees} for this~$C_0$, taking
\begin{equation}
 \eta=\kappa/4\,,\qquad \theta=1/2
\end{equation}
throughout the remainder of this subsection.

\Needspace{20\baselineskip}
\begin{lemma}[Size and energy of the components]\label{lem:encounter-components}
There exist~$C_0,C_1,C_{\rm ext},C>0$ and~$\delta\in(0,1)$, depending only on the initial data, such that~\eqref{eq:gaussian-component-energy-tail}--\eqref{eq:gaussian-two-root-weight} hold for this~$C_0$ whenever $b+c_*\le\delta$. Moreover, for every~$b,c_*>0$ with~$b+c_*\le\delta$, there is~$N_0=N_0(b,c_*)$ such that for all
\begin{equation}
 N\ge N_0\,,\qquad 0\le\nu\le1\,,\qquad
 \hmin\le h\le c_*\ell\wedge T
\end{equation}
there is an event
\begin{equation}
 G\in\sigma(\mathcal I_1,\ldots,\mathcal I_N)\,,\qquad
 \Pp(G^c)\le CN^{-1.94}\,,
\end{equation}
on which the following hold.

\emph{(i)} There is at most one exceptional pair. Moreover,
\begin{subequations}\label{eq:full-component-exterior}
\begin{align}
 \max_i\sup_{u\le h}|W_i(u)|&\le C\sqrt{hn}\,,\\
 \sup_{\substack{u\le h\\y\in\R^3}}\frac1N
 \sum_{j:\,|Z_j(u)-y|\ge R}|Z_j(u)-y|^{-2}
 &\le C_{\rm ext}\qquad(Z=X,Y)\,.
\end{align}
\end{subequations}
\emph{(ii)} Every component~$I$ at time~$h$ has~$s=|I|<M$ and
\begin{equation}\label{energy}
 \sup_{u\le h}E_I(u)\le C\left(\mathcal V_I+
 N^{.32}\1_{\{I\text{ contains the exceptional pair}\}}\right).
\end{equation}
Every ordinary component satisfies~\eqref{tree} with the above constant~$C_0$ and
\begin{equation}\label{eq:ordinary-speed}
 s\le\mathcal V_I\le C_1n\,,\qquad
 \max_{i\in I}\sup_{u\le h}|v_i(u)|\le C\sqrt{\mathcal V_I}\,.
\end{equation}
For the component containing the exceptional pair, if present,
\begin{equation}\label{initial-path:deep-speed}
 \max_{i\in I}\sup_{u\le h}|v_i(u)|\le CN^{.17}\,.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Initial events.}
For two pairs sharing one endpoint, condition on the position at that endpoint. For~$a>0$,
\begin{align}
 \Pp(|x_i^\circ-x_j^\circ|<a,\ |x_i^\circ-x_k^\circ|<a)
 &=\int\rho(x)\left(\int_{B(x,a)}\rho(y)\dd y\right)^2\dd x\le Ca^6
\end{align}
for distinct~$i,j,k$. For two disjoint pairs, the same bound follows by independence. To count unordered choices of two distinct pairs with a common label, choose three labels and then their common label. For disjoint pairs, choose four labels and then the partner of the smallest one. There are therefore~$3\binom N3$ and~$3\binom N4$ choices, respectively. A union bound gives
\begin{align}
 &\Pp\left(\text{at least two exceptional pairs or }
         \min_{i<j}|x_i^\circ-x_j^\circ|<N^{-1.32}\right)\notag\\
 &\qquad\le C\left(3\binom N3+3\binom N4\right)(N^{-.99})^6
          +C\binom N2(N^{-1.32})^3\notag\\
 &\qquad\le C'(N^{-1.94}+N^{-1.96})\le C''N^{-1.94}\,.\label{initial-path:lowest}
\end{align}
We retain the complement. By the Gaussian velocity bound in~\eqref{eq:initial-data-polynomial-gaussian-envelope} and reflection in each coordinate of~$W_i$,
\begin{equation}
 \Pp\left(\max_i|v_i^\circ|>A\sqrt n\ \text{or}\
 \max_i\sup_{u\le h}|W_i(u)|>A\sqrt{hn}\right)
 \le CNe^{-cA^2n}\le C'N^{-12}
\end{equation}
for~$A$ large. We impose both bounds and the simultaneous estimates of Lemmas~\ref{lem:group-work} and~\ref{lem:initial-balls-free}.

Omitting the possible exceptional edge, we have by~\eqref{eq:initial-annulus-free}
\begin{equation}
 \max_i\frac1N\sum_{\substack{j\ne i\\|x_i^\circ-x_j^\circ|\ge N^{-.99}}}
 |x_i^\circ-x_j^\circ|^{-1}\le C(1+nN^{-.01})\le C'\,.
\end{equation}
The omitted edge contributes at most~$N^{1.32}/N=N^{.32}$, and only to sets containing both endpoints. Thus, for every~$I$,
\begin{equation}
 E_I(0)\le C(\mathcal V_I+D_I)\,,\qquad
 D_I=N^{.32}\1_{\{I\text{ contains the exceptional pair}\}}\,.
\end{equation}

\emph{The stopping rule.}
We write~$I_i(t)$ for the component of~$i$ at time~$t$. We stop at~$h$ or at the first time~$t$ at which either
\begin{equation}
 \max_i|I_i(t)|\ge M
 \quad\text{or}\quad
 \#\left\{i:\sup_{u\le t}|x_i(u)-x_i^\circ|\ge n^2\ell\right\}>M\,.
\end{equation}
We denote this time by~$t_*$. The second count includes every label that has reached the displacement threshold, even if it has since returned. The free displacements satisfy
\begin{equation}
 \max_i\sup_{u\le h}|Y_i(u)-x_i^\circ|
 \le h(A\sqrt n+\sqrt{2\nu}A\sqrt{hn})<n^2\ell\,.
\end{equation}

\emph{The exterior force up to the stop.}
We set~$a=n^2\ell$. For~$Z=X,Y$ and~$0\le u\le t_*$, let
\begin{equation}
 S_Z(u)=\{j:|Z_j(u)-x_j^\circ|\le a\}\,.
\end{equation}
We claim that~$|[N]\setminus S_Z(u)|\le M$. This follows for~$Y$ from the preceding estimate and for~$X$ at~$u<t_*$ from the stopping rule. At~$t_*$ itself, every label in~$[N]\setminus S_X(t_*)$ has moved \emph{strictly more} than~$a$. If there are any such labels, continuity and finiteness give a common~$u<t_*$ at which all of them had already reached~$a$. Hence,
\begin{equation}
 |[N]\setminus S_X(t_*)|
 \le\#\left\{j:\sup_{r\le u}|x_j(r)-x_j^\circ|\ge a\right\}\le M\,.
\end{equation}
We use~\eqref{eq:displaced-exterior} on~$S_Z(u)$ and bound the contribution from each remaining label by~$1/(NR^2)$. For every~$y\in\R^3$, we obtain
\begin{align}
 \frac1N\sum_{j:\,|Z_j(u)-y|\ge R}|Z_j(u)-y|^{-2}
 &\le\frac{M+C(Na^3+n)}{NR^2}+C\left(1+\frac{n}{Na^2}\right)\notag\\
 &\le C_b\left(N^{-1/300}+\ell(n^6+n)\right)+C(1+\ell n^{-3})
 \le C_{\rm ext}\,.\label{eq:component-exterior}
\end{align}
For each fixed~$b$, the first term in the last line tends to zero. We can therefore fix~$C_{\rm ext}$ independently of~$b,c_*$ by taking~$N$ sufficiently large depending on~$b$.

\emph{Resolving simultaneous contacts.}
A single contact can join only two components, whereas all the contacts at one time can join arbitrarily many. We will need the energy estimate also for the intermediate unions obtained by inserting the edges one at a time.

We order the pairs with~$t_e\le t_*$ by increasing~$t_e$, breaking ties lexicographically in~$(i,j)$ with~$i<j$. We start with the singleton components, each with its empty tree. On inserting~$e=\{i,j\}$, leave the trees unchanged if~$i,j$ are already in the same component. Otherwise, if their current components are~$I_1,I_2$ with trees~$\mathcal S_1,\mathcal S_2$, set
\begin{align}
 I&=I_1\sqcup I_2\,,\qquad
 \mathcal S_I=\mathcal S_1\sqcup\mathcal S_2\sqcup\{e\}\,,\\
 |\mathcal S_I|&=(|I_1|-1)+(|I_2|-1)+1=|I|-1\,.
\end{align}
The new edge connects the two trees, so~$\mathcal S_I$ is a tree on~$I$. After all pairs with~$t_e\le t$ have been processed, we recover exactly the components at time~$t$.

\emph{Energy of an intermediate component.}
We fix~$t\le t_*$. Let~$I$ be a component after all pairs with~$t_e<t$ and any initial segment of the pairs with~$t_e=t$ have been processed. For~$i\in I$ and~$j\notin I$,
\begin{equation}
 t_{\{i,j\}}\ge t
 \quad\Longrightarrow\quad
 |x_i(u)-x_j(u)|>R\quad(0\le u<t)\,.
\end{equation}
Indeed, an earlier contact would have joined their components. At time~$t$ itself, there may still be an edge to insert. Since we integrate in time, the strict inequality up to~$t$ suffices. By~\eqref{eq:component-exterior}, for~$i\in I$,
\begin{equation}
 \int_0^t|F_i^{I^c}(X(u))|\dd u
 \le\int_0^t\frac1N\sum_{\substack{j\ne i\\|x_i(u)-x_j(u)|\ge R}}
 |x_i(u)-x_j(u)|^{-2}\dd u\le C_{\rm ext}h\,.
\end{equation}
For~$t=0$, both integrals vanish. If~$s=|I|\le2M$, then~\eqref{eq:group-energy-bound} gives
\begin{align}
 \sup_{u\le t}\sqrt{1+E_I(u)}
 &\le C\sqrt{\mathcal V_I+D_I}+Csh+\sqrt s\notag\\
 &\le C'\sqrt{\mathcal V_I+D_I}\,,
\end{align}
since~$h\sqrt{2M}=o(1)$ and~$s\le\mathcal V_I$. This proves the bound in~\eqref{energy} up to~$t$ for every such~$I$.

\emph{A short tree on the initial positions.}
We keep~$t$ and~$I$ as above, with~$s\le2M$, and consider the tree~$\mathcal S_I$. A label may meet one neighbor along its actual trajectory and another along its free trajectory. Since~$Y_i(0)=x_i(0)=x_i^\circ$, we can concatenate the reversed free path with the actual path. We set
\begin{equation}
 \gamma_i(u)=
 \begin{cases}
  Y_i(-u)&-t\le u<0\,,\\
  x_i(u)&0\le u\le t\,.
 \end{cases}
\end{equation}
For each~$e=\{i,j\}\in\mathcal S_I$, we take
\begin{equation}
 u_e=\begin{cases}
 t_e& |x_i(t_e)-x_j(t_e)|\le R\,,\\
 -t_e&\text{otherwise}\,.
 \end{cases}
 \qquad\text{Then}\qquad
 |\gamma_i(u_e)-\gamma_j(u_e)|\le R\,.
\end{equation}
The two contributions to the total length of the curves satisfy
\begin{align}
 \int_0^t\sum_{i\in I}|v_i(u)|\dd u
 &\le h\sqrt{2s\sup_{u\le t}E_I(u)}
 \le Ch\sqrt{s(\mathcal V_I+D_I)}\,,\\
 \int_0^t\sum_{i\in I}|\dot Y_i(u)|\dd u
 &\le h\left(\sqrt{s\sum_{i\in I}|v_i^\circ|^2}+s\sqrt{2\nu}A\sqrt{hn}\right)
 \le Ch\sqrt{s\mathcal V_I}\,.
\end{align}
We apply Lemma~\ref{lem:ordering-contacts} with all labels of~$I$ selected and~$y_i=\gamma_i(0)=x_i^\circ$. Joining successive labels in the resulting order~$\mathbf a$ gives a tree~$\mathcal T$ on~$I$ with
\begin{align}
 L_{\mathcal T}(X(0))=L(\mathbf a;X(0))
 &\le 2\sum_{e=\{i,j\}\in\mathcal S_I}|\gamma_i(u_e)-\gamma_j(u_e)|
       +2\sum_{i\in I}\int_{-t}^t|\dot\gamma_i(u)|\dd u\notag\\
 &\le 2(s-1)b\ell+Ch\sqrt{s(\mathcal V_I+D_I)}\,.
\end{align}
For an ordinary component, $D_I=0$. If~$s\ge M$, even in the presence of the exceptional pair, we have
\begin{equation}
 D_I\le N^{.32}\le M\le s\le\mathcal V_I\,.
\end{equation}
In either case, since~$s\le\mathcal V_I$,
\begin{align}
 L_{\mathcal T}(X(0))
 &\le 2b\ell s+Cc_*\ell\sqrt{s(\mathcal V_I+D_I)}\notag\\
 &\le (2b+\sqrt2\,Cc_*)\ell\mathcal V_I
 \le C_0(b+c_*)\ell\mathcal V_I\,.
\end{align}
We fix~$C_0\ge\max\{2,\sqrt2\,C\}$, independently of~$b,c_*$. Thus,~\eqref{tree} holds for every intermediate component of size at most~$2M$ which is ordinary or has at least~$M$ labels.

\emph{Removing the stop.}
With this choice of~$C_0$ and the fixed~$\eta,\theta$, we choose~$\delta\in(0,1)$ so that Lemma~\ref{lem:free-weighted-trees} applies whenever~$b+c_*\le\delta$. Each set~$I$ of size~$s$ is counted once for each of its~$s$ labels. Thus,
\begin{equation}
 \sum_{|I|=s}e^{\eta\mathcal V_I}\1_{T_I}
 =\frac1s\sum_{i=1}^N\sum_{\substack{|I|=s\\i\in I}}e^{\eta\mathcal V_I}\1_{T_I}\,.
\end{equation}
By~\eqref{eq:gaussian-component-energy-tail},
\begin{align}
 \Pp\big(\exists I\ne\varnothing:\ T_I\text{ holds and }\mathcal V_I>C_1n\big)
 &\le e^{-\eta C_1n}\sum_{s=1}^N\frac1s\sum_{i=1}^N
 \E\left[\sum_{\substack{|I|=s\\ i\in I}}e^{\eta\mathcal V_I}\1_{T_I}\right]\notag\\
 &\le CN^{1-\eta C_1}\sum_{s=1}^N\frac{\theta^{s-1}}s\le C'N^{-12}
\end{align}
provided~$\eta C_1\ge13$. We fix such a~$C_1$ and exclude this event.

Suppose some component has at least~$M$ labels at~$t_*$. In the fixed order of insertion, take the first edge~$e$ for which a component reaches or exceeds~$M$. It must join two distinct components. At this step, we have
\begin{equation}
 |I_1|,|I_2|\le M-1\,,\qquad
 M\le|I_1\sqcup I_2|=|I_1|+|I_2|\le2M-2\,.
\end{equation}
We apply the preceding estimates at~$t=t_e$ to~$I=I_1\sqcup I_2$ before inserting any further edges. Since~$|I|\ge M$, we have~$T_I$ even if~$I$ contains the exceptional pair. It follows that
\begin{equation}
 M\le|I|\le\mathcal V_I\le C_1n<M\,,
\end{equation}
a contradiction. This argument includes contacts at zero and does not require a size bound on the union formed by all the contacts at~$t_e$.

Every ordinary component~$I$ at~$t_*$ now satisfies~$T_I$, so~$\mathcal V_I\le C_1 n$. By the energy bound for the entire past of this set,
\begin{align}
 \max_{i\in I}\sup_{u\le t_*}|v_i(u)|&\le\sqrt{2\sup_{u\le t_*}E_I(u)}
 \le C\sqrt{\mathcal V_I}\,,\\
 \max_{i\in I}\sup_{u\le t_*}|x_i(u)-x_i^\circ|&\le Ch\sqrt{C_1n}<n^2\ell\,.
\end{align}
Let~$I_*$ be the component of the exceptional pair at~$t_*$, with~$I_*=\varnothing$ if the pair is absent. We have just shown that
\begin{equation}
 \left\{i:\sup_{u\le t_*}|x_i(u)-x_i^\circ|\ge n^2\ell\right\}\subseteq I_*\,,\qquad
 |I_*|<M\,.
\end{equation}
Thus, the displacement condition cannot hold either. We have~$t_*=h$, so~\eqref{eq:component-exterior} gives~\eqref{eq:full-component-exterior} on the whole interval, and~\eqref{energy}--\eqref{eq:ordinary-speed} follow.

Finally, in the component containing the exceptional pair,
\begin{equation}
 \max_{i\in I}\sup_{u\le h}|v_i(u)|
 \le C\sqrt{\mathcal V_I+N^{.32}}
 \le C'\sqrt{Mn+N^{.32}}\le C''N^{.17}\,,
\end{equation}
which is~\eqref{initial-path:deep-speed}. The retained events involve only the particle inputs. For their intersection~$G$,~\eqref{initial-path:lowest} and the subsequent exclusions give
\begin{equation}
 \Pp(G^c)\le CN^{-1.94}+C'N^{-12}\le C''N^{-1.94}\,.
\end{equation}
All lower bounds on~$N$ can be met by a single~$N_0(b,c_*)$, uniformly in the indicated ranges of~$\nu$ and~$h$.
\end{proof}

\paragraph{A sharper estimate for a free encounter.}
To see why~\eqref{eq:free-encounter-volume} alone will not suffice, consider a component of fixed size~$s\ge2$. We will compare positions up to a distance~$\varrho_s=\sqrt{sh/N}$. After summing over possible partners, we need an upper bound of order~$h^2$ for the probability of an encounter. Since $Nh\ge N^{.33}$, the bound obtained from the volume estimate exceeds the required bound by a factor tending to infinity. Indeed,
\begin{equation}
 Nh\varrho_s^2=sh^2\,,\qquad
 \frac{N(h\varrho_s)^{3/2}}{Nh\varrho_s^2}
 =\sqrt{h/\varrho_s}=(Nh/s)^{1/4}\,.
\end{equation}
For large relative velocities, the particles spend little time close to one another. We use this fact to gain the missing factor.

\Needspace{11\baselineskip}
\begin{lemma}[A two-particle estimate]\label{lem:free-pair-test}
Let~$\beta:[0,h]\to\R^3$ be continuously differentiable with~$\|\dot\beta\|_\infty\le U$. For~$0<\varrho<h$, suppose~$U^3\sqrt{h/\varrho}\le C_2$. We set~$r(t)=|z+tw+\beta(t)|$. For~$K_0\ge1$ and~$\mathfrak m_\eta$ as in Lemma~\ref{lem:two-free-trajectories},
\begin{equation}\label{initial-path:pair-test}
 \mathfrak m_\eta\left(\min_{t\le h}r(t)\le8\varrho\ \text{or}\
       \int_0^h r(t)^{-2}\dd t>(K_0\varrho)^{-1}\right)
 \le C_{K_0} h\varrho^2\,.
\end{equation}
The constant depends only on~$K_0,C_2$ and the density bound in~\eqref{eq:free-pair-density}.
\end{lemma}
\begin{proof}
Since~$U^3\le C_2$ and the curve~$tw+\beta(t)$ has length at most~$h(|w|+U)$, applying~\eqref{eq:free-encounter-tube} and then~\eqref{eq:free-pair-density} bounds the measure of the first event by
\begin{equation}
 C\int_{\R^3}\big(\varrho^3+h(|w|+U)\varrho^2\big)e^{-c|w|^2}\dd w
 \le C'h\varrho^2\,.
\end{equation}
For the second event, we split according to the size of~$w$. On~$|w|\le\max\{2U,\sqrt{\varrho/h}\}$, use~\eqref{eq:free-encounter-volume} with~$d=K_0\varrho$. The measure of this part is at most
\begin{align}
 C_{K_0}(h\varrho)^{3/2}\left(U^3+(\varrho/h)^{3/2}\right)
 &=C_{K_0}h\varrho^2\left(U^3\sqrt{h/\varrho}+\varrho/h\right)
 \le C'_{K_0}h\varrho^2\,.
\end{align}

For~$|w|>\max\{2U,\sqrt{\varrho/h}\}$, we set~$r_*=\min_{t\le h}r(t)$ and use the signed coordinate in the direction of~$w$,
\begin{align}
 \xi(t)&=(z+tw+\beta(t))\cdot\frac{w}{|w|}\,,\\
 \dot\xi(t)&\ge|w|-U>|w|/2\,,\qquad
 2r(t)^2\ge r_*^2+\xi(t)^2\,.
\end{align}
When~$r_*>0$, changing variables gives
\begin{equation}
 \int_0^h r(t)^{-2}\dd t
 \le\frac4{|w|}\int_{\xi(0)}^{\xi(h)}\frac{\dd u}{r_*^2+u^2}
 \le\frac{4\pi}{|w|r_*}\,.
\end{equation}
Thus, the second event requires~$r_*<4\pi K_0\varrho/|w|$, also true when~$r_*=0$. We apply~\eqref{eq:free-encounter-tube} at this radius, use~$|w|+U\le3|w|/2$ and integrate in~$s=|w|$. We obtain the bound
\begin{align}
 C_{K_0}\int_{\sqrt{\varrho/h}}^\infty
 \left(\frac{\varrho^3}{s^3}+\frac{h\varrho^2}s\right)e^{-cs^2}s^2\dd s
 &\le C'_{K_0}\left(\varrho^3(1+\log(h/\varrho))+h\varrho^2\right)\notag\\
 &\le C''_{K_0}h\varrho^2\,,
\end{align}
where we split the first integral at one and used~$x(1+\log(1/x))\le1$ for~$0<x\le1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{comp}(ii)]
We take~$\delta,C_{\rm ext}$ as in Lemma~\ref{lem:encounter-components}. We fix
\begin{equation}
 b=\delta/2\,,\qquad K_0=16\,,\qquad
 0<c_*\le\delta/2\quad\text{such that}\quad C_{\rm ext}c_*^{3/2}<1/4\,.
\end{equation}
In particular,
\begin{equation}
 b+c_*\le\delta\,,\qquad C_{\rm ext}c_*^{3/2}+\frac4{K_0}<\frac12\,.
\end{equation}
We first take~$N$ sufficiently large and work with the event~$G$ given by that lemma.

\emph{Marking a component.}
To apply Lemma~\ref{lem:free-pair-test}, we need a deterministic bound on the noise in the relative velocity. Let~$A$ be the constant in the Brownian bound on~$G$. As in Remark~\ref{rem:stopped-free-noise}, stop each Brownian motion separately, taking
\begin{equation}
 \tau_i=\inf\{t\ge0:|W_i(t)|\ge2A\sqrt{hn}\}\,,\qquad
 Y_i^\tau(t)=x_i^\circ+tv_i^\circ+\sqrt{2\nu}\int_0^tW_i(u\wedge\tau_i)\dd u\,.
\end{equation}
These paths are independent and agree with~$Y_i$ through time~$h$ on~$G$. The stopped paths are used only to test pairs. We keep the original free paths in~$B_i$ and in~\eqref{initial-path:restricted-row}. For a pair of stopped paths, the noise term in the relative position satisfies
\begin{equation}
 \dot\beta(t)=\sqrt{2\nu}\big(W_i(t\wedge\tau_i)-W_j(t\wedge\tau_j)\big)\,,\qquad
 \|\dot\beta\|_\infty\le4\sqrt2 A\sqrt{hn}\eqqcolon U\,.
\end{equation}

On~$G$, we consider an ordinary component~$I$ of size~$s$ at time~$h$. Suppose that each internal pair contributes at most~$1/(N\varrho_s)$ to the time integral of the force magnitude on a label. For each~$i\in I$, the contribution of these forces to its displacement then satisfies
\begin{equation}
 \sup_{t\le h}\left|\int_0^t(t-u)F_i^I(X(u))\dd u\right|
 \le\frac hN\sum_{j\in I\setminus\{i\}}\int_0^h|x_i(u)-x_j(u)|^{-2}\dd u
 \le\frac{hs}{N\varrho_s}\,.
\end{equation}
This suggests choosing
\begin{equation}
 \varrho_s=\sqrt{sh/N}\,,\qquad \frac{hs}{N\varrho_s}=\varrho_s\,.
\end{equation}
Since~$s\le C_1n$ and~$N^{-.67}\le h\le c_*\ell$, the hypotheses of Lemma~\ref{lem:free-pair-test} hold uniformly. Indeed,
\begin{align}
 \frac{\varrho_s}h&=\sqrt{\frac{s}{Nh}}\le\sqrt{\frac{C_1n}{N^{.33}}}=o(1)\,,\\
 U^3\sqrt{h/\varrho_s}
 &\le C(hn)^{3/2}(Nh)^{1/4}\le C'n^{3/2}N^{-1/3}=o(1)\,.
\end{align}
We denote by~$D_{ij}(\varrho_s)$ the event in~\eqref{initial-path:pair-test} with~$r(t)=|Y_i^\tau(t)-Y_j^\tau(t)|$ and~$\varrho=\varrho_s$. We mark the component if this event occurs for any pair of its labels.

We write~$\mathcal A$ for the labels in marked ordinary components, $\mathcal U$ for those in unmarked ordinary components and~$\mathcal P$ for those in the component containing the exceptional pair, if present. We take~$\mathcal P=\varnothing$ if there is no such pair. On~$G$, these sets partition~$[N]$. We set all three sets equal to~$\varnothing$ off~$G$. We estimate first how many labels are marked, keeping a weight to control their velocities.

\emph{Conditioning on the two particle inputs.}
The component depends on all the trajectories, so we cannot apply~\eqref{initial-path:pair-test} conditionally on the component. Instead, sum over the sets satisfying~\eqref{tree}. Writing~$I(l)$ for the component of~$l$ at time~$h$, we have for every fixed~$k\ge0$,
\begin{equation}
 \frac1N\sum_{l\in\mathcal A}\mathcal V_{I(l)}^k
 \le\frac1N\sum_{s=2}^{\lfloor C_1n\rfloor}s
 \sum_{i<j}\1_{D_{ij}(\varrho_s)}
 \sum_{\substack{|I|=s\\i,j\in I}}\mathcal V_I^k\1_{T_I}\,.
\end{equation}
Indeed, every marked component~$I$ is ordinary. For~$s=|I|$, Lemma~\ref{lem:encounter-components} and the definition of marking give
\begin{equation}
 2\le s\le C_1n\,,\qquad
 \1_{T_I}\sum_{\substack{i<j\\i,j\in I}}\1_{D_{ij}(\varrho_s)}\ge1\,.
\end{equation}
Thus, its contribution~$s\mathcal V_I^k$ on the left occurs at least once on the right.

For fixed~$i,j,s$, let~$\mathcal G_{ij}=\sigma(\mathcal I_i,\mathcal I_j)$. Since~$D_{ij}(\varrho_s)$ is~$\mathcal G_{ij}$-measurable, we have
\begin{align}
 &\E\left[\1_{D_{ij}(\varrho_s)}
        \sum_{\substack{|I|=s\\i,j\in I}}\mathcal V_I^k\1_{T_I}\right]\notag\\
 &\qquad=\E\left[\1_{D_{ij}(\varrho_s)}
    \E\left[\sum_{\substack{|I|=s\\i,j\in I}}\mathcal V_I^k\1_{T_I}
                   \,\middle|\,\mathcal G_{ij}\right]\right]\notag\\
 &\qquad\le C_k\theta^{s-2}
 \E\left[\1_{D_{ij}(\varrho_s)}e^{2\eta(|v_i^\circ|^2+|v_j^\circ|^2)}\right],
\end{align}
where we used~$\mathcal V_I^k\le C_ke^{\eta\mathcal V_I}$ and~\eqref{eq:gaussian-two-root-weight}.

We now fix only~$W_i,W_j$. They determine the two stopping times and hence the curve~$\beta$. With~$r(t)=|z+tw+\beta(t)|$,~\eqref{eq:relative-phase-conditioning} and~\eqref{initial-path:pair-test} give
\begin{align}
 &\E\left[\1_{D_{ij}(\varrho_s)}e^{2\eta(|v_i^\circ|^2+|v_j^\circ|^2)}
          \,\middle|\,W_i,W_j\right]\notag\\
 &\qquad=\mathfrak m_\eta\left(\min_{t\le h}r(t)\le8\varrho_s\ \text{or}\
           \int_0^h r(t)^{-2}\dd t>(K_0\varrho_s)^{-1}\right)\notag\\
 &\qquad\le Ch\varrho_s^2\,.
\end{align}
Averaging in the noises and using~$Nh\varrho_s^2=sh^2$, we obtain
\begin{align}
 \E\left[\frac1N\sum_{l\in\mathcal A}\mathcal V_{I(l)}^k\right]
 &\le\frac{C_k}N\binom N2\sum_{s=2}^{\lfloor C_1n\rfloor}s\theta^{s-2}h\varrho_s^2\notag\\
 &\le C'_kh^2\sum_{s=2}^\infty s^2\theta^{s-2}\le C''_kh^2\,.\label{marks}
\end{align}

\emph{The fraction of discarded labels.}
We set~$S=\mathcal A\cup\mathcal P$. For a uniform independent target~$J$, let~$D=G^c\cup\{J\in S\}$ and~$p=\Pp(D)$. We need the probability that the target \emph{belongs} to the component containing the exceptional pair. If the pair exists, there are fewer than~$M$ choices of target in this component on~$G$. Thus,
\begin{align}
 \E\frac{|\mathcal P|}{N}
 &\le\frac MN\Pp\left(\min_{i<j}|x_i^\circ-x_j^\circ|<N^{-.99}\right)
 \le C\frac MN N^2N^{-2.97}\le C'N^{-1.64}\,.\label{eq:exceptional-component-fraction}
\end{align}
By~\eqref{marks} with~$k=0$,
\begin{align}
 p&=\Pp(G^c)+\E\frac{|\mathcal A|+|\mathcal P|}{N}\notag\\
 &\le C\big(N^{-1.94}+h^2+N^{-1.64}\big)\le C'h^2\,,\label{eq:discarded-target-probability}
\end{align}
since~$h^2\ge N^{-1.34}$. This estimate will be used twice, first for the force of the discarded sources and then for the free force on the discarded targets.

\emph{Displacement in an unmarked component.}
Let~$I\subset\mathcal U$ be a component of size~$s$. Let~$t_0$ be the first time on~$[0,h]$ that~$\max_{i\in I}|x_i(t)-Y_i(t)|$ reaches~$\varrho_s$, or~$h$ if it never does. Since the stopped and original free paths agree on~$G$, failure of~$D_{ij}(\varrho_s)$ implies, for distinct~$i,j\in I$,
\begin{align}
 |x_i(u)-x_j(u)|&\ge |Y_i(u)-Y_j(u)|-2\varrho_s
 \ge\tfrac34|Y_i(u)-Y_j(u)|\qquad(0\le u\le t_0)\,,\\
 \int_0^h|Y_i(u)-Y_j(u)|^{-2}\dd u&\le (K_0\varrho_s)^{-1}\,.
\end{align}
The component is taken at time~$h$, so its external distances exceed~$R$ throughout~$[0,h]$. By~\eqref{eq:full-component-exterior} and cancellation of the noises, for~$i\in I$,
\begin{align}
 \sup_{t\le t_0}|x_i(t)-Y_i(t)|
 &\le h\int_0^{t_0}\left(|F_i^{I^c}(X(u))|+
 \frac{16}{9N}\sum_{j\in I\setminus\{i\}}|Y_i(u)-Y_j(u)|^{-2}\right)\dd u\notag\\
  &\le C_{\rm ext}h^2+\frac{4sh}{NK_0\varrho_s}
 =\left(C_{\rm ext}\sqrt{\frac{Nh^3}s}+\frac4{K_0}\right)\varrho_s\notag\\
 &\le\left(C_{\rm ext}c_*^{3/2}+\frac4{K_0}\right)\varrho_s<\tfrac12\varrho_s\,.
\end{align}
Here,~$Nh^3/s\le c_*^3$ since~$h\le c_*\ell$ and~$s\ge1$. Our choices of~$K_0,c_*$ thus exclude a first crossing, and the bound holds up to~$h$.

\emph{Impulse on an unmarked target.}
For~$i\in\mathcal U$, the partition into~$\mathcal U$ and~$S$ gives
\begin{align}
 B_i(t)&=\int_0^t\big(F_i^{\mathcal U}(X(u))-F_i^{\mathcal U}(Y(u))\big)\dd u\notag\\
 &\quad+\int_0^t\big(F_i^S(X(u))-F_i^S(Y(u))\big)\dd u\,.
\end{align}
We compare the summands in the first integral pair by pair. In the second, we will bound the two forces separately.

We set~$\varrho_*=\sqrt{C_1nh/N}$. The relative positions of two labels in~$\mathcal U$ differ between the two systems by at most~$2\varrho_*$. In the same component of size~$s$, the difference is at most~$2\varrho_s$ and the free separation exceeds~$8\varrho_s$. In different components, the free separation exceeds~$R$ and
\begin{equation}
 \frac{\varrho_*}R=\frac{\sqrt{C_1nh/N}}{b\ell}\le C_b\sqrt n\,N^{-1/3}=o(1)\,.
\end{equation}
Thus, the segment joining the relative positions stays at least half the free distance from zero. By~$|D\K(z)|\le C|z|^{-3}$, for~$i,j\in\mathcal U$, $i\ne j$,
\begin{equation}
 |\K(x_i-x_j)-\K(Y_i-Y_j)|
 \le C\varrho_*|Y_i-Y_j|^{-3}\1_{\{|Y_i-Y_j|\ge\varrho_1\}}\,.
\end{equation}
Dropping the restrictions on the positive upper bound and using the free density as in~\eqref{eq:free-force-log-integral}, we obtain
\begin{align}
 &\E\left[\frac1N\sum_{i\in\mathcal U}\sup_{t\le h}
 \left|\int_0^t\big(F_i^{\mathcal U}(X(u))-F_i^{\mathcal U}(Y(u))\big)\dd u\right|\right]\notag\\
 &\quad\le\frac{C\varrho_*}{N^2}\sum_{i\ne j}\int_0^h
 \E\left[|Y_i(u)-Y_j(u)|^{-3}\1_{\{|Y_i(u)-Y_j(u)|\ge\varrho_1\}}\right]\dd u\notag\\
 &\quad\le C'h\varrho_*\left(1+\int_{\varrho_1}^1\frac{\dd r}{r}\right)\le C''h^2\,.
\end{align}
Indeed, $\varrho_1=\sqrt{h/N}\ge N^{-.835}$ and
\begin{equation}
 \frac{\varrho_*}h(1+|\log\varrho_1|)
 \le C\frac{n^{3/2}}{\sqrt{Nh}}\le C n^{3/2}N^{-.165}=o(1)\,.
\end{equation}

For the second integral, we sum first over the targets. Since~$i\in\mathcal U$ and~$j\in S$ belong to different components at~$h$, we have
\begin{equation}
 t_{\{i,j\}}>h\quad\Longrightarrow\quad
 \min\{|x_i(u)-x_j(u)|,|Y_i(u)-Y_j(u)|\}>R
 \qquad(0\le u\le h)\,.
\end{equation}
By~\eqref{eq:full-component-exterior} at~$y=Z_j(u)$, for~$Z=X,Y$ and~$u\le h$,
\begin{align}
 \frac1N\sum_{i\in\mathcal U}|F_i^S(Z(u))|
 &\le\frac1{N^2}\sum_{i\in\mathcal U}\sum_{j\in S}|Z_i(u)-Z_j(u)|^{-2}\notag\\
 &=\frac1N\sum_{j\in S}\left(\frac1N\sum_{i\in\mathcal U}|Z_j(u)-Z_i(u)|^{-2}\right)
 \le C\frac{|S|}{N}\,.
\end{align}
Integrating and using~\eqref{eq:discarded-target-probability}, we obtain
\begin{align}
 \E\left[\frac1N\sum_{i\in\mathcal U}\sup_{t\le h}
 \left|\int_0^t\big(F_i^S(X(u))-F_i^S(Y(u))\big)\dd u\right|\right]
 &\le Ch\,\E\frac{|S|}N\le C'h^3\,.
\end{align}
Together these bounds give
\begin{equation}\label{eq:unmarked-average-impulse}
 \E\left[\frac1N\sum_{i\in\mathcal U}\sup_{t\le h}|B_i(t)|\right]\le Ch^2\,.
\end{equation}

\emph{Impulse on the discarded targets.}
For~$Z=X,Y$, we write
\begin{equation}
 \mathcal J_i(Z)=\sup_{0\le t\le h}\left|\int_0^t F_i(Z(u))\dd u\right|.
\end{equation}
We need the impulses on~$D$. For the free force, apply~\eqref{initial-path:restricted-row} at each time. Since~$p\le Ch^2$ and~$\ell^3=N^{-1}\le h\le1$,
\begin{align}
 \E[\1_D\mathcal J_J(Y)]
 &\le\int_0^h\E\left[\1_D\frac1N\sum_{j\ne J}|Y_J(u)-Y_j(u)|^{-2}\right]\dd u\notag\\
 &\le Ch(p+\ell p^{1/3})\le C'(h^3+\ell h^{5/3})\le C''h^2\,.
\end{align}

For the actual force, we keep the absolute value outside the integral. By~\eqref{eq:particles},
\begin{align}
 \mathcal J_i(X)
 &=\sup_{t\le h}|v_i(t)-v_i^\circ-\sqrt{2\nu}W_i(t)|\notag\\
 &\le 2\sup_{t\le h}|v_i(t)|+\sqrt{2\nu}\sup_{t\le h}|W_i(t)|\,.
\end{align}
On~$G$, the Brownian term is bounded by~$C\sqrt{hn}=o(1)$. For~$i\in\mathcal A$, we use~\eqref{eq:ordinary-speed} and~\eqref{marks} with~$k=1/2$. For~$i\in\mathcal P$, we use~\eqref{initial-path:deep-speed} and~\eqref{eq:exceptional-component-fraction}. We thus obtain
\begin{align}
 \E\left[\frac1N\sum_{i\in\mathcal A}\mathcal J_i(X)\right]
 &\le C\E\left[\frac1N\sum_{i\in\mathcal A}\sqrt{\mathcal V_{I(i)}}\right]\le C'h^2\,,\\
 \E\left[\frac1N\sum_{i\in\mathcal P}\mathcal J_i(X)\right]
 &\le CN^{.17}\E\frac{|\mathcal P|}N
 \le C'N^{.17}N^{-1.64}=C'N^{-1.47}\,.
\end{align}

On~$G^c$, we use the fifth moment from the beginning of this subsection. By H\"older's inequality,
\begin{align}
 \E\left[\1_{G^c}\frac1N\sum_i\sup_{t\le h}|v_i(t)|\right]
 &\le\sqrt{2N}\,\Pp(G^c)^{4/5}\|\sqrt{H^*}\|_5\le CN^{-1.052}\,,\\
 \E\left[\1_{G^c}\frac1N\sum_i\sup_{t\le h}|W_i(t)|\right]
 &\le\Pp(G^c)^{4/5}\left\|\sup_{t\le T}|W_1(t)|\right\|_5\le C_T N^{-1.552}\,.
\end{align}
Combining the last two inequalities with the bound on the velocity increment, we obtain
\begin{equation}
 \E\left[\frac{\1_{G^c}}N\sum_i\mathcal J_i(X)\right]
 \le C(N^{-1.052}+N^{-1.552})\le C'N^{-1.052}\,.
\end{equation}

The sets~$\mathcal A,\mathcal P$ are disjoint on~$G$ and empty on~$G^c$. Consequently,
\begin{equation}
 D=G^c\sqcup\{J\in\mathcal A\}\sqcup\{J\in\mathcal P\}\,.
\end{equation}
Conditionally on all the particle inputs,~$J$ is uniform on~$[N]$. Averaging the actual impulse over~$J$ on each of these three events, we obtain
\begin{align}
 \E\left[\1_D\sup_{t\le h}|B_J(t)|\right]
 &\le \E[\1_D\mathcal J_J(Y)]+\E[\1_D\mathcal J_J(X)]\notag\\
 &=\E[\1_D\mathcal J_J(Y)]
   +\E\left[\frac{\1_{G^c}}N\sum_i\mathcal J_i(X)\right]\notag\\
 &\quad+\E\left[\frac1N\sum_{i\in\mathcal A}\mathcal J_i(X)\right]
       +\E\left[\frac1N\sum_{i\in\mathcal P}\mathcal J_i(X)\right]\notag\\
 &\le C\left(h^2+N^{-1.052}+h^2+N^{-1.47}\right)
 \le C'(h^2+N^{-1.052})\,.
\end{align}

\emph{Conclusion.}
On~$D^c$, the target belongs to~$\mathcal U$. Combining the last bound with~\eqref{eq:unmarked-average-impulse}, we obtain
\begin{align}
 \E\left[\frac1N\sum_i\sup_{t\le h}|B_i(t)|\right]
 &=\E\left[\frac1N\sum_{i\in\mathcal U}\sup_{t\le h}|B_i(t)|\right]
 +\E\left[\1_D\sup_{t\le h}|B_J(t)|\right]\notag\\
 &\le C(h^2+N^{-1.052})\,.\label{eq:total-free-impulse}
\end{align}
Since~$h\ge N^{-.67}$, we conclude that
\begin{align}
 \frac1{h\ell}\E\left[\frac1N\sum_i\sup_{t\le h}|B_i(t)|\right]
 &\le C\left(\frac h\ell+N^{-1.052+.67+1/3}\right)
 \le C\left(\frac h\ell+N^{-1/30}\right).
\end{align}
For the finitely many smaller~$N$, we integrate the absolute forces separately. By~\eqref{eq:full-force-energy}, \eqref{eq:coarse-tracking-moment} with~$p=2$ and~\eqref{initial-path:restricted-row} with the whole space as event,
\begin{equation}
 \frac1{h\ell}\E\left[\frac1N\sum_i\sup_{t\le h}|B_i(t)|\right]
 \le\frac{C}{\ell}\left(N^2\E[(H^*)^2]+1\right)\le\frac{C_T}{\ell}(N^2+1)\,.
\end{equation}
Enlarging the constant on this finite range proves~\eqref{freebound}.
\end{proof}

\section{Close initial pairs in three dimensions}\label{sec:close-pairs}\label{ssec:initial-rows-small-times}
The comparison in mean with free motion in Proposition~\ref{comp}(ii) starts at~$\hmin$. To reach time zero, we compare the force directly with its initial value. We will use this comparison twice. For the path law, we have to subtract the initial force discrepancy and allow each particle its own observation time. For the tracking bound, we need only the size of the error at a common time, but we must also estimate it on the event excluded by the conditioning in Section~\ref{sec:hierarchy}.

\subsection{The time scale for comparison with the initial force}
Throughout this section,~$\mathsf d=3$. We write
\begin{equation}
 \ell=N^{-1/3}\,,\qquad H_*=N^{-2/3}\,,\qquad
 r_{ij}=|x_i^\circ-x_j^\circ|\,.
\end{equation}
The expected number of initial pairs at distance at most~$r$ is bounded by~$CN^2r^3$. This bound becomes of order one at~$r=H_*$. Why should the distance of the closest pair enter an \emph{average} over the particles?

We consider first particles moving at speeds of order one. In time~$h$, a neighbor initially within distance~$Ch$ may change its distance from a particle by a comparable amount. The expected fraction of labels with such a neighbor satisfies
\begin{align}
 \E\left[\frac1N\#\{i:\min_{j\ne i}r_{ij}\le Ch\}\right]
 &\le\frac1N\sum_i\sum_{j\ne i}\Pp(r_{ij}\le Ch)\notag\\
 &\le (N-1)\|\rho^\circ\|_\infty |B_{Ch}|\le C'Nh^3\,.
\end{align}
If we estimate the velocity error of each of these particles by a constant and divide by~$h$, we obtain a contribution of order~$Nh^2$. In particular,
\begin{equation}
 NH_*^2=\ell\,,\qquad \frac{Nh^2}{\ell}=\left(\frac h{H_*}\right)^2\,.
\end{equation}
This explains the distinction in Lemma~\ref{lem:three-dimensional-small-time} between a bound up to~$H_*$ and an asymptotic formula on intervals of length~$o(H_*)$. To justify the argument, we must account for large initial velocities and the potential energy of a very close pair.

\begin{remark}[Counting initial pairs and counting encounters]\label{rem:initial-count-impulse}
In Section~\ref{ssec:mean-impulse}, we followed the relative motion of two particles. For a group of size~$s$, the factor in~\eqref{initial-path:pair-test} was~$h\varrho_s^2$, where~$\varrho_s^2=sh/N$. Summing first over possible partners and then over groups as in~\eqref{marks}, we obtained
\begin{equation}
 Nh\varrho_s^2=sh^2\,,\qquad
 \E\frac{|\mathcal A|}N\le Ch^2\sum_{s\ge2}s^2\theta^{s-2}\le C'h^2\,.
\end{equation}
For~$Nh\gg1$, this upper bound on the expected fraction of labels in marked ordinary components is smaller in order than the bound~$CNh^3$ from the initial distances. Why change the argument?

For the \emph{full} impulse, in the range~$\hmin\le h\le c_*\ell\wedge T$ and for sufficiently large~$N$, \eqref{eq:total-free-impulse} gives
\begin{equation}
 \frac1{h\ell}\E\left[\frac1N\sum_i\sup_{t\le h}|B_i(t)|\right]
 \le C\left(\frac h\ell+\frac{N^{-1.052}}{h\ell}\right).
\end{equation}
For fixed~$N$, the second term on the right diverges as~$h\downarrow0$, so even an extension of this bound would not suffice. For the count of initial distances, the calculation above gives instead
\begin{equation}
 \frac{Nh^3}{h\ell}=\left(\frac h{H_*}\right)^2
 \le \left(\frac{\hmin}{H_*}\right)^2=N^{-1/150}
 \qquad (0<h\le\hmin)\,.
\end{equation}
This calculation concerns only the contribution of the neighbors considered above. The other contributions must still be estimated to prove~\eqref{eq:three-dim-individual-initial-tangent}.
\end{remark}

We first work under the hypotheses of Lemma~\ref{lem:three-dimensional-small-time}. In particular, we assume only a bounded spatial density and a sufficiently high \emph{unconditional} velocity moment. We take~$1<p<3/2$ and return to smaller exponents at the end of the proof. All estimates are uniform for~$0\le\nu\le1$ subject to the stated field bounds. We write~$\|\cdot\|_p$ for the norm in~$L^p(P_N)$.

We specify which arguments from Section~\ref{sec:comparisons} apply under these hypotheses. The initial positions are almost surely distinct. Taking~$b_i=0$ in Lemma~\ref{lem:energy}(i), we obtain global trajectories and~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail}. The maximal inequality~\eqref{eq:conditional-martingale-maximum} requires only the stated bound on the quadratic variation, and~\eqref{eq:full-force-energy} is algebraic. For the energy of a group, we use It\^o's formula~\eqref{eq:group-work-ito} and the square root calculation following it, both valid on any bounded time interval. We repeat the counting argument of Lemma~\ref{lem:initial-balls-free} using only independence and the bound on~$\rho^\circ$.

We will subtract~$A_i$ as in~\eqref{eq:initial-tangent}. We set~$\overline A_N=N^{-1}\sum_i|A_i|$. For~$1\le q<3/2$, by~\eqref{initial-path:initial-force} we have~$Q_i=N^{1/3}A_i$. Thus, Jensen's inequality, exchangeability and~\eqref{ext:holtsmark-maximal-moments} in Theorem~\ref{ext:holtsmark-integrable-density} give
\begin{align}
 \E\overline A_N^q
 &\le \frac1N\sum_i\E|A_i|^q
 =N^{-q/3}\int_{\R^3}\E[|Q_1|^q\mid x_1^\circ=x]\rho^\circ(x)\dd x\notag\\
 &\le C_q N^{-q/3}\int_{\R^3}(\mathcal M\rho^\circ(x))^{2q/3}\rho^\circ(x)\dd x
 \le C_q N^{-q/3}\|\rho^\circ\|_\infty^{2q/3}\,.\label{eq:three-dim-initial-discrepancy}
\end{align}
It remains to estimate the change of the force. We will do so on~$[0,H]$, where~$0<H\le 1\wedge T$ and the field bounds of Lemma~\ref{lem:three-dimensional-small-time} hold through~$H$. We take~$H\le H_*$ for that lemma. Under Assumption~\ref{ass:reference}, we will also use a longer interval in Section~\ref{ssec:exceptional-initial}.

\subsection{Displacements of groups of nearby particles}\label{ssec:displacement}
A single pair can produce a large acceleration. If the two particles belong to the same group, the work of their mutual force cancels the change of their potential energy. We use this cancellation to estimate the displacement of \emph{every} particle in the group before comparing any internal forces.

Join~$i$ to~$j$ if~$i\ne j$ and~$r_{ij}\le R$. We write~$\mathcal C_R$ for the collection of connected components of this graph and~$I(i)$ for the component containing~$i$. The graph is fixed at time zero. For~$I\in\mathcal C_R$, put
\begin{equation}
 U_I=1+\max_{i\in I}|v_i^\circ|\,,\qquad
 m_I=\min_{\substack{i,j\in I\\i<j}}r_{ij}\,,\qquad \min\varnothing=\infty\,.
\end{equation}
We use~$m_I^{-1}=0$ for a singleton. If~$|I|\ge2$, the component contains an edge, so~$m_I\le R$. We let~$R$ depend on~$N$ so that, for some fixed~$\epsilon>0$ and all sufficiently large~$N$,
\begin{equation}\label{eq:close-radius-conditions}
 NR^3\le N^{-\epsilon}\,,\qquad NR^2\ge N^\epsilon\,.
\end{equation}
The first condition will bound the number of labels in each component, the second the force exerted by the other components.

\Needspace{13\baselineskip}
\begin{lemma}[The initial components]\label{lem:initial-components}
Let~$D>0$ and take a deterministic~$V_{*,N}$ such that
\begin{equation}
 N\Pp(|v_1^\circ|>V_{*,N})\le C_D N^{-D}\,.
\end{equation}
Under~\eqref{eq:close-radius-conditions}, there exist~$k_0,C_0$ depending only on~$D,\epsilon$ and~$\|\rho^\circ\|_\infty$ such that the event~$\mathcal G_R$ defined by
\begin{equation}\label{eq:three-dim-exterior-row}
 \max_{I\in\mathcal C_R}|I|\le k_0\,,\qquad
 \max_i|v_i^\circ|\le V_{*,N}\,,\qquad
 \max_i\frac1N\sum_{j:\,r_{ij}>R}r_{ij}^{-2}\le C_0
\end{equation}
satisfies~$\Pp(\mathcal G_R^c)\le C'_D N^{-D}$.
\end{lemma}
\begin{proof}
If a component has at least~$k$ vertices, start with one vertex and successively add an adjacent vertex until we have~$k$. The other~$k-1$ vertices lie within distance~$(k-1)R$ of the first. Given the position of the first label, the positions of any fixed~$k-1$ other labels are independent. Hence,
\begin{align}
 \Pp\left(\max_{I\in\mathcal C_R}|I|\ge k\right)
 &\le N\binom{N-1}{k-1}\big(\|\rho^\circ\|_\infty |B_{(k-1)R}|\big)^{k-1}\notag\\
 &\le C_kN(NR^3)^{k-1}\le C_k N^{1-\epsilon(k-1)}\,.
\end{align}
We take~$k=k_0+1$ with~$\epsilon k_0\ge D+1$. For the velocities, we have
\begin{equation}
 \Pp\left(\max_i|v_i^\circ|>V_{*,N}\right)
 \le N\Pp(|v_1^\circ|>V_{*,N})\le C_D N^{-D}\,.
\end{equation}

For the last estimate in~\eqref{eq:three-dim-exterior-row}, we use the proof of Lemma~\ref{lem:initial-balls-free} with error probability~$O(N^{-D})$. Indeed, given~$x_i^\circ$, the variable~$Z_i(b)=\#\{j\ne i:r_{ij}\le b\}$ is binomial with success probability at most~$Cb^3$. For~$K$ large,
\begin{align}
 \Pp\big(Z_i(b)>K(Nb^3+L_N)\mid x_i^\circ\big)
 &\le e^{-K(Nb^3+L_N)}(1+C'b^3)^{N-1}\le N^{-K}\,.
\end{align}
We take~$K>D+3$ and sum over the~$N$ roots and the~$O(L_N)$ radii~$2b$ with~$b=2^jR<1$, $j\ge0$. On the complementary event, separating distances above one gives
\begin{align}
 \frac1N\sum_{j:\,r_{ij}>R}r_{ij}^{-2}
 &\le 1+\sum_{\substack{b=2^kR<1\\k\ge0}}\frac{Z_i(2b)}{Nb^2}\notag\\
 &\le 1+C_K\sum_{\substack{b=2^kR<1\\k\ge0}}\left(b+\frac{L_N}{Nb^2}\right)
 \le C'_K\left(1+\frac{L_N}{NR^2}\right)\le C_0\,.
\end{align}
This proves the lemma.
\end{proof}

We now stop all the components at the same time. If no particle has moved more than~$R/4$, the distance between particles in different components is at least half their initial separation. We set
\begin{equation}
 \tau_R=\inf\{t\ge0:\max_i|x_i^t-x_i^\circ|\ge R/4\}\,,\qquad \inf\varnothing=\infty\,.
\end{equation}
How close can an initial pair be before its potential energy alone permits a displacement of order~$R$? Its contribution to the speed bound is of order~$(Nm_I)^{-1/2}$. Since
\begin{equation}
 h(Nm_I)^{-1/2}=R\quad\Longleftrightarrow\quad m_I=\frac{h^2}{NR^2}\,,
\end{equation}
we will take~$A=C_*/(NR^2)$ in the following definition. For any~$A>0$, put
\begin{equation}\label{eq:three-dim-deep-cutoff}
 r_*(h)=Ah^2\,,\qquad \mathcal D_h=\left\{\min_{i<j}r_{ij}<r_*(h)\right\}\,,\qquad
 \vartheta=\left(\frac{\min_{i<j}r_{ij}}A\right)^{1/2}.
\end{equation}
Thus,~$\vartheta>0$ almost surely, and
\begin{equation}
 \mathcal D_h=\{\vartheta<h\}\,,\qquad
 \{0<h\le H:\mathcal D_h^c\text{ holds}\}=(0,H\wedge\vartheta]\,.
\end{equation}

For~$I\in\mathcal C_R$, let~$E_I$ be the energy in Lemma~\ref{lem:group-work}. We use the same stopped martingales for all choices of~$H$. We set
\begin{align}
 M_I^E(t)&=\sqrt{2\nu}\sum_{i\in I}\int_0^{t\wedge\tau_R}
 \frac{v_i^s\cdot\dd W_i(s)}{2\sqrt{1+E_I(s)}}\,,\\
 \mathcal B_{R,H}
 &=\left\{\max_{I\in\mathcal C_R}\sup_{t\le H}|M_I^E(t)|\le1\right\}
 \cap\left\{\max_i\sup_{t\le H}\sqrt{2\nu}|W_i(t)|\le1\right\}.
\end{align}

\Needspace{15\baselineskip}
\begin{lemma}[Displacement of an initial component]\label{lem:initial-displacement}
Let~$0<H'\le H\le 1\wedge T$. Then
\begin{equation}
 \mathcal B_{R,H}\subseteq\mathcal B_{R,H'}\,,\qquad
 \Pp(\mathcal B_{R,H}^c\mid Z_N^\circ)\le CN e^{-c/H}\,.
\end{equation}
On~$\mathcal B_{R,H}$, for every~$I\in\mathcal C_R$, $i\in I$, and~$t\le H$,
\begin{equation}
 |\bar x_i^t-x_i^\circ|\le t\big(U_I+H\|E_\nu\|_\infty\big)\,.
\end{equation}
On~$\mathcal G_R\cap\mathcal B_{R,H}$, for every~$I\in\mathcal C_R$ and~$0<h\le H$,
\begin{subequations}\label{eq:initial-component-motion}
\begin{align}
 \max_{i\in I}\sup_{t\le h\wedge\tau_R}\big(|v_i^t|+|\bar v_i^t|\big)
 &\le C_1\big(U_I+(Nm_I)^{-1/2}\big)\,,\\
 \max_{i\in I}\sup_{t\le h\wedge\tau_R}|x_i^t-x_i^\circ|
 &\le C_1 h\big(U_I+(Nm_I)^{-1/2}\big)\,.
\end{align}
\end{subequations}
Here,~$C_1\ge1$ depends only on~$k_0,C_0$ and the field bound. If
\begin{equation}
 C_*>(8C_1)^2\,,\qquad A=\frac{C_*}{NR^2}\,,\qquad 8C_1H(1+V_{*,N})\le R\,,
\end{equation}
then on~$\mathcal G_R\cap\mathcal B_{R,H}$,
\begin{equation}\label{eq:initial-no-stop}
 0<h\le H\wedge\vartheta
 \quad\Longrightarrow\quad \tau_R>h\,.
\end{equation}
\end{lemma}
\begin{proof}
The inclusion follows by restricting the two suprema to~$[0,H']$. On~$\mathcal B_{R,H}$, by~\eqref{eq:reference}, for~$i\in I$ and~$t\le H$,
\begin{align}
 |\bar v_i^t|&\le |v_i^\circ|+H\|E_\nu\|_\infty+\sqrt{2\nu}|W_i(t)|
 \le U_I+H\|E_\nu\|_\infty\,,\\
 |\bar x_i^t-x_i^\circ|&\le\int_0^t|\bar v_i^s|\dd s
 \le t\big(U_I+H\|E_\nu\|_\infty\big)\,.
\end{align}

We condition on the initial phases, so that the sets~$I\in\mathcal C_R$ are fixed. If~$i\in I$, $j\notin I$, and~$t\le\tau_R$, then
\begin{align}
 |x_i^t-x_j^t|&\ge r_{ij}-|x_i^t-x_i^\circ|-|x_j^t-x_j^\circ|
 \ge r_{ij}-R/2\ge r_{ij}/2\,,\\
 |F_i^{I^c}(X(t))|&\le\frac4N\sum_{j:\,r_{ij}>R}r_{ij}^{-2}\le 4C_0
 \qquad\text{on }\mathcal G_R\,.
\end{align}
By the cancellation in~\eqref{eq:group-work-ito} and the square root calculation following it,
\begin{align}
 \langle M_I^E\rangle_t
 &=\frac{\nu}2\int_0^{t\wedge\tau_R}
     \frac{\sum_{i\in I}|v_i^s|^2}{1+E_I(s)}\dd s
 \le \nu t\,,\\
 \sqrt{1+E_I(t\wedge\tau_R)}
 &\le\sqrt{1+E_I(0)}+M_I^E(t)\notag\\
 &\quad+\int_0^{t\wedge\tau_R}\left(\frac32|I|
     +\frac1{\sqrt2}\sum_{i\in I}|F_i^{I^c}(X(s))|\right)\dd s\,.
\end{align}
Thus, on~$\mathcal G_R$,
\begin{equation}\label{eq:three-dim-stopped-cluster-energy}
 \sqrt{1+E_I(t\wedge\tau_R)}
 \le\sqrt{1+E_I(0)}+C_{k_0,C_0}t+M_I^E(t)\,.
\end{equation}

The bound on~$\langle M_I^E\rangle$ holds for every initial component, irrespective of~$\mathcal G_R$. We apply~\eqref{eq:conditional-martingale-maximum} to both signs of each martingale, and at height~$1/\sqrt3$ to both signs of each coordinate of~$\sqrt{2\nu}W_i$. Since~$|\mathcal C_R|\le N$ and~$\nu\le1$,
\begin{equation}
 \Pp(\mathcal B_{R,H}^c\mid Z_N^\circ)
 \le 2N e^{-1/(2H)}+6N e^{-1/(12H)}\,.
\end{equation}
On~$\mathcal G_R\cap\mathcal B_{R,H}$, for~$i\in I$ and~$t\le H\wedge\tau_R$, we now have
\begin{align}
 E_I(0)&\le\tfrac12 k_0 U_I^2+\binom{k_0}2\frac1{Nm_I}\,,\\
 |v_i^t|&\le\sqrt{2E_I(t)}
 \le C\big(\sqrt{1+E_I(0)}+1\big)
  \le C'\big(U_I+(Nm_I)^{-1/2}\big)\,.
\end{align}
Together with the estimate on~$\bar v_i^t$ this gives the first line of~\eqref{eq:initial-component-motion}. Integrating~$v_i$, we obtain the second. Finally, for~$0<h\le H\wedge\vartheta$, we have~$m_I\ge Ah^2$ for every~$I$. Thus,
\begin{align}
 \max_i\sup_{t\le h\wedge\tau_R}|x_i^t-x_i^\circ|
 &\le C_1 H(1+V_{*,N})+\frac{C_1 h}{\sqrt{NAh^2}}\notag\\
 &=C_1 H(1+V_{*,N})+\frac{C_1R}{\sqrt{C_*}}<\frac R8+\frac R8=\frac R4\,.
\end{align}
By continuity this excludes~$\tau_R\le h$, proving~\eqref{eq:initial-no-stop}.
\end{proof}

The comparison of the forces \emph{within}~$I$ requires a smaller displacement, at most~$m_I/4$. For a component with at least two labels, the two terms in~\eqref{eq:initial-component-motion} lead to the conditions
\begin{align}
 \left.\begin{aligned}
 hU_I&\le m_I\\
 h(Nm_I)^{-1/2}&\le m_I
 \end{aligned}\right\}
 \quad\Longleftrightarrow\quad
 m_I\ge\max\{hU_I,(h^2/N)^{1/3}\}\,.
\end{align}
We fix~$K\ge1$ so large that~$C_1(K^{-1}+K^{-3/2})\le1/4$ and set
\begin{equation}\label{eq:three-dim-mark-scale}
 w(h)=K\big(h+(h^2/N)^{1/3}\big)\,,\qquad
 w_I(h)=K\big(hU_I+(h^2/N)^{1/3}\big)\,.
\end{equation}
We call~$I$ \emph{marked at time~$h$} if~$m_I<w_I(h)$. Only the initial data enter this definition. In particular, since~$U_I\ge1$,
\begin{equation}
 m_I<w_I(h)\quad\Longrightarrow\quad m_I<w_I(H)\le U_Iw(H)
 \qquad (0<h\le H)\,.
\end{equation}
A singleton is never marked.

\subsection{Summation over initial pairs}\label{ssec:pair-sums}
To prove~\eqref{eq:three-dim-individual-initial-tangent}, we must take the supremum in time separately for each label. We first bound the error of a single particle at every time~$h$ for which~$\mathcal D_h^c$ holds. The bound will be independent of~$h$ once~$H$ is fixed. We then sum over the particles.

For a particle in an unmarked component, the stop controls the change of each relative position by~$R/2$. Within the component, we have the additional bound~$r_{ij}/2$. This leads us to consider
\begin{equation}\label{eq:close-pair-sums}
 g_R(r)=\frac{\min(R,r)}{r^3}\,,\qquad
 P_R=\frac1{N^2}\sum_{i<j}g_R(r_{ij})\,,\qquad
 B_H=\frac{\1_{\mathcal G_R}}N
 \sum_{\substack{I\in\mathcal C_R\\m_I<w_I(H)}}\frac{U_I^2}{m_I}\,.
\end{equation}
The last sum accounts for the initial speeds in a marked component. We explain below why the shortest pair in each such component suffices.

\Needspace{16\baselineskip}
\begin{lemma}[Comparison with the initial force]\label{lem:initial-comparison}
Let~$0<R\le1$, $0<H\le1\wedge T$, and suppose the field bounds of Lemma~\ref{lem:three-dimensional-small-time} hold on~$[0,H]$. Let~$k_0,C_0,V_{*,N}$ define~$\mathcal G_R$ in~\eqref{eq:three-dim-exterior-row}, and take~$C_1$ as in~\eqref{eq:initial-component-motion}. Suppose
\begin{gather}
 8C_1H(1+V_{*,N})\le R\,,\qquad C_*>(8C_1)^2\,,\qquad A=\frac{C_*}{NR^2}\,,\\
 K\ge1\,,\qquad C_1(K^{-1}+K^{-3/2})\le\tfrac14\,.
\end{gather}
Then on~$\mathcal G_R\cap\mathcal B_{R,H}$,
\begin{equation}\label{eq:uniform-unmarked-comparison}
 \frac1N\sum_i\sup_{0<h\le H\wedge\vartheta}
 \left|\frac{\Delta v_i(h)}h-A_i\right|\le C(R+P_R+B_H)\,.
\end{equation}
The constant depends only on~$k_0,C_0,C_1,K$ and the field bounds.
\end{lemma}
\begin{proof}
We fix~$0<h\le H\wedge\vartheta$. By~\eqref{eq:initial-no-stop}, $\tau_R>h$. We fix~$i$ and let~$I=I(i)$.

\emph{The target belongs to a marked component.}
We write~$m=m_I$. Since~$m<w_I(h)$,
\begin{align}
 m<2KhU_I\quad\text{or}\quad m<2K(h^2/N)^{1/3}
 &\quad\Longrightarrow\quad
 \frac1h\le \frac{2KU_I}m+\frac{(2K)^{3/2}}{\sqrt N\,m^{3/2}}\,.
\end{align}
We bound the difference of velocities directly, since the internal force may be large. By~\eqref{eq:initial-component-motion},
\begin{align}
 \frac{|\Delta v_i(h)|}h
 &\le \frac{C}h\left(U_I+\frac1{\sqrt{Nm}}\right)
 \le\frac{C'}m\left(U_I+\frac1{\sqrt{Nm}}\right)^2
 \le C''\left(\frac{U_I^2}m+\frac1{Nm^2}\right)\,.
\end{align}
We must also subtract the initial discrepancy on these labels. The marked component contains an edge, whence~$m\le R\le1$. For~$j\notin I$, we have~$r_{ij}>R$. Thus, by~\eqref{eq:three-dim-exterior-row},
\begin{align}
 |A_i|&\le\frac1N\sum_{j\in I\setminus\{i\}}r_{ij}^{-2}
          +\frac1N\sum_{j\notin I}r_{ij}^{-2}+\|E_\nu^\circ\|_\infty\notag\\
 &\le\frac{k_0-1}{Nm^2}+C_0+\|E_\nu^\circ\|_\infty
 \le C\left(\frac{U_I^2}m+\frac1{Nm^2}\right)\,.
\end{align}

\emph{The target belongs to an unmarked component.}
We now subtract the initial forces inside the time integral. By~\eqref{eq:particles}, \eqref{eq:reference}, and~\eqref{eq:initial-tangent},
\begin{align}
 \frac{\Delta v_i(h)}h-A_i
 &=\frac1{Nh}\sum_{j\ne i}\int_0^h
 \big(\K(x_i^t-x_j^t)-\K(x_i^\circ-x_j^\circ)\big)\dd t\notag\\
 &\quad-\frac1h\int_0^h\big(E_\nu^t(\bar x_i^t)-E_\nu^\circ(x_i^\circ)\big)\dd t\,.
 \label{eq:close-force-difference}
\end{align}
For the second integral, we use the bound on~$\bar x_i^t$ in Lemma~\ref{lem:initial-displacement}. For~$t\le h$,
\begin{align}
 |E_\nu^t(\bar x_i^t)-E_\nu^\circ(x_i^\circ)|
 &\le t\|\partial_tE_\nu\|_\infty
       +\|D_x E_\nu\|_\infty|\bar x_i^t-x_i^\circ|\notag\\
 &\le ChU_I\le CH(1+V_{*,N})\le CR\,.
\end{align}

Since~$m_I\ge w_I(h)$ and~$w_I(h)^3\ge K^3 h^2/N$, we obtain from~\eqref{eq:initial-component-motion}
\begin{align}
 \max_{l\in I}\sup_{t\le h}|x_l^t-x_l^\circ|
 &\le C_1\left(hU_I+\frac{h}{\sqrt{Nw_I(h)}}\right)\notag\\
 &\le C_1(K^{-1}+K^{-3/2})w_I(h)\le w_I(h)/4\,.
\end{align}
For any~$j\ne i$, we set~$z_t=x_i^t-x_j^t$. If~$j\in I$, we can use the last estimate for both particles. If~$j\notin I$, we use only~$\tau_R>h$, irrespective of whether~$I(j)$ is marked. We obtain
\begin{align}
 \sup_{t\le h}|z_t-z_0|
 &\le\sup_{t\le h}|x_i^t-x_i^\circ|+\sup_{t\le h}|x_j^t-x_j^\circ|\notag\\
 &\le\begin{cases}
 w_I(h)/2\le m_I/2\le\min(R,r_{ij})/2&j\in I\,,\\
 R/2=\min(R,r_{ij})/2&j\notin I\,.
 \end{cases}
\end{align}
When~$j\in I$, we used~$m_I\le R$ since~$|I|\ge2$. In both cases, for~$0\le\theta\le1$,
\begin{equation}
 |z_0+\theta(z_t-z_0)|\ge r_{ij}-|z_t-z_0|\ge r_{ij}/2\,.
\end{equation}
Consequently, by~$|D\K(z)|\le C|z|^{-3}$,
\begin{align}
 |\K(z_t)-\K(z_0)|
 &\le |z_t-z_0|\int_0^1|D\K(z_0+\theta(z_t-z_0))|\dd\theta\notag\\
 &\le C\frac{\min(R,r_{ij})}{r_{ij}^3}=Cg_R(r_{ij})\,.
\end{align}
Substituting the two estimates into~\eqref{eq:close-force-difference}, we obtain
\begin{equation}
 \left|\frac{\Delta v_i(h)}h-A_i\right|
 \le C\left(R+\frac1N\sum_{j\ne i}g_R(r_{ij})\right).
\end{equation}

\emph{Taking the supremum before summing.}
The component of~$i$ may become marked as~$h$ increases. Since~$w_I(h)\le w_I(H)$, the estimates for the two cases give, with~$I=I(i)$,
\begin{align}
 \sup_{0<h\le H\wedge\vartheta}
 \left|\frac{\Delta v_i(h)}h-A_i\right|
 &\le C\left(R+\frac1N\sum_{j\ne i}g_R(r_{ij})\right)\notag\\
 &\quad+C\1_{\{m_I<w_I(H)\}}\left(\frac{U_I^2}{m_I}+\frac1{Nm_I^2}\right).
 \label{eq:close-one-target}
\end{align}
We can now average over~$i$. First, by symmetry,
\begin{equation}
 \frac1{N^2}\sum_i\sum_{j\ne i}g_R(r_{ij})
 =\frac2{N^2}\sum_{i<j}g_R(r_{ij})=2P_R\,.
\end{equation}
For each component marked at~$H$, we choose a shortest pair~$i_I<j_I$. The chosen pairs are distinct. Since~$r_{i_Ij_I}=m_I\le R$, we have
\begin{equation}
 \frac1{N^2}\sum_{\substack{I\in\mathcal C_R\\m_I<w_I(H)}}m_I^{-2}
 =\frac1{N^2}\sum_{\substack{I\in\mathcal C_R\\m_I<w_I(H)}}g_R(r_{i_Ij_I})
 \le P_R\,.
\end{equation}
Grouping the last terms in~\eqref{eq:close-one-target} by component and using~$\mathcal G_R$, we conclude that
\begin{align}
 &\frac1N\sum_i\1_{\{m_{I(i)}<w_{I(i)}(H)\}}
 \left(\frac{U_{I(i)}^2}{m_{I(i)}}+\frac1{N m_{I(i)}^2}\right)\notag\\
 &\qquad=\frac1N\sum_{\substack{I\in\mathcal C_R\\m_I<w_I(H)}}|I|
      \left(\frac{U_I^2}{m_I}+\frac1{Nm_I^2}\right)
 \le k_0(B_H+P_R)\,.
\end{align}
This proves~\eqref{eq:uniform-unmarked-comparison}.
\end{proof}

We next estimate the two sums in~\eqref{eq:close-pair-sums}. Two terms in~$P_R$ sharing a label can be dependent. Thus, we cannot directly apply the inequality of von Bahr and Esseen~\cite{vBE} in its form for independent centered random variables. Positivity allows us to leave the sum uncentered and condition on the two endpoints of just one pair.

\Needspace{10\baselineskip}
\begin{lemma}[A nonnegative sum over pairs]\label{lem:positive-initial-pairs}
For every~$0<R\le1$ and~$1<p<3/2$,
\begin{equation}\label{eq:close-pair-moment}
 \|P_R\|_p\le C_p\big(R\log(e/R)+N^{2/p-2}R^{3/p-2}\big)\,.
\end{equation}
The constant depends only on~$p$ and~$\|\rho^\circ\|_\infty$.
\end{lemma}
\begin{proof}
We set~$g_{ij}=g_R(r_{ij})$, $S=\sum_{i<j}g_{ij}$ and
\begin{equation}
 m=\sup_x\int_{\R^3}g_R(|x-y|)\rho^\circ(y)\dd y\,.
\end{equation}
We fix~$i<j$. Among the remaining pairs there are~$2(N-2)$ with one endpoint in~$\{i,j\}$ and~$\binom{N-2}2$ with neither. Conditioning on~$x_i^\circ,x_j^\circ$ leaves the other positions independent with density~$\rho^\circ$. Hence,
\begin{align}
 \E[S-g_{ij}\mid x_i^\circ,x_j^\circ]
 &\le\left(2(N-2)+\binom{N-2}2\right)m\le N^2m\,.
\end{align}
Since~$0<p-1<1$, concavity and subadditivity give
\begin{align}
 \E[S^{p-1}\mid x_i^\circ,x_j^\circ]
 &\le\big(g_{ij}+\E[S-g_{ij}\mid x_i^\circ,x_j^\circ]\big)^{p-1}\notag\\
 &\le g_{ij}^{p-1}+(N^2m)^{p-1}\,.
\end{align}
Multiplying by~$g_{ij}$ and summing, we find
\begin{align}
 \E S^p
 &=\sum_{i<j}\E\big[g_{ij}\E[S^{p-1}\mid x_i^\circ,x_j^\circ]\big]\notag\\
 &\le\binom N2\E g_{12}^p+(N^2m)^{p-1}\E S
 \le N^2\E g_{12}^p+(N^2m)^p\,.
\end{align}
For the mean, we use~$g_R(r)=r^{-2}$ below~$R$, $g_R(r)=Rr^{-3}$ above~$R$ and~$g_R(r)\le R$ for~$r\ge1$. Thus,
\begin{align}
 m&\le4\pi\|\rho^\circ\|_\infty\left(\int_0^R\dd r+R\int_R^1\frac{\dd r}r\right)+R
 \le CR\log(e/R)\,,\\
 \E g_{12}^p&\le 4\pi\|\rho^\circ\|_\infty
 \left(\int_0^R r^{2-2p}\dd r+R^p\int_R^\infty r^{2-3p}\dd r\right)\notag\\
 &=4\pi\|\rho^\circ\|_\infty\left(\frac1{3-2p}+\frac1{3p-3}\right)R^{3-2p}\,.
\end{align}
Using~$\|P_R\|_p=N^{-2}\|S\|_p\le m+N^{2/p-2}\|g_{12}\|_p$, we obtain~\eqref{eq:close-pair-moment}.
\end{proof}

In $B_H$, even for Gaussian velocities, estimating the speed by the maximum over all $N$ particles would introduce a logarithmic loss. It suffices to take the maximum over the component containing the close pair. A third particle may attain this maximum. By retaining its label in the sum, we can use the unconditional velocity moment without assuming a uniform bound on the velocity moment conditional on position.

\Needspace{12\baselineskip}
\begin{lemma}[The pair and the fastest particle in its component]\label{lem:initial-speed-pair}
Suppose~$\E(1+|v_1^\circ|)^8<\infty$ and~$NR^3\le1$. Let~$\mathcal E$ be any event of probability~$b$. For~$1\le p<2$, with~$w=w(H)$,
\begin{equation}\label{eq:three-dim-uniform-marked}
 \|\1_{\mathcal E}B_H\|_p
 \le C\left[b^{1/p}Nw^2+
 b^{1/p-1/2}\big(N^{1/2}w^2+w^{1/2}\big)\right]\,.
\end{equation}
The constant depends only on~$k_0$, $\|\rho^\circ\|_\infty$ and the eighth moment above.
\end{lemma}
\begin{proof}
\emph{The three labels.}
We write~$s_k=1+|v_k^\circ|$. For~$i<j$, we allow~$k$ to be either endpoint or a third label within distance~$k_0R$ of~$i$. We set
\begin{align}
 \chi_{ijk}&=\1_{\{k=i\}}+\1_{\{k=j\}}
       +\1_{\{k\notin\{i,j\}\}}\1_{\{r_{ki}\le k_0R\}}\,,\\
 Y_{ijk}&=\chi_{ijk}\frac{s_k^2}{r_{ij}}\1_{\{r_{ij}\le s_kw\}}\,,\qquad
 J(w)=\sum_{i<j}\sum_{k=1}^N Y_{ijk}\,.
\end{align}
On~$\mathcal G_R$, we choose in each component marked at~$H$ a shortest pair~$i<j$ and a fastest particle~$k$, resolving ties in increasing label order. If~$k\notin\{i,j\}$, a path in the component from~$k$ to~$i$ uses at most~$k_0-1$ edges. Thus,
\begin{equation}
 \chi_{ijk}=1\,,\qquad s_k=U_I\,,\qquad
 r_{ij}=m_I<w_I(H)\le U_Iw\,,\qquad Y_{ijk}=\frac{U_I^2}{m_I}\,.
\end{equation}
Distinct components give distinct triples. Since~$B_H=0$ on~$\mathcal G_R^c$, we have everywhere
\begin{equation}\label{eq:initial-speed-domination}
 0\le B_H\le J(w)/N\,.
\end{equation}
The point of summing over all triples is that the labels in each summand are now prescribed. Conditioning on~$z_k^\circ$ for a prescribed~$k$ leaves the other phases independent with law~$f^\circ$. Requiring in addition that~$k$ be a fastest particle of the component would constrain the other phases.

\emph{Integration with the speed fixed.}
We fix~$z_k^\circ$ and write~$s=s_k$. For any~$y\in\R^3$ and~$\beta=1,2$, we have
\begin{subequations}\label{eq:initial-speed-integrals}
\begin{align}
 \int_{|x-y|\le k_0R}\rho^\circ(x)\dd x
 &\le \tfrac{4\pi}3 k_0^3\|\rho^\circ\|_\infty R^3\,,\\
 \int_{|x-y|\le sw}|x-y|^{-\beta}\rho^\circ(x)\dd x
 &\le\frac{4\pi\|\rho^\circ\|_\infty}{3-\beta}(sw)^{3-\beta}\,.
\end{align}
\end{subequations}
For~$k=i$ or~$k=j$, we integrate the other endpoint. For instance, if~$k=i$,
\begin{equation}
 \E[Y_{iji}\mid z_i^\circ]
 =s^2\int_{|y-x_i^\circ|\le sw}\frac{\rho^\circ(y)}{|y-x_i^\circ|}\dd y
 \le Cs^2(sw)^2=Cs^4w^2\,.
\end{equation}
For~$k\notin\{i,j\}$, we integrate~$j$ first and then~$i$. We find
\begin{align}
 \E[Y_{ijk}\mid z_k^\circ]
 &=s^2\int_{|x-x_k^\circ|\le k_0R}\rho^\circ(x)
 \int_{|y-x|\le sw}\frac{\rho^\circ(y)}{|y-x|}\dd y\dd x\notag\\
 &\le Cs^2(sw)^2R^3=Cs^4w^2R^3\,.
\end{align}
There are two endpoint choices and~$N-2$ other choices for each pair. Hence,
\begin{equation}\label{eq:gaussian-tree-mean}
 \E J(w)\le C\binom N2\big(2+(N-2)R^3\big)w^2\E s_1^4
 \le C'N^2w^2\,.
\end{equation}

\emph{Which labels coincide in the second moment?}
We abbreviate~$\alpha=(i,j,k)$ and~$L_\alpha=\{i,j,k\}$, with repetitions removed in the set. Two summands with disjoint sets of labels are independent. Therefore,
\begin{align}
 \Var J(w)
 &=\sum_{\alpha,\alpha':\,L_\alpha\cap L_{\alpha'}\ne\varnothing}
      \big(\E[Y_\alpha Y_{\alpha'}]-\E Y_\alpha\,\E Y_{\alpha'}\big)\notag\\
 &\le\sum_{\alpha,\alpha':\,L_\alpha\cap L_{\alpha'}\ne\varnothing}
       \E[Y_\alpha Y_{\alpha'}]\,.
\end{align}
We partition the six places~$(i,j,k,i',j',k')$ according to equality of labels. If there are~$m$ distinct labels, then~$2\le m\le5$. For~$m\le N$, there are at most
\begin{equation}
 N(N-1)\cdots(N-m+1)\le N^m
\end{equation}
assignments, since we may ignore the order constraints~$i<j$, $i'<j'$. For~$m>N$, there are none. There are only finitely many such partitions, independently of~$N$.

Join the endpoints of each pair, and add the edge~$\{k,i\}$ if~$k$ is a third label, and likewise for~$k'$. The two graphs meet and their union is connected. On~$\{s_k\ge s_{k'}\}$, we bound both speed factors by~$s_k^2$ and both radii by~$s_kw$. Thus,
\begin{equation}
 \1_{\{s_k\ge s_{k'}\}}Y_\alpha Y_{\alpha'}
 \le s_k^4\chi_{ijk}\chi_{i'j'k'}
 \frac{\1_{\{r_{ij}\le s_kw\}}\1_{\{r_{i'j'}\le s_kw\}}}{r_{ij}r_{i'j'}}\,.
\end{equation}
The right-hand side depends on the velocities only through~$s=s_k$. We may therefore fix~$z_k^\circ$ and integrate all the other positions against their original densities. We do not condition on the ordering of the speeds.

\emph{The product to be integrated.}
We must keep both inverse distances, even when some labels coincide. We start with all~$m$ vertices and the distinct edges among~$\{i,j\}$ and~$\{i',j'\}$. These edges form a forest. As long as the forest is disconnected, the connected union above has an edge joining two of its components. We add such an edge. Each addition reduces the number of components by one, and each added edge carries a restriction of the form~$r\le k_0R$.

In the resulting tree, we assign to each edge its multiplicity~$\beta$ among the two original pairs. Thus,~$\beta=0$ on the added edges. For~$x\in\R^3$, we put
\begin{equation}
 \omega_0(x)=\1_{\{|x|\le k_0R\}}\,,\qquad
 \omega_\beta(x)=\frac{\1_{\{|x|\le sw\}}}{|x|^\beta}
 \quad(\beta=1,2)\,.
\end{equation}
Root the tree at~$k$. List its labels~$a_1=k,a_2,\ldots,a_m$ in order of nondecreasing distance from the root in the tree. For~$r\ge2$, let~$a_{\pi(r)}$ be the parent of~$a_r$ and~$\beta_r$ the multiplicity of their edge. Thus,~$\pi(r)<r$. Dropping the unused indicators, including any additional restriction~$r_{ij}\le k_0R$ on a pair edge,, we obtain
\begin{equation}
 \1_{\{s_k\ge s_{k'}\}}Y_\alpha Y_{\alpha'}
 \le s^4\prod_{r=2}^m
 \omega_{\beta_r}(x_{a_r}^\circ-x_{a_{\pi(r)}}^\circ)\,.
\end{equation}
\Needspace{8\baselineskip}
For example, if~$i,j,i',j',k$ are distinct and~$k'=k$, the product on the right is
\begin{equation}
 \omega_0(x_i^\circ-x_k^\circ)\omega_1(x_j^\circ-x_i^\circ)
 \omega_0(x_{i'}^\circ-x_k^\circ)\omega_1(x_{j'}^\circ-x_{i'}^\circ)\,.
\end{equation}
We integrate~$j,j'$ first and then~$i,i'$. By~\eqref{eq:initial-speed-integrals}, the conditional expectation of this product is at most
\begin{equation}
 C(sw)^2(sw)^2\left(\int_{|x-x_k^\circ|\le k_0R}\rho^\circ(x)\dd x\right)^2
 \le C'(sw)^4R^6\,.
\end{equation}

\emph{Integration from the leaves to the root.}
In general, for~$1\le l\le m$ put
\begin{equation}
 I_l=\E\left[\prod_{r=2}^l
 \omega_{\beta_r}(x_{a_r}^\circ-x_{a_{\pi(r)}}^\circ)
 \ \middle|\ z_k^\circ\right]\,,\qquad I_1=1\,.
\end{equation}
For~$l\ge2$, the position~$x_{a_l}^\circ$ occurs only in the last factor, since~$\pi(r)<r$ for every~$r$. By independence,
\begin{align}
 I_l
 &=\E\left[\prod_{r=2}^{l-1}\omega_{\beta_r}(x_{a_r}^\circ-x_{a_{\pi(r)}}^\circ)
 \int_{\R^3}\omega_{\beta_l}(x-x_{a_{\pi(l)}}^\circ)\rho^\circ(x)\dd x
 \ \middle|\ z_k^\circ\right]\notag\\
 &\le I_{l-1}\sup_{y\in\R^3}\int_{\R^3}\omega_{\beta_l}(x-y)\rho^\circ(x)\dd x\notag\\
 &\le C I_{l-1}
 \begin{cases}
 R^3&\beta_l=0\,,\\
 (sw)^2&\beta_l=1\,,\\
 sw&\beta_l=2\,,
 \end{cases}
\end{align}
where we used~\eqref{eq:initial-speed-integrals} in the last inequality. If the pairs coincide, one edge has multiplicity two and the remaining~$m-2$ have multiplicity zero. Otherwise, two edges have multiplicity one and the remaining~$m-3$ have multiplicity zero. Iterating from~$l=m$ down to~$2$, we obtain
\begin{align}
 \E\big[\1_{\{s_k\ge s_{k'}\}}Y_\alpha Y_{\alpha'}\mid z_k^\circ\big]
 &\le s^4 I_m\notag\\
 &\le C\begin{cases}
 s^4(sw)(R^3)^{m-2}&\{i,j\}=\{i',j'\}\,,\\
 s^4(sw)^4(R^3)^{m-3}&\{i,j\}\ne\{i',j'\}\,.
 \end{cases}
\end{align}
On~$\{s_k<s_{k'}\}$, we interchange the triples and root the tree at~$k'$. Integrating the root in each case and counting the assignments, we bound the contributions of a fixed partition for coincident and distinct pairs, respectively, by
\begin{align}
 C N^m wR^{3(m-2)}\E s_1^5
 &= C N^2w(NR^3)^{m-2}\E s_1^5\,,\\
 C N^m w^4R^{3(m-3)}\E s_1^8
 &= C N^3w^4(NR^3)^{m-3}\E s_1^8\,.
\end{align}
Since~$NR^3\le1$, summing over the partitions gives
\begin{equation}\label{eq:gaussian-tree-variance}
 \Var J(w)\le C(N^2w+N^3w^4)\,.
\end{equation}

\emph{Restriction to an event.}
We restrict to~$\mathcal E$ only after estimating the variance. By~\eqref{eq:initial-speed-domination}, H\"older's inequality, \eqref{eq:gaussian-tree-mean} and~\eqref{eq:gaussian-tree-variance},
\begin{align}
 \|\1_{\mathcal E}B_H\|_p
 &\le\frac1N\big(b^{1/p}\E J(w)+\|\1_{\mathcal E}(J(w)-\E J(w))\|_p\big)\notag\\
 &\le\frac1N\big(b^{1/p}\E J(w)+b^{1/p-1/2}\sqrt{\Var J(w)}\big)\notag\\
 &\le C\big[b^{1/p}Nw^2+b^{1/p-1/2}(N^{1/2}w^2+w^{1/2})\big]\,.
\end{align}
This proves~\eqref{eq:three-dim-uniform-marked}.
\end{proof}

It remains to estimate the contribution of $\mathcal D_h=\{\min_{i<j}r_{ij}<Ah^2\}$. On this event,~\eqref{eq:initial-no-stop} no longer rules out $\tau_R\le h$, and we use the total energy. At a common time, we can average the squared speeds before taking a supremum. If each label chooses its own time, the same argument loses a factor~$\sqrt N$. We record both estimates since we can afford this loss up to~$H_*$ but will need the first bound on the longer interval of Section~\ref{ssec:exceptional-initial}.

\Needspace{14\baselineskip}
\begin{lemma}[Exceptional initial separations]\label{lem:close-exceptional-separation}
Let~$1<p<3/2$, $A>0$, and~$0<H\le1\wedge T$. Suppose~$\|\rho^\circ\|_\infty+\E|v_1^\circ|^2<\infty$ and~$E_\nu$ is bounded on~$[0,H]\times\R^3$. With~$r_*(H)=AH^2$ and~$\mathcal D_h=\{\vartheta<h\}$ as in~\eqref{eq:three-dim-deep-cutoff}, put
\begin{equation}
 \Lambda_H=\frac{\big(N^2r_*(H)^3\big)^{1/p}}H
 \left(1+\frac1{\sqrt{N^2r_*(H)}}\right).
\end{equation}
Then
\begin{align}
 \left\|\sup_{0<h\le H}\1_{\mathcal D_h}\frac{D_N(h)}h\right\|_p
 &\le C_p\Lambda_H\,,\label{eq:three-dim-uniform-deep}\\
 \left\|\frac1N\sum_i\sup_{0<h\le H}\1_{\mathcal D_h}
 \frac{|\Delta v_i(h)|+|\Delta x_i(h)|}h\right\|_p
 &\le C_p\sqrt N\,\Lambda_H\,.\label{eq:close-individual-deep}
\end{align}
The constant depends only on~$p,T$, $\|\rho^\circ\|_\infty$, $\E|v_1^\circ|^2$ and the field bound, uniformly in~$A,H$ and~$0\le\nu\le1$.
\end{lemma}
\begin{proof}
We set
\begin{equation}
 \mathcal Z=\sqrt{1+\sup_{t\le H}\mathsf H_N(t)}
          +\frac1N\sum_i\sup_{t\le H}|\bar v_i^t|\,.
\end{equation}
For a common time, Cauchy--Schwarz and~\eqref{eq:full-energy} give
\begin{align}
 D_N(H)&\le(1+H)\sup_{t\le H}\frac1N\sum_i|\Delta v_i(t)|\notag\\
 &\le(1+H)\left(\sup_{t\le H}\sqrt{\frac1N\sum_i|v_i^t|^2}
               +\frac1N\sum_i\sup_{t\le H}|\bar v_i^t|\right)\le C\mathcal Z\,.
\end{align}
For the separate suprema, we use~$|v_i^t|^2\le 2N\mathsf H_N(t)$, whence
\begin{align}
 \frac1N\sum_i\sup_{t\le H}(|\Delta v_i(t)|+|\Delta x_i(t)|)
 &\le\frac{1+H}N\sum_i\sup_{t\le H}|\Delta v_i(t)|\notag\\
 &\le (1+H)\left(\sqrt{2N\sup_{t\le H}\mathsf H_N(t)}
       +\frac1N\sum_i\sup_{t\le H}|\bar v_i^t|\right)\notag\\
 &\le C\sqrt N\,\mathcal Z\,.
\end{align}

\emph{A bound for all exceptional times.}
By~\eqref{eq:three-dim-deep-cutoff}, for every~$0<h\le H$,
\begin{equation}
 \frac{\1_{\mathcal D_h}}h=\frac{\1_{\{\vartheta<h\}}}h
 \le\frac{\1_{\{\vartheta<H\}}}{\vartheta}\,.
\end{equation}
It follows from the two bounds just proved that
\begin{align}
 \sup_{0<h\le H}\1_{\mathcal D_h}\frac{D_N(h)}h
 &\le \frac{\1_{\{\vartheta<H\}}}{\vartheta}D_N(H)
 \le C\frac{\1_{\{\vartheta<H\}}}{\vartheta}\mathcal Z\,,\\
 \frac1N\sum_i\sup_{0<h\le H}\1_{\mathcal D_h}
 \frac{|\Delta v_i(h)|+|\Delta x_i(h)|}h
 &\le C\sqrt N\,\frac{\1_{\{\vartheta<H\}}}{\vartheta}\mathcal Z\,.
\end{align}

\Needspace{9\baselineskip}
\emph{Conditioning on the two initial phases.}
For every~$x$,
\begin{equation}
 \int_{\R^3}|x-y|^{-1}\rho^\circ(y)\dd y
 \le1+4\pi\|\rho^\circ\|_\infty\int_0^1r\dd r\le C\,.
\end{equation}
Given~$z_i^\circ,z_j^\circ$, each pair other than~$\{i,j\}$ has at least one independent endpoint to integrate. By~\eqref{eq:full-energy},
\begin{align}
 \E[\mathsf H_N(0)\mid z_i^\circ,z_j^\circ]
 &\le\frac{|v_i^\circ|^2+|v_j^\circ|^2}{2N}
 +\frac{N-2}{2N}\E|v_1^\circ|^2
 +\frac1{N^2r_{ij}}+\frac C{N^2}\left(\binom N2-1\right).
\end{align}
We next use~\eqref{eq:sqrt-energy} to separate the initial energy from the noise,
\begin{equation}
 \mathcal Z\le\sqrt{1+\mathsf H_N(0)}+C_T+\sup_{t\le H}M_t
 +\frac1N\sum_l\sup_{t\le H}|\bar v_l^t|\,.
\end{equation}
Since~$p/2<1$, the conditional form of Jensen's inequality gives
\begin{equation}
 \E\big[(1+\mathsf H_N(0))^{p/2}\mid z_i^\circ,z_j^\circ\big]
 \le\big(1+\E[\mathsf H_N(0)\mid z_i^\circ,z_j^\circ]\big)^{p/2}.
\end{equation}
For the martingale, we have, by~\eqref{eq:energy-martingale-tail},
\begin{equation}
 \E\left[\left(\sup_{t\le H}M_t\right)^p\ \middle|\ Z_N^\circ\right]
 \le p\int_0^\infty u^{p-1}e^{-Nu^2/C_T}\dd u\le C_{p,T}N^{-p/2}\,.
\end{equation}
For the reference speeds, we obtain from~\eqref{eq:reference}
\begin{equation}
 \sup_{t\le H}|\bar v_l^t|\le |v_l^\circ|+H\|E_\nu\|_\infty+\sqrt{2\nu}\sup_{t\le H}|W_l(t)|\,.
\end{equation}
By Jensen's inequality and independence of the noises,
\begin{align}
 \E\left[\left(\frac1N\sum_l\sup_{t\le H}|\bar v_l^t|\right)^p
           \ \middle|\ z_i^\circ,z_j^\circ\right]
 &\le\frac{C_p}N\sum_l\E[1+|v_l^\circ|^p\mid z_i^\circ,z_j^\circ]\notag\\
 &\le C'_p\left(1+\frac{|v_i^\circ|^p+|v_j^\circ|^p}N\right).
\end{align}
Here,~$\E\sup_{t\le H}|W_l(t)|^p\le C_p H^{p/2}$ by reflection. Conditioning the martingale bound in turn on~$z_i^\circ,z_j^\circ$ and combining the estimates, we obtain
\begin{align}
 \E[\mathcal Z^p\mid z_i^\circ,z_j^\circ]
 &\le C_p\left(1+\E[\mathsf H_N(0)\mid z_i^\circ,z_j^\circ]^{p/2}
           +\frac{|v_i^\circ|^p+|v_j^\circ|^p}N\right)\notag\\
 &\le C'_p\left(1+|v_i^\circ|^p+|v_j^\circ|^p+(N^2r_{ij})^{-p/2}\right).
\end{align}

\emph{Integration over the separation.}
On~$\{\vartheta<H\}$, any closest pair satisfies~$r_{ij}<r_*(H)$ and~$\vartheta^{-1}=\sqrt{A/r_{ij}}$. Hence,
\begin{equation}
 \frac{\1_{\{\vartheta<H\}}}{\vartheta^p}\mathcal Z^p
 \le A^{p/2}\sum_{i<j}\1_{\{r_{ij}<r_*(H)\}}r_{ij}^{-p/2}\mathcal Z^p\,.
\end{equation}
In the term containing~$|v_i^\circ|^p$, we integrate~$x_j^\circ$ first, obtaining
\begin{align}
 \E\left[\1_{\{r_{ij}<r_*(H)\}}r_{ij}^{-p/2}|v_i^\circ|^p\right]
 &=\iint |v|^pf^\circ(x,v)
 \left(\int_{|y-x|<r_*(H)}\frac{\rho^\circ(y)}{|x-y|^{p/2}}\dd y\right)\dd x\dd v\notag\\
 &\le4\pi\|\rho^\circ\|_\infty\E|v_1^\circ|^p\int_0^{r_*(H)}r^{2-p/2}\dd r\,.
\end{align}
Interchanging~$i,j$ handles the other velocity. Consequently,
\begin{align}
 \E\left[\frac{\1_{\{\vartheta<H\}}}{\vartheta^p}\mathcal Z^p\right]
 &\le C_pN^2A^{p/2}\int_0^{r_*(H)}\big(r^{2-p/2}+N^{-p}r^{2-p}\big)\dd r\notag\\
 &\le C'_pN^2A^{p/2}r_*(H)^{3-p/2}\big(1+(N^2r_*(H))^{-p/2}\big)\notag\\
 &=C'_p\frac{N^2r_*(H)^3}{H^p}\big(1+(N^2r_*(H))^{-p/2}\big)\,.
\end{align}
Taking the~$p$th root, we obtain
\begin{equation}
 \left\|\frac{\1_{\{\vartheta<H\}}}{\vartheta}\mathcal Z\right\|_p
 \le C_p\frac{\big(N^2r_*(H)^3\big)^{1/p}}H
 \left(1+\frac1{\sqrt{N^2r_*(H)}}\right)=C_p\Lambda_H\,.
\end{equation}
This proves~\eqref{eq:three-dim-uniform-deep} and~\eqref{eq:close-individual-deep}.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:three-dimensional-small-time}}
We first give a bound that we can use when either of the events in Lemma~\ref{lem:initial-comparison} fails. The bound grows with~$N$, but these events can be chosen to have sufficiently small failure probability. We will need it under the moment hypotheses of Lemma~\ref{lem:three-dimensional-small-time}, without Assumption~\ref{ass:reference}.

\Needspace{10\baselineskip}
\begin{lemma}[A bound for a single label]\label{lem:close-coarse}
Let~$1<q<3/2$ and suppose~$\|\rho^\circ\|_\infty+\E|v_1^\circ|^{4q}<\infty$. Under the field bound on~$[0,H]$,
\begin{equation}\label{eq:close-coarse}
 \left\|\max_i\sup_{0<t\le H}\left(\frac{|\Delta v_i(t)|}t+|A_i|\right)\right\|_q
 \le C_q N^3\,.
\end{equation}
\end{lemma}
\begin{proof}
By~\eqref{eq:full-force-energy} with~$\mathsf d=3$,
\begin{equation}
 \max_i|F_i(X(t))|
 \le N\left(\frac1N\sum_i|F_i(X(t))|\right)\le C N^3\mathsf H_N(t)^2\,.
\end{equation}
Integrating the difference of~\eqref{eq:particles} and~\eqref{eq:reference} and using~\eqref{eq:initial-tangent} at time zero yields
\begin{equation}
 \max_i\sup_{0<t\le H}\left(\frac{|\Delta v_i(t)|}t+|A_i|\right)
 \le 2\|E_\nu\|_\infty+C N^3\sup_{t\le H}\mathsf H_N(t)^2\,.
\end{equation}
As in the proof of Lemma~\ref{lem:energy}, Jensen's inequality in~\eqref{eq:full-energy} gives
\begin{align}
 \E\mathsf H_N(0)^{2q}
 &\le C_q\left(\E|v_1^\circ|^{4q}+\E r_{12}^{-2q}\right)\notag\\
 &\le C_q\left(\E|v_1^\circ|^{4q}+1+4\pi\|\rho^\circ\|_\infty
     \int_0^1 r^{2-2q}\dd r\right)<\infty\,.
\end{align}
By part~(i) of that lemma, in particular~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail},
\begin{align}
 \E\sup_{t\le H}\mathsf H_N(t)^{2q}
 &\le C_{q,T}\left(1+\E\mathsf H_N(0)^{2q}
       +4q\int_0^\infty y^{4q-1}e^{-Ny^2/C_T}\dd y\right)\le C'_{q,T}\,.
\end{align}
This proves~\eqref{eq:close-coarse}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:three-dimensional-small-time}]
\emph{Choice of the time and the radius.}
We take~$1<p<3/2$ and write~$u=1/p\in(2/3,1)$. We choose a single radius for the present proof and for Section~\ref{ssec:exceptional-initial}. In the latter, the estimate on the exceptional initial configurations before division by time will be of order~$N^{-u}$ in~$L^p$ by~\eqref{eq:three-dimensional-row-failure}--\eqref{eq:three-dimensional-exception-cost}. To see how long we will need the comparison with the initial force, solve
\begin{equation}
 \frac{N^{-u}}{h_1}=\ell\quad\Longleftrightarrow\quad h_1=N^{1/3-u}\,.
\end{equation}
We want~$NR^3$ small to bound the sizes of the components and~$h_1/R$ small to control their displacements. Equating these quantities, we obtain
\begin{equation}
 NR^3=\frac{h_1}R\quad\Longleftrightarrow\quad R^4=\frac{h_1}N=N^{-2/3-u}\,.
\end{equation}
Thus, we take
\begin{equation}\label{eq:three-dim-fixed-intermediate-radius}
 h_1=N^{1/3-u}\,,\qquad R=N^{-1/6-u/4}\,.
\end{equation}
For the present proof, we use the field only through~$H_*\wedge T$. We have
\begin{align}
 \frac{H_*}{h_1}&=N^{u-1}\longrightarrow0\,,\qquad
 NR^3=\frac{h_1}R=N^{-3(u-2/3)/4}\longrightarrow0\,,\\
 NR^2&=N^{2/3-u/2}\ge N^{1/6}\,,\qquad R\ge N^{-5/12}\,.
\end{align}
In particular,~\eqref{eq:close-radius-conditions} holds with~$\epsilon=\min\{1/6,3(u-2/3)/4\}$.

\emph{Choice of the moment order and the constants.}
We choose~$p_0,D,k_p$ in this order so that
\begin{equation}
 p<p_0<3/2\,,\qquad D(u-1/p_0)>4\,,\qquad k_p\ge24(D+2)\,.
\end{equation}
Since~$u-1/p_0<1/3$, we have~$D>12$. In particular,~$k_p>\max\{8,4p_0\}$, as required in Lemmas~\ref{lem:initial-speed-pair} and~\ref{lem:close-coarse}.
For~$V_{*,N}=N^{1/24}$, the velocity hypothesis of Lemma~\ref{lem:initial-components} follows from
\begin{equation}
 N\Pp(|v_1^\circ|>V_{*,N})
 \le N^{1-k_p/24}\E|v_1^\circ|^{k_p}\le C N^{-D-1}\,.
\end{equation}
We choose~$k_0,C_0$ by Lemma~\ref{lem:initial-components}. These constants and the field bound determine~$C_1$ in Lemma~\ref{lem:initial-displacement}. We next choose
\begin{equation}
 C_*>(8C_1)^2\,,\qquad K\ge1\,,\qquad
 C_1(K^{-1}+K^{-3/2})\le\tfrac14\,,\qquad A=\frac{C_*}{NR^2}\,.
\end{equation}
For every~$0<H\le H_*$,
\begin{align}
 \frac{H(1+V_{*,N})}R
 &\le 2N^{-2/3+1/24+5/12}=2N^{-5/24}\,,\\
 w(H)&\le w(H_*)=KH_*\big(1+(NH_*)^{-1/3}\big)\le2KH_*\,.
\end{align}
We may therefore fix~$N_0$ so that for~$N\ge N_0$, uniformly in~$\nu$ and~$H$,
\begin{equation}
 H_*\le1\wedge T\,,\qquad 8C_1H(1+V_{*,N})\le R\,.
\end{equation}
We first consider such~$N$.

\emph{Separating the exceptional times.}
Let~$G=\mathcal G_R\cap\mathcal B_{R,H_*}$. By Lemma~\ref{lem:initial-displacement},
\begin{equation}
 G\subseteq\mathcal G_R\cap\mathcal B_{R,H}\qquad(0<H\le H_*)\,.
\end{equation}
We fix~$i$. On~$G$, we split the supremum at~$\vartheta$. Using~$\mathcal D_t=\{\vartheta<t\}$ on the second interval, we obtain
\begin{align}
 \sup_{0<t\le H}\left|\frac{\Delta v_i(t)}t-A_i\right|
 &\le\sup_{0<t\le H\wedge\vartheta}\left|\frac{\Delta v_i(t)}t-A_i\right|\notag\\
 &\quad+\sup_{0<t\le H}\1_{\mathcal D_t}\frac{|\Delta v_i(t)|}t
 +\1_{\mathcal D_H}|A_i|\,.
\end{align}
We now average over~$i$ and use~\eqref{eq:uniform-unmarked-comparison} for the first term. On~$G^c$, we bound the average by the maximum. Since~$\mathcal D_H\subseteq\mathcal D_{H_*}$, we obtain
\begin{align}
 &\frac1N\sum_i\sup_{0<t\le H}\left|\frac{\Delta v_i(t)}t-A_i\right|\notag\\
 &\quad\le C(R+P_R+B_H)
 +\1_{G^c}\max_i\sup_{0<t\le H_*}\left(\frac{|\Delta v_i(t)|}t+|A_i|\right)\notag\\
 &\qquad+\frac1N\sum_i\sup_{0<t\le H_*}\1_{\mathcal D_t}\frac{|\Delta v_i(t)|}t
       +\1_{\mathcal D_{H_*}}\overline A_N\,.
 \label{eq:close-short-decomposition}
\end{align}
By Lemmas~\ref{lem:initial-components} and~\ref{lem:initial-displacement},
$\Pp(G^c)\le C_D N^{-D}+CN e^{-c/H_*}\le C'_D N^{-D}$. H\"older's inequality and~\eqref{eq:close-coarse} give
\begin{align}
 \left\|\1_{G^c}\max_i\sup_{0<t\le H_*}
       \left(\frac{|\Delta v_i(t)|}t+|A_i|\right)\right\|_p
 &\le C_{p_0} N^3\Pp(G^c)^{u-1/p_0}\notag\\
 &\le C_pN^{3-D(u-1/p_0)}=o(\ell)\,.
\end{align}
For the last two terms in~\eqref{eq:close-short-decomposition}, by~\eqref{eq:three-dim-deep-cutoff} and~\eqref{eq:three-dim-fixed-intermediate-radius},
\begin{align}
 r_*(H_*)&=\frac{C_*H_*^2}{NR^2}=C_*N^{-4/3-(2/3-u/2)}
 =C_*N^{-2+u/2}\le C_*N^{-3/2}\,,\\
 N^2r_*(H_*)&=C_*N^{u/2}\,,\qquad N^2r_*(H_*)^3\le C N^{-5/2}\,.
\end{align}
In~\eqref{eq:close-individual-deep}, we can therefore afford the loss of~$\sqrt N$. Indeed,
\begin{align}
 \left\|\frac1N\sum_i\sup_{0<t\le H_*}\1_{\mathcal D_t}
                 \frac{|\Delta v_i(t)|}t\right\|_p
 &\le C_p\sqrt N\,\Lambda_{H_*}
 \le C'_p N^{1/2+2/3-5u/2}=o(\ell)\,,
\end{align}
since~$7/6-5u/2<-1/2$. Moreover, the union bound and~\eqref{eq:three-dim-initial-discrepancy} give
\begin{align}
 \Pp(\mathcal D_{H_*})&\le\binom N2\|\rho^\circ\|_\infty |B_{r_*(H_*)}|\le C N^{-5/2}\,,\\
 \|\1_{\mathcal D_{H_*}}\overline A_N\|_p
 &\le \Pp(\mathcal D_{H_*})^{u-1/p_0}\|\overline A_N\|_{p_0}
 \le C_p N^{-(5/2)(u-1/p_0)}\ell=o(\ell)\,.
\end{align}

\emph{The two sums over initial pairs.}
We estimate~$P_R$ once for both time intervals. By~\eqref{eq:close-pair-moment} and~\eqref{eq:three-dim-fixed-intermediate-radius},
\begin{align}
 \frac{R+\|P_R\|_p}{\ell}
 &\le C_p\left(\frac R\ell\log(e/R)+N^{2u-5/3}R^{3u-2}\right)\notag\\
 &\le C'_p\left(N^{-(u-2/3)/4}L_N
       +N^{2u-5/3-(1/6+u/4)(3u-2)}\right)\notag\\
 &= C'_p\left(N^{-(u-2/3)/4}L_N+N^{-(4-3u)^2/12}\right)
 \longrightarrow0\,.
\end{align}
Here,~$u>2/3$ and~$4-3u>1$. In particular, the estimate is independent of~$H$.
Only~$B_H$ can contribute at order~$\ell$. We apply~\eqref{eq:three-dim-uniform-marked} with~$b=1$. Since~$NH_*^2=\sqrt{H_*}=\ell$,
\begin{align}
 \|B_H\|_p&\le C\big(Nw(H)^2+\sqrt{w(H)}\big)\notag\\
 &=C\ell\left(\left(\frac{w(H)}{H_*}\right)^2+
                    \left(\frac{w(H)}{H_*}\right)^{1/2}\right).
 \label{eq:close-marked-at-critical}
\end{align}
This is~$O(\ell)$ at~$H=H_*$. For~$H=h_N=o(H_*)$, we have
\begin{equation}
 \frac{w(h_N)}{H_*}
 =K\left(\frac{h_N}{H_*}+(NH_*)^{-1/3}
                   \left(\frac{h_N}{H_*}\right)^{2/3}\right)\longrightarrow0\,.
\end{equation}
Using~\eqref{eq:close-marked-at-critical} in~\eqref{eq:close-short-decomposition}, we conclude, uniformly in~$\nu$,
\begin{equation}\label{eq:close-velocity-tangent}
 \left\|\frac1N\sum_i\sup_{0<t\le H}\left|\frac{\Delta v_i(t)}t-A_i\right|\right\|_p
 =\begin{cases}
 O(\ell)&H=H_*\,,\\
 o(\ell)&H=h_N=o(H_*)\,.
 \end{cases}
\end{equation}

\emph{The position error.}
The initial positions agree. Thus,
\begin{equation}
 \frac{2\Delta x_i(t)}{t^2}-A_i
 =\int_0^t\frac{2s}{t^2}\left(\frac{\Delta v_i(s)}s-A_i\right)\dd s\,,
 \qquad \int_0^t\frac{2s}{t^2}\dd s=1\,.
\end{equation}
In particular, for every label~$i$,
\begin{align}
 \sup_{0<t\le H}\left|\frac{2\Delta x_i(t)}{t^2}-A_i\right|
 &\le\sup_{0<t\le H}\int_0^t\frac{2s}{t^2}
                  \left|\frac{\Delta v_i(s)}s-A_i\right|\dd s\notag\\
 &\le\sup_{0<s\le H}\left|\frac{\Delta v_i(s)}s-A_i\right|.
\end{align}
Averaging over~$i$ and using the second line of~\eqref{eq:close-velocity-tangent} proves~\eqref{eq:three-dim-individual-initial-tangent}. For~$H=H_*$, add back~$A_i$ and use~$|\Delta x_i(t)|/t=(t/2)|2\Delta x_i(t)/t^2|$. By~\eqref{eq:undivided-tracking},
\begin{align}
 \sup_{0<h\le H_*}\frac{D_N(h)}h
 &\le\frac1N\sum_i\sup_{0<t\le H_*}\frac{|\Delta x_i(t)|+|\Delta v_i(t)|}t\notag\\
 &\le(1+H_*/2)\left(\overline A_N+
       \frac1N\sum_i\sup_{0<t\le H_*}\left|\frac{\Delta v_i(t)}t-A_i\right|\right).
\end{align}
Taking~$L^p$ norms and using~\eqref{eq:three-dim-initial-discrepancy} and~\eqref{eq:close-velocity-tangent} proves~\eqref{eq:three-dimensional-small-time} for large~$N$.

For~$2\le N<N_0$, we set~$H=H_*\wedge T$. Since
\begin{equation}
 \frac{|\Delta x_i(t)|}t
 \le\frac1t\left(\int_0^t s\dd s\right)\sup_{0<s\le t}\frac{|\Delta v_i(s)|}s
 =\frac t2\sup_{0<s\le t}\frac{|\Delta v_i(s)|}s\,,
\end{equation}
we obtain from~\eqref{eq:close-coarse} with~$q=p$,
\begin{align}
 \left\|\frac1N\sum_i\sup_{0<t\le H}\frac{|\Delta x_i(t)|+|\Delta v_i(t)|}t\right\|_p
 &\le (1+H/2)\left\|\max_i\sup_{0<t\le H}\frac{|\Delta v_i(t)|}t\right\|_p\notag\\
 &\le\tfrac32 C_p N^3\le\tfrac32 C_p N_0^{10/3}N^{-1/3}\,.
\end{align}
This proves~\eqref{eq:three-dimensional-small-time} for all~$N\ge2$. Finally, for~$0<p\le1$ choose~$1<p'<3/2$, take~$k_p=k_{p'}$ and use~$\|Y\|_p\le\|Y\|_{p'}$ since~$P_N$ is a probability measure.
\end{proof}

\subsection{Exceptional initial configurations}\label{ssec:exceptional-initial}
We now assume~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference} for the diffusivities~$0\le\nu\le1$ under consideration. All constants below are uniform over this family. To estimate the particle densities in Section~\ref{sec:hierarchy}, we will condition the initial law on the event
\begin{equation}\label{eq:three-dimensional-row-event}
 \mathcal A_N=\left\{\max_i\frac1N\sum_{j\ne i}r_{ij}^{-1}\le M_0\right\}.
\end{equation}
For this event, see Jiang and Wu~\cite[Section~2.1, (2.3) and Lemma~2.1]{JWshort}, in the numbering of \href{https://arxiv.org/abs/2609.23709v2}{version~2}, with kernel~$|x-y|^{-1}$ and threshold~$M_0$. Their condition~(2.4) imposes a further bound on each pair. Here, we use only~\eqref{eq:three-dimensional-row-event}. We give a direct fourth moment proof of the probability bound needed below. We then estimate the error on a general event, which may depend on the entire path.

\Needspace{13\baselineskip}
\begin{lemma}[Exceptional paths]\label{lem:three-dimensional-exceptions}
Let
\begin{equation}
 M_0\ge 1+\sup_{x\in\R^3}\int_{\R^3}\frac{\rho^\circ(y)}{|x-y|}\dd y\,.
\end{equation}
For every path event~$\mathcal E$ of probability~$b=P_N(\mathcal E)$ and all~$1\le p<2$, $1<q<3$, we have
\begin{align}
 P_N(\mathcal A_N^c)&\le C/N\,,\label{eq:three-dimensional-row-failure}\\
 \|\1_{\mathcal E}D_N(T)\|_p&\le C_T\big(b^{1/p}+N^{-1/2}b^{1/p-1/2}\big)\,,\label{eq:three-dimensional-exception-cost}\\
 \E\sup_{t\le T}(1+\mathsf H_N(t))^q+\E D_N(T)^{2q}&\le C_{q,T}\,.\label{eq:three-dimensional-energy-moments}
\end{align}
The bounds are uniform in~$M_0$ in the indicated range.
\end{lemma}
\begin{proof}
\emph{The initial potential.}
We fix~$i$ and denote conditional probability and expectation given~$x_i^\circ=x$ by~$\Pp_x$ and~$\E_x$. First,
\begin{equation}
 \Pp_x(\exists j\ne i:r_{ij}^{-1}>N)
 \le (N-1)\|\rho^\circ\|_\infty |B_{1/N}|\le C N^{-2}\,.
\end{equation}
For~$j\ne i$, we set
\begin{equation}
 Z_j=r_{ij}^{-1}\1_{\{r_{ij}^{-1}\le N\}}\,,\qquad Y_j=Z_j-\E_x Z_j\,.
\end{equation}
By the choice of~$M_0$,
\begin{equation}
 \E_x Z_j=\int_{|x-y|\ge1/N}\frac{\rho^\circ(y)}{|x-y|}\dd y
 \le\int_{\R^3}\frac{\rho^\circ(y)}{|x-y|}\dd y\le M_0-1\,.
\end{equation}
For~$\beta=2,4$,
\begin{align}
 \E_x|Y_j|^\beta
 &\le 2^\beta\E_x Z_j^\beta
 \le 2^\beta\left(1+4\pi\|\rho^\circ\|_\infty\int_{1/N}^1r^{2-\beta}\dd r\right)\notag\\
 &\le\begin{cases}
 C&\beta=2\,,\\
 CN&\beta=4\,.
 \end{cases}
\end{align}
In the fourth power of the sum, conditional independence and centering eliminate every term in which a label occurs just once. Either one label occurs four times or two labels occur twice each. In the latter case, there are~$\binom42$ choices of the places occupied by the smaller label. Thus,
\begin{align}
 \E_x\left(\sum_{j\ne i}Y_j\right)^4
 &=\sum_{j\ne i}\E_xY_j^4
 +6\sum_{\substack{j<k\\j,k\ne i}}\E_xY_j^2\,\E_xY_k^2\notag\\
 &\le C\left((N-1)N+6\binom{N-1}2\right)\le C'N^2\,.
\end{align}
If~$\sum_{j\ne i}r_{ij}^{-1}>NM_0$ and~$\max_{j\ne i}r_{ij}^{-1}\le N$, then
\begin{equation}
 \sum_{j\ne i}Y_j>NM_0-(N-1)(M_0-1)\ge N\,.
\end{equation}
Markov's inequality followed by a union bound over the roots gives
\begin{align}
 P_N(\mathcal A_N^c)
 &\le N\sup_x\left[\Pp_x(\exists j\ne i:r_{ij}^{-1}>N)
             +\frac1{N^4}\E_x\left(\sum_{j\ne i}Y_j\right)^4\right]\notag\\
 &\le CN(N^{-2}+N^{-4}N^2)\le C'/N\,.
\end{align}

\emph{The error on a path event.}
To obtain the factor~$b^{1/p}$ in~\eqref{eq:three-dimensional-exception-cost}, we separate the means before using H\"older's inequality. We write
\begin{equation}
 V=\frac1N\sum_i\sup_{t\le T}|\bar v_i^t|\,,\qquad
 Y=|\mathsf H_N(0)-\E\mathsf H_N(0)|+|V-\E V|+\sup_{t\le T}|M_t|\,,
\end{equation}
where~$M$ is the martingale in~\eqref{eq:sqrt-energy}. We have~$\E\mathsf H_N(0)+\E V\le C_T$ by~\eqref{eq:full-energy} and~\eqref{eq:reference}. Since~$x\mapsto\sqrt{1+x}$ is Lipschitz with constant~$1/2$ on~$[0,\infty)$,
\begin{align}
 D_N(T)&\le(1+T)\left(\sup_{t\le T}\sqrt{2\mathsf H_N(t)}+V\right)\notag\\
 &\le C_T\left(1+\sqrt{1+\mathsf H_N(0)}+\sup_{t\le T}|M_t|+V\right)\notag\\
 &\le C'_T(1+Y)\,.
\end{align}

For the variance of the potential in~\eqref{eq:full-energy}, only pairs sharing a label contribute. In the double sum over unordered pairs, there are~$\binom N2$ equal pairs. For distinct pairs sharing a label, choose three labels, the common label and then which of the other two belongs to the first pair. By Cauchy--Schwarz,
\begin{align}
 \Var\left(\frac1{N^2}\sum_{i<j}r_{ij}^{-1}\right)
 &\le\frac1{N^4}\left(\binom N2+3\cdot2\binom N3\right)\E r_{12}^{-2}\notag\\
 &\le\frac C N\big(1+4\pi\|\rho^\circ\|_\infty\big)\,.
\end{align}
Independence across the labels gives
\begin{align}
 \Var\left(\frac1{2N}\sum_i|v_i^\circ|^2\right)
 &=\frac1{4N}\Var(|v_1^\circ|^2)\le C/N\,,\\
 \Var V&=\frac1N\Var\left(\sup_{t\le T}|\bar v_1^t|\right)\notag\\
 &\le\frac CN\left(\E|v_1^\circ|^2+T^2\|E_\nu\|_\infty^2
 +2\nu\E\sup_{t\le T}|W_1(t)|^2\right)\le C_T/N\,.
\end{align}
By~\eqref{eq:conditional-martingale-maximum} for both signs of~$M$ and the bracket bound in~\eqref{eq:sqrt-energy},
\begin{equation}
 \E\sup_{t\le T}|M_t|^2
 \le4\int_0^\infty y e^{-Ny^2/C_T}\dd y\le C'_T/N\,.
\end{equation}
The triangle inequality in~$L^2$ now gives~$\|Y\|_2\le C_T N^{-1/2}$. For~$1\le p<2$,
\begin{align}
 \|\1_{\mathcal E}D_N(T)\|_p
 &\le C_T\big(b^{1/p}+\|\1_{\mathcal E}Y\|_p\big)\notag\\
 &\le C_T\big(b^{1/p}+b^{1/p-1/2}\|Y\|_2\big)
 \le C'_T\big(b^{1/p}+N^{-1/2}b^{1/p-1/2}\big)\,.
\end{align}
This proves~\eqref{eq:three-dimensional-exception-cost}. Finally,~\eqref{eq:three-dimensional-energy-moments} is~\eqref{eq:coarse-tracking-moment} for~$\mathsf d=3$.
\end{proof}

On~$\mathcal A_N^c$, the first two estimates of Lemma~\ref{lem:three-dimensional-exceptions} give~$\|\1_{\mathcal A_N^c}D_N(T)\|_p\le C_T N^{-1/p}$. To bound~$R_N(t)$, we must divide by~$t$. The time at which this gives the desired bound is precisely~$h_1$ in~\eqref{eq:three-dim-fixed-intermediate-radius}, since
\begin{equation}
 \frac{N^{-1/p}}{h_1}=N^{-1/3}\,.
\end{equation}
For all earlier times, we use the comparison with the initial force. The small probability of~$\mathcal A_N^c$ will enter through the estimate for the marked components.

\Needspace{8\baselineskip}
\begin{corollary}[Tracking on the excluded initial configurations]\label{cor:exceptional-tracking}
Assume~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference}. Let~$M_0$ be as in Lemma~\ref{lem:three-dimensional-exceptions}. For~$1<p<3/2$, uniformly in the diffusivities under consideration,
\begin{equation}\label{eq:exceptional-tracking}
 \|\1_{\mathcal A_N^c}S_N\|_{L^p(P_N)}\le C_{p,T}N^{-1/3}\,.
\end{equation}
\end{corollary}
\begin{proof}
We write~$u=1/p$, $b=P_N(\mathcal A_N^c)\le C/N$ and take~$R,h_1$ as in~\eqref{eq:three-dim-fixed-intermediate-radius}. We first take~$N$ so large that~$h_1\le 1\wedge T$. By~\eqref{eq:three-dimensional-exception-cost},
\begin{align}
 \left\|\1_{\mathcal A_N^c}\sup_{h_1\le t\le T}R_N(t)\right\|_p
 &\le h_1^{-1}\|\1_{\mathcal A_N^c}D_N(T)\|_p\notag\\
 &\le C_T h_1^{-1}\big(b^u+N^{-1/2}b^{u-1/2}\big)
 \le C'_T h_1^{-1}N^{-u}=C'_T\ell\,.\label{eq:close-later-times}
\end{align}

\emph{Comparison through~$h_1$.}
Since~$H_*/h_1=N^{u-1}\to0$, we now use Assumption~\ref{ass:reference} for the field bounds through~$h_1$. The cutoff in the proof of Lemma~\ref{lem:three-dimensional-small-time} would give
\begin{gather}
 \frac{h_1(1+N^{1/24})}R
 =(1+N^{1/24})N^{-3(u-2/3)/4}\,,\\
 \frac{h_1(1+N^{1/24})}R\longrightarrow0
 \quad\Longleftrightarrow\quad\frac1{24}<\frac34(u-2/3)
 \quad\Longleftrightarrow\quad u>\frac{13}{18}
 \quad\Longleftrightarrow\quad p<\frac{18}{13}\,.
\end{gather}
To cover the whole range~$1<p<3/2$, we use the Gaussian bound in~\eqref{eq:initial-data-polynomial-gaussian-envelope}. We choose~$p_0,D$ as before. We may take~$V_{*,N}=C_D\sqrt{L_N}$, since
\begin{equation}
 N\Pp(|v_1^\circ|>C_D\sqrt{L_N})
 \le C N e^{-\kappa C_D^2 L_N/2}\int_{\R^3}e^{-\kappa|v|^2/2}\dd v
 \le C'_D N^{-D}
\end{equation}
for~$C_D$ large. We choose~$k_0,C_0,C_1,C_*,K$ in the same order as in the proof of Lemma~\ref{lem:three-dimensional-small-time} and take~$A=C_*/(NR^2)$. We have
\begin{align}
 \frac{h_1(1+V_{*,N})}R
 &\le C'_D\sqrt{L_N}\,N^{-3(u-2/3)/4}\longrightarrow0\,,\\
 Nh_1&=N^{4/3-u}\longrightarrow\infty\,,\qquad
 Kh_1\le w(h_1)=Kh_1\big(1+(Nh_1)^{-1/3}\big)\le2Kh_1\,.
\end{align}
Thus,~$8C_1h_1(1+V_{*,N})\le R$ for all sufficiently large~$N$. For~$G=\mathcal G_R\cap\mathcal B_{R,h_1}$, Lemmas~\ref{lem:initial-components} and~\ref{lem:initial-displacement} give
\begin{equation}
 \Pp(G^c)\le C_D N^{-D}+CN e^{-c/h_1}\le C'_D N^{-D}\,.
\end{equation}

This time all the labels are observed at the same~$t$. We first fix~$0<t\le h_1$ and average. By~\eqref{eq:undivided-tracking} and the triangle inequality,
\begin{align}
 \frac1{Nt}\sum_i|\Delta v_i(t)|
 &\le \1_{\{t>\vartheta\}}\frac{D_N(t)}t\notag\\
 &\quad+\1_{\{t\le\vartheta\}}\left(\overline A_N+
       \frac1N\sum_i\left|\frac{\Delta v_i(t)}t-A_i\right|\right).
\end{align}
On~$G$, for~$0<t\le h_1\wedge\vartheta$, we obtain from~\eqref{eq:uniform-unmarked-comparison}
\begin{equation}
 \frac1N\sum_i\left|\frac{\Delta v_i(t)}t-A_i\right|
 \le\frac1N\sum_i\sup_{0<s\le h_1\wedge\vartheta}
     \left|\frac{\Delta v_i(s)}s-A_i\right|
 \le C(R+P_R+B_{h_1})\,.
\end{equation}
We now take the supremum in~$t$, restrict to~$\mathcal A_N^c$, and bound the average on~$G^c$ by the maximum. We obtain
\begin{align}
 &\1_{\mathcal A_N^c}\sup_{0<t\le h_1}\frac1{Nt}\sum_i|\Delta v_i(t)|\notag\\
 &\quad\le\overline A_N+C\big(R+P_R+\1_{\mathcal A_N^c}B_{h_1}\big)
       +\sup_{0<t\le h_1}\1_{\mathcal D_t}\frac{D_N(t)}t\notag\\
 &\qquad+\1_{G^c}\max_i\sup_{0<t\le h_1}\frac{|\Delta v_i(t)|}t\,.
 \label{eq:close-common-comparison}
\end{align}
We have kept the restriction to~$\mathcal A_N^c$ on~$B_{h_1}$. Indeed, without this restriction the first term on the right of~\eqref{eq:three-dim-uniform-marked} would give, up to constants,
\begin{equation}
 \frac{Nh_1^2}{\ell}=N^{1+2(1/3-u)+1/3}=N^{2(1-u)}\longrightarrow\infty\,.
\end{equation}

\emph{Exceptional times and configurations.}
By H\"older's inequality and~\eqref{eq:close-coarse},
\begin{align}
 \left\|\1_{G^c}\max_i\sup_{0<t\le h_1}\frac{|\Delta v_i(t)|}t\right\|_p
 &\le C_{p_0,T}N^3\Pp(G^c)^{u-1/p_0}
 \le C_{p,T}N^{3-D(u-1/p_0)}=o(\ell)\,.
\end{align}
For the preceding supremum in~\eqref{eq:close-common-comparison}, we use~\eqref{eq:three-dim-uniform-deep}. In this case,
\begin{align}
 r_*(h_1)&=\frac{C_* h_1^2}{NR^2}
 =C_*N^{2/3-2u-(2/3-u/2)}=C_*N^{-3u/2}\,,\\
 N^2r_*(h_1)&=C_*N^{2-3u/2}\longrightarrow\infty\,.
\end{align}
Consequently,
\begin{align}
 \left\|\sup_{0<t\le h_1}\1_{\mathcal D_t}\frac{D_N(t)}t\right\|_p
 &\le C_p h_1^{-1}\big(N^2r_*(h_1)^3\big)^u\notag\\
 &\le C'_p N^{-1/3+u+2u-(9/2)u^2}\notag\\
 &=C'_p N^{-1/3-(9/2)u(u-2/3)}=o(\ell)\,.
 \label{eq:three-dim-intermediate-deep-cost}
\end{align}
It is important here that~\eqref{eq:three-dim-uniform-deep} has no factor~$\sqrt N$, since~$u$ may be arbitrarily close to~$2/3$.

\emph{The two sums over initial pairs.}
The radius~$R$ is the same as in the proof of Lemma~\ref{lem:three-dimensional-small-time}. Thus, the estimate there following~\eqref{eq:close-short-decomposition} gives
\begin{equation}
 R+\|P_R\|_p\le C_p\ell\left(N^{-(u-2/3)/4}L_N+N^{-(4-3u)^2/12}\right)=o(\ell)\,.
\end{equation}
For the marked components, we use~\eqref{eq:three-dim-uniform-marked} with~$\mathcal E=\mathcal A_N^c$. Since~$w(h_1)\le2Kh_1$ and~$b\le C/N$,
\begin{align}
 \|\1_{\mathcal A_N^c}B_{h_1}\|_p
 &\le C_p\left[N^{-u}Nh_1^2+N^{1/2-u}
       \left(N^{1/2}h_1^2+h_1^{1/2}\right)\right]\notag\\
 &=C_p\left(2N^{1-u+2(1/3-u)}+N^{1/2-u+(1/3-u)/2}\right)\notag\\
 &=C_p\left(2N^{5/3-3u}+N^{2/3-3u/2}\right)=o(\ell)\,.
\end{align}
Both exponents are strictly less than~$-1/3$ since~$u>2/3$.

\Needspace{15\baselineskip}
\emph{Conclusion.}
Using~\eqref{eq:three-dim-initial-discrepancy} for~$\overline A_N$ in~\eqref{eq:close-common-comparison}, we have proved
\begin{equation}
 \left\|\1_{\mathcal A_N^c}\sup_{0<t\le h_1}
      \frac1{Nt}\sum_i|\Delta v_i(t)|\right\|_p\le C_{p,T}\ell\,.
\end{equation}
For~$0<t\le h_1$, we integrate at a common time~$s$ for all labels,
\begin{align}
 \frac1{Nt}\sum_i|\Delta x_i(t)|
 &\le\frac1t\int_0^t s\left(\frac1{Ns}\sum_i|\Delta v_i(s)|\right)\dd s\notag\\
 &\le\frac{h_1}2\sup_{0<s\le h_1}\frac1{Ns}\sum_i|\Delta v_i(s)|\,.
\end{align}
Consequently,
\begin{equation}
 \sup_{0<t\le h_1}R_N(t)
 \le\left(1+\frac{h_1}2\right)\sup_{0<s\le h_1}\frac1{Ns}\sum_i|\Delta v_i(s)|\,.
\end{equation}
Combining this estimate with~\eqref{eq:close-later-times}, we obtain
\begin{align}
 \|\1_{\mathcal A_N^c}S_N\|_p
 &\le \left\|\1_{\mathcal A_N^c}\sup_{0<t\le h_1}R_N(t)\right\|_p
       +\left\|\1_{\mathcal A_N^c}\sup_{h_1\le t\le T}R_N(t)\right\|_p\notag\\
 &\le C_{p,T}(1+h_1/2)\ell+C_T\ell\le C'_{p,T}\ell\,.
\end{align}
Increasing~$N_0$ if necessary, we have proved~\eqref{eq:exceptional-tracking} for~$N\ge N_0$. For~$2\le N<N_0$, by~\eqref{eq:coarse-tracking-moment} with~$r=p$,
\begin{equation}
 \|\1_{\mathcal A_N^c}S_N\|_p\le\|S_N\|_p\le C_{p,T}N^2
 \le C_{p,T}N_0^{7/3}N^{-1/3}\,.
\end{equation}
\end{proof}

\section{Control of the smoothed Coulomb field}\label{sec:hierarchy}\label{sec:energy}
We turn to the upper bound on a fixed interval in Theorem~\ref{thm:tracking-main}. A single close pair can produce an arbitrarily large force. We therefore keep the singular interaction between nearby particles in the equations of motion and use its potential energy to estimate their joint densities. These estimates also require control of the field produced by the more distant particles. We first impose such control in an auxiliary system. We then use the density estimates for that system to show that with high probability the imposed bound is never reached.

\subsection{The auxiliary dynamics and the event of agreement}\label{ssec:auxiliary}
Throughout this section, $\mathsf d\ge2$, $0\le\nu\le1$, and we assume~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference} on $[0,T]$. We first separate the interaction at distances at most~$a$.
We fix a radial nonnegative $\phi\in C_c^\infty(B_{1/2})$ of unit mass, positive near
zero. For $0<a\le1$, let
\begin{equation}\label{eq:localization}
 \psi=\phi*\phi,\quad \phi_a=a^{-\mathsf d}\phi(\cdot/a),\quad
 \psi_a=\phi_a*\phi_a,\quad \widehat{\mathsf K}_a=\mathsf K*\phi_a,\quad
 \mathsf K_a=\mathsf K*\psi_a .
\end{equation}
For $\mathsf d\ge2$, Newton's theorem and $m_a(r)=\int_{B_r}\psi_a$ give
\begin{equation}\label{eq:shell}
 \mathsf K_a=m_a(|x|)\mathsf K,\qquad
 \mathsf g_a:=\mathsf g-\mathsf g*\psi_a=
 \1_{|x|<a}\int_{|x|}^a(1-m_a(u))u^{1-\mathsf d}\,du .
\end{equation}
Thus, $\mathsf K_{\loc,a}=-\nabla\mathsf g_a=\mathsf K-\mathsf K_a$ is supported on $B_a$,
as is $\mathsf g_a\ge0$. Integration and scaling give
\begin{align}
 |\mathsf K_{\loc,a}|&\le |x|^{1-\mathsf d}\1_{|x|<a},\quad
 \|\mathsf g_a\|_1\le Ca^2,\quad
 |D^j\mathsf K_a|+|D^j\widehat{\mathsf K}_a|\le C_j(|x|\vee a)^{1-\mathsf d-j},\label{eq:local-kernel-bounds}\\
 \mathsf g_a(x)&\ge c_0|x|^{2-\mathsf d}\quad(0<|x|\le c_1a,\ \mathsf d\ge3),\label{eq:inner-potential}\\
 \|\mathsf K_{\loc,a}\|_{q'}&\le Ca^{1-\mathsf d/q}\quad(q\ge2\mathsf d),\qquad q'=q/(q-1).\label{eq:local-force-lq}
\end{align}
Indeed, $m_a(u)=m_1(u/a)$ is increasing in~$u$ and equals one for $u\ge a$. Writing $\omega_{\mathsf d-1}=|\mathbb S^{\mathsf d-1}|$ and interchanging the two radial integrals, we obtain
\begin{align}
 \|\mathsf g_a\|_1
 &=\omega_{\mathsf d-1}\int_0^a(1-m_a(u))u^{1-\mathsf d}\int_0^u r^{\mathsf d-1}\dd r\dd u\notag\\
 &=\frac{\omega_{\mathsf d-1}}{\mathsf d}\int_0^a(1-m_a(u))u\dd u
 \le\frac{\omega_{\mathsf d-1}}{2\mathsf d}a^2 .
\end{align}
On $B_a$, we use $\K_a(x)=a^{1-\mathsf d}\K_1(x/a)$ and the smoothness of $\K_1$. Outside $B_a$, we differentiate $\K$ itself. The same argument applies to $\widehat\K_a$. We choose $\gamma\in(0,1)$ such that $m_1(\gamma)\le1/2$. For $r=|x|\le\gamma a/2$ and $r>0$,
\begin{equation}
 \mathsf g_a(x)\ge\frac12\int_r^{\gamma a}u^{1-\mathsf d}\dd u
 \ge\begin{cases}
 \frac12\log(\gamma a/r)&\mathsf d=2,\\
 \frac12\int_r^{2r}u^{1-\mathsf d}\dd u=c_{\mathsf d}r^{2-\mathsf d}&\mathsf d\ge3.
 \end{cases}
\end{equation}
In the plane,~\eqref{eq:shell} also gives $\mathsf g_a(x)\le\log_+(a/|x|)$. Finally,
\begin{equation}
 \|\mathsf K_{\loc,a}\|_{q'}^{q'}
 \le\omega_{\mathsf d-1}\int_0^a r^{\mathsf d-1-(\mathsf d-1)q'}\dd r
 =\omega_{\mathsf d-1}\frac{a^{\mathsf d-(\mathsf d-1)q'}}{\mathsf d-(\mathsf d-1)q'} .
\end{equation}
Since $q\ge2\mathsf d$, the denominator is at least $\mathsf d/(2\mathsf d-1)$ and $\mathsf d/q'-(\mathsf d-1)=1-\mathsf d/q$. This proves~\eqref{eq:local-force-lq}.

By oddness, we can subtract the value of the density at the observation point. Suppressing the time variable, we have
\begin{subequations}\label{eq:reference-bias}
\begin{align}
 E_\nu(x)-(\K_a*\rho_\nu)(x)
 &=\int\K_{\loc,a}(z)\big(\rho_\nu(x-z)-\rho_\nu(x)\big)\dd z,\\
 \|E_\nu-\K_a*\rho_\nu\|_\infty
 &\le\|\nabla\rho_\nu\|_\infty\int |z|\,|\K_{\loc,a}(z)|\dd z
 \le C\int_0^a r\dd r\le Ca^2.
\end{align}
\end{subequations}

We leave this local interaction unchanged. To limit the discrepancy between the smoothed empirical and Vlasov fields, we compare them at the \emph{same} position.
We fix a horizon $0<H\le T$, localization scale $0<a\le1$, and clipping
height $0\le B\le1$. Starting from the same initial phases and driven by the
same Brownian motions $(W_i)_{i=1}^N$ as~\eqref{eq:particles}, the clipped
auxiliary process $\widetilde Z_N=(\widetilde{x}_i,\widetilde{v}_i)_{i=1}^N$
solves on $[0,T]$, with estimates sought up to time $H$,
\begin{subequations}\label{eq:aux}
\begin{align}
  \dd\widetilde x_i&=\widetilde{v}_i\dd t,\\
  \dd\widetilde v_i&=
   \left(\frac1N\sum_{j\ne i}{\mathsf K}_{\loc,a}(\widetilde{x}_i-\widetilde{x}_j)
         +E^a(t,\widetilde{x}_i)+c_i(t)\right)\dd t+\sqrt{2\nu}\dd W_i,\\
  E^a&={\mathsf K}_a*\rho_{\nu},\qquad
  D_a={\mathsf K}_a*(\widetilde\mu_N^x-\rho_{\nu}),\qquad
  \widetilde\mu_N^x=\frac1N\sum_{i=1}^N\delta_{\widetilde{x}_i},\\
  c_i(t)&=\proj_{\overline B_B}\bigl(D_a(t,\widetilde{x}_i^{t})\bigr).
\end{align}
\end{subequations}
Here, $\proj_{\overline B_B}$ denotes Euclidean projection onto the closed ball of radius~$B$ centered at zero. To see when the two systems agree, put
\begin{equation}
 \sigma_B=\inf\{t\in[0,T]:\|D_a(t)\|_\infty\ge B\},\qquad \inf\varnothing=\infty .
\end{equation}
For $t<\sigma_B$, $c_i(t)=D_a(t,\widetilde x_i^t)$. Since $\K_a(0)=0$,
\begin{align}
 E^a(t,\widetilde x_i^t)+c_i(t)
 &= (\K_a*\widetilde\mu_N^x(t))(\widetilde x_i^t)
 =\frac1N\sum_{j\ne i}\K_a(\widetilde x_i^t-\widetilde x_j^t),\\
 \frac1N\sum_{j\ne i}\K_{\loc,a}(\widetilde x_i^t-\widetilde x_j^t)+E^a(t,\widetilde x_i^t)+c_i(t)
 &=F_i(\widetilde X^t).
\end{align}
Pathwise uniqueness and continuity give equality of the two trajectories up to $\sigma_B\wedge T$. The time $\sigma_B$ can be zero. In particular,
\begin{equation}\label{eq:agreement-event}
 \sup_{0\le t\le H}\|D_a(t)\|_\infty<B
 \quad\Longrightarrow\quad
 \widetilde Z_N^t=Z_N^t\quad(0\le t\le H).
\end{equation}
The condition on the left is sufficient. The field can reach height $B$ away from all particles, and projection still fixes a vector of length~$B$.

Jiang and Wu~\cite[(3.17)--(3.18) and Proposition~5.11]{JW} truncate the empirical far field while retaining the singular local force. In~\eqref{eq:aux}, we clip only the difference~$D_a$ and keep the prescribed field~$E^a$ intact. This allows us to take~$B$ small compared with~$\sqrt\nu$ when~$\nu$ tends to zero, as required by the estimate of the velocity derivative in~\eqref{eq:flux-young}.

In the proof of Theorem~\ref{thm:tracking-main}, we will condition the initial product law on a bound for the potential at each particle. Specifically, we take
\begin{equation}
 \widetilde\Pp=P_N(\,\cdot\mid A_R),\qquad
 P_N(A_R)\ge\tfrac12,\qquad
 \max_i\frac1N\sum_{j\ne i}\mathsf g_a(x_i^\circ-x_j^\circ)\le R\quad\text{on }A_R ,
\end{equation}
where $R$ is fixed and $A_R$ depends only on the initial phases. We use the event of Lemma~\ref{lem:planar-integrated-hierarchy} in the plane and~\eqref{eq:three-dimensional-row-event} in dimension three. As explained at~\eqref{eq:three-dimensional-row-event}, we use the row condition of Jiang and Wu~\cite[Section~2.1]{JWshort} without their additional restriction on each pair. Under this conditioning, denoted by \textup{(I2)} below, the Brownian motions retain their independent laws and are independent of the initial phases. For any nonnegative random variable $Y$ on the space of inputs,
\begin{equation}
 \E_{\widetilde\Pp}Y=\frac{\E_{P_N}[\1_{A_R}Y]}{P_N(A_R)}\le2\E_{P_N}Y .
\end{equation}

\Needspace{10\baselineskip}
\begin{lemma}[Local energy and noncollision]\label{lem:local-dynamics}
Suppose the initial positions are distinct and the additional accelerations $b_i$ satisfy the hypotheses of Lemma~\ref{lem:energy}\textup{(i)}. For
\begin{equation}
 \dd x_i=v_i\dd t,\qquad
 \dd v_i=\left(\frac1N\sum_{j\ne i}\K_{\loc,a}(x_i-x_j)+b_i\right)\dd t+\sqrt{2\nu}\dd W_i
\end{equation}
there is a unique global strong solution without collisions. Estimates~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail} hold with $\mathsf H_{a,N}$ given by~\eqref{eq:full-energy} for $V=\mathsf g_a$. This applies to~\eqref{eq:aux} and, in the plane, gives global existence, uniqueness, and noncollision also for~\eqref{eq:particles}.
\end{lemma}
\begin{proof}
We stop at the exit times $\tau_n$ of Lemma~\ref{lem:energy}. Since $\dot x_i=v_i$,
\begin{align}
 \frac{\dd}{\dd t}\frac1{N^2}\sum_{i<j}\mathsf g_a(x_i-x_j)
 &=-\frac1{N^2}\sum_{i<j}(v_i-v_j)\cdot\K_{\loc,a}(x_i-x_j)\notag\\
 &=-\frac1{N^2}\sum_i v_i\cdot\sum_{j\ne i}\K_{\loc,a}(x_i-x_j).
\end{align}
Consequently, up to $\tau_n$,
\begin{equation}
 \dd\mathsf H_{a,N}
 =\left(\mathsf d\nu+\frac1N\sum_i v_i\cdot b_i\right)\dd t
 +\frac{\sqrt{2\nu}}N\sum_i v_i\cdot\dd W_i,\qquad
 \frac1N\sum_i|v_i|^2\le 2\mathsf H_{a,N}.
\end{equation}
The proof of~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail} applies uniformly in $n,a$. Whenever $\sup_{s\le T\wedge\tau_n}\mathsf H_{a,N}(s)\le M$, we have
\begin{equation}
 \max_i\sup_{s\le T\wedge\tau_n}(|x_i^s|+|v_i^s|)
 \le\max_i|x_i^\circ|+(1+T)\sqrt{2NM}.
\end{equation}
An exit through a pair distance $1/n$ would require
\begin{equation}
 M\ge N^{-2}\mathsf g_a(1/n)\xrightarrow[n\to\infty]{}\infty
\end{equation}
by the lower bounds following~\eqref{eq:local-force-lq}. For fixed initial data, $N,a,M$, both exits are thus excluded for large $n$ on this event. Let $n\to\infty$ and then $M\to\infty$ in the stopped estimate. This proves the assertion on every finite interval.

In~\eqref{eq:aux}, $b_i=E^a(t,\widetilde x_i)+c_i$ is bounded and locally Lipschitz in phase. For the full planar system, we take $a=1$ and $b_i=N^{-1}\sum_{j\ne i}\K_1(x_i-x_j)$, which is bounded by $\|\K_1\|_\infty$.
\end{proof}

The estimates below apply also to two variants of~\eqref{eq:aux}. In both variants, the potential used in the energy must generate the local force used in the dynamics.

We first can smooth the interaction inside a smaller radius $0<b<a$. We set
\begin{align}
 G_{b,a}&=\mathsf g*\psi_b-\mathsf g*\psi_a,\qquad F_{b,a}=-\nabla G_{b,a}=\K_b-\K_a,\\
 G_{b,a}(x)&=\mathsf g_a(x)-\mathsf g_b(x)
 =\int_{|x|}^\infty(m_b(u)-m_a(u))u^{1-\mathsf d}\dd u\qquad (x\ne0).
\end{align}
The convolution defines $G_{b,a}$ also at zero. Since $m_b(u)\ge m_a(u)$,
\begin{equation}\label{eq:smooth-core-comparison}
 0\le G_{b,a}\le\mathsf g_a,\qquad
 |F_{b,a}|\le|\K_{\loc,a}|,\qquad F_{b,a}+\K_a=\K_b .
\end{equation}
In particular, with $F_{b,a}$ in place of $\K_{\loc,a}$ in~\eqref{eq:aux}, the system to which we compare the auxiliary trajectories has interaction $\K_b$. The proof of~\eqref{eq:agreement-event} applies verbatim with this interaction.

Second, we can use four convolutions in the dynamics. In this case, we replace $\psi_a$ by $\phi_a^{*4}$ in the definitions of $m_a,\K_a,\mathsf g_a,E^a,D_a$ and make the same replacement at scale~$b$. The support radius in~\eqref{eq:shell} is now $2a$. In particular,
\begin{equation}
 \mathsf g_a(x)\le\log_+(2a/|x|)\quad(\mathsf d=2),\qquad
 |\K_{\loc,a}(x)|\le |x|^{1-\mathsf d}\1_{|x|<2a}\quad(\mathsf d\ge2).
\end{equation}
The arguments through~\eqref{eq:reference-bias} apply with this change of radius. We always keep $\widehat\K_a=\K*\phi_a$.

\begin{remark}[Dynamics with a smooth core]\label{rem:other-local-interactions}
For the smooth core used in higher dimensions, we assume that the additional accelerations in Lemma~\ref{lem:local-dynamics} are locally Lipschitz in phase, uniformly in time, also at coincidences. The same calculation gives~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail} with $V=G_{b,a}$. Bounds on positions and velocities alone then give global existence and uniqueness. For an absolutely continuous joint initial law independent of the Brownian motions, Lemma~\ref{rem:regularized-noncollision} also gives noncollision. With merely bounded measurable additional drift, we retain the stopped estimates up to the lifetime of any solution.
\end{remark}

For either order of convolution, we write
\begin{equation}
 (\tilde{\mathsf g},\tilde{\mathsf K}_{\loc})
 =\begin{cases}
  (\mathsf g_a,\K_{\loc,a})&\text{for the singular interaction},\\
  (G_{b,a},F_{b,a})&\text{for the smooth core}.
 \end{cases}
\end{equation}
We denote by $\widetilde\Pp$ the joint law of the initial phases and the Brownian motions. The Brownian motions are independent of one another and of the initial phases. We consider the following two laws for the initial phases.
\begin{enumerate}
\renewcommand{\theenumi}{I\arabic{enumi}}
\renewcommand{\labelenumi}{\textup{(\theenumi)}}
\item\label{it:gibbs-law} We take $\tilde{\mathsf g}=\mathsf g_a$. For some measurable $h_N>0$ with $\int h_N\rho^\circ=1$, the Gibbs law
\begin{equation}
 Q_N(\dd Z_N)=\frac1{\mathcal Z_N}
 \exp\left(-\frac1N\sum_{i<j}\mathsf g_a(x_i-x_j)\right)
 \prod_{i=1}^N h_N(x_i)f^\circ(z_i)\dd Z_N
\end{equation}
has first marginal density $(Q_N)_1=f^\circ$. This identity implies the two-sided bound~\eqref{eq:given-gibbs-law} on $h_N$. In this section, we take $0<a\le a_0$, with $a_0\le1$ small enough for Lemmas~\ref{lem:cavity-gibbs-marginals} and~\ref{lem:gibbs-bernstein} for both orders of convolution.
\item\label{it:conditional-law} For $0<a\le1$, take the conditional law $P_N(\,\cdot\mid A_R)$ with
\begin{equation}
 \tilde{\mathsf g}=
 \begin{cases}
  \mathsf g_a &\mathsf d=2,3,\\
  G_{b,a},\quad 0<b<a &\mathsf d\ge4 .
 \end{cases}
\end{equation}
Here, $R$ is fixed and $A_R$ depends only on the initial phases, with
\begin{equation}
 P_N(A_R)\ge\tfrac12,\qquad
 \max_i\frac1N\sum_{j\ne i}\tilde{\mathsf g}(x_i^\circ-x_j^\circ)\le R
 \quad\text{on }A_R .
\end{equation}
\end{enumerate}
The existence of the law in \textup{(I1)} is a hypothesis. For the passage from modulated Gibbs data to independent data by relative entropy, see Feng and Wang~\cite[Theorems~1.2--1.3]{FW2026}. For Theorem~\ref{thm:tracking-main}, we use only \textup{(I2)} with the singular interaction and the twofold convolution.

With the chosen local potential, we write
\begin{equation}\label{eq:planar-local-positive-energy}
 \mathsf H^{\rm loc}_{a,N}=1+\mathsf H_{a,N}
 =1+\frac1{2N}\sum_i|\widetilde v_i|^2+\frac1{N^2}\sum_{i<j}\tilde{\mathsf g}(\widetilde x_i-\widetilde x_j).
\end{equation}

\Needspace{11\baselineskip}
\begin{lemma}[Energy under the two initial laws]\label{lem:aux-energy-input}
Under \textup{(I1)} or \textup{(I2)}, for $N\ge1$ and $0\le B,\nu\le1$,
\begin{equation}\label{eq:planar-local-energy-new-data}
 \widetilde\Pp\left(\sup_{t\le T}\mathsf H^{\rm loc}_{a,N}(t)>C_T\right)
 \le Ce^{-cN}+Ce^{-cN/\nu},
\end{equation}
where $e^{-cN/\nu}=0$ for $\nu=0$. Under \textup{(I2)}, we can omit $Ce^{-cN}$ for bounded initial velocities. Under the same law, if both positions and velocities are initially bounded, then
\begin{equation}\label{eq:planar-aux-energy-new}
 \widetilde\Pp\big(\sup_{t\le T}[\mathsf H^{\rm loc}_{a,N}(t)+N^{-1}\sum_i|\widetilde x_i^t|^2]>C_T\big)
 \le Ce^{-cN/\nu}.
\end{equation}
The constants depend only on $\mathsf d,T,\phi$, the bounds in~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference}, the row bound $R$ under~\eqref{it:conditional-law}, and the support bounds when imposed.
\end{lemma}
\begin{proof}
We first show that for some $\alpha>0$, uniformly in the radii and $N$,
\begin{equation}
 \E_{\widetilde\Pp}\exp(\alpha N\mathsf H_{a,N}(0))\le e^{CN}.
\end{equation}
Under \textup{(I2)}, summing the row estimates counts every pair twice. Hence,
\begin{align}
 \frac1{N^2}\sum_{i<j}\tilde{\mathsf g}(x_i^\circ-x_j^\circ)&\le\frac R2,\\
 \E_{\widetilde\Pp} e^{\alpha N\mathsf H_{a,N}(0)}
 &\le 2e^{\alpha NR/2}\left(\int e^{\alpha|v|^2/2}f^\circ(z)\dd z\right)^N\le e^{CN}
\end{align}
by~\eqref{eq:initial-data-polynomial-gaussian-envelope}. Under~\eqref{it:gibbs-law}, we have $h_N\le e^{Ca^2}$ by~\eqref{eq:given-gibbs-law}. Thus, we can apply~\eqref{eq:insertion} with $\beta=h_N f^\circ$. Multiplying the $N$ lower bounds for $\mathcal Z_n/\mathcal Z_{n-1}$ gives $\mathcal Z_N\ge e^{-CNa^2}$. With $\mathcal U_N$ as in~\eqref{eq:gibbs-energy}, for $\alpha\le1$, we obtain
\begin{align}
 \E_{Q_N} e^{\alpha N\mathsf H_{a,N}(0)}
 &=\mathcal Z_N^{-1}\int e^{-(1-\alpha)\mathcal U_N}
 \prod_i e^{\alpha|v_i|^2/2}h_N(x_i)f^\circ(z_i)\dd Z_N\notag\\
 &\le e^{CNa^2}\left(\int e^{\alpha|v|^2/2}f^\circ(z)\dd z\right)^N\le e^{CN}.
\end{align}
We choose $M$ with $\alpha M>C$. Since $|E^a+c_i|\le\|E_\nu\|_\infty+1$, Lemma~\ref{lem:local-dynamics} and Remark~\ref{rem:other-local-interactions} give
\begin{equation}
 \sup_{t\le T}\sqrt{\mathsf H^{\rm loc}_{a,N}(t)}
 \le\sqrt{1+\mathsf H_{a,N}(0)}+C_T+\sup_{t\le T}M_t,
\end{equation}
with $M_t$ as in~\eqref{eq:sqrt-energy}. Thus,
\begin{align}
 &\widetilde\Pp\left(\sup_{t\le T}\sqrt{\mathsf H^{\rm loc}_{a,N}(t)}>
                \sqrt{1+M}+C_T+1\right)\notag\\
 &\qquad\le\widetilde\Pp(\mathsf H_{a,N}(0)>M)
            +\widetilde\Pp\left(\sup_{t\le T}M_t>1\right)\notag\\
 &\qquad\le e^{-(\alpha M-C)N}+Ce^{-cN/\nu}
\end{align}
by the exponential Markov inequality and~\eqref{eq:energy-martingale-tail}. This proves~\eqref{eq:planar-local-energy-new-data}.
Under \textup{(I2)}, if $\max_i|v_i^\circ|\le V$, then
\begin{equation}
 \mathsf H_{a,N}(0)\le V^2/2+R/2,
\end{equation}
so the first probability vanishes for $M\ge V^2/2+R/2$. Finally,
\begin{align}
 \frac1N\sum_i|\widetilde x_i^t|^2
 &\le\frac2N\sum_i|x_i^\circ|^2+\frac{2t}N\int_0^t\sum_i|\widetilde v_i^s|^2\dd s
 \le\frac2N\sum_i|x_i^\circ|^2+4T^2\sup_{s\le T}\mathsf H_{a,N}(s).
\end{align}
For bounded initial positions, we obtain~\eqref{eq:planar-aux-energy-new}.
\end{proof}

\subsection{The backward equation and the force discrepancy}\label{ssec:backward}
To bound the field in~\eqref{eq:agreement-event}, we fix a time $t$ and a point $\xi$. We compute the field there by evolving its kernel backwards from time~$t$.
For the twofold convolution, we can write
\begin{equation}
 D_a=\phi_a*\widehat D_a,\qquad
 \widehat D_a=\widehat{\mathsf K}_a*(\widetilde\mu_N^x-\rho_\nu).
\end{equation}
For the fourfold convolution, the outer kernel is $\phi_a^{*3}$. Its support lies in $B_{3a/2}$, whereas $\phi_a$ is supported in $B_{a/2}$.
Let $P_{s,t}^a$ ($0\le s\le t\le T$) be the one-particle kinetic propagator
with prescribed acceleration $E^a$ and velocity diffusivity $\nu$.
For $\xi\in\R^{\mathsf d}$ and $1\le j\le {\mathsf d}$, we define the backward test function associated with the kernel and the
signed local-force observable (writing $\tilde {\mathsf K}_{\loc}$ for ${\mathsf K}_{\loc,a}$ or
$F_{b,a}$) by
\begin{align}
 u(s,z)&=P_{s,t}^a\bigl[\widehat {\mathsf K}_a^j(\xi-\cdot)\bigr](z),\label{eq:backward-test}\\
 P_u(s,Z_N)&=\frac1{N^2}\sum_{1\le i<i'\le N}\tilde {\mathsf K}_{\loc}(x_i-x_{i'})
   \cdot\bigl(\nabla_v u(s,z_i)-\nabla_v u(s,z_{i'})\bigr).\label{eq:signed-observable}
\end{align}

We also need to vary the terminal test function while keeping the radius $a$ in the dynamics fixed. For $a\le\varepsilon\le1$ and $\chi\in\{\phi,\psi\}$, let
\begin{equation}
 J_\varepsilon=\K*\chi_\varepsilon,\qquad
 u(s,z)=P^a_{s,t}[J_\varepsilon^j(\xi-\cdot)](z),\qquad
 (\partial_s+v\cdot\nabla_x+E^a\cdot\nabla_v+\nu\Delta_v)u=0 .
\end{equation}
In this test function, $\psi=\phi*\phi$ for either choice of the dynamics. We use the same letter $u$ for the vector of test functions, applying~\eqref{eq:signed-observable} componentwise. We write $u_i=u(s,\widetilde z_i^s)$, $D_vu_i=D_vu(s,\widetilde z_i^s)$, and $\widetilde\mu_N$ for the empirical phase measure.

We will take a supremum over all terminal times and centers. We therefore define the remainder on each continuous auxiliary trajectory, simultaneously for every $(t,\xi)$, by subtracting the response to the clipped force,
\begin{equation}\label{eq:larger-terminal-identity}
 \mathcal R_{\varepsilon,\chi}(t,\xi)
 :=[J_\varepsilon*(\widetilde\mu_N^x(t)-\rho_\nu^t)](\xi)
   -\int_0^t\frac1N\sum_i D_vu_i\,c_i(s)\dd s .
\end{equation}
In particular, writing $\mathcal C$ for the integral at $(\varepsilon,\chi)=(a,\phi)$, we have on every such path
\begin{equation}\label{eq:field-identity}
 \widehat D_a=\mathcal R_{a,\phi}+\mathcal C,\qquad
 \mathcal R_a:=\mathcal R_{a,\phi}.
\end{equation}

\Needspace{9\baselineskip}
\begin{lemma}[Representation of the remainder]\label{lem:remainder-representation}
For $a\le\varepsilon\le1$ and $\chi\in\{\phi,\psi\}$, the function $\mathcal R_{\varepsilon,\chi}$ is continuous on $[0,T]\times\R^{\mathsf d}$ on each continuous auxiliary trajectory. For each fixed $t\in[0,T]$ and $\xi\in\R^{\mathsf d}$, almost surely,
\begin{align}
 \mathcal R_{\varepsilon,\chi}(t,\xi)
 &=\la\widetilde\mu_N(0)-f^\circ,u(0)\ra
 +\frac{\sqrt{2\nu}}N\sum_i\int_0^t D_vu_i\dd W_i\notag\\
 &\quad+\int_0^tP_u(s,\widetilde Z_N^s)\dd s
 -\int_0^t\!\int D_vu\,(E_\nu-E^a) f_\nu^s\dd z\dd s .\label{eq:field-remainder}
\end{align}
\end{lemma}
\begin{proof}
Let $X_{s,t}$ be the terminal position of the prescribed characteristic starting at $z$ at time $s$ and write $\E'$ for expectation with respect to the Brownian motion driving this characteristic. By the variational equation and the Lipschitz bound on $E^a$,
\begin{align}
 D_vu(s,z)&=-\E'\big[DJ_\varepsilon(\xi-X_{s,t})D_vX_{s,t}\big],\\
 |D_vu(s,z)|&\le C_T(t-s)\|DJ_\varepsilon\|_\infty .
\end{align}
The position and its first variation are continuous in the terminal time. For fixed radii, the bound in the last line is uniform in $\xi,z$. Thus, extending the integrand by zero for $s>t$, we deduce from the dominated convergence theorem the continuity of the integral in~\eqref{eq:larger-terminal-identity}. The first term is continuous by path continuity, weak continuity of the reference law and the boundedness of $J_\varepsilon$ and its first derivative.

We fix $t,\xi$ and take one component of $u$. We set $A_{i\ell}=\tilde\K_{\loc}(\widetilde x_i^s-\widetilde x_\ell^s)$. By It\^o's formula and the backward equation,
\begin{align}
 \dd\la\widetilde\mu_N(s),u(s)\ra
 &=\left(\frac1{N^2}\sum_i\sum_{\ell\ne i}A_{i\ell}\cdot\nabla_vu_i
  +\frac1N\sum_i c_i(s)\cdot\nabla_vu_i\right)\dd s\notag\\
 &\quad+\frac{\sqrt{2\nu}}N\sum_i\nabla_vu_i\cdot\dd W_i .
\end{align}
By antisymmetry,
\begin{align}
 \frac1{N^2}\sum_i\sum_{\ell\ne i}A_{i\ell}\cdot\nabla_vu_i
 &=\frac1{N^2}\sum_{i<\ell}\big(A_{i\ell}\cdot\nabla_vu_i+A_{\ell i}\cdot\nabla_vu_\ell\big)\notag\\
 &=\frac1{N^2}\sum_{i<\ell}A_{i\ell}\cdot(\nabla_vu_i-\nabla_vu_\ell)
 =P_u(s,\widetilde Z_N^s).
\end{align}
On the other hand, by~\eqref{eq:vpfp},
\begin{align}
 \frac{\dd}{\dd s}\int u f_\nu^s\dd z
 &=\int(\partial_s+v\cdot\nabla_x+E_\nu\cdot\nabla_v+\nu\Delta_v)u\, f_\nu^s\dd z\notag\\
 &=\int(E_\nu-E^a)\cdot\nabla_vu\, f_\nu^s\dd z .
\end{align}
For fixed radii, the terminal test function and its phase derivatives are bounded, as are the phase derivatives of the prescribed flow through order two. We first stop the singular dynamics as in Lemma~\ref{lem:local-dynamics} and introduce compactly supported cutoffs in the weak equation. Noncollision allows us to remove the stopping times, and the velocity moment bounds in Assumption~\ref{ass:reference} allow us to remove the cutoffs.

At the terminal time, for component $j$,
\begin{align}
 \la\widetilde\mu_N(t)-f_\nu^t,u^j(t)\ra
 &=\int J_\varepsilon^j(\xi-x)(\widetilde\mu_N(t)-f_\nu^t)(\dd x\,\dd v)\notag\\
 &=[J_\varepsilon^j*(\widetilde\mu_N^x(t)-\rho_\nu^t)](\xi).
\end{align}
We subtract the reference identity from the empirical one and integrate from $0$ to $t$. Subtracting the integral involving $c_i$ as in~\eqref{eq:larger-terminal-identity}, we obtain~\eqref{eq:field-remainder}.
\end{proof}

We will use the stochastic representation only at finitely many terminal times and centers.
The third term is the only one in~\eqref{eq:field-remainder} involving the singular force. We estimate it together with the marginals in Proposition~\ref{prop:hierarchy}. The term~$\mathcal C$ depends on the very discrepancy we wish to bound, through the clipped forces~$c_i$. To estimate it in Proposition~\ref{prop:label-response}, we use that a change of velocity at time~$s$ affects the position at time~$t$ by a factor of order~$t-s$.

We first prove the estimates for the backward test function that use only a bound on the spatial Lipschitz constant of the field. Let $P_{s,t}$ be the kinetic propagator with prescribed field $E$, continuous in time and continuously differentiable in space with $\sup_{r\le T}\|D_xE(r)\|_\infty<\infty$. For $a\le\varepsilon\le1$, write $J_\varepsilon=\mathsf K*\chi_\varepsilon$, $\chi\in\{\phi,\psi\}$, and $u(s,z)=P_{s,t}[J_\varepsilon(\xi-\cdot)](z)$. Localization gives
\begin{equation}\label{eq:smoothing-kernel-bounds}
 |D^jJ_\varepsilon(y)|\le C_j(\varepsilon+|y|)^{1-\mathsf d-j}\qquad(j\ge0).
\end{equation}
Taking $E=E^a$, $\varepsilon=a$, and $\chi=\phi$, we obtain the test function~\eqref{eq:backward-test}. In the following, $X^0$ is the terminal position of the deterministic prescribed characteristic from $(s,z)$, $\tau=t-s$, and $\sigma=\sqrt\nu\tau^{3/2}$.

\Needspace{9\baselineskip}
\begin{lemma}[Pointwise kinetic kernel smoothing]\label{lem:kinetic-kernel-smoothing}
For $\mathsf d\ge2$, $0<\nu\le1$, and $0<\tau\le T$,
\begin{equation}\label{eq:kinetic-kernel-smoothing}
 |\nabla_v u(s,z)|\le C_T\tau(\varepsilon+\sigma+|\xi-X^0|)^{-\mathsf d}.
\end{equation}
The constant depends on the dimension, the mollifiers, $T$ and $\|D_xE\|_\infty$, uniformly in the two radii, $\nu,\xi,z,s,t$.
\end{lemma}

\begin{lemma}[Spatial norms and terminal time derivative]\label{lem:kinetic-kernel-L2-smoothing}
Under the hypotheses of Lemma~\ref{lem:kinetic-kernel-smoothing}, if $E$ is also bounded, then for $p=2,\infty$,
\begin{align}
 \sup_z\|D_vu(s,z)\|_{L^2_\xi}&\le C_T\tau(\varepsilon+\sigma)^{-\mathsf d/2},\label{eq:kinetic-kernel-L2-smoothing}\\
 \|\partial_tD_vu(s,x,v)\|_{L^p_\xi}
 &\le C_T\varepsilon^{-\mathsf d-1+\mathsf d/p}(1+|v|).\label{eq:kinetic-kernel-terminal-derivative}
\end{align}
Moreover, $\|D_\xi D_vu\|_\infty\le C_T\tau\varepsilon^{-\mathsf d-1}$. These bounds and~\eqref{eq:kinetic-kernel-smoothing} hold also at $\nu=0$ with $\sigma=0$.
\end{lemma}
\begin{proof}[Proof of Lemmas~\ref{lem:kinetic-kernel-smoothing} and~\ref{lem:kinetic-kernel-L2-smoothing}]
There are two smoothing lengths, $\varepsilon$ from convolution and
$\sigma=\sqrt\nu\,\tau^{3/2}$ from the noise in the position. Near the
deterministic terminal position we differentiate whichever of the two kernels
is smoother. Far from it, cancellation of the derivative of the transition
density gives the spatial decay.

\emph{Rescaling the transition density.}
Assume $\nu>0$. We write $(X_r^0,V_r^0)$ for the deterministic trajectory from $(x,v)$ at time $s$. We start the diffusion $(X_r,V_r)$ instead at $(x,v+h)$, keeping $(X_r^0,V_r^0)$ fixed as we vary $h$. In the coordinate order of~\cite{CdRMPZ}, set
\begin{equation}
 (w_r,y_r)=\nu^{-1/2}(V_r-V_r^0,X_r-X_r^0),\qquad (w_s,y_s)=(h/\sqrt\nu,0).
\end{equation}
Then
\begin{equation}
 \dd w_r=F_1(r,y_r)\dd r+\sqrt2\dd W_r,\qquad
 \dd y_r=w_r\dd r,\qquad
 F_1(r,y)=\frac{E(r,X_r^0+\sqrt\nu\,y)-E(r,X_r^0)}{\sqrt\nu}.
\end{equation}
The noise is constant and the velocity derivative of the second drift is the identity. Also $F_1(r,0)=0$ and, uniformly in $\nu$,
\begin{equation}
 |F_1(r,y)-F_1(r,y')|\le\|D_xE\|_\infty |y-y'|
 \le\|D_xE\|_\infty |y-y'|^{\gamma/3}
 \quad (|y-y'|\le1,\ 0<\gamma<1).
\end{equation}
This verifies the local H\"older bound in~\cite[(1.12), (1.19)]{CdRMPZ} uniformly in $\nu$. We choose an even smooth compactly supported probability density for the mollification in~\cite[(1.15)]{CdRMPZ}. We write $(w_r^*,y_r^*)$ for the resulting center started at zero at time $s$, and $p$ for the transition density in the scaled variables. By~\cite[Theorems~1.1(i),(ii) and~1.4(i)]{CdRMPZ}, for $j=0,1,2$,
\begin{align}
 &\left|D_{w_s}^j p\big(s,(w_s,0)\,;\,t,(w,y)\big)\big|_{w_s=0}\right|\notag\\
 &\qquad\le C_T\tau^{-2\mathsf d-j/2}
 \exp\left(-c_T\left[\frac{|w-w_t^*|^2}{\tau}+
                        \frac{|y-y_t^*|^2}{\tau^3}\right]\right).
\end{align}
Here, the derivatives act on the starting velocity. Evenness leaves the linear drift $w$ in the second coordinate unchanged. Unit mollification changes $F_1$ by at most a constant. Hence,
\begin{equation}
 |w_r^*|\le C\int_s^r(1+|y_\ell^*|)\dd\ell,\qquad
 |y_r^*|\le\int_s^r|w_\ell^*|\dd\ell .
\end{equation}
By Gronwall's inequality, $|w_t^*|\le C_T\tau$ and $|y_t^*|\le C_T\tau^2$. Consequently,
\begin{equation}
 \frac{|w|^2}{\tau}+\frac{|y|^2}{\tau^3}
 \le 2\left(\frac{|w-w_t^*|^2}{\tau}+\frac{|y-y_t^*|^2}{\tau^3}\right)+C_T\tau .
\end{equation}

Let $k_h$ be the original terminal position density from $(x,v+h)$ and $k=k_0$. Keeping the deterministic trajectory from $(x,v)$ fixed, we have
\begin{equation}
 k_h(Y)=\nu^{-\mathsf d/2}\int
 p\big(s,(h/\sqrt\nu,0)\,;\,t,(w,(Y-X^0)/\sqrt\nu)\big)\dd w .
\end{equation}
For fixed $\nu,\tau>0$, the mollified centers stay bounded for $h$ near zero by Lipschitz dependence on the initial condition. The Gaussian estimates thus give an integrable majorant in $w$ for both differentiations. At $h=0$, the chain rule gives
\begin{align}
 |D_v^jk(Y)|
 &=\nu^{-(\mathsf d+j)/2}
 \left|\int D_{w_s}^jp\Big(s,(0,0)\,;\,t,\Big(w,\frac{Y-X^0}{\sqrt\nu}\Big)\Big)\dd w\right|\notag\\
 &\le C_T\nu^{-(\mathsf d+j)/2}\tau^{-2\mathsf d-j/2}
 e^{-c_T|Y-X^0|^2/\sigma^2}\int e^{-c_T|w|^2/\tau}\dd w\notag\\
 &\le C_T(\nu\tau)^{-j/2}\sigma^{-\mathsf d}e^{-c_T|Y-X^0|^2/\sigma^2}.
\end{align}
In the last line, we used $\int e^{-c_T|w|^2/\tau}\dd w=C_T'\tau^{\mathsf d/2}$ and $\sigma=\sqrt\nu\,\tau^{3/2}$.

\emph{The two smoothing lengths.}
For $1\le p<\mathsf d/(\mathsf d-1)$ and $\sigma\ge\varepsilon$, we split the integral at $|Y-\xi|=\sigma$. The bound with $j=0$ gives
\begin{align}
 \E_z|J_\varepsilon(\xi-X^t)|^p
 &\le C_T\sigma^{-\mathsf d}\int_0^\sigma r^{\mathsf d-1-p(\mathsf d-1)}\dd r+C\sigma^{p(1-\mathsf d)}
 \le C_{p,T}\sigma^{p(1-\mathsf d)}.
\end{align}
For $\sigma\le\varepsilon$, we use the supremum of the kernel. Together these prove
\begin{equation}\label{eq:kinetic-kernel-moment}
 (\E_z|J_\varepsilon(\xi-X^t)|^p)^{1/p}\le C_{p,T}(\varepsilon+\sigma)^{1-\mathsf d}.
\end{equation}
When $\sigma\ge\varepsilon$, the estimate with $j=1$ gives
\begin{align}
 |D_vu|&\le\int |J_\varepsilon(\xi-Y)|\,|D_vk(Y)|\dd Y\notag\\
 &\le C_T(\nu\tau)^{-1/2}\left(\sigma^{-\mathsf d}\int_0^\sigma r^{1-\mathsf d}r^{\mathsf d-1}\dd r
          +\sigma^{1-\mathsf d}\right)
 \le C_T\tau\sigma^{-\mathsf d},
\end{align}
since $\sigma/\sqrt{\nu\tau}=\tau$. When $\sigma\le\varepsilon$, differentiate the flow. Indeed,
\begin{equation}
 D_vX_r=(r-s){\rm Id}+\int_s^r(r-\ell)D_xE(\ell,X_\ell)D_vX_\ell\dd\ell ,
\end{equation}
so $|D_vX_r|\le C_T(r-s)$ and $|D_vV_r|\le C_T$. Consequently,
\begin{equation}
 D_vu=-\E_z[DJ_\varepsilon(\xi-X^t)D_vX^t],\qquad
 |D_vu|\le C_T\tau\varepsilon^{-\mathsf d}.
\end{equation}
This proves~\eqref{eq:kinetic-kernel-smoothing} for $R=|\xi-X^0|\le2(\varepsilon+\sigma)$.

For $R>2(\varepsilon+\sigma)$, we use $\int D_vk=0$ to write
\begin{equation}
 D_vu=\int\big[J_\varepsilon(\xi-Y)-J_\varepsilon(\xi-X^0)\big]D_vk(Y)\dd Y .
\end{equation}
On $|Y-X^0|\le R/2$, the difference is bounded by $CR^{-\mathsf d}|Y-X^0|$. The contribution is therefore bounded by
\begin{equation}
 C_T R^{-\mathsf d}(\nu\tau)^{-1/2}
 \int |Y-X^0|\sigma^{-\mathsf d}e^{-c_T|Y-X^0|^2/\sigma^2}\dd Y
 \le C_T\tau R^{-\mathsf d}.
\end{equation}
On the complement, we keep half the Gaussian exponent for integration. The calculation giving~\eqref{eq:kinetic-kernel-moment} with $p=1$ and $|J_\varepsilon(\xi-X^0)|\le CR^{1-\mathsf d}$ bound the contribution by
\begin{equation}
 C_T(\nu\tau)^{-1/2}\sigma^{1-\mathsf d}e^{-c_T R^2/\sigma^2}
 =C_T\tau R^{-\mathsf d}(R/\sigma)^{\mathsf d}e^{-c_T R^2/\sigma^2}
 \le C_T\tau R^{-\mathsf d}.
\end{equation}
At $\nu=0$, the flow derivative and~\eqref{eq:smoothing-kernel-bounds} give~\eqref{eq:kinetic-kernel-smoothing} directly.

\emph{Spatial norms and terminal time.}
Squaring~\eqref{eq:kinetic-kernel-smoothing} and integrating, we obtain
\begin{equation}
 \int |D_vu|^2\dd\xi
 \le C_T\tau^2\int_0^\infty\frac{r^{\mathsf d-1}\dd r}{(\varepsilon+\sigma+r)^{2\mathsf d}}
 \le C_T\tau^2(\varepsilon+\sigma)^{-\mathsf d}.
\end{equation}
Let $X=X^t$, $V=V^t$. Since $\dd X^t=V^t\dd t$, for a unit vector $h$,
\begin{align}
 \partial_t u&=-\E_z[DJ_\varepsilon(\xi-X)V],\\
 \partial_tD_vu[h]&=\E_z[D^2J_\varepsilon(\xi-X)[D_vX[h],V]
             -DJ_\varepsilon(\xi-X)D_vV[h]] .
\end{align}
The bounds on the first variations and $\E_z\sup_{s\le r\le T}|V_r|\le |v|+C_T$ justify the differentiations for bounded $E$. Translation invariance and~\eqref{eq:smoothing-kernel-bounds} give, for $p=2,\infty$,
\begin{align}
 \|\partial_tD_vu\|_{L^p_\xi}
 &\le C_T\big(\|DJ_\varepsilon\|_p+\tau(1+|v|)\|D^2J_\varepsilon\|_p\big)\notag\\
 &\le C_T\big(\varepsilon^{-\mathsf d+\mathsf d/p}
  +\tau(1+|v|)\varepsilon^{-\mathsf d-1+\mathsf d/p}\big).
\end{align}
This proves~\eqref{eq:kinetic-kernel-terminal-derivative}. Differentiating $D_vu$ in $\xi$, we obtain the remaining bound $C_T\tau\|D^2J_\varepsilon\|_\infty$.
\end{proof}

\begin{lemma}[Second velocity derivative and time integrals]\label{lem:backward-time-integrals}
For $E=E^a$ under Assumption~\ref{ass:reference} and $0<\nu\le1$,
\begin{equation}\label{eq:terminal-hessian}
 \|D_v^2u\|_\infty\le C_T\tau^2(\varepsilon+\sigma)^{-\mathsf d-1},
 \qquad \nu\int_0^t\|D_v^2u\|_\infty\,ds\le C_T\varepsilon^{1-\mathsf d}.
\end{equation}
We set $\mathcal K_a(\tau)=C_T\tau(a+\sqrt\nu\,\tau^{3/2})^{-\mathsf d}$, with $C_T$ as in~\eqref{eq:kinetic-kernel-smoothing}. Then
\begin{align}
 \int_0^H \mathcal K_a(\tau)\dd\tau&\le C_T\min(H^2 a^{-\mathsf d},a^{4/3-\mathsf d}\nu^{-2/3}),\label{eq:smoothing-integral-0}\\
 \nu\int_0^H \mathcal K_a(\tau)^2\dd\tau&\le C_T a^{2-2\mathsf d},\label{eq:smoothing-integral-2}\\
 \nu\int_0^H\tau \mathcal K_a(\tau)\dd\tau&\le C_T\begin{cases}a^{2-\mathsf d}&\mathsf d\ge3,\\
 \log(2+\sqrt\nu H^{3/2}/a)&\mathsf d=2.\end{cases}\label{eq:smoothing-integral-1}
\end{align}
\end{lemma}
\begin{proof}
For $\sigma\ge\varepsilon$, we use the bound on $D_v^2 k$ in the proof of Lemma~\ref{lem:kinetic-kernel-smoothing}. Integrating as for the first derivative, we obtain
\begin{equation}
 |D_v^2u|\le C_T(\nu\tau)^{-1}\sigma^{1-\mathsf d}=C_T\tau^2\sigma^{-\mathsf d-1}.
\end{equation}
For $\sigma\le\varepsilon$, we use $\|D_x^2E^a\|_\infty\le\|D_x^2 E_\nu\|_\infty$. Let $J_r,J'_r$ be the first variations in two unit velocity directions and $Z_r$ the second variation in those directions. Then
\begin{align}
 Z_r&=\int_s^r(r-\ell)\big(D_xE^a(\ell,X_\ell)Z_\ell+
 D_x^2E^a(\ell,X_\ell)[J_\ell,J'_\ell]\big)\dd\ell,\\
 |Z_r|&\le C_T\int_s^r |Z_\ell|\dd\ell+
 C_T\int_s^r(r-\ell)(\ell-s)^2\dd\ell
 \le C_T\int_s^r |Z_\ell|\dd\ell+C_T(r-s)^4.
\end{align}
By Gronwall's inequality, we have $|Z_t|\le C_T\tau^4$. By the chain rule,
\begin{equation}
 |D_v^2u|\le C_T\big(\tau^2\|D^2J_\varepsilon\|_\infty+\tau^4\|DJ_\varepsilon\|_\infty\big)
 \le C_T\tau^2\varepsilon^{-\mathsf d-1}.
\end{equation}
For $b>0$, we set $y=\sqrt\nu\,\tau^{3/2}/b$. Then
\begin{equation}
 \nu\int_0^H\frac{\tau^2\dd\tau}{(b+\sqrt\nu\,\tau^{3/2})^\beta}
 =\frac23 b^{2-\beta}\int_0^{\sqrt\nu H^{3/2}/b}\frac{y\dd y}{(1+y)^\beta}.
\end{equation}
The last integral is bounded for $\beta>2$ and at most $\log(1+\sqrt\nu H^{3/2}/b)$ for $\beta=2$. Taking $(b,\beta)=(\varepsilon,\mathsf d+1),(a,2\mathsf d),(a,\mathsf d)$, we obtain the second bound in~\eqref{eq:terminal-hessian}, then~\eqref{eq:smoothing-integral-2} and~\eqref{eq:smoothing-integral-1}. Finally,
\begin{equation}
 \int_0^H\frac{\tau\dd\tau}{(a+\sqrt\nu\,\tau^{3/2})^{\mathsf d}}
 \le\min\left\{\frac{H^2}{2a^{\mathsf d}},
 \frac{2a^{4/3-\mathsf d}}{3\nu^{2/3}}\int_0^\infty\frac{y^{1/3}\dd y}{(1+y)^{\mathsf d}}\right\},
\end{equation}
which gives~\eqref{eq:smoothing-integral-0}.
\end{proof}

\subsection{Weighted marginals and the signed local force}\label{ssec:marginals}
The interaction energy of a set of labels controls how close these particles can be. We use it as a weight in the equation for their joint density.
For a set $I\subset [N]=\{1,\ldots,N\}$, let $Z_I=(z_i)_{i\in I}$ and let $G_I(s)$ denote the law of the corresponding phases under $\widetilde\Pp$ at time $s$. We use the same letter for its density. We set $L_N=\log(\ee+N)$, $q=\max\{2\mathsf d,\lceil L_N\rceil\}$ and take $m>\mathsf d$ as in Assumption~\ref{ass:reference}. For $|I|=k$, write
\begin{equation}\label{eq:marginal-energy}
 e_I=k+\sum_{i\in I}|v_i|^2+\frac2N\sum_{\substack{i<j\\i,j\in I}}\tilde{\mathsf g}(x_i-x_j),
 \qquad W_I=\prod_{i\in I}\la x_i\ra^{m(q-1)} .
\end{equation}
Here and below, $\|U\|_{q,W_I}^q=\int |U|^q W_I\dd Z_I$.

For the use of energy weights in the hierarchy of marginals, see Bresch, Jabin, and Soler~\cite[Proposition~5 and Lemma~9]{BJS} and Jiang and Wu~\cite[Section~3]{JWshort}. The first estimate below concerns any prescribed set of labels. In general
the conditioning in \textup{(I2)} need not be symmetric. We therefore take
a maximum over sets of a given cardinality. The second estimate is for a
signed force. Its proof uses the equation for the backward test function before
taking absolute values.

\Needspace{11\baselineskip}
\begin{proposition}[Weighted marginals and signed force]\label{prop:hierarchy}
Let $\widetilde\Pp$ be as in \textup{(I1)} or \textup{(I2)} and use either order of convolution in~\eqref{eq:aux} and in the energy. We fix $0<C_0<\infty$. There are $\epsilon_0,c,\lambda_*,C_T>0$ such that for every $N\ge2$, if
\begin{gather}
  N^{-1/\mathsf d}\le a\le
   \begin{cases}a_0&\text{under \textup{(I1)}},\\1&\text{under \textup{(I2)}},\end{cases}\qquad
 0<H\le T,\quad 0<\nu\le1,\quad 0\le B\le1,\\
 qa^2H/\nu\le\epsilon_0,\qquad qB^2H/\nu\le C_0 ,
\end{gather}
then the following hold.
\begin{enumerate}
\item For every $I\subset[N]$ of cardinality $k$, the marginal has a density satisfying
\begin{equation}\label{eq:weighted-marginals}
 \|e^{\lambda_*e_I}G_I(s)\|_{L^q(W_I)}\le C_T^k,\qquad 0\le s\le H.
\end{equation}
\item For $0\le s\le t\le H$, $\xi\in\R^{\mathsf d}$, $a\le\varepsilon\le1$, $\chi\in\{\phi,\psi\}$, $u=P_{s,t}^a[J_\varepsilon^j(\xi-\cdot)]$ in any one component and $|\theta|\le cNa^{\mathsf d-1}$,
\begin{equation}\label{eq:signed-mgf}
 \E_{\widetilde\Pp}\exp\left(\theta\int_0^s P_u(r,\widetilde Z_N^r)\,dr\right)
 \le \exp(C_T|\theta|a\,s(2t-s)\log(2/a)).
\end{equation}
\end{enumerate}
The constants depend only on $C_0,\mathsf d,T,\phi$, the bounds in~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference}, and $R$ under~\eqref{it:conditional-law}. In particular, they are uniform in $N,a,b,B,\nu,H$ and in all the parameters of the test function in the indicated ranges.
\end{proposition}

\begin{proof}
We first explain why the same calculation gives both assertions. We multiply
the law of the auxiliary trajectories by the exponential in~\eqref{eq:signed-mgf}.
At the level of a marginal, this introduces terms involving pairs inside
the observed set, pairs with one endpoint outside, and pairs with both
endpoints outside. The first terms still contain the singular kernel evaluated
at two prescribed positions. We remove them by multiplying the marginal
by a second exponential involving $u$. Each remaining pair has at least
one variable in which we can integrate the singularity.

\emph{Bounds on the test function.}
We first choose the exponent in the energy weight. We write $\kappa$ for the Gaussian exponent in~\eqref{eq:initial-data-polynomial-gaussian-envelope} and put
\begin{align}
 c_T&=\frac1{8\mathsf d T(1+T)^2},&
 \lambda(0)&=\min\{1/2,\kappa/4,c_T/4\},\\
 \lambda(s)&=\frac{\lambda(0)}{1+64s\lambda(0)},&
 \lambda_*&=\lambda(T).
\end{align}
The bound involving $c_T$ will justify integration by parts for smooth data. For $w(z)=\la x\ra^{-m}e^{-\lambda_*|v|^2}$ and $\tau=t-s$, we claim that
\begin{subequations}\label{eq:test-bounds}
\begin{align}
 \|u\|_\infty&\le Ca^{1-\mathsf d},&
 \|\nabla_vu\|_\infty&\le \mathcal K_a(\tau),\\
 \int |\nabla_vu|(w+f_\nu^s)&\le C_T\tau\log(2/a),&
 \int |u(0)|^2f^\circ&\le C_T\kappa_a ,
\end{align}
\end{subequations}
where $\kappa_a=a^{2-\mathsf d}$ in $\mathsf d\ge3$ and $\log(2/a)$ in the plane.
To see this, we fix a driving path of the prescribed flow and denote its initial and terminal phases by $(x,v)$ and $(X,V)$. After subtracting the Brownian velocity translation, the drift has zero phase divergence. Thus, $\dd x\dd v=\dd X\dd V$, and
\begin{equation}
 |v-(V-\sqrt{2\nu}(W_t-W_s))|\le T\|E^a\|_\infty .
\end{equation}
For $h=w$ or $f_\nu^s$, we write $(x(X,V),v(X,V))$ for the inverse flow and integrate first in $V$. The velocity bound gives
\begin{align}
 \varrho_W(X)&:=\int h(x(X,V),v(X,V))\dd V\notag\\
 &\le C_T\int e^{-c'|V-\sqrt{2\nu}(W_t-W_s)|^2}\dd V\le C_T'.
\end{align}
In particular, for every nonnegative measurable $g$,
\begin{align}
 \int g(X)h(x,v)\dd x\dd v
 &=\iint g(X)h(x(X,V),v(X,V))\dd V\dd X\notag\\
 &=\int g(X)\varrho_W(X)\dd X,\qquad \int\varrho_W=\int h .
\end{align}
We apply this identity with $g(X)=|DJ_\varepsilon(\xi-X)|$ and with $g(X)=|J_\varepsilon(\xi-X)|^2$. Using $|D_vX|\le C_T\tau$ in the first case and Jensen's inequality in the second, we obtain, after splitting at $|\xi-X|=1$,
\begin{align}
 \int|\nabla_vu|(w+f_\nu^s)\dd z
 &\le C_T\tau\left(1+\int_0^1 \frac{r^{\mathsf d-1}\dd r}{(a+r)^{\mathsf d}}\right)
 \le C_T\tau\log(2/a),\\
 \int|u(0)|^2 f^\circ\dd z
 &\le C_T\left(1+\int_0^1\frac{r^{\mathsf d-1}\dd r}{(a+r)^{2\mathsf d-2}}\right)\notag\\
 &\le C_T\left(1+a^{2-\mathsf d}+\int_a^1 r^{1-\mathsf d}\dd r\right)
 \le C_T\kappa_a .
\end{align}
The two supremum estimates in~\eqref{eq:test-bounds} follow from~\eqref{eq:smoothing-kernel-bounds} and~\eqref{eq:kinetic-kernel-smoothing}.

\emph{Equation for the weighted marginals.}
We first convolve the projection in~\eqref{eq:aux} in its argument with a nonnegative smooth mollifier of mass one and radius $\delta$. Its values stay in the ball by convexity, and the uniform approximation error is at most $\delta$ by the Lipschitz property. For the singular interaction, replace $\mathsf g_a$ by $\mathsf g*\psi_\eta-\mathsf g*\psi_a$, $0<\eta<a$, in the dynamics, the observable~\eqref{eq:signed-observable} and the energy~\eqref{eq:marginal-energy}. By Newton's theorem the potential lies between zero and $\mathsf g_a$, and the force satisfies the same pointwise upper bounds as the original local force. For an interaction with a smooth core, keep that core. We keep the initial law fixed under these changes. At the end of the proof, we justify the calculation for this law and remove the regularizations.

We fix $t,\xi$ and one component of the test function. For $I\subset\{1,\ldots,N\}$
define the unnormalized marginal $F_I$ by
\begin{equation}
 \int\Phi F_I(s)\dd Z_I
 =\E_{\widetilde\Pp}\bigg[\Phi(\widetilde Z_I^s)
      \exp\bigg(\theta\int_0^s P_u(r,\widetilde Z_N^r)\dd r\bigg)\bigg].
\end{equation}
In particular, $F_\emptyset$ is the exponential moment we seek.
We write $u_i=u(s,z_i)$, $A_{ij}=\widetilde{\mathsf K}_{\loc}(x_i-x_j)$
and put
\begin{equation}
 \zeta=\theta/N,\qquad
 H_I=e^{-\zeta\sum_{i\in I}u_i}F_I,\qquad
 U_I=e^{\lambda(s)e_I}H_I,\qquad
 \lambda'=-64\lambda^2.
\end{equation}
Here, $\lambda$ is the function fixed at the beginning of the proof.
The internal energy $e_I$ is defined as in~\eqref{eq:marginal-energy} with
the potential used in the dynamics. We denote by $L_I$ the transport operator
\begin{equation}
 L_I=\sum_{i\in I}\bigg[v_i\cdot\nabla_{x_i}+
  \bigg(E^a(s,x_i)+\frac1N\sum_{j\in I\setminus\{i\}}A_{ij}\bigg)\cdot\nabla_{v_i}\bigg].
\end{equation}
Before changing the unknown in the equation for $F_I$, observe that differentiation of its path weight multiplies that weight by $\theta P_u$. Thus, for any smooth compactly supported test function $\Phi(Z_I)$, It\^o's formula gives
\begin{align}
 \frac{\dd}{\dd s}\int\Phi F_I\dd Z_I
 &=\int (L_I\Phi+\nu\Delta_{V_I}\Phi)F_I\dd Z_I\notag\\
 &\quad+\sum_{i\in I}\int\nabla_{v_i}\Phi\cdot
 \left(c_i+\frac1N\sum_{j\notin I}A_{ij}\right)F_{[N]}\dd Z_N
 +\theta\int\Phi P_u F_{[N]}\dd Z_N .
\end{align}
Since the transport is divergence free, integration by parts gives, writing $\mathcal D_I=\partial_s+L_I-\nu\Delta_{V_I}$,
\begin{align}
 \mathcal D_I F_I
 &=-\sum_{i\in I}\nabla_{v_i}\cdot
 \left(\int c_i F_{[N]}\dd Z_{I^c}
 +\frac1N\sum_{j\notin I}\int A_{ij}F_{I+j}\dd z_j\right)\notag\\
 &\quad+\frac{\zeta}{N}\sum_{1\le i<j\le N}\int A_{ij}\cdot
 (\nabla_vu_i-\nabla_vu_j)F_{[N]}\dd Z_{I^c},
\end{align}
where $I+j=I\cup\{j\}$. The last sum runs over \emph{all} pairs, even if $I=\varnothing$.

We write $S=\sum_{i\in I}u_i$. Multiplying the two fluxes for label $i$ by $e^{-\zeta S}$, we obtain
\begin{equation}
 J_i=\frac1N\sum_{j\notin I}\int A_{ij}e^{\zeta u_j}H_{I+j}\dd z_j,\qquad
 C_i=e^{-\zeta\sum_{j\in I}u_j}\int c_i F_{\{1,\ldots,N\}}\dd Z_{I^c}.
\end{equation}
The bound $|C_i|\le BH_I$ follows from $|c_i|\le B$ and positivity of the path weight. Since the backward equation for $u_i$ has diffusion term $+\nu\Delta_v u_i$, we have
\begin{align}
 \mathcal D_I S
 &=-2\nu\sum_{i\in I}\Delta_vu_i+
 \frac1N\sum_{\substack{i<j\\ i,j\in I}}A_{ij}\cdot(\nabla_vu_i-\nabla_vu_j),\\
 e^{-\zeta S}\mathcal D_I F_I
 &=\mathcal D_IH_I+\zeta H_I\mathcal D_IS
 -2\nu\zeta\sum_{i\in I}\nabla_vu_i\cdot\nabla_{v_i}H_I
 -\nu\zeta^2H_I\sum_{i\in I}|\nabla_vu_i|^2,\\
 -e^{-\zeta S}\nabla_{v_i}\cdot(e^{\zeta S}(J_i+C_i))
 &=-\nabla_{v_i}\cdot(J_i+C_i)-\zeta(J_i+C_i)\cdot\nabla_vu_i .
\end{align}
Upon solving for $\mathcal D_IH_I$, the two terms linear in $\nu\zeta$ combine to give
\begin{equation}
 2\nu\zeta\sum_{i\in I}\big(H_I\Delta_vu_i+\nabla_vu_i\cdot\nabla_{v_i}H_I\big)
 =2\nu\zeta\sum_{i\in I}\nabla_{v_i}\cdot(H_I\nabla_vu_i).
\end{equation}
We next group the $\binom N2$ pairs according to how many labels belong to $I$,
\begin{equation}
 \binom N2=\binom k2+k(N-k)+\binom{N-k}2 .
\end{equation}
For each $i<j$ in $I$, the internal transport acting on the exponential cancels the contribution from $\theta P_u$, since $\zeta=\theta/N$ and
\begin{equation}
 -\frac{\zeta}{N} A_{ij}\cdot(\nabla_vu_i-\nabla_vu_j)H_I
 +\frac{\theta}{N^2} A_{ij}\cdot(\nabla_vu_i-\nabla_vu_j)H_I=0 .
\end{equation}
For $i\in I$ and $j\notin I$
we have only the derivative at $i$ to cancel. More precisely, the terms
containing this pair have the common factor $e^{\zeta u_j}H_{I+j}$ under
the integral in $z_j$, with coefficient
\begin{equation}
 -\frac{\zeta}{N}A_{ij}\cdot\nabla_vu_i+
  \frac{\zeta}{N}A_{ij}\cdot(\nabla_vu_i-\nabla_vu_j)
 =-\frac{\zeta}{N}A_{ij}\cdot\nabla_vu_j .
\end{equation}
Consequently, the mixed pairs and the pairs outside $I$ contribute, respectively,
\begin{align}
 S_1&=-\frac{\zeta}{N}\sum_{i\in I}\sum_{j\notin I}
 \int A_{ij}\cdot\nabla_vu_j\,e^{\zeta u_j}H_{I+j}\dd z_j,\\
 S_2&=\frac{\zeta}{N}\sum_{\substack{j<j'\\ j,j'\notin I}}
 \iint A_{jj'}\cdot(\nabla_vu_j-\nabla_vu_{j'})
 e^{\zeta(u_j+u_{j'})}H_{I+j+j'}\dd z_j\dd z_{j'} .
\end{align}
Collecting the terms, we obtain
\begin{align}
 (\partial_s+L_I-\nu\Delta_{V_I})H_I
 &=-\sum_{i\in I}\nabla_{v_i}\cdot(J_i+C_i-2\nu\zeta H_I\nabla_vu_i)\notag\\
 &\quad+\sum_{i\in I}\big(\nu\zeta^2H_I|\nabla_vu_i|^2-\zeta C_i\cdot\nabla_vu_i\big)+S_1+S_2 .
 \label{eq:tilted-hierarchy}
\end{align}

\emph{The initial estimate.}
We set
\begin{equation}
 Y_k=\max_{|I|=k}\|U_I\|_{q,W_I}^q\quad(1\le k\le N),\qquad
 Y_0=F_\emptyset^q,\qquad Y_{N+1}=Y_{N+2}=0 .
\end{equation}
At time zero, $F_I(0)=G_I(0)$, and
\begin{equation}
 |\zeta|\|u\|_\infty\le ca^{\mathsf d-1}Ca^{1-\mathsf d}\le Cc.
\end{equation}
Under \textup{(I2)}, we have $G_I(0)\le2\prod_{i\in I}f^\circ(z_i)$ and, almost everywhere for this law,
\begin{equation}
 \frac2N\sum_{\substack{i<j\\ i,j\in I}}\tilde{\mathsf g}(x_i-x_j)
 =\sum_{i\in I}\frac1N\sum_{j\in I\setminus\{i\}}\tilde{\mathsf g}(x_i-x_j)
 \le\sum_{i\in I}R=kR .
\end{equation}
The inequality persists when we decrease the potential. Under~\eqref{it:gibbs-law}, we apply~\eqref{eq:initial-marginal} with $\beta=h_N f^\circ\le e^{Ca^2}f^\circ$ by~\eqref{eq:given-gibbs-law}. Since $\tilde{\mathsf g}\le\mathsf g_a$, for $2\lambda(0)\le1$ we get
\begin{align}
 \exp\left(\frac{2\lambda(0)}N\sum_{\substack{i<j\\i,j\in I}}\tilde{\mathsf g}(x_i-x_j)\right)G_I(0)
 &\le e^{Cka^2}\exp\left(-\frac{1-2\lambda(0)}N\sum_{\substack{i<j\\i,j\in I}}\mathsf g_a(x_i-x_j)\right)
 \prod_{i\in I}f^\circ(z_i)\notag\\
 &\le C^k\prod_{i\in I}f^\circ(z_i).
\end{align}
Thus, for $\lambda(0)\le\kappa/2$ and $c\le1$,
\begin{align}
 |U_I(0)|&\le C^k\prod_{i\in I}\la x_i\ra^{-m}e^{-\kappa|v_i|^2/2},\\
 |U_I(0)|^q W_I&\le C^{kq}\prod_{i\in I}\la x_i\ra^{-m}e^{-q\kappa|v_i|^2/2}.
\end{align}
Since $m>\mathsf d$, the two one-particle integrals are bounded uniformly in $q$. We now fix $D\ge2$, independently of $c\le1$ and the regularizations, such that
\begin{equation}
 Y_0(0)=1,\qquad Y_k(0)^{1/q}\le(D/2)^k\qquad(1\le k\le N).
\end{equation}
We reserve the factor $2$ for approximation of the initial density.

\emph{Integrating the exterior labels.}
Let $J_{\rm ext}\subset I^c$ consist of one or two labels. We have
\begin{equation}
 e_{I\cup {J_{\rm ext}}}-e_I\ge\sum_{j\in {J_{\rm ext}}}(1+|v_j|^2),\qquad
 W_{I\cup {J_{\rm ext}}}=W_IW_{J_{\rm ext}},\qquad W_{J_{\rm ext}}^{-q'/q}=\prod_{j\in {J_{\rm ext}}}\la x_j\ra^{-m}.
\end{equation}
For a scalar or vector function $\Phi$ of the indicated phases, it follows that
\begin{align}
 &\left|e^{\lambda e_I}\int \Phi(Z_I,Z_{J_{\rm ext}})e^{\zeta\sum_{j\in {J_{\rm ext}}}u_j}H_{I\cup {J_{\rm ext}}}\dd Z_{J_{\rm ext}}\right|\notag\\
 &\quad\le C\int |\Phi|\,e^{-\lambda_*\sum_{j\in {J_{\rm ext}}}|v_j|^2}|U_{I\cup {J_{\rm ext}}}|W_{J_{\rm ext}}^{1/q}W_{J_{\rm ext}}^{-1/q}\dd Z_{J_{\rm ext}}\notag\\
 &\quad\le C\left(\int |\Phi|^{q'}\prod_{j\in {J_{\rm ext}}}w(z_j)\dd Z_{J_{\rm ext}}\right)^{1/q'}
       \left(\int |U_{I\cup {J_{\rm ext}}}|^qW_{J_{\rm ext}}\dd Z_{J_{\rm ext}}\right)^{1/q}.
\end{align}
Taking the $L^q(W_I)$ norm bounds the last line by
\begin{equation}
 C\sup_{Z_I}\|\Phi(Z_I,\cdot)\|_{L^{q'}(w^{\otimes |{J_{\rm ext}}|})}\,Y_{k+|{J_{\rm ext}}|}^{1/q}.
\end{equation}
By~\eqref{eq:local-force-lq} and $q\ge\log N$,
\begin{equation}
 \sup_x\left(\int|\tilde\K_{\loc}(x-y)|^{q'}w(y,v)\dd y\dd v\right)^{1/q'}
 \le Ca^{1-\mathsf d/q}\le C a,\qquad
 a^{-\mathsf d/q}\le N^{1/q}\le\ee .
\end{equation}
Here, changing $a$ to $2a$ in the support only changes the constant. With one exterior label, we use $\Phi=A_{ij}$ for $J_i$ and $\Phi=A_{ij}\cdot\nabla_vu_j$ for $S_1$. Thus,
\begin{align}
 \|e^{\lambda e_I}J_i\|_{q,W_I}
 &\le \frac{N-k}N CaY_{k+1}^{1/q},\\
 \|e^{\lambda e_I}S_1\|_{q,W_I}
 &\le\frac{|\zeta|k(N-k)}N Ca\mathcal K_a(\tau)Y_{k+1}^{1/q}.
\end{align}
For $S_2$, we can integrate the derivative as well. We consider first the term differentiated at $j$. Integrating in $z_{j'}$ first, we obtain
\begin{align}
 &\iint |A_{jj'}\cdot\nabla_vu_j|^{q'}w(z_j)w(z_{j'})\dd z_j\dd z_{j'}\notag\\
 &\qquad\le\int|\nabla_vu_j|^{q'} w(z_j)
 \left(\int|A_{jj'}|^{q'}w(z_{j'})\dd z_{j'}\right)\dd z_j
 \le(Ca)^{q'}\|\nabla_vu\|_{q',w}^{q'} .
\end{align}
By~\eqref{eq:test-bounds},
\begin{align}
 \|\nabla_vu\|_{q',w}
 &\le\|\nabla_vu\|_\infty^{1/q}\|\nabla_vu\|_{1,w}^{1/q'}\notag\\
 &\le C_T(\tau a^{-\mathsf d})^{1/q}(\tau\log(2/a))^{1/q'}
 \le C_T\tau\log(2/a).
\end{align}
For the term differentiated at $j'$, we integrate first in $z_j$. There are two terms for each unordered pair of exterior labels and
\begin{equation}
 \frac{2|\zeta|}N\binom{N-k}{2}
 =|\theta|\frac{(N-k)(N-k-1)}{N^2}\le|\theta|.
\end{equation}
We have obtained the following three estimates, with
\begin{equation}
 \beta_1(s)=C_T|\zeta|a\mathcal K_a(t-s),\qquad
 \beta_2(s)=C_T|\theta|a(t-s)\log(2/a),
\end{equation}
\begin{subequations}\label{eq:hierarchy-flux-bounds}
\begin{align}
 \|e^{\lambda e_I}J_i\|_{q,W_I}&\le C_TaY_{k+1}^{1/q},\\
 \|e^{\lambda e_I}S_1\|_{q,W_I}&\le k \beta_1Y_{k+1}^{1/q},\\
 \|e^{\lambda e_I}S_2\|_{q,W_I}&\le \beta_2Y_{k+2}^{1/q}.
\end{align}
\end{subequations}
Only the last estimate will be needed at $k=0$.

\emph{The weighted $L^q$ estimate.}
We fix $I$ with $|I|=k$ and abbreviate $U=U_I$. We use the notation
\begin{align}
 Y_I&=\int U^qW_I,\qquad
 \mathcal N_i=\int U^{q-2}|\nabla_{v_i}U|^2W_I,\qquad
 \mathcal P_i=\int |v_i|^2U^qW_I ,
\end{align}
suppressing $\dd Z_I$ in the integrals. Thus, $Y_k=\max_{|I|=k}Y_I$. We multiply~\eqref{eq:tilted-hierarchy} by $e^{\lambda e_I}U^{q-1}W_I$ throughout, so that the time derivative of the norm contributes $Y_I'/q$. We first consider the weights. The internal forces cancel since
\begin{align}
 L_I\sum_{i\in I}|v_i|^2
 &=2\sum_{i\in I}v_i\cdot E^a(s,x_i)+\frac2N\sum_{\substack{i<j\\ i,j\in I}}(v_i-v_j)\cdot A_{ij},\\
 L_I\left(\frac2N\sum_{\substack{i<j\\i,j\in I}}\tilde{\mathsf g}(x_i-x_j)\right)
 &=-\frac2N\sum_{\substack{i<j\\ i,j\in I}}(v_i-v_j)\cdot A_{ij}.
\end{align}
Integrating by parts in the transport term, we obtain
\begin{align}
 \frac1q Y_I'
 &=\int U^{q-1}e^{\lambda e_I}(\partial_s+L_I)H_I\,W_I\notag\\
 &\quad+\int\left(\lambda'e_I+2\lambda\sum_{i\in I}v_i\cdot E^a(s,x_i)
    +\frac{m(q-1)}q\sum_{i\in I}\frac{x_i\cdot v_i}{\la x_i\ra^2}\right)U^qW_I .
\end{align}
Using $\lambda\ge\lambda_*>0$, we bound the two sums in the last line, for each $i\in I$, by
\begin{align}
 2\lambda v_i\cdot E^a(s,x_i)&\le\lambda^2|v_i|^2+\|E^a\|_\infty^2,\\
 \frac{m(q-1)}q\frac{x_i\cdot v_i}{\la x_i\ra^2}
 &\le\lambda^2|v_i|^2+\frac{m^2}{4\lambda_*^2}.
\end{align}

For $i\in I$, we write $v=v_i$. Using $\nabla_{v_i}e_I=2v$, we have
\begin{equation}
 e^{\lambda e_I}\Delta_{v_i}H_I=\Delta_{v_i}U-4\lambda v\cdot\nabla_{v_i}U+
 (4\lambda^2|v|^2-2\lambda\mathsf d)U .
\end{equation}
Since $\int v\cdot\nabla_{v_i}(U^q)W_I=-\mathsf d\int U^qW_I$, the diffusion contributes
\begin{align}
 \nu\int U^{q-1}e^{\lambda e_I}\Delta_{v_i}H_I\,W_I
 &=-\nu(q-1)\int U^{q-2}|\nabla_{v_i}U|^2W_I\notag\\
 &\quad-2\nu\lambda\mathsf d(1-2/q)\int U^qW_I
 +4\nu\lambda^2\int|v|^2U^qW_I .
\end{align}
We treat the two fluxes $J_i$ and $C_i$ in the same way. For $F=J_i$ or $C_i$, integration by parts gives
\begin{align}
 &-\int U^{q-1}e^{\lambda e_I}\nabla_{v_i}\cdot F\,W_I\notag\\
 &\quad=(q-1)\int U^{q-2}\nabla_{v_i}U\cdot e^{\lambda e_I}F\,W_I
    +2\lambda\int U^{q-1}v_i\cdot e^{\lambda e_I}F\,W_I .
\end{align}
By Young's inequality,
\begin{align}
 (q-1)|\nabla_{v_i}U|\,|e^{\lambda e_I}F|
 &\le\frac{\nu(q-1)}4|\nabla_{v_i}U|^2+\frac{q-1}{\nu}|e^{\lambda e_I}F|^2,\\
 2\lambda U|v_i|\,|e^{\lambda e_I}F|
 &\le\lambda^2|v_i|^2U^2+|e^{\lambda e_I}F|^2 .
\end{align}
Multiplying by $U^{q-2}W_I$, integrating and using $(q-1)/\nu+1\le q/\nu$, we obtain
\begin{align}
 &-\int U^{q-1}e^{\lambda e_I}\nabla_{v_i}\cdot F\,W_I\notag\\
 &\qquad\le\frac{\nu(q-1)}4\mathcal N_i+\lambda^2\mathcal P_i
   +\frac q\nu\int U^{q-2}|e^{\lambda e_I}F|^2W_I .\label{eq:flux-young}
\end{align}

Why distinguish the flux $-2\nu\zeta H_I\nabla_vu_i$ from the preceding two? The last term of~\eqref{eq:flux-young} would give
\begin{align}
 \frac q\nu\int U^{q-2}|2\nu\zeta U\nabla_vu_i|^2W_I
 &\le 4q\nu\zeta^2\mathcal K_a(t-s)^2Y_I,\\
 4q\nu\zeta^2\int_0^t\mathcal K_a(t-s)^2\dd s
 &\le C_Tq\zeta^2a^{2-2\mathsf d}
\end{align}
by~\eqref{eq:smoothing-integral-2}. To bound this last expression uniformly, we would have to restrict $|\theta|$ to order $Na^{\mathsf d-1}/\sqrt q$. We avoid the factor $q$ by taking a second derivative of the backward test function. Indeed,
\begin{align}
 &\int U^{q-1}e^{\lambda e_I}\nabla_{v_i}\cdot(H_I\nabla_vu_i)W_I\notag\\
 &\quad=\frac1q\int\nabla_{v_i}(U^q)\cdot\nabla_vu_i\,W_I
 +\int(\Delta_vu_i-2\lambda v_i\cdot\nabla_vu_i)U^qW_I\notag\\
 &\quad=\int\big[(1-1/q)\Delta_vu_i-2\lambda v_i\cdot\nabla_vu_i\big]U^qW_I .
\end{align}
After multiplication by $2\nu\zeta$, the term containing $v_i$ is estimated using
\begin{equation}
 4\nu|\zeta|\lambda |v_i|\mathcal K_a
 \le4\lambda^2|v_i|^2+\nu\zeta^2\mathcal K_a^2 .
\end{equation}
For the two multiplication terms of~\eqref{eq:tilted-hierarchy}, we use $|C_i|\le BH_I$ to get
\begin{align}
 e^{\lambda e_I}\big(\nu\zeta^2H_I|\nabla_vu_i|^2-\zeta C_i\cdot\nabla_vu_i\big)
 &\le\big(\nu\zeta^2\mathcal K_a^2+|\zeta|B\mathcal K_a\big)U\notag\\
 &\le\big(2\nu\zeta^2\mathcal K_a^2+B^2/(4\nu)\big)U .
\end{align}

We now add these inequalities, using~\eqref{eq:flux-young} once for each of $J_i,C_i$. Dropping the nonpositive term $-2k\nu\lambda\mathsf d(1-2/q)Y_I$ from the diffusion, we obtain
\begin{align}
 \frac1qY_I'
 &\le\lambda'\int e_IU^qW_I
   +\left[-\nu(q-1)+2\frac{\nu(q-1)}4\right]\sum_{i\in I}\mathcal N_i\notag\\
 &\quad+\left[2+4\nu+(1+1)+4\right]\lambda^2\sum_{i\in I}\mathcal P_i\notag\\
 &\quad+C_Tk\left(1+\nu|\zeta|\|D_v^2u\|_\infty
                   +\nu\zeta^2\mathcal K_a^2+B^2/\nu\right)Y_I\notag\\
 &\quad+\frac q\nu\sum_{i\in I}\int U^{q-2}
    \left(|e^{\lambda e_I}J_i|^2+|e^{\lambda e_I}C_i|^2\right)W_I\notag\\
 &\quad+\int U^{q-1}e^{\lambda e_I}|S_1+S_2|W_I .
\end{align}
In the second line, the four contributions are from the weights, diffusion, the two applications of~\eqref{eq:flux-young} and the smooth flux, respectively. Since $\lambda'=-64\lambda^2$ and $e_I\ge\sum_{i\in I}|v_i|^2$, the first two lines together are bounded above by
\begin{equation}
 -\frac{\nu(q-1)}2\sum_{i\in I}\mathcal N_i
 -(64-12)\lambda^2\sum_{i\in I}\mathcal P_i\le0 .
\end{equation}

At fixed regularization, each $Y_I$ is absolutely continuous, as justified below. The same holds for the maximum $Y_k$ of finitely many such functions. At a common point of differentiability, choose $I$ attaining this maximum. Then $Y_k-Y_I$ has a minimum there, so $Y_k'=Y_I'$.

Applying H\"older's inequality and~\eqref{eq:hierarchy-flux-bounds} to the last two integrals gives
\begin{align}
 \int U^{q-2}|e^{\lambda e_I}J_i|^2W_I
 &\le Y_k^{1-2/q}\|e^{\lambda e_I}J_i\|_{q,W_I}^2\notag\\
 &\le C_Ta^2Y_k^{1-2/q}Y_{k+1}^{2/q},\\
 \int U^{q-2}|e^{\lambda e_I}C_i|^2W_I
 &\le B^2\int U^qW_I=B^2Y_k,\\
 \int U^{q-1}e^{\lambda e_I}|S_1+S_2|W_I
 &\le Y_k^{1-1/q}\|e^{\lambda e_I}(S_1+S_2)\|_{q,W_I}\notag\\
 &\le Y_k^{1-1/q}\big(k\beta_1Y_{k+1}^{1/q}+\beta_2Y_{k+2}^{1/q}\big).
\end{align}
The first two bounds enter once for each $i\in I$, with coefficient $q/\nu$. The last enters only once. Hence, for $0\le k\le N$,
\begin{align}
 \frac1qY_k'&\le kA_0Y_k+kA_1Y_k^{1-2/q}Y_{k+1}^{2/q}\notag\\
 &\quad+k\beta_1Y_k^{1-1/q}Y_{k+1}^{1/q}+\beta_2Y_k^{1-1/q}Y_{k+2}^{1/q},\label{eq:mixed-hierarchy}
\end{align}
where
\begin{equation}
 A_0=C_T\left(1+\frac{qB^2}\nu+\nu|\zeta|\|D_v^2u\|_\infty
                  +\nu\zeta^2\mathcal K_a^2\right),\qquad
 A_1=C_T\frac{qa^2}\nu .
\end{equation}
For $I=\varnothing$, the equation for $F_\emptyset$ has only the source $S_2$. We thus obtain precisely the last term of~\eqref{eq:mixed-hierarchy} at $k=0$.

To bound the integrals of the coefficients, we first use~\eqref{eq:terminal-hessian}, \eqref{eq:smoothing-integral-2}, and $|\zeta|\le c a^{\mathsf d-1}$ to obtain
\begin{align}
 \nu|\zeta|\int_0^t\|D_v^2u\|_\infty\dd s
 &\le C_T c a^{\mathsf d-1}\varepsilon^{1-\mathsf d}\le C_Tc,\\
 \nu\zeta^2\int_0^t\mathcal K_a(t-s)^2\dd s
 &\le C_Tc^2 a^{2\mathsf d-2}a^{2-2\mathsf d}=C_Tc^2 .
\end{align}
For $c,\epsilon_0\le1$, the restrictions on $a,B$ in the proposition and~\eqref{eq:smoothing-integral-0} thus give
\begin{align}
 \int_0^t A_0&\le C_T(T+C_0+c+c^2)\le M,&
 \int_0^t A_1&\le C_Tqa^2H/\nu\le C_T\epsilon_0,\\
 \int_0^t \beta_1&\le C_Tca^{\mathsf d}\int_0^t\mathcal K_a(t-s)\dd s
 \le C_TcH^2 .
\end{align}
Here, $M$ is independent of $c,\epsilon_0$. For the coefficient that occurs even at $k=0$, we retain the dependence on $s\in[0,t]$,
\begin{equation}
 \int_0^s \beta_2(r)\dd r
 =C_T|\theta|a\log(2/a)\int_0^s(t-r)\dd r
 =\tfrac12 C_T|\theta|a\log(2/a)\,s(2t-s).
\end{equation}

\emph{Comparison in the number of labels.}
Since $\beta_2$ occurs at every rank, we use a common factor in addition to a bound per label. With $D$ fixed in the initial estimate and $M$ as above, put $K=2D e^M$. We can now choose $c,\epsilon_0>0$ small enough that
\begin{equation}
 \int_0^t(K^2A_1+K\beta_1)\le C_T(K^2\epsilon_0+KcT^2)\le\log2 .
\end{equation}
We define
\begin{align}
 C(s)&=D\exp\left(\int_0^s(A_0+K^2A_1+K\beta_1)\right)\le K,\\
 \overline Y_k(s)&=C(s)^{kq}\exp\left(qK^2\int_0^s \beta_2\right),\qquad
 X_k=Y_k/\overline Y_k .
\end{align}
Then $X_{N+1}=X_{N+2}=0$ and $X_k(0)\le1$. For $j=1,2$,
\begin{equation}
 \frac{\overline Y_{k+j}}{\overline Y_k}=C^{jq},\qquad
 \frac{\overline Y_k'}{q\overline Y_k}
 =k(A_0+K^2 A_1+K\beta_1)+K^2 \beta_2 .
\end{equation}
Dividing~\eqref{eq:mixed-hierarchy} by $\overline Y_k$, we obtain
\begin{align}
 X_k'/q
 &\le kA_1\big(C^2X_k^{1-2/q}X_{k+1}^{2/q}-K^2X_k\big)\notag\\
 &\quad+k\beta_1\big(CX_k^{1-1/q}X_{k+1}^{1/q}-KX_k\big)\notag\\
 &\quad+\beta_2\big(C^2X_k^{1-1/q}X_{k+2}^{1/q}-K^2X_k\big).
\end{align}
Suppose $X_{k+1},X_{k+2}\le1$ on $[0,t]$. Since $C\le K$, almost everywhere on $\{X_k>1\}$ we have
\begin{align}
 X_k'/q&\le kA_1C^2(X_k^{1-2/q}-X_k)\notag\\
       &\quad+(k\beta_1C+\beta_2C^2)(X_k^{1-1/q}-X_k)\le0 .
\end{align}
Thus, $(X_k-1)_+$ is nonincreasing and vanishes initially. Descending from $k=N$ to $0$ proves $Y_k\le\overline Y_k$. For $t=H$ and $\theta=0$, we have $\beta_2=0$, $H_I=G_I$, so
\begin{equation}
 \|e^{\lambda_* e_I}G_I(s)\|_{q,W_I}\le Y_k(s)^{1/q}\le K^k .
\end{equation}
For arbitrary admissible $\theta$, we take $k=0$ to get
\begin{equation}
 F_\emptyset(s)=Y_0(s)^{1/q}
 \le\exp\left(K^2\int_0^s \beta_2\right)
 \le\exp\big(C_T|\theta|a\,s(2t-s)\log(2/a)\big).
\end{equation}
These are the two desired estimates for the regularized calculation.

\emph{Justification for smooth data.}
We fix $N$, the regularizations and the parameters of the test function. For a smooth compactly supported initial density $h$, denote the random phase flow by $\Phi_s$ and put $Z^\circ=\Phi_s^{-1}(Z_N)$. Subtracting the Brownian velocity translation, we obtain an ordinary differential equation whose phase derivatives of positive order are bounded on the time interval. Its divergence is zero since the acceleration is independent of the velocities. Thus, $\det D\Phi_s=1$ and the definition of the weighted law gives
\begin{equation}
 F_{[N]}(s,Z_N)
 =\E_W\left[h(Z^\circ)\exp\left(\theta\int_0^s P_u(r,\Phi_r(Z^\circ))\dd r\right)\right].
\end{equation}
For fixed regularizations, the first two derivatives of $\Phi_s$ and its inverse are bounded uniformly in the driving path, by their variational equations. The same holds for the exponential and its first two phase derivatives, using the smooth terminal kernel and the bounded spatial derivatives of $E^a$ through order three.

The integrand and its first two derivatives vanish unless $Z^\circ\in\supp h$. On this event, each acceleration is bounded at fixed regularization. Integrating first the velocity and then the position, we obtain
\begin{align}
 |v_i|&\le C+\sqrt2\sup_{r\le T}|W_i(r)|,\\
 |x_i|&\le C+\sqrt2 T\sup_{r\le T}|W_i(r)|.
\end{align}
The additive constants can depend on $N$, the support and the regularizations. With $R_i=|x_i|+|v_i|$, independence and reflection in each coordinate yield
\begin{align}
 \Pp_W(Z^\circ\in\supp h)
 &\le\prod_i\Pp_W\left(\sup_{r\le T}|W_i(r)|
                 \ge\frac{(R_i-C)_+}{\sqrt2(1+T)}\right)\notag\\
 &\le\prod_i4\mathsf d\,\exp\left(-\frac{(R_i-C)_+^2}{4\mathsf d T(1+T)^2}\right)\notag\\
 &\le C'\exp\left(-c_T\sum_i(|x_i|^2+|v_i|^2)\right).
\end{align}
In the last line, we used $(R_i-C)_+^2\ge R_i^2/2-C^2$. We thus obtain exactly the exponent $c_T$ used to choose $\lambda(0)$, independently of the additive constant. Differentiating under the expectation, we obtain the same Gaussian bound for $F_{[N]}$ and its first two phase derivatives, with a different prefactor. The forward equation bounds the time derivative by a polynomial times the same Gaussian. After integration in the exterior phases, $\lambda(s)\le\lambda(0)\le c_T/4$ leaves Gaussian decay in the observed velocities. This justifies integration by parts with expanding cutoffs and the absolute continuity used above.

\emph{The initial law.}
At fixed core and projection smoothing, approximate the prescribed initial density $h$ by nonnegative smooth compactly supported probability densities $h_n$ by truncation, convolution at radius $1/n$ and normalization. For $n$ large,
\begin{equation}
 \|h_n-h\|_1\longrightarrow0,\qquad
 h_n(Z_N)\le C_N\prod_i\la x_i\ra^{-m}e^{-\kappa |v_i|^2/2}.
\end{equation}
Indeed, a translation by at most one changes the spatial weights by a bounded factor and $|v-v'|^2\ge |v|^2/2-1$ for $|v'|\le1$. The initial marginals converge in $L^1$ and, along a common subsequence for the finitely many sets $I$, almost everywhere. At fixed core, the pair energy is bounded. Since $\lambda(0)\le\kappa/4$, we obtain by dominated convergence
\begin{equation}
 \|U_I^{(n)}(0)-U_I(0)\|_{q,W_I}\longrightarrow0\qquad(I\subset[N]).
\end{equation}
Since there are finitely many $I$ at fixed $N$, for all sufficiently large $n$ we have simultaneously for $1\le k\le N$,
\begin{align}
 Y_k^{(n)}(0)^{1/q}
 &\le Y_k(0)^{1/q}
    +\max_{|I|=k}\|U_I^{(n)}(0)-U_I(0)\|_{q,W_I}\notag\\
 &\le(D/2)^k+1\le D^k .
\end{align}
At $k=0$, the initial mass is one. Thus, the comparison applies with the same $D,K,c,\epsilon_0$ and requires no row condition on the approximating laws. At later times the tilt is bounded at fixed core, so
\begin{equation}
 \|F_I^{(n)}(s)-F_I(s)\|_{\rm TV}
 \le e^{|\theta|t\|P_u\|_\infty}\|h_n-h\|_1\longrightarrow0 .
\end{equation}

\emph{Projection and force.}
With the core fixed, we couple the processes using the same inputs. Let $\widetilde Z_N^\delta$ denote the process with the smoothed projection and $\widetilde Z_N$ the one with the exact projection. Since the uniform projection error is at most $\delta$, the Lipschitz bound at fixed core and Gronwall's inequality give
\begin{equation}
 \sup_{r\le t}|\widetilde Z_N^\delta(r)-\widetilde Z_N(r)|
 \le C_{N,\mathrm{core},T}\delta,\qquad
 \int_0^sP_u(r,\widetilde Z_N^\delta(r))\dd r
 \longrightarrow\int_0^sP_u(r,\widetilde Z_N(r))\dd r .
\end{equation}
For the singular interaction, we finally let $\eta\downarrow0$. Almost surely, by Lemma~\ref{lem:local-dynamics},
\begin{equation}
 b(\omega):=\min_{i<j}\min_{0\le r\le t}|\widetilde x_i^r-\widetilde x_j^r|>0 .
\end{equation}
For $2\eta<b(\omega)$, Newton's theorem identifies the regularized force with the original one along the entire singular path. By uniqueness, the paths, and hence their signed integrals, agree. Fatou's lemma at rank zero proves~\eqref{eq:signed-mgf}.

We take $\theta=0$. At fixed smooth core, we may test the marginal estimate throughout the approximations against any continuous compactly supported $g$. Indeed, the weight $e^{\lambda_*e_I}$ is continuous and bounded on the support of $g$, including at coincidences. For the passage to the singular interaction, take $g$ supported off the collision diagonals, so the weights converge uniformly on its support. In either case, we obtain
\begin{equation}
 \left|\int g e^{\lambda_*e_I}\dd G_I\right|
 \le C_T^k\left(\int |g|^{q'}\prod_{i\in I}\langle x_i\rangle^{-m}\dd Z_I\right)^{1/q'}.
\end{equation}
By duality, this proves absolute continuity and~\eqref{eq:weighted-marginals} on the whole phase space for a smooth core and off the diagonals for the singular interaction. In the latter case, it follows from Lemma~\ref{lem:local-dynamics} that the diagonals have measure zero, which completes the proof.
\end{proof}

We record a consequence for functions of several prescribed labels. It will be important that the function can depend on a relative position.

\begin{corollary}[Joint observables]\label{cor:auxiliary-joint}
Assume the hypotheses of Proposition~\ref{prop:hierarchy}. Let $I\subset[N]$ have cardinality $k$ and put $w(z)=\la x\ra^{-m}e^{-\lambda_*|v|^2}$. For $0\le s\le H$ and every nonnegative measurable function $\Phi$ of $Z_I$,
\begin{equation}\label{eq:product-observables}
 \E_{\widetilde\Pp}\Phi(\widetilde Z_I^s)
 \le C_T^k\left(\int\Phi(Z_I)^{q'}\prod_{i\in I}w(z_i)\dd Z_I\right)^{1/q'} .
\end{equation}
\end{corollary}
\begin{proof}
We apply H\"older's inequality to the full marginal,
\begin{align}
 \int\Phi G_I(s)\dd Z_I
 &\le \|e^{\lambda_*e_I}G_I(s)\|_{q,W_I}
 \left(\int\Phi^{q'}e^{-q'\lambda_*e_I}W_I^{-1/(q-1)}\dd Z_I\right)^{1/q'} .
\end{align}
We now use~\eqref{eq:weighted-marginals} and
$e^{-q'\lambda_*e_I}W_I^{-1/(q-1)}\le\prod_{i\in I}w(z_i)$.
\end{proof}

\begin{lemma}[Planar conditioning and separation]\label{lem:planar-integrated-hierarchy}
Let $\mathsf d=2$, $H=T$ and
\begin{equation}
 \mathcal A=\left\{\max_i\frac1N\sum_{j\ne i}\log_+\frac1{|x_i^\circ-x_j^\circ|}\le M_0\right\},
 \qquad Q=P_N(\,\cdot\mid\mathcal A).
\end{equation}
For $M_0$ sufficiently large, $P_N(\mathcal A^c)\le Ce^{-cN}$ and $P_N(\mathcal A)\ge1/2$. Assume $q=\max(4,\lceil L_N\rceil)$, $N^{-1/2}\le a\le1$, $0<\nu\le1$, $0\le B\le1$, $qa^2/\nu$ sufficiently small and $qB^2/\nu\le C_0$. Then~\eqref{eq:weighted-marginals} and~\eqref{eq:signed-mgf} hold under $Q$. In particular,
\begin{equation}
 \E_Q\exp\left(\theta\int_0^s P_u(r,\widetilde Z_N^r)\dd r\right)
 \le e^{C_T|\theta|a\log(2/a)}
 \qquad (|\theta|\le cNa,\ 0\le s\le t\le T).
\end{equation}
For $0<b\le1/4$,
\begin{equation}\label{eq:planar-separation-new}
 Q\bigl(\min_{i<j}\inf_{t\le T}|\widetilde x_i^t-\widetilde x_j^t|<b\bigr)
 \le CN^2b^2+CN^{5/2}b^{1-2/q}+Ce^{-cN}.
\end{equation}
\end{lemma}
\begin{proof}
For $0<\alpha<2$, the boundedness of the initial spatial density gives
\begin{align}
 M_\alpha&:=\sup_x\int\exp\left(\alpha\log_+\frac1{|x-y|}\right)\rho^\circ(y)\dd y\notag\\
 &\le1+2\pi\|\rho^\circ\|_\infty\int_0^1r^{1-\alpha}\dd r<\infty .
\end{align}
Under $P_N$, given $x_i^\circ$, the other positions are independent. The exponential Markov inequality applied to each row and a union bound give
\begin{equation}
 P_N(\mathcal A^c)\le\sum_{i=1}^N e^{-\alpha NM_0}M_\alpha^{N-1}
 \le Ce^{-cN}
\end{equation}
for large fixed $M_0$. We increase $M_0$ if necessary to make this at most $1/2$. Since $\log_+(2a/r)\le\log2+\log_+(1/r)$, the law satisfies \textup{(I2)} with $R=M_0+\log2$. Proposition~\ref{prop:hierarchy} applies with $TC_0$ in the second smallness condition and $s(2t-s)\le T^2$.

For distinct $i,j$, we write $r_{ij}(s)=|\widetilde x_i^s-\widetilde x_j^s|$. By~\eqref{eq:product-observables}, integrating the velocities first,
\begin{align}
 Q(r_{ij}(s)<2b)&\le C_T\left(\int\la x\ra^{-m}\int_{|x-y|<2b}\la y\ra^{-m}\dd y\dd x\right)^{1/q'}
 \le C_T b^{2-2/q},\\
 Q(r_{ij}(0)<2b)&\le2P_N(|x_i^\circ-x_j^\circ|<2b)
 \le 8\pi\|\rho^\circ\|_\infty b^2 .
\end{align}
Let $\mathcal E$ denote the event $\sup_{s\le T}\mathsf H^{\rm loc}_{a,N}(s)\le C_T$. On $\mathcal E$, the relative speed is at most $C_T\sqrt N$. Suppose $r_{ij}(0)\ge2b$ and $\inf_{s\le T}r_{ij}(s)<b$. Let $\tau$ be the first visit to $b$ and $\sigma$ the last visit to $2b$ before $\tau$. Then
\begin{equation}
 b\le\int_\sigma^\tau|\widetilde v_i^s-\widetilde v_j^s|\dd s\le C_T\sqrt N(\tau-\sigma),
 \qquad
 \int_0^T\1_{\{r_{ij}(s)<2b\}}\dd s\ge\tau-\sigma .
\end{equation}
Consequently,
\begin{align}
 Q\left(\inf_{s\le T}r_{ij}(s)<b,\ \mathcal E\right)
 &\le Q(r_{ij}(0)<2b)+\frac{C_T\sqrt N}{b}\int_0^T Q(r_{ij}(s)<2b)\dd s\notag\\
 &\le C_T b^2+C_T\sqrt N b^{1-2/q}.
\end{align}
We sum over the $\binom N2$ pairs and add $Q(\mathcal E^c)\le Ce^{-cN}$ from~\eqref{eq:planar-local-energy-new-data} once to obtain~\eqref{eq:planar-separation-new}.
\end{proof}

\subsection{Concentration of the remainder}\label{ssec:concentration}
We now bound the four terms of~\eqref{eq:field-remainder} uniformly in the terminal time and point. The same argument will bound the number of particles in balls of radius~$a$, which we need both for the response to the clipped force and for the comparison of trajectories.
We take $q=\max(2\mathsf d,\lceil L_N\rceil)$, $\widetilde\Pp$ as in \textup{(I1)} or \textup{(I2)} and either order of convolution. We fix $C_0>0$ and let $\epsilon_0$ be given by Proposition~\ref{prop:hierarchy}. Suppose
\begin{subequations}\label{eq:general-concentration-scales}
\begin{gather}
 0<H\le T,\qquad N^{-1/\mathsf d}\le a\le
 \begin{cases}a_0&\text{under \textup{(I1)}},\\1&\text{under \textup{(I2)}},\end{cases}\\
  0<B,\nu\le1,\qquad qa^2H/\nu\le\epsilon_0,\qquad qB^2H/\nu\le C_0 .
\end{gather}
\end{subequations}
At time~$s$, we start a characteristic in the prescribed field $E^a$ from each of the current phases of the auxiliary system. We denote the average of the laws of the resulting positions at time~$t$ by~$\Lambda_{s,t}$. Thus, for a bounded test function $g$ of position,
\begin{equation}
 \langle\Lambda_{s,t},g\rangle
 =\frac1N\sum_i P_{s,t}^a g(\widetilde z_i^s),\qquad
 \Lambda_{t,t}=\widetilde\mu_N^x(t).
\end{equation}
We need the test function $(a,\phi)$ to recover $\widehat D_a$ in~\eqref{eq:field-identity}, even when the terminal test function has a larger radius. The local force in~\eqref{eq:signed-mgf} always has radius parameter $a$.

\Needspace{12\baselineskip}
\begin{proposition}[Occupation and concentration of the remainder]\label{prop:general-field-concentration}\label{cor:larger-terminal-radius}
Assume~\eqref{eq:general-concentration-scales}. For $\varepsilon\in[a,1]$, put
\begin{equation}
 \mathcal T=\{a,\varepsilon\}\times\{\phi,\psi\},\qquad
 \kappa_a=\begin{cases}a^{2-\mathsf d}&\mathsf d\ge3,\\ \log(2/a)&\mathsf d=2,\end{cases}
 \qquad p_*=\begin{cases}2&\mathsf d\ge3,\\3&\mathsf d=2.\end{cases}
\end{equation}
There are $C_*\ge1$, $C_T,C_1,c>0$, and $N_0\ge2$, depending only on the data in Proposition~\ref{prop:hierarchy}, with the following property. For each admissible choice of the dynamics and input law with $N\ge N_0$, each $\varepsilon\in[a,1]$ and each $r$ with
\begin{equation}\label{eq:general-concentration-height}
 r\ge C_*a[1+H^2\log(2/a)],\qquad
 I=\min\{Na^{\mathsf d},Nr^2/\kappa_a,Nra^{\mathsf d-1}\},
\end{equation}
there is an event $\mathcal G$ satisfying
\begin{equation}\label{eq:general-concentration-three-rates}
 \widetilde\Pp(\mathcal G^c)\le C_TN^{C_1}e^{-cI}.
\end{equation}
On $\mathcal G$, we have $\sup_{s\le H}\mathsf H^{\rm loc}_{a,N}(s)\le C_T$ and
\begin{align}
 \sup_{0\le s\le t\le H}\big(\|\phi_a*\widetilde\mu_N^x(s)\|_\infty
      +\|\phi_a*\Lambda_{s,t}\|_\infty\big)&\le C_T,\label{eq:general-concentration-occupation}\\
 \max_{(\varepsilon',\chi')\in\mathcal T}\sup_{t\le H}
 \|\mathcal R_{\varepsilon',\chi'}(t)\|_{L^p(\R^{\mathsf d})}&\le C_T rN^{2\mathsf d/p}\qquad(p_*\le p\le\infty).
 \label{eq:larger-terminal-remainder}
\end{align}
Moreover, on this same event,
\begin{equation}
 \sup_{s\le t\le H}\|\psi_\varepsilon*\Lambda_{s,t}\|_\infty\le C_T,\qquad
 \sup_{s\le H}\sup_y\widetilde\mu_N^x(s)(B_a(y))\le C_Ta^{\mathsf d}.
\end{equation}
The event may depend on $N,a,b,B,\nu,H,r,\varepsilon$, the input law and the convolution order. It is common to all the indicated times, centers, test functions, and exponents $p$.
\end{proposition}

Corollary~\ref{cor:field-agreement} below will give the bound on $D_a$ and a sufficient condition for agreement on this very event.

\begin{proof}
We first control the number of particles seen by a test function at scale $a$. We thus obtain
the first exponent in~\eqref{eq:general-concentration-height} and will also bound
the quadratic variation of the martingale. The other two exponents come from
the variance and range of the initial test function. The estimate for the signed local
force requires only the last of the three exponents.

It suffices to consider the two test functions $(a,\phi)$ and $(\varepsilon,\phi)$. Indeed, to indicate the kernel write $J_{\varepsilon,\chi}=\K*\chi_\varepsilon$. Since $\psi=\phi*\phi$,
\begin{align}
 J_{\varepsilon,\psi}(\xi-x)
 &=\int\phi_\varepsilon(y)J_{\varepsilon,\phi}(\xi-y-x)\dd y,\\
 D_vu_{t,\xi}^{\varepsilon,\psi}(s,z)
 &=\int\phi_\varepsilon(y)D_vu_{t,\xi-y}^{\varepsilon,\phi}(s,z)\dd y .
\end{align}
In the second line, we used linearity of the prescribed propagator and boundedness of the first variation and the kernel derivative at fixed radius. Thus,~\eqref{eq:larger-terminal-identity} and Young's inequality give on every path
\begin{align}
 \mathcal R_{\varepsilon,\psi}(t)&=\phi_\varepsilon*\mathcal R_{\varepsilon,\phi}(t),\\
 \|\mathcal R_{\varepsilon,\psi}(t)\|_p
 &\le\|\phi_\varepsilon\|_1\|\mathcal R_{\varepsilon,\phi}(t)\|_p
 =\|\mathcal R_{\varepsilon,\phi}(t)\|_p\qquad(1\le p\le\infty).
\end{align}
This applies also at radius $a$.

\emph{Occupation at fixed times and center.}
For fixed $s\le t$ and $\xi$, we write
\begin{equation}
 G=P_{s,t}^a[\phi_a(\xi-\cdot)],\qquad G_i=G(\widetilde z_i^s),\qquad M=\|\phi\|_\infty a^{-\mathsf d}.
\end{equation}
We have $0\le G\le M$. With $\varrho_{W'}$, the density obtained from $w$ in the proof of~\eqref{eq:test-bounds}, we have
\begin{equation}
 \int G(z)w(z)\dd z
 =\E'\int\phi_a(\xi-X)\varrho_{W'}(X)\dd X
 \le C_T\|\phi_a\|_1=C_T .
\end{equation}
Therefore,
\begin{align}
 \|e^{G/M}-1\|_{q',w}
 &\le\frac{\ee-1}M\|G\|_{q',w}
 \le\frac{\ee-1}M M^{1/q}\|G\|_{1,w}^{1/q'}
 \le\frac{C_T}M ,
\end{align}
where we used $a^{-\mathsf d/q}\le\ee$. Expanding the product and applying~\eqref{eq:product-observables} to each set of distinct labels, we obtain
\begin{align}
 \E_{\widetilde\Pp}\exp\left(\frac1M\sum_iG_i\right)
 &=\sum_{J\subset[N]}\E_{\widetilde\Pp}\prod_{i\in J}(e^{G_i/M}-1)\notag\\
 &\le\sum_{k=0}^N\binom Nk(C_T/M)^k\le e^{C_TN/M}.
\end{align}
Since $\phi_a*\Lambda_{s,t}(\xi)=N^{-1}\sum_iG_i$, choosing $C_{\rm occ}>C_T$ gives
\begin{equation}
 \widetilde\Pp(\phi_a*\Lambda_{s,t}(\xi)>C_{\rm occ})
 \le e^{-(C_{\rm occ}-C_T)N/M}\le e^{-cNa^{\mathsf d}} .
\end{equation}

\emph{The initial term, signed force and bias.}
We fix $t,\xi$ and a component of the test function for $(\varepsilon,\phi)$, allowing also $\varepsilon=a$. With $g=u(0)$ and $m_g=\int g f^\circ$ the mean under the product law, we obtain from~\eqref{eq:test-bounds}
\begin{equation}
 \int(g-m_g)^2 f^\circ\le C_T\kappa_a,\qquad
 \|g-m_g\|_\infty\le 2\|g\|_\infty\le C_T a^{1-\mathsf d}.
\end{equation}
Under \textup{(I2)}, we apply Bernstein's inequality before conditioning. For $Z=\la\widetilde\mu_N(0)-f^\circ,g\ra$,
\begin{align}
 \widetilde\Pp(|Z|>r)
 &\le 2P_N\left(\left|\frac1N\sum_i(g(z_i^\circ)-m_g)\right|>r\right)\notag\\
 &\le4\exp\left(-\frac{cNr^2}{\kappa_a+a^{1-\mathsf d}r}\right)
 \le4\exp\big(-c'\min\{Nr^2/\kappa_a,Nra^{\mathsf d-1}\}\big).
\end{align}
Under \textup{(I1)}, this last estimate follows from Lemma~\ref{lem:gibbs-bernstein} with the same centering since $(Q_N)_1=f^\circ$.

For the signed force, we apply~\eqref{eq:signed-mgf} with $\theta=\pm cNa^{\mathsf d-1}$. Taking $C_*$ large enough in~\eqref{eq:general-concentration-height}, we obtain
\begin{align}
 \widetilde\Pp\left(\left|\int_0^tP_u(s,\widetilde Z_N^s)\dd s\right|>r\right)
 &\le2\exp\big(-cNa^{\mathsf d-1}(r-C_TaH^2\log(2/a))\big)\notag\\
 &\le 2\exp(-c'Nra^{\mathsf d-1}).
\end{align}
Finally, by~\eqref{eq:reference-bias} and~\eqref{eq:test-bounds}, the bias is bounded in absolute value by
\begin{equation}
 \int_0^t\|E_\nu-E^a\|_\infty\int|\nabla_vu| f_\nu^s\dd z\dd s
 \le C_T a^2\log(2/a)\int_0^t(t-s)\dd s\le C_Ta .
\end{equation}

For the martingale, we need a bound on the occupation at all intermediate times. We first pass from a finite mesh to the whole time interval. This step uses only the trajectories and the estimates already proved.

\emph{Control of the increments.}
For the occupation estimate, we average a Lipschitz test function over the starting phases. We can therefore work with the mean displacement of the particles, even if a close pair gives one of them a large acceleration. We set
\begin{equation}
 H_{\rm loc}(s)=\frac1{N^2}\sum_{i\ne j}|\tilde\K_{\loc}(\widetilde x_i^s-\widetilde x_j^s)|,\qquad
 p_0=1+\frac1{2\mathsf d}.
\end{equation}
Since $q\ge2\mathsf d$,
\begin{equation}
 (\mathsf d-1)p_0q'\le(\mathsf d-1)\frac{2\mathsf d+1}{2\mathsf d-1}
 =\mathsf d-\frac1{2\mathsf d-1}<\mathsf d .
\end{equation}
For $i\ne j$, we apply~\eqref{eq:product-observables} to $|\tilde\K_{\loc}(\widetilde x_i^s-\widetilde x_j^s)|^{p_0}$. Integrating in both velocities, bounding one spatial weight by one and using~\eqref{eq:local-kernel-bounds} and~\eqref{eq:smooth-core-comparison}, we obtain
\begin{align}
 &\E_{\widetilde\Pp}|\tilde\K_{\loc}(\widetilde x_i^s-\widetilde x_j^s)|^{p_0}\notag\\
 &\quad\le C_T\left(\int\la x\ra^{-m}\int_{|x-y|<2a}
         |x-y|^{-p_0q'(\mathsf d-1)}\dd y\dd x\right)^{1/q'}\notag\\
 &\quad\le C_T\left(\int_0^{2a}r^{\mathsf d-1-p_0q'(\mathsf d-1)}\dd r\right)^{1/q'}\le C_T .
\end{align}
We complete the sum by assigning zero to the $N$ diagonal entries. Jensen's inequality with weights $1/N^2$ then gives
\begin{align}
 \E_{\widetilde\Pp}\int_0^H H_{\rm loc}(s)^{p_0}\dd s
 &\le\frac1{N^2}\sum_{i\ne j}\int_0^H
 \E_{\widetilde\Pp}|\tilde\K_{\loc}(\widetilde x_i^s-\widetilde x_j^s)|^{p_0}\dd s\le C_T.
\end{align}
In particular, this estimate requires no restriction on the occupation numbers.

We choose $\eta>0$ below and put $U=N^2 e^{\eta I}$. By Markov's inequality and the spatial tail in~\eqref{eq:initial-data-polynomial-gaussian-envelope},
\begin{align}
 \widetilde\Pp(\|H_{\rm loc}\|_{L^{p_0}(0,H)}>U)&\le C_TU^{-p_0},\\
 \widetilde\Pp\left(\max_i|x_i^\circ|>U/4\right)
 &\le 2N\int_{|x|>U/4}\rho^\circ(x)\dd x\le CNU^{\mathsf d-m}.
\end{align}
In the second line, we use the union bound. Under \textup{(I1)}, the spatial marginal is $\rho^\circ$. Under \textup{(I2)}, the probability of each event is at most twice its probability under $P_N$, since $P_N(A_R)\ge1/2$. The last inequality follows from~\eqref{eq:initial-data-polynomial-gaussian-envelope}. Outside the two exceptional events above, and on the event $\{\sup_{s\le H}\mathsf H^{\rm loc}_{a,N}(s)\le C_T\}$ from~\eqref{eq:planar-local-energy-new-data}, we have
\begin{equation}
 \sup_{s\le H}\frac1N\sum_i|\widetilde v_i^s|
 \le\sup_{s\le H}\left(\frac1N\sum_i|\widetilde v_i^s|^2\right)^{1/2}\le C_T,\qquad
 \sup_{s\le H}\max_i|\widetilde v_i^s|\le C_T\sqrt N .
\end{equation}
For large $N$, both the auxiliary positions and the deterministic terminal centers computed from the auxiliary phases lie in $B_{U/2}$, since $U/4+C_T(1+\sqrt N)\le U/2$.

We take a time mesh of step $\Delta=U^{-L}$ including $H$, where $L=4(2\mathsf d+1)$. We require, for all $i$ and consecutive mesh points $t_j,t_{j+1}$,
\begin{equation}
 \sup_{t_j\le s\le t_{j+1}}|W_i(s)-W_i(t_j)|\le\Delta^{1/3}.
\end{equation}
Reflection and a union bound give failure probability at most $C N(1+T/\Delta)e^{-c\Delta^{-1/3}}$. If $s_0$ is the preceding mesh point, on the retained event~\eqref{eq:aux} yields
\begin{align}
 \frac1N\sum_i|\widetilde x_i^s-\widetilde x_i^{s_0}|
 &\le\int_{s_0}^s\frac1N\sum_i|\widetilde v_i^\ell|\dd\ell\le C_T\Delta,\\
 \frac1N\sum_i|\widetilde v_i^s-\widetilde v_i^{s_0}|
 &\le C_T\Delta+\int_{s_0}^s H_{\rm loc}(\ell)\dd\ell+C\Delta^{1/3}\notag\\
 &\le C_T\Delta+U\Delta^{1/(2\mathsf d+1)}+C\Delta^{1/3}.
\end{align}
Indeed, on the event $\|H_{\rm loc}\|_{L^{p_0}(0,H)}\le U$ we have simultaneously on all time cells
\begin{equation}
 \int_{s_0}^s H_{\rm loc}(\ell)\dd\ell\le U\Delta^{1-1/p_0}
 =U\Delta^{1/(2\mathsf d+1)}=U^{-3}.
\end{equation}

\emph{Interpolation of the occupation bound.}
We take a spatial mesh of size $\Delta$ on $B_U$. Round $s$ down to $s_0$, $t$ up to $t_0$ and $\xi$ to a nearest mesh point $\xi_0$. In particular, $s_0\le s\le t\le t_0$. Let $g_\xi(y)=\phi_a(\xi-y)$. For fresh prescribed characteristics $Z'_i=(X'_i,V'_i)$ from $\widetilde z_i^{s_0}$ at $s_0$, the semigroup property gives
\begin{equation}
 P^a_{s_0,t}g_\xi(\widetilde z_i^{s_0})=\E'[P^a_{s,t}g_\xi(Z'_i(s))].
\end{equation}
Here, $\Pp'$ and $\E'$ denote probability and expectation in the fresh noise alone. Coupling two prescribed characteristics with the same noise and using the Lipschitz bound on $E^a$ gives
\begin{equation}
 |P^a_{s,t}g_\xi(z)-P^a_{s,t}g_\xi(z')|
 \le C_T\|\nabla\phi_a\|_\infty|z-z'| .
\end{equation}
Since $\E'|V'_i(\ell)|\le|\widetilde v_i^{s_0}|+C_T$, integration in time gives
\begin{align}
 \frac1N\sum_i\E'|Z'_i(s)-\widetilde z_i^{s_0}|
 &\le C_T(\Delta+\sqrt\Delta),&
 \frac1N\sum_i\E'|X'_i(t_0)-X'_i(t)|&\le C_T\Delta.
\end{align}
Consequently,
\begin{align}
 &|\la\Lambda_{s,t},g_\xi\ra-\la\Lambda_{s_0,t_0},g_{\xi_0}\ra|\notag\\
 &\quad\le\frac1N\sum_i\E'\left|P^a_{s,t}g_\xi(\widetilde z_i^s)-P^a_{s,t}g_\xi(Z'_i(s))\right|\notag\\
 &\qquad+\frac1N\sum_i\E'\left|g_\xi(X'_i(t))-g_{\xi_0}(X'_i(t_0))\right|\notag\\
 &\quad\le C_T a^{-\mathsf d-1}\left(\frac1N\sum_i|\widetilde z_i^s-\widetilde z_i^{s_0}|
                   +\sqrt\Delta+\Delta\right)\notag\\
 &\quad\le C_T a^{-\mathsf d-1}\left(U\Delta^{1/(2\mathsf d+1)}+\Delta^{1/3}+\sqrt\Delta+\Delta\right).
\end{align}
The threshold for occupation is fixed independently of $r$. We use $a^{-\mathsf d-1}\le N^{1+1/\mathsf d}\le U$ to obtain the absolute error bound
\begin{align}
 &|\la\Lambda_{s,t},g_\xi\ra-\la\Lambda_{s_0,t_0},g_{\xi_0}\ra|\notag\\
 &\qquad\le C_TU\big(U^{-3}+U^{-L/3}+U^{-L/2}+U^{-L}\big)
 \le C_TU^{-2}<C_{\rm occ}/2
\end{align}
for all sufficiently large $N$. At fixed $N$, the same semigroup comparison, using continuity of the trajectories in place of the mesh estimates, gives continuity in $(s,t,\xi)$.

\emph{Interpolation of the remainder.}
We interpolate directly in the pathwise definition~\eqref{eq:larger-terminal-identity}. We write $u_{t,\xi}$ to indicate the terminal parameters. For the response, we obtain by Lemma~\ref{lem:kinetic-kernel-L2-smoothing}
\begin{align}
 &\frac1N\sum_i\int_0^t
 \left|\left(D_vu_{t_0,\xi_0}-D_vu_{t,\xi}\right)(s,\widetilde z_i^s)c_i(s)\right|\dd s\notag\\
 &\quad\le C_T a^{-\mathsf d-1}\Delta
 \int_0^t\left(1+\frac1N\sum_i|\widetilde v_i^s|\right)\dd s\le C_Ta^{-\mathsf d-1}\Delta ,
\end{align}
since $|c_i|\le1$. The remaining integral from $t$ to $t_0$ is bounded by $C_T a^{-\mathsf d}\Delta$ by~\eqref{eq:kinetic-kernel-smoothing}. For the empirical field, use the mean speed bound and for the reference field use~\eqref{eq:vpfp} tested against a function of position. The sum of the two errors is bounded by
\begin{equation}
 C\|DJ_\varepsilon\|_\infty\left(\Delta+\int_t^{t_0}\left[
 \frac1N\sum_i|\widetilde v_i^s|+\int|v|f_\nu^s(z)\dd z\right]\dd s\right)
 \le C_T a^{-\mathsf d}\Delta .
\end{equation}
In this case, we compare the error with $r$. Since $r\ge C_*a$ and $a^{-\mathsf d-2}\le N^{1+2/\mathsf d}\le U$, we obtain
\begin{equation}
 \frac{|\mathcal R_{\varepsilon,\phi}(t,\xi)
       -\mathcal R_{\varepsilon,\phi}(t_0,\xi_0)|}{r}
 \le C_T a^{-\mathsf d-2}\Delta\le C_T U^{1-L}.
\end{equation}

\emph{Centers outside the box.}
Suppose $|\xi|>U$. We write $X_i^0$ for the position at time $t$ of the deterministic prescribed characteristic from $\widetilde z_i^s$ at time $s$, and $X_i'(t)$ for its counterpart driven by a fresh Brownian motion $W'$ started at zero. With $\tau=t-s$, subtraction of the integral equations and Gronwall's inequality give
\begin{align}
 |X_i'(t)-X_i^0|
 &\le\|D_xE^a\|_\infty\int_s^t(t-u)|X_i'(u)-X_i^0(u)|\dd u
      +\sqrt{2\nu}\,\tau\sup_{u\le\tau}|W'_u|\notag\\
 &\le C_T\sqrt\nu\,\tau\sup_{u\le\tau}|W'_u| ,
\end{align}
where $X_i^0(u)$ denotes the position on the deterministic characteristic at time $u$. The displacement bound is independent of $\xi$. Since $|X_i^0|\le U/2$ and $\supp\phi_a\subset B_{a/2}$,
\begin{equation}
 \phi_a(\xi-X'_i(t))\ne0\quad\Longrightarrow\quad
 |X'_i(t)-X_i^0|\ge|\xi|-U/2-a/2\ge|\xi|/4 .
\end{equation}
Consequently, for $\tau>0$, reflection gives
\begin{align}
 (\phi_a*\Lambda_{s,t})(\xi)
 &\le\|\phi_a\|_\infty
 \Pp'\left(\sup_{u\le\tau}|W'_u|\ge\frac{|\xi|}{4C_T\sqrt\nu\,\tau}\right)\notag\\
 &\le C_Ta^{-\mathsf d}\exp\left(-\frac{c_T|\xi|^2}{\nu\tau^3}\right)
 \le C_Ta^{-\mathsf d}e^{-c_T|\xi|^2}.
\end{align}
At $\tau=0$, the test function vanishes. Both $\widetilde x_i^t$ and $X_i^0$ are at distance at least $|\xi|/2$ from $\xi$. By~\eqref{eq:smoothing-kernel-bounds} and~\eqref{eq:kinetic-kernel-smoothing},
\begin{align}
 |(J_\varepsilon*\widetilde\mu_N^x(t))(\xi)|
 &\le C|\xi|^{1-\mathsf d},\\
 \left|\int_0^t\frac1N\sum_i D_vu_i\,c_i(s)\dd s\right|
 &\le C_T\int_0^t(t-s)|\xi|^{-\mathsf d}\dd s\le C_T|\xi|^{-\mathsf d}.
\end{align}
For the reference field, we split at $|\xi-y|=|\xi|/2$. On the inner ball $|y|\ge|\xi|/2$ and on the complement, we use the unit mass. Thus,
\begin{align}
 |(J_\varepsilon*\rho_\nu^t)(\xi)|
 &\le C_T|\xi|^{-m}\int_{|z|<|\xi|/2}|z|^{1-\mathsf d}\dd z+C|\xi|^{1-\mathsf d}\notag\\
 &\le C_T(|\xi|^{1-m}+|\xi|^{1-\mathsf d}).
\end{align}
As $m>\mathsf d$ and $U\ge N^2$, the field bounds are $o(r)$ uniformly for $r\ge C_*N^{-1/\mathsf d}$.

\emph{The occupation event.}
Let $\mathcal O_0$ be the intersection of the trajectory events above with the event that occupation is at most $C_{\rm occ}$ at every mesh triple $(s_0,t_0,\xi_0)$, $s_0\le t_0$. By interpolation and the exterior estimate, for large $N$,
\begin{equation}
 \mathcal O_0\subset\mathcal O:=
 \left\{\sup_{0\le s\le t\le H}\|\phi_a*\Lambda_{s,t}\|_\infty<2C_{\rm occ}\right\}.
\end{equation}
Continuity lets us take the supremum over a countable dense set. Taking $s=t$, we obtain the bound on $\phi_a*\widetilde\mu_N^x(t)$ as well. We choose $0<\delta<1$ and $c>0$ such that $\phi\ge c$ on $B_\delta$. On $\mathcal O$, we have
\begin{equation}
 ca^{-\mathsf d}\Lambda_{s,t}(B_{\delta a}(y))
 \le(\phi_a*\Lambda_{s,t})(y)\le2C_{\rm occ}.
\end{equation}
Covering $B_R(y)$ by at most $C_{\mathsf d}(R/(\delta a))^{\mathsf d}$ balls of radius $\delta a$ yields
\begin{equation}
 \sup_{s\le t\le H}\sup_y\Lambda_{s,t}(B_R(y))\le C_T R^{\mathsf d}\qquad(R\ge a).
\end{equation}

\emph{The martingale on the occupation event.}
We fix a terminal time $t$, a center $\xi$ and one component of the test function at radius $\varepsilon$. We use the usual augmentation of the filtration generated by the initial phases and the Brownian motions up to time $\ell$. Under either input law, the Brownian motions are independent of the initial phases. Since the integrands are adapted and bounded for fixed radii by~\eqref{eq:kinetic-kernel-smoothing},
\begin{equation}
 M_\ell=\frac{\sqrt{2\nu}}N\sum_i\int_0^\ell\nabla_vu(s,\widetilde z_i^s)\cdot\dd W_i(s),
 \qquad 0\le\ell\le t,
\end{equation}
is a continuous martingale. To bound its quadratic variation, we transfer the occupation estimate to the deterministic centers $X_i^0$. We set $b_\tau=\varepsilon+\sqrt\nu\,\tau^{3/2}$, $\tau=t-s$. By the fresh displacement estimate and Brownian scaling, for a sufficiently large $C_T$,
\begin{equation}
 \Pp'\big(|X_i'(t)-X_i^0|\le C_T b_\tau\big)\ge\tfrac12 .
\end{equation}
Thus, on $\mathcal O$, for $R\ge b_\tau\ge a$,
\begin{align}
 \frac1{2N}\#\{i:X_i^0\in B_R(\xi)\}
 &\le\frac1N\sum_i\Pp'\big(X'_i(t)\in B_{R+C_Tb_\tau}(\xi)\big)\notag\\
 &=\Lambda_{s,t}(B_{R+C_Tb_\tau}(\xi))\le C_T R^{\mathsf d}.
\end{align}
Summing the square of~\eqref{eq:kinetic-kernel-smoothing} over $B_{b_\tau}(\xi)$ and successive dyadic annuli, we obtain
\begin{align}
 \frac1N\sum_i|\nabla_vu_i|^2
 &\le C_T\tau^2\sum_{j\ge0}
   \frac{\#\{i:X_i^0\in B_{2^jb_\tau}(\xi)\}}{N(2^jb_\tau)^{2\mathsf d}}\notag\\
 &\le C_T\tau^2\sum_{j\ge0}(2^jb_\tau)^{-\mathsf d}\le C_T\tau^2 b_\tau^{-\mathsf d}.
\end{align}
By~\eqref{eq:smoothing-integral-1}, on $\mathcal O$,
\begin{align}
 \la M\ra_t
 &=\frac{2\nu}{N^2}\int_0^t\sum_i|\nabla_vu_i(s)|^2\dd s\notag\\
 &\le\frac{C_T\nu}N\int_0^t\frac{\tau^2\dd\tau}{(\varepsilon+\sqrt\nu\,\tau^{3/2})^{\mathsf d}}
 \le\frac{C_T\kappa_a}N=:v .
\end{align}

The event $\mathcal O$ may depend on the entire trajectory. We estimate its intersection with the martingale deviation under the original law $\widetilde\Pp$. For $\alpha>0$ and either sign, the stochastic exponential is a nonnegative supermartingale by~\cite[Propositions~7.18 and~6.12(i)]{EtheridgeContinuous}. Hence,
\begin{align}
 &e^{\alpha r-\alpha^2v/2}\,\widetilde\Pp\big(\{\pm M_t\ge r\}\cap\mathcal O\big)\notag\\
 &\qquad\le\E_{\widetilde\Pp}\left[\1_{\{\pm M_t\ge r\}\cap\mathcal O}
                    e^{\pm\alpha M_t-\alpha^2\la M\ra_t/2}\right]\notag\\
 &\qquad\le\E_{\widetilde\Pp}\left[e^{\pm\alpha M_t-\alpha^2\la M\ra_t/2}\right]\le1 .
\end{align}
Taking $\alpha=r/v$ and adding the two bounds, we obtain
\begin{equation}
 \widetilde\Pp\big(\{|M_t|\ge r\}\cap\mathcal O\big)
 \le2e^{-r^2/(2v)}\le2e^{-c_TNr^2/\kappa_a}.
\end{equation}

\emph{The common event.}
For each mesh pair $(t_0,\xi_0)$, let $\mathcal B_{t_0,\xi_0}$ be the event that, for some component of either test function $(a,\phi)$ or $(\varepsilon,\phi)$, the initial fluctuation, the signed integral, or the martingale exceeds $r$ in absolute value. We set
\begin{equation}
 \mathcal G=\mathcal O_0\cap\bigcap_{t_0,\xi_0}\mathcal B_{t_0,\xi_0}^c .
\end{equation}
By Lemma~\ref{lem:remainder-representation}, we may use~\eqref{eq:field-remainder} simultaneously at these finitely many points outside a single null set, which we discard. Including the bias, interpolating, and then using convolution for the two remaining test functions gives on $\mathcal G$
\begin{equation}
 \max_{(\varepsilon',\chi')\in\mathcal T}\sup_{t\le H}\|\mathcal R_{\varepsilon',\chi'}(t)\|_\infty\le C_T r .
\end{equation}
Since $\mathcal O_0\subset\mathcal O$,
\begin{equation}
 \widetilde\Pp(\mathcal G^c)
 \le\widetilde\Pp(\mathcal O_0^c)
   +\sum_{t_0,\xi_0}\widetilde\Pp(\mathcal B_{t_0,\xi_0}\cap\mathcal O).
\end{equation}
There are at most
\begin{equation}
 C_T(U/\Delta)^{\mathsf d}\Delta^{-2}=C_TU^{C_L},
 \qquad C_L=\mathsf d+L(\mathsf d+2),
\end{equation}
mesh triples. Counting the exceptions for the trajectories only once, we have
\begin{align}
 \widetilde\Pp(\mathcal G^c)
 &\le C_T\big(NU^{\mathsf d-m}+U^{-p_0}+e^{-cN}
      +N(1+T/\Delta)e^{-c\Delta^{-1/3}}\big)+C_TU^{C_L}e^{-c_0 I}.
\end{align}
We choose $\eta>0$ with $C_L\eta<c_0/2$. Then
\begin{equation}
 NU^{\mathsf d-m}\le N e^{-(m-\mathsf d)\eta I},\qquad
 U^{-p_0}\le e^{-p_0\eta I},\qquad
 U^{C_L}e^{-c_0 I}\le N^{2C_L}e^{-c_0I/2}.
\end{equation}
Since $I\le N$ and $(1+T/\Delta)e^{-c\Delta^{-1/3}}\le C_T U^{-1}$, this proves~\eqref{eq:general-concentration-three-rates}. We have already proved on $\mathcal O$ that $\Lambda_{s,t}(B_R(y))\le C_T R^{\mathsf d}$ for $R\ge a$. In particular,
\begin{equation}
 (\psi_\varepsilon*\Lambda_{s,t})(y)
 \le\|\psi\|_\infty\varepsilon^{-\mathsf d}\Lambda_{s,t}(B_\varepsilon(y))\le C_T .
\end{equation}

\emph{Spatial interpolation.}
For $p_*$ in the statement, $(\mathsf d-1)p_*>\mathsf d$. This strict inequality ensures integrability of $|J_\varepsilon|^{p_*}$ at infinity and accounts for our choice of $p_*$ in the plane. By~\eqref{eq:larger-terminal-identity}, Minkowski's inequality, translation invariance and $|D_vX^t|\le C_T(t-s)$, we have on every path
\begin{align}
 \|\mathcal R_{\varepsilon,\chi}(t)\|_{p_*}
 &\le 2\|J_\varepsilon\|_{p_*}+C_T\int_0^t(t-s)\|DJ_\varepsilon\|_{p_*}\dd s\notag\\
 &\le C_T a^{-\mathsf d+\mathsf d/p_*}.\label{eq:global-remainder-low-moment}
\end{align}
For $p_*\le p<\infty$, we obtain on $\mathcal G$, for each test function,
\begin{align}
 \|\mathcal R_{\varepsilon,\chi}(t)\|_p
 &\le(C_Tr)^{1-p_*/p}(C_Ta^{-\mathsf d+\mathsf d/p_*})^{p_*/p}\notag\\
 &\le C_Tr\big(r^{-p_*}a^{\mathsf d(1-p_*)}\big)^{1/p}
 \le C_Tr N^{(p_*-1+p_*/\mathsf d)/p}\le C_Tr N^{2\mathsf d/p}.
\end{align}
This proves~\eqref{eq:larger-terminal-remainder}.
\end{proof}

\begin{remark}[The three exponents]\label{rem:rates-concentration}
Since $r\ge C_*a$, we have $Nra^{\mathsf d-1}\ge C_*Na^{\mathsf d}$. For the other exponent,
\begin{equation}
 \frac{Nr^2/\kappa_a}{Na^{\mathsf d}}
 =\begin{cases}
 (r/a)^2 &\mathsf d\ge3,\\
 (r/a)^2/\log(2/a)&\mathsf d=2.
 \end{cases}
\end{equation}
Since $C_*\ge1$, we obtain
\begin{equation}
 I=\begin{cases}
 Na^{\mathsf d}&\mathsf d\ge3,\\
 \min\{Na^2,Nr^2/\log(2/a)\}&\mathsf d=2.
 \end{cases}
\end{equation}
In particular, $I=Na^2$ also in the plane when $r\ge a\sqrt{\log(2/a)}$. For all heights in~\eqref{eq:general-concentration-height}, the planar bound $a\ge N^{-1/2}$ gives
\begin{equation}
 \log(2/a)\le\log2+\tfrac12\log N\le C L_N,\qquad
 \frac{Nr^2}{\kappa_a}\ge\frac{cNr^2}{L_N}.
\end{equation}
\end{remark}

\begin{remark}[Additional restrictions on the paths]\label{rem:box-restriction}
Let $K>1/2$ and $\Omega_{N,K}=\{\max_i|x_i^\circ|\le N^K/4\}$. To confine the trajectories to a ball of polynomial radius, use the energy bound on $\mathcal G$. On $\mathcal G\cap\Omega_{N,K}$, for all large $N$,
\begin{align}
 \max_i\sup_{t\le H}|\widetilde x_i^t|
 &\le N^K/4+T\left(2N\sup_{s\le H}\mathsf H_{a,N}^{\rm loc}(s)\right)^{1/2}\notag\\
 &\le N^K/4+C_T\sqrt N\le N^K/2.
\end{align}
We distinguish between estimating the probability of failure on the event $\Omega_{N,K}$ and requiring that $\Omega_{N,K}$ also hold. Indeed,
\begin{align}
 \widetilde\Pp(\mathcal G^c\cap\Omega_{N,K})&\le\widetilde\Pp(\mathcal G^c),\\
 \widetilde\Pp((\mathcal G\cap\Omega_{N,K})^c)
 &\le\widetilde\Pp(\mathcal G^c)+\widetilde\Pp(\Omega_{N,K}^c),\\
 \widetilde\Pp(\Omega_{N,K}^c)
 &\le 2N\int_{|x|>N^K/4}\rho^\circ(x)\dd x\le C N^{1-K(m-\mathsf d)} .
\end{align}
The last bound holds also under $P_N$ and tends to zero for $K>1/(m-\mathsf d)$. In the setting of Lemma~\ref{lem:planar-integrated-hierarchy}, requiring the planar separation in addition costs at most the right-hand side of~\eqref{eq:planar-separation-new}.
\end{remark}

\subsection{Response to the clipped force and agreement of the systems}\label{ssec:response}
\begingroup
\setlength{\medskipamount}{4pt plus 1pt minus 1pt}
\setlength{\abovedisplayskip}{\medskipamount}
\setlength{\belowdisplayskip}{\medskipamount}
We first estimate the clipped force along the particles. To prove agreement, it suffices to bound the remainder near the particle positions. A bound on the remainder throughout space gives the corresponding uniform estimate on the field.
In this subsection $p$ denotes the exponent in the response estimate, denoted by $m$ in the introduction. We use the normalized norms
\begin{equation}
 C_p(t)=\left(\frac1N\sum_i|c_i(t)|^p\right)^{1/p}\qquad(1\le p<\infty).
\end{equation}
For comparison with the synchronous characteristics~\eqref{eq:reference}, define, as in~\eqref{eq:undivided-tracking},
\begin{align}
 X(t)&=\frac1N\sum_i|\widetilde x_i^t-\overline x_i^t|,&
 V(t)&=\frac1N\sum_i|\widetilde v_i^t-\overline v_i^t|,\\
 \widetilde D_N(h)&=\sup_{0<t\le h}(X(t)+V(t)),&
 \widetilde S_N&=\sup_{0<h\le H}\frac{\widetilde D_N(h)}h .
\end{align}
Here, the auxiliary particles and the characteristics start from the same initial phases and use the same Brownian motions. We recall the mean absolute local force
\begin{equation}
 H_{\rm loc}(s)=\frac1{N^2}\sum_{i\ne j}|\tilde\K_{\loc}(\widetilde x_i^s-\widetilde x_j^s)|.
\end{equation}

\Needspace{16\baselineskip}
\begin{proposition}[Tracking from the field along the particles]\label{prop:label-response}
We fix $C_{\rm occ}>0$ and assume
\begin{equation}
 \sup_{0\le s\le t\le H}
 \left(\|\phi_a*\widetilde\mu_N^x(s)\|_\infty+\|\phi_a*\Lambda_{s,t}\|_\infty\right)
 \le C_{\rm occ}.
\end{equation}
Suppose that for some $r\ge0$ and every $s\le H$,
\begin{equation}
 \sup_{y\in\bigcup_i B_R(\widetilde x_i^s)}|\mathcal R_{a,\phi}(s,y)|\le r ,
 \qquad
 R=\begin{cases}
 a &\text{for the twofold convolution},\\
 3a/2 &\text{for the fourfold convolution}.
 \end{cases}
\end{equation}
Then for $0\le t\le H$ and $2\le p<\infty$,
\begin{equation}\label{eq:label-response}
 C_p(t)\le\left(\frac1N\sum_i|D_a(t,\widetilde x_i^t)|^p\right)^{1/p}
 \le r\cosh(C_T t\sqrt p).
\end{equation}
For $0<h_0\le H$,
\begin{align}
 \sup_{h_0\le h\le H}h^{-1}\widetilde D_N(h)
 &\le C_T(r+a^2+J_{h_0}),\qquad
 J_{h_0}=\int_0^H H_{\mathrm{loc}}(s)/\max(s,h_0)\,ds,\label{eq:integrated-local-response}\\
 \widetilde S_N&\le C_T(r+a^2+\sup_{s\le H}H_{\mathrm{loc}}(s)).\label{eq:fixed-m-tracking}
\end{align}
Moreover,
\begin{equation}
 \sup_{t\le H}\max_i |D_a(t,\widetilde x_i^t)|
 \le C_Tr\exp\big(C_T(H^2\log(2/a))^{1/3}\big).
\end{equation}
If the right-hand side is at most $B$, the auxiliary trajectories agree on $[0,H]$ with those for the same inputs and force $\K$ in the singular case or $\K_b$ in the smooth case. If in addition $\sup_{s\le H}\|\mathcal R_{a,\phi}(s)\|_\infty\le r$, then
\begin{equation}\label{eq:label-clipping}
 \sup_{t\le H}\|D_a(t)\|_\infty
 \le C_Tr\exp\big(C_T(H^2\log(2/a))^{1/3}\big).
\end{equation}
These pathwise estimates require no exchangeability. The constants depend only on $C_{\rm occ},\mathsf d,T,\phi$ and the bounds in Assumption~\ref{ass:reference}. In particular, they are independent of $N,a,b,B,\nu,H,p,r,h_0$.
\end{proposition}

\begin{proof}
For fixed $s\le t$, we denote the fresh prescribed terminal position starting from $\widetilde z_i^s$ by $Y_i$ and its derivative in the initial velocity by $J_i=D_vY_i$. We have $|J_i|\le C_T(t-s)$. For the test function $(a,\phi)$, differentiation of the terminal kernel gives
\begin{align}
 D_vu_i\,c_i(s)
 &=-\E'\big[D(\K*\phi_a)(\xi-Y_i)J_ic_i(s)\big],\\
 \mathcal C(t)&=-\int_0^t D\K*A_{s,t}\dd s,\qquad
 A_{s,t}(y)=\frac1N\sum_i\E'[\phi_a(y-Y_i)J_ic_i(s)] .
\end{align}
Here, $D\K$ is the distributional derivative. The weights in the expression for $A_{s,t}$ are nonnegative and have total mass at $y$ given by
\begin{equation}
 \frac1N\sum_i\E'[\phi_a(y-Y_i)]=(\phi_a*\Lambda_{s,t})(y).
\end{equation}
Thus, H\"older's inequality in the particle label and the fresh noise gives
\begin{align}
 |A_{s,t}(y)|^p
 &\le(\phi_a*\Lambda_{s,t})(y)^{p-1}
 \frac1N\sum_i\E'[\phi_a(y-Y_i)|J_ic_i(s)|^p],\\
 \|A_{s,t}\|_p^p
 &\le\|\phi_a*\Lambda_{s,t}\|_\infty^{p-1}
 \frac1N\sum_i\E'|J_ic_i(s)|^p\notag\\
 &\le[C_T(t-s)]^p\|\phi_a*\Lambda_{s,t}\|_\infty^{p-1} C_p(s)^p .
\end{align}
This is where we use the occupation bound for the fresh characteristics.

With the normalization in~\eqref{eq:coulomb}, the flux of $\K$ across every sphere centered at zero is $\omega_{\mathsf d-1}=|\mathbb S^{\mathsf d-1}|$. Since $\K=-\nabla\mathsf g$,
\begin{equation}
 \operatorname{div}\K=\omega_{\mathsf d-1}\delta_0,\qquad
 \widehat{\partial_j\K_i}(\xi)=\omega_{\mathsf d-1}\frac{\xi_i\xi_j}{|\xi|^2}\quad(\xi\ne0).
\end{equation}
Indeed, the Fourier transform of $\K$ is parallel to $\xi$ away from zero and the trace of the displayed matrix is $\omega_{\mathsf d-1}$. Homogeneity of degree zero of the transformed derivative excludes any additional distribution supported at zero. In particular, we have included the identity part of the operator. To see the dependence on $p$, write $T_{ij}$ for the multiplier with symbol $\xi_i\xi_j/|\xi|^2$. The symmetric matrix of the numerator is
\begin{equation}
 Q_{ij}=\tfrac12(e_i\otimes e_j+e_j\otimes e_i).
\end{equation}
For $i\ne j$, it takes $e_i\pm e_j$ to $\pm(e_i\pm e_j)/2$ and vanishes on their orthogonal complement. For $i=j$, it is an orthogonal projection of rank one. Hence, by~\cite[Theorem~1.5, (1.9) and the symmetric case following (1.8)]{BO}, for $2\le p<\infty$,
\begin{align}
 i\ne j:\quad &(\lambda_{\min}(Q_{ij}),\lambda_{\max}(Q_{ij}))=(-1/2,1/2),
 &\|T_{ij}\|_{L^p\to L^p}&=(p-1)/2,\\
 i=j:\quad &(\lambda_{\min}(Q_{ij}),\lambda_{\max}(Q_{ij}))=(0,1),
 &\|T_{ij}\|_{L^p\to L^p}&\le p/2\le p-1 .
\end{align}
Summing over entries, we obtain $\|D\K*A_{s,t}\|_p\le C_{\mathsf d}(p-1)\|A_{s,t}\|_p$. Integrating the bound on $A_{s,t}$ in time, we conclude that
\begin{equation}
 \|\mathcal C(t)\|_p\le C_Tp\int_0^t(t-s)C_p(s)\dd s\,.
 \label{eq:response-time-integral}
\end{equation}

To sample the response at the particles, we write $\varphi_a$ for the outer kernel $\phi_a$ or $\phi_a^{*3}$. For either choice,
\begin{equation}
 \|\varphi_a*\widetilde\mu_N^x(t)\|_\infty
 \le\|\phi_a*\widetilde\mu_N^x(t)\|_\infty,\qquad
 D_a=\varphi_a*(\mathcal R_{a,\phi}+\mathcal C).
\end{equation}
We now use the occupation bound for $\widetilde\mu_N^x(t)$. By Jensen's inequality and the evenness of~$\varphi_a$,~we~have
\begin{align}
 \frac1N\sum_i|(\varphi_a*b)(\widetilde x_i^t)|^p
 &\le\frac1N\sum_i\int\varphi_a(\widetilde x_i^t-y)|b(y)|^p\dd y\notag\\
 &=\int |b(y)|^p(\varphi_a*\widetilde\mu_N^x(t))(y)\dd y\le C_T\|b\|_p^p .
\end{align}
We apply this estimate to $\mathcal C(t)$ alone. The support of $\varphi_a$ is contained in $B_R$, so the local hypothesis gives
\begin{equation}
 |(\varphi_a*\mathcal R_{a,\phi}(t))(\widetilde x_i^t)|
 \le r\int\varphi_a=r.
\end{equation}
Since projection decreases lengths, for a constant $C$ independent of $p$ we have
\begin{equation}
 C_p(t)\le\left(\frac1N\sum_i|D_a(t,\widetilde x_i^t)|^p\right)^{1/p}
 \le r+Cp\int_0^t(t-s)C_p(s)\dd s .
\end{equation}

To iterate, we write $(\mathcal V h)(t)=Cp\int_0^t(t-s)h(s)\dd s$. For $j\ge0$,
\begin{align}
 \int_0^t(t-s)s^{2j}\dd s
 &=\frac{t^{2j+2}}{(2j+1)(2j+2)},&
 (\mathcal V^j1)(t)&=\frac{(Cp)^jt^{2j}}{(2j)!}.
\end{align}
Positivity of $\mathcal V$ and $C_p\le B$ therefore give for $j\ge1$,
\begin{align}
 \left(\frac1N\sum_i|D_a(t,\widetilde x_i^t)|^p\right)^{1/p}
 &\le r\sum_{\ell=0}^{j-1}(\mathcal V^\ell1)(t)+(\mathcal V^j C_p)(t)\notag\\
 &\le r\sum_{\ell=0}^{j-1}\frac{(Cp)^\ell t^{2\ell}}{(2\ell)!}
      +B\frac{(Cp)^jt^{2j}}{(2j)!}.
\end{align}
For fixed $p$, the last term tends to zero as $j\to\infty$. Summing the series, we obtain~\eqref{eq:label-response}.

We next compare the phases. The noises cancel in the synchronous coupling. By~\eqref{eq:reference-bias} and Assumption~\ref{ass:reference},
\begin{align}
 |E^a(s,\widetilde x_i^s)-E_\nu(s,\overline x_i^s)|
 &\le\|E^a(s)-E_\nu(s)\|_\infty
   +\|D_xE_\nu(s)\|_\infty|\widetilde x_i^s-\overline x_i^s|\notag\\
 &\le C_T(a^2+|\widetilde x_i^s-\overline x_i^s|).
\end{align}
Integrating the difference of~\eqref{eq:aux} and~\eqref{eq:reference} and averaging, we obtain
\begin{align}
 X(t)&\le\int_0^t V(s)\dd s,\\
 V(t)&\le\int_0^t\big(H_{\rm loc}(s)+C_Ta^2+C_TX(s)+C_1(s)\big)\dd s .
\end{align}
By~\eqref{eq:label-response}, $C_1(s)\le C_2(s)\le C_T r$. Gronwall's inequality now gives
\begin{equation}
 X(t)+V(t)\le C_T\left((a^2+r)t+\int_0^tH_{\rm loc}(s)\dd s\right).
 \label{eq:phase-time-integral}
\end{equation}
For $0<t\le h$ and $h_0\le h\le H$, we have $\max(s,h_0)\le h$ for $0\le s\le t$. Consequently,
\begin{align}
 \frac{X(t)+V(t)}h
 &\le C_T\left((a^2+r)\frac th+\int_0^t\frac{H_{\rm loc}(s)}h\dd s\right)\notag\\
 &\le C_T\left(a^2+r+\int_0^H\frac{H_{\rm loc}(s)}{\max(s,h_0)}\dd s\right).
\end{align}
We take the supremum first over $t$ and then over $h$ to get~\eqref{eq:integrated-local-response}. For~\eqref{eq:fixed-m-tracking}, use instead
\begin{equation}
 \frac1h\int_0^tH_{\rm loc}(s)\dd s\le\frac th\sup_{s\le H}H_{\rm loc}(s)
 \le\sup_{s\le H}H_{\rm loc}(s)\qquad(0<t\le h\le H).
\end{equation}

It remains to estimate the field before clipping. We write $\kappa$ for the constant in the argument of $\cosh$ in~\eqref{eq:label-response}. Substituting this estimate in~\eqref{eq:response-time-integral}, we obtain
\begin{align}
 \|\mathcal C(t)\|_p
 &\le C_Tpr\int_0^t(t-s)\cosh(\kappa s\sqrt p)\dd s
 =\frac{C_Tr}{\kappa^2}\big(\cosh(\kappa t\sqrt p)-1\big)\,.
\end{align}
For $p'=p/(p-1)$, Young's inequality and scaling give
\begin{equation}
 \|\varphi_a\|_{p'}\le\|\phi_a\|_{p'}
 =a^{-\mathsf d/p}\|\phi\|_{p'}
 \le a^{-\mathsf d/p}\|\phi\|_1^{1-1/p}\|\phi\|_\infty^{1/p}
 \le Ca^{-\mathsf d/p}.
\end{equation}
If $|\mathcal R_{a,\phi}(t,\cdot)|\le r$ on $\xi-\supp\varphi_a$, H\"older's inequality gives
\begin{equation}
 |D_a(t,\xi)|\le r+\|\varphi_a\|_{p'}\|\mathcal C(t)\|_p
 \le C_T r\exp\left(\frac{\mathsf d\log(2/a)}p+C_T H\sqrt p\right).
 \label{eq:field-at-point}
\end{equation}
We set $L=\log(2/a)$ and choose $p=\max\{2,(L/H)^{2/3}\}$. Then
\begin{equation}
 \frac{\mathsf d L}p+C_T H\sqrt p
 \le\begin{cases}
  (\mathsf d+C_T)(H^2 L)^{1/3}& L\ge 2^{3/2}H,\\
  \sqrt2(\mathsf d+C_T)H& L<2^{3/2}H.
 \end{cases}
\end{equation}
Since $H\le T$, the second case only changes the prefactor. At $\xi=\widetilde x_i^t$, we obtain the stated bound. If it is at most $B$, projection fixes every $D_a(t,\widetilde x_i^t)$. The calculation preceding~\eqref{eq:agreement-event}, with~\eqref{eq:smooth-core-comparison} for the smooth core, and pathwise uniqueness give agreement. Under the global hypothesis, take the supremum over $\xi$ in~\eqref{eq:field-at-point} to obtain~\eqref{eq:label-clipping}.
\end{proof}

\begin{corollary}[The field and agreement of the systems]\label{cor:field-agreement}
Under the hypotheses of Proposition~\ref{prop:general-field-concentration}, on the event $\mathcal G$ of that proposition we have
\begin{align}
 \sup_{t\le H}\|D_a(t)\|_\infty
 &\le C_T r\exp\big(C_T(H^2\log(2/a))^{1/3}\big),\label{eq:general-concentration}\\
 \sup_{t\le H}\|\widehat D_a(t)\|_{L^p(\R^{\mathsf d})}
 &\le C_T r N^{2\mathsf d/p}e^{C_TH\sqrt p}\qquad(p_*\le p<\infty).\label{eq:field-lp-response}
\end{align}
The constants depend only on the data in Proposition~\ref{prop:hierarchy}. In particular, both constants denoted by $C_T$ in~\eqref{eq:general-concentration} are independent of $B$. For any choice of $B$ satisfying
\begin{equation}
 C_T r\exp\big(C_T(H^2\log(2/a))^{1/3}\big)
 <B\le\min\left\{1,\sqrt{\frac{C_0\nu}{qH}}\right\},
\end{equation}
clipping is inactive throughout $[0,H]$ on the event $\mathcal G$ for that choice of $B$. For the singular local interaction, we obtain
\begin{equation}
 \widetilde\Pp\big(\widetilde Z_N^t=Z_N^t\text{ for every }t\le H\big)
 \ge1-C_TN^{C_1}e^{-cI}.
\end{equation}
For the smooth core, the agreement is with the system having force $\K_b$.
\end{corollary}
\begin{proof}
On $\mathcal G$, \eqref{eq:general-concentration-occupation} and~\eqref{eq:larger-terminal-remainder} for $(a,\phi)$ give the occupation bounds and $\sup_{t\le H}\|\mathcal R_{a,\phi}(t)\|_\infty\le C_T r$. Hence, by~\eqref{eq:label-clipping}, we obtain \eqref{eq:general-concentration}. For finite $p\ge p_*$, by~\eqref{eq:field-identity}, \eqref{eq:response-time-integral}, and~\eqref{eq:label-response},
\begin{align}
 \|\widehat D_a(t)\|_p
 &\le\|\mathcal R_{a,\phi}(t)\|_p+\|\mathcal C(t)\|_p\notag\\
 &\le C_T r N^{2\mathsf d/p}+C_T r\sum_{j\ge1}\frac{(CpH^2)^j}{(2j)!}\notag\\
 &\le C_T r N^{2\mathsf d/p}e^{C_TH\sqrt p}.
\end{align}
The occupation constant in Proposition~\ref{prop:label-response} can be taken to be the constant in~\eqref{eq:general-concentration-occupation}, uniformly in $B$. The upper bound on $B$ ensures $qB^2H/\nu\le C_0$. The strict lower bound and~\eqref{eq:general-concentration} imply
\begin{equation}
 \sup_{t\le H}\|D_a(t)\|_\infty<B\quad\text{on }\mathcal G .
\end{equation}
We now use~\eqref{eq:agreement-event} and~\eqref{eq:general-concentration-three-rates}, with~\eqref{eq:smooth-core-comparison} in the smooth case.
\end{proof}
\endgroup

\begin{remark}[Short intervals]\label{rem:short-field}
Assume~\eqref{eq:general-concentration-scales}, $\mathsf d\ge3$, and $H^2\log(2/a)\le1$. For $N$ sufficiently large, we may take $r=2C_*a$, since
\begin{equation}
 C_*a[1+H^2\log(2/a)]\le2C_*a,\qquad
 \exp\big(C_T(H^2\log(2/a))^{1/3}\big)\le e^{C_T}.
\end{equation}
By Remark~\ref{rem:rates-concentration} and~\eqref{eq:general-concentration},
\begin{equation}
 \widetilde\Pp\left(\sup_{t\le H}\|D_a(t)\|_\infty>C_Ta\right)
 \le C_T N^{C_1}e^{-cNa^{\mathsf d}} .
\end{equation}
\end{remark}
\clearpage

\section{Sharp tracking in dimensions two and three}\label{sec:low-dimensions}
How large can the deviation from a Vlasov characteristic become once the initial force no longer predicts it? The bound that prevents clipping in Section~\ref{sec:hierarchy} is too large to give the rates in Theorem~\ref{thm:tracking-main}. We now compare the force on a particle with the force produced by the independent Vlasov characteristics. In this comparison, we can estimate the effect of moving the particles in terms of the very displacements we wish to bound.

There are two different averages to control. Moving the particles changes the field at every observation point. In the transport estimate, we must therefore keep track of all their displacements. For the singular force at short distances, we can first sum its magnitude over the particles and integrate in time. Keeping these two estimates separate will allow us to take a supremum over the observation interval without losing a logarithm.

\subsection{Statement and decomposition of the force error}\label{ssec:direct-transport}
Throughout this section, the initial phases are independent with common density $f^\circ$.
We separate the assumption on this density from the bounds used along the reference flow. By the data, we mean $f^\circ$, the mollifier $\phi$ in Section~\ref{ssec:auxiliary} and the constants in~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference}. We take the latter bounds uniformly in the diffusivities under consideration.
We recall from Proposition~\ref{prop:low-dim-reference-regularity} that, under~\eqref{eq:initial-data-polynomial-gaussian-envelope},
\begin{equation}
 \la v\ra^{m_0} f^\circ\in W^{4,1}\cap W^{4,\infty}(\R^{2\mathsf d}),\qquad m_0>\mathsf d ,
\end{equation}
suffices for Assumption~\ref{ass:reference} on every finite interval, uniformly for $0\le\nu\le1$.

\Needspace{13\baselineskip}
\begin{theorem}[Tracking in dimensions two and three]\label{thm:low-dimensional-absolute}
\label{thm:planar-all-moments}\label{thm:three-dimensional-polylog}\label{ext:low-dimensional-polynomial-tracking}
Let $\mathsf d=2,3$, $T>0$, and $\varnothing\ne\mathcal N\subset[0,1]$. Assume~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference} uniformly for $\nu\in\mathcal N$. Let $s_{N,\mathsf d}$ be as in~\eqref{eq:intro-low-dimensional-rate}. There exists $L_0>2$, depending only on the data, $\mathsf d$ and $T$, such that for every $0<p<\mathsf d/(\mathsf d-1)$, $N\ge2$, and $\nu\in\mathcal N$,
\begin{equation}\label{eq:low-dimensional-absolute}
 N^{-2/\mathsf d}e^{L_0L_N^{1/3}}\le\nu\le1
 \quad\Longrightarrow\quad
 \|S_N\|_p\le C_p s_{N,\mathsf d},\qquad
 \nu^{-1/2}\|S_N\|_p\le C_p e^{-L_N^{1/3}}.
\end{equation}
For every $N\ge2$, $\nu\in\mathcal N$, and $p>0$,
\begin{equation}\label{eq:planar-all-moments-lower}
 \|S_N\|_p\ge c_p\sqrt{\log N/N}\quad(\mathsf d=2),\qquad
 \|S_N\|_p\ge c_pN^{-1/3}\quad(\mathsf d=3).
\end{equation}
For all $N\ge2$ and $\nu\in\mathcal N$, including zero if $0\in\mathcal N$,
\begin{equation}
 \E S_N^p=\infty\quad\left(p\ge\frac{\mathsf d}{\mathsf d-1}\right),\qquad
 \mathsf d=3,\ p>0\quad\Longrightarrow\quad
 \big(\E D_N(T)^p<\infty\ \Longleftrightarrow\ p<6\big).
\end{equation}
\end{theorem}

\begin{remark}[Comparison with the noise]\label{rem:sharp-noise-window}
For $0<p<\mathsf d/(\mathsf d-1)$, the second estimate in~\eqref{eq:low-dimensional-absolute} gives
\begin{equation}
 \sup_{N^{-2/\mathsf d}e^{L_0 L_N^{1/3}}\le\nu\le1}
 \frac{\log N}{\sqrt\nu}\|S_N\|_p
 \le C_p(\log N)e^{-L_N^{1/3}}\xrightarrow[N\to\infty]{}0
\end{equation}
when the reference bounds hold throughout the indicated window. This includes $N^{-\delta}\le\nu\le1$ for each fixed $0\le\delta<2/\mathsf d$, since
$L_0L_N^{1/3}\le(2/\mathsf d-\delta)\log N$ for large $N$.
\end{remark}

\begin{proof}[Lower bounds and divergence for $S_N$]
We apply Corollary~\ref{prop:necessity} with $b=\K*\rho^\circ$. By~\eqref{eq:intro-lower}, for $N\ge2$ and $p>0$,
\begin{align}
 \E_{P_N} S_N^p
 &\ge (c s_{N,\mathsf d})^p
 P_N\left(\frac1N\sum_i|A_i|\ge c s_{N,\mathsf d}\right)
 \ge c'(c s_{N,\mathsf d})^p .
\end{align}
This proves~\eqref{eq:planar-all-moments-lower}. For $p\ge\mathsf d/(\mathsf d-1)$, it suffices to keep one label. By~\eqref{initial-path:initial-force} and Proposition~\ref{ext:holtsmark-unbounded-finite-moments},
\begin{equation}
 \E_{P_N} S_N^p\ge N^{-p}\E_{P_N}|A_1|^p
 =N^{-p}s_{N,\mathsf d}^p\E_{P_N}|Q_1|^p=\infty .
\end{equation}
\end{proof}

For the upper bounds, we first compare the two systems after averaging at a common radius (Proposition~\ref{prop:common-radius}). This will suffice in the plane once we include the earliest times in Section~\ref{ssec:plane}. In three dimensions, we shall have to vary the radius from particle to particle (Proposition~\ref{prop:sharp-horizon}). We finish the proof with the moment threshold for $D_N(T)$ in Proposition~\ref{prop:moment-threshold}.

To see how the comparison works, suppose that the original and auxiliary systems agree. At a given time, we write $P=(p_i)_i=\widetilde X=X$ and~$Y=(y_i)_i=\bar X$, and denote the corresponding empirical position measures by $\mu_P$ and $\mu_Y$. We set
\begin{equation}
 I=(\mathsf K*\phi_a)*(\mu_Y-\rho_\nu).
\end{equation}
The force on particle~$i$ is the sum of the local force and $(\mathsf K_a*\mu_P)(p_i)$. Since $\mathsf K_a=\mathsf K*\phi_a*\phi_a$, the smooth part of the error is
\begin{align}
 (\K_a*\mu_P)(p_i)-E_\nu(y_i)
 &= [\K_a*(\mu_P-\mu_Y)](p_i) &&\text{(transport)}\notag\\
 &\quad+(\phi_a*I)(p_i) &&\text{(sampling)}\notag\\
 &\quad+(\K_a*\rho_\nu-E_\nu)(p_i) &&\text{(smoothing)}\notag\\
 &\quad+E_\nu(p_i)-E_\nu(y_i) &&\text{(change of position).}\label{eq:smooth-error-split}
\end{align}
The last two terms are bounded by $Ca^2$ and $C|p_i-y_i|$ by~\eqref{eq:reference-bias} and Assumption~\ref{ass:reference}. For the first term, we need an estimate in terms of all the displacements. For the second, we estimate the spatial $L^2$ norm of the field~$I$ before sampling it at the particle positions. For the local force, we need a bound on the supremum of its time averages. We first restrict the elapsed time to $h\ge N^{-K}$ for fixed $K>0$. We treat shorter times separately in the plane and in three dimensions.

\subsubsection*{Why we use two norms in the particle labels}
We give $[N]$ the uniform probability measure. We write
\begin{align}
 \|(b_i)_i\|_{\ell^p_i}&=\left(\frac1N\sum_i|b_i|^p\right)^{1/p},&
 L_i(t)&=F_i(X(t))-E_\nu^t(\bar x_i^t),\\
 Z_p(t)&=\|(|\Delta x_i(t)|+|\Delta v_i(t)|)_i\|_{\ell^p_i},&
 e_i(h)&=\sup_{0\le t\le h}\big(|\Delta x_i(t)|+|\Delta v_i(t)|\big).
\end{align}
The transport estimate will require $p>1$. Integrating the force error in this norm will even allow a different maximizing time for each particle. Indeed,
\begin{equation}
 D_N(h)=\sup_{t\le h}Z_1(t)\le\sup_{t\le h} Z_p(t)\le\|e(h)\|_{\ell^p_i}.
\end{equation}
When we divide by elapsed time, we shall instead average the local force over the labels before taking a supremum. We keep both estimates in the following lemma.

\Needspace{10\baselineskip}
\begin{lemma}[Two estimates for the force error]\label{lem:tracking-two-norms}
Let $1<p<\infty$, $0<h_0\le H\le T$. Suppose that on a trajectory we have, for $j=1,p$ and a.e.\ $0<t<H$,
\begin{equation}
 \|L(t)\|_{\ell^j_i}\le C_p\big(Z_p(t)+\mathcal S(t)+R_j(t)\big)
\end{equation}
with $\mathcal S,R_1,R_p$ nonnegative and integrable. Then
\begin{align}
 \sup_{t\le H}Z_p(t)\le\|e(H)\|_{\ell^p_i}
 &\le C_{p,T}\int_0^H(\mathcal S+R_p)(s)\dd s,\label{eq:tracking-higher-label}\\
 \sup_{h_0\le h\le H}\frac{D_N(h)}h
 &\le C_{p,T}\int_0^H(\mathcal S+R_p)(s)\dd s\notag\\
 &\quad+C_p\sup_{h_0\le h\le H}\frac1h\int_0^h(\mathcal S+R_1)(s)\dd s .\label{eq:tracking-mean-label}
\end{align}
\end{lemma}
\begin{proof}
The initial phases and Brownian motions are the same in the two systems. Thus,
\begin{equation}
 \Delta v_i(t)=\int_0^t L_i(s)\dd s,\qquad
 \Delta x_i(t)=\int_0^t\Delta v_i(s)\dd s .
\end{equation}
Taking absolute values before maximizing in $t$, we obtain, for $0<h\le H$,
\begin{align}
 e_i(h)&\le\int_0^h\big(|L_i(s)|+|\Delta v_i(s)|\big)\dd s,\\
 \|e(h)\|_{\ell^p_i}
 &\le\int_0^h\big(\|L(s)\|_{\ell^p_i}+Z_p(s)\big)\dd s\notag\\
 &\le C'_p\int_0^h\big(\|e(s)\|_{\ell^p_i}+\mathcal S(s)+R_p(s)\big)\dd s .
\end{align}
By Gronwall's inequality, we obtain~\eqref{eq:tracking-higher-label}. For the estimate after division by $h$, use the hypothesis at $j=1$. For $0<t\le h\le H$,
\begin{align}
 \frac1{Nh}\sum_i(|\Delta v_i(t)|+|\Delta x_i(t)|)
 &\le\frac1h\int_0^h\left(\|L(s)\|_{\ell^1_i}+Z_1(s)\right)\dd s\notag\\
 &\le C'_p\sup_{s\le H}Z_p(s)+\frac{C_p}h\int_0^h(\mathcal S+R_1)(s)\dd s .
\end{align}
We take the supremum in $t$, then in $h$, and use~\eqref{eq:tracking-higher-label}.
\end{proof}

In particular, $R_p$ is integrated over the entire interval. Only $R_1$ among the two local terms has to be estimated on every shorter interval.

\Needspace{16\baselineskip}
\subsection{Estimates at a common radius}\label{ssec:common-radius}
From now through Section~\ref{ssec:adaptive}, we assume the hypotheses on the initial law and the reference solutions in Theorem~\ref{thm:low-dimensional-absolute}, unless otherwise specified. We impose the lower bound on $\nu$ only where indicated. We first take $a$ large enough that, with high probability, every ball of radius~$a$ contains at most $CNa^{\mathsf d}$ particles at every time. This choice will give the sharp rate in the plane.

\begin{lemma}[Transport and sampling]\label{lem:transport-occupied}
For $\mu_X=N^{-1}\sum_i\delta_{x_i}$ and $\mu_Y=N^{-1}\sum_i\delta_{y_i}$, suppose
\begin{equation}\label{eq:transport-occupation}
 \|\phi_a*\mu_X\|_\infty+\|\phi_a*\mu_Y\|_\infty\le M .
\end{equation}
Then for $1<p<\infty$,
\begin{equation}\label{eq:direct-transport}
 \big\|([\K_a*(\mu_X-\mu_Y)](x_i))_i\big\|_{\ell^p_i}
 \le C_{\mathsf d,p}M\|X-Y\|_{\ell^p_i}.
\end{equation}
For $1\le p\le2$ and $I\in L^2(\R^{\mathsf d})$, we also have
\begin{equation}
 \|((\phi_a*I)(x_i))_i\|_{\ell^p_i}\le M^{1/2}\|I\|_2 .
\end{equation}
\end{lemma}
\begin{proof}
We set $\rho_X=\phi_a*\mu_X$, $\rho_Y=\phi_a*\mu_Y$, and $F=\K*(\rho_X-\rho_Y)$. We add the same random vector of density $\phi_a$ to both positions in each pair $(x_i,y_i)$, with $i$ chosen uniformly. We thus obtain
\begin{equation}
 W_p^p(\rho_X,\rho_Y)\le\frac1N\sum_i\int|(x_i+z)-(y_i+z)|^p\phi_a(z)\dd z
 =\|X-Y\|_{\ell^p_i}^p .
\end{equation}
By Iacobelli and Junn\'e~\cite[Proposition~1.8, (1.5)]{IJ}, with the factor $|\mathbb S^{\mathsf d-1}|$ from $-\Delta\mathsf g=|\mathbb S^{\mathsf d-1}|\delta_0$ included in the constant,
\begin{equation}
 \|F\|_p\le C_{\mathsf d,p}\max(\|\rho_X\|_\infty,\|\rho_Y\|_\infty)^{1/p'} W_p(\rho_X,\rho_Y)
 \le C_{\mathsf d,p} M^{1/p'}\|X-Y\|_{\ell^p_i}.
\end{equation}
By Jensen's inequality and evenness of $\phi$,
\begin{align}
 \frac1N\sum_i|[\K_a*(\mu_X-\mu_Y)](x_i)|^p
 &=\frac1N\sum_i|(\phi_a*F)(x_i)|^p\notag\\
 &\le\int |F|^p\rho_X\le M\|F\|_p^p.
\end{align}
Taking the $p$th root supplies the remaining factor $M^{1/p}$ in~\eqref{eq:direct-transport}. For $I$, use that $\rho_X$ has mass one. For $p\le2$,
\begin{equation}
 \frac1N\sum_i|\phi_a*I(x_i)|^p
 \le\int |I|^p(\phi_a*\mu_X)
 \le\left(\int |I|^2(\phi_a*\mu_X)\right)^{p/2}
 \le M^{p/2}\|I\|_2^p.
\end{equation}
\end{proof}

We next estimate the independent field. With $Y_i(t)=\bar x_i^t$, write
\begin{equation}
 I_a(t)=(\K*\phi_a)*(\mu_{Y(t)}-\rho_\nu^t),\qquad
 \kappa_a=\begin{cases}\log(2/a)&\mathsf d=2,\\a^{2-\mathsf d}&\mathsf d\ge3.\end{cases}
\end{equation}
We use the product law before conditioning on the initial potential.

\Needspace{9\baselineskip}
\begin{lemma}[Independent reference fields]\label{lem:independent-field}
Let $\mathsf d\ge2$ and let $(Y_i,\bar v_i)$ be independent copies of a continuous process with $\dot Y_i=\bar v_i$ and $Y_i(t)$ of density $\rho_\nu^t$. Suppose
\begin{equation}
 \sup_{t\le T}\big(\|\rho_\nu^t\|_\infty+\E|\bar v_i^t|^2\big)<\infty,\qquad
 \E\log\la Y_i(0)\ra<\infty\quad\text{if }\mathsf d=2 .
\end{equation}
Then for $0<a\le1$,
\begin{equation}\label{eq:free-prefix}
 \E_{P_N}\sup_{t\le T}\|I_a(t)\|_2^2\le C_T\kappa_a/N .
\end{equation}
The constant depends only on these bounds, $T,\mathsf d$ and $\phi$.
\end{lemma}
\begin{proof}
\emph{Subtracting two translates.}
We set $V_a=\mathsf g*\psi_a$, $c_{\mathsf d}=|\mathbb S^{\mathsf d-1}|$, and $K_y=(\K*\phi_a)(\cdot-y)$. In the plane, a single translate $K_y$ does not belong to $L^2$. We first work with differences. For $\sigma=\delta_y-\delta_z$ and $\sigma'=\delta_{y'}-\delta_{z'}$, put $u_\sigma=\mathsf g*\phi_a*\sigma$. Since $-\Delta u_\sigma=c_{\mathsf d}\phi_a*\sigma$,
\begin{align}
 \la K_y-K_z,K_{y'}-K_{z'}\ra_2
 &=\int \nabla u_\sigma\cdot\nabla u_{\sigma'}
 =c_{\mathsf d}\int u_\sigma(\phi_a*\sigma')\notag\\
 &=c_{\mathsf d}\iint V_a(u-w)\dd\sigma(u)\dd\sigma'(w) .
\end{align}
Indeed, $u_\sigma=O(|x|^{1-\mathsf d})$ and $\nabla u_{\sigma'}=O(|x|^{-\mathsf d})$ at infinity by the mean value theorem, so the boundary term on $\partial B_R$ is $O(R^{-\mathsf d})$. In particular,
\begin{align}
 \|K_y-K_z\|_2^2&=2c_{\mathsf d}\big(V_a(0)-V_a(y-z)\big)\notag\\
 &\le C\begin{cases}
  \log(2/a)+\log\la y\ra+\log\la z\ra&\mathsf d=2,\\
  a^{2-\mathsf d}&\mathsf d\ge3 .
 \end{cases}
\end{align}
For $\mathsf d\ge3$, we use positivity of $V_a$ and scaling at zero. In the plane, $V_a(0)=\log(1/a)+V_1(0)$ and $V_a(y-z)\ge-\log(1+|y|+|z|)$ by the support of $\psi_a$.

\emph{The diagonal.}
Let $Y'$ be an independent copy and put
\begin{equation}
 B_t(y)=\E'[K_y-K_{Y'(t)}],\qquad I_a(t)=\frac1N\sum_i B_t(Y_i(t)).
\end{equation}
These expectations exist in $L^2_x$. Indeed, in the plane
\begin{equation}
 \E\sup_{t\le T}\log\la Y_i(t)\ra
 \le \E\log\la Y_i(0)\ra+\int_0^T\E|\bar v_i^t|\dd t<\infty .
\end{equation}
Since $\|K_y-K_z\|_2\le |y-z|\,\|D(\K*\phi_a)\|_2$ for fixed $a$, the paths of the centered fields are continuous in $L^2_x$. Averaging the dipole identity with two independent copies, we obtain
\begin{align}
 c_{\mathsf d}^{-1}\la B_t(y),B_t(z)\ra_2
 &=V_a(y-z)-(V_a*\rho_\nu^t)(y)-(V_a*\rho_\nu^t)(z)\notag\\
 &\quad+\iint V_a(u-w)\rho_\nu^t(u)\rho_\nu^t(w)\dd u\dd w .
\end{align}
This holds also for $z=y$. By Jensen's inequality,
\begin{equation}
 \E\sup_{t\le T}\frac1{N^2}\sum_i\|B_t(Y_i(t))\|_2^2
 \le\frac1N\E\sup_{t\le T}\|K_{Y_1(t)}-K_{Y'(t)}\|_2^2
 \le C_T\kappa_a/N .
\end{equation}

\emph{The distinct labels.}
For $g_t=V_a(Y_1(t)-Y_2(t))$, let $\E_i$ integrate the entire $i$th reference
path with the other path held fixed. We set
\begin{equation}
 g_t^\circ=g_t-\E_1g_t-\E_2g_t+\E g_t,\qquad
 \E_1g_t^\circ=\E_2g_t^\circ=0 .
\end{equation}
We denote this function of two paths by~$g_t^\circ(Y_i,Y_j)$. From the preceding identity for the inner product, we obtain, for~$i\ne j$,
\begin{equation}
 \la B_t(Y_i(t)),B_t(Y_j(t))\ra_2=c_{\mathsf d}\,g_t^\circ(Y_i,Y_j).
\end{equation}
Thus, separating the diagonal from the two orientations of each distinct pair, we obtain
\begin{equation}
 \|I_a(t)\|_2^2=\frac1{N^2}\sum_i\|B_t(Y_i(t))\|_2^2+c_{\mathsf d}Z_t,\qquad
 Z_t=\frac2{N^2}\sum_{i<j}g_t^\circ(Y_i,Y_j).
\end{equation}
Cauchy--Schwarz in the inner product above gives $Z_0\in L^1$, and $\E Z_0=0$. We estimate the time derivative before taking the supremum. Since
$\dot g_t=(\bar v_1^t-\bar v_2^t)\cdot\nabla V_a(Y_1-Y_2)$, conditioning on the first path and using symmetry gives
\begin{align}
 \E|\dot g_t|^2
 &\le 4\E\left[|\bar v_1^t|^2\int|\K_a(Y_1(t)-y)|^2\rho_\nu^t(y)\dd y\right]\notag\\
 &\le C\E|\bar v_1^t|^2\left(1+\|\rho_\nu^t\|_\infty
 \int_0^1\frac{r^{\mathsf d-1}}{(a+r)^{2\mathsf d-2}}\dd r\right)
 \le C_T\kappa_a .
\end{align}
For the last inequality, we split at $a$ and use $a^{2-\mathsf d}+\int_a^1r^{1-\mathsf d}\dd r\le C\kappa_a$.
Fubini now permits centering under the time integral. The two conditional expectations commute and are orthogonal projections in $L^2$. Hence,
\begin{equation}
 \dot g_t^\circ=(1-\E_1)(1-\E_2)\dot g_t,\qquad
 \|\dot g_t^\circ\|_2\le\|\dot g_t\|_2 .
\end{equation}
For distinct indices $i,j,k$, independence conditional on the entire path $Y_i$ gives
\begin{equation}
 \E[\dot g_t^\circ(Y_i,Y_j)\dot g_t^\circ(Y_i,Y_k)\mid Y_i]
 =\E[\dot g_t^\circ(Y_i,Y_j)\mid Y_i]\,
   \E[\dot g_t^\circ(Y_i,Y_k)\mid Y_i]=0 .
\end{equation}
Disjoint pairs are independent. Thus,
\begin{equation}
 \E|\dot Z_t|^2=\frac4{N^4}\binom N2\E|\dot g_t^\circ|^2\le C_T\kappa_a/N^2 .
\end{equation}
Since $Z_t=Z_0+\int_0^t\dot Z_s\dd s$, we can bound the time integral by the integral of~$|\dot Z_s|$ over the whole interval before taking the supremum. In particular, we may use $\E Z_0=0$ without estimating the absolute value of the initial term. Indeed,
\begin{align}
 \E\sup_{t\le T}\|I_a(t)\|_2^2
 &\le C_T\kappa_a/N+c_{\mathsf d}\E Z_0+c_{\mathsf d}\int_0^T\E|\dot Z_t|\dd t\notag\\
 &\le C_T(\kappa_a+\sqrt{\kappa_a})/N\le C'_T\kappa_a/N .
\end{align}
\end{proof}

\Needspace{12\baselineskip}
\begin{remark}[The two laws]\label{rem:tracking-laws}
We use the singular interaction and the twofold convolution in Section~\ref{sec:hierarchy}. Let $\mathcal A$ denote the event in Lemma~\ref{lem:planar-integrated-hierarchy} in dimension two and $\mathcal A_N$ from~\eqref{eq:three-dimensional-row-event} in dimension three. We fix the row threshold $M_0$ as in that lemma or Lemma~\ref{lem:three-dimensional-exceptions}, respectively. Since for $0<a\le1$,
\begin{equation}
 \mathsf g_a(x)\le
 \begin{cases}
 \log_+(1/|x|)&\mathsf d=2,\\
 |x|^{-1}&\mathsf d=3 ,
 \end{cases}
\end{equation}
the initial law under $Q=P_N(\cdot\mid\mathcal A)$ satisfies \textup{(I2)} for all large $N$. We will repeatedly use
\begin{equation}\label{eq:conditioned-reference}
 \E_Q X=\frac{\E_{P_N}[\1_{\mathcal A} X]}{P_N(\mathcal A)}\le2\E_{P_N}X\qquad (X\ge0).
\end{equation}
In particular, we first estimate functions of independent reference paths under $P_N$. For the auxiliary paths, we use Proposition~\ref{prop:hierarchy} under $Q$.

We fix $C_0=1$ in Proposition~\ref{prop:hierarchy}. Throughout these estimates,
\begin{equation}
 q=\max(2\mathsf d,\lceil L_N\rceil),\qquad q'=\frac q{q-1}.
\end{equation}
The constants below may depend on $M_0$, chosen in terms of the data.
\end{remark}

We keep the terminal time $H$ free so that we can shorten the observation interval later on. We fix $C_*\ge1$ as large as required in Proposition~\ref{prop:general-field-concentration}. We choose $\Gamma\ge1$ dominating both constants denoted by $C_T$ in~\eqref{eq:general-concentration}. By Corollary~\ref{cor:field-agreement}, we can do so before choosing $H,B,D$.

\Needspace{12\baselineskip}
\begin{lemma}[Agreement and occupation of the two configurations]\label{lem:tracking-agreement}
For every $D>0$, there exists $A_D\ge1$ such that for each fixed $A\ge A_D$ the following holds for all $N\ge N_0(A,D,T,\mathsf d,\text{data})$. We set $a=(AL_N/N)^{1/\mathsf d}$. Suppose $0<H\le T$, $0<B\le1$, $\nu\in\mathcal N\cap(0,1]$ and
\begin{subequations}\label{eq:tracking-admissibility}
\begin{gather}
 \frac{qa^2H}{\nu}\le\epsilon_0,\qquad \frac{qB^2H}{\nu}\le1,\qquad
 r\ge C_*a[1+H^2\log(2/a)],\\
 \Gamma r\exp\big(\Gamma(H^2\log(2/a))^{1/3}\big)<B ,
\end{gather}
\end{subequations}
where $\epsilon_0$ is as in Proposition~\ref{prop:hierarchy} for $C_0=1$. In the plane, suppose also $r\ge a\sqrt{\log(2/a)}$.
Then there exists an event $G_H$ with $Q(G_H^c)\le C_{D,T}N^{-D}$ on which, for all $0\le t\le H$,
\begin{align}
 \widetilde Z_N^t&=Z_N^t,\qquad \mathsf H^{\loc}_{a,N}(t)\le C_T,\qquad
 \max_i|\bar v_i^t|\le C_{D,T}\sqrt{L_N},\\
 \sup_y\big(\mu_{\widetilde X(t)}(B_a(y))+\mu_{Y(t)}(B_a(y))\big)&\le C_Ta^{\mathsf d} .
\end{align}
The constants and $N_0$ are uniform in $H,B,\nu,r$.
\end{lemma}
\begin{proof}
We take $\varepsilon=a$ in Proposition~\ref{prop:general-field-concentration}. By Remark~\ref{rem:rates-concentration}, the exponent in~\eqref{eq:general-concentration-three-rates} is $I=Na^{\mathsf d}=AL_N$ in either dimension. Thus, for $A\ge1$,
\begin{equation}
 Q(\mathcal G^c)\le C_T N^{C_1}e^{-cAL_N}\le C_T N^{C_1-cA}.
\end{equation}
On $\mathcal G$, we have the energy and occupation bounds for $\widetilde X$. By Corollary~\ref{cor:field-agreement}, we obtain agreement on $[0,H]$.

The other occupation bound in~\eqref{eq:general-concentration-occupation} is for the transition laws started at the current auxiliary phases. We still need to count the reference particles themselves. Under $P_N$,
\begin{align}
 \sup_{t\le T}|\bar v_i^t|
 &\le|v_i^\circ|+T\|E_\nu\|_\infty+\sqrt{2\nu}\sup_{t\le T}|W_i(t)|,\\
 P_N\Big(\max_i\sup_{t\le T}|\bar v_i^t|>u\Big)&\le C_T N e^{-c_Tu^2}
\end{align}
for large $u$, by~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Brownian reflection. We choose $u=C_{D,T}\sqrt{L_N}$ to make this bound at most~$N^{-D}$.

We choose a mesh of $[0,T]$ with spacing at most $a/(2u)$ and at most $2+2Tu/a$ points. At a mesh time $t_j$, condition on $Y_i(t_j)=y$. The number $n_{ij}$ of other labels within $4a$ of this particle has the binomial law with parameters $N-1$ and
\begin{equation}
 \pi_j(y)=\int_{B_{4a}(y)}\rho_\nu^{t_j}(x)\dd x\le C_Ta^{\mathsf d} .
\end{equation}
We choose $M$ so that $c_{\rm occ}:=M-(\ee-1)C_T>0$, with $C_T$ as in the bound for $\pi_j$. This choice is independent of $A,D$. By the exponential Markov inequality,
\begin{align}
 P_N(n_{ij}>MNa^{\mathsf d}\mid Y_i(t_j)=y)
 &\le e^{-MNa^{\mathsf d}}(1+(\ee-1)\pi_j(y))^{N-1}\notag\\
 &\le \exp\big(-MNa^{\mathsf d}+(\ee-1)NC_Ta^{\mathsf d}\big)
 =e^{-c_{\rm occ}AL_N}.
\end{align}
Since $a\ge N^{-1/\mathsf d}$, $\mathsf d\ge2$, and $\sqrt{L_N}\le C\sqrt N$, summing over the particle labels and mesh points and using~\eqref{eq:conditioned-reference} gives
\begin{align}
 Q\big(\exists i,j:\ n_{ij}>MNa^{\mathsf d}\big)
 &\le 2N(2+2Tu/a)e^{-c_{\rm occ}AL_N}\notag\\
 &\le C_{D,T} N^{1+1/\mathsf d-c_{\rm occ}A}\sqrt{L_N}
 \le C'_{D,T}N^{2-c_{\rm occ}A}.
\end{align}
We may therefore take
\begin{equation}
 A_D=\max\left\{1,\frac{C_1+D}{c},\frac{2+D}{c_{\rm occ}}\right\}.
\end{equation}
For every $A\ge A_D$, both exponents $C_1-cA$ and $2-c_{\rm occ}A$ are at most $-D$.

On the speed event, each position moves at most $a/2$ between checks. If $Y_i(t),Y_k(t)\in B_a(y)$ and $t_j$ is the preceding mesh point, then
\begin{equation}
 |Y_i(t_j)-Y_k(t_j)|\le a/2+2a+a/2=3a .
\end{equation}
We take $G_H$ to be the intersection of $\mathcal G$ with the two reference events just obtained. The union bound and~\eqref{eq:conditioned-reference} give
\begin{align}
 Q(G_H^c)
 &\le Q(\mathcal G^c)+2P_N\Big(\max_i\sup_{t\le T}|\bar v_i^t|>u\Big)
   +Q\big(\exists i,j:\ n_{ij}>MNa^{\mathsf d}\big)\notag\\
 &\le C_{D,T}N^{-D}.
\end{align}
On $G_H$, each occupied ball contains a particle with label~$i$ and at most $n_{ij}$ other labels, whence
\begin{equation}
 \sup_{t\le H}\sup_y\mu_{Y(t)}(B_a(y))
 \le\frac{1+MNa^{\mathsf d}}N\le(1+M)a^{\mathsf d}.\qedhere
\end{equation}
\end{proof}

\Needspace{12\baselineskip}
\begin{lemma}[Choice of parameters on a fixed interval]\label{rem:tracking-parameters}
There are $C_{\rm rad},L_*,L_0>0$ depending only on the data, $\mathsf d,T$, with $L_0>2$, such that the following holds. Given $D>0$ and fixed $A\ge A_D$, set $H=T$ and
\begin{equation}\label{eq:common-tracking-scales}
 a=(AL_N/N)^{1/\mathsf d},\qquad r=C_{\rm rad}aL_N,\qquad B=r\exp(L_*L_N^{1/3}) .
\end{equation}
For all sufficiently large $N$ and every $\nu\in\mathcal N$ satisfying $N^{-2/\mathsf d}\exp(L_0L_N^{1/3})\le\nu\le1$, these parameters satisfy all the conditions of Lemma~\ref{lem:tracking-agreement}.
\end{lemma}
\begin{proof}
We take
\begin{align}
 C_{\rm rad}&=\max\{C_*(1+2T^2),\sqrt2\},\\
 L_*&=1+\log\Gamma+\Gamma(2T^2)^{1/3},\qquad L_0=2L_*+3.
\end{align}
For $AL_N\le N$ and $A\ge1$, we have
\begin{align}
 \log(2/a)&=\log 2+\tfrac1{\mathsf d}\log(N/(AL_N))\le2L_N,\\
 C_*a[1+T^2\log(2/a)]&\le C_*(1+2T^2)aL_N\le r,\qquad
 a\sqrt{\log(2/a)}\le a\sqrt{2L_N}\le r.
\end{align}
Since $L_N\ge1$, the strict inequality in~\eqref{eq:tracking-admissibility} follows from
\begin{align}
 \Gamma r\exp\big(\Gamma(T^2\log(2/a))^{1/3}\big)
 &\le r\exp\big((\log\Gamma+\Gamma(2T^2)^{1/3})L_N^{1/3}\big)\notag\\
 &= B\exp(-L_N^{1/3})<B .
\end{align}
We can now fix $D$ and $A$. Since $q\le6L_N$, $a\le B$, and $2L_*-L_0=-3$,
\begin{align}
 B&=C_{\rm rad} A^{1/\mathsf d}N^{-1/\mathsf d}L_N^{1+1/\mathsf d}\exp(L_*L_N^{1/3})\longrightarrow0,\\
 \frac{qa^2T}{\nu}\le\frac{qB^2T}{\nu}
 &\le 6T C_{\rm rad}^2 A^{2/\mathsf d}L_N^{3+2/\mathsf d}\exp(-3L_N^{1/3})\longrightarrow0 .
\end{align}
Thus, we may choose $D$ as a function of the moment order $p$. Only the threshold on $N$ in these limits depends on the subsequent choice of $A$.
\end{proof}
We write $G=G_T$ when $H=T$.
\subsubsection*{Joint laws of the positions}
For estimates up to time $H$, we assume the hypotheses of Lemma~\ref{lem:tracking-agreement}. We set $w(x)=c_m\la x\ra^{-m}$, with $\int w=1$ and $m$ as in Assumption~\ref{ass:reference}.

\begin{lemma}[Spatial marginals under the conditioned law]\label{lem:tracking-position-laws}
For $P=\widetilde X(t)$ or $Y(t)$, $0\le t\le H$, $1\le k\le N$, distinct labels $i_1,\ldots,i_k$ and every nonnegative measurable $g$,
\begin{equation}\label{joint}
 \E_Q[g(P_{i_1},\ldots,P_{i_k})]\le C_T^k\|g\|_{L^{q'}(w^{\otimes k})}.
\end{equation}
Here, $C_T\ge1$ is independent of $k,N,t,H$.
\end{lemma}
\begin{proof}
We take $\Phi$ in~\eqref{eq:product-observables} to depend only on the positions. Integration in the velocities gives
\begin{align}
 \E_Q g(\widetilde x_{i_1}^t,\ldots,\widetilde x_{i_k}^t)
 &\le C_T^k\left(c_m^{-1}\int_{\R^{\mathsf d}}\ee^{-\lambda_*|v|^2}\dd v\right)^{k/q'}
 \|g\|_{L^{q'}(w^{\otimes k})}.
\end{align}
For the references, we use~\eqref{eq:conditioned-reference} and independence under $P_N$ to obtain
\begin{equation}
 \E_Q[g(Y_{i_1},\ldots,Y_{i_k})]\le2\int g\,(\rho_\nu^t)^{\otimes k}
 \le2 C_T^k\int g\,w^{\otimes k}
 \le(2C_T)^k\|g\|_{L^{q'}(w^{\otimes k})} .
\end{equation}
Increasing the constant per label proves~\eqref{joint} for both configurations.
\end{proof}

\subsubsection*{The local force on one particle and its average over all particles}
We need two estimates for the same sum. For the force on a given particle, only the pairs incident to its label occur. When we average over all particles, the number of pairs increases from $N-1$ to $\binom N2$. We keep track of this number because it determines how far we can decrease the radius.

\Needspace{13\baselineskip}
\begin{lemma}[A sum over pairs]\label{lem:finite-rank-positive-force-moment}
Suppose $(x_i)_{i=1}^N$ satisfies~\eqref{joint} for $2\le k\le\min(4,N)$ with $w$ a bounded probability density and $q\ge L_N$. Let $\mathcal E$ be a nonempty deterministic set of unordered pairs of distinct labels and $M=|\mathcal E|$. We set
\begin{equation}
 N^{-2/\mathsf d}\le b\le1,\qquad h_b(z)=|z|^{1-\mathsf d}\1_{\{0<|z|\le b\}},\qquad
 X_{\{i,j\}}=h_b(x_i-x_j),
\end{equation}
with $h_b(0)=0$. For $1\le p<\mathsf d/(\mathsf d-1)$ and all sufficiently large $N$,
\begin{equation}\label{eq:set-pair-moment}
 \E_Q\left(\frac1M\sum_{e\in\mathcal E}X_e\right)^p
 \le C_{p,T} b^p\left[1+(Mb^{\mathsf d})^{1-p}\right].
\end{equation}
The threshold and the bound are uniform in $b,\mathcal E$ for fixed $p,\mathsf d,\|w\|_\infty$ and a fixed constant in~\eqref{joint}. If every two pairs meet, marginals of order at most three suffice.
\end{lemma}
\begin{proof}
For $u=1,p$, we take $N$ large enough that
\begin{equation}
 \mathsf d-uq'(\mathsf d-1)\ge\tfrac12\big(\mathsf d-p(\mathsf d-1)\big)>0 .
\end{equation}
Since $b^{-\mathsf d/q}\le N^{2/q}\le\ee^2$, polar coordinates give
\begin{align}
 \sup_x\left(\int h_b(x-y)^{uq'}w(y)\dd y\right)^{1/q'}
 &\le\left(\frac{\|w\|_\infty|\mathbb S^{\mathsf d-1}|}
 {\mathsf d-uq'(\mathsf d-1)}\right)^{1/q'}b^{\mathsf d/q'-u(\mathsf d-1)}\notag\\
 &\le C_{p,T} b^{\mathsf d-u(\mathsf d-1)}.
\end{align}
Taking $u=p$ in this estimate and using~\eqref{joint} for the two labels of $e$, we get
\begin{equation}
 \E_Q X_e^p\le C_T^2
 \left(\iint h_b(x-y)^{pq'}w(x)w(y)\dd x\dd y\right)^{1/q'}
 \le C_{p,T}b^{\mathsf d-p(\mathsf d-1)} .
\end{equation}

For two distinct pairs, there are only two possibilities up to relabeling. We set
\begin{equation}
 B_b(x)=\int h_b(x-y)^{q'}w(y)\dd y.
\end{equation}
If the pairs meet, we integrate the two unshared variables at fixed $x_1$. If they are disjoint, integrate separately in the two pairs. By~\eqref{joint} and the preceding estimate at $u=1$,
\begin{align}
 \E_Q[X_{\{1,2\}}X_{\{1,3\}}]
 &\le C_T^3\left(\int B_b(x)^2w(x)\dd x\right)^{1/q'}\le C'_T b^2,\\
 \E_Q[X_{\{1,2\}}X_{\{3,4\}}]
 &\le C_T^4\left(\int B_b(x)w(x)\dd x\right)^{2/q'}\le C'_T b^2 .
\end{align}
In each case, we applied~\eqref{joint} once. It is the product weight on the right that allowed the separate integrations.

For the squares, there is no unshared variable to integrate out. The preceding argument fails, since
\begin{equation}
 \int_{\R^{\mathsf d}}h_b(z)^2\dd z
 =|\mathbb S^{\mathsf d-1}|\int_0^b r^{1-\mathsf d}\dd r=\infty .
\end{equation}
We therefore separate them from the mixed products \emph{before} taking expectations. By subadditivity at exponent $p/2<1$ and Jensen's inequality,
\begin{align}
 \E_Q\left(\sum_e X_e\right)^p
 &=\E_Q\left(\sum_e X_e^2+\sum_{e\ne f}X_eX_f\right)^{p/2}\notag\\
 &\le\sum_e\E_Q X_e^p+
 \left(\sum_{e\ne f}\E_Q[X_eX_f]\right)^{p/2}\notag\\
 &\le C_{p,T}\left(Mb^{\mathsf d-p(\mathsf d-1)}+M^p b^p\right).
 \label{eq:positive-sum-fractional}
\end{align}
Dividing by $M^p$, we obtain~\eqref{eq:set-pair-moment} since
\begin{equation}
 M^{1-p}b^{\mathsf d-p(\mathsf d-1)}
 =b^p M^{1-p}b^{\mathsf d(1-p)}
 =b^p(Mb^{\mathsf d})^{1-p}.\qedhere
\end{equation}
\end{proof}

\Needspace{13\baselineskip}
\begin{corollary}[One label and all pairs]\label{cor:positive-force-rows}
Under the hypotheses of Lemma~\ref{lem:finite-rank-positive-force-moment}, for $0<p<\mathsf d/(\mathsf d-1)$ and all sufficiently large $N$,
\begin{align}
 \sup_i\left\|\frac1N\sum_{j\ne i} h_b(x_i-x_j)\right\|_{L^p(Q)}
 &\le C_{p,T} b &&(N^{-1/\mathsf d}\le b\le1),\label{eq:single-positive-row}\\
 \left\|\frac1{N^2}\sum_{i\ne j}h(x_i-x_j)\right\|_{L^p(Q)}
 &\le C_{p,T} b &&(N^{-2/\mathsf d}\le b\le1),\label{eq:finite-rank-positive-force-moment}
\end{align}
where $0\le h\le h_b$ is measurable. For $h\le C h_b$, the last bound is multiplied by $C$.
\end{corollary}
\begin{proof}
For the first estimate, we take $\mathcal E=\{\{i,j\}:j\ne i\}$, and for the second, we take all unordered pairs. In the respective ranges,
\begin{align}
 M=N-1&\quad\Longrightarrow\quad Mb^{\mathsf d}\ge (N-1)/N\ge1/2,\\
 M=\tbinom N2&\quad\Longrightarrow\quad Mb^{\mathsf d}\ge (N-1)/(2N)\ge1/4 .
\end{align}
In the first case, the normalization is
\begin{equation}
 \frac1N\sum_{j\ne i}h_b(x_i-x_j)=\frac MN\left(\frac1M\sum_{e\in\mathcal E}X_e\right).
\end{equation}
In the second case, two distinct ordered pairs $(i,j)$ and $(j,i)$ involve the same two labels. Their product need not be integrable. Indeed, for $h=h_b$, we recover the square just excluded from the mixed products,
\begin{equation}
 h_b(x_i-x_j)h_b(x_j-x_i)=X_{\{i,j\}}^2 .
\end{equation}
We first group the two orientations. Since $h$ need not be even, we use $h\le h_b$ on each of them,
\begin{align}
 \frac1{N^2}\sum_{i\ne j}h(x_i-x_j)
 &=\frac1{N^2}\sum_{i<j}\big(h(x_i-x_j)+h(x_j-x_i)\big)\notag\\
 &\le\frac{2M}{N^2}\left(\frac1M\sum_{e\in\mathcal E}X_e\right).
\end{align}
Both prefactors are at most one. For $p\ge1$, both estimates now follow from~\eqref{eq:set-pair-moment}, and the case $p=1$ implies the smaller orders.
\end{proof}

\Needspace{11\baselineskip}
\begin{remark}[Sharpness of the two radii]\label{rem:pair-radii}
For $1<p<\mathsf d/(\mathsf d-1)$, the radii in~\eqref{eq:single-positive-row} and~\eqref{eq:finite-rank-positive-force-moment} are optimal up to constants. To see this, take independent positions with common bounded probability density $\rho$. Then~\eqref{joint} holds with $w=\rho$ and $C_T=1$. For an unordered pair $e=\{i,j\}$, the density of $x_i-x_j$ is
\begin{equation}
 C_\rho(z)=\int_{\R^{\mathsf d}}\rho(x)\rho(x-z)\dd x .
\end{equation}
Since $\rho\in L^1\cap L^\infty\subset L^2$, continuity of translations in $L^2$ gives
\begin{equation}
 |C_\rho(z)-\|\rho\|_2^2|
 \le\|\rho\|_2\|\rho(\cdot-z)-\rho\|_2\xrightarrow[z\to0]{}0 .
\end{equation}
We choose $0<\delta\le1$ such that $C_\rho\ge\|\rho\|_2^2/2$ on $B_\delta$. Allow now any $0<b\le1$. For $u=1,p$,
\begin{align}
 \E X_e^u
 &=\int_{0<|z|\le b}|z|^{-u(\mathsf d-1)}C_\rho(z)\dd z\notag\\
 &\ge\frac{\|\rho\|_2^2}2|\mathbb S^{\mathsf d-1}|
   \int_0^{\delta b}r^{\mathsf d-1-u(\mathsf d-1)}\dd r\notag\\
 &=\frac{\|\rho\|_2^2|\mathbb S^{\mathsf d-1}|}{2(\mathsf d-u(\mathsf d-1))}
   (\delta b)^{\mathsf d-u(\mathsf d-1)} .
\end{align}
For any $M$ distinct unordered pairs, Jensen's inequality and $(\sum_e X_e)^p\ge\sum_e X_e^p$ give the two lower bounds
\begin{align}
 \E\left[\left(\frac1M\sum_e X_e\right)^p\right]
 &\ge\max\left\{\left(\frac1M\sum_e\E X_e\right)^p,
         \frac1{M^p}\sum_e\E X_e^p\right\}\notag\\
 &\ge c_{p,\rho,\mathsf d}\,b^p\max\{1,(Mb^{\mathsf d})^{1-p}\}.
\end{align}
This matches~\eqref{eq:set-pair-moment} in its range. In particular, for $p>1$,
\begin{equation}
 \left\|\frac1M\sum_e X_e\right\|_p\le Cb
 \quad\Longrightarrow\quad
 (Mb^{\mathsf d})^{1-p}\le\frac{C^p}{c_{p,\rho,\mathsf d}}
 \quad\Longrightarrow\quad Mb^{\mathsf d}\ge c'>0 .
\end{equation}
We take $h=h_b$ in~\eqref{eq:finite-rank-positive-force-moment}. The normalizations in the two estimates of Corollary~\ref{cor:positive-force-rows} differ from $1/M$ by the same factor,
\begin{equation}
 \frac{N-1}N=\frac{2\binom N2}{N^2}\ge\frac12 .
\end{equation}
Thus, a uniform bound by $Cb$ requires, respectively,
\begin{align}
 (N-1)b^{\mathsf d}\ge c&\quad\Longrightarrow\quad b\ge c'N^{-1/\mathsf d}
 &&\text{for one label},\\
 \tbinom N2 b^{\mathsf d}\ge c&\quad\Longrightarrow\quad b\ge c'N^{-2/\mathsf d}
 &&\text{for all pairs}.
\end{align}
The restriction $p>1$ is essential to this argument. At $p=1$, the bracket in~\eqref{eq:set-pair-moment} equals two whatever the value of $Mb^{\mathsf d}$.
\end{remark}

For the auxiliary positions, we write
\begin{align}
 F_i^{\loc}(t)&=\frac1N\sum_{j\ne i}\K_{\loc,a}(\widetilde x_i^t-\widetilde x_j^t),&
 \Pi_{r_0}(t)&=\frac1{N^2}\sum_{i\ne j}h_{r_0}(\widetilde x_i^t-\widetilde x_j^t).
\end{align}
By~\eqref{eq:shell},
\begin{equation}
 |F_i^{\loc}(t)|\le\frac1N\sum_{j\ne i} h_a(\widetilde x_i^t-\widetilde x_j^t),
 \qquad \|F^{\loc}(t)\|_{\ell^1_i}\le\Pi_a(t).
\end{equation}
Thus, for $1\le p<\mathsf d/(\mathsf d-1)$, Lemma~\ref{lem:tracking-position-laws} and~\eqref{eq:single-positive-row} give
\begin{equation}\label{eq:direct-local-row}
 \sup_{t\le H}\E_Q\|F^{\loc}(t)\|_{\ell^p_i}^p
 =\sup_{t\le H}\frac1N\sum_i \E_Q|F_i^{\loc}(t)|^p\le C_{p,T}a^p .
\end{equation}
This estimate holds on the entire conditioned space. Agreement is needed only when we replace $\widetilde X$ by $X$.

\subsubsection*{Time averages of the local force}
We shall need $\Pi_{r_0}$ both at $r_0=a$ and at $r_0=N^{-1/3}$ in three dimensions.
For the supremum over time, we would lose a logarithm if we used this moment bound on the entire kernel. Indeed, for any $F\ge0$,
\begin{equation}\label{eq:positive-time-averaging}
 \sup_{h_0\le h\le H}\frac1h\int_0^h F(t)\dd t
 \le\int_0^H\frac{F(t)}{\max(t,h_0)}\dd t,\qquad
 \int_0^H\frac{\dd t}{\max(t,h_0)}=1+\log(H/h_0).
\end{equation}
We can afford this loss on a ball of radius $r_0/L_N$. Outside the ball, we will use a moment of order $L_N$.

\begin{lemma}[Time averages of the local force]\label{lem:time-averages}
Suppose~\eqref{joint} holds for $\widetilde X(t)$ at every $t\le H$ with the same constants at each time. Let $K>0$, $1\le p<\mathsf d/(\mathsf d-1)$,
$N^{-1/\mathsf d}\le r_0\le a$ and $N^{-K}\le h_0\le H\le T$. For all sufficiently large $N$,
\begin{equation}\label{eq:positive-prefix}
 \left\|\sup_{h_0\le h\le H}\frac1h\int_0^h \Pi_{r_0}(t)\dd t\right\|_{L^p(Q)}\le C_{p,K,T}r_0 .
\end{equation}
\end{lemma}
\begin{proof}
We set $b=r_0/L_N$, $k=\lceil L_N\rceil$. We split $h=h_{r_0}$ as
\begin{equation}
 h^{\rm cap}(x)=h(x)\wedge b^{1-\mathsf d},\qquad
 0\le h^{\rm near}(x)=h(x)-h^{\rm cap}(x)\le h_b(x) .
\end{equation}
We write $\Pi^{\rm cap}$ and $\Pi^{\rm near}$ for the corresponding averages over ordered pairs, each with normalization $N^{-2}$. Thus, $\Pi_{r_0}=\Pi^{\rm cap}+\Pi^{\rm near}$.
\par\smallskip
\emph{The capped kernel.}
For $h_{ij}^{\rm cap}=h^{\rm cap}(\widetilde x_i^t-\widetilde x_j^t)$, we have
\begin{equation}
 \E_Q[(\Pi^{\rm cap}(t))^k]
 =\frac1{N^{2k}}\sum_{\substack{(i_1,j_1),\ldots,(i_k,j_k)\\i_u\ne j_u,\ 1\le u\le k}}
 \E_Q\prod_{u=1}^k h^{\rm cap}_{i_u j_u}.
\end{equation}
\emph{The contribution of one list.}
We fix one of the lists in the sum and let $I$ be the set of its labels. We mark the places at which at least one label occurs for the first time. More precisely, set
\begin{equation}
 I_0=\varnothing,\qquad I_u=\bigcup_{v=1}^u\{i_v,j_v\},\qquad
 \{u_1<\cdots<u_j\}=\{1\le u\le k:I_u\ne I_{u-1}\}.
\end{equation}
Thus, $I=I_k$ and $|I|\le\min(N,2k)$. At the $k-j$ unmarked places, use the cap $b^{1-\mathsf d}$. At the marked places, use $h^{\rm cap}\le h$. For $0\le s\le j$, write
\begin{equation}
 \mathcal I_s=\int_{(\R^{\mathsf d})^I}
 \prod_{\lambda=1}^s h(y_{i_{u_\lambda}}-y_{j_{u_\lambda}})^{q'}
 \prod_{\alpha\in I} w(y_\alpha)\dd y_\alpha,\qquad \mathcal I_0=1 .
\end{equation}
Applying~\eqref{joint} to the $|I|$ distinct labels, we obtain
\begin{align}
 \E_Q\prod_{u=1}^k h^{\rm cap}_{i_u j_u}
 &\le b^{(1-\mathsf d)(k-j)}
 \E_Q\prod_{\lambda=1}^j h(\widetilde x_{i_{u_\lambda}}^t-\widetilde x_{j_{u_\lambda}}^t)\notag\\
 &\le b^{(1-\mathsf d)(k-j)} C_T^{|I|}\mathcal I_j^{1/q'} .
\end{align}

We integrate in reverse order. For $s\ge1$, choose $\alpha\in I_{u_s}\setminus I_{u_s-1}$ and let $\beta$ be the other label in the pair at $u_s$. Only the last kernel in $\mathcal I_s$ involves $y_\alpha$. Uniformly in $y_\beta$,
\begin{align}
 \left(\int h(y_\alpha-y_\beta)^{q'}w(y_\alpha)\dd y_\alpha\right)^{1/q'}
 &\le\left(\|w\|_\infty|\mathbb S^{\mathsf d-1}|
 \frac{r_0^{\mathsf d-(\mathsf d-1)q'}}{\mathsf d-(\mathsf d-1)q'}\right)^{1/q'}\notag\\
 &\le C_T r_0^{1-\mathsf d/q}
 \le C'_T r_0 .
\end{align}
Here, $r_0^{-\mathsf d/q}\le N^{1/q}\le\ee$. The unused variable $y_\alpha$ in $\mathcal I_{s-1}$ integrates to one. If both labels are new, the same holds for $y_\beta$. Consequently,
\begin{equation}
 \mathcal I_s\le(C'_T r_0)^{q'}\mathcal I_{s-1},\qquad
 \mathcal I_j^{1/q'}\le(C'_T r_0)^j .
\end{equation}

\emph{Counting the lists.}
We choose the $j$ marked places. At each such place, there are at most $N^2$ ordered pairs. At every other place, both entries must be chosen from the at most $2k$ labels already seen. Hence,
\begin{equation}
 \#\{\text{lists with $j$ marks}\}\le\binom kj N^{2j}(2k)^{2(k-j)} .
\end{equation}
Multiplying by the bound for one list and inserting the normalization, we obtain
\begin{align}
 \E_Q[(\Pi^{\rm cap}(t))^k]
 &\le \frac{C_T^{2k}}{N^{2k}}\sum_{j=0}^k\binom kj
 N^{2j}(2k)^{2(k-j)}b^{(1-\mathsf d)(k-j)}(C'_Tr_0)^j\notag\\
 &= C_T^{2k}\left(C'_Tr_0+\frac{(2k)^2 b^{1-\mathsf d}}{N^2}\right)^k .
\end{align}
Since $r_0^{\mathsf d}\ge1/N$,
\begin{equation}
 \frac{k^2b^{1-\mathsf d}}{N^2r_0}=\frac{k^2L_N^{\mathsf d-1}}{N^2r_0^{\mathsf d}}
 \le C\frac{L_N^{\mathsf d+1}}N.
\end{equation}
Thus, $\sup_{t\le H}\|\Pi^{\rm cap}(t)\|_{L^k(Q)}\le Cr_0$. Applying H\"older's inequality in time, we obtain, simultaneously for every $h\ge h_0$ up to $H$,
\begin{equation}
 \frac1h\int_0^h \Pi^{\rm cap}(t)\dd t
 \le h^{-1/k}\left(\int_0^h \Pi^{\rm cap}(t)^k\dd t\right)^{1/k}
 \le h_0^{-1/k}\left(\int_0^H \Pi^{\rm cap}(t)^k\dd t\right)^{1/k}.
\end{equation}
Consequently, since $p\le k$ and $N^{K/k}\le\ee^K$,
\begin{equation}
 \left\|\sup_{h_0\le h\le H}\frac1h\int_0^h \Pi^{\rm cap}(t)\dd t\right\|_{L^p(Q)}
 \le h_0^{-1/k}\left(\int_0^H\E_Q[(\Pi^{\rm cap}(t))^k]\dd t\right)^{1/k}
 \le C_T\ee^K r_0 .
\end{equation}

\emph{The excess.}
Here, we use the average over all pairs. For example, when $\mathsf d=3$ and $r_0=N^{-1/3}$, the radius $b=r_0/L_N$ satisfies
\begin{equation}
 (Nb^3)^{1/p-1}=L_N^{3(1-1/p)},\qquad N^2b^3=N/L_N^3\longrightarrow\infty .
\end{equation}
Thus, for $p>1$ a bound on a single row of $h_b$ would in general lose a power of $L_N$ by Remark~\ref{rem:pair-radii}. In either dimension and for every $r_0$ under consideration,
\begin{equation}
 b\ge N^{-1/\mathsf d}/L_N\ge N^{-2/\mathsf d}
 \qquad\text{for all sufficiently large }N .
\end{equation}
Applying~\eqref{eq:finite-rank-positive-force-moment} to $h^{\rm near}$ and using~\eqref{eq:positive-time-averaging}, we get
\begin{align}
 \left\|\sup_{h_0\le h\le H}\frac1h\int_0^h \Pi^{\rm near}(t)\dd t\right\|_{L^p(Q)}
 &\le\int_0^H\frac{\|\Pi^{\rm near}(t)\|_{L^p(Q)}}{\max(t,h_0)}\dd t\notag\\
 &\le C_{p,T} b(1+\log(H/h_0))\le C_{p,K,T}r_0 .
\end{align}
Adding the two bounds proves~\eqref{eq:positive-prefix}.
\end{proof}

\Needspace{13\baselineskip}
\begin{proposition}[Comparison at a common radius]\label{prop:common-radius}
Let $1<p<\mathsf d/(\mathsf d-1)$, $K,D>0$, and $A\ge A_D$. Assume the hypotheses of Lemma~\ref{lem:tracking-agreement}, including the extra lower bound on $r$ in the plane. For all sufficiently large $N$ and $N^{-K}\le h_0\le H$,
\begin{equation}\label{eq:direct-good-tracking}
 \left\|\1_{G_H}\sup_{h_0\le h\le H}\frac{D_N(h)}h\right\|_{L^p(Q)}
 \le C_{p,K,T}\left(a^2+\sqrt{\kappa_a/N}+a\right)\le C'_{p,K,T}a .
\end{equation}
The constants and threshold on $N$ are uniform in $H,h_0,B,\nu,r$ for fixed $p,K,D,A$ and data.
\end{proposition}
\begin{proof}
On $G_H$, we have $\widetilde X(t)=X(t)$ for all $t\le H$. For $P=\widetilde X(t),Y(t)$, we obtain by Lemma~\ref{lem:tracking-agreement}
\begin{equation}
 \|\phi_a*\mu_P\|_\infty
 \le a^{-\mathsf d}\|\phi\|_\infty\sup_y\mu_P(B_a(y))\le C_T .
\end{equation}
Thus, Lemma~\ref{lem:transport-occupied} and~\eqref{eq:reference-bias} bound the smooth part in~\eqref{eq:smooth-error-split} by
\begin{equation}
 \|L(t)-F^{\loc}(t)\|_{\ell^p_i}
 \le C_{p,T}\big(\|\widetilde X(t)-Y(t)\|_{\ell^p_i}+\|I_a(t)\|_2+a^2\big).
\end{equation}
Since $\|F^{\loc}\|_{\ell^1_i}\le \Pi_a$, we take
\begin{equation}
 \mathcal S(t)=\|I_a(t)\|_2+a^2,\qquad R_p(t)=\|F^{\loc}(t)\|_{\ell^p_i},\qquad R_1(t)=\Pi_a(t)
\end{equation}
in~\eqref{eq:tracking-mean-label}. We first estimate the sampling term. By~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference},
\begin{align}
 \sup_{t\le T}\E_{P_N}|\bar v_i^t|^2
 &\le3\E|v_i^\circ|^2+3T^2\|E_\nu\|_\infty^2+6\mathsf d T\le C_T,\\
 \E_{P_N}\log\la x_i^\circ\ra
 &\le C\int_{\R^{\mathsf d}}\la x\ra^{-m}\log\la x\ra\dd x<\infty
 \qquad(m>\mathsf d).
\end{align}
The reference paths are independent under $P_N$. Applying Lemma~\ref{lem:independent-field} under that law and then~\eqref{eq:conditioned-reference}, we get, since $p\le2$,
\begin{equation}
 \left\|\sup_{t\le H}\|I_a(t)\|_2\right\|_{L^p(Q)}
 \le\left(2\E_{P_N}\sup_{t\le T}\|I_a(t)\|_2^2\right)^{1/2}
 \le C_T\sqrt{\kappa_a/N}.
\end{equation}
For the first integral in~\eqref{eq:tracking-mean-label}, Minkowski's inequality and~\eqref{eq:direct-local-row} give
\begin{align}
 \left\|\int_0^H(\mathcal S+R_p)(t)\dd t\right\|_{L^p(Q)}
 &\le H\left(\left\|\sup_{t\le H}\|I_a(t)\|_2\right\|_{L^p(Q)}+a^2\right)
   +\int_0^H\|R_p(t)\|_{L^p(Q)}\dd t\notag\\
 &\le C_{p,T} H\left(\sqrt{\kappa_a/N}+a^2+a\right).
\end{align}
For the second term, we use~\eqref{eq:positive-prefix} at $r_0=a$ to obtain
\begin{align}
 &\left\|\sup_{h_0\le h\le H}\frac1h\int_0^h(\mathcal S+R_1)(t)\dd t\right\|_{L^p(Q)}\notag\\
 &\quad\le\left\|\sup_{t\le H}\|I_a(t)\|_2\right\|_{L^p(Q)}+a^2
 +\left\|\sup_{h_0\le h\le H}\frac1h\int_0^h\Pi_a(t)\dd t\right\|_{L^p(Q)}\notag\\
 &\quad\le C_{p,K,T}\left(\sqrt{\kappa_a/N}+a^2+a\right).
\end{align}
On multiplying~\eqref{eq:tracking-mean-label} by $\1_{G_H}$ and taking the $L^p(Q)$ norm, these two estimates give the first inequality of~\eqref{eq:direct-good-tracking}. For the second, $a\le1$ and $Na^{\mathsf d}=AL_N$ imply
\begin{equation}
 \frac{\kappa_a}{Na^2}
 =\begin{cases}
 \log(2/a)/(AL_N)\le2/A &\mathsf d=2,\\
 1/(AL_N)\le1/A &\mathsf d=3 .
 \end{cases}
\end{equation}
\end{proof}

\subsection{The plane}\label{ssec:plane}
For $\mathsf d=2$, the right-hand side of~\eqref{eq:direct-good-tracking} has the desired order $\sqrt{L_N/N}$. We take $H=T$. We must now include the times before $h_0$ and remove the restriction to $G$ under the conditioned law. To deal with the exceptional event, we first prove an estimate under the original law, valid also at $\nu=0$ when it belongs to $\mathcal N$.

\Needspace{10\baselineskip}
\begin{lemma}[A planar estimate for all elapsed times]\label{lem:planar-coarse}
Let ${\mathsf d}=2$ and $\nu\in\mathcal N$. We set
\begin{equation}
 r_{\min}=1\wedge\min_{i<j}|x_i^\circ-x_j^\circ|,\qquad
 U=1+\max_i|v_i^\circ|+\sqrt{2\nu}\max_i\sup_{t\le T}|W_i(t)| .
\end{equation}
With $\mathsf H_N^{\loc,1}=1+\mathsf H_{1,N}$ for the original system, for $u>0$ and $0<p_1<2$,
\begin{align}
 \E_{P_N}\sup_{t\le T}\mathsf H_N^{\loc,1}(t)^u&\le C_{u,T},\qquad
 \|D_N(T)\|_{L^u(P_N)}\le C_{u,T},\label{eq:planar-coarse-local-energy}\\
 S_N&\le C_T\frac{1+U D_N(T)}{r_{\min}},\qquad
 \|S_N\|_{L^{p_1}(P_N)}\le C_{p_1,T}N\sqrt{L_N} .\label{eq:planar-coarse-all-elapsed}
\end{align}
\end{lemma}
\begin{proof}
We use Lemma~\ref{lem:local-dynamics} with $a=1$ and the bounded additional force generated by $\K_1$. In particular, the original system is global without collisions. For $u\ge1$, Jensen's inequality and~\eqref{eq:shell} give
\begin{align}
 \E_{P_N}\mathsf H_N^{\loc,1}(0)^u
 &\le C_u\left(1+\E|v_1^\circ|^{2u}
            +\E\log_+^u(1/|x_1^\circ-x_2^\circ|)\right)\notag\\
 &\le C'_u\left(1+\|\rho^\circ\|_\infty\int_0^1 r|\log r|^u\dd r\right)<\infty .
\end{align}
The bound is uniform in $N$. Equations~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail} propagate it to the supremum in time. Since the initial positions in the coupling agree,
\begin{equation}
 D_N(T)\le(1+T)\left(\sqrt{2\sup_{s\le T}\mathsf H_N^{\loc,1}(s)}
               +\frac1N\sum_i\sup_{s\le T}|\bar v_i^s|\right).
\end{equation}
The individual maximal reference speeds have bounded moments of all orders by the argument in Lemma~\ref{lem:tracking-agreement}. This proves~\eqref{eq:planar-coarse-local-energy}, including $u<1$ by monotonicity.

Let $\tau$ be the first time any particle moves $r_{\min}/4$ from its initial position. Through $\tau$ each pair remains at least $r_{\min}/2$ apart. Integrating the equations, for $t\le\tau\wedge T$, we obtain
\begin{align}
 |F_i(X(t))|&\le\frac1N\sum_{j\ne i}\frac2{r_{\min}}\le\frac2{r_{\min}},\\
 |v_i^t|&\le U+2t/r_{\min},\qquad
 |x_i^t-x_i^\circ|\le Ut+t^2/r_{\min}.
\end{align}
We choose $c>0$ with $c+c^2<1/4$ and put $t_0=c r_{\min}/U$. If $\tau\le t_0\wedge T$, then
\begin{equation}
 r_{\min}/4\le U\tau+\tau^2/r_{\min}\le(c+c^2)r_{\min}<r_{\min}/4 .
\end{equation}
For $0<t\le T$, we therefore have
\begin{equation}
 R_N(t)\le
 \begin{cases}
 (1+T)(2/r_{\min}+\|E_\nu\|_\infty)&t\le t_0,\\
 D_N(T)/t_0=U D_N(T)/(c r_{\min})&t>t_0 .
 \end{cases}
\end{equation}
This proves the pathwise part of~\eqref{eq:planar-coarse-all-elapsed}.

For $0<z<1$, the union bound gives $P_N(r_{\min}<z)\le\binom N2\|\rho^\circ\|_\infty\pi z^2$. Hence, for $0<s<2$,
\begin{align}
 \E_{P_N} r_{\min}^{-s}
 &=1+s\int_1^\infty u^{s-1}P_N(r_{\min}<1/u)\dd u\notag\\
 &\le1+s\int_1^N u^{s-1}\dd u+C_sN^2\int_N^\infty u^{s-3}\dd u\le C'_sN^s .
\end{align}
By the initial envelope and reflection, $P_N(U>u)\le\min(1,C_T N e^{-c_Tu^2})$ for $u\ge2$. Splitting the moment integral at $C'_T\sqrt{L_N}$, we obtain $\|U\|_v\le C_{v,T}\sqrt{L_N}$ for every $v>0$. For $1<p_1<s<2$ and $1/v=1/p_1-1/s$, H\"older's inequality yields
\begin{equation}
 \|S_N\|_{p_1}\le C_T\|r_{\min}^{-1}\|_s
 \big(1+\|U\|_{2v}\|D_N(T)\|_{2v}\big)\le C_{p_1,T}N\sqrt{L_N}.
\end{equation}
Taking smaller orders by monotonicity completes the proof.
\end{proof}

\begin{proof}[Proof of the planar upper bound in Theorem~\ref{thm:low-dimensional-absolute}]
We fix $1<p<p_1<2$. We first choose $D$ with $D(1/p-1/p_1)>2$ and then $A\ge A_D$. We apply Lemma~\ref{rem:tracking-parameters} with this choice of $A$. On the exceptional event, we use the previous lemma. We set
\begin{equation}
 \B=\mathcal A^c\cup(\mathcal A\cap G^c).
\end{equation}
By Lemmas~\ref{lem:planar-integrated-hierarchy} and~\ref{lem:tracking-agreement} and~\eqref{eq:planar-coarse-all-elapsed},
\begin{align}
 P_N(\B)&\le Ce^{-cN}+P_N(\mathcal A)Q(G^c)\le Ce^{-cN}+C_{D,T}N^{-D},\\
 \|\1_\B S_N\|_{L^p(P_N)}
 &\le \|S_N\|_{L^{p_1}(P_N)}P_N(\B)^{1/p-1/p_1}\notag\\
 &\le C_{p,p_1,T}N\sqrt{L_N}\,N^{-D(1/p-1/p_1)}=o(N^{-1/2}).
\end{align}
On $\mathcal A\cap G$, we shall apply Proposition~\ref{prop:common-radius} for $h\ge h_0$. To choose $h_0$, observe that the energy bound allows a displacement of order $\sqrt N s$ in time $s$. In the plane, the $L^p$ norm of $|x|^{-1}$ on a ball of radius $\sqrt N s$ is of order $(\sqrt N s)^{2/p-1}$. We choose $h_0$ to make this quantity $N^{-1}$, smaller than $s_{N,2}$. Thus,
\begin{equation}
 K=\frac12+\frac{p}{2-p},\qquad h_0=N^{-K},\qquad
 (\sqrt N h_0)^{2/p-1}=N^{-1}.
\end{equation}
We account below for the change from $p$ to $pq'$ in~\eqref{joint}.

\emph{The initial term.}
We write $L_i(t)=F_i(X(t))-E_\nu^t(\bar x_i^t)$ as before, so $L_i(0)=A_i$. For $t\le h\le h_0$,
\begin{equation}
 |\Delta v_i(t)|\le t|A_i|+\int_0^t|L_i(s)-A_i|\dd s,\qquad
 |\Delta x_i(t)|\le t\sup_{s\le t}|\Delta v_i(s)| .
\end{equation}
Dividing by $h$ and using $1/h\le1/s$ in the integral, we obtain
\begin{equation}\label{eq:plane-early-force}
 \sup_{0<h\le h_0}\frac{D_N(h)}h
 \le (1+h_0)\left(\frac1N\sum_i|A_i|
   +\int_0^{h_0}\frac1N\sum_i|L_i(s)-A_i|\frac{\dd s}{s}\right).
\end{equation}
For the first term, we use~\eqref{initial-path:initial-force} and~\eqref{ext:holtsmark-maximal-moments} as in~\eqref{eq:three-dim-initial-discrepancy}. Since $\alpha=2$ in the plane,
\begin{align}
 \E_Q\left(\frac1N\sum_i|A_i|\right)^p
 &\le2\E_{P_N}|A_1|^p\notag\\
 &\le C_p s_{N,2}^p\int (\M\rho^\circ(x))^{p/2}\rho^\circ(x)\dd x
 \le C_p s_{N,2}^p\|\rho^\circ\|_\infty^{p/2}.
\end{align}

\emph{The change in the force.}
By Lemma~\ref{lem:tracking-agreement}, on $G$ we have
\begin{equation}
 \max_i|v_i^s|^2\le\sum_i|\widetilde v_i^s|^2
 \le 2N\mathsf H^{\loc}_{a,N}(s)\le C_T N .
\end{equation}
We write $z_{ij}(s)=\widetilde x_i^s-\widetilde x_j^s$ and temporarily $z_s=z_{ij}(s)$ for a fixed pair. Increasing $C_T$, we obtain
\begin{equation}
 |z_s-z_0|\le d_s:=C_T\sqrt N s,\qquad d_s\le1/4 \quad (s\le h_0)
\end{equation}
for large $N$. If $|z_0|\le2d_s$, then $|z_s|\le3d_s$. Otherwise, the segment from $z_0$ to $z_s$ stays at distance at least $|z_0|/2$ from the origin. Thus, on $G$,
\begin{equation}
 |\K(z_s)-\K(z_0)|\le
 \frac{\1_{|z_0|\le2d_s}}{|z_0|}
 +\frac{\1_{|z_s|\le3d_s}}{|z_s|}
 +C d_s\frac{\1_{2d_s<|z_0|\le1}}{|z_0|^2}+C d_s .
\end{equation}
For each $u\in\{0,s\}$, we apply~\eqref{joint} to $|g(x-y)|^p$. Changing variables $z=x-y$ yields
\begin{align}
 \|g(z_{ij}(u))\|_{L^p(Q)}
 &\le C_T^{2/p}\left(\iint |g(x-y)|^{pq'}w(x)w(y)\dd x\dd y\right)^{1/(pq')}\notag\\
 &= C_T^{2/p}\left(\int |g(z)|^{pq'}\int w(z+y)w(y)\dd y\dd z\right)^{1/(pq')}\notag\\
 &\le C_T^{2/p}\|w\|_\infty^{1/(pq')}\|g\|_{L^{pq'}(\R^2)} .
\end{align}
We use this inequality at time $s$ for the second term of the pointwise bound, and at time zero for the first and third terms. In particular, we need no joint density at two times. Enlarging the first ball to radius $3d_s$ gives
\begin{align}
 \|\1_G(\K(z_s)-\K(z_0))\|_{L^p(Q)}
 &\le C_{p,T}\bigg[\left(\int_0^{3d_s}r^{1-pq'}\dd r\right)^{1/(pq')}\notag\\
 &\qquad+d_s\left(\int_{2d_s}^1 r^{1-2pq'}\dd r\right)^{1/(pq')}+d_s\bigg].
\end{align}
For $N$ sufficiently large, $pq'<2$. With $\kappa=2/(pq')-1$, we obtain
\begin{align}
 \left(\int_0^{3d_s} r^{1-pq'}\dd r\right)^{1/(pq')}
 &=\frac{(3d_s)^\kappa}{(2-pq')^{1/(pq')}}\le C_p d_s^\kappa,\\
 d_s\left(\int_{2d_s}^1 r^{1-2pq'}\dd r\right)^{1/(pq')}
 &\le d_s\left(\frac{(2d_s)^{2-2pq'}}{2pq'-2}\right)^{1/(pq')}
 \le C_p d_s^\kappa .
\end{align}
The constants are uniform for $N$ large since $1<p<2$ is fixed. On $G$,
\begin{equation}
 |E_\nu^s(\bar x_i^s)-E_\nu^\circ(x_i^\circ)|
 \le s\|\partial_t E_\nu\|_\infty+s\|D_xE_\nu\|_\infty C_{D,T}\sqrt{L_N}
 \le C_{D,T}'d_s.
\end{equation}
Using agreement, Minkowski's inequality and $0<\kappa<1$, we conclude
\begin{align}
 \left\|\frac{\1_G}N\sum_i|L_i(s)-A_i|\right\|_{L^p(Q)}
 &\le\frac1{N^2}\sum_{i\ne j}
   \|\1_G(\K(z_{ij}(s))-\K(z_{ij}(0)))\|_{L^p(Q)}+C_{D,T}'d_s\notag\\
 &\le C_{p,D,T}d_s^\kappa .
\end{align}
It remains to integrate the last bound with the weight $1/s$. For $q\ge L_N\ge4/(2-p)$,
\begin{align}
 \kappa&=\frac{2-p}{p}\left(1-\frac{2}{q(2-p)}\right)\ge\frac{2-p}{2p},\\
 \int_0^{h_0}(\sqrt Ns)^\kappa\frac{\dd s}s
 &=\frac{(\sqrt N h_0)^\kappa}{\kappa}
 =\frac{N^{-1+2/[q(2-p)]}}\kappa
 \le\frac{2p\,\ee^{2/(2-p)}}{(2-p)N}.
\end{align}
Finally, by~\eqref{eq:undivided-tracking}, \eqref{eq:plane-early-force}, and~\eqref{eq:direct-good-tracking},
\begin{align}
 \|S_N\|_{L^p(P_N)}
 &\le\|\1_\B S_N\|_{L^p(P_N)}
   +\left\|\1_G\sup_{0<h\le h_0}\frac{D_N(h)}h\right\|_{L^p(Q)}
   +\left\|\1_G\sup_{h_0\le h\le T}\frac{D_N(h)}h\right\|_{L^p(Q)}\notag\\
 &\le o(N^{-1/2})+C_{p,T}(s_{N,2}+N^{-1}+a)\le C'_{p,T}s_{N,2}.
\end{align}
Here, $\E_{P_N}[\1_{\mathcal A\cap G}X]=P_N(\mathcal A)\E_Q[\1_G X]$ for $X\ge0$. Smaller positive orders follow by monotonicity.
\end{proof}

\subsection{Averaging at the interparticle distance in three dimensions}\label{ssec:adaptive}
By~\eqref{eq:direct-good-tracking}, at the common radius $a$ the two contributions to the error are of order at most
\begin{equation}
 a=(AL_N)^{1/3}\ell,\qquad
 \sqrt{\kappa_a/N}=(AL_N)^{-1/6}\ell,\qquad \ell=N^{-1/3}.
\end{equation}
We lose a factor $(AL_N)^{1/3}$ in the estimate for the absolute local force. At radius $\ell$, both terms would be of order $\ell$. However, a ball of this radius can contain arbitrarily many particles as $N$ increases, even for independent samples.

We keep the radius $a$ in the auxiliary dynamics. In estimating the force, we will enlarge the radius $\ell$ only at particles surrounded by too many neighbors. We first prove deterministic estimates for arbitrary configurations. We then estimate how often this enlargement occurs under the conditional law $Q=P_N(\cdot\mid\mathcal A_N)$.

\subsubsection*{Choice of the averaging radius}
For $P=(p_i)_{i=1}^N$, we fix a large constant $M_{\rm occ}$ independent of $N$ and set
\begin{equation}
 r_i(P)=\max\big(\{\ell\}\cup
 \{2r:r=2^k\ell,\ k\ge0,\ \#\{j:|p_j-p_i|\le r\}>M_{\rm occ}Nr^3\}\big).
\end{equation}
The maximum is finite since the count is at most $N$. No dyadic radius at least $r_i(P)$ violates the count in the definition. For $s\ge r_i(P)$, choose $r=2^k\ell$ with $s\le r<2s$. Then
\begin{equation}\label{count}
 \#\{j:|p_j-p_i|\le s\}\le M_{\rm occ} Nr^3\le 8M_{\rm occ} Ns^3 .
\end{equation}
For $\alpha>0$, we write $U_\alpha(P)=N^{-1}\sum_i(r_i(P)/\ell)^\alpha$. With $\phi$ as in~\eqref{eq:localization}, let
\begin{equation}
 \mu_P^r=\frac1N\sum_i\phi_{r_i(P)}(\cdot-p_i),\qquad
 B_{P,i}g=\int g(z)\phi_{r_i(P)}(z-p_i)\dd z .
\end{equation}
Constants below may depend on $M_{\rm occ}$ and $\phi$.

\Needspace{12\baselineskip}
\begin{lemma}[Sampling and transport at variable radii]\label{lem:variable-sampling}
Let $P,P'$ be two labeled configurations in $\R^3$ and $r_i=r_i(P)$, $r_i'=r_i(P')$. For $1<s<\infty$,
\begin{equation}\label{sample}
 \norm{(B_{P,i}|g|)_i}_{\ell^s_i}\le C_{s,M_{\rm occ}}\norm{g}_{L^s(\R^3)} .
\end{equation}
For $1<p<3/2$,
\begin{equation}\label{dual}
 \|\K*(\mu_P^r-\mu_{P'}^r)\|_{L^p}
 \le C_p\big(\|P-P'\|_{\ell^p_i}+\|(r_i-r_i')_i\|_{\ell^p_i}\big).
\end{equation}
In particular, the second norm on the right is at most $\ell(U_p(P)^{1/p}+U_p(P')^{1/p})$.
\end{lemma}
\begin{proof}
\emph{Sampling.}
The averaging balls may have large overlap. We will use~\eqref{count} at every scale above the chosen radius. To this end, put
\begin{equation}
 M_{P,i}g=\sup_{b\ge r_i}\frac1{|B_b|}\int_{B(p_i,b)}|g(z)|\dd z .
\end{equation}
Since $\supp\phi\subset B_{1/2}$, we have $B_{P,i}|g|\le |B_1|\|\phi\|_\infty M_{P,i}g$.

For $g\in L^1$ and $\alpha>0$, we choose for each $i$ with $M_{P,i}g>\alpha$ a radius $b_i\ge r_i$ for which the average exceeds $\alpha$. We select balls in decreasing order of radius, discarding each ball meeting one already selected. Let $J$ be the set of selected labels. Each discarded ball meets one of at least its radius, so the selected balls with radii tripled cover all the centers in question. As in the covering argument for the maximal inequality~\cite[Ch.~I]{Stein}, we obtain
\begin{align}
 \frac1N\#\{i:M_{P,i}g>\alpha\}
 &\le\frac1N\sum_{j\in J}\#\{i:|p_i-p_j|\le3b_j\}
 \le C\sum_{j\in J} b_j^3\notag\\
 &\le\frac C\alpha\sum_{j\in J}\int_{B(p_j,b_j)}|g(z)|\dd z
 \le\frac C\alpha\|g\|_1 .
\end{align}
For $g\in L^s$, the part $|g|\le\alpha/2$ contributes at most $\alpha/2$ to every average, and $g\1_{\{|g|>\alpha/2\}}$ is integrable. Thus,
\begin{align}
 \frac1N\sum_i (M_{P,i}g)^s
 &=s\int_0^\infty \alpha^{s-1}\frac{\#\{i:M_{P,i}g>\alpha\}}N\dd\alpha\notag\\
 &\le Cs\int |g(z)|\int_0^{2|g(z)|}\alpha^{s-2}\dd\alpha\dd z
 \le C_s\|g\|_s^s .
\end{align}
This proves~\eqref{sample}. We will also use the stronger estimate for $M_{P,i}$.

\emph{Transport.}
We test the field against $g\in C_c^\infty(\R^3;\R^3)$ and put
\begin{equation}
 u(z)=\int\K(y-z)\cdot g(y)\dd y,\qquad p'=p/(p-1).
\end{equation}
The multiplier calculation in the proof of Proposition~\ref{prop:label-response}, with $p'>2$, gives $\|\nabla u\|_{p'}\le C_p\|g\|_{p'}$. By Fubini,
\begin{equation}
 \int g\cdot[\K*(\mu_P^r-\mu_{P'}^r)]
 =\frac1N\sum_i(B_{P,i}u-B_{P',i}u).
\end{equation}
We compare the two averages for each label by moving the center and changing the radius simultaneously. The radius must be large enough that the ball can be compared with one centered at an endpoint where~\eqref{count} is available. For fixed $i$, put $d_i=|p_i-p_i'|$ and, for $0\le\theta\le1$,
\begin{align}
 z_\theta&=(1-\theta)p_i+\theta p_i',\\
 b_\theta&=(1-\theta)r_i+\theta r_i'+\min(\theta,1-\theta)d_i,\\
 \Phi_i(\theta)&=\int u(z_\theta+b_\theta w)\phi(w)\dd w .
\end{align}
Then $\Phi_i(0)=B_{P,i}u$, $\Phi_i(1)=B_{P',i}u$. For $0<\theta<1/2$,
\begin{align}
 |b_\theta'|&\le |r_i-r_i'|+d_i,\qquad
 2b_\theta\ge r_i,\qquad |z_\theta-p_i|=\theta d_i\le b_\theta,\\
 \Phi_i'(\theta)&=\int\nabla u(z_\theta+b_\theta w)\cdot(p_i'-p_i+b_\theta'w)\phi(w)\dd w .
\end{align}
Since $z_\theta+b_\theta w\in B(p_i,2b_\theta)$ for $w\in\supp\phi$, changing variables gives
\begin{align}
 |\Phi_i'(\theta)|
 &\le C(d_i+|r_i-r_i'|) b_\theta^{-3}\int_{B(p_i,2b_\theta)}|\nabla u(z)|\dd z\notag\\
 &\le C'(d_i+|r_i-r_i'|)M_{P,i}|\nabla u|.
\end{align}
For $1/2<\theta<1$, we use $2b_\theta\ge r_i'$ and $|z_\theta-p_i'|=(1-\theta)d_i\le b_\theta$ to obtain the bound with $M_{P',i}$. Integrating on the two halves and using H\"older's inequality in the labels, we find
\begin{align}
 \left|\int g\cdot[\K*(\mu_P^r-\mu_{P'}^r)]\right|
 &\le\frac CN\sum_i(d_i+|r_i-r_i'|)(M_{P,i}|\nabla u|+M_{P',i}|\nabla u|)\notag\\
 &\le C_p\big(\|P-P'\|_{\ell^p_i}+\|(r_i-r_i')_i\|_{\ell^p_i}\big)\|\nabla u\|_{p'}\notag\\
 &\le C'_p\big(\|P-P'\|_{\ell^p_i}+\|(r_i-r_i')_i\|_{\ell^p_i}\big)\|g\|_{p'} .
\end{align}
This proves~\eqref{dual} by duality. For the final assertion, use $\|(r_i)_i\|_{\ell^p_i}=\ell U_p(P)^{1/p}$ and the triangle inequality.
\end{proof}

We have compared fields smoothed at variable radii. For the reference system, we need to return to the fixed radius $\ell$ of Lemma~\ref{lem:independent-field}. For the interacting system, we need to recover the force at each particle.

\Needspace{12\baselineskip}
\begin{lemma}[The two errors of averaging]\label{lem:two-averaging-errors}
For $Y=(y_j)_{j=1}^N$,
\begin{equation}\label{ref}
 \|\K*(\mu_Y^r-\phi_\ell*\mu_Y)\|_2
 \le C\ell\, U_3(Y)^{1/2}.
\end{equation}
For $P$ with distinct positions, we set
\begin{equation}
 \Lambda_i(P)=\frac1N\sum_{j\ne i}|p_i-p_j|^{-2}\1_{\{|p_i-p_j|\le\ell\}}.
\end{equation}
For $1<p<3/2$ and $s=1,p$,
\begin{equation}\label{loc}
 \|(F_i(P)-B_{P,i}(\K*\mu_P^r))_i\|_{\ell^s_i}
 \le\|\Lambda(P)\|_{\ell^s_i}+C_p\ell U_6(P)^{1/p}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{The reference field.}
We write $r_j=r_j(Y)$ and $f_j=(\K*(\phi_{r_j}-\phi_\ell))(\cdot-y_j)$. By Newton's theorem, the two fields coincide off $B(y_j,r_j)$. By scaling and the radial formula~\eqref{eq:shell},
\begin{align}
 |f_j(x)|&\le C\min(\ell^{-2},|x-y_j|^{-2})\1_{\{|x-y_j|\le r_j\}},\\
 \|f_j\|_2^2&\le C\left(\ell^{-4}\int_0^\ell u^2\dd u+\int_\ell^\infty u^{-2}\dd u\right)\le C/\ell .
\end{align}
If the supports meet and $r_i\le r_j$, then $|y_i-y_j|\le2r_j$. In the expansion of the square, sum first over the smaller radius. By Cauchy--Schwarz and~\eqref{count},
\begin{align}
 \left\|\frac1N\sum_j f_j\right\|_2^2
 &\le\frac2{N^2}\sum_j\sum_{\substack{i:r_i\le r_j\\|y_i-y_j|\le2r_j}}\|f_i\|_2\|f_j\|_2\notag\\
 &\le\frac{C}{N^2\ell}\sum_j Nr_j^3=C\ell^2 U_3(Y).
\end{align}

\emph{The force at the interacting particles.}
Now, $r_i=r_i(P)$. We write $d_{ij}=|p_i-p_j|$ and $m_{ij}(s)=\int_{B_s}\phi_{r_i}*\phi_{r_j}$. By evenness of $\phi$, followed by oddness of $\K$ for the self term,
\begin{align}
 B_{P,i}(\K*\mu_P^r)
 &=\frac1N\sum_j(\K*\phi_{r_i}*\phi_{r_j})(p_i-p_j)\notag\\
 &=\frac1N\sum_{j\ne i}m_{ij}(d_{ij})\K(p_i-p_j).
\end{align}
Indeed, $\phi_{r_i}*\phi_{r_j}$ is a radial probability density supported in $B_{(r_i+r_j)/2}$. In particular,
\begin{equation}
 (1-m_{ij}(d_{ij}))d_{ij}^{-2}
 \le d_{ij}^{-2}\1_{\{d_{ij}\le\ell\}}
 +\ell^{-2}\1_{\{\ell<d_{ij}\le2\max(r_i,r_j)\}} .
\end{equation}
For the last term, the target $i$ is fixed. If $r_j\le r_i$, \eqref{count} bounds the number of sources by $CNr_i^3=C(r_i/\ell)^3$. For $r_j>r_i$, group the sources by $r_j=k\ell$ and put
\begin{equation}
 b_{ik}=\sum_{j:r_j=k\ell}\1_{\{r_i<k\ell,\ d_{ij}\le2k\ell\}},\qquad k=2,4,8,\ldots .
\end{equation}
Since $1/(N\ell^2)=\ell$,
\begin{equation}
 |F_i(P)-B_{P,i}(\K*\mu_P^r)|
 \le\Lambda_i(P)+C\ell(r_i/\ell)^3+\ell\sum_k b_{ik}.
\end{equation}
We bound the maximum and the sum of $b_{ik}$ in $i$ separately. For $b_{ik}>0$, choose any counted source $j_0$. For each counted $j$,
\begin{equation}
 |p_j-p_{j_0}|\le |p_j-p_i|+|p_i-p_{j_0}|\le4k\ell .
\end{equation}
To sum in $i$, center instead at each source $j$. By~\eqref{count} and $N\ell^3=1$,
\begin{align}
 b_{ik}&\le\#\{j:|p_j-p_{j_0}|\le4k\ell\}\le C k^3,\\
 \sum_i b_{ik}&\le\sum_{j:r_j=k\ell}\#\{i:|p_i-p_j|\le2k\ell\}
 \le C k^3\#\{j:r_j=k\ell\},\\
 \frac1N\sum_i b_{ik}^p
 &\le(\max_i b_{ik})^{p-1}\frac1N\sum_i b_{ik}
 \le C_p k^{3p-6} U_6(P) .
\end{align}
Therefore, for $s=1,p$,
\begin{equation}
 \|((r_i/\ell)^3)_i\|_{\ell^s_i}+\sum_k\|(b_{ik})_i\|_{\ell^s_i}
 \le U_{3p}(P)^{1/p}+C_p U_6(P)^{1/p}\sum_{n\ge1}2^{n(3-6/p)}
 \le C'_p U_6(P)^{1/p}.
\end{equation}
Here, $1\le U_{3p}(P)\le U_6(P)$. The choice of six works for every $1<p<3/2$. Indeed, for a power $\beta$ the same count gives
\begin{equation}
 \frac1N\sum_i b_{ik}^p\le C_p k^{3p-\beta}U_\beta(P),\qquad
 \sum_{n\ge1}2^{n(3-\beta/p)}<\infty\quad\Longleftrightarrow\quad\beta>3p .
\end{equation}
Taking $\beta=6$ also controls $U_3(P)$. Keeping the norm of $\Lambda$ at exponent $s$ proves~\eqref{loc}.
\end{proof}

\begin{corollary}[Comparison of the forces]\label{cor:adaptive-forces}
We fix $t$ and write $I_\ell=\K*\phi_\ell*(\mu_Y-\rho_\nu^t)$. Let $P$ have distinct positions and put
\begin{equation}
 L_i=F_i(P)-E_\nu^t(y_i),\qquad J(P,Y)=1+U_6(P)+U_6(Y).
\end{equation}
For $1<p<3/2$,
\begin{align}
 \|L\|_{\ell^p_i}
 &\le C_{p,T}\Big(\|P-Y\|_{\ell^p_i}
       +\|I_\ell\|_2+\ell J(P,Y)+\|\Lambda(P)\|_{\ell^p_i}\Big),\label{lpfield}\\
 \|L\|_{\ell^1_i}
 &\le C_{p,T}\Big(\|P-Y\|_{\ell^p_i}
       +\|I_\ell\|_2+\ell J(P,Y)+\|\Lambda(P)\|_{\ell^1_i}\Big).\label{l1field}
\end{align}
\end{corollary}
\begin{proof}
After~\eqref{loc}, it remains to estimate
\begin{align}
 B_{P,i}(\K*\mu_P^r)-E_\nu^t(y_i)
 &=B_{P,i}\big(\K*(\mu_P^r-\mu_Y^r)\big)
   +B_{P,i}\big(\K*(\mu_Y^r-\phi_\ell*\mu_Y)\big)\notag\\
 &\quad+B_{P,i}I_\ell+B_{P,i}(\phi_\ell*E_\nu^t)-E_\nu^t(y_i).
\end{align}
We denote the first three terms on the right by $T_{1,i},T_{2,i},T_{3,i}$ respectively, and the last difference by $T_{4,i}$. By~\eqref{sample} and~\eqref{dual},
\begin{equation}
 \|T_1\|_{\ell^p_i}
 \le C_p\big(\|P-Y\|_{\ell^p_i}+\ell U_p(P)^{1/p}+\ell U_p(Y)^{1/p}\big).
\end{equation}
Applying~\eqref{sample} with $s=2$ and using~\eqref{ref}, we obtain
\begin{equation}
 \|T_2\|_{\ell^2_i}+\|T_3\|_{\ell^2_i}
 \le C\big(\ell U_3(Y)^{1/2}+\|I_\ell\|_2\big).
\end{equation}
By the Lipschitz bound on the field,
\begin{align}
 |T_{4,i}|&\le\|D_xE_\nu^t\|_\infty\iint
 |z-w-y_i|\phi_\ell(w)\phi_{r_i(P)}(z-p_i)\dd w\dd z\notag\\
 &\le C_T(|p_i-y_i|+\ell+r_i(P)).
\end{align}
For $s=1,p$, by Minkowski's inequality and $1\le U_\alpha\le U_6$ for $0<\alpha\le6$,
\begin{align}
 \|T_4\|_{\ell^s_i}&\le C_T\left(\|P-Y\|_{\ell^p_i}+\ell+\ell U_p(P)^{1/p}\right),\\
 \sum_{j=1}^4\|T_j\|_{\ell^s_i}
 &\le C_{p,T}\left(\|P-Y\|_{\ell^p_i}+\|I_\ell\|_2+\ell J(P,Y)\right).
\end{align}
Adding~\eqref{loc} at each exponent $s$ proves~\eqref{lpfield} and~\eqref{l1field}.
\end{proof}

\Needspace{14\baselineskip}
\subsubsection*{How often is a larger radius needed?}
We return to the hypotheses of Lemma~\ref{lem:tracking-agreement}, with $0<H\le T$. Now, choose $M_{\rm occ}$ sufficiently large in terms of the constant per label in~\eqref{joint}. We write $J(t)=J(\widetilde X(t),Y(t))$. We fix $D$ and $A$ in that lemma before choosing the exponent $D'$ below.

\begin{lemma}[Frequency of large radii]\label{lem:large-radii}
For $P(t)=\widetilde X(t)$ or $Y(t)$ and every $D'>0$, uniformly for $0<H\le T$,
\begin{equation}\label{eq:radius-fixed-time}
 \sup_{t\le H} Q\big(U_6(P(t))>C_{D'}\big)\le C_{D'} N^{-D'}.
\end{equation}
For $H_*=N^{-2/3}\le H$ and $1\le p<\infty$,
\begin{equation}\label{prefixJ}
 \left\|\sup_{H_*\le h\le H}\frac1h\int_0^h J(t)\dd t\right\|_{L^p(Q)}\le C_{p,T}.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Counting disjoint groups of labels.}
We fix $t$, write $P=P(t)$, and fix a dyadic integer $k\ge1$. We set
\begin{equation}
 r=k\ell,\qquad m_k=\lfloor M_{\rm occ} k^3\rfloor+1 .
\end{equation}
If $r_i(P)=2r$, at least $m_k$ labels, including $i$, lie in the closed ball of radius $r$ about $p_i$. For $m_k>N$, this is impossible.

For this count, we write $m=m_k$. We consider $j$ prescribed pairwise disjoint sets of $m$ labels each. If the positions in each set lie in some ball of radius $r$, all are within $2r$ of the position of the smallest label in their set. We apply~\eqref{joint} once to all $mj$ labels. The probability of this event is bounded by
\begin{align}
 C^{mj}\left[\int w(x)\left(\int_{B_{2r}(x)}w(y)\dd y\right)^{m-1}\dd x\right]^{j/q'}
 &\le C^{mj}(C k^3/N)^{(m-1)j/q'}\notag\\
 &\le C_1^{mj}(k^3/N)^{(m-1)j},
\end{align}
where $(N/k^3)^{1/q}\le\ee$. The product occurs in the integral against the product weight. We have used no independence under $Q$.

Let $\mathcal E_{k,j}$ be the event that $j$ such disjoint sets exist. For $mj\le N$, choose the sets successively from the unused labels. Each unordered family occurs $j!$ times, so the number of choices is
\begin{equation}
 \frac1{j!}\binom Nm\binom{N-m}m\cdots\binom{N-(j-1)m}m
 =\frac{N!}{(N-mj)!\,(m!)^j j!}\le\frac{N^{mj}}{(m!)^j j!}.
\end{equation}
Summing the probabilities and using $m!\ge(m/\ee)^m$, we obtain
\begin{align}
 Q(\mathcal E_{k,j})
 &\le\frac{N^{mj}}{(m!)^j j!}C_1^{mj}(k^3/N)^{(m-1)j}\notag\\
 &\le\frac1{j!}\left[\frac N{k^3}\left(\frac{C_1\ee k^3}m\right)^m\right]^j
 \le\frac{(Ne^{-cm})^j}{j!} .\label{disj}
\end{align}
In the last step, we choose $M_{\rm occ}>C_1\ee$ and use $m>M_{\rm occ} k^3$. For $mj>N$, the event is empty.

\emph{Counting centers.}
Among the closed balls of radius $r$ with centers $p_i$ such that $r_i(P)=2r$, select a maximal disjoint family, using label order to break ties. We write $n_k$ for its size. Each selected ball supplies a separate set of $m_k$ labels. The doubled balls cover all the centers and~\eqref{count} applies at each selected center at radius $2r$. Hence,
\begin{align}
 \{n_k\ge j\}&\subset\mathcal E_{k,j},\\
 \#\{i:r_i(P)=2k\ell\}&\le 8M_{\rm occ} N(2k\ell)^3 n_k,\\
 U_6(P)&\le1+\frac1N\sum_{k\ {\rm dyadic}}(2k)^6\#\{i:r_i(P)=2k\ell\}
 \le1+CM_{\rm occ}\sum_{k\ {\rm dyadic}} k^9 n_k/N .
\end{align}

There are at most $C\log N$ possible levels with $m_k\le N$. For $m_k>C_{D'}\log N$, it follows from~\eqref{disj} that $Q(n_k\ge1)\le N^{1-cC_{D'}}$. For the remaining levels, we take
\begin{equation}
 j_k=\lceil \ee^2 N e^{-c m_k}+ C_{D'}\log N\rceil,\qquad
 Q(n_k\ge j_k)\le\left(\frac{\ee N e^{-cm_k}}{j_k}\right)^{j_k}
 \le e^{-j_k}\le N^{-C_{D'}}.
\end{equation}
We choose $C_{D'}$ so that $cC_{D'}\ge D'+3$ and $C_{D'}\ge D'+2$. The union of the exceptional events has probability at most
\begin{equation}
 C\log N\big(N^{1-cC_{D'}}+N^{-C_{D'}}\big)\le C'_{D'} N^{-D'} .
\end{equation}
Outside an event of probability at most $C_{D'}' N^{-D'}$, summing over dyadic $k$ yields
\begin{align}
 \sum_k k^9 n_k/N
 &\le \ee^2\sum_k k^9 e^{-cM_{\rm occ} k^3}
   +\frac{C_{D'}\log N}{N}\sum_{k^3\le C_{D'}\log N}k^9\notag\\
 &\le C+C_{D'}'\frac{(\log N)^4}N\le C_{D'}'' .
\end{align}
This proves~\eqref{eq:radius-fixed-time}.

\emph{Passing to time averages.}
The estimate holds at each fixed time with uniform constants. The radii are measurable functions of the positions and may jump. We only integrate the excess above a constant. Deterministically $r_i\le2$ since $M_{\rm occ}\ge1$, so $J(t)\le C N^2$. Applying~\eqref{eq:radius-fixed-time} to both configurations, we obtain, after increasing $C_{D'}$,
\begin{align}
 \sup_{t\le H}\|(J(t)-C_{D'})_+\|_{L^p(Q)}
 &\le C_{D'}' N^{2-D'/p},\\
 \left\|\sup_{H_*\le h\le H}\frac1h\int_0^h J(t)\dd t\right\|_{L^p(Q)}
 &\le C_{D'}+\int_0^H\frac{\|(J(t)-C_{D'})_+\|_{L^p(Q)}}{\max(t,H_*)}\dd t\notag\\
 &\le C_{D'}+C_{D'}' N^{2-D'/p}(1+\log(H/H_*)).
\end{align}
Here, we used~\eqref{eq:positive-time-averaging}. Taking $D'>2p$ proves~\eqref{prefixJ}.
\end{proof}

\begin{corollary}[Pairs at the interparticle distance]\label{lem:spacing-local}
Let $1<p<3/2$, $H_*\le H$, and $\Lambda_i(t)=\Lambda_i(\widetilde X(t))$. Then
\begin{align}
 \sup_{t\le H}\E_{Q}\|\Lambda(t)\|_{\ell^p_i}^p&\le C_{p,T}\ell^p,\label{nearLp}\\
 \left\|\sup_{H_*\le h\le H}\frac1h\int_0^h
       \|\Lambda(t)\|_{\ell^1_i}\dd t\right\|_{L^p(Q)}
 &\le C_{p,T}\ell .\label{nearL1}
\end{align}
\end{corollary}
\begin{proof}
We fix~$p$ and choose~$N_p$ large enough for~\eqref{eq:single-positive-row} and~\eqref{eq:positive-prefix} to hold for~$N\ge N_p$. For these~$N$, Lemma~\ref{lem:tracking-position-laws} and~\eqref{eq:single-positive-row} at the smallest admissible radius~$\ell=N^{-1/3}$ give
\begin{align}
 \E_Q\|\Lambda(t)\|_{\ell^p_i}^p
 &=\frac1N\sum_i\E_Q\left(\frac1N\sum_{j\ne i}
 h_\ell(\widetilde x_i^t-\widetilde x_j^t)\right)^p
 \le C_{p,T}\ell^p .
\end{align}
For the mean over the labels,
\begin{equation}
 \|\Lambda(t)\|_{\ell^1_i}=\frac1{N^2}\sum_{i\ne j}
 h_\ell(\widetilde x_i^t-\widetilde x_j^t)=\Pi_\ell(t).
\end{equation}
Thus,~\eqref{eq:positive-prefix} with $r_0=\ell$, $K=2/3$, and $h_0=H_*$ gives~\eqref{nearL1}.

For the remaining~$N<N_p$, we may have~$2pq'\ge3$, in which case~$h_\ell^{pq'}$ is not locally integrable. We therefore retain the interaction energy of the pair in the proof of Corollary~\ref{cor:auxiliary-joint}. By~\eqref{eq:tracking-admissibility}, we may apply~\eqref{eq:weighted-marginals} with~$I=\{i,j\}$, $i\ne j$. H\"older's inequality gives
\begin{align}
 \E_Q h_\ell(\widetilde x_i^t-\widetilde x_j^t)^p
 &\le C_T^2\left(\int h_\ell(x_i-x_j)^{pq'}e^{-q'\lambda_*e_I}
 W_I^{-1/(q-1)}\dd Z_I\right)^{1/q'}\notag\\
 &\le C_T\left(\int_{|z|\le\ell}|z|^{-2pq'}
 e^{-2q'\lambda_*\mathsf g_a(z)/N}\dd z\right)^{1/q'} .
\end{align}
In the second line, we used~\eqref{eq:marginal-energy}, integrated in both velocities and, at fixed~$z=x_i-x_j$, bounded
\begin{equation}
 \int_{\R^3}\la x_j+z\ra^{-m}\la x_j\ra^{-m}\dd x_j
 \le\int_{\R^3}\la x_j\ra^{-m}\dd x_j<\infty .
\end{equation}
For~$0<|z|\le c_1a$, it follows from~\eqref{eq:inner-potential} that $\mathsf g_a(z)\ge c_0/|z|$. Setting~$c=2\lambda_*c_0/N_p$ and using~$a\le1$, we obtain
\begin{align}
 \int_{|z|\le c_1a}|z|^{-2pq'}e^{-2q'\lambda_*\mathsf g_a(z)/N}\dd z
 &\le 4\pi\int_0^{c_1}r^{2-2pq'}e^{-c/r}\dd r\notag\\
 &=4\pi c^{3-2pq'}\int_{c/c_1}^\infty u^{2pq'-4}e^{-u}\dd u<\infty .
\end{align}
On~$c_1a<|z|\le\ell$, the integrand is at most~$(c_1a)^{-2pq'}$. Both bounds are uniform since~$a\ge\ell\ge N_p^{-1/3}$ and~$q'$ takes only finitely many values. Jensen's inequality in each row now yields
\begin{equation}
 \E_Q\|\Lambda(t)\|_{\ell_i^p}^p
 \le\frac1{N^2}\sum_{i\ne j}\E_Q h_\ell(\widetilde x_i^t-\widetilde x_j^t)^p
 \le C_{p,T}\le C_{p,T}N_p^{p/3}\ell^p .
\end{equation}
This proves~\eqref{nearLp} after increasing the constant. By~\eqref{eq:positive-time-averaging}, Minkowski's inequality and~\eqref{nearLp},
\begin{align}
 \left\|\sup_{H_*\le h\le H}\frac1h\int_0^h\|\Lambda(t)\|_{\ell_i^1}\dd t\right\|_{L^p(Q)}
 &\le\int_0^H\frac{\big(\E_Q\|\Lambda(t)\|_{\ell_i^p}^p\big)^{1/p}}{\max(t,H_*)}\dd t\notag\\
 &\le C_{p,T}\ell\big(1+\log(H/H_*)\big).
\end{align}
Since~$H/H_*\le TN_p^{2/3}$, we obtain~\eqref{nearL1}.
\end{proof}

\Needspace{15\baselineskip}
\subsubsection*{The sharp upper bound through time $H$}
We first prove the comparison for every admissible $H$. In this way, the only question left for shorter intervals will be the choice of $a,r,B$ in~\eqref{eq:tracking-admissibility}.

\begin{remark}[Extension of the prescribed fields]\label{rem:tracking-prescribed-fields}
Lemma~\ref{lem:three-dimensional-small-time} is stated for fields prescribed for every $\nu\in[0,1]$. Our reference solutions may be given only for $\nu\in\mathcal N$. We fix $\eta\in\mathcal N$ and set, for $0\le t\le T$,
\begin{equation}
 \widehat E_\nu^t=
 \begin{cases}
 E_\nu^t &\nu\in\mathcal N,\\
 E_\eta^\circ=\K*\rho^\circ &\nu\in[0,1]\setminus\mathcal N .
 \end{cases}
\end{equation}
For $\nu\notin\mathcal N$, we have $\partial_t\widehat E_\nu^t=0$. Hence,
\begin{align}
 \widehat E_\nu^\circ&=\K*\rho^\circ\qquad(0\le\nu\le1),\\
 \sup_{\substack{0\le\nu\le1\\t\le T}}
 \big(\|\widehat E_\nu^t\|_{C_b^1}+\|\partial_t\widehat E_\nu^t\|_\infty\big)
 &\le\sup_{\substack{\nu\in\mathcal N\\t\le T}}
 \big(\|E_\nu^t\|_{C_b^1}+\|\partial_t E_\nu^t\|_\infty\big)<\infty
\end{align}
by Assumption~\ref{ass:reference}. The initial bounds in Lemma~\ref{lem:three-dimensional-small-time} follow from~\eqref{eq:initial-data-polynomial-gaussian-envelope}. Indeed, for every $k\ge0$,
\begin{align}
 \|\rho^\circ\|_\infty
 &\le C\int_{\R^3}e^{-\kappa|v|^2}\dd v<\infty,\\
 \iint(1+|v|)^k f^\circ(x,v)\dd x\dd v
 &\le C\int_{\R^3}\la x\ra^{-m}\dd x\int_{\R^3}(1+|v|)^ke^{-\kappa|v|^2}\dd v<\infty .
\end{align}
We may thus use~\eqref{eq:three-dimensional-small-time} for $\nu\in\mathcal N$ without constructing Vlasov solutions for the remaining diffusivities.
\end{remark}

\Needspace{12\baselineskip}
\begin{proposition}[Three-dimensional comparison up to agreement]\label{prop:sharp-horizon}
Let ${\mathsf d}=3$, $1<p<3/2$, $H_*\le H\le T$. Assume the hypotheses of Lemma~\ref{lem:tracking-agreement} with $D=12$. For all sufficiently large $N$,
\begin{align}
 \left\|\1_{G_H}\sup_{H_*\le h\le H}\frac{D_N(h)}h\right\|_{L^p(Q)}
 &\le C_{p,T}\ell,\label{eq:sharp-good}\\
 \left\|\sup_{0<h\le H}\frac{D_N(h)}h\right\|_{L^p(P_N)}
 &\le C_{p,T}\ell .\label{eq:sharp-through-horizon}
\end{align}
The constants and the threshold on $N$ are uniform in $H,B,\nu,r$ for fixed $A,p,T$ and data.
\end{proposition}
\begin{proof}
On $G_H$, we have $X(t)=\widetilde X(t)$ through time $H$. By Corollary~\ref{cor:adaptive-forces}, the hypotheses of Lemma~\ref{lem:tracking-two-norms} hold with
\begin{equation}
 \mathcal S(t)=\|I_\ell(t)\|_2+\ell J(t),\qquad
 R_j(t)=\|\Lambda(t)\|_{\ell^j_i}\qquad (j=1,p).
\end{equation}
By~\eqref{eq:conditioned-reference} and Lemma~\ref{lem:independent-field} for the independent paths,
\begin{equation}\label{refiid}
 \left\|\sup_{t\le H}\|I_\ell(t)\|_2\right\|_{L^p(Q)}
 \le\left(2\E_{P_N}\sup_{t\le T}\|I_\ell(t)\|_2^2\right)^{1/2}
 \le C_T(N\ell)^{-1/2}=C_T\ell .
\end{equation}
For the first term in~\eqref{eq:tracking-mean-label}, we use~\eqref{prefixJ} at $h=H$, \eqref{nearLp}, and~\eqref{refiid},
\begin{align}
 \left\|\int_0^H(\mathcal S+R_p)(t)\dd t\right\|_{L^p(Q)}
 &\le C_T H\ell+\ell H\left\|\frac1H\int_0^H J(t)\dd t\right\|_{L^p(Q)}
 +\int_0^H\|R_p(t)\|_{L^p(Q)}\dd t\notag\\
 &\le C_{p,T}H\ell .
\end{align}
The second term uses the mean over the labels. By~\eqref{prefixJ}, \eqref{nearL1}, and~\eqref{refiid},
\begin{align}
 &\left\|\sup_{H_*\le h\le H}\frac1h\int_0^h(\mathcal S+R_1)(t)\dd t\right\|_{L^p(Q)}\notag\\
 &\qquad\le C_T\ell+\ell\left\|\sup_{H_*\le h\le H}\frac1h\int_0^h J(t)\dd t\right\|_{L^p(Q)}
 +\left\|\sup_{H_*\le h\le H}\frac1h\int_0^h R_1(t)\dd t\right\|_{L^p(Q)}
 \le C_{p,T}\ell .
\end{align}
Applying~\eqref{eq:tracking-mean-label} on $G_H$ proves~\eqref{eq:sharp-good}.

\emph{Returning to the original law.}
We estimate the earliest times on the whole space. For the remaining times, separate the failure of the initial row bound from the later failure of agreement or occupation. Since $D_N(h)\le D_N(T)$ and $P_N(\mathcal A_N)\le1$,
\begin{align}
 \left\|\sup_{0<h\le H}\frac{D_N(h)}h\right\|_{L^p(P_N)}
 &\le\left\|\sup_{0<h\le H_*}\frac{D_N(h)}h\right\|_{L^p(P_N)}
       +\|\1_{\mathcal A_N^c}S_N\|_{L^p(P_N)}\notag\\
 &\quad+\left\|\1_{G_H}\sup_{H_*\le h\le H}\frac{D_N(h)}h\right\|_{L^p(Q)}
       +H_*^{-1}\|\1_{\mathcal A_N\cap G_H^c}D_N(T)\|_{L^p(P_N)} .
\end{align}
For the first term, we apply~\eqref{eq:three-dimensional-small-time} as in Remark~\ref{rem:tracking-prescribed-fields}. Corollary~\ref{cor:exceptional-tracking} and~\eqref{eq:sharp-good} bound the second and third terms, respectively. Each of these three bounds is at most $C_{p,T}\ell$. For the last one, we use $P_N(\mathcal A_N\cap G_H^c)\le Q(G_H^c)\le C_TN^{-12}$. By H\"older's inequality and~\eqref{eq:three-dimensional-energy-moments},
\begin{align}
 H_*^{-1}\|\1_{\mathcal A_N\cap G_H^c}D_N(T)\|_p
 &\le H_*^{-1}\|D_N(T)\|_2 P_N(\mathcal A_N\cap G_H^c)^{1/p-1/2}\notag\\
 &\le C_T N^{2/3-12(1/p-1/2)}=o(N^{-1/3}).
\end{align}
This proves~\eqref{eq:sharp-through-horizon}.
\end{proof}

\begin{proof}[Completion of the upper estimates in Theorem~\ref{thm:low-dimensional-absolute}]
In three dimensions, we take $H=T$ and the parameters of Lemma~\ref{rem:tracking-parameters} with $D=12$ and $A=A_{12}$. For large $N$, we have $H_*\le T$, so~\eqref{eq:sharp-through-horizon} gives the first upper bound for $1<p<3/2$. By monotonicity, we obtain it for all smaller positive orders.

We now include the finitely many remaining values of $N$ in both dimensions. For fixed $0<p<\mathsf d/(\mathsf d-1)$, choose $\max(1,p)<r<\mathsf d/(\mathsf d-1)$. By~\eqref{eq:planar-coarse-all-elapsed} in the plane and~\eqref{eq:coarse-tracking-moment} in three dimensions,
\begin{equation}
 \|S_N\|_p\le\|S_N\|_r\le C_{r,T}
 \begin{cases}
 N\sqrt{L_N} &\mathsf d=2,\\
 N^2 &\mathsf d=3
 \end{cases}
 \qquad(N\ge2,\ \nu\in\mathcal N).
\end{equation}
In particular, for any fixed threshold $N_p>2$,
\begin{equation}\label{eq:finite-tracking}
 \max_{2\le N<N_p}\sup_{\nu\in\mathcal N}
 \frac1{s_{N,\mathsf d}}\left\|\sup_{0<h\le T}\frac{D_N(h)}h\right\|_p
 =\max_{2\le N<N_p}\sup_{\nu\in\mathcal N}\frac{\|S_N\|_p}{s_{N,\mathsf d}}<\infty .
\end{equation}
Increasing $C_{p,T}$, we obtain the first bound for all $N\ge2$ in the window of~\eqref{eq:low-dimensional-absolute}. For the comparison with the noise,
\begin{equation}
 \nu^{-1/2}\|S_N\|_p
 \le C_{p,T} N^{1/{\mathsf d}}s_{N,{\mathsf d}}e^{-L_0 L_N^{1/3}/2}
 \le C_{p,T}'L_N^{1/2}e^{-L_0 L_N^{1/3}/2}\le C_{p,T}'' e^{-L_N^{1/3}},
\end{equation}
since $L_0>2$.
\end{proof}

\subsection{The error without division by time and the moment thresholds}\label{ssec:undivided}
A close initial pair gives a large force. To determine the moment threshold for $D_N(T)$, we need to know how much of its initial potential energy is visible in the positions at a positive time. We first answer this question, completing the proof of Theorem~\ref{thm:low-dimensional-absolute}. We then use the mean velocity to obtain a lower bound uniform in $N$.

\Needspace{14\baselineskip}
\begin{proposition}[Sharp moment integrability]\label{prop:moment-threshold}%
Let $\mathsf d\ge3$, $s=\mathsf d-2$, $T>0$, and $\varnothing\ne\mathcal N\subset[0,1]$. In~\eqref{eq:reference}, take prescribed fields $E_\nu$, continuous on $[0,T]\times\R^{\mathsf d}$, locally Lipschitz in space uniformly in time, with
\begin{equation}
 \sup_{\nu\in\mathcal N}\sup_{t\le T}\|E_\nu^t\|_\infty<\infty .
\end{equation}
For independent initial phases of common density $f^\circ$, assume
\begin{align}
 \iint |x-y|^{-a}\rho^\circ(x)\rho^\circ(y)\dd x\dd y&<\infty\qquad(0<a<{\mathsf d}),\label{eq:initial-data-subcritical-riesz-energies}\\
 \int |v|^q f^\circ(x,v)\dd x\dd v&<\infty\qquad(0<q<2{\mathsf d}/s).\label{eq:initial-data-subcritical-velocity-moments}
\end{align}
For each $N\ge2$, $\nu\in\mathcal N$, $p>0$, and $0<t\le T$,
\begin{subequations}\label{eq:initial-data-sharp-moment-thresholds}
\begin{align}
 \E S_N^p<\infty &\quad\Longleftrightarrow\quad p<{\mathsf d}/({\mathsf d}-1),\\
 \E D_N(T)^p<\infty &\quad\Longleftrightarrow\quad p<2{\mathsf d}/s,\\
 \E\left[\left(\sup_{0<u\le T}\frac1{Nu}\sum_i|\Delta x_i(u)|\right)^p\right]<\infty
 &\quad\Longleftrightarrow\quad p<2{\mathsf d}/s,\\
 \E\left[\left(\frac1N\sum_i|\Delta x_i(t)|\right)^p\right]<\infty
 &\quad\Longleftrightarrow\quad p<2{\mathsf d}/s .
\end{align}
\end{subequations}
The finite bounds are uniform in $\nu\in\mathcal N$, the last three also in $N$ and the last one also in $t$. The divergences hold for every phase probability density without the two moment assumptions, with the prescribed fields kept fixed.
\end{proposition}

\begin{proof}
\emph{Upper bounds.}
For $1<b<{\mathsf d}/s$, we have $sb<{\mathsf d}$ and $2b<2{\mathsf d}/s$. By Jensen's inequality and the definition~\eqref{eq:full-energy},
\begin{align}
 \E\mathsf H_N(0)^b
 &\le C_b\left(\frac1N\sum_i\E|v_i^\circ|^{2b}
       +\frac1{N^2}\sum_{i<j}\E|x_i^\circ-x_j^\circ|^{-sb}\right)\notag\\
 &\le C'_b\big(\E|v_1^\circ|^{2b}+\E|x_1^\circ-x_2^\circ|^{-sb}\big)<\infty.
\end{align}
Almost surely the initial positions are distinct. We apply Lemma~\ref{lem:energy}(i) with zero additional acceleration. In particular, from~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail},
\begin{align}
 \E\sup_{t\le T}(1+\mathsf H_N(t))^b
 &\le C_{b,T}\left(1+\E\mathsf H_N(0)^b+\int_0^\infty u^{2b-1}e^{-c_T N u^2}\dd u\right)
 \le C'_{b,T}.
\end{align}
By the integral equations and~\eqref{eq:full-force-energy},
\begin{align}
 S_N&\le(1+T)\sup_{t\le T}\left(\frac1N\sum_i|F_i(X(t))|+\|E_\nu^t\|_\infty\right)\notag\\
 &\le C_T\left(1+N^{2/s}\sup_{t\le T}\mathsf H_N(t)^{({\mathsf d}-1)/s}\right).
\end{align}
For $p<{\mathsf d}/({\mathsf d}-1)$, we choose $1<b<{\mathsf d}/s$ with $p({\mathsf d}-1)/s\le b$. Thus, $\|S_N\|_p\le C_{p,T}N^{2/s}$.

For the remaining observables, we use~\eqref{eq:position-elapsed} and integrate the equation for the reference velocities. For each $0<t\le T$,
\begin{align}
 \frac1N\sum_i|\Delta x_i(t)|&\le D_N(T),\qquad
 \sup_{0<u\le T}\frac1{Nu}\sum_i|\Delta x_i(u)|\le D_N(T),\\
 D_N(T)&\le(1+T)\sup_{u\le T}\frac1N\sum_i|\Delta v_i(u)|,\\
 \sup_{t\le T}\frac1N\sum_i|\Delta v_i(t)|
 &\le\sqrt{2\sup_{t\le T}\mathsf H_N(t)}
  +\frac1N\sum_i\left(|v_i^\circ|+T\|E_\nu\|_\infty+\sqrt2\sup_{t\le T}|W_i(t)|\right).
\end{align}
For $p<2{\mathsf d}/s$, we choose $1<b<{\mathsf d}/s$ with $p\le2b$. Jensen's inequality with exponent $2b$, followed by monotonicity, gives the claimed uniform bounds.

\emph{Restriction of the initial law.}
For the lower bounds, we assume only that $f^\circ$ is a probability density. We take $R,M$ so that
\begin{equation}
 a_0=\int_{B_R\times B_R}(f^\circ\wedge M)>0,\qquad
 g_0=a_0^{-1}(f^\circ\wedge M)\1_{B_R\times B_R}.
\end{equation}
We keep the prescribed field unchanged. For every nonnegative functional $Y$ of the initial phases and Brownian paths,
\begin{equation}
 \E_{P_N}Y\ge a_0^N\int\E_W[Y\mid Z_N^\circ]\,g_0^{\otimes N}(Z_N^\circ)\dd Z_N^\circ .
\end{equation}
Here, $\E_W$ integrates only the Brownian motions. We write $\E_{g_0}$ for expectation with the restricted initial law and the same Brownian motions. The spatial density $\rho_{g_0}(x)=\int g_0(x,v)\dd v$ is bounded and compactly supported. By translation continuity in $L^2$,
\begin{equation}
 C_{g_0}(z):=\int\rho_{g_0}(x)\rho_{g_0}(x-z)\dd x\xrightarrow[z\to0]{}\|\rho_{g_0}\|_2^2>0.
\end{equation}
Consequently, for $r_{12}=|x_1^\circ-x_2^\circ|$, $a\ge{\mathsf d}$ and sufficiently small $\varepsilon>0$,
\begin{equation}\label{eq:restricted-pair-divergence}
 \E_{g_0}[\1_{\{r_{12}<\varepsilon\}}r_{12}^{-a}]
 =\int_{|z|<\varepsilon}|z|^{-a}C_{g_0}(z)\dd z
 \ge c\int_0^\varepsilon u^{{\mathsf d}-1-a}\dd u=\infty .
\end{equation}

\emph{The initial derivative.}
We take $\delta>0$ with $|B_\delta|\|\rho_{g_0}\|_\infty\le1/2$ and let $\mathcal E$ be the event that every label $j\ge3$ is at least $\delta$ from $x_1^\circ$. Given the first two phases, its probability under the restricted law is at least $2^{2-N}$. The synchronous noises cancel, so the initial right derivative of $\Delta v_1$ equals $F_1(X^\circ)-E_\nu^\circ(x_1^\circ)$. Hence, on $\mathcal E$,
\begin{align}
 S_N&\ge \frac1N|F_1(X^\circ)-E_\nu^\circ(x_1^\circ)|\notag\\
 &\ge\frac{r_{12}^{1-{\mathsf d}}}{N^2}
 -\frac{\delta^{1-{\mathsf d}}+\|E_\nu^\circ\|_\infty}N
 \ge\frac{r_{12}^{1-{\mathsf d}}}{2N^2}
\end{align}
for $r_{12}<\varepsilon$ sufficiently small at fixed $N$. Thus, for $p({\mathsf d}-1)\ge{\mathsf d}$,
\begin{equation}
 \E_{P_N} S_N^p\ge
 \frac{a_0^N\,2^{2-N}}{(2N^2)^p}
 \E_{g_0}[\1_{\{r_{12}<\varepsilon\}}r_{12}^{-p({\mathsf d}-1)}]=\infty .
\end{equation}
\emph{The positions at a fixed positive time.}
We fix a collision-free initial configuration in the box. We use the full energy and the moment of inertia about the origin,
\begin{equation}
 I(t)=\frac1N\sum_i|x_i^t|^2,\qquad J(t)=\frac1N\sum_i x_i^t\cdot v_i^t,\qquad
 U(t)=\frac1{N^2}\sum_{i<j}\mathsf g(x_i^t-x_j^t).
\end{equation}
Since $\mathsf g(x)=|x|^{-s}/s$, oddness and homogeneity give
\begin{align}
 \frac1N\sum_i x_i\cdot F_i(X)
 &=\frac1{N^2}\sum_{i<j}(x_i-x_j)\cdot\K(x_i-x_j)
 =sU,\\
 \frac1N\sum_i(|v_i|^2+x_i\cdot F_i(X))
 &=2(\mathsf H_N-U)+sU=2\mathsf H_N+(s-2)U.
\end{align}
The positions have finite variation. The force term in the kinetic energy cancels $\dd U=-N^{-1}\sum_i v_i\cdot F_i(X)\dd t$. By It\^o's formula, we obtain
\begin{subequations}\label{eq:stochastic-virial}
\begin{align}
 \dd I&=2J\dd t,\\
 \dd J&=[2\mathsf H_N+(s-2)U]\dd t+\dd M_J,
 &\dd M_J&=\frac{\sqrt{2\nu}}N\sum_i x_i\cdot\dd W_i,\\
 \dd\mathsf H_N&={\mathsf d}\nu\dd t+\dd M_H,
 &\dd M_H&=\frac{\sqrt{2\nu}}N\sum_i v_i\cdot\dd W_i .
\end{align}
\end{subequations}
At the fixed initial configuration, \eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail} give finite moments of every order for the energy supremum. Moreover,
\begin{align}
 I(t)&\le2I(0)+\frac{2t}N\int_0^t\sum_i|v_i^u|^2\dd u
 \le2I(0)+4T^2\sup_{u\le T}\mathsf H_N(u),\\
 \dd\la M_J\ra_t&=\frac{2\nu}N I(t)\dd t,\qquad
 \dd\la M_H\ra_t=\frac{2\nu}{N^2}\sum_i|v_i^t|^2\dd t\le\frac{4\nu}N\mathsf H_N(t)\dd t .
\end{align}
Both martingales are therefore square integrable under the conditional law. Since $0\le U\le\mathsf H_N$, putting $\chi=\min(2,s)$ gives
\begin{equation}
 2\mathsf H_N+(s-2)U\ge\chi\mathsf H_N,\qquad
 \E_W\mathsf H_N(t)=\mathsf H_N(0)+{\mathsf d}\nu t\ge\mathsf H_N(0).
\end{equation}
We fix any $0<t\le T$. Integrating~\eqref{eq:stochastic-virial} twice and using $|J(0)|\le R^2$ on the box, we obtain
\begin{align}
 \E_W I(t)
 &\ge I(0)+2tJ(0)+2\chi\int_0^t(t-u)\E_W\mathsf H_N(u)\dd u\notag\\
 &\ge\chi t^2\mathsf H_N(0)-2tR^2 .\label{eq:virial-mean-lower}
\end{align}
For $p\ge2{\mathsf d}/s$, we have $p/2>1$. By the conditional form of Jensen's inequality, the inequality $(a+b)^{p/2}\le2^{p/2-1}(a^{p/2}+b^{p/2})$ for $a,b\ge0$, and the contribution of the pair $\{1,2\}$,
\begin{align}
 \E_W[I(t)^{p/2}]
 &\ge(\E_W I(t))^{p/2}\notag\\
 &\ge 2^{1-p/2}(\chi t^2)^{p/2}\mathsf H_N(0)^{p/2}-(2tR^2)^{p/2}\notag\\
 &\ge c_{t,p}(sN^2)^{-p/2}r_{12}^{-sp/2}-C_{t,p,R}.
\end{align}
The coefficient of $r_{12}^{-sp/2}$ is positive for each such $t$. Since $sp/2\ge{\mathsf d}$, integration in the restricted initial law and~\eqref{eq:restricted-pair-divergence} give $\E_{g_0} I(t)^{p/2}=\infty$.

On the other hand, $\bar I(t)=N^{-1}\sum_i|\bar x_i^t|^2$ has all moments under this law, since
\begin{equation}
 |\bar x_i^t|\le R+T\left(R+T\|E_\nu\|_\infty+\sqrt2\sup_{u\le T}|W_i(u)|\right).
\end{equation}
By the triangle inequality,
\begin{align}
 \sqrt{I(t)}&\le\sqrt{\bar I(t)}+\left(\frac1N\sum_i|\Delta x_i(t)|^2\right)^{1/2}
 \le\sqrt{\bar I(t)}+\sqrt N\,\frac1N\sum_i|\Delta x_i(t)|,\\
 I(t)^{p/2}&\le2^{p-1}\left[\bar I(t)^{p/2}+N^{p/2}\left(\frac1N\sum_i|\Delta x_i(t)|\right)^p\right].
\end{align}
Consequently,
\begin{equation}
 \E_{P_N}\left(\frac1N\sum_i|\Delta x_i(t)|\right)^p
 \ge a_0^N\E_{g_0}\left(\frac1N\sum_i|\Delta x_i(t)|\right)^p=\infty .
\end{equation}
Taking $t=T$, we obtain divergence for $D_N(T)$ and for the supremum of the mean position error divided by elapsed time. The argument includes $\nu=0$.
\end{proof}

\begin{remark}[Sufficient conditions for the initial moments]\label{rem:subcritical-initial-data}
If $\rho^\circ\in L^q$ for all $1<q<2$, then~\eqref{eq:initial-data-subcritical-riesz-energies} holds. Indeed, for $0<a<{\mathsf d}$ choose $2{\mathsf d}/(2{\mathsf d}-a)<q<2$. With $C(z)=\int\rho^\circ(x)\rho^\circ(x-z)\dd x$, we obtain by Young's inequality
\begin{equation}
 \|C\|_{q/(2-q)}\le\|\rho^\circ\|_q^2,\qquad
 \frac{aq}{2(q-1)}<{\mathsf d} .
\end{equation}
Since $C$ has mass one, H\"older's inequality yields
\begin{equation}
 \int|z|^{-a}C(z)\dd z
 \le1+\||z|^{-a}\1_{B_1}\|_{q/(2q-2)}\|\rho^\circ\|_q^2<\infty .
\end{equation}
This applies in particular for $\rho^\circ$ bounded or in $L^2$. For~\eqref{eq:initial-data-subcritical-velocity-moments}, a velocity density bounded by $C|v|^{-{\mathsf d}-2{\mathsf d}/s}$ for $|v|\ge1$ suffices, since $\int_1^\infty r^{q-1-2{\mathsf d}/s}\dd r<\infty$ for $q<2{\mathsf d}/s$.
\end{remark}

In dimension three, we obtain from~\eqref{eq:initial-data-polynomial-gaussian-envelope} both moment conditions. Taking $s=1$ in Proposition~\ref{prop:moment-threshold}, we obtain the threshold six for $D_N(T)$. This completes the proof of Theorem~\ref{thm:low-dimensional-absolute}, and hence of Theorem~\ref{thm:tracking-main} in dimensions two and three.

The divergence just proved comes from arbitrarily close pairs at fixed $N$. To bound $D_N(T)$ from below with probability bounded away from zero as $N\to\infty$, we consider instead the mean velocity.

\Needspace{10\baselineskip}
\begin{proposition}[Momentum obstruction]\label{prop:fixed-horizon-momentum}
Let ${\mathsf d}\ge2$ and suppose Assumption~\ref{ass:reference} holds on $[0,T]$. There are $c_T,c'_T>0$ such that, for $N\ge2$ and $0\le\nu\le1$ under consideration,
\begin{equation}\label{eq:fixed-horizon-momentum-probability}
 P_N\left(D_N(T)\ge c_T N^{-1/2}\right)\ge c'_T,\qquad
 \|D_N(T)\|_{L^p(P_N)}\ge c_T(c'_T)^{1/p}N^{-1/2}\quad(p>0).
\end{equation}
\end{proposition}
\begin{proof}
Each pair of forces cancels in the sum over the labels. For the reference force, we first observe that
\begin{equation}
 \sup_x\int|\K(x-y)|\rho_\nu^s(y)\dd y
 \le \|\rho_\nu^s\|_\infty\int_{B_1}|z|^{1-{\mathsf d}}\dd z+1\le C_T .
\end{equation}
Thus, by oddness,
\begin{align}
 \sum_i F_i(X)&=\frac1N\sum_{i<j}\big(\K(x_i-x_j)+\K(x_j-x_i)\big)=0,\\
 \E E_\nu^s(\bar x_i^s)
 &=\frac12\iint\big(\K(x-y)+\K(y-x)\big)\rho_\nu^s(x)\rho_\nu^s(y)\dd x\dd y=0.
\end{align}
On subtracting the synchronous equations and summing, we obtain
\begin{equation}\label{eq:signed-momentum-comparison}
 \frac1N\sum_i\Delta v_i(t)=-\frac1N\sum_i\int_0^t E_\nu^s(\bar x_i^s)\dd s.
\end{equation}

We choose a direction in which the initial force has positive variance. Indeed, $\rho^\circ$ is continuous and positive on some ball $U$. Writing $E^\circ=\K*\rho^\circ$, we have
\begin{equation}
 \int|E^\circ|^2\rho^\circ=0
 \quad\Longrightarrow\quad E^\circ|_U=0
 \quad\Longrightarrow\quad 0=\operatorname{div}E^\circ|_U
 =|\mathbb S^{{\mathsf d}-1}|\rho^\circ|_U>0 .
\end{equation}
Consequently, some coordinate vector $e$ satisfies
\begin{equation}\label{eq:initial-force-nondegeneracy}
 \sigma^2\coloneqq\E|e\cdot E^\circ(x_1^\circ)|^2>0 .
\end{equation}
For $0<t\le T$, we set
\begin{equation}
 J_i(t)=\frac1t\int_0^t e\cdot E_\nu^s(\bar x_i^s)\dd s,\qquad
 G(t)=\frac1{\sqrt N}\sum_i J_i(t).
\end{equation}
By~\eqref{eq:signed-momentum-comparison},
\begin{equation}
 D_N(T)\ge\left|e\cdot\frac1N\sum_i\Delta v_i(t)\right|
 =\frac{t}{\sqrt N}|G(t)|.
\end{equation}
To use this inequality, we need a single positive time at which the variance is bounded below for every $\nu$. By Assumption~\ref{ass:reference},
\begin{align}
 \sup_{u\le T}\E|\bar v_i^u|^2
 &\le C\int|v|^2\la x\ra^{-m}e^{-c|v|^2}\dd x\dd v<\infty,\\
 \|\bar x_i^s-x_i^\circ\|_2&\le\int_0^s\|\bar v_i^u\|_2\dd u\le C_Ts .
\end{align}
It follows that
\begin{align}
 \|J_i(t)-e\cdot E^\circ(x_i^\circ)\|_2
 &\le\frac1t\int_0^t\left(s\|\partial_t E_\nu\|_\infty
 +\|D_x E_\nu\|_\infty\|\bar x_i^s-x_i^\circ\|_2\right)\dd s\notag\\
 &\le C_T t .\label{eq:time-averaged-reference-force}
\end{align}
We fix $0<t\le T$ so that $C_Tt\le\sigma/2$ and suppress $t$ in $J_i,G$. Under $P_N$, the $J_i$ are independent, identically distributed, and centered. In the fourth moment, each label must occur at least twice to contribute. For two distinct labels, we can choose the two occurrences of the smaller label in $\binom42$ ways. Thus,
\begin{subequations}\label{eq:momentum-fourth-moment}
\begin{align}
 \E G^2&=\E J_1^2\ge(\sigma-C_Tt)^2\ge\sigma^2/4,\\
 \E G^4&=\frac1{N^2}\left[N\E J_1^4+6\binom N2(\E J_1^2)^2\right]\le C_T,
\end{align}
\end{subequations}
since $|J_i|\le\|E_\nu\|_\infty$. Applying the Paley--Zygmund inequality to $G^2$, we obtain
\begin{equation}
 P_N\left(D_N(T)\ge\frac{t\sigma}{\sqrt{8N}}\right)
 \ge P_N\left(G^2\ge\tfrac12\E G^2\right)
 \ge\frac{(\E G^2)^2}{4\E G^4}\ge c'_T .
\end{equation}
On this event, $D_N(T)^p\ge(t\sigma/\sqrt{8N})^p$, which proves the second assertion.
\end{proof}

\begin{remark}[A necessary condition on the diffusivity]\label{rem:necessary-momentum}
By~\eqref{eq:fixed-horizon-momentum-probability} with $p=1$,
\begin{equation}
 \E D_N(T)\le C_T\frac{\sqrt{\nu_N}}{\log N}
 \quad\Longrightarrow\quad
 \frac{c_T c'_T}{\sqrt N}\le C_T\frac{\sqrt{\nu_N}}{\log N}
 \quad\Longrightarrow\quad
 \nu_N\ge(c_Tc'_T/C_T)^2 N^{-1}(\log N)^2 .
\end{equation}
In the plane, this determines the threshold for powers of $N$. Let $\nu_N=N^{-\delta}$, $\delta\ge0$, and suppose the hypotheses of Theorem~\ref{thm:low-dimensional-absolute} hold along the sequence. If $\delta<1$, then for large $N$,
\begin{equation}
 L_0L_N^{1/3}\le (1-\delta)\log N,\qquad
 N^{-1}\exp(L_0 L_N^{1/3})\le\nu_N .
\end{equation}
By $D_N(T)\le TS_N$ and~\eqref{eq:low-dimensional-absolute} in this case, and by~\eqref{eq:fixed-horizon-momentum-probability} in the other case,
\begin{align}
 0\le\delta<1:\quad
 \frac{\log N}{\sqrt{\nu_N}}\E D_N(T)
 &\le C_T N^{-(1-\delta)/2}(\log N)^{3/2}\longrightarrow0,\\
 \delta\ge1:\quad
 \frac{\log N}{\sqrt{\nu_N}}\E D_N(T)
 &\ge c_T c'_T N^{(\delta-1)/2}\log N\longrightarrow\infty.
\end{align}
This determines the comparison with $\sqrt{\nu_N}/\log N$ even though we do not know the optimal order of $\E D_N(T)$. In dimension three, it remains open whether $\E D_N(T)\le C_T\sqrt{\nu_N}/\log N$ for $2/3\le\delta<1$.
\end{remark}

\subsection{Shorter observation intervals and convergence of the laws}
We first keep the dependence on the observation time in the three-dimensional field estimate. We then return to the full interval and examine the error on individual trajectories in both dimensions. Finally, we compare the empirical measure and the marginal laws with the Vlasov solution.

\Needspace{13\baselineskip}
\begin{corollary}[Sharp tracking on shorter intervals]\label{cor:three-dimensional-shorter-observation}
Assume the hypotheses of Theorem~\ref{thm:low-dimensional-absolute} with $\mathsf d=3$. There are $C_1,C_2>0$ depending only on the data and $T$ with the following property. Let $N\ge2$, $0<H\le T$, and $\nu\in\mathcal N$ satisfy
\begin{equation}\label{eq:short-horizon-condition}
 H\le N^{-2/3}
 \qquad\text{or}\qquad
 \nu\ge C_1 N^{-2/3} L_N^{5/3}H\exp\!\big(C_2(H^2L_N)^{1/3}\big).
\end{equation}
For every $0<p<3/2$, uniformly in such $N,H,\nu$,
\begin{equation}\label{eq:sharp-short-horizon}
 c_p N^{-1/3}\le
 \left\|\sup_{0<h\le H}\frac{D_N(h)}h\right\|_{L^p(P_N)}
 \le C_{p,T} N^{-1/3}.
\end{equation}
\end{corollary}
\begin{proof}
By~\eqref{eq:intro-lower} and Corollary~\ref{prop:necessity}, for every $H>0$,
\begin{equation}
 \sup_{0<h\le H}\frac{D_N(h)}h\ge\lim_{h\downarrow0}R_N(h)=\frac1N\sum_i|A_i|,
 \qquad
 P_N\left(\frac1N\sum_i|A_i|\ge cN^{-1/3}\right)\ge c' .
\end{equation}
This proves the lower bound with $c_p=c(c')^{1/p}$. For the upper bound, it suffices by monotonicity to consider $1<p<3/2$. For $H\le H_*=N^{-2/3}$, Remark~\ref{rem:tracking-prescribed-fields} and~\eqref{eq:three-dimensional-small-time} give
\begin{equation}
 \left\|\sup_{0<h\le H}\frac{D_N(h)}h\right\|_p
 \le\left\|\sup_{0<h\le H_*\wedge T}\frac{D_N(h)}h\right\|_p
 \le C_pN^{-1/3}.
\end{equation}
This includes $H=H_*$ and requires no lower bound on $\nu$.

Let $H>H_*$. By~\eqref{eq:finite-tracking}, it suffices to treat large $N$, with a threshold independent of $H,\nu$. We fix $A=A_{12}$ and take
\begin{align}
 a&=(AL_N/N)^{1/3},\qquad r=C_*a[1+H^2\log(2/a)],\\
 B&=2\Gamma r\exp\!\big(\Gamma(H^2\log(2/a))^{1/3}\big)
\end{align}
with $C_*,\Gamma$ as in Lemma~\ref{lem:tracking-agreement}. We write $x=(H^2L_N)^{1/3}$. Since $\log(2/a)\le2L_N$, $1+2x^3\le13\ee^x$, and $q\le6L_N$, we have
\begin{align}
 a\le B&\le 2\Gamma C_*a(1+2x^3)\ee^{2\Gamma x}
 \le26\Gamma C_*a\ee^{(2\Gamma+1)x},\\
 \frac{qa^2H}\nu\le\frac{qB^2H}\nu
 &\le 6(26\Gamma C_*)^2 A^{2/3}\frac{N^{-2/3}L_N^{5/3}H}\nu\ee^{(4\Gamma+2)x}.
\end{align}
As $x\le (T^2L_N)^{1/3}$, we have $B=o(1)$ uniformly in $H$. We choose
\begin{equation}
 C_2=4\Gamma+2,\qquad C_1=\frac{6(26\Gamma C_*)^2 A^{2/3}}{\min(1,\epsilon_0)}.
\end{equation}
The second alternative in~\eqref{eq:short-horizon-condition} gives $qB^2H/\nu\le\min(1,\epsilon_0)$. The left-hand side of the strict inequality in~\eqref{eq:tracking-admissibility} is $B/2$ by our choice of $B$. We may therefore apply Lemma~\ref{lem:tracking-agreement}. On the event $G_H\subset\mathcal G$ constructed in its proof, the field estimate~\eqref{eq:general-concentration} gives
\begin{equation}\label{eq:three-dimensional-horizon-field}
 \sup_{t\le H}\|D_a(t)\|_\infty
 \le\Gamma r\exp\!\big(\Gamma(H^2\log(2/a))^{1/3}\big)=B/2<B .
\end{equation}
Thus, clipping is inactive through time $H$ by~\eqref{eq:agreement-event}. By Proposition~\ref{prop:sharp-horizon}, we obtain the upper bound with a threshold independent of $H,\nu$.
\end{proof}

\begin{remark}[Comparison on the scale of the noise]\label{rem:shorter-observation-noise}
The condition on $\nu$ in~\eqref{eq:short-horizon-condition} is sufficient. For instance, at $H=L_N^{-1/2}$ it reads $\nu\ge C_1e^{C_2}N^{-2/3}L_N^{7/6}$. If $H=N^{-\theta}$ with $0<\theta<2/3$, then
\begin{equation}
 H/H_*=N^{2/3-\theta}\longrightarrow\infty,\qquad
 \exp\!\big(C_2(H^2L_N)^{1/3}\big)=\exp\!\big(C_2(N^{-2\theta}L_N)^{1/3}\big)\longrightarrow1.
\end{equation}
Thus, $\nu\ge 2C_1 N^{-2/3-\theta}L_N^{5/3}$ suffices for all large $N$.

To compare with $\sqrt\nu/\log N$, we fix $0<\gamma<1/2$ and put $n=\log N$, $L=\log(N^{2/3}\nu)$ for $0<\nu\le1$. Suppose
\begin{equation}
 L\ge A_0\log n,\qquad 0<H\le\min(T,c L^{3/2}/\sqrt n).
\end{equation}
Since $L_N\le 2n$ for $N$ large, we may first decrease $c$ and then increase $A_0$ so that
\begin{equation}
 C_2(H^2L_N)^{1/3}\le C_2(2c^2)^{1/3}L\le L/2,\qquad
 C_1 T L_N^{5/3}\le e^{L/2},\qquad n\le e^{(1/2-\gamma)L}.
\end{equation}
The first two inequalities imply~\eqref{eq:short-horizon-condition} since $N^{-2/3}e^L=\nu$. By the last inequality,
\begin{equation}
 \frac{N^{-1/3}}{\sqrt\nu/n}=n e^{-L/2}\le e^{-\gamma L}.
\end{equation}
Taking $p=1$ in~\eqref{eq:sharp-short-horizon}, we obtain
\begin{equation}\label{eq:three-dimensional-shorter-observation}
 \E\left[\sup_{0<h\le H}\frac{D_N(h)}h\right]
 \le C_T N^{-1/3}\le C_T\frac{\sqrt\nu}{n}e^{-\gamma L}.
\end{equation}
\end{remark}

\subsubsection*{Following the same labels over the whole interval}
We return to $H=T$ in dimensions two and three. To follow an individual particle, we allow the time of maximum error to depend on its label. With $e_i$ as in Section~\ref{ssec:direct-transport}, the distinction is between
\begin{equation}
 \sup_{t\le T}\frac1N\sum_i\big(|\Delta x_i(t)|+|\Delta v_i(t)|\big)^p
 \quad\text{and}\quad
 \frac1N\sum_i e_i(T)^p
 =\frac1N\sum_i\sup_{t\le T}\big(|\Delta x_i(t)|+|\Delta v_i(t)|\big)^p.
\end{equation}
The first expression is bounded by the second. On the event of agreement, we shall estimate the second directly. It is in returning to the original law that the difference will matter.

\Needspace{13\baselineskip}
\begin{corollary}[Maximal deviations along the trajectories]\label{cor:label-tracking}
Under the hypotheses of Theorem~\ref{thm:low-dimensional-absolute}, let $N\ge2$, $\nu\in\mathcal N$ satisfy the lower bound in~\eqref{eq:low-dimensional-absolute} and let $1\le p<\mathsf d/(\mathsf d-1)$. Then
\begin{align}
 \left\|\sup_{t\le T}Z_p(t)\right\|_{L^p(P_N)}
 &\le C_{p,T}s_{N,\mathsf d},\label{eq:common-label-time}\\
 \left(\E_{P_N}\frac1N\sum_i e_i(T)^p\right)^{1/p}
 &\le C_{p,T}
 \begin{cases}
 s_{N,2}&\mathsf d=2,\\
 N^{-1/3}+N^{1/2-1/p}&\mathsf d=3.
 \end{cases}\label{eq:separate-label-times}
\end{align}
For the position errors alone, in both dimensions,
\begin{equation}\label{eq:position-label-times}
 \left(\E_{P_N}\frac1N\sum_i\sup_{t\le T}|\Delta x_i(t)|^p\right)^{1/p}
 \le C_{p,T}s_{N,\mathsf d}.
\end{equation}
\end{corollary}
\begin{proof}
\emph{On the event of agreement.}
For large $N$, we choose $D=12$ and $A=A_{12}$ in Lemma~\ref{rem:tracking-parameters} in either dimension. We use the event $G=G_T$ of Lemma~\ref{lem:tracking-agreement}. We first take $p>1$. In the plane, by~\eqref{eq:tracking-higher-label} with the terms used in Proposition~\ref{prop:common-radius},
\begin{align}
 \Big\|\1_G\|e(T)\|_{\ell^p_i}\Big\|_{L^p(Q)}
 &\le C_{p,T}\left\|\int_0^T
 \big(\|I_a(t)\|_2+a^2+\|F^{\loc}(t)\|_{\ell^p_i}\big)\dd t\right\|_{L^p(Q)}\notag\\
 &\le C'_{p,T}T\left(\sqrt{\kappa_a/N}+a^2+a\right)
 \le C''_{p,T}s_{N,2}.
\end{align}
In dimension three, we take $N$ large enough that $H_*\le T$. By~\eqref{eq:tracking-higher-label} with the terms used in Proposition~\ref{prop:sharp-horizon},
\begin{align}
 \Big\|\1_G\|e(T)\|_{\ell^p_i}\Big\|_{L^p(Q)}
 &\le C_{p,T}\left\|\int_0^T
 \big(\|I_\ell(t)\|_2+\ell J(t)+\|\Lambda(t)\|_{\ell^p_i}\big)\dd t\right\|_{L^p(Q)}\notag\\
 &\le C'_{p,T}T\left((N\ell)^{-1/2}+\ell+\ell\right)
 \le C''_{p,T}N^{-1/3}.
\end{align}
In the second line, we used~\eqref{refiid}, \eqref{prefixJ} at $h=T$ and~\eqref{nearLp}. For $p=1$, both estimates follow by monotonicity in the label and probability norms from any one admissible exponent greater than one.

We set $\B=\mathcal A^c\cup(\mathcal A\cap G^c)$, with $\mathcal A=\mathcal A_N$ in dimension three. By conditioning,
\begin{align}
 \E_{P_N}\left[\1_{\B^c}\frac1N\sum_i e_i(T)^p\right]
 &=P_N(\mathcal A)\E_Q\left[\1_G\frac1N\sum_i e_i(T)^p\right]
 \le C_{p,T}s_{N,\mathsf d}^p,\\
 b:=P_N(\B)&\le P_N(\mathcal A^c)+Q(G^c)
 \le\begin{cases}C_T N^{-12}&\mathsf d=2,\\ C_T/N&\mathsf d=3.\end{cases}
\end{align}
For the last inequality, we used Lemma~\ref{lem:planar-integrated-hierarchy}, \eqref{eq:three-dimensional-row-failure} and the choice of $D$. In the rest of the proof, we work under $P_N$.

\emph{Energy bounds on the exceptional event.}
We write $V_i=\sup_{t\le T}|\bar v_i^t|$. By~\eqref{eq:reference} and the initial velocity bound, $\sup_i\E V_i^u\le C_{u,T}$ for all $u>0$. We set
\begin{equation}
 \mathsf H_N^{\max}=\begin{cases}
 \sup_{t\le T}\mathsf H_N^{\loc,1}(t)&\mathsf d=2,\\
 \sup_{t\le T}\mathsf H_N(t)&\mathsf d=3 .
 \end{cases}
\end{equation}
For $p\le2$, the two uses of the kinetic energy are
\begin{align}
 \sup_{t\le T}\|v^t\|_{\ell^p_i}
 &\le\sup_{t\le T}\left(\frac1N\sum_i|v_i^t|^2\right)^{1/2}\le\sqrt{2\mathsf H_N^{\max}},\\
 \sup_{t\le T}|v_i^t|
 &\le\sup_{t\le T}\left(\sum_j|v_j^t|^2\right)^{1/2}\le\sqrt{2N\mathsf H_N^{\max}}.
\end{align}
Integrating $\Delta v_i$ to estimate $\Delta x_i$, we obtain
\begin{align}
 \sup_{t\le T}Z_p(t)
 &\le(1+T)\sup_{t\le T}\|\Delta v(t)\|_{\ell^p_i}
 \le(1+T)\big(\sqrt{2\mathsf H_N^{\max}}+\|V\|_{\ell^2_i}\big),\\
 e_i(T)&\le(1+T)\sup_{t\le T}|\Delta v_i(t)|
 \le(1+T)\big(\sqrt{2N\mathsf H_N^{\max}}+V_i\big).
\end{align}

In the plane, by~\eqref{eq:planar-coarse-local-energy} and Jensen's inequality,
\begin{align}
 \E\|e(T)\|_{\ell^2_i}^4
 &\le C_T\left(N^2\E(\mathsf H_N^{\max})^2+\frac1N\sum_i\E V_i^4\right)\le C'_T N^2,\\
 \left(\E\left[\1_\B\frac1N\sum_i e_i(T)^p\right]\right)^{1/p}
 &\le b^{1/p-1/4}\left(\E\|e(T)\|_{\ell^2_i}^4\right)^{1/4}\notag\\
 &\le C_T N^{1/2-12(1/p-1/4)}\le C'_T s_{N,2}.
\end{align}
This controls both maxima in the plane.

In three dimensions, for a common time we use~\eqref{eq:three-dimensional-energy-moments} with exponent $3/2$. Thus,
\begin{align}
 \E\left[\sup_{t\le T}Z_p(t)^3\right]
 &\le C_T\left(\E(\mathsf H_N^{\max})^{3/2}+\frac1N\sum_i\E V_i^3\right)\le C'_T,\\
 \left\|\1_\B\sup_{t\le T} Z_p(t)\right\|_p
 &\le C_T b^{1/p-1/3}\le C'_T N^{-1/3}
 \qquad(1\le p<3/2).
\end{align}

\emph{Separate maximizing times in three dimensions.}
To allow for the factor $\sqrt N$ in the bound for $e_i(T)$, we use the variance estimate in the proof of Lemma~\ref{lem:three-dimensional-exceptions}. For the martingale $M$ in~\eqref{eq:sqrt-energy}, we have
\begin{equation}
 \Var\mathsf H_N(0)\le C/N,\qquad
 \E\sup_{t\le T}|M_t|^2\le4\E\la M\ra_T\le C_T/N .
\end{equation}
Square~\eqref{eq:sqrt-energy}, separate the mean of $\mathsf H_N(0)$ and apply Cauchy--Schwarz to the centered part. Since $b\le C_T/N$,
\begin{align}
 \E[\1_\B \mathsf H_N^{\max}]
 &\le C_T\left(b+\E[\1_\B\mathsf H_N(0)]+\E\sup_{t\le T}|M_t|^2\right)\notag\\
 &\le C'_T\left(b(1+\E\mathsf H_N(0))+
 \sqrt{b\Var\mathsf H_N(0)}+N^{-1}\right)\le C''_T/N .
\end{align}
It follows that
\begin{align}
 \E\left[\1_\B\frac1N\sum_i e_i(T)^2\right]
 &\le C_T\left(N\E[\1_\B \mathsf H_N^{\max}]+\frac1N\sum_i\E V_i^2\right)\le C'_T,\\
 \left(\E\left[\1_\B\frac1N\sum_i e_i(T)^p\right]\right)^{1/p}
 &\le b^{1/p-1/2}\left(\E\left[\1_\B\frac1N\sum_i e_i(T)^2\right]\right)^{1/2}
 \le C_T N^{1/2-1/p}.
\end{align}
For the finitely many remaining $N$, the unconditional estimate
\begin{equation}
 \left(\E\frac1N\sum_i e_i(T)^p\right)^{1/p}
 \le C_T\left(N\E \mathsf H_N^{\max}+\frac1N\sum_i\E V_i^2\right)^{1/2}\le C'_T\sqrt N
\end{equation}
suffices after increasing $C_{p,T}$. This proves~\eqref{eq:common-label-time} and~\eqref{eq:separate-label-times}.

Finally, for positions the time integral allows us to use a common time inside the norm. Indeed,
\begin{equation}
 \left\|\left(\sup_{t\le T}|\Delta x_i(t)|\right)_i\right\|_{\ell^p_i}
 \le\int_0^T\|\Delta v(u)\|_{\ell^p_i}\dd u
 \le T\sup_{t\le T}Z_p(t).
\end{equation}
Taking the $L^p(P_N)$ norm and using~\eqref{eq:common-label-time} proves~\eqref{eq:position-label-times}.
\end{proof}

\subsubsection*{The joint law of the first $k$ trajectories}
We write $z_i=(x_i,v_i)$ and $\bar z_i=(\bar x_i,\bar v_i)$ for the entire paths on $[0,T]$. We use the phase norm $|(x,v)|=|x|+|v|$ and put
\begin{align}
 \mathcal L_{N,k}&=\law_{P_N}(z_1,\ldots,z_k),&
 \mathcal L_\nu&=\law_{P_N}(\bar z_1),\\
 F_{N,k}^t&=\law_{P_N}(z_1^t,\ldots,z_k^t),&
 \mu_N^t&=\frac1N\sum_{i=1}^N\delta_{z_i^t}.
\end{align}
Let $\pi_x$ denote projection onto the position paths, componentwise for several labels. On $k$ copies of a normed space, we take the distance
\begin{equation}
 d_p(z,z')=\left(\sum_{i=1}^k\|z_i-z_i'\|^p\right)^{1/p},
\end{equation}
using the supremum norm for paths and the phase norm at a fixed time. We use $W_p$ for the infimum over couplings of the $L^p$ norm of this distance, allowing the value $+\infty$. When the initial position has a finite $p$th moment, all laws below belong to the usual Wasserstein spaces by the velocity estimates above.

\Needspace{13\baselineskip}
\begin{corollary}[Path laws and time marginals]\label{cor:tracking-path-laws}
Under the hypotheses of Corollary~\ref{cor:label-tracking}, for $1\le k\le N$,
\begin{align}
 W_p(\mathcal L_{N,k},\mathcal L_\nu^{\otimes k})
 &\le C_{p,T} k^{1/p}
 \begin{cases}
 s_{N,2}&\mathsf d=2,\\
 N^{-1/3}+N^{1/2-1/p}&\mathsf d=3,
 \end{cases}\label{eq:tracking-path-laws}\\
 W_p\big((\pi_x)_\#\mathcal L_{N,k},((\pi_x)_\#\mathcal L_\nu)^{\otimes k}\big)
 &\le C_{p,T}k^{1/p}s_{N,\mathsf d},\label{eq:tracking-position-laws}\\
 \sup_{t\le T}W_p\big(F_{N,k}^t,(f_\nu^t)^{\otimes k}\big)
 &\le C_{p,T}k^{1/p}s_{N,\mathsf d}.\label{eq:tracking-phase-laws}
\end{align}
\end{corollary}
\begin{proof}
Under $P_N$, the reference paths are independent and the pairs $(z_i,\bar z_i)$ are exchangeable. We use the first $k$ pairs as a coupling. By~\eqref{eq:separate-label-times},
\begin{align}
 W_p^p(\mathcal L_{N,k},\mathcal L_\nu^{\otimes k})
 &\le\sum_{i=1}^k\E_{P_N}\sup_{t\le T}|z_i^t-\bar z_i^t|^p
 = k\E_{P_N}\frac1N\sum_{i=1}^N e_i(T)^p .
\end{align}
This proves~\eqref{eq:tracking-path-laws}. We use the same coupling in two ways. For~\eqref{eq:tracking-position-laws}, we project each trajectory onto its position path. For~\eqref{eq:tracking-phase-laws}, we evaluate each phase trajectory at the same time $t$. We obtain
\begin{align}
 W_p^p\big((\pi_x)_\#\mathcal L_{N,k},((\pi_x)_\#\mathcal L_\nu)^{\otimes k}\big)
 &\le k\E_{P_N}\frac1N\sum_i\sup_{t\le T}|\Delta x_i(t)|^p,\\
 W_p^p\big(F_{N,k}^t,(f_\nu^t)^{\otimes k}\big)
 &\le k\E_{P_N}Z_p(t)^p\le k\E_{P_N}\sup_{u\le T} Z_p(u)^p .
\end{align}
The first line gives~\eqref{eq:tracking-position-laws} by~\eqref{eq:position-label-times}. In the second line, the bound in~\eqref{eq:common-label-time} is uniform in $t$, which proves~\eqref{eq:tracking-phase-laws}.
\end{proof}

\Needspace{12\baselineskip}
\begin{remark}[The range of moments for the full trajectories]\label{rem:tracking-path-orders}
In dimension three, we obtain from~\eqref{eq:tracking-path-laws} the same rate as~\eqref{eq:tracking-phase-laws} up to and including $p=6/5$, since
\begin{equation}
 N^{1/2-1/p}\le N^{-1/3}\quad\Longleftrightarrow\quad p\le6/5 .
\end{equation}
For $6/5<p<3/2$, we still have convergence for each fixed $k$. We do not know whether the rate for the full trajectories changes at $6/5$.

To locate the loss in the proof, we leave the position error unchanged and truncate only the velocity error. For $R>0$, put
\begin{equation}
 d_R(z,z')=\sup_{0\le t\le T}
 \big(|x^t-x^{\prime t}|+\min\{|v^t-v^{\prime t}|,R\}\big).
\end{equation}
This is a distance since $(a+b)\wedge R\le(a\wedge R)+(b\wedge R)$ for $a,b\ge0$. For probability laws $\mu,\mu'$ of $k$ paths, define $W_{p,R}$ by
\begin{equation}
 W_{p,R}^p(\mu,\mu')=\inf_{\pi}\int\sum_{i=1}^k d_R(z_i,z'_i)^p\dd\pi(z_1,\ldots,z_k,z'_1,\ldots,z'_k),
\end{equation}
where the infimum is over couplings of $\mu$ and $\mu'$. Under the hypotheses of Corollary~\ref{cor:tracking-path-laws} with $\mathsf d=3$, for $1\le p<3/2$, $1\le k\le N$ and every $R>0$,
\begin{equation}\label{eq:tracking-velocity-truncation}
 W_{p,R}(\mathcal L_{N,k},\mathcal L_\nu^{\otimes k})
 \le C_{p,T}k^{1/p}\big(N^{-1/3}+N^{-1/p}\min\{R,\sqrt N\}\big).
\end{equation}

Indeed, for all sufficiently large $N$ we have, with $\B=\mathcal A_N^c\cup(\mathcal A_N\cap G^c)$ as in the proof of Corollary~\ref{cor:label-tracking},
\begin{equation}
 P_N(\B)\le C_T/N,\qquad
 \E_{P_N}\left[\1_{\B^c}\frac1N\sum_i e_i(T)^p\right]\le C_{p,T}N^{-p/3}.
\end{equation}
We can use~\eqref{eq:position-label-times} on the whole space. Thus, on $\B$, we need only truncate the velocity error. For each label,
\begin{equation}
 d_R(z_i,\bar z_i)
 \le\1_{\B^c}e_i(T)+\1_\B\sup_{t\le T}|\Delta x_i(t)|+R\1_\B .
\end{equation}
By exchangeability of the synchronous coupling under $P_N$ and Minkowski's inequality on the product of $P_N$ with the uniform measure on the labels,
\begin{align}
 k^{-1/p}W_{p,R}(\mathcal L_{N,k},\mathcal L_\nu^{\otimes k})
 &\le\left(\E_{P_N}\frac1N\sum_i d_R(z_i,\bar z_i)^p\right)^{1/p}\notag\\
 &\le\left(\E_{P_N}\left[\1_{\B^c}\frac1N\sum_i e_i(T)^p\right]\right)^{1/p}\notag\\
 &\quad+\left(\E_{P_N}\frac1N\sum_i\sup_{t\le T}|\Delta x_i(t)|^p\right)^{1/p}
      +R P_N(\B)^{1/p}\notag\\
 &\le C_{p,T}\big(N^{-1/3}+RN^{-1/p}\big).
\end{align}
On the other hand, $d_R(z_i,\bar z_i)\le e_i(T)$. By~\eqref{eq:separate-label-times}, for every $N\ge2$,
\begin{align}
 \left(\E_{P_N}\frac1N\sum_i d_R(z_i,\bar z_i)^p\right)^{1/p}
 &\le \left(\E_{P_N}\frac1N\sum_i e_i(T)^p\right)^{1/p}\notag\\
 &\le C_{p,T}\big(N^{-1/3}+\sqrt N\,N^{-1/p}\big).
\end{align}
Taking the smaller bound proves~\eqref{eq:tracking-velocity-truncation} for large $N$. For the finitely many remaining $N$, the last display is bounded by $C'_{p,T}N^{-1/3}$ independently of $R$.

In particular, we may let the truncation height tend to infinity. Indeed,
\begin{equation}
 RN^{-1/p}\le N^{-1/3}
 \quad\Longleftrightarrow\quad R\le N^{1/p-1/3}.
\end{equation}
Since $1/p-1/3>1/3$ for $p<3/2$, the same choice $R=N^{1/3}$ gives
\begin{equation}
 W_{p,N^{1/3}}(\mathcal L_{N,k},\mathcal L_\nu^{\otimes k})
 \le C_{p,T} k^{1/p}N^{-1/3}\qquad(1\le p<3/2).
\end{equation}
\end{remark}

\subsubsection*{The empirical measure in three dimensions}
The coupling controls the cost of replacing the interacting particles by independent samples. The cost of replacing the samples by their common law also depends on the dimension of phase space. We separate the moment needed to estimate this cost from the regularity needed to pass to zero diffusivity.
\Needspace{14\baselineskip}
\begin{corollary}[Empirical measure and marginal laws]\label{cor:three-dimensional-chaos}
Assume the hypotheses of Theorem~\ref{thm:low-dimensional-absolute} with $\mathsf d=3$, $N\ge2$, and $\nu\in\mathcal N$ in the window~\eqref{eq:low-dimensional-absolute}. If $\int |x|^2\rho^\circ(x)\dd x<\infty$, then
\begin{equation}\label{eq:empirical-noisy-reference}
 \E\sup_{t\le T} W_1(\mu_N^t,f_\nu^t)\le C_T N^{-1/6}.
\end{equation}
Without this additional moment hypothesis, for $1\le k\le N$,
\begin{equation}\label{eq:chaos-noisy-reference}
 \sup_{t\le T} W_1(F_{N,k}^t,(f_\nu^t)^{\otimes k})\le C_T k N^{-1/3}.
\end{equation}
Assume in addition~\eqref{eq:reference-finite-regularity-data} for some $m_0>3$. Let $f_0$ be the solution at $\nu=0$ given by Proposition~\ref{prop:low-dim-reference-regularity}, even if $0\notin\mathcal N$. Then
\begin{equation}\label{eq:empirical-zero-reference}
 \int |x|^2\rho^\circ(x)\dd x<\infty
 \quad\Longrightarrow\quad \E\sup_{t\le T} W_1(\mu_N^t,f_0^t)\le C_T(N^{-1/6}+\nu)\,.
\end{equation}
Without any spatial moment assumption, for~$1\le k\le N$,
\begin{equation}\label{eq:chaos-zero-reference}
 \sup_{t\le T} W_1(F_{N,k}^t,(f_0^t)^{\otimes k})\le C_T k(N^{-1/3}+\nu)\,.
\end{equation}
\end{corollary}
\begin{proof}
\emph{Identification of the reference solutions.}
The estimate~\eqref{eq:chaos-noisy-reference} follows from~\eqref{eq:tracking-phase-laws} at $p=1$. To compare with~$f_0$ under~\eqref{eq:reference-finite-regularity-data}, fix~$\nu\in\mathcal N$. By Assumption~\ref{ass:reference},
\begin{equation}
 \sup_{t\le T}\|\rho_\nu^t\|_\infty
 \le C\int_{\R^3}e^{-c|v|^2}\dd v<\infty\,.
\end{equation}
The solution is continuous in~$L^1$ by pointwise continuity and conservation of mass. Indeed, by dominated convergence, as~$s\to t$,
\begin{equation}
 \|f_\nu^s-f_\nu^t\|_1
 =2-2\int\min(f_\nu^s,f_\nu^t)\dd z\longrightarrow 2-2\int f_\nu^t\dd z=0\,.
\end{equation}
It therefore coincides with the solution of Proposition~\ref{prop:low-dim-reference-regularity} by uniqueness in~\eqref{eq:reference-weak-class}. We need no estimate of the fourth derivatives of the given solution.

\emph{The first $k$ labels.}
Under~\eqref{eq:reference-finite-regularity-data}, the identification just proved and~\eqref{eq:low-dim-ref-vanishing-noise} give
\begin{equation}
 \sup_{t\le T}W_1(f_\nu^t,f_0^t)\le C_T\nu .
\end{equation}
For any coupling $\pi$ of $f_\nu^t,f_0^t$, its $k$-fold product has cost
\begin{equation}
 \int\sum_{i=1}^k|z_i-z'_i|\dd\pi^{\otimes k}
 =k\int|z-z'|\dd\pi(z,z').
\end{equation}
Taking the infimum and using the triangle inequality, we obtain
\begin{equation}
 W_1(F_{N,k}^t,(f_0^t)^{\otimes k})
 \le C_T k N^{-1/3}+kW_1(f_\nu^t,f_0^t)
 \le C_T k(N^{-1/3}+\nu),
\end{equation}
as claimed in~\eqref{eq:chaos-zero-reference}.

\emph{Sampling at a fixed time.}
We set
\begin{equation}
 \bar\mu_N^t=\frac1N\sum_i\delta_{\bar z_i^t},\qquad w_N(t)=W_1(\bar\mu_N^t,f_\nu^t).
\end{equation}
We now assume $\int |x|^2\rho^\circ(x)\dd x<\infty$. This follows, for example, from~\eqref{eq:initial-data-polynomial-gaussian-envelope} with $m>5$. By~\eqref{eq:reference},
\begin{align}
 \sup_{t\le T}|\bar v_i^t|&\le|v_i^\circ|+T\|E_\nu\|_\infty+\sqrt2\sup_{t\le T}|W_i(t)|,\\
 \E\sup_{t\le T}|\bar z_i^t|^2
 &\le 2\E|x_i^\circ|^2+2(1+T)^2\E\sup_{t\le T}|\bar v_i^t|^2\le C_T .
\end{align}
We apply the result of Fournier and Guillin \cite[Theorem~1]{FG} with dimension six, cost exponent one, and moment exponent two. By equivalence of the phase norm and the Euclidean norm,
\begin{equation}
 \E w_N(t)\le C_T\big(N^{-1/6}+N^{-(2-1)/2}\big)\le C'_T N^{-1/6}.
\end{equation}
Let $w_N^{(i)}(t)$ be obtained by replacing $\bar z_i^t$ by an independent copy $\bar z_i^{\prime t}$. Coupling the other $N-1$ atoms to themselves gives
\begin{equation}
 |w_N(t)-w_N^{(i)}(t)|\le N^{-1}|\bar z_i^t-\bar z_i^{\prime t}|.
\end{equation}
By the Efron--Stein inequality~\cite{ES} in the form of~\cite[Theorem~3.1]{BoucheronLugosiMassart},
\begin{equation}
 \Var w_N(t)\le\frac12\sum_i\E|w_N(t)-w_N^{(i)}(t)|^2
 \le\frac1{2N^2}\sum_i\E|\bar z_i^t-\bar z_i^{\prime t}|^2\le C_T/N.
\end{equation}

\emph{Taking the supremum in time.}
We set $M=\lceil\sqrt N\rceil$, $h=T/M$, $t_j=jh$ for $0\le j\le M$. At the left endpoints,
\begin{align}
 \E\max_{j<M}w_N(t_j)
 &\le \max_{j<M}\E w_N(t_j)+\E\left(\sum_{j<M}|w_N(t_j)-\E w_N(t_j)|^2\right)^{1/2}\notag\\
 &\le C_T N^{-1/6}+\left(\sum_{j<M}\Var w_N(t_j)\right)^{1/2}
 \le C'_T(N^{-1/6}+N^{-1/4}).\label{eq:reference-sampling-mesh}
\end{align}
For the intervals between these times, we set
\begin{equation}
 \omega_i=\max_{j<M}\sup_{0\le u\le h}|\bar z_i^{t_j+u}-\bar z_i^{t_j}|.
\end{equation}
Brownian scaling and the reflection principle give
\begin{equation}
 \E\sup_{u\le h}|W_i(t_j+u)-W_i(t_j)|^8
 =h^4\E\sup_{u\le1}|W_i(u)|^8\le C h^4.
\end{equation}
Bounding the eighth power of the maximum by the sum of the eighth powers, we obtain from~\eqref{eq:reference}
\begin{align}
 \E\omega_i
 &\le h\E\sup_{t\le T}|\bar v_i^t|+h\|E_\nu\|_\infty
 +\sqrt2\left(\sum_{j<M}\E\sup_{u\le h}|W_i(t_j+u)-W_i(t_j)|^8\right)^{1/8}\notag\\
 &\le C_T(h+M^{1/8}h^{1/2})\le C'_T M^{-3/8}\le C'_T N^{-3/16}.\label{eq:reference-sampling-modulus}
\end{align}
For $t_j\le t\le t_{j+1}$, we couple each sample to its value at $t_j$. We use the law of one such pair to couple the two reference densities. We thus obtain
\begin{align}
 w_N(t)&\le W_1(\bar\mu_N^t,\bar\mu_N^{t_j})+w_N(t_j)+W_1(f_\nu^{t_j},f_\nu^t)\notag\\
 &\le\frac1N\sum_i|\bar z_i^t-\bar z_i^{t_j}|+w_N(t_j)+\E|\bar z_1^{t_j}-\bar z_1^t|\notag\\
 &\le\frac1N\sum_i\omega_i+w_N(t_j)+\E\omega_1 .
\end{align}
By~\eqref{eq:reference-sampling-mesh} and~\eqref{eq:reference-sampling-modulus},
\begin{equation}
 \E\sup_{t\le T}w_N(t)\le\E\max_{j<M}w_N(t_j)+2\E\omega_1
 \le C_T(N^{-1/6}+N^{-1/4}+N^{-3/16})\le C'_T N^{-1/6}.
\end{equation}
Finally, at each $t\le T$ the synchronous coupling gives
\begin{equation}
 W_1(\mu_N^t,\bar\mu_N^t)\le\frac1N\sum_i|z_i^t-\bar z_i^t|\le D_N(T),\qquad
 \E D_N(T)\le T\E S_N\le C_T N^{-1/3}
\end{equation}
by Theorem~\ref{thm:low-dimensional-absolute}. The triangle inequality gives the first bound below. Under~\eqref{eq:reference-finite-regularity-data}, we also compare with the solution $f_0$ at zero diffusivity, at the additional cost of transporting $f_\nu^t$ to $f_0^t$.
\begin{subequations}\label{eq:empirical-three-errors}
\begin{align}
 \sup_{t\le T}W_1(\mu_N^t,f_\nu^t)&\le D_N(T)+\sup_{t\le T}w_N(t),\\
 \sup_{t\le T}W_1(\mu_N^t,f_0^t)&\le D_N(T)+\sup_{t\le T}w_N(t)+\sup_{t\le T}W_1(f_\nu^t,f_0^t).
\end{align}
\end{subequations}
We take expectations in both lines. The bounds on $\E D_N(T)$ and $\E\sup_{t\le T}w_N(t)$ give~\eqref{eq:empirical-noisy-reference}. In the second line, we also use~\eqref{eq:low-dim-ref-vanishing-noise} to bound the last term by $C_T\nu$, which proves~\eqref{eq:empirical-zero-reference}.
\end{proof}

In particular, under the hypotheses of Theorem~\ref{thm:tracking-main} in three dimensions, the stretched envelope gives the second spatial moment and Proposition~\ref{prop:low-dim-reference-regularity} gives the reference bounds. For every~$\nu_N\to0$ in the stated window, \eqref{eq:empirical-zero-reference} and~\eqref{eq:chaos-zero-reference} then give convergence to the Vlasov--Poisson solution, with~$k$ fixed in the latter estimate. The contribution from the change of diffusivity is of lower order in these bounds when
\begin{equation}
 \nu_N=o(N^{-1/6})\quad\text{in~\eqref{eq:empirical-zero-reference}}\,,\qquad
 \nu_N=o(N^{-1/3})\quad\text{in~\eqref{eq:chaos-zero-reference}}\,.
\end{equation}

\Needspace{25\baselineskip}
\begin{remark}[Sharpness of the empirical rate]\label{rem:phase-quantization}
The power $1/6$ in~\eqref{eq:empirical-noisy-reference} is optimal at every time. Indeed, by Assumption~\ref{ass:reference},
\begin{equation}
 M:=\sup_{\nu\in\mathcal N}\sup_{t\le T}\|f_\nu^t\|_\infty<\infty .
\end{equation}
For any probability measure $\eta_N$ supported on at most $N$ points, we take balls for the phase norm and put
\begin{equation}
 r=(2MN|B_1|)^{-1/6},\qquad
 U=\bigcup_{z\in\supp\eta_N}B_r(z).
\end{equation}
Then
\begin{equation}
 \int_U f_\nu^t(z)\dd z\le M|U|\le MN|B_1|r^6=\tfrac12 .
\end{equation}
Every coupling transports the mass outside $U$ by at least $r$. Thus, for all $0\le t\le T$ and $\nu\in\mathcal N$,
\begin{equation}\label{eq:phase-quantization-lower}
 W_1(f_\nu^t,\eta_N)\ge r\int_{U^c}f_\nu^t(z)\dd z\ge r/2\ge c_T N^{-1/6}.
\end{equation}
Under~\eqref{eq:reference-finite-regularity-data}, the same argument applies to $f_0$ even if $0\notin\mathcal N$. Indeed, by~\eqref{eq:reference-finite-regularity-bound},
\begin{equation}
 M_0':=\sup_{t\le T}\|f_0^t\|_\infty
 \le\sup_{t\le T}\|\la v\ra^{m_0}f_0^t\|_\infty<\infty .
\end{equation}
Taking $r=(2M_0'N|B_1|)^{-1/6}$ in~\eqref{eq:phase-quantization-lower} with $f_0$ in place of $f_\nu$, we obtain
\begin{equation}
 W_1(f_0^t,\eta_N)\ge\tfrac12(2M_0'N|B_1|)^{-1/6}\ge c_TN^{-1/6}
 \qquad(0\le t\le T).
\end{equation}
In particular, with $\eta_N=\mu_N^t$, the term $N^{-1/6}$ in~\eqref{eq:empirical-zero-reference} is necessary at every time.

At $t=0$, the lower bound holds even for an arbitrary probability density $f^\circ$. We choose a bounded set $A$ of positive volume on which $f^\circ\ge c>0$. With $r=(|A|/(2N|B_1|))^{1/6}$, the same union satisfies $|U|\le|A|/2$, whence
\begin{equation}
 W_1(f^\circ,\eta_N)\ge cr|A\setminus U|\ge cr|A|/2 .
\end{equation}
The argument gives no lower bound for the cost of changing the diffusivity or for the error in the marginal laws.
\end{remark}

\Needspace{27\baselineskip}
\section{Tracking on the line}\label{sec:line}
On the line, the force exerted by one particle on another depends only on their order. If we know the largest displacement of a particle from its reference position, we can therefore bound the force from above and below by counting reference particles. We shall use order a second time to obtain a lower bound. Two reference characteristics started with the same velocity and driven by the same Brownian motion remain in their initial order. Thus, the difference of the fields along them cannot change sign, even on a long time interval.

Throughout this section,~$\K=\operatorname{sign}$, with~$\K(0)=0$. We assume that the initial probability density satisfies
\begin{equation}\label{eq:one-dimensional-data}
 0\le f^\circ(x,v)\le g(v)\quad\text{for a.e. }(x,v)\in\R^2\,,
 \qquad M:=\int_\R g(v)\dd v<\infty\,.
\end{equation}
For instance, we may take~$g(v)=C(1+|v|)^{-1-\eta}$ for any~$\eta>0$. In particular, we impose no moment condition on the initial velocity. We use the synchronous coupling of~\eqref{eq:particles} and~\eqref{eq:reference}. In addition to~$R_N(t)$, $S_N$, and~$D_N(t)$ of~\eqref{eq:tracking} and~\eqref{eq:undivided-tracking}, put
\begin{equation}
 S_N^{\max}=\sup_{0<t\le T}\frac1t\max_{1\le i\le N}
 \big(|\Delta v_i(t)|+|\Delta x_i(t)|\big)\,.
\end{equation}

\begin{theorem}[One-dimensional tracking]\label{thm:one-dimensional-sharp}
We fix~$T>0$, $N\ge2$, and~$0\le\nu\le1$, and assume~\eqref{eq:one-dimensional-data}. For every~$r>0$,
\begin{equation}\label{eq:one-dimensional-optimal}
 \E[S_N^{\max}]\le\frac C{\sqrt N}\,,\qquad
 P_N\left(S_N^{\max}>\frac C{\sqrt N}+r\right)\le e^{-Nr^2/C}\,.
\end{equation}
For every~$0<\eta<1$,
\begin{equation}\label{eq:line-simultaneous}
 P_N\left(a_\eta\le\sqrt N\inf_{0<t\le T}R_N(t)
 \le\sqrt N S_N^{\max}\le b_\eta\right)\ge1-\eta\,.
\end{equation}
At each~$0<t\le T$, for every~$\varepsilon>0$,
\begin{equation}\label{eq:line-small-ball}
 P_N\big(\sqrt N R_N(t)<\varepsilon\big)\le C_*\varepsilon+2^{-N}\,.
\end{equation}
In particular, for~$0<t\le T$ and~$p>0$,
\begin{align}
 P_N\left(S_N\ge\frac c{\sqrt N}\right)
 &\ge P_N\left(R_N(t)\ge\frac c{\sqrt N}\right)\ge c\,,\label{eq:one-dimensional-lower}\\
 \frac{c_p}{\sqrt N}\le\Big\|\inf_{0<s\le T}R_N(s)\Big\|_p
 &\le\|R_N(t)\|_p\le\frac{\|D_N(t)\|_p}t
 \le\|S_N\|_p\le\|S_N^{\max}\|_p\le\frac{C_p}{\sqrt N}\,.\label{eq:line-moments}
\end{align}
All constants are positive and independent of~$N$ and~$\nu$. In~\eqref{eq:line-small-ball}--\eqref{eq:line-moments}, they are also independent of~$t\in(0,T]$. Apart from the indicated dependence on~$\eta$ and~$p$, the constants~$C,b_\eta,C_p$ depend only on~$M,T$, and~$c,a_\eta,c_p,C_*$ only on~$f^\circ,T$.
\end{theorem}

The distinction between~\eqref{eq:line-simultaneous} and~\eqref{eq:line-small-ball} concerns the choice of the time. In~\eqref{eq:line-simultaneous}, we may choose the time after observing the trajectories. In~\eqref{eq:line-small-ball}, we prescribe it in advance and obtain the dependence on~$\varepsilon$.

To see why the position error enters the lower bound, we sum the velocity errors over the labels. The particle forces cancel in pairs, leaving the negative of a sum of independent time integrals of the reference field. The sum of the velocity errors may vanish at some time. It is also the derivative of the sum of the position errors. We shall estimate the probability that a function and its derivative are both small somewhere in a given time interval.

We construct the two dynamics in Sections~\ref{ssec:line-reference} and~\ref{ssec:line-particles}. Section~\ref{ssec:line-empirical} gives two estimates on the ranks of independent paths. We compare the trajectories in Section~\ref{ssec:line-comparison} and estimate the distributions of the integrated fields in Section~\ref{ssec:line-integrated}. We conclude the proof in Section~\ref{ssec:line-conclusion}.

\subsection{The reference equation}\label{ssec:line-reference}

The velocity in the transport term need not be integrable against the solution. We first show how to identify the solution for a prescribed field without taking a velocity moment.

\begin{lemma}[Representation for a prescribed field]\label{lem:line-linear}
Let~$T>0$, $0\le\nu\le1$, and~$E\in C([0,T]\times\R)$ with
\begin{equation}
 \|E\|_\infty\le1\,,\qquad \sup_{0\le s\le T}\Lip(E_s)\le 2B<\infty\,.
\end{equation}
Let~$(\mu_s)_{0\le s\le T}$ be a narrowly continuous family of probability measures on~$\R^2$ with~$\mu_0(\dd z)=f^\circ(z)\dd z$. Suppose that for every~$\varphi\in C_c^\infty(\R^2)$ and~$0\le t\le T$,
\begin{equation}\label{eq:line-weak}
 \int\varphi\dd\mu_t-\int\varphi(z)f^\circ(z)\dd z
 =\int_0^t\int\big(v\partial_x\varphi+E_s\partial_v\varphi
                 +\nu\partial_{vv}\varphi\big)\dd\mu_s\dd s\,.
\end{equation}
Then~$\mu_t=\law(X_E(t),V_E(t))$, where
\begin{align}
 X_E(t)&=x^\circ+\int_0^t V_E(s)\dd s\,,&
 V_E(t)&=v^\circ+\int_0^t E_s(X_E(s))\dd s+\sqrt{2\nu}W_t\,,
\end{align}
and~$(x^\circ,v^\circ)$ has law~$\mu_0$ independently of~$W$.
\end{lemma}

\begin{proof}
Subtracting~$\sqrt{2\nu}W_t$ from the velocity, we obtain an ordinary differential equation whose right-hand side is continuous in time and globally Lipschitz in the phase variables. We denote its flow, translated back to the original velocity, by~$Z_{s,r}$. We test~\eqref{eq:line-weak} against a solution of the backward equation for a smooth approximation of~$E$.

\smallskip
\noindent\emph{The backward equation.}
We convolve~$E$ in space with a smooth probability density supported in~$[-\varepsilon,\varepsilon]$, obtaining~$E^\varepsilon$. Then
\begin{equation}
 \|E^\varepsilon-E\|_\infty\le 2B\varepsilon\,,\qquad
 \|E^\varepsilon\|_\infty\le1\,,\qquad
 \|\partial_x E^\varepsilon\|_\infty\le2B\,.
\end{equation}
For fixed $t\le T$ and~$\psi\in C_c^\infty(\R^2)$, we denote by~$Z^\varepsilon_{s,r}(z)$ the characteristic in this field starting from~$z$ at time~$s$ and evaluated at time~$r$. We set
\begin{equation}
 u(s,z)=\E[\psi(Z^\varepsilon_{s,t}(z))]\,,\qquad
 \mathcal L_s^\varepsilon=v\partial_x+E_s^\varepsilon\partial_v+\nu\partial_{vv}\,.
\end{equation}
We write $b_r^\varepsilon(x,v)=(v,E_r^\varepsilon(x))$ and suppress the arguments $(s,z)$. The first and second variations satisfy
\begin{align}
 D Z_r^\varepsilon
 &=\mathrm{Id}+\int_s^r D b_a^\varepsilon(Z_a^\varepsilon)D Z_a^\varepsilon\dd a\,,\\
 D^2 Z_r^\varepsilon
 &=\int_s^r\big(D b_a^\varepsilon(Z_a^\varepsilon)D^2 Z_a^\varepsilon
 +D^2 b_a^\varepsilon(Z_a^\varepsilon)[D Z_a^\varepsilon,D Z_a^\varepsilon]\big)\dd a\,.
\end{align}
Indeed, the additive noise disappears on differentiation in~$z$. By Gronwall's inequality, we obtain
\begin{align}
 \|D Z_r^\varepsilon\|&\le e^{(1+2B)(r-s)}\,,\\
 \|D^2 Z_r^\varepsilon\|&\le\|\partial_{xx} E^\varepsilon\|_\infty
 \int_s^r e^{(1+2B)(r-a)}e^{2(1+2B)(a-s)}\dd a\,.
\end{align}
We explain the continuity in the starting time. We fix the Brownian path. At a fixed starting time the integral equations give continuity in~$z$, first for the path, then for its two variations, by Gronwall's inequality. For~$(s',z')\to(s,z)$, write~$\xi=Z^\varepsilon_{s',s}(z')$, solving backwards if~$s'>s$. We set~$\tau=|s'-s|$. In either time direction, the preceding bounds give
\begin{align}
 |\xi-z'|&\le C_{z,W,T}\tau+\sqrt{2\nu}|W_s-W_{s'}|\,,\\
 \|D\xi-\mathrm{Id}\|+\|D^2\xi\|&\le C_{\varepsilon,B,T}\tau\,.
\end{align}
Indeed, for the first variation we subtract the identity and estimate the integral over the interval of length~$\tau$. Composing at time~$s$ and differentiating in~$z'$ yields
\begin{align}
 Z^\varepsilon_{s',t}(z')&=Z^\varepsilon_{s,t}(\xi)\,,\\
 D Z^\varepsilon_{s',t}(z')&=D Z^\varepsilon_{s,t}(\xi)D\xi\,,\\
 D^2 Z^\varepsilon_{s',t}(z')&=D^2 Z^\varepsilon_{s,t}(\xi)[D\xi,D\xi]+D Z^\varepsilon_{s,t}(\xi)D^2\xi\,.
\end{align}
Since~$(\xi,D\xi,D^2\xi)\to(z,\mathrm{Id},0)$, the three left-hand sides converge to their values at~$(s,z)$. For fixed~$\varepsilon$, the variation bounds are deterministic. Dominated convergence therefore gives two continuous derivatives of~$u$ in~$z$, with
\begin{equation}\label{eq:line-dual-bounds}
 \|u\|_\infty\le\|\psi\|_\infty\,,\qquad
 \|\nabla_z u\|_\infty\le e^{(1+2B)T}\|\nabla\psi\|_\infty\,.
\end{equation}
Only the bounds in~\eqref{eq:line-dual-bounds} need to be uniform in~$\varepsilon$.

By independence of the Brownian increments, for~$s<s+h\le t$,
\begin{equation}
 u(s,z)=\E[u(s+h,Z^\varepsilon_{s,s+h}(z))]\,.
\end{equation}
Applying It\^o's formula on~$[s,s+h]$ to the spatial test function~$u(s+h,\cdot)$ gives
\begin{align}
 \frac{u(s+h,z)-u(s,z)}h
 &=-\frac1h\int_s^{s+h}\E\big[(\mathcal L_r^\varepsilon u(s+h,\cdot))(Z^\varepsilon_{s,r}(z))\big]\dd r\notag\\
 &\underset{h\downarrow0}{\longrightarrow} -\mathcal L_s^\varepsilon u(s,z)\,.
\end{align}
For fixed~$\varepsilon$, the absolute value inside the expectation is bounded by~$C_{\varepsilon,\psi,B,T}(1+|v|+\sup_{r\le T}|W_r|)$. Applying the same identity on~$[s-h,s]$, we find that the left derivative has the same value. Thus,
\begin{equation}
 (\partial_s+\mathcal L_s^\varepsilon)u=0\,,\qquad u(t,\cdot)=\psi\,.
\end{equation}

\smallskip
\noindent\emph{Time-dependent test functions.}
We write~$\la\varphi,\mu\ra=\int\varphi\dd\mu$ and~$\mathcal L_s=v\partial_x+E_s\partial_v+\nu\partial_{vv}$. First, \eqref{eq:line-weak} extends to~$C_c^2$ by spatial mollification. Indeed, if~$\varphi_n\to\varphi$ in~$C^2$ with all supports in~$\{|z|\le A\}$, then
\begin{equation}
 \sup_{s\le T}\|\mathcal L_s(\varphi_n-\varphi)\|_\infty
 \le (A+2)\|\varphi_n-\varphi\|_{C^2}\longrightarrow0\,.
\end{equation}
Let~$w$ have a continuous time derivative and two continuous phase derivatives, with~$\supp w_s\subset\{|z|\le A\}$ for all~$s\in[0,t]$. For a partition~$0=s_0<\cdots<s_m=t$, we have
\begin{align}
 \la w_t,\mu_t\ra-\la w_0,\mu_0\ra
 &=\sum_{k=0}^{m-1}\big(\la w_{s_{k+1}}-w_{s_k},\mu_{s_{k+1}}\ra
                    +\la w_{s_k},\mu_{s_{k+1}}-\mu_{s_k}\ra\big)\notag\\
 &=\sum_{k=0}^{m-1}\int_{s_k}^{s_{k+1}}\!
 \big(\la\partial_r w_r,\mu_{s_{k+1}}\ra+\la\mathcal L_r w_{s_k},\mu_r\ra\big)\dd r\,.
\end{align}
For~$s_k\le r<s_{k+1}$, as the mesh tends to zero,
\begin{align}
 \la\partial_r w_r,\mu_{s_{k+1}}\ra&\longrightarrow\la\partial_r w_r,\mu_r\ra\,,\\
 |\la\mathcal L_r(w_{s_k}-w_r),\mu_r\ra|
 &\le(A+2)\|w_{s_k}-w_r\|_{C^2}\longrightarrow0
\end{align}
by narrow continuity and uniform continuity on the common compact support, respectively. Thus, bounded convergence gives
\begin{equation}
 \la w_t,\mu_t\ra-\la w_0,\mu_0\ra
 =\int_0^t\la(\partial_s+\mathcal L_s)w_s,\mu_s\ra\dd s\,.
\end{equation}

\smallskip
\noindent\emph{Removal of the cutoff.}
We take~$\chi\in C_c^\infty(\R)$ equal to one on~$[-1,1]$ and supported in~$[-2,2]$. We set
\begin{equation}
 w_s(x,v)=\chi_R(x,v)u(s,x,v)\,,\qquad
 \chi_R(x,v)=\chi(x/R^2)\chi(v/R)\,.
\end{equation}
Since~$u(t,\cdot)=\psi$, the preceding formula gives
\begin{equation}\label{eq:line-test}
 \int\chi_R\psi\dd\mu_t-\int\chi_R(z)u(0,z)f^\circ(z)\dd z
 =\int_0^t\int(\partial_s+\mathcal L_s)(\chi_Ru)\dd\mu_s\dd s\,.
\end{equation}
By the backward equation,
\begin{align}
 (\partial_s+\mathcal L_s)(\chi_R u)
 &=\chi_R(E_s-E_s^\varepsilon)\partial_vu
 +u v\partial_x\chi_R+u E_s\partial_v\chi_R\notag\\
 &\quad+\nu u\partial_{vv}\chi_R+2\nu\partial_v\chi_R\,\partial_vu\,.
\end{align}
On the support of~$\partial_x\chi_R$, we have~$|v|\le2R$. This explains the different spatial and velocity scales in the cutoff. In fact, for~$R\ge1$,
\begin{align}
 \|v\partial_x\chi_R\|_\infty&\le C(2R)R^{-2}\,,\\
 \|E_s\partial_v\chi_R\|_\infty+\|\nu\partial_{vv}\chi_R\|_\infty
       +2\nu\|\partial_v\chi_R\|_\infty
 &\le C(R^{-1}+R^{-2}+2R^{-1})\,.
\end{align}
Using~\eqref{eq:line-dual-bounds} in~\eqref{eq:line-test} and letting~$R\to\infty$, we conclude that
\begin{align}
 \left|\int\psi\dd\mu_t-\int\E[\psi(Z^\varepsilon_{0,t}(z))]f^\circ(z)\dd z\right|
 &\le t\|E-E^\varepsilon\|_\infty\|\partial_vu\|_\infty\notag\\
 &\le 2Bt\varepsilon e^{(1+2B)T}\|\nabla\psi\|_\infty\,.
\end{align}
If~$Z_{0,r}$ denotes the flow for~$E$ with the same driving path, then
\begin{align}
 |Z^\varepsilon_{0,t}(z)-Z_{0,t}(z)|
 &\le 2B\varepsilon t+(1+2B)\int_0^t|Z^\varepsilon_{0,r}(z)-Z_{0,r}(z)|\dd r\notag\\
 &\le 2B\varepsilon t e^{(1+2B)t}\,.
\end{align}
Hence, for every~$\psi\in C_c^\infty(\R^2)$,
\begin{equation}
 \int\psi\dd\mu_t
 =\lim_{\varepsilon\to0}\int\E[\psi(Z^\varepsilon_{0,t}(z))]f^\circ(z)\dd z
 =\E[\psi(Z_{0,t}(x^\circ,v^\circ))]\,.
\end{equation}
This proves the lemma.
\end{proof}

For a prescribed field, fix the initial velocity and the driving path and vary the initial position. Repulsiveness makes the distance between any two resulting trajectories at least their initial distance. We use this fact to propagate the bound on the spatial density directly from~\eqref{eq:one-dimensional-data}.

\begin{proposition}[Reference characteristics on the line]\label{prop:line-reference}
Assume~\eqref{eq:one-dimensional-data} and~$0\le\nu\le1$. There is a unique narrowly continuous family of probability measures~$(\mu_t)_{t\ge0}$ on~$\R^2$ with
\begin{align}
 \mu_0(\dd z)&=f^\circ(z)\dd z\,,\qquad
 \mu_t(\dd x\times\R)=\rho_\nu^t(x)\dd x\,,\\
 \sup_{0\le t\le T}\|\rho_\nu^t\|_\infty&<\infty\qquad(T>0)
\end{align}
satisfying~\eqref{eq:line-weak} for every~$t\ge0$, $\varphi\in C_c^\infty(\R^2)$, with~$E_s=E_\nu^s=\K*\rho_\nu^s$.
It is the law at time~$t$ of the pathwise unique characteristic~\eqref{eq:reference}, has a phase density~$f_\nu^t$, and satisfies
\begin{equation}\label{eq:line-density}
 \|\rho_\nu^t\|_\infty\le M\,,\qquad
 |E_\nu^t(x)|\le1\,,\qquad
 0\le E_\nu^t(y)-E_\nu^t(x)\le 2M(y-x)
 \quad(t\ge0,\ x<y)\,.
\end{equation}
\end{proposition}

In this class,~\eqref{eq:line-weak} is equivalent to~\eqref{eq:vpfp} in distributions with the given initial value. With~$\mathcal L_s$ as above, testing against~$\theta(s)\varphi(z)$, $\theta\in C_c^\infty(0,T)$, gives
\begin{align}
 -\int_0^T\theta'(s)\la\varphi,\mu_s\ra\dd s
 &=\int_0^T\theta(s)\la\mathcal L_s\varphi,\mu_s\ra\dd s\,,\\
 |\la\mathcal L_s\varphi,\mu_s\ra|
 &\le\|v\partial_x\varphi\|_\infty+\|\partial_v\varphi\|_\infty+\|\partial_{vv}\varphi\|_\infty\,.
\end{align}
Thus,~$s\mapsto\la\varphi,\mu_s\ra$ has bounded distributional derivative. Its continuous representative satisfies~\eqref{eq:line-weak} up to both endpoints. Conversely, integration by parts in~\eqref{eq:line-weak} gives the distributional equation on product test functions, hence on all test functions by density.

\begin{proof}[Proof of Proposition~\ref{prop:line-reference}]
We fix~$T>0$. We first construct the field as a fixed point and then apply Lemma~\ref{lem:line-linear} to any solution in the stated class.

\smallskip
\noindent\emph{Dependence on the initial position.}
Let~$E$ be a continuous field on~$[0,T]\times\R$, bounded by one in absolute value, nondecreasing and uniformly Lipschitz in space. We write~$(X_E(t;a,v),V_E(t;a,v))$ for the characteristic starting from~$(a,v)$ with this field. Subtracting~$\sqrt{2\nu}W_t$ from the velocity, we obtain an ordinary differential equation with globally Lipschitz right-hand side in the phase variables. In particular, for every continuous driving path starting at zero,
\begin{align}
 V_E(t;a,v)&=v+\sqrt{2\nu}W_t+\int_0^t E_s(X_E(s;a,v))\dd s\,,\\
 X_E(t;a,v)&=a+tv+\sqrt{2\nu}\int_0^t W_s\dd s
     +\int_0^t(t-s)E_s(X_E(s;a,v))\dd s\,.
\end{align}
For~$a<b$, up to and including a first meeting we have
\begin{align}
 X_E(t;b,v)-X_E(t;a,v)
 &=b-a+\int_0^t(t-s)\big(E_s(X_E(s;b,v))-E_s(X_E(s;a,v))\big)\dd s\notag\\
 &\ge b-a>0\,.\label{eq:line-order}
\end{align}
This rules out a first meeting, so~\eqref{eq:line-order} holds throughout~$[0,T]$.

We now sample~$(x^\circ,v^\circ)$ with density~$f^\circ$, independently of~$W$, and abbreviate~$X_E(t;x^\circ,v^\circ)$ to~$X_E(t)$. For any bounded interval~$I$, the set of~$a$ such that~$X_E(t;a,v)\in I$ has diameter at most~$|I|$. Consequently,
\begin{align}
 \Pp(X_E(t)\in I\mid W)
 &=\int_\R\int_\R\1_I(X_E(t;a,v))f^\circ(a,v)\dd a\dd v\notag\\
 &\le \int_\R g(v)\big|\{a:X_E(t;a,v)\in I\}\big|\dd v
 \le M|I|\,.\label{eq:line-interval}
\end{align}
Thus, the law of~$X_E(t)$ has a density bounded by~$M$. In particular, there are no atoms and
\begin{align}
 \Phi(E)_t(x)&:=\E[\K(x-X_E(t))]=2\Pp(X_E(t)\le x)-1\,,\\
 0\le\Phi(E)_t(y)-\Phi(E)_t(x)&=2\Pp(x<X_E(t)\le y)\le 2M(y-x)
 \qquad(x<y)\,.
\end{align}
If~$(t_n,x_n)\to(t,x)$, then~$\1_{\{X_E(t_n)\le x_n\}}\to\1_{\{X_E(t)\le x\}}$ except possibly on~$\{X_E(t)=x\}$. Bounded convergence gives joint continuity of~$\Phi(E)$.

\smallskip
\noindent\emph{Construction of the field.}
We take the closed subset of~$C_b([0,T]\times\R)$ defined by the two field bounds in~\eqref{eq:line-density}. We have just seen that~$\Phi$ maps this set into itself. Equip it with the metric induced by the equivalent norm
\begin{equation}
 \|E\|_\lambda=\sup_{t\in[0,T],\,x\in\R}e^{-\lambda t}|E_t(x)|\,,\qquad\lambda>0\,.
\end{equation}
We use the same data and Brownian path for two fields~$E,F$ in this set. Before estimating the difference in the weighted norm, observe that
\begin{align}
 |X_E(t)-X_F(t)|
 &\le\int_0^t(t-s)\big(|E_s(X_E(s))|+|F_s(X_F(s))|\big)\dd s\le t^2\,,\\
 D&:=\sup_{t\le T}e^{-\lambda t}|X_E(t)-X_F(t)|\le T^2\,.
\end{align}
Using the spatial Lipschitz bound on~$E$, we obtain
\begin{align}
 e^{-\lambda t}|X_E(t)-X_F(t)|
 &\le\int_0^t(t-s)e^{-\lambda(t-s)}
 \big(2Me^{-\lambda s}|X_E(s)-X_F(s)|+\|E-F\|_\lambda\big)\dd s\notag\\
 &\le (2MD+\|E-F\|_\lambda)\int_0^\infty u e^{-\lambda u}\dd u
 =\frac{2MD+\|E-F\|_\lambda}{\lambda^2}\,.
\end{align}
Taking the supremum and rearranging, for~$\lambda^2>2M$, we find
\begin{equation}
 |X_E(t)-X_F(t)|\le \frac{e^{\lambda t}\|E-F\|_\lambda}{\lambda^2-2M}=:r_t\,.
\end{equation}
Since~$r_t$ is deterministic, we can apply~\eqref{eq:line-interval} to the two intervals of length~$r_t$ adjacent to~$x$. Indeed,
\begin{align}
 \Pp(X_E(t)\le x-r_t)&\le\Pp(X_F(t)\le x)\le\Pp(X_E(t)\le x+r_t)\,,\\
 |\Phi(E)_t(x)-\Phi(F)_t(x)|&\le2Mr_t\,,\\
 \|\Phi(E)-\Phi(F)\|_\lambda&\le\frac{2M}{\lambda^2-2M}\|E-F\|_\lambda\,.
\end{align}
Taking~$\lambda^2=1+6M$, we obtain a strict contraction on a complete metric space.

Let~$E$ be the fixed point and denote the law of~$(X_E(t),V_E(t))$ by~$\mu_t$. This law is narrowly continuous by path continuity. For fixed noise, solving the ordinary differential equation backwards and applying Gronwall's inequality gives, for the phase flow~$Z_{0,t}$,
\begin{equation}
 |z-z'|\le e^{(1+2M)t}|Z_{0,t}(z)-Z_{0,t}(z')|\,.
\end{equation}
Its inverse therefore sends Lebesgue null sets to null sets. The conditional phase law, and hence~$\mu_t$, has a density. For~$\varphi\in C_c^\infty(\R^2)$, we obtain by It\^o's formula
\begin{align}
 \varphi(X_E(t),V_E(t))-\varphi(x^\circ,v^\circ)
 &=\int_0^t\mathcal L_s\varphi(X_E(s),V_E(s))\dd s\notag\\
 &\quad+\sqrt{2\nu}\int_0^t\partial_v\varphi(X_E(s),V_E(s))\dd W_s\,.
\end{align}
The stochastic integral has mean zero since~$\partial_v\varphi$ is bounded. Taking expectations, we obtain~\eqref{eq:line-weak}, and the fixed point identity gives~$E=\K*\rho_\nu$.

\smallskip
\noindent\emph{Uniqueness.}
Let now~$\mu$ be any solution in the class of the proposition, and denote by~$B$ a uniform bound on its spatial densities on~$[0,T]$. Its own field satisfies
\begin{equation}
 E_s(x)=2\mu_s((-\infty,x]\times\R)-1\,,\qquad
 0\le E_s(y)-E_s(x)\le 2B(y-x)\quad(x<y)\,.
\end{equation}
The boundary~$\{x\}\times\R$ is~$\mu_s$-null, so narrow continuity gives continuity in~$s$ for fixed~$x$. The Lipschitz bound gives joint continuity. Applying Lemma~\ref{lem:line-linear} and then~\eqref{eq:line-interval} to this nondecreasing field yields
\begin{align}
 \mu_t&=\law(X_E(t),V_E(t))\,,\\
 \mu_t((x,y]\times\R)&=\Pp(x<X_E(t)\le y)\le M(y-x)\,,\\
 E_t(x)&=2\Pp(X_E(t)\le x)-1=\Phi(E)_t(x)\,.
\end{align}
In particular, the spatial Lipschitz constant of~$E_t$ is at most~$2M$. Thus,~$E$ lies in the set on which we proved contraction. The field is unique and the first identity determines~$\mu_t$. The solutions on nested finite intervals agree by uniqueness.
\end{proof}

\subsection{The particle dynamics}\label{ssec:line-particles}

At an ordinary crossing, the relative velocity tells us which particle will be on the left immediately after the crossing. The possible obstruction to uniqueness is a meeting with equal velocities. We show that almost surely there are no such meetings. For the deterministic equation on the torus, see Hauray~\cite[Section~1]{Hauray}. With friction and velocity diffusion, Hauray and Salem~\cite[Theorem~1 and Section~2 of the arXiv version]{HS} prove weak existence and uniqueness in law for every deterministic initial configuration. Here, we prove pathwise uniqueness for almost every choice of the inputs, including when~$\nu=0$.

\begin{proposition}[Particle trajectories on the line]\label{prop:line-particles}
We fix~$N\ge2$ and~$0\le\nu\le1$. For~$P_N$-almost every choice of the initial phases and Brownian paths, there is a unique global continuous solution of the integral equations
\begin{subequations}\label{eq:line-particle-integral}
\begin{align}
 x_i^t&=x_i^\circ+\int_0^t v_i^s\dd s\,,\\
 v_i^t&=v_i^\circ+\sqrt{2\nu}W_i(t)
 +\frac1N\sum_{j\ne i}\int_0^t\K(x_i^s-x_j^s)\dd s\,,
 \qquad 1\le i\le N\,.
\end{align}
\end{subequations}
The solution is adapted to the completed filtration of the data and Brownian motions. Almost surely, for every~$T>0$,
\begin{equation}
 \min_{i<j}\min_{0\le t\le T}(|x_i^t-x_j^t|+|v_i^t-v_j^t|)>0\,,
 \qquad
 \#\{t\in[0,T]:x_i^t=x_j^t\}<\infty\quad(i<j)\,.
\end{equation}
\end{proposition}

\begin{proof}
We fix~$T>0$ and the continuous paths~$w_i=\sqrt{2\nu}W_i$ with~$w_i(0)=0$. We shall work with Lebesgue measure on the initial phase space, using only the absolute continuity of the initial law at the end of the proof.

\smallskip
\noindent\emph{Smooth approximations.}
We take smooth odd functions~$\K_n$ with~$|\K_n|\le1$ and~$\K_n(x)=\K(x)$ for~$|x|\ge 1/n$. For instance, convolve~$\K$ with an even mollifier supported in~$[-1/n,1/n]$. We set
\begin{equation}
 F_i^{(n)}(X)=\frac1N\sum_{j\ne i}\K_n(x_i-x_j)\,.
\end{equation}
Writing~$u_i=v_i-w_i$, the approximating equations read
\begin{equation}
 \dot x_i=u_i+w_i(t)\,,\qquad \dot u_i=F_i^{(n)}(X)\,.
\end{equation}
For each~$n$, the right-hand side is globally Lipschitz in phase space, and
\begin{equation}
 \sum_{i=1}^N\big(\partial_{x_i}(u_i+w_i(t))+\partial_{u_i}F_i^{(n)}(X)\big)=0\,.
\end{equation}
If~$J_n$ denotes the Jacobian determinant in the variables~$(x_i,u_i)_{i=1}^N$, the Jacobian formula therefore gives
\begin{equation}
 \frac{\mathrm d}{\mathrm dt}J_n(t;z)=0\,,\qquad J_n(0;z)=1\,,\qquad J_n(t;z)=1\,.
\end{equation} Translating back from~$u$ to~$v$ preserves volume. Thus, if~$Z_n(t;z)$ denotes the phase vector at time~$t$ starting from~$z$, then for every Borel set~$A\subset\R^{2N}$,
\begin{equation}\label{eq:line-particle-volume}
 \big|\{z:Z_n(t;z)\in A\}\big|=|A|\,.
\end{equation}

We restrict~$z$ to~$[-R,R]^{2N}$, and put
\begin{equation}
 V_*=R+T+\max_i\|w_i\|_{L^\infty([0,T])}\,,\qquad
 \omega(h)=\max_i\sup_{\substack{s,t\in[0,T]\\ |s-t|\le h}}|w_i(t)-w_i(s)|\,.
\end{equation}
Since~$|F_i^{(n)}|\le1$, the components of~$Z_n$ satisfy
\begin{subequations}\label{eq:line-particle-modulus}
\begin{align}
 |v_i^{(n)}(t)|&\le V_*\,,&
 |v_i^{(n)}(t)-v_i^{(n)}(s)|&\le |t-s|+\omega(|t-s|)\,,\\
 |x_i^{(n)}(t)|&\le R+TV_*\,,&
 |x_i^{(n)}(t)-x_i^{(n)}(s)|&\le V_*|t-s|\,.
\end{align}
\end{subequations}
For each~$z$, the sequence is relatively compact in~$C([0,T],\R^{2N})$. In every limit, the positions are continuously differentiable with derivatives the limiting velocities.

\smallskip
\noindent\emph{Exclusion of tangencies.}
We use a time discretization as in the level-crossing argument of Bulinskaya~\cite{Bulinskaya}. We need a bound uniform in the approximation, for which we use~\eqref{eq:line-particle-volume}. We set
\begin{equation}
 d_n(z)=\min_{i<j}\min_{0\le t\le T}
 \big(|x_i^{(n)}(t)-x_j^{(n)}(t)|+|v_i^{(n)}(t)-v_j^{(n)}(t)|\big)\,.
\end{equation}
Suppose~$d_n(z)<h\le1$, and choose a minimizing pair and time~$t$. At~$s=h\lfloor t/h\rfloor$, we have by~\eqref{eq:line-particle-modulus}
\begin{align}
 |x_i^{(n)}(s)-x_j^{(n)}(s)|&\le h+2V_*h\,,\\
 |v_i^{(n)}(s)-v_j^{(n)}(s)|&\le h+2(h+\omega(h))\,.
\end{align}
All the phase vectors lie in~$[-B,B]^{2N}$ for~$B=R+(1+T)V_*$. For a fixed pair and mesh point, the volume in this box allowed by the last two inequalities is at most
\begin{equation}
 (2B)^{2N-2}\,2(1+2V_*)h\,2(3h+2\omega(h))\,,
\end{equation}
as follows by integrating first in~$x_i,v_i$ with the other coordinates fixed. Pulling back by the flow at~$s$ and summing gives
\begin{align}
 \big|\{z\in[-R,R]^{2N}:d_n(z)<h\}\big|
 &\le C_{B,V_*,N}\binom N2(1+T/h)h(h+\omega(h))\notag\\
 &\le C_{R,N,T,w}(h+\omega(h))\,.\label{eq:line-particle-grazing}
\end{align}

It suffices first to find \emph{one} limit having no tangency. On the initial box, by Fatou's lemma and~\eqref{eq:line-particle-grazing},
\begin{align}
 \{\limsup_{n\to\infty}d_n=0\}&\subset\liminf_{n\to\infty}\{d_n<h\}\quad(h>0)\,,\\
 |\{\limsup_{n\to\infty}d_n=0\}|&\le\liminf_{n\to\infty}|\{d_n<h\}|
 \le C_{R,N,T,w}(h+\omega(h))\xrightarrow[h\downarrow0]{}0\,.
\end{align}
Thus, for almost every~$z$ we may pass to a subsequence along which~$d_n(z)$ stays bounded away from zero and~$Z_n$ converges uniformly to some~$Z=(X,V)$. For each pair,
\begin{equation}
 x_i(t)-x_j(t)=0\quad\Longrightarrow\quad
 \frac{\mathrm d}{\mathrm d t}(x_i-x_j)(t)=v_i(t)-v_j(t)\ne0\,.
\end{equation}
An infinite sequence of distinct zeros would have an accumulation point in~$[0,T]$, where both the difference and its derivative would vanish. Hence, there are only finitely many contacts. Away from these times,
\begin{equation}
 \K_n(x_i^{(n)}(t)-x_j^{(n)}(t))\longrightarrow \K(x_i(t)-x_j(t))\,.
\end{equation}
The integrands are bounded by one, so dominated convergence in the velocity equations gives~\eqref{eq:line-particle-integral}.

\smallskip
\noindent\emph{Uniqueness and convergence of the full sequence.}
Let~$\widetilde Z$ be any other solution with the same inputs, or any other subsequential limit. In either case,~$\dot{\widetilde X}=\widetilde V$. Let~$s$ be the last time up to which~$Z$ and~$\widetilde Z$ agree on~$[0,s]$. Suppose~$s<T$. For a pair meeting at~$s$,
\begin{equation}
 \lim_{h\downarrow0}\frac{\widetilde x_i(s+h)-\widetilde x_j(s+h)}h
 =v_i(s)-v_j(s)
 =\lim_{h\downarrow0}\frac{x_i(s+h)-x_j(s+h)}h\ne0\,.
\end{equation}
For all other pairs, the sign persists by continuity. There are finitely many pairs, so on some~$(s,s+\varepsilon]$ all pair differences are nonzero and have the same signs in both trajectories. A subsequential limit satisfies the integral equations on this interval starting at~$s$, by dominated convergence as above. Hence, for~$s<t\le s+\varepsilon$,
\begin{align}
 \widetilde v_i(t)-v_i(t)
 &=\int_s^t\big(F_i(\widetilde X(r))-F_i(X(r))\big)\dd r=0\,,\\
 \widetilde x_i(t)-x_i(t)&=\int_s^t(\widetilde v_i(r)-v_i(r))\dd r=0\,,
\end{align}
contrary to the definition of~$s$. Thus,~$Z$ is unique and, by relative compactness, the whole sequence converges to it.

For fixed~$n$, continuous dependence in the smooth equations makes~$d_n$ measurable in~$(z,w)$. By Fubini's theorem, independence of the initial phases and the noise, and absolute continuity of~$(f^\circ)^{\otimes N}$, the exceptional set above is~$P_N$-null. Taking a countable union over integer~$R,T$, we obtain convergence uniformly on compact time intervals almost surely. Each approximation at time~$t$ uses only the data and the noise up to~$t$, so the limit is adapted to the completed filtration.
\end{proof}

\begin{remark}[Exceptional initial configurations]\label{rem:line-exceptional}
We take~$N=2$, $\nu=0$, and~$(x_1^\circ,v_1^\circ)=(x_2^\circ,v_2^\circ)$. The center of mass moves freely, whereas~$y=x_1-x_2$ satisfies
\begin{equation}
 y(t)=\int_0^t(t-s)\K(y(s))\dd s\,.
\end{equation}
In addition to~$y=0$, for every~$a\ge0$ and~$\sigma\in\{-1,1\}$ we have the solution
\begin{equation}
 y(t)=\frac{\sigma}2(t-a)_+^2\,,\qquad
 \int_0^t(t-s)\K(y(s))\dd s
 =\sigma\int_0^t(t-s)\1_{\{s>a\}}\dd s=\frac{\sigma}2(t-a)_+^2\,.
\end{equation}
Thus, at zero diffusivity uniqueness can fail for deterministic initial data.
\end{remark}

\begin{remark}[Linear friction]\label{rem:line-friction}
The almost sure conclusions of Proposition~\ref{prop:line-particles} also hold for the dynamics of Hauray and Salem~\cite[(1)--(2) of the arXiv version]{HS}. In their normalization, for either~$\sigma\in\{-1,1\}$,
\begin{equation}
 \dd x_i=v_i\dd t\,,\qquad
 \dd v_i=\left(\frac{\sigma}{2N}\sum_{j\ne i}\K(x_i-x_j)-v_i\right)\dd t+\sqrt2\,\dd W_i\,.
\end{equation}
Indeed, we fix~$w_i=\sqrt2 W_i$ as in the proof. For the smooth approximations,
\begin{align}
 \dot x_i&=u_i+w_i(t)\,,&
 \dot u_i&=\tfrac{\sigma}2 F_i^{(n)}(X)-u_i-w_i(t)\,,\\
 \sum_i(\partial_{x_i}\dot x_i+\partial_{u_i}\dot u_i)&=-N\,,&
 J_n(t;z)&=e^{-Nt}\,.
\end{align}
Consequently,~\eqref{eq:line-particle-volume} becomes
\begin{equation}
 |\{z:Z_n(t;z)\in A\}|=e^{Nt}|A|\,.
\end{equation}
On the same initial box, we obtain by Gronwall's inequality
\begin{align}
 |v_i^{(n)}(t)|&\le R+T/2+\max_j\|w_j\|_\infty+\int_0^t|v_i^{(n)}(s)|\dd s\notag\\
 &\le\big(R+T/2+\max_j\|w_j\|_\infty\big)e^T=:V_*\,,\\
 |v_i^{(n)}(t)-v_i^{(n)}(s)|&\le (V_*+1/2)|t-s|+\omega(|t-s|)\,.
\end{align}
Thus, the restrictions at a mesh point in the proof of~\eqref{eq:line-particle-grazing} have widths at most~$C_{V_*}h$ in relative position and~$C_{V_*}(h+\omega(h))$ in relative velocity. We obtain
\begin{align}
 |\{z\in[-R,R]^{2N}:d_n(z)<h\}|
 &\le C_{R,N,T,w} e^{NT}(1+T/h)h(h+\omega(h))
 \xrightarrow[h\downarrow0]{}0
\end{align}
uniformly in~$n$. This again yields a limit without tangencies. On an interval where all pairwise signs agree for two paths coinciding at~$s$, their differences satisfy
\begin{equation}
 \widetilde v_i(t)-v_i(t)=e^{-(t-s)}(\widetilde v_i(s)-v_i(s))=0\,,\qquad
 \widetilde x_i(t)-x_i(t)=\int_s^t(\widetilde v_i-\!v_i)(r)\dd r=0\,.
\end{equation}
The continuation and measurability arguments are unchanged.
\end{remark}

\subsection{The empirical distribution uniformly in time}\label{ssec:line-empirical}

At a fixed time, we can order the sample as in the proof of Proposition~\ref{ext:one-dimensional-force-law}. The order changes with time. For a reference particle, the Lipschitz constant of~$t\mapsto\bar x^t-tv^\circ$ has moments of every order, while~$v^\circ$ need have none. To estimate the empirical distribution, we shall follow the rank of a path among independent copies. A large difference of initial velocities may cause two paths to meet very quickly. Once they have met, however, they cannot meet again unless the difference of the initial velocities is bounded by the sum of the Lipschitz constants of the remainders.

\begin{lemma}[First meetings and ranks]\label{lem:line-meetings}
Let~$Y$ be a continuous real-valued path on~$[0,T]$ with distribution functions~$F_t(x)=\Pp(Y(t)\le x)$. Suppose that for some~$M<\infty$, $q>0$ and random variables~$V\in\R$, $L\ge0$,
\begin{subequations}\label{eq:line-path-hypotheses}
\begin{align}
 0\le F_t(y)-F_t(x)&\le M(y-x)\qquad (x<y,\ 0\le t\le T)\,,\\
 |Y(t)-Y(s)-(t-s)V|&\le L|t-s|\qquad (0\le s,t\le T)\quad\text{a.s.}\,,\qquad
 \E[L^q]<\infty\,.
\end{align}
\end{subequations}
The variables~$Y,V,L$ need not be independent. We set
\begin{equation}
 U_t=F_t(Y(t))\,,\quad
 \tau=\inf\{t\in[0,T]:Y(t)=Y'(t)\}\,,\quad
 \lambda(I)=\Pp(\tau\in I)\;(I\subset[0,T]\ \text{Borel})\,,
\end{equation}
where~$(Y',V',L')$ is an independent copy of~$(Y,V,L)$ and~$\inf\varnothing=\infty$. Then~$U$ has continuous paths, $\lambda$ is atomless and for every~$I=[s,s+h]\subset[0,T]$,
\begin{equation}\label{eq:line-rank-oscillation}
 \E\bigg[\sup_{t\in I}|U_t-U_s|\bigg]
 \le\lambda(I)+(2\E[L^q]+8M)h^{q/(q+1)}\,.
\end{equation}
\end{lemma}

\begin{proof}
Each~$U_t$ is uniform on~$[0,1]$ since~$F_t$ is continuous. If~$(t_n,x_n)\to(t,x)$, then
\begin{equation}
 \1_{\{Y(t_n)\le x_n\}}\longrightarrow\1_{\{Y(t)\le x\}}
 \quad\text{on }\{Y(t)\ne x\}\,,\qquad \Pp(Y(t)=x)=0\,.
\end{equation}
Hence,~$(t,x)\mapsto F_t(x)$ is continuous by bounded convergence, and~$U$ has continuous paths. Also, $\lambda$ is a measure of mass at most one with no atoms, since
\begin{equation}
 \lambda(\{t\})\le\Pp(Y(t)=Y'(t))=\int_\R\Pp(Y(t)=x)\dd F_t(x)=0\,.
\end{equation}

We denote expectation and probability in the independent copy by~$\E'$ and~$\Pp'$. For fixed~$Y$ and each~$t\in I$,
\begin{align}
 |U_t-U_s|
 &=\left|\E'\big[\1_{\{Y'(t)\le Y(t)\}}-\1_{\{Y'(s)\le Y(s)\}}\big]\right|\notag\\
 &\le\Pp'\big(\exists\,u\in I:\ Y(u)=Y'(u)\big)\,.
\end{align}
Indeed, if the indicators differ, continuity gives a meeting, possibly at an endpoint. The right-hand side is independent of~$t$. Taking the supremum and then the expectation yields
\begin{equation}
 \E\bigg[\sup_{t\in I}|U_t-U_s|\bigg]\le\Pp\bigg(\min_{u\in I}|Y(u)-Y'(u)|=0\bigg)\,.
\end{equation}
The extrema here are measurable by continuity.

The first meeting lies in~$I$ with probability~$\lambda(I)$. Otherwise, if there is a meeting at~$u\in I$, then~$\tau<s\le u$. By~\eqref{eq:line-path-hypotheses} and equality of the two paths at both~$\tau$ and~$u$,
\begin{align}
 (u-\tau)|V-V'|
 &\le |Y(u)-Y(\tau)-(u-\tau)V|\notag\\
 &\quad+|Y'(u)-Y'(\tau)-(u-\tau)V'|\notag\\
 &\le(u-\tau)(L+L')\,.
\end{align}
Dividing by~$u-\tau>0$ and using the meeting at~$u$ once more, we obtain
\begin{equation}
 |Y(s)-Y'(s)|\le(u-s)(|V-V'|+L+L')\le 2h(L+L')\,.
\end{equation}
For any~$A>0$, on~$\{L\le A,\ L'\le A\}$ the last bound is at most~$4hA$. Independence and~\eqref{eq:line-path-hypotheses} give
\begin{align}
 \Pp(|Y(s)-Y'(s)|\le4hA)
 &=\int_\R\big(F_s(x+4hA)-F_s(x-4hA)\big)\dd F_s(x)\notag\\
 &\le8MhA\,.
\end{align}
Thus, the probability of a meeting in~$I$ is bounded by
\begin{equation}
 \lambda(I)+2\Pp(L>A)+8MhA\le\lambda(I)+2A^{-q}\E[L^q]+8MhA\,.
\end{equation}
For~$h>0$, we take~$A=h^{-1/(q+1)}$. For~$h=0$, the left-hand side of~\eqref{eq:line-rank-oscillation} vanishes.
\end{proof}

\begin{remark}[The first meeting time]\label{rem:line-meeting-scale}
For each fixed law in Lemma~\ref{lem:line-meetings}, atomlessness gives
\begin{equation}
 \lim_{h\downarrow0}\sup_{0\le s\le T-h}\lambda([s,s+h])=0\,.
\end{equation}
The convergence need not be uniform for fixed~$T,M,q,\E[L^q]$. Indeed, let~$X,V_0$ be independent and uniform on~$[0,1]$ and~$[-1,1]$, respectively. For~$\Lambda>0$, take
\begin{equation}
 Y(t)=X+\Lambda t V_0\,,\qquad V=\Lambda V_0\,,\qquad L=0\,.
\end{equation}
Conditioning on~$V_0$, we obtain~$M=1$. For every~$0<h\le T$,
\begin{align}
 \lambda([0,h])
 &=\Pp\left(0\le\frac{X-X'}{\Lambda(V_0'-V_0)}\le h\right)\notag\\
 &\xrightarrow[\Lambda\to\infty]{}\Pp\big((X-X')(V_0'-V_0)>0\big)=\tfrac12\,.
\end{align}
We shall therefore choose the time partition using~$\lambda$. The bound on the number of intervals will be uniform in the law.
\end{remark}

We use the following estimate twice, first for indicators and then for increments of ranks. For independent copies~$Y_1,\ldots,Y_N$ of~$Y$, write
\begin{equation}
 \mathbb G_N b=\frac1N\sum_{i=1}^N b(Y_i)-\E[b(Y)]\,.
\end{equation}

\begin{lemma}[A finite maximum]\label{lem:line-maximum}
Let~$\mathcal H$ consist of~$D\ge1$ measurable functions of~$Y$ satisfying~$|b|\le1$ and~$\E[b(Y)^2]\le\sigma^2$. Then
\begin{equation}\label{eq:line-maximum}
 \E\left[\max_{b\in\mathcal H}|\mathbb G_N b|\right]
 \le 2\sigma\sqrt{\frac{\log(2D)}N}+\frac{4\log(2D)}N\,.
\end{equation}
\end{lemma}

\begin{proof}
For~$0<\theta\le N/2$, we have~$\theta|b-\E[b]|/N\le1$. Using~$e^x\le1+x+x^2$ for~$|x|\le1$ and independence, we find
\begin{align}
 \E\big[e^{\pm\theta\mathbb G_N b}\big]
 &=\left(\E\big[e^{\pm\theta(b-\E[b])/N}\big]\right)^N
 \le\left(1+\frac{\theta^2\Var(b)}{N^2}\right)^N
 \le e^{\theta^2\sigma^2/N}\,,\\
 \E\left[\max_{b\in\mathcal H}|\mathbb G_N b|\right]
 &\le\frac1\theta\log\left(\sum_{b\in\mathcal H}
     \E\big[e^{\theta\mathbb G_N b}+e^{-\theta\mathbb G_N b}\big]\right)
 \le\frac{\log(2D)}{\theta}+\frac{\theta\sigma^2}{N}\,.
\end{align}
For~$\sigma=0$, the maximum vanishes almost surely. Otherwise, we take~$\theta=\min\{N/2,\sqrt{N\log(2D)}/\sigma\}$. The last bound becomes
\begin{equation}
 \begin{cases}
 2\sigma\sqrt{\log(2D)/N}&\text{if }\sigma^2\ge 4\log(2D)/N\,,\\
 2\log(2D)/N+\sigma^2/2\le 4\log(2D)/N&\text{if }\sigma^2<4\log(2D)/N\,.
 \end{cases}
\end{equation}
This proves~\eqref{eq:line-maximum}.
\end{proof}

We use~\eqref{eq:line-rank-oscillation} to approximate the events~$\{Y(t)\le x\}$ simultaneously in~$t$ and~$x$. For related empirical processes indexed by time and a threshold, see Kuelbs, Kurtz, and Zinn~\cite[Theorem~3 and Remark~5]{KKZ}. In their condition~(10), the distribution function is held fixed as the time of evaluation of the path varies. Here, we vary both times together in~$F_t(Y(t))$.

\begin{lemma}[Empirical distribution of paths]\label{lem:path-cdf}
Let~$Y_1,\ldots,Y_N$ be independent copies of~$Y$ satisfying~\eqref{eq:line-path-hypotheses}. We set
\begin{equation}
 \mathcal Q_N=\sup_{\substack{0\le t\le T\\x\in\R}}
 \left|\frac1N\sum_{i=1}^N\1_{\{Y_i(t)\le x\}}-F_t(x)\right|\,.
\end{equation}
There is a constant~$C$ depending only on~$T,M,q,\E[L^q]$ such that
\begin{equation}\label{eq:path-cdf-tail}
 \E[\mathcal Q_N]\le\frac C{\sqrt N}\,,\qquad
 \Pp\left(\mathcal Q_N>\frac C{\sqrt N}+r\right)\le e^{-2Nr^2}
 \qquad(r>0)\,.
\end{equation}
\end{lemma}

\begin{proof}
We fix a countable dense set of times. For a given sample and~$(t,x)$, by continuity we can choose times~$t_n$ in this set and rationals~$x_n$ such that
\begin{equation}
 |t_n-t|\le n^{-1}\,,\qquad
 \max_i|Y_i(t_n)-Y_i(t)|\le n^{-1}\,,\qquad
 x+n^{-1}<x_n<x+2n^{-1}\,.
\end{equation}
If~$Y_i(t)\le x$, then~$Y_i(t_n)<x_n$ even in the case of equality. If~$Y_i(t)>x$, then~$Y_i(t_n)>x_n$ for all sufficiently large~$n$. Since~$F_{t_n}(x_n)\to F_t(x)$, we may take the supremum defining~$\mathcal Q_N$ over this countable set of times and rational thresholds. In particular, it is measurable.

\smallskip
\noindent\emph{Construction of brackets.}
For the test functions~$g_{t,x}(Y)=\1_{\{Y(t)\le x\}}$, we shall construct finitely many pairs of measurable indicator functions~$l,u$ such that each test function lies between some~$l$ and~$u$ pointwise. We estimate both the number of these brackets and their mean widths~$\E[u-l]$. We then pass from one scale to the next by a bracketing argument (see, e.g. Ossiander~\cite{Ossiander}). We include the summation since the indicator endpoints give a particularly simple second moment estimate, and we shall need a local version of the argument for the lower bound.

We fix~$\delta=2^{-2j}$ with~$j\ge0$ an integer and put~$\alpha=q/(q+1)$. We partition~$[0,T]$ so that every closed subinterval~$I=[s,s+h]$ of the partition satisfies
\begin{equation}
 h\le\delta^{2/\alpha}\,,\qquad \lambda(I)\le\delta^2\,.
\end{equation}
Indeed, we take a mesh of spacing~$\delta^{2/\alpha}$ and insert the first times at which~$\lambda([0,t])$ reaches successive positive integer multiples of~$\delta^2$. Since this function is continuous and at most one, the number of intervals is at most
\begin{equation}
 \lceil T\delta^{-2/\alpha}\rceil+\lfloor\delta^{-2}\rfloor\,.
\end{equation}
For each such interval, we set~$B_I=\{\sup_{t\in I}|U_t-U_s|>\delta\}$. By Markov's inequality and Lemma~\ref{lem:line-meetings},
\begin{equation}
 \Pp(B_I)\le\frac{\lambda(I)+(2\E[L^q]+8M)h^\alpha}{\delta}
 \le(1+2\E[L^q]+8M)\delta\,.
\end{equation}

Given~$t\in I$ and~$x\in\R$, we choose~$a\in\{0,\delta,\ldots,1-\delta\}$ with~$a\le F_t(x)\le a+\delta$. On~$B_I^c$, monotonicity of~$F_t$ gives
\begin{align}
 U_s<a-\delta&\ \Longrightarrow\ F_t(Y(t))\le U_s+\delta<a\le F_t(x)
 \ \Longrightarrow\ Y(t)<x\,,\\
 Y(t)\le x&\ \Longrightarrow\ U_s\le F_t(Y(t))+\delta\le a+2\delta\,.
\end{align}
The strict inequality in the first implication allows~$F_t$ to be constant on an interval. Hence, we may take
\begin{equation}
 l_{I,a}=\1_{B_I^c\cap\{U_s<a-\delta\}}\le g_{t,x}
 \le\1_{B_I\cup\{U_s\le a+2\delta\}}=u_{I,a}\,.
\end{equation}
Since~$U_s$ is uniform on~$[0,1]$, the interval~$[a-\delta,a+2\delta]$ has probability at most~$3\delta$, including at the two ends of the grid. Thus,
\begin{subequations}\label{eq:line-bracket-count}
\begin{align}
 \E[u_{I,a}-l_{I,a}]
 &\le\Pp(B_I)+\Pp(a-\delta\le U_s\le a+2\delta)\le C\delta\,,\\
 \#\{(I,a)\}&\le\delta^{-1}\big(\lceil T\delta^{-2/\alpha}\rceil+\lfloor\delta^{-2}\rfloor\big)
 \le C_T\delta^{-1-2/\alpha}\,.
\end{align}
\end{subequations}

\smallskip
\noindent\emph{Summation over the scales.}
For each test function~$g=g_{t,x}$, we choose a bracket~$l_j\le g\le u_j$ at level~$j$. We retain both endpoints so that at the last level~$J$ the error in passing to the centered averages is bounded by a deterministic quantity. Indeed,
\begin{align}
 \mathbb G_N l_J-\E[u_J-l_J]
 &\le \mathbb G_N l_J-\E[g-l_J]\le\mathbb G_N g\notag\\
 &\le\mathbb G_N u_J+\E[u_J-g]\le\mathbb G_N u_J+\E[u_J-l_J]\,.
\end{align}
For either choice of endpoints~$b=l,u$,
\begin{equation}
 \mathbb G_N b_J=\mathbb G_N b_0+\sum_{j=1}^J\mathbb G_N(b_j-b_{j-1})\,.
\end{equation}
Let~$\mathcal H_0$ consist of all the endpoints at level zero and~$\mathcal H_j$, $j\ge1$, of the differences~$l_j-l_{j-1}$ and~$u_j-u_{j-1}$ for pairs of brackets containing a common test function. It follows that
\begin{equation}
 \mathcal Q_N\le C2^{-2J}+\sum_{j=0}^J\max_{b\in\mathcal H_j}|\mathbb G_N b|\,.
\end{equation}
For a common test function~$g$, the endpoints are indicators, so
\begin{align}
 |b_j-b_{j-1}|^2&=|b_j-b_{j-1}|
 \le |b_j-g|+|g-b_{j-1}|\le (u_j-l_j)+(u_{j-1}-l_{j-1})\,,\\
 \E[|b_j-b_{j-1}|^2]&\le C(2^{-2j}+2^{-2(j-1)})=5C2^{-2j}\,.
\end{align}
Let~$n_j$ be the number of brackets at level~$j$. Since~$\alpha<1$, we obtain from~\eqref{eq:line-bracket-count}
\begin{align}
 n_j&\le\delta^{-1}\big(T\delta^{-2/\alpha}+1+\delta^{-2}\big)
 \le(T+2)2^{2j(1+2/\alpha)}\,,\\
 2|\mathcal H_0|&\le4n_0\le4(T+2)\,,\\
 2|\mathcal H_j|&\le4n_j n_{j-1}\le4(T+2)^2 2^{4j(1+2/\alpha)}\qquad(j\ge1)\,.
\end{align}
The factor four in the last bound accounts for the two choices of endpoints and the factor two on the left. Consequently,
\begin{equation}
 \log(2|\mathcal H_j|)\le\log(4(T+2)^2)+4j(1+2/\alpha)\log 2\le C_{T,q}(j+1)\,.
\end{equation}
We apply~\eqref{eq:line-maximum} at each level and take~$J=\lceil(\log_2 N)/4\rceil$, so that~$2^{-2J}\le N^{-1/2}$. We thus obtain
\begin{align}
 \E[\mathcal Q_N]
 &\le C2^{-2J}+C\sum_{j=0}^J\left(2^{-j}\sqrt{\frac{j+1}N}+\frac{j+1}N\right)\notag\\
 &\le\frac C{\sqrt N}\left(1+\sum_{j=0}^\infty 2^{-j}\sqrt{j+1}\right)
   +\frac{C(J+1)(J+2)}{2N}\le\frac{C'}{\sqrt N}\,.
\end{align}
For the last inequality, we used~$\sup_{N\ge1}(1+\log N)^2/\sqrt N<\infty$. Changing one path changes every empirical distribution function by at most~$1/N$ in the uniform norm. By the bounded differences inequality~\cite{McDiarmid},
\begin{equation}
 \Pp\big(\mathcal Q_N>\E[\mathcal Q_N]+r\big)
 \le\exp\left(-\frac{2r^2}{\sum_{i=1}^N(1/N)^2}\right)=e^{-2Nr^2}\,.
\end{equation}
This proves~\eqref{eq:path-cdf-tail}.
\end{proof}

For the lower bound, we need control near time zero. The relevant quantity is the change in the sum of the ranks over a short interval. If we applied the preceding estimate separately at the two endpoints, the resulting bound would no longer tend to zero with the length of the interval.

\begin{lemma}[Changes of ranks near zero]\label{lem:line-local-rank}
Under the hypotheses of Lemma~\ref{lem:line-meetings} with~$q=2$, let~$Y_1,\ldots,Y_N$ be independent copies of~$Y$. For~$0<d\le T$, put~$r_d=d^{2/3}+\lambda([0,d])$. Then
\begin{equation}\label{eq:line-local-rank}
 \E\left[\sup_{0\le s\le d}
 \left|\frac1{\sqrt N}\sum_{i=1}^N
 \big(F_s(Y_i(s))-F_0(Y_i(0))\big)\right|\right]
 \le C\sqrt{r_d}\,,
\end{equation}
where~$C$ depends only on~$M$ and~$\E[L^2]$.
\end{lemma}

\begin{proof}
We write~$g_s(Y)=U_s-U_0$. Since both ranks are uniform,
\begin{equation}
 \E[g_s(Y)]=0\,,\qquad
 \frac1{\sqrt N}\sum_{i=1}^N g_s(Y_i)=\sqrt N\,\mathbb G_N g_s\,.
\end{equation}
At level~$j\ge0$, we divide~$[0,d]$ into~$2^j$ intervals on which the increments of the function
\begin{equation}
 a(s)=\frac sd+\frac{\lambda([0,s])}{r_d}
\end{equation}
are equal. Since~$a$ is continuous and strictly increasing, the endpoints~$a^{-1}(k2^{-j}a(d))$, $0\le k\le2^j$, give nested partitions. For each interval~$I=[s_0,s_1]$,
\begin{equation}
 \frac{|I|}d+\frac{\lambda(I)}{r_d}=a(s_1)-a(s_0)=2^{-j}a(d)\le 2^{1-j}\,.
\end{equation}
With~$l_I=\inf_{s\in I}g_s$ and~$u_I=\sup_{s\in I}g_s$, continuity gives measurability. By~\eqref{eq:line-rank-oscillation},
\begin{align}
 \E[u_I-l_I]&\le2\E\left[\sup_{s\in I}|U_s-U_{s_0}|\right]\notag\\
 &\le2\lambda(I)+C|I|^{2/3}
 \le C\big(r_d2^{-j}+d^{2/3}2^{-2j/3}\big)
 \le Cr_d2^{-2j/3}\,.\label{eq:line-rank-width}
\end{align}
If~$Nr_d\le1$, the triangle inequality already gives
\begin{equation}
 \E\left[\sup_{s\le d}\left|\frac1{\sqrt N}\sum_i g_s(Y_i)\right|\right]
 \le\sqrt N\,\E[u_{[0,d]}-l_{[0,d]}]\le C\sqrt N r_d\le C\sqrt{r_d}\,,
\end{equation}
since~$g_0=0$.

Suppose~$Nr_d>1$. For every interval~$I$ at level~$j\ge1$, let~$I'$ be its parent at level~$j-1$. Let~$\mathcal H_j$ consist of the differences~$l_I-l_{I'}$ and~$u_I-u_{I'}$, and put~$\mathcal H_0=\{l_{[0,d]},u_{[0,d]}\}$. For~$j\ge1$,
\begin{equation}
 l_{I'}\le l_I\le u_I\le u_{I'}\,,\qquad
 \max\{|l_I-l_{I'}|,|u_I-u_{I'}|\}\le u_{I'}-l_{I'}\le1\,.
\end{equation}
The last inequality holds since the common~$U_0$ cancels and~$0\le U_s\le1$. Using~$g_0=0$ at level zero and~\eqref{eq:line-rank-width} at every level, we find
\begin{equation}
 |\mathcal H_j|\le2^{j+1}\,,\qquad
 |b|\le1\,,\qquad \E[b^2]\le\E[|b|]\le Cr_d2^{-2j/3}
 \quad(b\in\mathcal H_j)\,.
\end{equation}

For~$s\le d$, we choose a nested sequence of intervals containing~$s$ and denote the corresponding endpoints of the brackets by~$l_j,u_j$. As in the proof of Lemma~\ref{lem:path-cdf},
\begin{align}
 \mathbb G_N l_J-\E[u_J-l_J]&\le\mathbb G_N g_s
 \le\mathbb G_N u_J+\E[u_J-l_J]\,,\\
 \mathbb G_N b_J&=\mathbb G_N b_0+\sum_{j=1}^J\mathbb G_N(b_j-b_{j-1})
 \qquad(b=l,u)\,.
\end{align}
The maximum over~$\mathcal H_j$ is independent of the choice of intervals. Taking the supremum in~$s$ and applying~\eqref{eq:line-maximum}, we obtain
\begin{align}
 \sqrt N\,\E\left[\sup_{s\le d}|\mathbb G_N g_s|\right]
 &\le C\sqrt N r_d2^{-2J/3}
   +\sqrt N\sum_{j=0}^J\E\left[\max_{b\in\mathcal H_j}|\mathbb G_N b|\right]\notag\\
 &\le C\sqrt N r_d2^{-2J/3}
    +C\sqrt{r_d}\sum_{j=0}^J2^{-j/3}\sqrt{j+1}
    +\frac{C(J+1)^2}{\sqrt N}\,.
\end{align}
Choosing~$J=\lceil\log_2(Nr_d)\rceil$, we have
\begin{align}
 \sqrt N r_d2^{-2J/3}&\le\sqrt{r_d}(Nr_d)^{-1/6}\le\sqrt{r_d}\,,\\
 \frac{(J+1)^2}{\sqrt N}
 &\le C\sqrt{r_d}\sup_{x\ge1}\frac{(1+\log x)^2}{\sqrt x}\le C'\sqrt{r_d}\,.
\end{align}
This proves~\eqref{eq:line-local-rank} since the series converges.
\end{proof}

\subsection{Comparison of the trajectories}\label{ssec:line-comparison}

We fix~$T>0$ and assume~\eqref{eq:one-dimensional-data} for the rest of this section. By Propositions~\ref{prop:line-reference} and~\ref{prop:line-particles}, both systems are defined on the probability space of the initial phases and Brownian paths. In particular, the reference paths are independent since each uses only its own inputs and the common deterministic field~$E_\nu$.

For one reference path, set
\begin{equation}\label{eq:line-fields}
 H_s=E_\nu^s(\bar x^s)\,,\qquad J(t)=\frac1t\int_0^t H_s\dd s\,,\qquad
 I(t)=\int_0^t(t-s)H_s\dd s\qquad(0<t\le T)\,.
\end{equation}
We put~$I(0)=0$ and use subscripts~$i$ for independent copies, writing~$H_s^i$ for the instantaneous field. Since~$\bar x^s$ has a density,
\begin{equation}
 \bar F(s,x)=\int_{-\infty}^x\rho_\nu^s(y)\dd y\,,\qquad
 H_s=2\bar F(s,\bar x^s)-1\,,\qquad
 \law(H_s)=\tfrac12\1_{[-1,1]}(u)\dd u\,.
\end{equation}
In particular,~$\E[H_s]=\E[J(t)]=\E[I(t)]=0$. We write
\begin{align}
 \bar F_N(s,x)&=\frac1N\sum_{i=1}^N\1_{\{\bar x_i^s\le x\}}\,,&
 \mathcal Q_N&=\sup_{0\le s\le T,\,x\in\R}|\bar F_N(s,x)-\bar F(s,x)|\,,\\
 Z_N(s)&=\frac1{\sqrt N}\sum_{i=1}^NH_s^i\,,&
 \Xi_N(t)&=\frac1{\sqrt N}\sum_{i=1}^NI_i(t)=\int_0^t(t-s)Z_N(s)\dd s\,.
\end{align}
We shall use the empirical distribution in two ways. It controls the largest error among the particles. It also controls the second derivative of the sum~$\Xi_N$, which will allow us to pass from a finite set of times to an interval.

\begin{lemma}[Comparison with the integrated field]\label{lem:line-comparison}
Almost surely,
\begin{align}
 S_N^{\max}&\le 2e^{(1+4M)T}\mathcal Q_N\,,\label{eq:line-maximal-comparison}\\
 \|\Xi_N''\|_{L^\infty([0,T])}&=\|Z_N\|_{L^\infty([0,T])}\le 2\sqrt N\,\mathcal Q_N\,,\label{eq:line-curvature}\\
 \sqrt N R_N(t)&\ge\frac{|\Xi_N(t)|+|\Xi_N'(t)|}{t}
 \ge\left|\frac1{\sqrt N}\sum_{i=1}^N J_i(t)\right|
 \qquad(0<t\le T)\,.\label{eq:line-average}
\end{align}
\end{lemma}

\begin{proof}
\noindent\emph{Counting particles.}
We use the observation underlying the weak--strong comparison of Hauray~\cite[Section~2]{Hauray} and Hauray and Salem~\cite[Section~3.1, (11) of the arXiv version]{HS}. Here, we need to keep track of both endpoints of the interval in which a change of order is possible. We set
\begin{equation}
 \zeta(t)=\max_i|x_i^t-\bar x_i^t|\,,\qquad
 \xi(t)=\max_i|v_i^t-\bar v_i^t|\,.
\end{equation}
For fixed~$i,t$, we set~$a_i=\bar x_i^t-2\zeta(t)$ and~$b_i=\bar x_i^t+2\zeta(t)$. Then
\begin{align}
 \bar x_j^t<a_i&\ \Longrightarrow\
 x_j^t\le\bar x_j^t+\zeta(t)<\bar x_i^t-\zeta(t)\le x_i^t\,,\\
 \bar x_j^t>b_i&\ \Longrightarrow\
 x_j^t\ge\bar x_j^t-\zeta(t)>\bar x_i^t+\zeta(t)\ge x_i^t\,.
\end{align}
Consequently, for every~$j$, including~$j=i$,
\begin{equation}
 2\1_{\{\bar x_j^t<a_i\}}-1
 \le\K(x_i^t-x_j^t)\le 2\1_{\{\bar x_j^t\le b_i\}}-1\,.
\end{equation}
Since~$\K(0)=0$, we obtain by summation, even at ties,
\begin{equation}\label{eq:line-count}
 2\bar F_N(t,a_i-)-1\le F_i(X(t))\le 2\bar F_N(t,b_i)-1\,.
\end{equation}
The left limit causes no loss since~$\bar F(t,\cdot)$ is continuous. Indeed,
\begin{equation}
 |\bar F_N(t,a_i-)-\bar F(t,a_i)|
 =\lim_{y\uparrow a_i}|\bar F_N(t,y)-\bar F(t,y)|\le\mathcal Q_N\,.
\end{equation}
Subtracting~$E_\nu^t(\bar x_i^t)=2\bar F(t,\bar x_i^t)-1$ in~\eqref{eq:line-count} and using~\eqref{eq:line-density}, we obtain
\begin{align}
 F_i(X(t))-E_\nu^t(\bar x_i^t)
 &\le2\mathcal Q_N+2\big(\bar F(t,b_i)-\bar F(t,\bar x_i^t)\big)
 \le2\mathcal Q_N+4M\zeta(t)\,,\\
 E_\nu^t(\bar x_i^t)-F_i(X(t))
 &\le2\mathcal Q_N+2\big(\bar F(t,\bar x_i^t)-\bar F(t,a_i)\big)
 \le2\mathcal Q_N+4M\zeta(t)\,.
\end{align}
The initial data agree and the Brownian increments cancel. Thus,
\begin{align}
 \Delta x_i(t)&=\int_0^t\Delta v_i(s)\dd s\,,\\
 \Delta v_i(t)&=\int_0^t\big(F_i(X(s))-E_\nu^s(\bar x_i^s)\big)\dd s\,.
\end{align}
Taking absolute values and maximizing in~$i$, we obtain
\begin{align}
 \zeta(t)&\le\int_0^t\xi(s)\dd s\,,\qquad
 \xi(t)\le 2t\mathcal Q_N+4M\int_0^t\zeta(s)\dd s\,,\\
 \zeta(t)+\xi(t)&\le 2t\mathcal Q_N+(1+4M)\int_0^t\big(\zeta(s)+\xi(s)\big)\dd s
 \le 2t\mathcal Q_N e^{(1+4M)t}\,,
\end{align}
where the last inequality follows from Gronwall's inequality. Dividing by~$t$ before taking the supremum, we obtain
\begin{equation}
 S_N^{\max}\le\sup_{0<t\le T}\frac{\zeta(t)+\xi(t)}t
 \le 2e^{(1+4M)T}\mathcal Q_N\,.
\end{equation}

\smallskip
\noindent\emph{Summing over labels.}
Continuity of~$\bar F(s,\cdot)$ gives
\begin{align}
 \int_\R\bar F_N(s,x)\dd_x\bar F(s,x)
 &=\frac1N\sum_i\int_{[\bar x_i^s,\infty)}\dd_x\bar F(s,x)
 =1-\frac1N\sum_i\bar F(s,\bar x_i^s)\,,\\
 \int_\R\bar F(s,x)\dd_x\bar F(s,x)&=\int_0^1 u\dd u=\tfrac12\,.
\end{align}
Consequently,
\begin{align}
 \Xi_N''(s)=Z_N(s)
 &=-2\sqrt N\int_\R\big(\bar F_N(s,x)-\bar F(s,x)\big)\dd_x\bar F(s,x)\,,\\
 |Z_N(s)|&\le2\sqrt N\,\mathcal Q_N\,.
\end{align}
We sum the velocity differences over the labels as in the proof of Proposition~\ref{prop:fixed-horizon-momentum}. Since the kernel is odd,
\begin{equation}
 \sum_{i=1}^NF_i(X(s))
 =\frac1N\sum_{i<j}\big(\K(x_i^s-x_j^s)+\K(x_j^s-x_i^s)\big)=0\,.
\end{equation}
Summing the equations for the errors and then integrating once more, we obtain
\begin{align}
 \frac1{\sqrt N}\sum_i\Delta v_i(t)
 &=-\int_0^t Z_N(s)\dd s=-\Xi_N'(t)
 =-\frac t{\sqrt N}\sum_iJ_i(t)\,,\\
 \frac1{\sqrt N}\sum_i\Delta x_i(t)
 &=-\int_0^t\Xi_N'(s)\dd s=-\Xi_N(t)\,.
\end{align}
Taking absolute values after summation, we find
\begin{equation}
 \sqrt N R_N(t)=\frac1{t\sqrt N}\sum_i(|\Delta x_i(t)|+|\Delta v_i(t)|)
 \ge \frac{|\Xi_N(t)|+|\Xi_N'(t)|}{t}\,,
\end{equation}
which proves~\eqref{eq:line-average}.
\end{proof}

\subsection{Distributions of the integrated fields}\label{ssec:line-integrated}

Each~$H_s$ is uniform on~$[-1,1]$, but the fields at different times along the same characteristic are dependent. To estimate the probability that their time integral lies in a short interval, we vary the initial position while keeping the velocity and Brownian path fixed. By~\eqref{eq:line-order}, the field along the path is nondecreasing in the initial position at every time. We quantify the increase of its time integrals on a set of large probability.

\begin{lemma}[Conditional densities]\label{lem:line-densities}
For each~$0<\gamma<1/2$, there exists~$K_\gamma<\infty$, depending only on~$f^\circ,T,\gamma$, with the following property. For~$0<d\le T$ and~$0\le\nu\le1$, there is an event~$\mathcal G_d$ determined by~$(x^\circ,v^\circ,W)$ such that~$\Pp(\mathcal G_d)\ge1-\gamma$ and for every bounded interval~$B\subset\R$,
\begin{subequations}\label{eq:line-integrated-density}
\begin{align}
 \Pp(J(d)\in B\mid\mathcal G_d)&\le K_\gamma |B|\,,\\
 \sup_{d\le t\le T}\Pp(I(t)\in B\mid\mathcal G_d)
 &\le\frac{2K_\gamma}{d^2}|B|\,.
\end{align}
\end{subequations}
In particular, for some~$b=b(f^\circ,T)>0$,
\begin{equation}\label{eq:line-average-variance}
 \inf_{0\le\nu\le1}\inf_{0<t\le T}\Var(J(t))\ge b\,.
\end{equation}
\end{lemma}

\begin{proof}
For the lower bounds, we may take
\begin{equation}
 g_*(v)=\operatorname*{ess\,sup}_{x\in\R} f^\circ(x,v)\,,\qquad
 M_*=\int_\R g_*(v)\dd v\le M\,.
\end{equation}
Indeed, $\{v:g_*(v)>a\}=\{v:\int_\R\1_{\{f^\circ(x,v)>a\}}\dd x>0\}$ for~$a\ge0$, and~$f^\circ(x,v)\le g_*(v)\le g(v)$ almost everywhere. Thus, the constants obtained with~$g_*$ are independent of the choice of envelope in~\eqref{eq:one-dimensional-data}.

\smallskip
\noindent\emph{Choice of the event.}
We use a jointly measurable version of~$\rho_\nu^s$, for instance the limit of the symmetric difference quotients of~$\bar F(s,\cdot)$ with increments~$1/n$, set equal to zero where the limit fails to exist. For each~$s$, we obtain the density almost everywhere, with values in~$[0,M_*]$ by~\eqref{eq:line-interval}. We write
\begin{equation}
 B_T=|v^\circ|+T+\sqrt2\sup_{s\le T}|W_s|\,,\qquad
 |\bar x^s-x^\circ|\le s B_T\qquad(0\le s\le T)\,.
\end{equation}
For~$R,\beta>0$,
\begin{align}
 \Pp\big(\rho_\nu^s(\bar x^s)<\beta\big)
 &\le \int_{[-R,R]\cap\{\rho_\nu^s<\beta\}}\rho_\nu^s(y)\dd y
       +\Pp(|\bar x^s|>R)\notag\\
 &\le 2R\beta+\Pp(|x^\circ|+TB_T>R)\,.
\end{align}
Since~$B_T$ is finite almost surely, we can choose~$R$ large and then~$\beta>0$ small so that the last line is at most~$\gamma/2$ for every~$s,\nu$. We set
\begin{equation}
 \Theta_d=\int_0^{d/2}\rho_\nu^s(\bar x^s)\dd s\,,\qquad
 \mathcal G_d=\{\Theta_d\ge\beta d/4\}\,.
\end{equation}
On~$\mathcal G_d^c$, the set of times in~$[0,d/2]$ for which~$\rho_\nu^s(\bar x^s)\ge\beta$ has length less than~$d/4$. Consequently,
\begin{align}
 \Pp(\mathcal G_d^c)
 &\le\frac4d\,\E\left[\int_0^{d/2}\1_{\{\rho_\nu^s(\bar x^s)<\beta\}}\dd s\right]
 \le\frac4d\cdot\frac d2\cdot\frac\gamma2=\gamma\,.
\end{align}

\smallskip
\noindent\emph{Varying the initial position.}
We fix~$v,W$ and write~$Y_s(x)=X_{E_\nu}(s;x,v)$. The argument $x$ in~$H_s,J,I,\Theta_d$ likewise denotes the initial position. For fixed $0\le s\le T$ and~$a<b$, we use the expansion of distances by~$Y_s$ to bound $H_s(b)-H_s(a)$ from below.

For an interval~$B\subset\R$, we set~$D=\{x\in[a,b]:Y_s(x)\in B\}$. Since~$Y_s$ is continuous and strictly increasing, $D$ is an interval, possibly empty, and
\begin{equation}
 Y_s(D)=B\cap[Y_s(a),Y_s(b)]\,.
\end{equation}
If~$D\ne\varnothing$, we set~$p=\inf D$ and~$q=\sup D$. By continuity, the endpoints of~$Y_s(D)$ are~$Y_s(p)$ and~$Y_s(q)$, whether or not they belong to~$Y_s(D)$. Thus, by~\eqref{eq:line-order},
\begin{equation}
 \int_a^b\1_B(Y_s(x))\dd x
 =q-p\le Y_s(q)-Y_s(p)=\big|B\cap[Y_s(a),Y_s(b)]\big|\,.
\end{equation}
If~$D=\varnothing$, both the integral and the length on the right vanish.

For a Borel set~$B$, cover~$B\cap[Y_s(a),Y_s(b)]$ by a sequence of open intervals~$B_j$. Then
\begin{equation}
 \int_a^b\1_B(Y_s(x))\dd x
 \le\sum_j\int_a^b\1_{B_j}(Y_s(x))\dd x
 \le\sum_j|B_j|\,.
\end{equation}
Taking the infimum over all such covers, we obtain
\begin{equation}
 \int_a^b\1_B(Y_s(x))\dd x
 \le\big|B\cap[Y_s(a),Y_s(b)]\big|
 =\int_{Y_s(a)}^{Y_s(b)}\1_B(y)\dd y\,.
\end{equation}
For a nonnegative Borel function~$\varphi$ on~$\R$, choose simple Borel functions~$0\le\varphi_n\uparrow\varphi$. By linearity and monotone convergence,
\begin{align}
 \int_a^b\varphi(Y_s(x))\dd x
 &=\lim_{n\to\infty}\int_a^b\varphi_n(Y_s(x))\dd x\notag\\
 &\le\lim_{n\to\infty}\int_{Y_s(a)}^{Y_s(b)}\varphi_n(y)\dd y
 =\int_{Y_s(a)}^{Y_s(b)}\varphi(y)\dd y\,.
\end{align}
Taking~$\varphi=\rho_\nu^s$, we obtain
\begin{align}
 H_s(b)-H_s(a)
 &=2\int_{Y_s(a)}^{Y_s(b)}\rho_\nu^s(y)\dd y
 \ge 2\int_a^b\rho_\nu^s(Y_s(x))\dd x\ge0\,.\label{eq:line-no-cancellation}
\end{align}
For~$t\ge d$, we have~$t-s\ge d/2$ on~$[0,d/2]$. Keeping just this part of the two integrals, we obtain
\begin{align}
 J(d;b)-J(d;a)
 &\ge\frac1d\int_0^{d/2}\big(H_s(b)-H_s(a)\big)\dd s
 \ge\frac2d\int_a^b \Theta_d(x)\dd x\,,\\
 I(t;b)-I(t;a)
 &\ge\frac d2\int_0^{d/2}\big(H_s(b)-H_s(a)\big)\dd s
 \ge d\int_a^b \Theta_d(x)\dd x\,.
\end{align}
We write~$G=\{x:\Theta_d(x)\ge\beta d/4\}$ for this section of~$\mathcal G_d$. It follows that
\begin{align}
 J(d;b)-J(d;a)&\ge(\beta/2)|[a,b]\cap G|\,,\\
 I(t;b)-I(t;a)&\ge(\beta d^2/4)|[a,b]\cap G|\,.
\end{align}

\smallskip
\noindent\emph{Preimages of intervals.}
Both maps are nondecreasing. Thus, the preimage of a bounded interval~$B$ under either map is an interval, possibly empty or unbounded. When~$a,b$ belong to the same preimage, the corresponding left-hand side is at most~$|B|$. Exhausting each preimage by compact subintervals up to its endpoints gives
\begin{align}
 |\{x\in G:J(d;x)\in B\}|&\le\frac2\beta |B|\,,\\
 |\{x\in G:I(t;x)\in B\}|&\le\frac4{\beta d^2}|B|\,.
\end{align}
For example, integrating first in~$x$ and then in~$v,W$ yields
\begin{align}
 \Pp\big(I(t)\in B,\mathcal G_d\big)
 &=\E_W\left[\int_\R\int_G\1_B(I(t;x))f^\circ(x,v)\dd x\dd v\right]\notag\\
 &\le\frac{4|B|}{\beta d^2}\int_\R g_*(v)\dd v
 =\frac{4M_*}{\beta d^2}|B|\,.
\end{align}
For~$J(d)$, the first preimage bound gives~$2M_*|B|/\beta$. Dividing by~$\Pp(\mathcal G_d)\ge1-\gamma$ proves~\eqref{eq:line-integrated-density} with
\begin{equation}
 K_\gamma=\frac{2M_*}{(1-\gamma)\beta}\,.
\end{equation}
The event depends only on the path up to~$d/2$ and works for all~$t\in[d,T]$.

To prove~\eqref{eq:line-average-variance}, we take~$\gamma=1/16$, $d=t$, and~$a=1/(4K_\gamma)$. Since~$\E[J(t)]=0$,
\begin{align}
 \Var(J(t))&\ge a^2\Pp(\mathcal G_t)
 \big(1-\Pp(|J(t)|\le a\mid\mathcal G_t)\big)\notag\\
 &\ge a^2(1-\gamma)(1-2aK_\gamma)=\frac{1-\gamma}{32K_\gamma^2}\,.
\end{align}
\end{proof}

We pass from a single characteristic to the sum over labels. We use the following consequence of the theorems of Rogozin and Ball, in the form of Rudelson and Vershynin~\cite[Theorem~1.2 of the arXiv version]{RudelsonVershynin}. If the independent real random variables~$X_1,\ldots,X_m$ have densities bounded by~$K$, then for every bounded interval~$B$,
\begin{equation}\label{eq:line-density-sum}
 \sum_{i=1}^m a_i^2=1\quad\Longrightarrow\quad
 \Pp\left(\sum_{i=1}^m a_iX_i\in B\right)\le\sqrt2 K|B|\,.
\end{equation}
For the integrated fields, we apply~\eqref{eq:line-density-sum} to the labels with inputs in~$\mathcal G_d$. We estimate the probability of having too few such labels once for the entire interval.

\begin{lemma}[Sums of the integrated fields]\label{lem:line-sums}
We fix~$0<\gamma<1/4$, $0<d\le T$, and~$\nu\in[0,1]$. With~$K_\gamma$ as in Lemma~\ref{lem:line-densities}, there exists an event~$A_d$ satisfying
\begin{equation}\label{eq:line-many}
 P_N(A_d^c)\le(2\sqrt\gamma)^N
\end{equation}
such that, for every bounded interval~$B$,
\begin{subequations}\label{eq:line-sum-intervals}
\begin{align}
 P_N\left(A_d,\ \frac1{\sqrt N}\sum_{i=1}^N J_i(d)\in B\right)
 &\le 2K_\gamma|B|\,,\\
 \sup_{d\le t\le T}P_N(A_d,\ \Xi_N(t)\in B)
 &\le\frac{4K_\gamma}{d^2}|B|\,.
\end{align}
\end{subequations}
\end{lemma}

\begin{proof}
We write~$\omega_i=(x_i^\circ,v_i^\circ,W_i)$ and set
\begin{equation}
 S=\{i:\omega_i\in\mathcal G_d\}\,,\qquad A_d=\{|S|\ge N/2\}\,.
\end{equation}
On~$A_d^c$, at least~$\lceil N/2\rceil$ inputs lie outside~$\mathcal G_d$. Thus, we obtain by independence
\begin{align}
 P_N(A_d^c)&\le\sum_{\substack{D\subset\{1,\ldots,N\}\\|D|=\lceil N/2\rceil}}
 P_N(\omega_i\notin\mathcal G_d\ \text{for all }i\in D)\notag\\
 &\le\binom N{\lceil N/2\rceil}\gamma^{\lceil N/2\rceil}
 \le 2^N\gamma^{N/2}\,.
\end{align}
We fix a set~$S_0$ with~$P_N(S=S_0)>0$ and~$m=|S_0|\ge N/2$. On~$\{S=S_0\}$, condition also on the inputs indexed by the complement of~$S_0$. For Borel sets~$B_i$ in the input space, the product law gives
\begin{align}
 &P_N\big(\omega_i\in B_i\ (i\in S_0)\mid S=S_0,(\omega_j)_{j\notin S_0}\big)\notag\\
 &\hspace{2cm}=\frac{\prod_{i\in S_0}\Pp(\omega_i\in B_i\cap\mathcal G_d)}
                      {\Pp(\mathcal G_d)^m}
 =\prod_{i\in S_0}\Pp(\omega_i\in B_i\mid\omega_i\in\mathcal G_d)\,.
\end{align}
In particular, the inputs indexed by~$S_0$ remain independent under this conditioning.

We take~$X_i=J_i(d)$ or~$X_i=I_i(t)$ with~$t\ge d$. By~\eqref{eq:line-integrated-density}, the conditional densities for~$i\in S_0$ are bounded by~$K=K_\gamma$ or~$K=2K_\gamma/d^2$, respectively. With~$b=N^{-1/2}\sum_{i\notin S_0}X_i$ fixed, we have
\begin{equation}
 \frac1{\sqrt N}\sum_iX_i\in B
 \quad\Longleftrightarrow\quad
 \frac1{\sqrt m}\sum_{i\in S_0}X_i\in\sqrt{\frac Nm}(B-b)\,.
\end{equation}
By~\eqref{eq:line-density-sum} with all coefficients equal to~$1/\sqrt m$, the conditional probability is at most
\begin{equation}
 \sqrt2 K\sqrt{\frac Nm}|B|\le2K|B|\,.
\end{equation}
Integrating over the inputs indexed by the complement of~$S_0$ and summing over~$S_0$, we obtain~\eqref{eq:line-sum-intervals} from
\begin{equation}
 P_N\left(A_d,\ \frac1{\sqrt N}\sum_iX_i\in B\right)
 \le\sum_{|S_0|\ge N/2}2K|B|P_N(S=S_0)
 \le2K|B|\,.\qedhere
\end{equation}
\end{proof}

\subsection{Proof of the tracking estimates}\label{ssec:line-conclusion}

The estimates at a prescribed time and on an interval use different parts of Lemma~\ref{lem:line-sums}. In the first case, we estimate the sum of the velocity errors alone. In the second, we use both sums in Lemma~\ref{lem:line-comparison}, except near zero where we use Lemma~\ref{lem:line-local-rank}.

\begin{proof}[Proof of Theorem~\ref{thm:one-dimensional-sharp}]
\noindent\emph{The upper bounds.}
We apply Lemma~\ref{lem:path-cdf} with~$Y(t)=\bar x^t$, $V=v^\circ$, and~$q=2$. The density bound is~\eqref{eq:line-density}. For~$0\le s<t\le T$,
\begin{align}
 |\bar x^t-\bar x^s-(t-s)v^\circ|
 &\le\int_s^t|\bar v^r-v^\circ|\dd r\notag\\
 &\le\int_s^t\left(\int_0^r |E_\nu^u(\bar x^u)|\dd u+\sqrt{2\nu}|W_r|\right)\dd r\notag\\
 &\le(t-s)\left(T+\sqrt2\sup_{r\le T}|W_r|\right)=:(t-s)L\,.
\end{align}
By Doob's inequality,
\begin{equation}
 \E[L^2]\le2T^2+4\E\left[\sup_{r\le T}|W_r|^2\right]\le 2T^2+16T\,.
\end{equation}
We set~$C_0=2e^{(1+4M)T}$. By~\eqref{eq:line-maximal-comparison}, \eqref{eq:line-curvature}, and~\eqref{eq:path-cdf-tail},
\begin{subequations}\label{eq:line-mean-curvature}
\begin{align}
 \E[S_N^{\max}]&\le C_0\E[\mathcal Q_N]\le C_0 C/\sqrt N\,,\\
 P_N(S_N^{\max}>C_0 C/\sqrt N+r)
 &\le P_N(\mathcal Q_N>C/\sqrt N+r/C_0)\le e^{-2Nr^2/C_0^2}\,,\\
 \E\left[\sup_{s\le T}|Z_N(s)|\right]&\le 2\sqrt N\,\E[\mathcal Q_N]\le 2C\,.
\end{align}
\end{subequations}
Taking~$\max\{C_0 C,C_0^2/2\}$ as the constant in~\eqref{eq:one-dimensional-optimal}, we obtain the desired upper bound. Denoting this new constant by~$C$, for~$p>0$, we obtain
\begin{align}
 \E\big[(\sqrt N S_N^{\max})^p\big]
 &=p\int_0^\infty u^{p-1}P_N(\sqrt N S_N^{\max}>u)\dd u\notag\\
 &\le C^p+p\int_C^\infty u^{p-1}e^{-(u-C)^2/C}\dd u
 \le C_{p,M,T}\,.
\end{align}

\smallskip
\noindent\emph{A prescribed time.}
We fix~$0<t\le T$, $\varepsilon>0$, and~$0<\gamma<1/4$. We apply Lemma~\ref{lem:line-sums} with~$d=t$. By~\eqref{eq:line-average}, \eqref{eq:line-many} and the first inequality of~\eqref{eq:line-sum-intervals},
\begin{align}
 P_N\big(\sqrt N R_N(t)<\varepsilon\big)
 &\le P_N(A_t^c)+P_N\left(A_t,\ \left|\frac1{\sqrt N}\sum_{i=1}^N J_i(t)\right|<\varepsilon\right)\notag\\
 &\le(2\sqrt\gamma)^N+2K_\gamma|(-\varepsilon,\varepsilon)|\notag\\
 &=(2\sqrt\gamma)^N+4K_\gamma\varepsilon\,.
\end{align}
Taking~$\gamma=1/16$, we obtain~\eqref{eq:line-small-ball} with~$C_*=4K_{1/16}$. Here, the event~$A_t$ depends on~$t$.

\smallskip
\noindent\emph{Times near zero.}
For~$0<t\le d\le T$, we have
\begin{align}
 \left|\frac{\Xi_N'(t)}t-Z_N(0)\right|
 &=\left|\frac1t\int_0^t(Z_N(s)-Z_N(0))\dd s\right|
 \le\sup_{s\le d}|Z_N(s)-Z_N(0)|\,.\label{eq:line-initial-sum}
\end{align}
To apply Lemma~\ref{lem:line-local-rank}, let~$\lambda_\nu$ be the first meeting measure for two independent reference paths. As in the proof of Lemma~\ref{lem:line-densities}, put~$B_T=|v^\circ|+T+\sqrt2\sup_{s\le T}|W_s|$ and use primes for the second path. If the paths meet at~$s\le d$, then
\begin{equation}
 |x^\circ-x^{\circ\prime}|
 \le |x^\circ-\bar x^s|+|\bar x^{s\prime}-x^{\circ\prime}|
 \le d(B_T+B_T')\,.
\end{equation}
In particular, uniformly in~$\nu$,
\begin{align}
 d^{2/3}+\lambda_\nu([0,d])
 &\le d^{2/3}+\Pp\big(|x^\circ-x^{\circ\prime}|\le d(B_T+B_T')\big)
 =:r(d)\xrightarrow[d\downarrow0]{}0\,.
\end{align}
Indeed,~$B_T+B_T'$ is almost surely finite and the two initial positions almost surely differ. Writing~$H_s^i=2\bar F(s,\bar x_i^s)-1$ and applying Lemma~\ref{lem:line-local-rank}, we obtain
\begin{align}
 \E\left[\sup_{s\le d}|Z_N(s)-Z_N(0)|\right]
 &=2\E\left[\sup_{s\le d}\left|
 \frac1{\sqrt N}\sum_i\big(\bar F(s,\bar x_i^s)-\bar F(0,x_i^\circ)\big)\right|\right]\notag\\
 &\le C\sqrt{r(d)}\,.
\end{align}
At time zero, the~$H_0^i$ are independent random variables uniformly distributed on~$[-1,1]$. Applying~\eqref{eq:line-density-sum} with~$K=1/2$, we obtain
\begin{equation}
 P_N(|Z_N(0)|\le a)\le\sqrt2\cdot\tfrac12\cdot2a=\sqrt2\,a\qquad(a>0)\,.
\end{equation}
Thus, by~\eqref{eq:line-average}, \eqref{eq:line-initial-sum} and Markov's inequality, for~$u,\varepsilon>0$,
\begin{align}
 P_N\left(\sqrt N\inf_{0<t\le d}R_N(t)<\varepsilon\right)
 &\le P_N(|Z_N(0)|<\varepsilon+u)
 +P_N\left(\sup_{s\le d}|Z_N(s)-Z_N(0)|>u\right)\notag\\
 &\le\sqrt2(\varepsilon+u)+C\sqrt{r(d)}/u\,.\label{eq:line-first-times}
\end{align}

\smallskip
\noindent\emph{Times bounded away from zero.}
We fix~$0<d<T$ and~$0<\gamma<1/4$. We use the single event~$A_d$ from Lemma~\ref{lem:line-sums} for the whole interval~$[d,T]$. If~$\sqrt N R_N(t)<\varepsilon$ at some~$t\in[d,T]$, then by~\eqref{eq:line-average},
\begin{equation}
 |\Xi_N(t)|+|\Xi_N'(t)|<T\varepsilon\,.
\end{equation}
We choose a deterministic grid~$\mathcal T_\ell$ including both endpoints of~$[d,T]$, of spacing at most~$\ell$ and cardinality at most~$2+T/\ell$. At a grid point~$s$ within~$\ell$ of~$t$, on~$\{\sup_{r\le T}|Z_N(r)|\le L\}$, Taylor's formula gives
\begin{align}
 |\Xi_N(s)|
 &\le |\Xi_N(t)|+|s-t||\Xi_N'(t)|
   +\left|\int_t^s(s-r)Z_N(r)\dd r\right|\notag\\
 &\le T\varepsilon(1+\ell)+L\ell^2/2=:a_{\varepsilon,\ell}\,.
\end{align}
The position and velocity errors control the constant and linear terms, respectively. The quadratic remainder contributes at most~$(2+T/\ell)L\ell^2/2$ after summation over the grid.

By~\eqref{eq:line-mean-curvature}, \eqref{eq:line-many} and the second inequality of~\eqref{eq:line-sum-intervals},
\begin{align}
 &P_N\left(\sqrt N\inf_{d\le t\le T}R_N(t)<\varepsilon\right)\notag\\
 &\quad\le P_N(A_d^c)+P_N\left(\sup_{r\le T}|Z_N(r)|>L\right)
       +\sum_{s\in\mathcal T_\ell}P_N(A_d,\ |\Xi_N(s)|\le a_{\varepsilon,\ell})\notag\\
 &\quad\le 4\gamma+\frac CL+
 \frac{8K_\gamma}{d^2}\left(2+\frac T\ell\right)
 \left(T\varepsilon(1+\ell)+\frac{L\ell^2}2\right)\,.\label{eq:line-later-times}
\end{align}
Here,~$(2\sqrt\gamma)^N\le4\gamma$ since~$N\ge2$. The infima in both time ranges are measurable by continuity on~$(0,T]$.

\smallskip
\noindent\emph{Choice of the constants.}
We fix~$0<\eta<1$. We first choose~$u>0$ small and then~$d>0$ small so that
\begin{equation}
 \sqrt2 u+C\sqrt{r(d)}/u<\eta/8\,.
\end{equation}
We next choose~$\gamma>0$ small and~$L$ large so that~$4\gamma+C/L<\eta/8$. With~$d,\gamma,L$ fixed, choose~$\ell>0$ and finally~$a_\eta>0$ so that
\begin{align}
 \frac{8K_\gamma}{d^2}\left(2+\frac T\ell\right)\frac{L\ell^2}2&<\eta/8\,,\\
 \left(\sqrt2+\frac{8K_\gamma}{d^2}\left(2+\frac T\ell\right)T(1+\ell)\right)a_\eta&<\eta/8\,.
\end{align}
In the lower bound, we use the envelope~$g_*$ of Lemma~\ref{lem:line-densities} throughout, so these choices depend only on~$f^\circ,T,\eta$. Adding~\eqref{eq:line-first-times} and~\eqref{eq:line-later-times} with~$\varepsilon=a_\eta$, we obtain
\begin{equation}
 P_N\left(\sqrt N\inf_{0<t\le T}R_N(t)<a_\eta\right)\le\eta/2\,.
\end{equation}
For~$C$ as in~\eqref{eq:one-dimensional-optimal}, we take~$b_\eta=C+\sqrt{C\log(2/\eta)}$. Then
\begin{equation}
 P_N\left(\sqrt N S_N^{\max}> b_\eta\right)
 \le e^{-(b_\eta-C)^2/C}=\eta/2\,,
\end{equation}
which proves~\eqref{eq:line-simultaneous}.

Taking~$\eta=1/2$, we obtain~\eqref{eq:one-dimensional-lower} with~$c=\min\{a_{1/2},1/2\}$, and for every~$p>0$ we have
\begin{align}
 \E\left[\left(\inf_{0<s\le T}R_N(s)\right)^p\right]
 &\ge \left(\frac{a_{1/2}}{\sqrt N}\right)^p
 P_N\left(\sqrt N\inf_{0<s\le T}R_N(s)\ge a_{1/2}\right)
 \ge\frac12\left(\frac{a_{1/2}}{\sqrt N}\right)^p\,.
\end{align}
Combining this with the upper moment estimate and
\begin{equation}
 \inf_{0<s\le T}R_N(s)\le R_N(t)\le\frac{D_N(t)}t
 =\sup_{0<s\le t}\frac stR_N(s)\le S_N\le S_N^{\max}
\end{equation}
proves~\eqref{eq:line-moments}.
\end{proof}

\begin{remark}[The initial lower bound]\label{rem:line-initial}
For~$S_N$ alone, the initial force gives numerical constants independent of~$f^\circ,T,\nu$. We set
\begin{equation}
 F_0(x)=\int_{-\infty}^x\rho^\circ(y)\dd y\,,\qquad U_i=F_0(x_i^\circ)\,.
\end{equation}
As in Proposition~\ref{ext:one-dimensional-force-law}, the~$U_i$ are independent and uniform on~$[0,1]$. By~\eqref{eq:intro-lower} and cancellation of the pair forces,
\begin{equation}
 \sqrt N S_N\ge\frac1{\sqrt N}\sum_i|A_i|
 \ge\left|\frac1{\sqrt N}\sum_i A_i\right|
 =\left|\frac1{\sqrt N}\sum_i(2U_i-1)\right|\,.
\end{equation}
Writing~$Z=N^{-1/2}\sum_i(2U_i-1)$ and using~$\int_0^1(2u-1)^{2k}\dd u=1/(2k+1)$, we obtain
\begin{equation}
 \E[Z^2]=\frac13\,,\qquad
 \E[Z^4]=\frac{N/5+6\binom N2/9}{N^2}\le\frac13\,.
\end{equation}
Thus, by the Paley--Zygmund inequality,
\begin{equation}
 P_N(S_N\ge1/\sqrt{6N})\ge P_N(Z^2\ge1/6)
 \ge\frac{(\E[Z^2]-1/6)^2}{\E[Z^4]}\ge\frac1{12}\,.
\end{equation}
The expectation bound at the end of the proof of Corollary~\ref{prop:necessity} is also uniform. Indeed, the law of~$M_{N,1}$ in Proposition~\ref{ext:one-dimensional-force-law} is independent of the data. By~\eqref{eq:intro-lower} and~\eqref{ext:one-dimensional-force-moment-coefficients},
\begin{align}
 \sqrt N S_N&\ge\frac1N\sum_i|Q_i|=M_{N,1}\,,\\
 \liminf_{N\to\infty}\inf_{f^\circ,T,\nu}\sqrt N\,\E[S_N]
 &\ge\lim_{N\to\infty}\E[M_{N,1}]
 =\frac{2^{3/2}\Gamma(1)\Gamma(3/2)^2}{\sqrt\pi\,\Gamma(3)}=\frac{\sqrt{2\pi}}4\,,
\end{align}
where the infimum is over the densities satisfying~\eqref{eq:one-dimensional-data}, $T>0$, and~$0\le\nu\le1$.
\end{remark}

\appendix

\clearpage
\section{Regularity of the Vlasov solution}\label{sec:reference-regularity}
In dimensions two and three, we verify Assumption~\ref{ass:reference} on every finite interval, uniformly for~$0\le\nu\le1$. We separate the two uses of the hypotheses on~$f^\circ$. Given a bound for the field, we propagate the decay of~$f^\circ$ by comparison. To obtain the field bound itself, we use only the weighted regularity of~$f^\circ$ in~\eqref{eq:reference-finite-regularity-data} below. In particular, the exponent of the velocity weight in that condition is independent of the spatial decay exponent in~\eqref{eq:initial-data-polynomial-gaussian-envelope}.

\begin{lemma}[Propagation of the phase envelope]\label{lem:reference-gaussian-envelope}
Let~$\mathsf d\ge1$, $0\le\nu\le1$ and let~$f_\nu$ be a classical probability solution of~\eqref{eq:vpfp} on~$[0,T]$ with~$\sup_{t\le T}\|E_\nu^t\|_\infty\le M$. For~$m\ge0$ and~$\beta>0$, we have, for all~$0\le t\le T$,
\begin{align}
 f^\circ\le C\la x\ra^{-m}e^{-c|v|^2}
 &\ \Longrightarrow\ f_\nu^t\le C_T\la x\ra^{-m}e^{-c_T|v|^2}\,,\label{eq:reference-polynomial-envelope}\\
 f^\circ\le C e^{-c(|x|^\beta+|v|^2)}
 &\ \Longrightarrow\ f_\nu^t\le C_T e^{-c_T(|x|^{\min(\beta,2)}+|v|^2)}\,.\label{eq:reference-stretched-envelope}
\end{align}
In particular, a Gaussian phase envelope, as holds for bounded compactly supported data, gives
\begin{equation}\label{eq:super-gaussian-envelope}
 f_\nu^t\le C_Te^{-c_T(|x|^2+|v|^2)}\,.
\end{equation}
The positive constants depend only on~$\mathsf d,T,M$ and the initial envelope.
\end{lemma}

\begin{proof}
For~$z=(x,v)$, we use~$\la z\ra=(1+|x|^2+|v|^2)^{1/2}$. We choose a polynomial weight in~$z$ so that its logarithmic derivative along the transport is bounded. The extra power of~$\la v\ra$ at time zero is absorbed by the Gaussian. More precisely, put
\begin{equation}
 (\mu,A)=
 \begin{cases}
 (m,\la v\ra^2)&\text{in~\eqref{eq:reference-polynomial-envelope}},\\
 (0,\la v\ra^2+\la x\ra^\alpha)\,,\quad\alpha=\min(\beta,2)&\text{in~\eqref{eq:reference-stretched-envelope}},
 \end{cases}
 \qquad
 a(t)=a_0e^{-Kt}\,.
\end{equation}
We claim that for suitable~$C_0,K>0$ and~$0<a_0\le1$,
\begin{equation}
 f_\nu^t(z)\le\Phi(t,z)\coloneqq C_0\la z\ra^{-\mu}\exp(Kt-a(t)A(z))\,.
\end{equation}
Indeed, in the first case~$\la z\ra\le\la x\ra\la v\ra$, so
\begin{equation}
 \la z\ra^m e^{a_0\la v\ra^2}f^\circ
 \le Ce^{a_0}\la v\ra^m e^{-(c-a_0)|v|^2}\,.
\end{equation}
In the second case~$\la x\ra^\alpha\le C_\beta(1+|x|^\beta)$, whence
\begin{equation}
 e^{a_0 A}f^\circ
 \le C e^{a_0(1+C_\beta)}e^{-(c-C_\beta a_0)|x|^\beta-(c-a_0)|v|^2}\,.
\end{equation}
Choosing~$a_0$ small and then~$C_0$ large, we obtain the claim at~$t=0$.

We write~$D=\partial_t+v\cdot\nabla_x+E_\nu\cdot\nabla_v$ and~$P_\nu=D-\nu\Delta_v$. We have
\begin{align}
 |D\log\la z\ra|&\le\frac{|v||x|+M|v|}{\la z\ra^2}\le C_M\,,\\
 |D\la v\ra^2|&\le2M|v|\le 2M\la v\ra^2\,,\\
 |D\la x\ra^\alpha|&\le\alpha|v|\la x\ra^{\alpha-1}
 \le2|v|\la x\ra^{\alpha/2}\le |v|^2+\la x\ra^\alpha\,.
\end{align}
In the last line, we used~$\alpha\le2$. Thus,~$|DA|\le C_M A$ in both cases. For~$L=\log\Phi$,
\begin{align}
 \nabla_v L&=-\mu v\la z\ra^{-2}-2av\,,\\
 \Delta_v L&=-\mu\big(\mathsf d\la z\ra^{-2}-2|v|^2\la z\ra^{-4}\big)-2a\mathsf d\,,\\
 |\Delta_v L|+|\nabla_v L|^2&\le C_{\mathsf d,\mu}(1+a^2|v|^2)\le C_{\mathsf d,\mu}(1+aA)\,.
\end{align}
Since~$a'=-Ka$, it follows that
\begin{align}
 \Phi^{-1}P_\nu\Phi
 &=K(1+aA)-\mu D\log\la z\ra-aDA-\nu(\Delta_v L+|\nabla_v L|^2)\notag\\
 &\ge (K-C_{\mathsf d,\mu,M})(1+aA)\ge0
\end{align}
for~$K$ sufficiently large.

To justify comparison on the whole space, we set~$h=f_\nu-\Phi$. For smooth convex nondecreasing approximations~$\theta_\varepsilon$ of the positive part vanishing on~$(-\infty,0]$ with~$0\le\theta_\varepsilon'\le1$,
\begin{equation}
 P_\nu\theta_\varepsilon(h)
 =\theta_\varepsilon'(h)P_\nu h-\nu\theta_\varepsilon''(h)|\nabla_v h|^2\le0\,.
\end{equation}
We take~$0\le\chi\le1$ smooth, equal to one on~$B_1$ and supported in~$B_2$ in~$\R^{\mathsf d}$. As in~\eqref{eq:line-test}, put~$\chi_R=\chi(x/R^2)\chi(v/R)$. Integrating by parts, using~$h(0)\le0$ and letting~$\varepsilon\to0$, we obtain
\begin{align}
 \int\chi_R h_+^t\dd z
 &\le\int_0^t\!\!\int h_+^s
 (v\cdot\nabla_x+E_\nu^s\cdot\nabla_v+\nu\Delta_v)\chi_R\dd z\dd s\notag\\
 &\le C\left(\frac{2R}{R^2}+\frac{M}{R}+\frac1{R^2}\right)
 \int_0^t\!\!\int f_\nu^s\dd z\dd s\xrightarrow[R\to\infty]{}0\,.
\end{align}
Here,~$|v|\le2R$ on the support of~$\nabla_x\chi_R$ and~$h_+\le f_\nu$. Thus, we need no integrability of~$\Phi$ in~$x$. By Fatou's lemma, we obtain~$f_\nu^t\le\Phi(t)$, and the assertions follow from~$a(t)\ge a(T)>0$ and~$\la z\ra^{-\mu}\le\la x\ra^{-\mu}$.
\end{proof}

We will use uniqueness to identify the solution constructed below with the one in Assumption~\ref{ass:reference}. For this purpose, we allow one solution to be a measure in phase space. In dimensions~$\mathsf d=2,3$, write~$\pi_x(x,v)=x$ and~$\rho_f^t=(\pi_x)_\#f^t$. We consider the class
\begin{equation}\label{eq:reference-weak-class}
 f\in C\big([0,T],\mathcal P(\R^{2\mathsf d})\big)\,,\qquad
 \rho_f\in L^\infty([0,T]\times\R^{\mathsf d})\,,
\end{equation}
where continuity is for the narrow topology. We identify the spatial marginal with its density.

The density bound holds at every time. Indeed, put~$M=\|\rho_f\|_{L^\infty([0,T]\times\R^{\mathsf d})}$. Given~$t\in[0,T]$, choose~$t_n\to t$ among the times at which~$\rho_f^{t_n}\le M\dd x$. For every nonnegative~$\psi\in C_c(\R^{\mathsf d})$,
\begin{equation}
 \int\psi(x)\dd f^t(x,v)
 =\lim_{n\to\infty}\int\psi(x)\dd f^{t_n}(x,v)
 \le M\int\psi(x)\dd x\,.
\end{equation}
Thus,~$(\pi_x)_\#f^t\le M\dd x$ for every~$t\in[0,T]$. In particular, the field is defined for every~$(t,x)$. Splitting the integral at radius one, we have
\begin{align}
 E_f^t(x)&=\int\K(x-y)\dd\rho_f^t(y)\,,\\
 |E_f^t(x)|&\le M\int_{|y|<1}|y|^{1-\mathsf d}\dd y+\rho_f^t(\R^{\mathsf d})
 =|\mathbb S^{\mathsf d-1}|M+1\,.
\end{align}

For~$\nu\in[0,1]$ and~$\mu\in\mathcal P(\R^{2\mathsf d})$, a curve~$f$ in~\eqref{eq:reference-weak-class} solves the evolution equation in~\eqref{eq:vpfp} in distributions with initial law~$\mu$ if~$f^0=\mu$ and, for every~$\psi\in C_c^\infty((0,T)\times\R^{2\mathsf d})$,
\begin{equation}
 \int_0^T\!\!\int
 \big(\partial_t\psi+v\cdot\nabla_x\psi+E_f^t\cdot\nabla_v\psi
       +\nu\Delta_v\psi\big)\dd f^t\dd t=0\,.
\end{equation}

\begin{proposition}[Global reference regularity]\label{prop:low-dim-reference-regularity}
Let~$\mathsf d\in\{2,3\}$, $m_0>\mathsf d$, and~$w(v)=\la v\ra^{m_0}$. Suppose that~$f^\circ$ is a probability density with
\begin{equation}\label{eq:reference-finite-regularity-data}
 wf^\circ\in W^{4,1}\cap W^{4,\infty}(\R^{2\mathsf d})\,.
\end{equation}
We use the continuous representative of~$f^\circ$. For each~$\nu\in[0,1]$, there exists a global classical probability solution~$f_\nu$ of~\eqref{eq:vpfp}. For every~$T>0$, it is unique on~$[0,T]$ among the solutions in~\eqref{eq:reference-weak-class} with datum~$f^\circ$. Moreover, the following hold.

\smallskip
\noindent\textup{(i)} The solution and its field satisfy
\begin{equation}\label{eq:reference-finite-regularity-bound}
 \sup_{\substack{0\le\nu\le1\\0\le t\le T}}\Big(
 \|wf_\nu^t\|_{W^{4,1}\cap W^{4,\infty}}+\|E_\nu^t\|_{C_b^4}
 +\|\partial_t E_\nu^t\|_\infty+\|\rho_\nu^t\|_{W^{1,\infty}}\Big)\le C_T\,.
\end{equation}
If in addition~\eqref{eq:initial-data-polynomial-gaussian-envelope} or~\eqref{eq:initial-data-stretched-gaussian-envelope} holds, then Assumption~\ref{ass:reference} holds for~$0\le\nu\le1$.

\smallskip
\noindent\textup{(ii)} For~$q\ge0$ and an integer~$j\ge0$, let~$W(z)=\la z\ra^qw(v)$. If~$Wf^\circ\in W^{j,1}\cap W^{j,\infty}$, then
\begin{equation}\label{eq:reference-additional-weighted-bounds}
 \sup_{0\le\nu\le1,\,0\le t\le T}\|Wf_\nu^t\|_{W^{j,1}\cap W^{j,\infty}}\le C_{j,q,T}\,.
\end{equation}
If the hypothesis holds for all~$j,q$, then for all integers~$a,j\ge0$ and all~$m\ge0$,
\begin{equation}\label{eq:low-dim-ref-weighted}
 \sup_{0\le\nu\le1,\,0\le t\le T}
 \Big(\|\la x\ra^m\la v\ra^m f_\nu^t\|_{W^{j,1}\cap W^{j,\infty}}
 +\|\partial_t^a E_\nu^t\|_{C_b^j}\Big)\le C_{a,j,m,T}\,.
\end{equation}

\smallskip
\noindent\textup{(iii)} For~$\nu,\eta\in[0,1]$,
\begin{equation}\label{eq:reference-two-diffusivities}
 \sup_{t\le T}\Big(\|w(f_\nu^t-f_\eta^t)\|_{W^{2,1}\cap W^{2,\infty}}
 +\|E_\nu^t-E_\eta^t\|_{C_b^2}+W_1(f_\nu^t,f_\eta^t)\Big)\le C_T|\nu-\eta|\,.
\end{equation}
In particular,
\begin{equation}\label{eq:low-dim-ref-vanishing-noise}
 \sup_{t\le T}\Big(\|w(f_\nu^t-f_0^t)\|_{L^1\cap L^\infty}
 +\|E_\nu^t-E_0^t\|_\infty+W_1(f_\nu^t,f_0^t)\Big)\le C_T\nu\,.
\end{equation}

\smallskip
\noindent
In \eqref{eq:reference-finite-regularity-bound}, \eqref{eq:reference-two-diffusivities}, and~\eqref{eq:low-dim-ref-vanishing-noise}, we may take
\begin{equation}
 C_T=C\big(\mathsf d,m_0,T,\|wf^\circ\|_{W^{4,1}\cap W^{4,\infty}}\big)\,.
\end{equation}
The envelope bounds use also the constants in the initial envelope. In~\eqref{eq:reference-additional-weighted-bounds}, the constant may depend in addition on~$j,q$ and the indicated initial norm, and in~\eqref{eq:low-dim-ref-weighted} on~$a,j,m$ and finitely many such norms. No spatial moment is required in~\textup{(i)} or~\textup{(iii)}.
\end{proposition}

The estimate in total variation below will allow us to identify the solution in~\eqref{eq:reference-weak-class}. Weighted estimates for its derivatives reduce continuation to a bound on the field. We prove this bound uniformly in~$\nu$ before comparing solutions at different diffusivities. Part~\textup{(ii)} records the additional regularity available when the initial data have more derivatives or decay.

\subsection{The equation in a prescribed field}\label{ssec:reference-linear}
We write~$\|h\|_{1,\infty}=\|h\|_1+\|h\|_\infty$ and, for a prescribed field~$E$, put
\begin{equation}
 P_{\nu,E}=\partial_t+v\cdot\nabla_x+E\cdot\nabla_v-\nu\Delta_v\,,
 \qquad P_\nu=P_{\nu,E_\nu}\,.
\end{equation}
We need two estimates for signed solutions. In the uniqueness argument the difference of two solutions may be a measure, and the spatial density bound gives only a logarithmic modulus of continuity for the field. For the derivatives of the classical solution, we have a Lipschitz field, but we need estimates with weights and a source term.

For a finite signed measure~$\mu$, we write
\begin{equation}
 \|\mu\|_{\mathrm{TV}}=|\mu|(\R^{2\mathsf d})
 =\sup_{\substack{g\in C_c^\infty\\\|g\|_\infty\le1}}\left|\int g\dd\mu\right|\,.
\end{equation}
Thus,~$\|h\dd z\|_{\mathrm{TV}}=\|h\|_1$. For the difference of two probability measures, this norm is twice their total variation distance. For a field~$E$ uniformly Lipschitz in space, let~$Z_{s,t}=(X_{s,t},V_{s,t})$ be the flow starting at time~$s$ given by
\begin{align}
 X_{s,t}(x,v)&=x+\int_s^t V_{s,r}(x,v)\dd r\,,\\
 V_{s,t}(x,v)&=v+\int_s^t E^r(X_{s,r}(x,v))\dd r+\sqrt{2\nu}(B_t-B_s)\,,
\end{align}
where~$B$ is a standard Brownian motion in~$\R^{\mathsf d}$.

\begin{lemma}[Estimates in a prescribed field]\label{lem:reference-linear}
Let~$0\le\nu\le1$ and~$E\in C_b([0,T]\times\R^{\mathsf d},\R^{\mathsf d})$. Let~$u^t$ be finite signed measures such that
\begin{align}
 &P_{\nu,E}u=S\quad\text{in }\mathcal D'((0,T)\times\R^{2\mathsf d})\,,\qquad
 S\in L^1([0,T]\times\R^{2\mathsf d})\,,\\
 &u\in C([0,T],\mathcal D'(\R^{2\mathsf d}))\,,\qquad
 \sup_{t\le T}\|u^t\|_{\mathrm{TV}}<\infty\,.
\end{align}
\textup{(i)} Suppose that for some~$L<\infty$ and all~$0<|x-y|\le1/2$,
\begin{equation}
 \sup_{s\le T}|E^s(x)-E^s(y)|\le L|x-y|\log(e/|x-y|)\,.
\end{equation}
Then for~$0\le t\le T$,
\begin{equation}
 \|u^t\|_{\mathrm{TV}}\le\|u^0\|_{\mathrm{TV}}+\int_0^t\|S^s\|_1\dd s\,.
\end{equation}

\smallskip
\noindent\textup{(ii)} Suppose that~$\sup_{s\le T}\Lip(E^s)<\infty$, that~$u^s$ has a density for every~$s$ and that
\begin{equation}
 \sup_{s\le T}\|Wu^s\|_{1,\infty}+\int_0^T\|WS^s\|_{1,\infty}\dd s<\infty\,,
 \qquad W(z)=\la z\ra^q\la v\ra^{m_0}\,,\quad q,m_0\ge0\,.
\end{equation}
We set~$U_{s,t}h=\E[h\circ Z_{s,t}^{-1}]$. For~$0\le t\le T$,
\begin{equation}
 u^t=U_{0,t}u^0+\int_0^t U_{s,t}S^s\dd s\quad\text{in }L^1\,,
\end{equation}
and for~$C=C(\mathsf d,q,m_0)$ and~$A_{s,t}=\exp(C\int_s^t(1+\|E^r\|_\infty)\dd r)$,
\begin{equation}\label{eq:reference-weight-generator}
 \|Wu^t\|_{1,\infty}
 \le A_{0,t}\|Wu^0\|_{1,\infty}+\int_0^t A_{s,t}\|WS^s\|_{1,\infty}\dd s\,.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Time-dependent test functions.}
We set~$\mathcal L_s=v\cdot\nabla_x+E^s\cdot\nabla_v+\nu\Delta_v$. For fixed $0<t\le T$, let $\psi$ have support in a common compact subset of phase space throughout $[0,t]$, with~$\psi,\partial_s\psi,\nabla_z\psi,D_z^2\psi$ continuous. We first show that the equation determines the pairing with~$\psi$ at both endpoints. For~$F(s)=\int\psi_s\dd u^s$, we have
\begin{equation}
 |F(s)-F(r)|\le\|\psi_s-\psi_r\|_\infty\sup_{a\le t}\|u^a\|_{\mathrm{TV}}
 +\left|\int\psi_r\dd(u^s-u^r)\right|\,.
\end{equation}
The last term tends to zero as~$s\to r$ by uniform approximation of~$\psi_r$ by smooth compactly supported test functions and the variation bound. Hence,~$F$ is continuous. Given~$\theta\in C_c^\infty((0,t))$, mollify~$\theta\psi$ in time and phase. All derivatives used in the equation converge uniformly on a fixed compact set. The distributional equation gives
\begin{align}
 -\int_0^t\theta'(s)F(s)\dd s
 &=\int_0^t\theta(s)\left(\int(\partial_s+\mathcal L_s)\psi_s\dd u^s
                     +\int\psi_s S^s\dd z\right)\dd s\,.
\end{align}
The quantity in parentheses is integrable. Thus,~$F$ is absolutely continuous and
\begin{align}
 \int\psi_t\dd u^t-\int\psi_0\dd u^0
 &=\int_0^t\!\!\int(\partial_s+\mathcal L_s)\psi_s\dd u^s\dd s
   +\int_0^t\!\!\int\psi_s S^s\dd z\dd s\,.
\end{align}

\smallskip
\noindent\emph{The backward equation.}
Let~$E^\varepsilon=\varphi_\varepsilon*E$, with~$\varphi_\varepsilon(x)=\varepsilon^{-\mathsf d}\varphi(x/\varepsilon)$ for a smooth probability density~$\varphi$ supported in the unit ball. For~$0<\varepsilon<1/2$, the hypothesis of~\textup{(i)} gives
\begin{align}
 \|E^\varepsilon-E\|_\infty&\le L\varepsilon\log(e/\varepsilon)\,,\\
 D_x E^{\varepsilon,s}(x)
 &=\int (E^s(x-y)-E^s(x))\otimes\nabla\varphi_\varepsilon(y)\dd y\,,\\
 \|D_x E^\varepsilon\|_\infty
 &\le L\varepsilon\log(e/\varepsilon)\|\nabla\varphi_\varepsilon\|_1
 \le CL\log(e/\varepsilon)\,.
\end{align}
We write~$Z^\varepsilon$ for the flow with field~$E^\varepsilon$. For~$g\in C_c^\infty(\R^{2\mathsf d})$, set
\begin{equation}
 b^\varepsilon(s,z)=\E[g(Z^\varepsilon_{s,t}z)]\qquad(0\le s\le t)\,.
\end{equation}
As in the proof of Lemma~\ref{lem:line-linear}, the first and second variations now act on~$\R^{2\mathsf d}$. With~$A=1+\|D_xE^\varepsilon\|_\infty$, their integral equations give
\begin{align}
 \|D_z Z^\varepsilon_{s,t}\|_\infty&\le e^{A(t-s)}\,,\\
 \|D_z^2 Z^\varepsilon_{s,t}\|_\infty
 &\le\|D_x^2 E^\varepsilon\|_\infty\int_s^t e^{A(t-r)}e^{2A(r-s)}\dd r\,.
\end{align}
We need joint continuity in the starting time and the initial phase. We fix the Brownian path and write
\begin{equation}
 \xi=Z^\varepsilon_{s',s}(z')\,,\qquad \delta=|s'-s|\,,
\end{equation}
solving backwards if~$s'>s$. For~$z'=(x',v')$, the integral equations in either time direction give
\begin{align}
 |\xi-z'|&\le\delta\left(|v'|+(1+\delta)\|E^\varepsilon\|_\infty+
 2\sqrt{2\nu}\sup_{r\le T}|B_r|\right)+\sqrt{2\nu}|B_s-B_{s'}|\,,\\
 \|D\xi-\mathrm{Id}\|&\le\int_0^\delta Ae^{Ar}\dd r=e^{A\delta}-1\,,\\
 \|D^2\xi\|&\le\|D_x^2E^\varepsilon\|_\infty\delta e^{2A\delta}\,.
\end{align}
Here,~$D$ denotes differentiation in the initial phase. Composing at time~$s$ yields
\begin{align}
 Z^\varepsilon_{s',t}(z')&=Z^\varepsilon_{s,t}(\xi)\,,\\
 DZ^\varepsilon_{s',t}(z')&=DZ^\varepsilon_{s,t}(\xi)D\xi\,,\\
 D^2Z^\varepsilon_{s',t}(z')&=D^2Z^\varepsilon_{s,t}(\xi)[D\xi,D\xi]
 +DZ^\varepsilon_{s,t}(\xi)D^2\xi\,.
\end{align}
As~$(s',z')\to(s,z)$, we have~$(\xi,D\xi,D^2\xi)\to(z,\mathrm{Id},0)$. For fixed~$s$, continuity in phase follows from the integral equations and Gronwall's inequality, first for the trajectory and then for each variation. Thus, the three left-hand sides converge to their values at~$(s,z)$. For fixed~$\varepsilon$, the deterministic variation bounds justify differentiation under the expectation and give joint continuity of~$b^\varepsilon,D_zb^\varepsilon,D_z^2b^\varepsilon$ by dominated convergence.

We write~$\mathcal L_r^\varepsilon$ for~$\mathcal L_r$ with field~$E^{\varepsilon,r}$. By independence of the increments and It\^o's formula applied to the test function~$b^\varepsilon(s+h,\cdot)$,
\begin{align}
 b^\varepsilon(s,z)&=\E[b^\varepsilon(s+h,Z^\varepsilon_{s,s+h}z)]\,,\\
 \frac{b^\varepsilon(s+h,z)-b^\varepsilon(s,z)}h
 &=-\frac1h\int_s^{s+h}\E[(\mathcal L_r^\varepsilon b^\varepsilon(s+h,\cdot))(Z^\varepsilon_{s,r}z)]\dd r\notag\\
 &\xrightarrow[h\downarrow0]{}-\mathcal L_s^\varepsilon b^\varepsilon(s,z)\,.
\end{align}
The integrand inside the expectation is bounded by~$C_{\varepsilon,g,T,E}(1+|v|+\sup_{r\le T}|B_r|)$. The joint continuity just proved therefore allows us to pass to the limit by dominated convergence. The analogous identity on~$[s-h,s]$ gives the same left derivative. Thus,
\begin{align}
 (\partial_s+\mathcal L_s)b^\varepsilon
 &=(E^s-E^{\varepsilon,s})\cdot\nabla_v b^\varepsilon\,,\qquad
 b^\varepsilon(t)=g\,,\qquad \|b^\varepsilon\|_\infty\le\|g\|_\infty\,.
\end{align}

The bound~$e^{AT}$ may grow too quickly as~$\varepsilon\downarrow0$. For the velocity derivative, we use that the field acts only on the velocity and depends only on the position. We couple two trajectories with the same noise and the same initial position at time~$s$. We denote their differences by~$\Delta X,\Delta V$ and set
\begin{equation}
 D(r)=\sqrt A|\Delta X_r|+|\Delta V_r|\,.
\end{equation}
The integral equations give
\begin{align}
 D(r)&\le|\Delta V_s|+\int_s^r\big(\sqrt A|\Delta V_a|+A|\Delta X_a|\big)\dd a\notag\\
 &=|\Delta V_s|+\sqrt A\int_s^r D(a)\dd a
 \le e^{\sqrt A(r-s)}|\Delta V_s|\,.
\end{align}
Taking differences in the expectation defining~$b^\varepsilon$, we conclude that
\begin{align}
 \|\nabla_v b^\varepsilon\|_\infty
 &\le \|\nabla_z g\|_\infty e^{T\sqrt A}\,,\\
 \|E-E^\varepsilon\|_\infty\|\nabla_v b^\varepsilon\|_\infty
 &\le C_g\varepsilon\log(e/\varepsilon)
           \exp\big(C_T\sqrt{\log(e/\varepsilon)}\big)
 \xrightarrow[\varepsilon\downarrow0]{}0\,.
\end{align}
Indeed, setting~$a=\log(e/\varepsilon)$ gives~$C_g a\exp(1-a+C_T\sqrt a)\to0$ as~$a\to\infty$.

\smallskip
\noindent\emph{Removing the cutoffs.}
We take~$\psi_s=\chi_R b^\varepsilon(s)$, with~$\chi_R(x,v)=\chi(x/R^2)\chi(v/R)$ as in Lemma~\ref{lem:reference-gaussian-envelope}. We have
\begin{align}
 &(\partial_s+\mathcal L_s)(\chi_R b^\varepsilon)
 -\chi_R(E^s-E^{\varepsilon,s})\cdot\nabla_v b^\varepsilon\notag\\
 &\qquad=b^\varepsilon\mathcal L_s\chi_R
       +2\nu\nabla_v\chi_R\cdot\nabla_v b^\varepsilon\,.
\end{align}
Since~$|v|\le2R$ on the support of~$\nabla_x\chi_R$, the supremum norm of the right-hand side is at most
\begin{equation}
 C\|g\|_\infty\left(\frac{2R}{R^2}+\frac{\|E\|_\infty}R+\frac1{R^2}\right)
 +\frac CR\|\nabla_v b^\varepsilon\|_\infty\,.
\end{equation}
Letting~$R\to\infty$ at fixed~$\varepsilon$ in the identity for the test function, by dominated convergence we obtain
\begin{align}
 &\left|\int g\dd u^t-\int b^\varepsilon(0)\dd u^0
            -\int_0^t\!\!\int b^\varepsilon S^s\dd z\dd s\right|\notag\\
 &\qquad\le t\sup_{s\le t}\|u^s\|_{\mathrm{TV}}
          \|E-E^\varepsilon\|_\infty\|\nabla_v b^\varepsilon\|_\infty
 \xrightarrow[\varepsilon\downarrow0]{}0\,.
\end{align}
Since~$\|b^\varepsilon\|_\infty\le\|g\|_\infty$, this proves
\begin{equation}
 \left|\int g\dd u^t\right|
 \le\|g\|_\infty\left(\|u^0\|_{\mathrm{TV}}+\int_0^t\|S^s\|_1\dd s\right)\,.
\end{equation}
Having taken the limit for fixed~$g$, we may take the supremum over~$\|g\|_\infty\le1$, proving~\textup{(i)}.

\smallskip
\noindent\emph{Representation for a Lipschitz field.}
Assume~\textup{(ii)} and put~$L=\sup_{s\le T}\Lip(E^s)$. The hypothesis of~\textup{(i)} holds with this~$L$. We now identify the limits of the two terms containing~$b^\varepsilon$.
We fix a Brownian path. With~$Y_r=V_{s,r}-\sqrt{2\nu}B_r$, the equations read
\begin{equation}
 \dot X_{s,r}=Y_r+\sqrt{2\nu}B_r\,,\qquad \dot Y_r=E^r(X_{s,r})\,.
\end{equation}
This ordinary differential equation has a globally Lipschitz vector field in~$(X,Y)$ and can be solved in both time directions. Its divergence is zero. For a smooth spatial mollification~$E^\varepsilon$ at scale~$\varepsilon$, Liouville's formula and the translations in velocity therefore give
\begin{equation}
 \det D Z^\varepsilon_{s,t}=1\,,\qquad
 \int g(Z^\varepsilon_{s,t}z)\dd z=\int g(z)\dd z\qquad(g\in C_c(\R^{2\mathsf d}))\,.
\end{equation}
Subtracting the integral equations with the same noise, we obtain, in either time direction,
\begin{align}
 \|Z^\varepsilon_{s,t}-Z_{s,t}\|_\infty
 +\|(Z^\varepsilon_{s,t})^{-1}-Z_{s,t}^{-1}\|_\infty
 &\le 2Te^{(1+L)T}\|E^\varepsilon-E\|_\infty\notag\\
 &\le 2Te^{(1+L)T}L\varepsilon\,.
\end{align}
Thus, the inverse images of~$\supp g$ lie in a common compact set for this path. Passing to the limit proves preservation of Lebesgue measure. In particular,
\begin{equation}
 \int g\,U_{s,t}h\dd z
 =\int h(z)\E[g(Z_{s,t}z)]\dd z\qquad(h\in L^1,\ g\in L^\infty)\,.
\end{equation}

The integral equations and Gronwall's inequality in both time directions also give continuity of the flow and its inverse in~$(s,t,z)$ and in the driving path with the uniform norm. In particular, for a Borel representative of~$S$, the integrand defining~$U_{s,t}S^s$ is jointly measurable and
\begin{equation}
 \int_0^t\!\!\int\E[|S^s(Z_{s,t}^{-1}z)|]\dd z\dd s
 =\int_0^t\|S^s\|_1\dd s<\infty\,.
\end{equation}
Thus,~$s\mapsto U_{s,t}S^s$ is integrable with values in~$L^1$ by Fubini's theorem. Since~$b^\varepsilon(s,z)\to\E[g(Z_{s,t}z)]$ uniformly, the identity obtained by removing the cutoffs gives
\begin{align}
 \int gu^t\dd z
 &=\int u^0(z)\E[g(Z_{0,t}z)]\dd z
   +\int_0^t\!\!\int S^s(z)\E[g(Z_{s,t}z)]\dd z\dd s\notag\\
 &=\int g\left(U_{0,t}u^0+\int_0^t U_{s,t}S^s\dd s\right)\dd z\,.
\end{align}
This proves the representation. We use the forward flow to estimate the weighted~$L^1$ norm and the inverse flow to estimate the weighted~$L^\infty$ norm.

\smallskip
\noindent\emph{The two weighted estimates.}
For fixed terminal~$z=(x,v)$ the inverse trajectory~$(\widehat X_r,\widehat V_r)=Z_{t-r,t}^{-1}z$, $0\le r\le t-s$, satisfies
\begin{align}
 \widehat X_r&=x-\int_0^r\widehat V_a\dd a\,,\\
 \widehat V_r&=v-\int_0^r E^{t-a}(\widehat X_a)\dd a+\sqrt{2\nu}(B_{t-r}-B_t)\,.
\end{align}
The process~$(B_{t-r}-B_t)_{0\le r\le t-s}$ is a Brownian motion in its own filtration. Thus, the inverse trajectory has drift~$-(v,E^{t-r})$ and the same velocity diffusivity.

We set~$\ell_W=\log W$ and~$b_r=(v,E^r)$. We have
\begin{align}
 b_r\cdot\nabla_z\ell_W
 &=q\frac{v\cdot x+E^r\cdot v}{\la z\ra^2}
   +m_0\frac{E^r\cdot v}{\la v\ra^2}\,,\\
 \nabla_v\ell_W&=qv\la z\ra^{-2}+m_0v\la v\ra^{-2}\,,\\
 |\Delta_v\ell_W|+|\nabla_v\ell_W|^2&\le C_{\mathsf d,q,m_0}\,.
\end{align}
For either sign, we consequently obtain
\begin{align}
 \frac{(\pm b_r\cdot\nabla_z+\nu\Delta_v)W^{\pm1}}{W^{\pm1}}
 &=b_r\cdot\nabla_z\ell_W+\nu\big(\pm\Delta_v\ell_W+|\nabla_v\ell_W|^2\big)\notag\\
 &\le C(1+\|E^r\|_\infty)\,.
\end{align}
It\^o's formula up to the first exit from a ball gives nonpositive drift for both
\begin{equation}
 A_{s,r}^{-1}W(Z_{s,r}z)\qquad\text{and}\qquad
 A_{t-r,t}^{-1}W^{-1}(\widehat X_r,\widehat V_r)
\end{equation}
on their respective time intervals. Taking expectations and then letting the radius tend to infinity, we find by Fatou's lemma that
\begin{align}
 \E[W(Z_{s,t}z)]&\le A_{s,t} W(z)\,,&
 \E[W^{-1}(Z_{s,t}^{-1}z)]&\le A_{s,t} W^{-1}(z)\,.
\end{align}
Using volume preservation in the first line below and the inverse trajectory in the second, we obtain
\begin{align}
 \|WU_{s,t}h\|_1
 &\le\int |h(z)|\E[W(Z_{s,t}z)]\dd z\le A_{s,t}\|Wh\|_1\,,\\
 \|WU_{s,t}h\|_\infty
 &\le\|Wh\|_\infty\sup_z W(z)\E[W^{-1}(Z_{s,t}^{-1}z)]
 \le A_{s,t}\|Wh\|_\infty\,.
\end{align}
In the second line, we may change~$h$ on a null set so that~$|h|\le W^{-1}\|Wh\|_\infty$ everywhere, since this leaves~$U_{s,t}h$ unchanged almost everywhere. Applying these bounds to the representation proves~\eqref{eq:reference-weight-generator}.
\end{proof}

\subsection{Weighted derivatives and continuation}\label{ssec:reference-continuation}
Henceforth~$\mathsf d=2,3$ and~$m_0>\mathsf d$. In the estimates for the nonlinear equation, we allow
\begin{equation}
 \rho^t=\int f^t(\cdot,v)\dd v\,,\qquad E^t=\K*\sigma^t\,,\qquad
 \sigma^t=\rho^t\quad\text{or}\quad\sigma^t=\varphi_\varepsilon*\rho^t\,,
\end{equation}
where~$\varphi_\varepsilon$ is a smooth spatial probability density supported in~$B_\varepsilon$. This will allow us to apply the same estimates before and after removing a regularization of the force. For~$W=\la z\ra^qw$, put
\begin{equation}
 M_j(t)=1+\sum_{|\gamma|\le j}\|W\partial_z^\gamma f^t\|_{1,\infty}\,.
\end{equation}
We specify the weight when there is any ambiguity. Since~$|\partial^\gamma W^{\pm1}|\le C_{\gamma,q,m_0} W^{\pm1}$, applying the product rule first to~$Wf$ and then to~$W^{-1}(Wf)$ gives
\begin{equation}
 C^{-1}M_j(t)\le 1+\|Wf^t\|_{W^{j,1}\cap W^{j,\infty}}\le C M_j(t)\,.
\end{equation}

\begin{lemma}[Propagation of weighted derivatives]\label{lem:reference-propagate}
Let~$0\le\nu\le1$ and let~$f$ be a classical probability solution on~$[0,\tau]$, $\tau\le T$, of
\begin{equation}
 P_{\nu,E}f=0\,,\qquad E=\K*\sigma\,,\qquad
 \sigma=\rho\quad\text{or}\quad \sigma=\varphi_\varepsilon*\rho\,.
\end{equation}
Suppose that~$M_4$ for~$W=w$ is bounded there. If~$M_j$ for~$W=\la z\ra^qw$ is bounded on this interval, then
\begin{equation}
 \sup_{t\le\tau}M_j(t)\le C\Big(\mathsf d,m_0,j,q,T,M_j(0),\sup_{t\le\tau}\|E^t\|_\infty\Big)\,.
\end{equation}
The bound is independent of the regularization. For~$j=0$, we have more precisely
\begin{equation}
 M_0(t)\le M_0(0)\exp\left(C_{\mathsf d,q,m_0}\int_0^t(1+\|E^s\|_\infty)\dd s\right)\,.
\end{equation}
\end{lemma}

\begin{proof}
We use the assumed finiteness of the bounds to apply Lemma~\ref{lem:reference-linear} and Gronwall's inequality. We keep track of which initial norms enter the resulting estimates.

\smallskip
\noindent\emph{The field.}
Suppressing the time argument, we have for~$0\le i\le j$,
\begin{align}
 \|D_x^i\sigma\|_1&\le\|D_x^i\rho\|_1\le\|WD_x^i f\|_1\,,\\
 \|D_x^i\sigma\|_\infty&\le\|D_x^i\rho\|_\infty
 \le\|WD_x^i f\|_\infty\int_{\R^{\mathsf d}}\la v\ra^{-m_0}\dd v\,,\\
 \|D_x^i E\|_\infty
 &\le\|\K\|_{L^1(B_1)}\|D_x^i\sigma\|_\infty
    +\|\K\|_{L^\infty(B_1^c)}\|D_x^i\sigma\|_1\le C M_i\,.
\end{align}
Here,~$D_x^i E=\K*D_x^i\sigma$ in distributions. To see continuity of~$E$, truncate the velocity integral at~$R$. Its tail is bounded by
\begin{equation}
 \sup_{t\le\tau}\|wf^t\|_\infty\int_{|v|>R}w^{-1}\dd v
 \le C R^{\mathsf d-m_0}\sup_{t\le\tau}\|wf^t\|_\infty\qquad(R\ge1)\,.
\end{equation}
Thus,~$\rho$ is continuous. In the field integral, the part with~$|x-y|>R$ is bounded by~$R^{1-\mathsf d}$ and the kernel is locally integrable. We thus obtain joint continuity. Applying the derivative bound with~$W=w$ and~$i=1$, we obtain the Lipschitz bound needed in Lemma~\ref{lem:reference-linear}. Its application to~$f$ with~$S=0$ proves the assertion for~$M_0$.

We henceforth take~$j\ge1$. The estimate~$\|D_x E\|_\infty\le C M_1$ alone would give a quadratic bound for the first derivatives of~$f$. To improve it, put
\begin{equation}
 H(y)=|y|^{-\mathsf d}(I-\mathsf d\widehat y\otimes\widehat y)\,,\qquad \widehat y=y/|y|\,.
\end{equation}
Integrating by parts outside~$B_\delta$, for~$\psi\in C_c^\infty(\R^{\mathsf d})$, we obtain
\begin{align}
 -\int_{|y|>\delta}\K_i(y)\partial_j\psi(y)\dd y
 &=\int_{|y|>\delta}H_{ij}(y)\psi(y)\dd y
   +\int_{\mathbb S^{\mathsf d-1}}\omega_i\omega_j\psi(\delta\omega)\dd\omega\,,\\
 \int_{\mathbb S^{\mathsf d-1}}\omega_i\omega_j\dd\omega
 &=\frac{|\mathbb S^{\mathsf d-1}|}{\mathsf d}\delta_{ij}\,,\qquad
 \int_{\mathbb S^{\mathsf d-1}}H_{ij}(\omega)\dd\omega=0\,.
\end{align}
We apply this identity to~$\chi(y/R)\sigma(x-y)$. This is a compactly supported~$C^1$ test function by the bound on~$M_4$ for~$W=w$ and velocity truncation, so the identity follows by smooth approximation. At fixed~$\delta$, the term from the outer cutoff satisfies
\begin{align}
 \int_{R\le|y|\le2R}|\K(y)|\frac{|(\nabla\chi)(y/R)|}{R}\sigma(x-y)\dd y
 &\le C R^{-\mathsf d}\|\sigma\|_1\xrightarrow[R\to\infty]{}0\,.
\end{align}
The other integrals converge by~$\sigma,\nabla\sigma\in L^1$ and boundedness of the kernels off~$B_\delta$. Subtracting~$\sigma(x)$ in the annulus~$\delta<|y|<s$ and letting~$\delta\downarrow0$, we obtain, for~$0<s\le1$,
\begin{align}
 D_xE(x)
 &=\frac{|\mathbb S^{\mathsf d-1}|}{\mathsf d}\sigma(x)I
   +\int_{|y|<s}H(y)(\sigma(x-y)-\sigma(x))\dd y\notag\\
 &\quad+\int_{s\le |y|<1}H(y)\sigma(x-y)\dd y
   +\int_{|y|\ge1}H(y)\sigma(x-y)\dd y\,.
\end{align}
The first integral is absolutely convergent since~$\sigma$ is Lipschitz. More precisely,
\begin{align}
 \|D_x E\|_\infty
 &\le C\left(\|\sigma\|_\infty+\|\nabla\sigma\|_\infty\int_0^s\dd r
 +\|\sigma\|_\infty\int_s^1\frac{\dd r}{r}+\|\sigma\|_1\right)\notag\\
 &\le C\big(\|\sigma\|_1+(1+\log(1/s))\|\sigma\|_\infty
             +s\|\nabla\sigma\|_\infty\big)\,.\label{eq:log-lipschitz-field}
\end{align}

\smallskip
\noindent\emph{Differentiating the equation.}
We write~$\gamma=(\gamma_x,\gamma_v)$ and~$\partial^\gamma=\partial_z^\gamma$. For~$1\le|\gamma|\le j$, the product rule gives
\begin{align}
 P_{\nu,E}\partial^\gamma f
 &=-\sum_{k:\,\gamma_{v_k}>0}\gamma_{v_k}\partial_{x_k}\partial^{\gamma-e_{v_k}}f\notag\\
 &\quad-\sum_{0<\alpha\le\gamma_x}\binom{\gamma_x}{\alpha}
 (\partial_x^\alpha E)\cdot\nabla_v\partial^{\gamma-(\alpha,0)}f\,,
\end{align}
where~$e_{v_k}$ is the phase coordinate vector corresponding to~$v_k$. This identity holds in distributions. The trace at every time is determined by
\begin{equation}
 \int\psi\,\partial^\gamma f^t\dd z=(-1)^{|\gamma|}\int f^t\partial^\gamma\psi\dd z
 \qquad(\psi\in C_c^\infty(\R^{2\mathsf d}))\,.
\end{equation}
In particular, the pairing is continuous in time. For~$h^t=W\partial^\gamma f^t$, we have
\begin{equation}
 \|h^t\|_1=\sup_{\substack{\psi\in C_c^\infty\\\|\psi\|_\infty\le1}}
     |\la h^t,\psi\ra|\,,\qquad
 \|h^t\|_\infty=\sup_{\substack{\psi\in C_c^\infty\\\|\psi\|_1\le1}}
     |\la h^t,\psi\ra|\,.
\end{equation}
Both norms are lower semicontinuous in time, hence~$M_j$ is measurable. We can take jointly measurable representatives by spatial and velocity mollification followed by passage to the limit at Lebesgue points at each time. For measurable sources, the same suprema over countable dense sets of test functions in the unit balls of~$C_0$ and~$L^1$, respectively, give measurable norms. Both sums on the right of the differentiated equation use at most~$|\gamma|$ derivatives of~$f$. Hence, Lemma~\ref{lem:reference-linear}\textup{(ii)} applies also when~$|\gamma|=j$.

With the bound on the field fixed, we write~$C_T$ for constants allowed to depend on the quantities in the statement. Taking~$s=M_1(t)^{-1}$ in~\eqref{eq:log-lipschitz-field} and using the bound for~$M_0$, we obtain
\begin{align}
 \|D_x E^t\|_\infty
 &\le C\big(1+(1+\log M_1(t))M_0(t)+M_1(t)^{-1}M_1(t)\big)\notag\\
 &\le C_T(1+\log M_1(t))\,.
\end{align}
Summing~\eqref{eq:reference-weight-generator} through order one now yields
\begin{align}
 M_1(t)&\le C_T+C_T\int_0^t(1+\|D_x E^s\|_\infty)M_1(s)\dd s\notag\\
 &\le C_T+C_T\int_0^t M_1(s)(1+\log M_1(s))\dd s\eqqcolon Y(t)\,.
\end{align}
Enlarging~$C_T$ to be at least one, we have almost everywhere
\begin{equation}
 \frac{\dd}{\dd t}\log(1+\log Y(t))
 =\frac{Y'(t)}{Y(t)(1+\log Y(t))}\le C_T\,.
\end{equation}
This bounds~$M_1$ on~$[0,\tau]$.

For~$2\le k\le j$, the two sums in the differentiated equation satisfy
\begin{align}
 \sum_{|\gamma|\le k}\|WP_{\nu,E}\partial^\gamma f\|_{1,\infty}
 &\le C_k M_k+C_k\sum_{i=1}^k\|D_x^i E\|_\infty M_{k+1-i}\notag\\
 &\le C_k M_k+C_k\sum_{i=1}^k M_i M_{k+1-i}
 \le C_k' M_{k-1}M_k\,,
\end{align}
since~$\min(i,k+1-i)\le k-1$. Once~$M_{k-1}$ is bounded, \eqref{eq:reference-weight-generator} gives
\begin{equation}
 M_k(t)\le C_T+C_T\int_0^t M_k(s)\dd s\le C_Te^{C_Tt}\,.
\end{equation}
Induction proves the lemma.
\end{proof}

We next recover the derivatives of the field in Assumption~\ref{ass:reference}. The time derivative requires some care. Direct integration of the pointwise estimate on~$f$ would require the finiteness of
\begin{equation}
 \int_{\R^{\mathsf d}} |v|\la v\ra^{-m_0}\dd v
 =|\mathbb S^{\mathsf d-1}|\int_0^\infty r^{\mathsf d}(1+r^2)^{-m_0/2}\dd r\,,
\end{equation}
which holds only for~$m_0>\mathsf d+1$. We use instead the integrability in phase space of the weighted spatial derivatives.

\begin{lemma}[Regularity of the field]\label{lem:reference-current}
Under the assumptions of Lemma~\ref{lem:reference-propagate} with~$W=w$ and~$j=4$, the derivatives~$D_x^i E$, $0\le i\le4$, and~$\partial_t E$ are jointly continuous, with
\begin{equation}
 \|E^t\|_{C_b^4}+\|\partial_t E^t\|_\infty+\|\rho^t\|_{W^{1,\infty}}\le C M_4(t)\,.
\end{equation}
\end{lemma}
\begin{proof}
We set~$J=\int vf\,\dd v$ and~$J_{>R}=\int_{|v|>R}vf\,\dd v$. For~$h\in C_c^\infty(\R^{\mathsf d})$, we have
\begin{align}
 h(x)&=\int_{-\infty}^{x_1}\!\!\cdots\int_{-\infty}^{x_{\mathsf d}}
 (\partial_1\cdots\partial_{\mathsf d}h)(y)\dd y_{\mathsf d}\cdots\dd y_1\,,\\
 \|h\|_\infty&\le\|\partial_1\cdots\partial_{\mathsf d}h\|_1\,.
\end{align}
By density, the last estimate holds on~$W^{\mathsf d,1}$. Applying it componentwise to~$J_{>R}$ and its first derivatives, for~$R\ge1$, we find
\begin{align}
 \|J_{>R}\|_{W^{1,\infty}}+\|J_{>R}\|_{W^{1,1}}
 &\le C\sum_{|\alpha|\le\mathsf d+1}\|\partial_x^\alpha J_{>R}\|_1\notag\\
 &\le C\sum_{|\alpha|\le\mathsf d+1}\int_{|v|>R}|v|\,|\partial_x^\alpha f|\dd x\dd v\notag\\
 &\le CR^{1-m_0}\sum_{|\alpha|\le\mathsf d+1}\|w\partial_x^\alpha f\|_1
 \le CR^{1-m_0}M_4\,.
\end{align}
To estimate the mixed derivative of~$\partial_{x_i}J_{>R}$, we need $\mathsf d+1$ spatial derivatives of~$f$. These are precisely the four derivatives assumed in~\eqref{eq:reference-finite-regularity-data} when $\mathsf d=3$. With~$|v|\le w(v)$, the same calculation gives~$\|J\|_{W^{1,\infty}}+\|J\|_{W^{1,1}}\le C M_4$. The tail estimate and continuity of the integrals over bounded velocity sets give continuity of~$J$.

Testing against~$\psi(t,x)\chi(v/R)$ for~$\psi$ smooth and compactly supported in~$(0,\tau)\times\R^{\mathsf d}$, we obtain
\begin{align}
 \left|\int_0^\tau\!\!\int f\chi(v/R)
   (\partial_t\psi+v\cdot\nabla_x\psi)\dd z\dd t\right|
 &\le C\tau\|\psi\|_\infty\left(\frac{\|E\|_\infty}{R}+\frac1{R^2}\right)\,.
\end{align}
Letting~$R\to\infty$, we obtain~$\partial_t\rho=-\operatorname{div}_x J$. For~$\sigma=\rho$, it follows that
\begin{equation}
 \partial_t E=-\K*\operatorname{div}_x J\,,\qquad D_x^i E=\K*D_x^i\rho\quad(0\le i\le4)\,.
\end{equation}
For~$\sigma=\varphi_\varepsilon*\rho$, we convolve both right-hand sides with~$\varphi_\varepsilon$.

For completeness, all these convolutions can be justified by the same truncation. For~$h=-\operatorname{div}_xJ$ or~$h=D_x^i\rho$, we have~$\|h^t\|_{1,\infty}\le C M_4(t)$, and~$t\mapsto h^t$ is continuous in distributions by continuity of~$J,\rho$. For~$0<\delta<1<R$, put
\begin{equation}
 \K_{\delta,R}(y)=\K(y)(1-\chi(2y/\delta))\chi(y/R)\,.
\end{equation}
The error satisfies
\begin{align}
 \|(\K-\K_{\delta,R})*h^t\|_\infty
 &\le \|h^t\|_\infty\int_{|y|<\delta}|y|^{1-\mathsf d}\dd y
       +R^{1-\mathsf d}\|h^t\|_1\notag\\
 &\le C(\delta+R^{1-\mathsf d})M_4(t)\,.
\end{align}
For the smooth compactly supported kernel, the derivative identities follow by testing, and the convolution is continuous in~$t$ at each~$x$. Its spatial Lipschitz constant is at most~$\|D\K_{\delta,R}\|_\infty\sup_t\|h^t\|_1$, so it is jointly continuous. The error bound, also applied to~$\rho$, proves the identities in distributions and joint continuity of their right-hand sides by uniform convergence. Splitting the kernel at one as in Lemma~\ref{lem:reference-propagate}, we obtain the asserted bounds.
\end{proof}

\Needspace{14\baselineskip}
We next compare two solutions of the nonlinear equation. We shall need uniqueness for a given initial law, but the same argument gives stability with respect to this law. We require a velocity derivative of only one solution and no spatial moment of either.

\begin{lemma}[Weak--strong stability in total variation]\label{lem:reference-tv-stability}
Let~$\mathsf d\in\{2,3\}$, $0\le\nu\le1$, and~$\tau>0$. Let~$f,g$ be distributional solutions in~\eqref{eq:reference-weak-class} on~$[0,\tau]$ with the same diffusivity~$\nu$ and possibly different initial laws. Suppose that
\begin{equation}
 g^t(\dd z)=g(t,x,v)\dd z\quad\text{for a.e. }t\,,\qquad
 g\in L^1\big((0,\tau)\times\R^{\mathsf d}_x\,;W^{1,1}(\R^{\mathsf d}_v)\big)\,.
\end{equation}
We set
\begin{equation}
 A_t(x)=\int_{\R^{\mathsf d}}|\nabla_vg(t,x,v)|\dd v\,,\qquad
 c_g(t)=\|A_t\|_1+|\mathbb S^{\mathsf d-1}|\|A_t\|_\infty\,.
\end{equation}
If~$c_g\in L^1(0,\tau)$, then for every~$0\le t\le\tau$,
\begin{equation}
 \|f^t-g^t\|_{\mathrm{TV}}
 \le \|f^0-g^0\|_{\mathrm{TV}}\exp\left(\int_0^t c_g(s)\dd s\right)\,.
\end{equation}
\end{lemma}

\begin{proof}
We first check the hypotheses on~$E_f$ in Lemma~\ref{lem:reference-linear}\textup{(i)}. We set~$M=\|\rho_f\|_{L^\infty([0,\tau]\times\R^{\mathsf d})}$. We have already seen after~\eqref{eq:reference-weak-class} that~$\|E_f\|_\infty\le|\mathbb S^{\mathsf d-1}|M+1$. To estimate its modulus of continuity, fix~$r=|x-y|\in(0,1/2]$. On~$|x-a|\le2r$, we have~$|y-a|\le3r$, whence
\begin{equation}
 \int_{|x-a|\le2r}\big(|\K(x-a)|+|\K(y-a)|\big)\rho_f^t(a)\dd a
 \le 5|\mathbb S^{\mathsf d-1}|Mr\,.
\end{equation}
On the complement, for~$0\le\theta\le1$,
\begin{align}
 |x+\theta(y-x)-a|&\ge |x-a|-r\ge |x-a|/2\,,\\
 |\K(x-a)-\K(y-a)|&\le Cr|x-a|^{-\mathsf d}\,.
\end{align}
Using the density bound up to radius one and the mass bound beyond, we find
\begin{align}
 |E_f^t(x)-E_f^t(y)|
 &\le CMr+CMr\int_{2r}^1\frac{\dd s}s+Cr
 \le C(1+M)r\log(e/r)\,.
\end{align}
For fixed~$x$, the function~$t\mapsto((\varphi_\varepsilon*\K)*\rho_f^t)(x)$ is continuous by narrow continuity, since~$\varphi_\varepsilon*\K$ is bounded and continuous. These convolutions have the same spatial modulus as~$E_f$, so they are jointly continuous. For~$0<\varepsilon\le1/2$,
\begin{equation}
 \|\varphi_\varepsilon*E_f-E_f\|_\infty
 \le C(1+M)\varepsilon\log(e/\varepsilon)\xrightarrow[\varepsilon\to0]{}0\,.
\end{equation}
Thus,~$E_f$ is jointly continuous as well.

We set~$u^t=f^t-g^t$. Keeping~$E_f$ in the transport operator puts the velocity derivative on~$g$. Indeed, subtracting the two equations and using that the fields are independent of~$v$, we obtain for~$\psi\in C_c^\infty((0,\tau)\times\R^{2\mathsf d})$
\begin{align}
 \langle P_{\nu,E_f}u,\psi\rangle
 &=\int_0^\tau\!\!\int g(E_f-E_g)\cdot\nabla_v\psi\dd z\dd t\notag\\
 &=-\int_0^\tau\!\!\int\psi(E_f-E_g)\cdot\nabla_vg\dd z\dd t\,.
\end{align}
In the last line, we integrated by parts in~$v$ for almost every~$(t,x)$. Thus,
\begin{equation}
 P_{\nu,E_f}u=-(E_f-E_g)\cdot\nabla_vg\eqqcolon S\,,\qquad
 E_f^t-E_g^t=\K*\mu^t\,,\qquad \mu^t=(\pi_x)_\#u^t\,.
\end{equation}
To estimate~$S$, we integrate the kernel against~$A_t$. By Tonelli's theorem, for almost every~$t$,
\begin{align}
 \|S^t\|_1
 &\le\int |E_f^t(x)-E_g^t(x)|A_t(x)\dd x\notag\\
 &\le\int\left(\int\frac{A_t(x)}{|x-y|^{\mathsf d-1}}\dd x\right)\dd|\mu^t|(y)\notag\\
 &\le\left(\|A_t\|_\infty|\mathbb S^{\mathsf d-1}|\int_0^1\dd r+\|A_t\|_1\right)
      \|\mu^t\|_{\mathrm{TV}}\notag\\
 &\le c_g(t)\|u^t\|_{\mathrm{TV}}\le 2c_g(t)\,.
\end{align}
Here, we split at~$|x-y|=1$ and used~$|\mu^t|\le(\pi_x)_\#|u^t|$. In particular,~$S\in L^1((0,\tau)\times\R^{2\mathsf d})$. By narrow continuity, $u\in C([0,\tau],\mathcal D'(\R^{2\mathsf d}))$ and~$t\mapsto\|u^t\|_{\mathrm{TV}}$ is lower semicontinuous as a supremum of continuous pairings. Lemma~\ref{lem:reference-linear}\textup{(i)} and Gronwall's inequality give
\begin{align}
 \|u^t\|_{\mathrm{TV}}
 &\le\|u^0\|_{\mathrm{TV}}+\int_0^t\|S^s\|_1\dd s\notag\\
 &\le\|u^0\|_{\mathrm{TV}}+\int_0^t c_g(s)\|u^s\|_{\mathrm{TV}}\dd s\notag\\
 &\le\|u^0\|_{\mathrm{TV}}\exp\left(\int_0^t c_g(s)\dd s\right)\,.
\end{align}
\end{proof}

\Needspace{15\baselineskip}
We now construct the solution. We keep track of the length of the interval obtained by approximation since we shall restart the equation with no control on the support of the data.

\begin{lemma}[Local existence and continuation]\label{lem:reference-local}
Assume~\eqref{eq:reference-finite-regularity-data} with~$f^\circ$ a probability density. For~$0\le\nu\le1$, there is a unique maximal classical probability solution with~$M_4$ for~$W=w$ bounded on compact time intervals. On every compact interval~$[0,\tau]$ of existence, it is unique among solutions in~\eqref{eq:reference-weak-class} with the same initial data. Its existence time~$T_{\max}$ satisfies
\begin{align}
 T_{\max}&\ge \frac{c_{\mathsf d,m_0}}{1+\|wf^\circ\|_{1,\infty}}\,,\\
 T_{\max}<\infty&\quad\Longrightarrow\quad
 \sup_{0\le t<T_{\max}}\|E_\nu^t\|_\infty=\infty\,.
\end{align}
For any~$j,q$ as in Proposition~\ref{prop:low-dim-reference-regularity}\textup{(ii)}, finiteness of~$M_j(0)$ for~$W=\la z\ra^qw$ implies local boundedness of this~$M_j$ on~$[0,T_{\max})$.
\end{lemma}

\begin{proof}
\emph{Regularization of the data and the force.}
Let~$\zeta$ be a smooth nonnegative probability density supported in the unit phase ball and~$\zeta_n(z)=n^{2\mathsf d}\zeta(nz)$. With~$\chi$ now a cutoff on phase space equal to one on the unit ball and zero outside the ball of radius two, put
\begin{equation}
 c_n=\int\chi(z/n)f^\circ(z)\dd z\,,\qquad
 f_n^\circ=c_n^{-1}\zeta_n*(\chi(\cdot/n)f^\circ)\,,\qquad
 \K_n=\varphi_{1/n}*\K\,.
\end{equation}
We take~$0\le\chi\le1$. Then~$c_n\to1$, and we use only~$n$ such that~$c_n\ge1/2$. Truncation and continuity of translations in~$L^1$ give
\begin{align}
 \|f_n^\circ-f^\circ\|_1
 &\le 2(1-c_n)+\|\zeta_n*f^\circ-f^\circ\|_1\longrightarrow0\,.
\end{align}
For~$|h|\le1$, $W(z)\le C W(z-h)$. Differentiating the truncated datum inside the convolution and using this inequality, we obtain
\begin{align}
 \|W\partial^\gamma f_n^\circ\|_{1,\infty}
 &\le C_\gamma\sum_{\alpha\le\gamma}n^{-|\alpha|}
 \|W\partial^{\gamma-\alpha}f^\circ\|_{1,\infty}\,.
\end{align}
Thus, each initial bound is uniform in~$n$. In particular, the bound through order zero for~$W=w$ uses only~$\|wf^\circ\|_{1,\infty}$.

\smallskip
\noindent\emph{Solution for fixed~$n$.}
The kernel~$\K_n$ and all its derivatives are bounded, as follows by moving derivatives onto the mollifier and splitting~$\K$ at radius one. We write~$L_n=\Lip(\K_n)$. We start with the free process~$Z^0=(X^0,V^0)$ with data of law~$f_n^\circ$ independent of the Brownian motion. Having defined $Z^k$, we solve the following equation with the same inputs
\begin{align}
 E^k(t,x)&=\E[\K_n(x-X_t^k)]\,,\\
 X_t^{k+1}&=X_0+\int_0^t V_s^{k+1}\dd s\,,&
 V_t^{k+1}&=V_0+\int_0^t E^k(s,X_s^{k+1})\dd s+\sqrt{2\nu}B_t\,.
\end{align}
For~$k\ge1$, we set~$d_k(t)=\E[\sup_{s\le t}|Z_s^k-Z_s^{k-1}|]$, with the sum of the two component norms. Comparing the fields at a common point and then at the two trajectories, we obtain
\begin{align}
 \|E^k(s)-E^{k-1}(s)\|_\infty
 &\le L_n\E[|X_s^k-X_s^{k-1}|]\le L_n d_k(s)\,,\\
 d_{k+1}(t)&\le(1+L_n)\int_0^t d_{k+1}(s)\dd s+L_n\int_0^t d_k(s)\dd s\,.
\end{align}
For~$t\le T$, Gronwall's inequality and iteration yield
\begin{align}
 d_{k+1}(t)&\le L_ne^{(1+L_n)T}\int_0^t d_k(s)\dd s\notag\\
 &\le\frac{(L_ne^{(1+L_n)T}t)^k}{k!}(T+T^2/2)\|\K_n\|_\infty\,,
\end{align}
where the last two factors bound~$d_1(T)$ by comparison with the free process. Thus, the paths converge in~$L^1(\Omega,C([0,T],\R^{2\mathsf d}))$ and the fields converge uniformly. Passing to the limit in the integral equations, we obtain the process with field~$E_n^t(x)=\E[\K_n(x-X_t)]$. This works for every finite~$T$.

We denote the flow in this field by~$Z_{s,t}^n$. Volume preservation and independence of the initial phase and noise give the density
\begin{equation}
 f_n^t(z)=\E[f_n^\circ((Z_{0,t}^n)^{-1}z)]\,,\qquad
 E_n^t=\K_n*\rho_n^t\,,\qquad \rho_n^t=\int f_n^t(\cdot,v)\dd v\,.
\end{equation}
We justify the differentiations for this approximation. All spatial derivatives of~$E_n$ are continuous and bounded by the corresponding bounds for~$\K_n$. Differentiating the inverse integral equations, we obtain the bound $e^{(1+L_n)T}$ for the first variation. For the variation of order~$i\ge2$, the terms other than the linear one are sums of products of the form
\begin{equation}
 D_x^a E_n[D_z^{i_1}\widehat X,\ldots,D_z^{i_a}\widehat X]\,,
 \qquad a\ge2\,,\quad i_1+\cdots+i_a=i\,,\quad i_b\ge1\,.
\end{equation}
Each~$i_b<i$, so induction and Gronwall's inequality bound every variation independently of the Brownian path for fixed~$n,T$. The chain rule therefore gives
\begin{equation}
 |\partial^\gamma f_n^t|\le C_{n,T,\gamma}\,
 U_{0,t}^n\left(\sum_{|\alpha|\le|\gamma|}|\partial^\alpha f_n^\circ|\right)\,,
\end{equation}
where~$U^n$ is the operator of Lemma~\ref{lem:reference-linear} for~$E_n$. Its two weighted estimates give finite bounds for each~$M_j$ at fixed~$n$. These phase derivatives are continuous by continuous dependence of the inverse trajectories and their variations and dominated convergence. It\^o's formula for compactly supported test functions gives~$P_{\nu,E_n}f_n=0$ in distributions. Since the equation expresses~$\partial_t f_n$ as a continuous function, it holds classically.

\smallskip
\noindent\emph{An interval independent of~$n$ and~$\nu$.}
Here, we take~$W=w$ and write~$M_{j,n}$ for the norms of~$f_n$. The split of the kernel at one gives~$\|E_n^t\|_\infty\le C M_{0,n}(t)$. By Lemma~\ref{lem:reference-propagate},
\begin{align}
 M_{0,n}(t)&\le M_{0,n}(0)\exp\left(C\int_0^t M_{0,n}(s)\dd s\right)\eqqcolon Y_n(t)\,,\\
 Y_n'(t)&=C M_{0,n}(t)Y_n(t)\le C Y_n(t)^2\,,\\
 Y_n(t)^{-1}&\ge M_{0,n}(0)^{-1}-Ct\,.
\end{align}
We choose~$D=C_{\mathsf d,m_0}(1+\|wf^\circ\|_{1,\infty})\ge\sup_n M_{0,n}(0)$. Thus, for~$T_*=(2CD)^{-1}$,
\begin{equation}
 \sup_n\sup_{t\le T_*}M_{0,n}(t)\le 2D\,,\qquad
 \sup_n\sup_{t\le T_*}\|E_n^t\|_\infty\le 2CD\,.
\end{equation}
Lemma~\ref{lem:reference-propagate} now bounds~$M_{4,n}$ on this same interval uniformly in~$n$. Applying it with~$W=\la z\ra^qw$, we obtain the uniform bound at each additional order~$j$ assumed initially.

\smallskip
\noindent\emph{Passage to the Coulomb force.}
We fix~$\nu$. On each phase ball~$B_{R+1}$, the equation and the preceding bounds give
\begin{align}
 \sum_{|\gamma|\le2}\|\partial_t\partial^\gamma f_n^t\|_{L^\infty(B_{R+1})}
 &\le C\big(1+R+\|E_n^t\|_{C_b^2}\big)M_{4,n}(t)\le C_R\,.
\end{align}
For~$|\gamma|=2$, we write~$g_n=\partial^\gamma f_n$ and take any coordinate direction~$e$. For~$0<h\le1$, Taylor's formula gives
\begin{align}
 \left|\partial_e g_n^t(z)-\frac{g_n^t(z+he)-g_n^t(z)}{h}\right|
 &\le \tfrac12h\|D_z^2g_n^t\|_\infty\,,\\
 \|\partial_e g_n^t-\partial_e g_n^s\|_{L^\infty(B_R)}
 &\le C_R\left(h+\frac{|t-s|}{h}\right)\,.
\end{align}
We take~$h=|t-s|^{1/2}$ for~$0<|t-s|\le1$. The spatial Lipschitz bounds through order three and the Arzel\`a--Ascoli theorem give, along a common subsequence,
\begin{equation}
 \partial^\gamma f_n\longrightarrow\partial^\gamma f
 \quad\text{locally uniformly on }[0,T_*]\times\R^{2\mathsf d}\qquad(|\gamma|\le3)\,.
\end{equation}
In particular,~$f\ge0$, and~$f^0=f^\circ$ by the initial~$L^1$ convergence.

We check that no mass escapes to infinity. For the process of law~$f_n^t$, we have
\begin{align}
 &\Pp(|X_t|>2R\ \text{or}\ |V_t|>R)\notag\\
 &\quad\le\Pp(|X_0|>R)+\Pp\left(\int_0^t|V_s|\dd s>R\right)+\Pp(|V_t|>R)\notag\\
 &\quad\le\int_{|x|>R}f_n^\circ\dd z
        +\frac1R\int_0^{T_*}\E[|V_s|]\dd s+\frac{\E[|V_t|^{m_0}]}{R^{m_0}}\notag\\
 &\quad\le\int_{|x|>R}f_n^\circ\dd z+2D(T_*/R+R^{-m_0})\,.
\end{align}
The first term tends to zero uniformly in~$n$ by~$L^1$ convergence. Integrating over~$\{|x|\le2R,\ |v|\le R\}$, letting~$n\to\infty$ and then~$R\to\infty$, we obtain~$\int f^t=1$ for every~$t$.

For~$|\gamma|\le j$ and any of the weights under consideration, the uniform bounds give at each time, for~$\psi\in C_c^\infty$,
\begin{align}
 |\la W\partial^\gamma f^t,\psi\ra|
 &=\lim_{n\to\infty}\left|\int f_n^t(-1)^{|\gamma|}\partial^\gamma(W\psi)\dd z\right|\notag\\
 &\le\min\big(C_1\|\psi\|_\infty,C_\infty\|\psi\|_1\big)\,.
\end{align}
The second bound represents the distribution by an~$L^\infty$ function. Taking the supremum over test functions bounded by one on each ball and then exhausting phase space, we obtain its~$L^1$ bound from the first inequality.

The velocity tail estimate in Lemma~\ref{lem:reference-propagate} now gives~$\rho_n\to\rho$ locally uniformly. To see convergence of the fields, let~$\sigma_n=\varphi_{1/n}*\rho_n$. For~$|x|\le R$,
\begin{align}
 |\sigma_n^t(x)-\rho^t(x)|
 &\le\|\rho_n^t-\rho^t\|_{L^\infty(B_{R+1})}
    +\sup_{|y|\le1/n}|\rho^t(x-y)-\rho^t(x)|\,,\\
 |E_n^t(x)-(\K*\rho^t)(x)|
 &\le\|\K\|_{L^1(B_A)}\|\sigma_n^t-\rho^t\|_{L^\infty(B_{R+A})}
   +2A^{1-\mathsf d}\qquad(A\ge1)\,.
\end{align}
Let~$n\to\infty$ and then~$A\to\infty$. The convergence is uniform in~$t\le T_*$. Thus, on compact sets
\begin{equation}
 \partial_t f_n=-v\cdot\nabla_x f_n-E_n\cdot\nabla_v f_n+\nu\Delta_v f_n
 \longrightarrow -v\cdot\nabla_x f-(\K*\rho)\cdot\nabla_v f+\nu\Delta_v f
\end{equation}
uniformly. Integration in time proves that~$f$ is a classical solution.

\smallskip
\noindent\emph{Uniqueness.}
We denote the classical solution on~$[0,\tau]$ by~$g$ and let~$f$ be a distributional solution in~\eqref{eq:reference-weak-class} with the same initial law. We verify the hypotheses of Lemma~\ref{lem:reference-tv-stability} for~$g$. For~$W=w$, we have~$\sup_{t\le\tau}M_4(t)<\infty$, so
\begin{equation}
 \|\rho_g^t\|_\infty\le\|wg^t\|_\infty\int w^{-1}\dd v\le C_\tau\,.
\end{equation}
Since~$g^s$ and~$g^t$ are probability densities and~$\min(g^s,g^t)\le g^t$, we obtain by dominated convergence
\begin{equation}
 \|g^s-g^t\|_1=2-2\int\min(g^s,g^t)\dd z\xrightarrow[s\to t]{}0\,.
\end{equation}
Thus,~$g$ belongs to~\eqref{eq:reference-weak-class}. With~$A_t$ as in Lemma~\ref{lem:reference-tv-stability},
\begin{align}
 \|A_t\|_1&=\|\nabla_v g^t\|_1\le M_4(t)\,,\\
 \|A_t\|_\infty&\le\|w\nabla_v g^t\|_\infty\int\la v\ra^{-m_0}\dd v
 \le C_{\mathsf d,m_0}M_4(t)\,,
\end{align}
where we used~$m_0>\mathsf d$. In particular,~$c_g\in L^1(0,\tau)$, and the lemma yields
\begin{equation}
 \|f^t-g^t\|_{\mathrm{TV}}\le
 \|f^0-g^0\|_{\mathrm{TV}}\exp\left(\int_0^t c_g(s)\dd s\right)=0
 \qquad(0\le t\le\tau)\,.
\end{equation}

\smallskip
\noindent\emph{Continuation.}
By uniqueness, the solutions obtained by restarting at interior times agree on their common intervals. We denote the maximal solution again by~$f$.
If~$T_{\max}<\infty$ and the field remains bounded, we obtain by Lemma~\ref{lem:reference-propagate}
\begin{equation}
 D_*=\sup_{t<T_{\max}}\big(1+\|wf^t\|_{1,\infty}\big)<\infty\,.
\end{equation}
Restart at any~$s<T_{\max}$ with~$T_{\max}-s<c_{\mathsf d,m_0}/D_*$. The local construction extends the solution beyond~$T_{\max}$, a contradiction. Finally, on a compact subinterval starting at zero the same positive lower bound for the length of each restart allows us to propagate any of the additional initial bounds in finitely many steps.
\end{proof}

\begin{remark}[Uniqueness for bounded spatial density]\label{rem:reference-loeper}
Lemma~\ref{lem:reference-tv-stability} requires a velocity derivative of only one solution. When~$\mathsf d=3$ and~$\nu=0$, Loeper~\cite[Theorem~1.2 and Remark~1.3]{LoeperVP} proves uniqueness for two weak solutions with the same initial law and bounded spatial densities. He assumes no derivative bounds on either solution and requires neither moment bounds nor finite energy.
\end{remark}

\subsection{A field bound uniform in the diffusivity}\label{ssec:reference-global}

In the plane, it will suffice to integrate~$\|E_\nu^s\|_\infty$ in time. In three dimensions, we first estimate the integral of the field \emph{along} a characteristic. Two paths enter this estimate. We fix the path driving the characteristic at which we evaluate the field. We average over the paths of the characteristics generating that field.

We use the decomposition into three regions of Schaeffer~\cite{Schaeffer1991} in the form used by Pallard~\cite{Pallard2012} and Rege~\cite[Proposition~3.3, (3.36)--(3.37)]{Rege2023}. Here, the velocity threshold depends on both paths. For uniform estimates on the spatial density by probabilistic methods, see also Pulvirenti and Simeoni~\cite{PulvirentiSimeoni}. We give the argument for the normalization~\eqref{eq:coulomb} and the data in~\eqref{eq:reference-finite-regularity-data}.

We fix~$0<\tau\le T$, $\tau<T_{\max}$, and omit the subscript~$\nu$ on~$f,\rho,E$ in dimension three. We write
\begin{equation}
 H=1+\sup_{s\le\tau}\|E^s\|_\infty\,,\qquad
 \|b\|=\sup_{s\le T}|b_s|\quad\text{for }b\in C([0,T],\R^3)\,.
\end{equation}
For each such~$b$ with~$b_0=0$, let~$Z_s^b=(X_s^b,V_s^b)$ be given by
\begin{equation}\label{eq:reference-path-flow}
 X_s^b(z)=x+\int_0^s V_r^b(z)\dd r\,,\qquad
 V_s^b(z)=v+\int_0^s E^r(X_r^b(z))\dd r+b_s\,,\qquad z=(x,v)\,.
\end{equation}
The local bounds give~$H<\infty$ and a spatially Lipschitz field on~$[0,\tau]$. Neither bound will enter the constants. The field in~\eqref{eq:reference-path-flow} is the same for all~$b$.

How much do we need to gain over the bound~$\tau H$ for the integral of the field along a characteristic? Suppose that for some~$\theta\ge0$ and every continuous~$h$ starting at zero we have
\begin{equation}
 \sup_{z_*\in\R^6}\int_0^\tau |E^s(X_s^h(z_*))|\dd s
 \le C_T(H^\theta+\|h\|^{4/3})\,.
\end{equation}
The supremum allows us to take~$z_*=(x^\circ,v^\circ)=(Z_t^h)^{-1}(x,v)$ for any~$t\le\tau$. By~\eqref{eq:reference-path-flow},
\begin{equation}
 |v-v^\circ|\le\|h\|+\int_0^t|E^s(X_s^h(z_*))|\dd s
 \le C_T'(H^\theta+\|h\|^{4/3})\,.
\end{equation}
As we show in Lemma~\ref{lem:reference-global}, integrating the resulting bound on~$f^\circ(z_*)$ in~$v$, averaging in~$h=\sqrt{2\nu}B$ and applying~\eqref{eq:reference-partial-field} below with~$g=\rho^t$ gives
\begin{align}
 \sup_{t\le\tau}\|\rho^t\|_\infty
 &\le C_T\E\big[(1+H^\theta+\|h\|^{4/3})^3\big]\le C_T'H^{3\theta}\,,\\
 H&\le1+C_T\left(\sup_{t\le\tau}\|\rho^t\|_\infty\right)^{4/9}
 \le1+C_T'H^{4\theta/3}\,.
\end{align}
Thus, any~$\theta<3/4$ suffices to bound~$H$ independently of~$\tau$ and~$\nu$. We shall obtain~$\theta=2/3$, for which~$4\theta/3=8/9$.

\begin{lemma}[The field along a characteristic]\label{lem:reference-path-field}
Let~$\mathsf d=3$, $0\le\nu\le1$ and let~$f$ be the solution of Lemma~\ref{lem:reference-local} for a probability density~$f^\circ$ satisfying~\eqref{eq:reference-finite-regularity-data}. We fix~$0<\tau\le T$ with~$\tau<T_{\max}$ and put~$H=1+\sup_{s\le\tau}\|E^s\|_\infty$. Then for every~$h\in C([0,T],\R^3)$ with~$h_0=0$,
\begin{equation}\label{eq:reference-path-integral}
 \sup_{z_*\in\R^6}\int_0^\tau |E^s(X_s^h(z_*))|\dd s
 \le C_T\big(H^{2/3}+\|h\|^{4/3}\big)\,,
\end{equation}
where~$C_T$ depends only on~$T,m_0$ and~$\|wf^\circ\|_{1,\infty}$. In particular, it is independent of~$\nu,\tau,h$ and~$H$.
\end{lemma}

\begin{proof}
Let~$\E_b$ denote integration with respect to the law of~$b=\sqrt{2\nu}B$, which for~$\nu=0$ is concentrated at the zero path. We set~$f_b^s=f^\circ\circ(Z_s^b)^{-1}$. By Lemma~\ref{lem:reference-linear}\textup{(ii)} and volume preservation,
\begin{subequations}\label{eq:reference-path-law}
\begin{align}
 f^s(x,v)&=\E_b[f_b^s(x,v)]\,,\qquad
 0\le f_b^s(x,v)\le\|f^\circ\|_\infty\,,\\
 \int\psi f^s\dd z
 &=\E_b\int\psi(Z_s^b(z))f^\circ(z)\dd z
 \qquad(\psi\ge0\text{ Borel})\,.
\end{align}
\end{subequations}
We use the continuous representative of~$f^\circ$ given by~\eqref{eq:reference-finite-regularity-data}. The first equality holds everywhere by continuity of the inverse flow and dominated convergence.

\smallskip
\noindent\emph{Energy and spatial integrability.}
We first obtain estimates for~$f^s$ after averaging over~$b$. We take the initial phase with density~$f^\circ$ independently of~$b$ and denote the resulting process by~$(X_t,V_t)$. Its law at time~$t$ has density~$f^t$ by~\eqref{eq:reference-path-law}. With~$J=\int vf\,\dd v$, we obtain by It\^o's formula
\begin{align}
 \dd\left(\tfrac12|V_t|^2\right)
 &=V_t\cdot E^t(X_t)\dd t+3\nu\dd t+\sqrt{2\nu}V_t\cdot\dd B_t\,,\\
 \frac12\int |v|^2(f^t-f^\circ)\dd z
 &=\int_0^t\!\!\int E^s\cdot J^s\dd x\dd s+3\nu t\,.
\end{align}
The stochastic integral has mean zero since~$\int_0^\tau\E[|V_s|^2]\dd s\le\tau\sup_{s\le\tau}\|wf^s\|_1<\infty$. For the potential energy, take an independent copy~$(X'_t,V'_t)$ and put~$g_\delta(x)=(|x|^2+\delta^2)^{-1/2}$. Since~$X_t-X'_t$ is differentiable, symmetry gives
\begin{align}
 \frac12\E\big[g_\delta(X_t-X'_t)-g_\delta(X_0-X'_0)\big]
 &=\frac12\int_0^t\E[\nabla g_\delta(X_s-X'_s)\cdot(V_s-V'_s)]\dd s\notag\\
 &=\int_0^t\!\!\int(\nabla g_\delta*\rho^s)\cdot J^s\dd x\dd s\,.
\end{align}
For~$a=1,2$,
\begin{equation}
 \sup_x\int |x-y|^{-a}\rho^s(y)\dd y
 \le\frac{4\pi}{3-a}\|\rho^s\|_\infty+1\,.
\end{equation}
Thus,~$g_\delta\le|\cdot|^{-1}$, $|\nabla g_\delta|\le|\cdot|^{-2}$ and the local bounds on~$\rho,J$ justify passage to the limit by dominated convergence. Since~$\nabla g_\delta\to-\K$ away from zero, the field terms cancel. We obtain
\begin{align}
 &\frac12\int |v|^2f^t\dd z+\frac12\iint\frac{\rho^t(x)\rho^t(y)}{|x-y|}\dd x\dd y\notag\\
 &\qquad=\frac12\int |v|^2f^\circ\dd z
 +\frac12\iint\frac{\rho^\circ(x)\rho^\circ(y)}{|x-y|}\dd x\dd y+3\nu t
 \le C_T\,.
\end{align}
Indeed, the initial kinetic and potential energies are bounded since
\begin{align}
 \int |v|^2 f^\circ\dd z&\le\|wf^\circ\|_1\,,\qquad
 \|\rho^\circ\|_\infty\le\|wf^\circ\|_\infty\int w^{-1}\dd v\,,\\
 \iint\frac{\rho^\circ(x)\rho^\circ(y)}{|x-y|}\dd x\dd y&\le2\pi\|\rho^\circ\|_\infty+1\,.
\end{align}
By the repulsive sign, $\sup_{s\le\tau}\int |v|^2f^s\dd z\le C_T$. For fixed~$s$, set~$m_2(s,x)=\int |v|^2f^s(x,v)\dd v$, finite for a.e.~$x$. Splitting at~$|v|=r$, we obtain
\begin{align}
 \rho^s(x)&\le\tfrac{4\pi}3 r^3\|f^\circ\|_\infty+r^{-2}m_2(s,x)\,,\\
 (\rho^s(x))^{5/3}&\le C\|f^\circ\|_\infty^{2/3}m_2(s,x)\,,\qquad
 \sup_{s\le\tau}\|\rho^s\|_{5/3}\le C_T\,.
\end{align}
Here,~$r^5=m_2(s,x)/\|f^\circ\|_\infty$ when~$m_2(s,x)>0$, and we let~$r\downarrow0$ otherwise.

We record the resulting field estimate for any portion~$0\le g\le\rho^s$ of the density. For~$a>0$, H\"older's inequality outside~$B_a$ gives
\begin{align}
 \big\||\cdot|^{-2}*g\big\|_\infty
 &\le 4\pi a\|g\|_\infty
     +\left(4\pi\int_a^\infty r^{-3}\dd r\right)^{2/5}\|g\|_{5/3}\notag\\
 &\le C\|g\|_\infty^{4/9}\|g\|_{5/3}^{5/9}
 \le C_T\|g\|_\infty^{4/9}\,.\label{eq:reference-partial-field}
\end{align}
In the second line, we take~$a=(\|g\|_{5/3}/\|g\|_\infty)^{5/9}$ if~$g\ne0$.

\smallskip
\noindent\emph{The time intervals and the moment of order~$5/2$.}
We set~$R=H^{1/2}\ge1$. We divide~$[0,\tau]$ into at most~$1+TR$ deterministic intervals of length at most~$R^{-1}$. On each such interval~$I$, we obtain from~\eqref{eq:reference-path-flow}
\begin{equation}\label{eq:reference-path-increment}
 \sup_{r,s\in I}|V_s^b(z)-V_r^b(z)|\le H/R+2\|b\|=R+2\|b\|\,.
\end{equation}
The same~$R$ bounds, up to a constant, the moment of order~$5/2$. Indeed, for~$s\le\tau$,
\begin{align}
 |V_s^b(z)|&\le |v|+TH+\|b\|\,,\\
 |V_s^b(z)|^{5/2}
 &\le (2TH)^{1/2}|V_s^b(z)|^2+2^{5/2}(|v|+\|b\|)^{5/2}\,.
\end{align}
The first term suffices for~$|V_s^b(z)|\le2TH$. Otherwise~$|V_s^b(z)|\le2(|v|+\|b\|)$. For~$p>1$, Doob's maximal inequality gives
\begin{equation}
 \E_b[\|b\|^p]\le 2^{p/2}\left(\frac p{p-1}\right)^p\E[|B_T|^p]\le C_{p,T}\,.
\end{equation}
Integrating against~$f^\circ$, averaging in~$b$ and using~\eqref{eq:reference-path-law}, we obtain
\begin{align}
 \int |v|^{5/2}f^s\dd z
 &\le (2TH)^{1/2}\int |v|^2f^s\dd z
     +C\int |v|^{5/2}f^\circ\dd z+C\E_b[\|b\|^{5/2}]\notag\\
 &\le C_T R\,.\label{eq:reference-half-moment}
\end{align}
The factor~$R$ in~\eqref{eq:reference-half-moment} accounts for the choice of time scale. On each interval, the drift changes each velocity by at most~$R$. We will choose the spatial cutoff so that the moment in~\eqref{eq:reference-half-moment} enters divided by~$R$.

\smallskip
\noindent\emph{Decomposition of the integral along a characteristic.}
We fix~$h$ and~$z_*$ as in the statement and write~$(X_*(s),V_*(s))=Z_s^h(z_*)$. By~\eqref{eq:reference-path-law},
\begin{align}
 \int_0^\tau|E^s(X_*(s))|\dd s
 &\le\int_0^\tau\!\!\int\frac{\rho^s(x)}{|x-X_*(s)|^2}\dd x\dd s\notag\\
 &=\int_0^\tau\E_b\left[\iint
        \frac{f_b^s(x,v)}{|x-X_*(s)|^2}\dd x\dd v\right]\dd s\,.
 \label{eq:reference-observed}
\end{align}
The field~$E$ is deterministic. For each fixed~$h$, we integrate in~$b$ against the law of~$\sqrt{2\nu}B$. We will integrate in~$h$ only in the proof of Lemma~\ref{lem:reference-global}.

\Needspace{12\baselineskip}
We first separate the velocities for which either the absolute or the relative speed is small. For the other velocities, we distinguish according to the distance to~$X_*(s)$. For each~$b$, put
\begin{equation}
 P_b=8(R+2\|b\|+2\|h\|)\,,\qquad
 \Lambda_s(v)=\frac{R}{(1+|v|^{5/2})|v-V_*(s)|}\quad(v\ne V_*(s))\,,
\end{equation}
and decompose phase space into
\begin{align}
 \mathcal G_s^b&=\{(x,v):\min(|v|,|v-V_*(s)|)<P_b\}\,,\\
 \mathcal B_s^b&=\{(x,v)\notin\mathcal G_s^b:|x-X_*(s)|\le\Lambda_s(v)\}\,,\\
 \mathcal U_s^b&=(\mathcal G_s^b\cup\mathcal B_s^b)^c\,.
\end{align}
The threshold~$P_b$ can depend on the whole paths~$b,h$ because it enters only in the decomposition of the nonnegative integral~\eqref{eq:reference-observed}. All three sets are measurable by continuity of the flows in their arguments.

\smallskip
\noindent\emph{Small absolute or relative speed.}
On~$\mathcal G_s^b$, we first average the restricted spatial densities. Indeed, the two velocity balls have total volume at most~$8\pi P_b^3/3$, so
\begin{align}
 0\le g_s(x)&\coloneqq\E_b\left[\int\1_{\mathcal G_s^b}(x,v)f_b^s(x,v)\dd v\right]
 \le\E_b\left[\int f_b^s(x,v)\dd v\right]=\rho^s(x)\,,\\
 \|g_s\|_\infty&\le\tfrac{8\pi}3\|f^\circ\|_\infty\E_b[P_b^3]\le C_T(R^3+\|h\|^3)\,.
\end{align}
The bound~$g_s\le\rho^s$ allows us to use the energy estimate for~$f$ even though the restriction depends on~$b$. By~\eqref{eq:reference-partial-field}, the contribution to~\eqref{eq:reference-observed} is bounded by
\begin{equation}
 \int_0^\tau (|\cdot|^{-2}*g_s)(X_*(s))\dd s
 \le C_T\int_0^\tau\|g_s\|_\infty^{4/9}\dd s
 \le C_T'(R^{4/3}+\|h\|^{4/3})\,.
\end{equation}

\smallskip
\noindent\emph{Small separation at the remaining velocities.}
On~$\mathcal B_s^b$, we integrate in~$x$ first,
\begin{align}
 \iint_{\mathcal B_s^b}\frac{f_b^s(x,v)}{|x-X_*(s)|^2}\dd x\dd v
 &\le4\pi\|f^\circ\|_\infty\int_{|v-V_*(s)|\ge P_b}\Lambda_s(v)\dd v\notag\\
 &\le C R\sup_{\xi\in\R^3}\int\frac{\dd v}{(1+|v|^{5/2})|v-\xi|}\,.
\end{align}
The last integral is bounded uniformly in~$\xi$. In fact,
\begin{align}
 \int_{|v-\xi|<1}\frac{\dd v}{|v-\xi|}&=2\pi\,,\\
 \int_{|v-\xi|\ge1}\frac{\dd v}{(1+|v|^{5/2})|v-\xi|}
 &\le\left(\int_{\R^3}\frac{\dd v}{(1+|v|^{5/2})^{4/3}}\right)^{3/4}
 \left(4\pi\int_1^\infty r^{-2}\dd r\right)^{1/4}<\infty\,,
\end{align}
since~$(5/2)(4/3)>3$. Averaging and integrating over~$[0,\tau]$ therefore costs at most~$C_T R$.

\smallskip
\noindent\emph{The remaining trajectories.}
Let~$I=[a,c]$ be one of the intervals in~\eqref{eq:reference-path-increment}. For fixed~$z,b$, write
\begin{equation}
 Y(s)=X_s^b(z)-X_*(s)\,,\qquad
 S(z,b)=\{s\in I:Z_s^b(z)\in\mathcal U_s^b\}\,.
\end{equation}
Changing variables by the flow for each~$s$ and using Tonelli's theorem, we obtain
\begin{align}
 \int_I\E_b\left[\iint_{\mathcal U_s^b}
     \frac{f_b^s(x,v)}{|x-X_*(s)|^2}\dd x\dd v\right]\dd s
 &=\E_b\left[\int f^\circ(z)
       \int_{S(z,b)}\frac{\dd s}{|Y(s)|^2}\dd z\right]\,.
\end{align}
We estimate the inner time integral by projecting~$Y$ onto the direction of the relative velocity at the left endpoint. Although the velocities need only be continuous, the positions are continuously differentiable.

Suppose that~$S(z,b)\ne\varnothing$. We set~$\omega=V_a^b(z)$ and~$u=\dot Y(a)=\omega-V_*(a)$. On all of~$I$, by~\eqref{eq:reference-path-increment},
\begin{equation}
 |V_s^b(z)-\omega|\le P_b/8\,,\qquad
 |\dot Y(s)-u|\le P_b/4\,.
\end{equation}
At any~$s_1\in S(z,b)$, both~$|V_{s_1}^b(z)|$ and~$|\dot Y(s_1)|$ are at least~$P_b$. Consequently,
\begin{align}
 |\omega|&\ge 7P_b/8\,,& |u|&\ge3P_b/4\,,\\
 |V_s^b(z)|&\le |\omega|+P_b/8\le 8|\omega|/7\,,&
 |\dot Y(s)-u|&\le |u|/3\qquad(s\in I)\,.
\end{align}
For~$p(s)=Y(s)\cdot u/|u|$, we thus have on~$I$
\begin{equation}
 |Y(s)|\ge|p(s)|\,,\qquad
 p'(s)\ge |u|-|\dot Y(s)-u|\ge 2|u|/3\,.
\end{equation}
On~$S(z,b)$, we have in addition, since~$|\dot Y(s)|\le4|u|/3$,
\begin{align}
 |Y(s)|&>\frac{R}{(1+|V_s^b(z)|^{5/2})|\dot Y(s)|}
 \ge c_0\frac{R}{(1+|\omega|^{5/2})|u|}\eqqcolon\lambda\,,
\end{align}
where~$c_0=\frac34(\frac78)^{5/2}$. Enlarging the time domain to~$I$ after using both bounds, and changing variables~$r=p(s)$, we find
\begin{align}
 \int_{S(z,b)}\frac{\dd s}{|Y(s)|^2}
 &\le\int_I\frac1{\max\{\lambda,|p(s)|\}^2}\dd s\notag\\
 &\le\frac{3}{2|u|}\int_\R\frac1{\max\{\lambda,|r|\}^2}\dd r\notag\\
 &=\frac{3}{|u|}\left(\frac1\lambda+\int_\lambda^\infty\frac{\dd r}{r^2}\right)
 =\frac{6(1+|V_a^b(z)|^{5/2})}{c_0R}\,.
\end{align}
This last bound holds also for~$S(z,b)=\varnothing$. The change of variables requires neither that~$S(z,b)$ be an interval nor that~$p$ vanish on~$I$.

The endpoint~$a$ is independent of~$z,b$. We can therefore use the moment bound for the averaged solution at this time. By~\eqref{eq:reference-path-law} and~\eqref{eq:reference-half-moment},
\begin{align}
 \E_b\left[\int f^\circ(z)\int_{S(z,b)}\frac{\dd s}{|Y(s)|^2}\dd z\right]
 &\le\frac C R\E_b\left[\int(1+|V_a^b(z)|^{5/2})f^\circ(z)\dd z\right]\notag\\
 &=\frac C R\int(1+|v|^{5/2})f^a\dd z\le C_T\,.
\end{align}
Summing over the intervals and adding the other two contributions to~\eqref{eq:reference-observed} yields
\begin{align}
 \int_0^\tau|E^s(X_*(s))|\dd s
 &\le C_T\big(R^{4/3}+\|h\|^{4/3}+R+1+TR\big)\notag\\
 &\le C_T'\big(H^{2/3}+\|h\|^{4/3}\big)\,.
\end{align}
The right-hand side is independent of~$z_*$, proving~\eqref{eq:reference-path-integral}.
\end{proof}

\begin{lemma}[Global existence and the uniform field bound]\label{lem:reference-global}
Let~$\mathsf d=2,3$ and let the probability density~$f^\circ$ satisfy~\eqref{eq:reference-finite-regularity-data}. For each~$\nu\in[0,1]$, the solution of Lemma~\ref{lem:reference-local} is global, and for every~$T>0$,
\begin{equation}
 \sup_{\substack{0\le\nu\le1\\0\le t\le T}}
 \big(\|\rho_\nu^t\|_\infty+\|E_\nu^t\|_\infty\big)
 \le C\big(\mathsf d,m_0,T,\|wf^\circ\|_{1,\infty}\big)\,.
\end{equation}
\end{lemma}
\begin{proof}
We fix~$\nu\in[0,1]$ and~$0<\tau\le T$ with~$\tau<T_{\max}$. We estimate the initial velocity of the characteristic ending at~$(x,v)$ at time~$t\le\tau$. In both dimensions, we obtain a bound on the spatial density by integration in~$v$.

\smallskip
\noindent\emph{Three dimensions.}
With the notation of Lemma~\ref{lem:reference-path-field}, we fix a continuous path $h$ starting at zero. We shall use \eqref{eq:reference-path-integral} at the initial phase
\begin{equation}
 (x^\circ,v^\circ)=(Z_t^h)^{-1}(x,v)\,.
\end{equation}
Although this phase depends on~$h$, the estimate holds for every~$h$ uniformly in the initial phase. Thus,
\begin{align}
 |v-v^\circ|&\le\|h\|+\int_0^t|E^s(X_s^h(x^\circ,v^\circ))|\dd s\notag\\
 &\le C_T(H^{2/3}+\|h\|^{4/3})\eqqcolon D_h\,,\\
 f_h^t(x,v)&=f^\circ(x^\circ,v^\circ)
 \le\|wf^\circ\|_\infty\la(|v|-D_h)_+\ra^{-m_0}\,.
\end{align}
Here,~$H\ge1$ absorbs the contribution of~$\|h\|\le1$. For any~$D\ge0$,
\begin{align}
 \int_{\R^3}\la(|v|-D)_+\ra^{-m_0}\dd v
 &=\frac{4\pi}3D^3+4\pi\int_0^\infty(r+D)^2\la r\ra^{-m_0}\dd r\notag\\
 &\le C(1+D)^3\left(1+\int_0^\infty\la r\ra^{2-m_0}\dd r\right)
 \le C_{m_0}(1+D)^3\,,
\end{align}
since~$m_0>3$. Now, integrate in~$h$ against the law of~$\sqrt{2\nu}B$. By~\eqref{eq:reference-path-law} and the fourth moment bound for~$\|h\|$,
\begin{align}
 \sup_{t\le\tau}\|\rho^t\|_\infty
 &\le C_{m_0}\|wf^\circ\|_\infty\E_h[(1+D_h)^3]\notag\\
 &\le C_T\big(H^2+\E_h[\|h\|^4]\big)\le C_T'H^2\,.
\end{align}
Returning to~\eqref{eq:reference-partial-field} with~$g=\rho^t$, we obtain
\begin{align}
 H&\le1+C_T\left(\sup_{t\le\tau}\|\rho^t\|_\infty\right)^{4/9}
 \le1+C_T'H^{8/9}\,,\\
 H^{1/9}&\le H^{-8/9}+C_T'\le1+C_T'\,.
\end{align}
This bounds first~$H$ and then the spatial density, independently of~$\tau$ and~$\nu$. When~$\nu=0$, both path laws in the argument are concentrated at zero.

\smallskip
\noindent\emph{The plane.}
We set
\begin{equation}
 A(t)=\int_0^t\|E_\nu^s\|_\infty\dd s\,,\qquad
 D(t)=A(t)+\sqrt2\sup_{s\le T}|B_s|\,.
\end{equation}
For~$(x^\circ,v^\circ)=Z_{0,t}^{-1}(x,v)$ in the field~$E_\nu$, the velocity equation gives
\begin{equation}
 |v-v^\circ|\le A(t)+\sqrt{2\nu}|B_t|\le D(t)\,,\qquad
 |v^\circ|\ge(|v|-D(t))_+\,.
\end{equation}
Applying Lemma~\ref{lem:reference-linear}\textup{(ii)} to the solution in its own field, we obtain
\begin{align}
 f_\nu^t(x,v)&=\E[f^\circ(x^\circ,v^\circ)]
 \le\|wf^\circ\|_\infty\E\big[\la(|v|-D(t))_+\ra^{-m_0}\big]\,.
\end{align}
For each~$D\ge0$, polar coordinates give
\begin{align}
 \int_{\R^2}\la(|v|-D)_+\ra^{-m_0}\dd v
 &=2\pi\int_0^D r\dd r+2\pi\int_D^\infty r\la r-D\ra^{-m_0}\dd r\notag\\
 &=\pi D^2+2\pi\int_0^\infty(u+D)\la u\ra^{-m_0}\dd u\notag\\
 &\le C_{m_0}(1+D)^2\,,
\end{align}
since~$m_0>2$. By Tonelli's theorem and the~$L^2$ maximal inequality for Brownian motion,
\begin{align}
 \|\rho_\nu^t\|_\infty&\le C\|wf^\circ\|_\infty\E[(1+D(t))^2]\notag\\
 &\le C\|wf^\circ\|_\infty\big((1+A(t))^2+4\E[|B_T|^2]\big)
 \le C_T(1+A(t))^2\,.
\end{align}
Splitting at radius~$r=(1+A(t))^{-1}$ yields
\begin{align}
 \|E_\nu^t\|_\infty
 &\le\|\rho_\nu^t\|_\infty\int_{|y|<r}\frac{\dd y}{|y|}
       +r^{-1}\|\rho_\nu^t\|_1\notag\\
 &\le2\pi r C_T(1+A(t))^2+r^{-1}\le C_T'(1+A(t))\,.
\end{align}
Hence,~$1+A(t)\le e^{C_T't}$ by Gronwall's inequality. Substitution gives the desired bounds for~$\rho_\nu^t$ and~$E_\nu^t$.

In either dimension, if~$T_{\max}<\infty$, we can take~$T=T_{\max}$ and let~$\tau\uparrow T_{\max}$. The bound on the field contradicts the continuation criterion in Lemma~\ref{lem:reference-local}.
\end{proof}

\subsection{Uniform estimates and comparison of diffusivities}\label{ssec:reference-uniform}
\begin{proof}[Proof of Proposition~\ref{prop:low-dim-reference-regularity}]
Lemmas~\ref{lem:reference-local} and~\ref{lem:reference-global} give global existence, uniqueness in~\eqref{eq:reference-weak-class} and a field bound uniform in~$\nu$. We first deduce the derivative bounds from this estimate. We will then use them to compare the solutions directly at order two.

\smallskip
\noindent\emph{Uniform regularity.}
Lemma~\ref{lem:reference-propagate} with~$W=w$ and~$j=4$ and Lemma~\ref{lem:reference-current} now prove~\eqref{eq:reference-finite-regularity-bound}. Under~\eqref{eq:initial-data-polynomial-gaussian-envelope}, the remaining bound in Assumption~\ref{ass:reference} follows from~\eqref{eq:reference-polynomial-envelope}. Under~\eqref{eq:initial-data-stretched-gaussian-envelope}, we use~\eqref{eq:reference-stretched-envelope} and
\begin{equation}
 \sup_{x\in\R^{\mathsf d}}\la x\ra^m e^{-c_T|x|^{\min(\gamma_0,2)}}<\infty
 \qquad(m>\mathsf d)\,.
\end{equation}

\smallskip
\noindent\emph{Additional weights and derivatives.}
For the data in~\textup{(ii)}, we obtain by Lemma~\ref{lem:reference-local} local boundedness of~$M_j$ for each fixed~$\nu$. Applying Lemma~\ref{lem:reference-propagate} with the uniform field bound proves~\eqref{eq:reference-additional-weighted-bounds}. For all orders and weights, take~$q=2m$ and use
\begin{equation}
 \la x\ra^m\la v\ra^m\le\la z\ra^{2m}w(v)\,,\qquad
 \left|\partial^\gamma\left(\frac{\la x\ra^m\la v\ra^m}{\la z\ra^{2m}w(v)}\right)\right|\le C_{\gamma,m,m_0}\,.
\end{equation}
The second bound follows by the product rule, since derivatives of each power of a bracket are bounded by a constant times that power. We thus obtain the bound for~$f_\nu$ in~\eqref{eq:low-dim-ref-weighted}.

For the time derivatives, we induct on~$a$, keeping all spatial and velocity derivatives and all polynomial weights on~$\partial_t^a f_\nu$. At order zero, the split of~$\K$ at one gives the field bounds of every spatial order. Given the bounds through order~$a$, we have
\begin{align}
 \partial_t^{a+1}f_\nu
 &=(-v\cdot\nabla_x+\nu\Delta_v)\partial_t^a f_\nu
 -\sum_{b=0}^a\binom ab(\partial_t^b E_\nu)\cdot\nabla_v\partial_t^{a-b}f_\nu\,,\\
 D_x^j\partial_t^{a+1} E_\nu
 &=\K*\int D_x^j\partial_t^{a+1}f_\nu\,\dd v\,.
\end{align}
In the first line, multiplication by~$v$ costs at most one additional power of~$\la v\ra$. Hence, each weighted norm of the right-hand side is uniformly bounded by the induction hypothesis. For the second line, we obtain
\begin{equation}
 \|D_x^j\partial_t^{a+1} E_\nu\|_\infty
 \le C\left\|\int D_x^j\partial_t^{a+1}f_\nu\,\dd v\right\|_{1,\infty}
 \le C'\|w D_x^j\partial_t^{a+1}f_\nu\|_{1,\infty}\,.
\end{equation}
The identities follow first in distributions. At each step, the bounds for all phase derivatives give continuous representatives in the phase variables. Continuity in time follows at order zero from the equation on compact sets applied to each phase derivative, and at subsequent orders from the first line. Velocity truncation and the kernel truncation in Lemma~\ref{lem:reference-current} give joint continuity in the second line. This proves~\eqref{eq:low-dim-ref-weighted}.

\smallskip
\noindent\emph{The comparison at order two.}
We fix~$\nu,\eta\in[0,1]$ and put
\begin{equation}
 u=f_\nu-f_\eta\,,\qquad D(t)=\sum_{|\gamma|\le2}\|w\partial^\gamma u^t\|_{1,\infty}\,.
\end{equation}
For~$|\alpha|\le2$, integration in velocity and the split of the kernel at one give
\begin{align}
 \|\partial_x^\alpha(E_\nu^t-E_\eta^t)\|_\infty
 &\le C\left\|\int\partial_x^\alpha u^t(\cdot,v)\dd v\right\|_{1,\infty}\notag\\
 &\le C\left(\|\partial_x^\alpha u^t\|_1+
      \|w\partial_x^\alpha u^t\|_\infty\int w^{-1}\dd v\right)\le C'D(t)\,.
\end{align}
Keeping~$E_\nu$ and~$\nu$ in the operator on the left, we obtain
\begin{equation}
 P_\nu u=-(E_\nu-E_\eta)\cdot\nabla_v f_\eta+(\nu-\eta)\Delta_v f_\eta\,,\qquad u^0=0\,.
\end{equation}
In particular, both derivatives in the diffusion term fall on~$f_\eta$. For~$|\gamma|\le2$,
\begin{align}
 P_\nu\partial^\gamma u
 &=-\sum_{k:\,\gamma_{v_k}>0}\gamma_{v_k}\partial_{x_k}\partial^{\gamma-e_{v_k}}u
 -\sum_{0<\alpha\le\gamma_x}\binom{\gamma_x}{\alpha}
   \partial_x^\alpha E_\nu\cdot\nabla_v\partial^{\gamma-(\alpha,0)}u\notag\\
 &\quad-\sum_{\alpha\le\gamma_x}\binom{\gamma_x}{\alpha}
   \partial_x^\alpha(E_\nu-E_\eta)\cdot\nabla_v\partial^{\gamma-(\alpha,0)}f_\eta
       +(\nu-\eta)\Delta_v\partial^\gamma f_\eta\,.
\end{align}
The commutators on the first line use at most two derivatives of~$u$. On the second line, we need at most three derivatives of~$f_\eta$ in the field term and four in the diffusion term. With~$M_j$ for~$W=w$, it follows from~\eqref{eq:reference-finite-regularity-bound} that
\begin{align}
 \sum_{|\gamma|\le2}\|wP_\nu\partial^\gamma u^t\|_{1,\infty}
 &\le C(1+\|E_\nu^t\|_{C_b^2})D(t)
   +C\|E_\nu^t-E_\eta^t\|_{C_b^2} M_3(f_\eta^t)\notag\\
 &\quad+C|\nu-\eta|M_4(f_\eta^t)\notag\\
 &\le C_T\big(D(t)+|\nu-\eta|\big)\,.
\end{align}
The same uniform field bound controls the exponential in~\eqref{eq:reference-weight-generator}. Applying that estimate with zero initial trace and then Gronwall's inequality gives
\begin{align}
 D(t)&\le C_T\int_0^t\big(D(s)+|\nu-\eta|\big)\dd s\notag\\
 &\le C_T|\nu-\eta|\int_0^t e^{C_T(t-s)}\dd s
 =(e^{C_Tt}-1)|\nu-\eta|\,.\label{eq:reference-weight-stability}
\end{align}
Combining~\eqref{eq:reference-weight-stability} with the product rule for~$wu$ and the bound on the field difference, we obtain
\begin{equation}
 \|wu^t\|_{W^{2,1}\cap W^{2,\infty}}+\|E_\nu^t-E_\eta^t\|_{C_b^2}
 \le C D(t)\le C_T'|\nu-\eta|\,.
\end{equation}

\smallskip
\noindent\emph{The transport cost.}
Even in the absence of a force, the synchronous coupling does not yield the desired estimate for two different diffusivities. With the same initial velocity and Brownian motion, the free velocities satisfy
\begin{align}
 V_t^\nu-V_t^\eta&=\sqrt2(\sqrt\nu-\sqrt\eta)B_t\,,\\
 \E[|V_t^\nu-V_t^\eta|]&=\sqrt{2t}\,\E[|B_1|]\,|\sqrt\nu-\sqrt\eta|\,.
\end{align}
At~$\eta=0$, this is of order~$\sqrt\nu$ for fixed~$t>0$. To obtain a bound of order~$\nu$, we compare the laws by means of their equations.

An estimate of~$\int |z||u^t(z)|\dd z$ would introduce an unwanted weight in~$x$. We use instead the divergence in velocity of the source. We write $|z-z'|=|x-x'|+|v-v'|$ as in Corollary~\ref{cor:tracking-path-laws}. By Kantorovich--Rubinstein duality \cite[Theorem~1.14, p.~34]{VillaniKR}, we have
\begin{equation}
 W_1(f_\nu^t,f_\eta^t)
 =\sup_{\substack{g\ \mathrm{bounded}\\\Lip(g)\le1}}
 \left|\int g(z)u^t(z)\dd z\right|\,.
\end{equation}
This equality holds for arbitrary probability laws, allowing infinite cost. It suffices to use smooth bounded test functions with bounded derivatives. Indeed, the mollifications of a bounded Lipschitz function have the same Lipschitz bound as the function and converge uniformly to it.

For such a test function~$g$, write~$Z^\nu_{s,t}$ for the flow in the field~$E_\nu$ with diffusivity~$\nu$, and set~$b(s,z)=\E[g(Z^\nu_{s,t}z)]$. For two initial phases with the same noise, the integral equations give
\begin{align}
 |Z^\nu_{s,r}z-Z^\nu_{s,r}z'|
 &\le |z-z'|+\int_s^r(1+\|D_x E_\nu^a\|_\infty)
          |Z^\nu_{s,a}z-Z^\nu_{s,a}z'|\dd a\,,\\
 |b(s,z)-b(s,z')|&\le e^{(1+\sup_{a\le T}\|D_x E_\nu^a\|_\infty)(t-s)}|z-z'|\,.
\end{align}
In particular,~$\|\nabla_v b\|_\infty\le C_T$ independently of~$\|g\|_\infty$.

We set
\begin{equation}
 F=(E_\nu-E_\eta)f_\eta-(\nu-\eta)\nabla_v f_\eta\,,\qquad
 P_\nu u=-\operatorname{div}_v F\,.
\end{equation}
By~\eqref{eq:reference-finite-regularity-bound} and the estimates just proved,
\begin{align}
 \|F^s\|_1&\le\|E_\nu^s-E_\eta^s\|_\infty\|f_\eta^s\|_1
             +|\nu-\eta|\,\|\nabla_v f_\eta^s\|_1\le C_T|\nu-\eta|\,.
\end{align}
Since~$-\operatorname{div}_v F$ is the original source, it has the integrability required by Lemma~\ref{lem:reference-linear}\textup{(ii)}. Pairing the representation with~$g$ gives
\begin{equation}
 \int g u^t\dd z=-\int_0^t\!\!\int b(s,z)\operatorname{div}_v F^s(z)\dd z\dd s\,.
\end{equation}
We insert~$\chi(v/R)$ in the latter integral and integrate by parts. The term in which the derivative falls on the cutoff is bounded by
\begin{equation}
 \frac{\|\nabla\chi\|_\infty}{R}\|g\|_\infty\int_0^t\|F^s\|_1\dd s
 \xrightarrow[R\to\infty]{}0
\end{equation}
for each fixed bounded~$g$. Thus,
\begin{align}
 \left|\int g u^t\dd z\right|
 &=\left|\int_0^t\!\!\int\nabla_v b(s,z)\cdot F^s(z)\dd z\dd s\right|\notag\\
 &\le C_T\int_0^t\|F^s\|_1\dd s\le C_T'|\nu-\eta|\,.
\end{align}
Taking the supremum over~$g$ proves~\eqref{eq:reference-two-diffusivities}. Setting~$\eta=0$ gives~\eqref{eq:low-dim-ref-vanishing-noise}.
\end{proof}

\Needspace{15\baselineskip}
\begin{remark}[A bound for the initial gradient]\label{rem:reference-gradient}
The minimization preceding~\eqref{initial-path:initial-derivative-envelope} requires only a bound on the spatial Hessian. Under~\eqref{eq:reference-finite-regularity-data}, we can apply the same minimization in any phase direction. We set~$M=\sup_z\|D_z^2 f^\circ(z)\|_{\mathrm{op}}$ in the Euclidean norm. We have~$M>0$, since a nonnegative affine function on phase space cannot have mass one. Taking~$s=-\partial_e f^\circ(z)/M$ in Taylor's inequality along a unit vector~$e$, we obtain
\begin{subequations}\label{eq:initial-gradient-from-envelope}
\begin{align}
 0&\le f^\circ(z+se)\le f^\circ(z)-\frac{|\partial_e f^\circ(z)|^2}{2M}\,,\\
 |\nabla_z f^\circ(z)|^2&=\sup_{|e|=1}|\partial_e f^\circ(z)|^2\le2M f^\circ(z)\,.
\end{align}
\end{subequations}
In particular, if~$f^\circ\le Ce^{-c|v|^2}$, then for every~$k\ge0$,
\begin{align}
 \la v\ra^k f^\circ+|\nabla_z(\la v\ra^k f^\circ)|
 &\le C_k\la v\ra^k(f^\circ+|\nabla_z f^\circ|)\notag\\
 &\le C_k'\la v\ra^k e^{-c|v|^2/2}\,,
\end{align}
so~$\la v\ra^k f^\circ\in W^{1,\infty}(\R^{2\mathsf d})$.
\end{remark}

\clearpage
\section{Estimates for other initial laws and interactions}\label{sec:variants}
For the Gibbs law~\eqref{it:gibbs-law}, we prove the marginal and concentration estimates used in Propositions~\ref{prop:hierarchy} and~\ref{prop:general-field-concentration}, respectively. We also prove noncollision for the smooth core of Remark~\ref{rem:other-local-interactions}. In Section~\ref{sec:exterior-response}, we estimate the exterior field and deduce a tracking estimate from a bound on the remainder in a ball. In the proof of Theorem~SA.10 of the supplement, we use the argument for~\eqref{eq:exterior-transport} with~$m=2$ and estimate separately the labels for which either trajectory leaves the ball of radius~$R/4$.

\subsection{Initial annuli and lower bounds for the tracking error}
We first estimate the mass available for a neighbor at a prescribed distance from a tagged particle.

\begin{lemma}[Mass of an initial annulus]\label{lem:initial-data-annuli}
Let $\rho$ be a bounded probability density on $\R^{\mathsf d}$. There exist $c,r_0>0$ and a Borel set $E$ with $\int_E\rho\ge c$ such that, for every $x\in E$ and $0<r\le r_0$,
\begin{equation}
 cr^{\mathsf d}\le\int_{B_r(x)\setminus B_{r/2}(x)}\rho(y)\dd y\,.
\end{equation}
Also $\sup_x\int_{B_r(x)}\rho\le |B_1|\|\rho\|_\infty r^{\mathsf d}$ for every $r>0$. The constants depend only on $\rho,\mathsf d$.
\end{lemma}
\begin{proof}
We choose $c_0>0$ such that $\{\rho\ge c_0\}$ has positive $\rho$-mass. At each Lebesgue point $x$ of $\rho$, subtracting the two ball integrals gives
\begin{equation}
 f_r(x)\coloneqq r^{-\mathsf d}\int_{B_r(x)\setminus B_{r/2}(x)}\rho(y)\dd y
 \xrightarrow[r\downarrow0]{}|B_1|(1-2^{-\mathsf d})\rho(x)\,.
\end{equation}
We set $\theta=|B_1|(1-2^{-\mathsf d})c_0/2$. The sets
\begin{equation}
 E_j=\bigcap_{r\in\mathbb Q\cap(0,1/j]}\{x:f_r(x)\ge\theta\}
\end{equation}
increase to a set containing every Lebesgue point in $\{\rho\ge c_0\}$ by the preceding limit. Since spheres are null, we deduce from the dominated convergence theorem the continuity of $f_r(x)$ in $(x,r)$ for $r>0$. Thus, $E_j$ is Borel and $f_r\ge\theta$ there for all $0<r\le1/j$. We choose $j$ with $\int_{E_j}\rho>0$ and take $E=E_j$, $r_0=1/j$, and $c=\min\{\theta,\int_E\rho\}$.
\end{proof}

Both the chance of finding a neighbor in the annulus and the cancellation of its force by the other particles depend on the joint law.

\newtheorem{annulusremark}{Remark}[theorem]
\renewcommand{\theannulusremark}{\thetheorem\alph{annulusremark}}
\begin{annulusremark}[A lower bound without independence]\label{rem:averaged-initial-force}
We consider any joint law of the inputs for which the synchronous trajectories exist on $[0,T]$ and the reference field along each characteristic is continuous at time zero. For the singular interaction, assume also that the initial positions are almost surely distinct. We use the force $F_i$ of the system under consideration in~\eqref{eq:initial-tangent}, keeping the reference characteristics~\eqref{eq:reference}. The noises cancel, so continuity at time zero gives
\begin{equation}
 \frac{\Delta v_i(t)}t=\frac1t\int_0^t\big(F_i(X^s)-E_\nu^s(\bar x_i^s)\big)\dd s
 \xrightarrow[t\downarrow0]{}A_i=F_i(X^\circ)-(\K*\rho)(x_i^\circ)\,.
\end{equation}
For $c,r>0$, we set $Y=N^{-1}\sum_i\1_{\{|A_i|\ge cr\}}$, so $S_N\ge crY$ by~\eqref{eq:intro-lower}. If $N^{-1}\sum_i\Pp(|A_i|\ge cr)\ge b$ for some $0<b\le1$, then $0\le Y\le1$ gives
\begin{equation}
 b\le\E Y\le\frac b2\Pp(Y<b/2)+\Pp(Y\ge b/2)
 =\frac b2+\left(1-\frac b2\right)\Pp(Y\ge b/2)\,.
\end{equation}
Consequently, for every $p>0$,
\begin{equation}\label{eq:spacing-fraction-lower}
 \Pp(S_N\ge bcr/2)\ge\frac b{2-b}\,,\qquad
 \E[S_N^p]\ge\frac b{2-b}\left(\frac{bcr}2\right)^p\,.
\end{equation}
\end{annulusremark}

\subsection{Local energy and the regularized interaction}\label{ssec:local-energy}
Near the origin, we can bound the local force in terms of the potential of the same pair. Near the boundary of the support, the potential may be too small for this comparison. We bound the number of pairs in this region by counting pairs at shorter distances.

\begin{lemma}[Local force from local energy]\label{lem:force-energy}
Let $\mathsf d\ge3$ and use either order of convolution in Section~\ref{ssec:auxiliary}. For distinct positions, put $U_a=N^{-2}\sum_{i<j}\mathsf g_a(x_i-x_j)$. Then
\begin{equation}\label{eq:local-force-energy}
 \frac1{N^2}\sum_{i\ne j}|\K_{\loc,a}(x_i-x_j)|
 \le CN^{2/(\mathsf d-2)}U_a^{(\mathsf d-1)/(\mathsf d-2)}
       +\frac C{Na^{\mathsf d-1}}\,.
\end{equation}
The last term is $O(a)$ when $Na^{\mathsf d}\ge1$. We take $0<c_1\le1$ as in~\eqref{eq:inner-potential} for both orders of convolution. For $k\ge2$ and $0<r\le c_1a$, let
\begin{equation}
 (f,V)=(|\K_{\loc,a}|\wedge r^{1-\mathsf d},\mathsf g_a)
 \quad\text{or}\quad
 (f,V)=(|F_{b,a}|,G_{b,a})\quad\text{if }r=b,\ 2b\le c_1a\,.
\end{equation}
In the smooth case, the positions may coincide. In either case,
\begin{equation}\label{eq:capped-stability}
 \sum_{i<j\le k}f(x_i-x_j)
 \le \frac C r\sum_{i<j\le k}V(x_i-x_j)+Cka^{1-\mathsf d}\,.
\end{equation}
The constants depend only on $\mathsf d$ and~$\phi$.
\end{lemma}
\begin{proof}
We write $s=|x|$. For $0<s\le c_1a$, by~\eqref{eq:local-kernel-bounds}--\eqref{eq:inner-potential},
\begin{equation}
 |\K_{\loc,a}(x)|\wedge r^{1-\mathsf d}
 \le(s\vee r)^{1-\mathsf d}
 \le r^{-1}s^{2-\mathsf d}\le Cr^{-1}\mathsf g_a(x)\,.
\end{equation}
For the smooth core, the radial integral preceding~\eqref{eq:smooth-core-comparison} shows that $G_{b,a}$ is nonincreasing in the radius. For either order of convolution, $\mathsf g_b$ vanishes outside $B_{2b}$. Hence, if $s\le2b$,
\begin{align}
 G_{b,a}(x)&\ge G_{b,a}(2b)=\mathsf g_a(2b)\ge c_0(2b)^{2-\mathsf d}\,,\\
 |F_{b,a}(x)|&\le\|\K_b\|_\infty+\|\K_a\|_\infty
 \le Cb^{1-\mathsf d}\le Cb^{-1}G_{b,a}(x)\,.
\end{align}
For $2b\le s\le c_1a$, we have $G_{b,a}(x)=\mathsf g_a(x)$ and $|F_{b,a}(x)|\le s^{1-\mathsf d}\le b^{-1}s^{2-\mathsf d}$. Thus, $f\le CV/r$ and $V\ge ca^{2-\mathsf d}$ for $0<|x|\le c_1a$, and also at zero for the smooth core.

We partition space into cubes of diameter $c_1a/2$ and let $n_Q$ be the number of the first $k$ positions in~$Q$. Each cube has a bounded number of neighbors within distance $2a$. Applying $2n_Qn_{Q'}\le n_Q^2+n_{Q'}^2$ to neighboring cubes and then the potential lower bound to pairs in the same cube, we obtain, with $r_{ij}=|x_i-x_j|$,
\begin{align}
 \#\{i<j\le k:r_{ij}<2a\}
 &\le C\sum_Q n_Q^2=C\left(k+2\sum_Q\binom{n_Q}{2}\right)\notag\\
 &\le Ck+Ca^{\mathsf d-2}\sum_{i<j\le k}V(x_i-x_j)\,.
\end{align}
On $c_1a\le r_{ij}<2a$, the force is at most $Ca^{1-\mathsf d}$. Multiplying the last bound by this quantity, we obtain
\begin{equation}
 Cka^{1-\mathsf d}+\frac C a\sum_{i<j\le k}V(x_i-x_j)\,.
\end{equation}
Since $r\le a$ and the local force vanishes for $r_{ij}\ge2a$, this proves~\eqref{eq:capped-stability}.

For the singular force, we set $p=(\mathsf d-1)/(\mathsf d-2)$. On $0<|x|\le c_1a$, we have $|\K_{\loc,a}(x)|\le C\mathsf g_a(x)^p$. Summing as in~\eqref{eq:full-force-energy} and using the same count for the remaining pairs yields
\begin{equation}
 \frac1{N^2}\sum_{i\ne j}|\K_{\loc,a}(x_i-x_j)|
 \le\frac C{N^2}(N^2U_a)^p+\frac C{Na^{\mathsf d-1}}+\frac{CU_a}a\,.
\end{equation}
Since $2p-2=2/(\mathsf d-2)$, we obtain by Young's inequality
\begin{equation}
 \frac{U_a}a=(N^{2/(\mathsf d-1)}U_a)\frac{N^{-2/(\mathsf d-1)}}a
 \le CN^{2/(\mathsf d-2)}U_a^p+CN^{-2}a^{1-\mathsf d}\,,
\end{equation}
which proves~\eqref{eq:local-force-energy}.
\end{proof}

\Needspace{10\baselineskip}
\begin{lemma}[Noncollision for Lipschitz accelerations]\label{rem:regularized-noncollision}
Let $\mathsf d\ge2$, $N\ge2$, $\nu\ge0$, and $T>0$. We consider
\begin{equation}
 \dd x_i=v_i\dd t,\qquad
 \dd v_i=B_i(t,Z_N)\dd t+\sqrt{2\nu}\dd W_i\,,
\end{equation}
where the accelerations are bounded, measurable in time and locally Lipschitz in phase uniformly in time, including at coincidences. If the joint initial law is absolutely continuous and independent of the Brownian motions, almost surely no two positions coincide on $[0,T]$.

More precisely, we fix $R\ge1$ and paths with $\max_i\|W_i\|_{C([0,T])}\le R$. For $0<\epsilon<1$, the Lebesgue measure in the initial phases satisfies
\begin{equation}\label{eq:regularized-noncollision-grid}
 \left|\left\{Z_N^\circ:\max_i|z_i^\circ|\le R,\ 
 \min_{i<j}\min_{t\le T}|x_i^t-x_j^t|\le\epsilon\right\}\right|
 \le C_R\epsilon^{\mathsf d-1}\,.
\end{equation}
Here, $C_R$ may also depend on $N,\mathsf d,T,\nu$ and the bounds on the accelerations and their local Lipschitz constants.
\end{lemma}
\begin{proof}
We fix the noise paths as above. Subtracting $\sqrt{2\nu}W_i$ from each velocity, we obtain an ordinary differential equation locally Lipschitz in phase. For $\max_i|z_i^\circ|\le R$,
\begin{equation}
 |v_i^t|\le (1+\sqrt{2\nu})R+T\max_j\|B_j\|_\infty\,,\qquad
 |x_i^t|\le R+T\sup_{s\le t}|v_i^s|\,.
\end{equation}
Thus, the solutions exist up to $T$. Let $M\ge1$ bound all positions and speeds, and $L$ be a Lipschitz constant for the phase drift on this region. For two solutions with the same noises, integrating backwards from $t$ gives
\begin{align}
 |Z_N^s-\widehat Z_N^s|
 &\le |Z_N^t-\widehat Z_N^t|+L\int_s^t|Z_N^u-\widehat Z_N^u|\dd u\,,\\
 |Z_N^\circ-\widehat Z_N^\circ|
 &\le e^{LT}|Z_N^t-\widehat Z_N^t|
\end{align}
by Gronwall's inequality.

At time $t$, the set of phases with positions and speeds bounded by $M$ and $|x_i-x_j|\le2\epsilon$ has volume at most $C_R\epsilon^{\mathsf d}$ by integration in $x_j$. The same bound with a larger constant holds for its preimage. Indeed, cover the terminal set by cubes. The preimage of a cube of side $\delta$ in the restricted initial set has diameter at most $\sqrt{2\mathsf d N}\,e^{LT}\delta$. We sum the resulting volume bounds and take the infimum over covers.

If a pair comes within distance $\epsilon$, its distance is at most $2\epsilon$ at some point of a time mesh of width $\epsilon/(2M)$, since the relative speed is at most $2M$. Summing over mesh points and pairs bounds the left-hand side of~\eqref{eq:regularized-noncollision-grid} by
\begin{equation}
 \binom N2(2+2MT/\epsilon)C_R\epsilon^{\mathsf d}\le C'_R\epsilon^{\mathsf d-1}\,.
\end{equation}
For a bounded initial density, multiplication by its supremum gives the corresponding probability bound on this restricted set. Letting $\epsilon\downarrow0$, we obtain a null set of colliding initial phases for every absolutely continuous law. By independence, we may integrate over the noise paths and then let $R\to\infty$.
\end{proof}

For fixed $0<b<a\le1$, the lemma applies both to the system with force $\K_b$ and to~\eqref{eq:aux} with local force $F_{b,a}$. Indeed, the regularized kernels have bounded first derivatives and projection onto a closed ball is $1$-Lipschitz. The bound in~\eqref{eq:regularized-noncollision-grid} need not be uniform as $b\downarrow0$.

\subsection{Cavity laws and concentration}\label{sec:gibbs}
To integrate out the unobserved particles, we remove them one at a time and estimate the change in the normalizing constant. The same estimate controls the conditional law of one particle given all the others. We use it first for the variance of a sum of one-particle observables and then for the effect on this sum of fixing one more particle.

Let $\mathsf d\ge2$ and take either order of convolution. We use the notation
\begin{equation}\label{eq:gibbs-energy}
 P_N=(f^\circ)^{\otimes N},\qquad
 \mathcal U_N=\frac1N\sum_{i<j}\mathsf g_a(x_i-x_j),\qquad
 D=1-e^{-\mathsf g_a/N},\qquad J_a=\int_{\R^{\mathsf d}}\mathsf g_a D\,.
\end{equation}
We set $\mathsf g_a(0)=+\infty$ and $D(0)=1$. Since $0\le D\le\mathsf g_a/N$, we have $\|D\|_1\le Ca^2/N$ by~\eqref{eq:local-kernel-bounds} and $N\|D\|_2^2\le J_a$. The latter estimate enters the entropy bound in the higher-dimensional supplement. We keep the factor $1/N$ in the interaction when varying the number of particles.

\Needspace{14\baselineskip}
\begin{lemma}[Cavity laws]\label{lem:cavity-gibbs-marginals}
Let $\beta$ be a phase probability density with bounded spatial marginal~$\beta^x$. For $1\le n\le N$, write
\begin{equation}
 Q_n(\dd Z_n)=\frac1{\mathcal Z_n}
 \exp\left(-\frac1N\sum_{i<j\le n}\mathsf g_a(x_i-x_j)\right)
 \prod_{i=1}^n\beta(z_i)\dd Z_n
\end{equation}
for the normalized law, take $Q_0$ to be the law of the empty configuration with $\mathcal Z_0=1$ and denote the $k$-particle marginal density by $\gamma_k^{(n)}$. There are $a_0,C>0$ depending only on $\mathsf d,\phi$ and an upper bound for $\|\beta^x\|_\infty$ such that for $0<a\le1$ and $1\le k\le n\le N$,
\begin{align}
 e^{-Ca^2}\le\mathcal Z_n/\mathcal Z_{n-1}&\le1\,,\label{eq:insertion}\\
 \gamma_k^{(n)}&\le e^{Cka^2-N^{-1}\sum_{i<j\le k}\mathsf g_a(x_i-x_j)}\beta^{\otimes k}\,,\label{eq:initial-marginal}\\
 e^{-Ca^2}\beta\le\gamma_1^{(n)}&\le e^{Ca^2}\beta,\qquad \gamma_k^{(n)}\le e^{Cka^2}\beta^{\otimes k}\,.\label{eq:cavity-gibbs-ratios}
\end{align}
For the remaining estimates, we assume $0<a\le a_0$ and put $\eta=Ca^2/N$, with $a_0$ small enough that $n\eta\le1/2$. For $F\in L^2(Q_n)$ and bounded measurable $g$,
\begin{align}
 \Var_{Q_n}(F)&\le\frac1{1-n\eta}\sum_{i=1}^n\E_{Q_n}\big[\Var_{Q_n}(F\mid Z_{\ne i})\big]\,,\label{eq:heatbath-variance}\\
 \Var_{Q_n}\left(\sum_{i=1}^n g(z_i)\right)&\le Cn\int |g|^2\beta\dd z\,.\label{eq:cavity-gibbs-variance}
\end{align}
Here, $Z_{\ne i}$ consists of all coordinates except~$z_i$.

For $y\in\R^{\mathsf d}$, let $Q_n^y$ be the law with one additional particle held fixed at $y$, i.e. the probability measure proportional to $\exp(-N^{-1}\sum_{i=1}^n\mathsf g_a(x_i-y))Q_n$. Uniformly in~$y$,
\begin{equation}
 \left|\E_{Q_n^y}\left[\sum_{i=1}^n g(z_i)\right]-\E_{Q_n}\left[\sum_{i=1}^n g(z_i)\right]\right|
 \le\frac{n\eta}{1-n\eta}\osc g\le 2Ca^2\osc g\,.
\end{equation}
\end{lemma}
\begin{proof}
\emph{Inserting one particle.}
For any fixed positions $x_1,\ldots,x_l$, $0\le l\le N$, Jensen's inequality in the inserted coordinate gives
\begin{align}
 1\ge\int e^{-N^{-1}\sum_{j=1}^l\mathsf g_a(x-x_j)}\beta(z)\dd z
 &\ge\exp\left(-\frac1N\sum_{j=1}^l\int\mathsf g_a(x-x_j)\beta^x(x)\dd x\right)\notag\\
 &\ge e^{-l\|\beta^x\|_\infty\|\mathsf g_a\|_1/N}\ge e^{-Ca^2}\,.
\end{align}
For $l=n-1$, averaging the integral against $Q_{n-1}$ gives $\mathcal Z_n/\mathcal Z_{n-1}$, proving~\eqref{eq:insertion}. In particular, $\mathcal Z_N\ge e^{-CNa^2}$, as used in Lemma~\ref{lem:aux-energy-input}. Dropping only the interactions between the first $k$ particles and the remaining $n-k$, we obtain
\begin{align}
 \gamma_k^{(n)}
 &\le\frac{\mathcal Z_{n-k}}{\mathcal Z_n}
 \exp\left(-\frac1N\sum_{i<j\le k}\mathsf g_a(x_i-x_j)\right)\beta^{\otimes k}\,,\\
 \frac{\mathcal Z_{n-k}}{\mathcal Z_n}
 &=\prod_{j=n-k+1}^n\frac{\mathcal Z_{j-1}}{\mathcal Z_j}\le e^{Cka^2}\,.
\end{align}
This proves~\eqref{eq:initial-marginal} and the upper bounds in~\eqref{eq:cavity-gibbs-ratios}.

For the reverse bound at rank one, fix $z=(x,v)$ and average over the other $n-1$ particles. For $n\ge2$, we have
\begin{align}
 \gamma_1^{(n)}(z)
 &=\beta(z)\frac{\mathcal Z_{n-1}}{\mathcal Z_n}
 \E_{Q_{n-1}}\left[e^{-N^{-1}\sum_{j=1}^{n-1}\mathsf g_a(x-x_j)}\right],\\
 \E_{Q_{n-1}}\left[\frac1N\sum_{j=1}^{n-1}\mathsf g_a(x-x_j)\right]
 &=\frac{n-1}{N}\int\mathsf g_a(x-y)\gamma_1^{(n-1)}(y,w)\dd y\dd w\notag\\
 &\le e^{Ca^2}\|\beta^x\|_\infty\|\mathsf g_a\|_1\le C'a^2\,.
\end{align}
Since $\mathcal Z_{n-1}/\mathcal Z_n\ge1$, we obtain by Jensen's inequality the lower bound. For $n=1$, the marginal is~$\beta$.

\smallskip
\noindent\emph{Changing one of the other positions.}
For $j\ne i$, we estimate the effect of changing $z_j$ on the conditional law of $z_i$. With all other coordinates fixed, an unnormalized conditional density is
\begin{equation}
 u(z)=\beta(z)\exp\left(-\frac1N\sum_{k\ne i}\mathsf g_a(x-x_k)\right).
\end{equation}
We use this version for all configurations of the other particles. If $x_j$ is replaced by $x'_j$, write $u'$ for the resulting density and $I,I'$ for the two integrals. The inserted coordinate estimate gives $I,I'\ge e^{-Ca^2}$. All the common exponential factors are at most one, so
\begin{align}
 \|u-u'\|_1
 &\le\int\beta^x(x)|D(x-x_j)-D(x-x'_j)|\dd x
 \le2\|\beta^x\|_\infty\|D\|_1\,,\\
 \frac12\left\|\frac uI-\frac{u'}{I'}\right\|_1
 &\le\frac{\|u-u'\|_1+|I-I'|}{2I}
 \le e^{Ca^2}\|u-u'\|_1\le\frac{Ca^2}N=\eta\,.
\end{align}
If instead we add a particle held fixed at $y$, the difference of the two translates of $D$ is replaced by $D(x-y)$. Thus, adding the particle changes the conditional law by at most $\eta/2$ in total variation, with the same choice of $C$ in $\eta=Ca^2/N$.

For the discrete metric $\1_{\{z\ne z'\}}$ on phase space, the transportation distance of order one is half the $L^1$ distance of the densities. The metric is bounded and measurable, so the moment condition in~\cite[Section~2.1]{Wu} holds. Let $c_{ij}$ be the supremum of this distance between the two conditional laws at $i$ when only $z_j$ is changed, and set $c_{ii}=0$. The spectral radius $r(c)$ of the Dobrushin matrix satisfies
\begin{equation}
 r(c)\le\max_i\sum_{j\ne i}c_{ij}\le(n-1)\eta\,.
\end{equation}
Taking $a_0$ small enough that $n\eta\le1/2$, we obtain from~\cite[Theorem~2.1, (2.4)]{Wu}
\begin{equation}
 (1-n\eta)\Var_{Q_n}(F)
 \le(1-r(c))\Var_{Q_n}(F)
 \le\sum_{i=1}^n\E_{Q_n}\big[\Var_{Q_n}(F\mid Z_{\ne i})\big]\,.
\end{equation}
This proves~\eqref{eq:heatbath-variance}. For $F=\sum_{i=1}^n g(z_i)$, only the $i$th term varies conditionally on $Z_{\ne i}$. Thus,
\begin{align}
 \Var_{Q_n}(F)
 &\le2\sum_{i=1}^n\E_{Q_n}\big[\Var_{Q_n}(g(z_i)\mid Z_{\ne i})\big]\notag\\
 &\le2n\int |g|^2\gamma_1^{(n)}\dd z\le Cn\int |g|^2\beta\dd z\,,
\end{align}
by~\eqref{eq:cavity-gibbs-ratios}.

\smallskip
\noindent\emph{One additional particle held fixed.}
Let $(Z,Z')$ be a pair of random vectors whose joint law is an arbitrary coupling of~$Q_n$ and~$Q_n^y$. We choose one index uniformly and independently, and let $p,q$ be the conditional densities there given the remaining coordinates on the respective sides. With probability $\int(p\wedge q)$, draw the same value from the normalized common part. Otherwise, draw independently from the normalized residual densities, which are mutually singular. If either probability vanishes, we omit the corresponding step. These densities and masses depend measurably on the remaining coordinates. Since each side resamples its own conditional law, the two marginals are unchanged. The conditional probability of disagreement is
\begin{equation}
 1-\int(p\wedge q)=\tfrac12\|p-q\|_1\,.
\end{equation}

We write $d_i=\1_{\{z_i\ne z'_i\}}$, $l=\sum_i d_i$ and let $l'$ be the number of disagreements after resampling. If we choose $i$, we remove $d_i$ disagreements. To compare the two conditional laws, we change the $l-d_i$ unequal coordinates other than $i$, one at a time, and then add the particle at $y$. Hence,
\begin{align}
 \E[l'\mid Z,Z']
 &\le l-\frac ln+\frac1n\sum_{i=1}^n\left((l-d_i)\eta+\frac\eta2\right)\notag\\
 &=\left(1-\frac{1-(n-1)\eta}n\right)l+\frac\eta2\,.
\end{align}
Let $h_*$ be the infimum of $\E l$ over all couplings. Since $h_*\le\E l'$, taking expectations and then the infimum on the right yields
\begin{equation}
 \frac{1-(n-1)\eta}n h_*\le\frac\eta2\,,\qquad
 h_*\le\frac{n\eta}{2(1-(n-1)\eta)}\le\frac{n\eta}{1-n\eta}\,.
\end{equation}
The difference of the expected sums is bounded in absolute value by $h_*\osc g$, as claimed.
\end{proof}

\paragraph{The prescribed first marginal.}
The comparison~\eqref{eq:cavity-gibbs-ratios} alone does not give $\E_{Q_N}[g(z_1)]=\int gf^\circ$. Conversely, the exact first marginal in~\eqref{it:gibbs-law} controls the change of density. We claim that for $\rho^\circ\in L^\infty$ and $0<a\le1$,
\begin{equation}\label{eq:given-gibbs-law}
 e^{-Ca^2}\le h_N(x)\le e^{Ca^2}
 \qquad\text{for $\rho^\circ(x)\dd x$-almost every $x$}\,,
\end{equation}
where $C$ depends only on $\mathsf d,\phi$ and $\|\rho^\circ\|_\infty$.

For $N=1$, we have $h_1=1$ almost everywhere for this measure. For $N\ge2$, use the laws $Q_n$ of Lemma~\ref{lem:cavity-gibbs-marginals} with base $\beta=h_N f^\circ$. They are well defined since $\int h_N\rho^\circ=1$ and the exponential is positive off the diagonals and bounded by one. We cannot yet apply the lemma, since we have no upper bound on $h_N\rho^\circ$.

We write $Y=(z_2,\ldots,z_N)$. The law $Q_{N-1}$ omits the first particle and its interactions. We set
\begin{equation}
 V(x,Y)=\frac1N\sum_{j=2}^N\mathsf g_a(x-x_j)\,,\qquad
 I(x)=\E_{Q_{N-1}}e^{-V(x,Y)}\,,\qquad
 \lambda=\frac{\mathcal Z_N}{\mathcal Z_{N-1}}\,.
\end{equation}
Integrating in $Y$, we obtain
\begin{equation}
 f^\circ(z)=(Q_N)_1(z)=\frac{h_N(x)I(x)}{\lambda}f^\circ(z)\,,\qquad
 \lambda=\int h_N(x)\rho^\circ(x)I(x)\dd x\,.
\end{equation}
Integrating in $v$ yields $h_N I=\lambda$ almost everywhere for $\rho^\circ(x)\dd x$. In particular, $h_N\ge\lambda$ there since $I\le1$.

To bound $I$ from below, we compare $Q_{N-1}$ with the marginal $\mu$ of $Y$ under $Q_N$. Each position under $\mu$ has density $\rho^\circ$ by symmetry. With $A=(1-1/N)\|\rho^\circ\|_\infty\|\mathsf g_a\|_1$, we obtain by Jensen's inequality
\begin{align}
 \frac{\dd\mu}{\dd Q_{N-1}}(Y)
 &=\frac1\lambda\int h_N(x)\rho^\circ(x)e^{-V(x,Y)}\dd x\notag\\
 &\ge\int\rho^\circ(x)e^{-V(x,Y)}\dd x
 \ge\exp\left(-\int\rho^\circ(x)V(x,Y)\dd x\right)\ge e^{-A}\,.
\end{align}
Since $V\ge0$, for every $x$ we consequently have
\begin{equation}
 \E_{Q_{N-1}}V(x,Y)\le e^A\E_\mu V(x,Y)
 =e^A\frac{N-1}N(\mathsf g_a*\rho^\circ)(x)\le Ae^A\,.
\end{equation}
A second application of Jensen's inequality yields $e^{-Ae^A}\le I(x)\le1$. Averaging against $h_N\rho^\circ$, we obtain the same bounds on $\lambda$. Thus,
\begin{equation}
 e^{-Ae^A}\le\frac{\lambda}{I(x)}\le e^{Ae^A}\,.
\end{equation}
By~\eqref{eq:local-kernel-bounds}, $Ae^A\le Ca^2$, proving~\eqref{eq:given-gibbs-law}. Choosing $h_N=\lambda/I$, we obtain a version satisfying the bound everywhere. In particular, the spatial marginal of $h_N f^\circ$ is bounded uniformly in $N,a$, as required in Lemma~\ref{lem:cavity-gibbs-marginals}.

\Needspace{9\baselineskip}
\begin{lemma}[Bernstein estimate]\label{lem:gibbs-bernstein}
Let $Q_N$ satisfy~\eqref{it:gibbs-law} with $\rho^\circ\in L^\infty$. For bounded measurable $g$, put $m=\int gf^\circ$ and $\sigma^2=\int(g-m)^2 f^\circ$. If $\sigma>0$ and $a$ is sufficiently small, then for $u>0$,
\begin{equation}\label{eq:gibbs-bernstein}
 Q_N\left(\left|\frac1N\sum_{i=1}^Ng(z_i)-m\right|>u\right)
 \le2\exp\left(-cN\min\left\{\frac{u^2}{\sigma^2},\frac u{\|g\|_\infty}\right\}\right).
\end{equation}
If $\sigma=0$, the probability vanishes. The constant $c$ and the upper bound on $a$ depend only on $\mathsf d,\phi$ and $\|\rho^\circ\|_\infty$.
\end{lemma}
\begin{proof}
We set $F=\sum_{i=1}^Ng(z_i)$ and $\Lambda(t)=\log\E_{Q_N}[e^{t(F-Nm)}]$. By symmetry and~\eqref{it:gibbs-law}, each $g(z_i)$ has mean~$m$ and variance~$\sigma^2$. This settles the case $\sigma=0$ and gives $\Lambda(0)=\Lambda'(0)=0$.

For $|t|\|g\|_\infty\le1$, the probability law $Q_{N,t}$ proportional to $e^{tF}Q_N$ has the same pair interaction and one-particle base density
\begin{equation}
 \beta_t(z)=\frac{e^{tg(z)}h_N(x)f^\circ(z)}
 {\int e^{tg(w)}h_N(y)f^\circ(w)\dd w}
 \le e^{2+Ca^2}f^\circ(z),\qquad w=(y,v')\,.
\end{equation}
Here, we used~\eqref{eq:given-gibbs-law}. Thus, the spatial marginal of $\beta_t$ is bounded uniformly in $t$. Differentiating twice and applying~\eqref{eq:cavity-gibbs-variance} to $g-m$, we obtain
\begin{equation}
 \Lambda''(t)=\Var_{Q_{N,t}}(F-Nm)
 \le CN\int(g-m)^2\beta_t\dd z\le C'N\sigma^2\,.
\end{equation}
Integrating twice, for $0<t\le1/\|g\|_\infty$, we obtain
\begin{equation}
 Q_N(\pm(F-Nm)>Nu)\le e^{-Ntu+\Lambda(\pm t)}
 \le e^{-Ntu+C'N\sigma^2t^2/2}\,.
\end{equation}
Taking $t=\min\{u/(C'\sigma^2),1/\|g\|_\infty\}$ bounds each tail by $e^{-Ntu/2}$. Adding the two bounds proves~\eqref{eq:gibbs-bernstein}.
\end{proof}

\subsection{Exterior field estimates}\label{sec:exterior-response}
To estimate $\widehat D_a$ outside a ball containing the particles, we first replace the particle positions by those of the synchronous characteristics. We are left with the fluctuation of the reference field
\begin{equation}
 \mathcal F_a(t)=\widehat{\K}_a*\left(\frac1N\sum_{i=1}^N\delta_{\bar x_i^t}-\rho_\nu^t\right).
\end{equation}
In the plane, we have $|\K(x)|=|x|^{-1}$, so the kernel is not square integrable at infinity. We use the equality of the two masses to subtract the same field from each term before estimating its spatial norm.

\begin{lemma}[Exterior reference and response estimates]\label{lem:exterior-reference-concentration}\label{lem:exterior-response-cancellation}
Let $\mathsf d\ge2$, $0\le\nu\le1$, $0<a\le1$ and suppose that Assumption~\ref{ass:reference} holds.

\smallskip
\noindent\textup{(i)} Assume~\eqref{eq:initial-data-stretched-gaussian-envelope}. We take $a\ge N^{-1/\mathsf d}$ for $\mathsf d\ge3$ and $a\ge\sqrt{L_N/N}$ for $\mathsf d=2$. For every $D>0$, there exists $C_D\ge1$ such that under the joint product law $P_N$ of the data and noises, with probability at least $1-N^{-D}$, simultaneously for
\begin{equation}
 R\ge R_0\coloneqq C_D L_N^{1/\min\{\gamma_0,2\}}\,,\qquad
 2\le m\le\max\{2,L_N\}\,,
\end{equation}
we have
\begin{equation}\label{eq:exterior-reference-concentration}
 \max_i\sup_{t\le T}(|\bar x_i^t|+|\bar v_i^t|)\le R/4,\qquad
 \sup_{t\le T}\|\1_{\{|x|>R\}}\mathcal F_a(t)\|_m\le C_Da\,.
\end{equation}
Conditioning on an initial event of $P_N$-probability at least $1/2$ increases the exceptional probability by at most a factor of two.

\smallskip
\noindent\textup{(ii)} We couple the auxiliary dynamics~\eqref{eq:aux}, with either local force and either order of convolution, to~\eqref{eq:reference} with the same initial phases and noises. We fix $0<H\le T$ and $R\ge1$. On every path such that $|\widetilde x_i^s|,|\bar x_i^s|\le R/4$ for every $i$ and $s\le H$, we have for $0\le t\le H$ and $2\le m\le\infty$,
\begin{equation}\label{eq:exterior-transport}
 \|\1_{\{|x|>R\}}(\widehat D_a-\mathcal F_a)(t)\|_m
 \le CR^{\mathsf d/m-\mathsf d}X(t),\qquad
 X(t)=\frac1N\sum_i|\widetilde x_i^t-\bar x_i^t|\,.
\end{equation}
If also $R\ge C_T$ and $|\widetilde v_i^s|\le R/C_T$ for all $i$ and $s\le H$, then
\begin{equation}\label{eq:exterior-response}
 \|\1_{\{|x|>R\}}\mathcal C(t)\|_m
 \le C_T R^{\mathsf d/m-\mathsf d}\int_0^t(t-s)\frac1N\sum_i|c_i(s)|\dd s\,.
\end{equation}
The constants depend only on $\mathsf d,T,\phi$ and the bounds of Assumption~\ref{ass:reference}, and in \textup{(i)} also on~\eqref{eq:initial-data-stretched-gaussian-envelope} and $D$.
\end{lemma}

\begin{proof}
For $|x|>R$, $|y|\le R/2$ we have $|D\widehat\K_a(x-y)|\le C|x|^{-\mathsf d}$ by~\eqref{eq:local-kernel-bounds}. For $2\le m<\infty$,
\begin{equation}
 \|\1_{\{|x|>R\}}|x|^{-\mathsf d}\|_m
 =\left(\frac{|\mathbb S^{\mathsf d-1}|}{\mathsf d(m-1)}\right)^{1/m}
 R^{\mathsf d/m-\mathsf d}\le CR^{\mathsf d/m-\mathsf d}\,.
\end{equation}
The bound also holds for $m=\infty$.

\smallskip
\noindent\emph{Part \textup{(ii)}. Transport and response.}
The two copies of $\widehat\K_a*\rho_\nu^t$ cancel in $\widehat D_a-\mathcal F_a$. By the mean-value formula, for $|x|>R$,
\begin{equation}
 |(\widehat D_a-\mathcal F_a)(t,x)|
 \le\frac1N\sum_i|\widehat\K_a(x-\widetilde x_i^t)-\widehat\K_a(x-\bar x_i^t)|
 \le C|x|^{-\mathsf d}X(t)\,.
\end{equation}
This proves~\eqref{eq:exterior-transport}. For the response, let $X^0$ be the terminal position of the deterministic characteristic in the field~$E^a$ starting at $\widetilde z_i^s$ at time~$s$. Under the additional velocity bound,
\begin{equation}
 |X^0|\le R/4+TR/C_T+T^2\|E^a\|_\infty/2\le R/2
\end{equation}
for $C_T$ sufficiently large. It follows from~\eqref{eq:kinetic-kernel-smoothing}, also at $\nu=0$ by Lemma~\ref{lem:kinetic-kernel-L2-smoothing}, that
\begin{equation}
 |\mathcal C(t,x)|\le C_T|x|^{-\mathsf d}
 \int_0^t(t-s)\frac1N\sum_i|c_i(s)|\dd s\qquad(|x|>R)\,.
\end{equation}
Taking the exterior norm, we obtain~\eqref{eq:exterior-response}.

\smallskip
\noindent\emph{Part \textup{(i)}. Projection of the reference positions.}
It suffices to prove~\eqref{eq:exterior-reference-concentration} at $R=R_0$. Increasing $R$ relaxes the first bound and decreases the norm in the second. We work under $P_N$ and write $\alpha=\min\{\gamma_0,2\}$, so $R=C_DL_N^{1/\alpha}$. By~\eqref{eq:reference} and boundedness of the field,
\begin{equation}
 \sup_{t\le T}(|\bar x_i^t|+|\bar v_i^t|)
 \le C_T\left(1+|x_i^\circ|+|v_i^\circ|+\sup_{t\le T}|W_i(t)|\right).
\end{equation}
By~\eqref{eq:initial-data-stretched-gaussian-envelope} and reflection in each Brownian coordinate, the probability that the left-hand side exceeds $u\ge1$ is at most $C_Te^{-c_Tu^\alpha}$. Let $\Omega_R$ be the event of the first bound in~\eqref{eq:exterior-reference-concentration}.

In the bounded differences inequality, a replacement need not preserve $\Omega_R$. It could put a particle next to the observation point outside $B_R$. We therefore project each $\bar x_i^t$ onto $\overline B_{R/4}$. The projections $Y_i(t)$ remain independent and agree with $\bar x_i^t$ on $\Omega_R$. A union bound and integration of the one-particle tail give
\begin{align}
 P_N(\Omega_R^c)&\le C_TNe^{-c_TR^\alpha}\,,\\
 \E\left[\sup_{t\le T}|\bar x_i^t-Y_i(t)|\right]
 &\le C_T\int_{R/4}^\infty e^{-c_Tu^\alpha}\dd u\le C'_Te^{-c'_TR^\alpha}\,.
\end{align}

To preserve the cancellation at infinity, we set
\begin{equation}
 H_y(x)=\widehat\K_a(x-y)-\widehat\K_a(x),\qquad
 U_t(x)=\frac1N\sum_i\big(H_{Y_i(t)}(x)-\E[H_{Y_i(t)}(x)]\big)\,.
\end{equation}
The centering in $U_t$ uses the unconditional law of the projected positions. Since $\bar x_1^t$ has density $\rho_\nu^t$, on $\Omega_R$ we have
\begin{equation}
 \mathcal F_a(t,x)=U_t(x)
 +\E\left[\widehat\K_a(x-Y_1(t))-\widehat\K_a(x-\bar x_1^t)\right].
\end{equation}
By the mean-value formula, translation invariance and~\eqref{eq:local-kernel-bounds}, the $L^m$ norm of the last expectation is at most
\begin{equation}
 \|D\widehat\K_a\|_m\,\E|\bar x_1^t-Y_1(t)|
 \le C_Ta^{-\mathsf d+\mathsf d/m}e^{-c'_TR^\alpha}\,.
\end{equation}
Indeed, splitting the integral at $|x|=a$ gives $\|D\widehat\K_a\|_m^m\le C^ma^{\mathsf d-\mathsf d m}$ uniformly for $2\le m<\infty$. Since $a^{-\mathsf d}\le N$, we may choose $C_D$ so that the error is at most $a$ and $P_N(\Omega_R^c)\le N^{-D}/2$.

\smallskip
\noindent\emph{Concentration at a fixed time.}
Let $\|\cdot\|_{m,>R}$ denote the $L^m$ norm on $\{|x|>R\}$. For $|y|\le R/4$, the derivative bound at the start of the proof gives
\begin{equation}
 |H_y(x)|\le CR|x|^{-\mathsf d}\quad(|x|>R),\qquad
 \|H_y\|_{m,>R}\le CS,\qquad S=R^{1-\mathsf d+\mathsf d/m}\le1\,.
\end{equation}
We fix $t$ and $|x|>R$. Replacing $Y_i(t)$ changes each component of $U_t(x)$ by at most $2CR|x|^{-\mathsf d}/N$. The sum of the squared bounds is $4C^2R^2|x|^{-2\mathsf d}/N$. If $|U_t(x)|>u$, some component has absolute value greater than $u/\sqrt{\mathsf d}$. Applying the bounded differences inequality~\cite[Lemma~1.2]{McDiarmid} to each centered component and summing, we obtain, for $u>0$,
\begin{align}
 P_N(|U_t(x)|>u)
 &\le 2\mathsf d\exp\left(-\frac{2u^2/\mathsf d}{4C^2R^2|x|^{-2\mathsf d}/N}\right)
 =2\mathsf d\exp\left(-\frac{Nu^2|x|^{2\mathsf d}}{2\mathsf d C^2R^2}\right).
\end{align}
Putting $c=1/(2\mathsf d C^2)$ and integrating the tail and then in space gives
\begin{align}
 \E[|U_t(x)|^m]
 &\le 2\mathsf d\,\Gamma(1+m/2)
       \left(\frac{R^2}{cN|x|^{2\mathsf d}}\right)^{m/2}
 \le\big(CR|x|^{-\mathsf d}\sqrt{m/N}\big)^m\,,\\
 \E[\|U_t\|_{m,>R}]
 &\le\left(\int_{|x|>R}\E[|U_t(x)|^m]\dd x\right)^{1/m}
 \le CS\sqrt{m/N}\,.
\end{align}
By the reverse triangle inequality, replacing one position changes $\|U_t\|_{m,>R}$ by at most $2CS/N$. The sum of the squared bounds is now $4C^2S^2/N$. A second application of the same inequality of McDiarmid gives
\begin{equation}
 P_N\big(\|U_t\|_{m,>R}>\E[\|U_t\|_{m,>R}]+u\big)
 \le 2\exp\left(-\frac{Nu^2}{2C^2S^2}\right).
\end{equation}

\smallskip
\noindent\emph{Uniformity in time and in the exponent.}
It suffices to use the preceding estimate for $m=2$ and $m=\max\{2,L_N\}$. In fact,
\begin{equation}
 Na^2\ge\begin{cases}
 L_N&\mathsf d=2\,,\\
 N^{1-2/\mathsf d}&\mathsf d\ge3
 \end{cases}
 \qquad\Longrightarrow\qquad
 S\sqrt{m/N}\le Ca
\end{equation}
for both exponents, since $S\le1$ and $L_N\le C_{\mathsf d}N^{1-2/\mathsf d}$ for $\mathsf d\ge3$. On a mesh of width at most~$N^{-4}$ with $1+\lceil TN^4\rceil$ points, taking $u=Ka$ bounds the exceptional probability for the two exponents by
\begin{equation}
 4(1+\lceil TN^4\rceil)e^{-cK^2Na^2}\le N^{-D}/2
\end{equation}
for $K$ sufficiently large depending on $D$ and the data.

Projection is $1$-Lipschitz. On $\Omega_R$, we have $|Y_i(t)-Y_i(s)|\le R|t-s|/4$, while unconditionally $\E|Y_i(t)-Y_i(s)|\le C_T|t-s|$ by the bound on the mean speed. Applying the exterior derivative bound to the empirical average and its mean, we obtain on $\Omega_R$
\begin{equation}
 \|U_t-U_s\|_{m,>R}
 \le C_T(R+1)R^{\mathsf d/m-\mathsf d}|t-s|
 \le C_TS|t-s|\,.
\end{equation}
Thus, in passing from the mesh to the entire time interval, we make an error of at most $C_TN^{-4}\le C_Ta$. Adding the projection error proves~\eqref{eq:exterior-reference-concentration} at the two endpoints on the same event. Interpolation gives all intermediate exponents. Finally, if $P_N(A)\ge1/2$, then $P_N(E\mid A)\le2P_N(E)$ for the exceptional event~$E$.
\end{proof}

We can now estimate the spatial norm of the discrepancy using a bound for the remainder only on $B_R$. The order of the estimates is important. We first control the clipped forces along the particles by Proposition~\ref{prop:label-response}. The exterior field enters only in the passage to the spatial norm.

\Needspace{13\baselineskip}
\begin{corollary}[Tracking from a field bound in a ball]\label{prop:fixed-m-tracking}\label{lem:integrated-local-response}
In the setting of Section~\ref{ssec:response}, we take $0<a\le1$, $0<H\le T$, $R\ge\max\{1,2a\}$, and $r\ge0$.

\smallskip
\noindent\textup{(i)} We consider a path along which $\max_i\sup_{s\le H}|\widetilde x_i^s|\le R/4$ and
\begin{align}
 \sup_{0\le s\le t\le H}
 \left(\|\phi_a*\widetilde\mu_N^x(s)\|_\infty+\|\phi_a*\Lambda_{s,t}\|_\infty\right)
 &\le C_{\rm occ}\,,\\
 \sup_{s\le H}\|\mathcal R_{a,\phi}(s)\|_{L^\infty(B_R)}&\le r\,.
\end{align}
Then~\eqref{eq:label-response}--\eqref{eq:fixed-m-tracking} hold and, for $0\le t\le H$,
\begin{align}
 X(t)&\le C_T\left((a^2+r)t^2+\int_0^t(t-s)H_{\loc}(s)\dd s\right),\\
 \|D_a(t)\|_{L^\infty(B_{R-3a/2})}
 &\le C_Tr\exp\big(C_T(H^2\log(2/a))^{1/3}\big)\,.
\end{align}
For the twofold convolution, we may replace $B_{R-3a/2}$ by $B_{R-a/2}$. If the last bound is at most $B$, the auxiliary and corresponding unclipped systems agree on $[0,H]$.

\smallskip
\noindent\textup{(ii)} Suppose in addition that $\max_i\sup_{s\le H}|\bar x_i^s|\le R/4$ and, for some $2\le m<\infty$ and $\eta\ge0$,
\begin{equation}
 \sup_{s\le H}\|\1_{\{|x|>R\}}\mathcal F_a(s)\|_m\le\eta\,.
\end{equation}
Then for $0\le t\le H$,
\begin{equation}\label{eq:coupled-field-bound}
 \|\widehat D_a(t)\|_m
 \le C_T\left[r\big(R^{\mathsf d/m}+\cosh(\kappa t\sqrt m)-1\big)
 +\eta+R^{\mathsf d/m-\mathsf d}X(t)\right].
\end{equation}
Here, $C_T$ and $\kappa>0$ depend only on $\mathsf d,T,\phi,C_{\rm occ}$ and the bounds of Assumption~\ref{ass:reference}. In particular, they are independent of $m$.
\end{corollary}

\begin{proof}
\emph{Part \textup{(i)}.}
Since $R/4+3a/2\le R$, the balls about the auxiliary positions in Proposition~\ref{prop:label-response} lie in $B_R$. We thus obtain~\eqref{eq:label-response}--\eqref{eq:fixed-m-tracking}. Integrating the velocity bound in~\eqref{eq:phase-time-integral} and interchanging the time integrals, we obtain
\begin{align}
 X(t)&\le\int_0^t V(u)\dd u
 \le C_T\int_0^t\left((a^2+r)u+\int_0^uH_{\loc}(s)\dd s\right)\dd u\notag\\
 &\le C_T\left((a^2+r)t^2+\int_0^t(t-s)H_{\loc}(s)\dd s\right).\label{eq:coupled-position-bound}
\end{align}
The estimate~\eqref{eq:field-at-point} applies at every $\xi$ with $\xi-\supp\varphi_a\subset B_R$. The outer kernel $\varphi_a$ is supported in $B_{a/2}$ for the twofold convolution and in $B_{3a/2}$ for the fourfold convolution. This proves the asserted field bounds. By continuity of~$D_a(t,\cdot)$, the bounds extend to~$\overline B_{R-a/2}$ and~$\overline B_{R-3a/2}$, respectively. Since~$R-3a/2\ge R/4$, both closed balls contain the auxiliary positions, including when~$R=2a$. The agreement criterion of Proposition~\ref{prop:label-response} therefore applies.

\smallskip
\noindent\emph{Part \textup{(ii)}.}
On $B_R$, we use $\widehat D_a=\mathcal R_{a,\phi}+\mathcal C$ from~\eqref{eq:field-identity}. By~\eqref{eq:response-time-integral} and~\eqref{eq:label-response} with $p=m$,
\begin{align}
 \|\widehat D_a(t)\|_{L^m(B_R)}
 &\le r|B_R|^{1/m}+C_Tmr\int_0^t(t-s)\cosh(\kappa s\sqrt m)\dd s\notag\\
 &=r|B_R|^{1/m}+\frac{C_Tr}{\kappa^2}\big(\cosh(\kappa t\sqrt m)-1\big)\,.
\end{align}
On the complement of $B_R$, the second position bound allows us to use~\eqref{eq:exterior-transport}, giving
\begin{equation}
 \|\1_{\{|x|>R\}}\widehat D_a(t)\|_m
 \le\eta+CR^{\mathsf d/m-\mathsf d}X(t)\,.
\end{equation}
Adding the two estimates proves~\eqref{eq:coupled-field-bound}.
\end{proof}

Since $R^{\mathsf d/m-\mathsf d}\le1$, combining~\eqref{eq:coupled-field-bound} and~\eqref{eq:coupled-position-bound} gives
\begin{align}
 \|\widehat D_a(t)\|_m+X(t)
 &\le C_T\bigg[r\big(R^{\mathsf d/m}+\cosh(\kappa t\sqrt m)-1\big)+\eta\notag\\
 &\qquad\qquad+\int_0^t(t-s)(H_{\loc}(s)+a^2)\dd s\bigg]\,.
\end{align}
Compared with~\eqref{eq:field-lp-response}, we obtain the volume factor $R^{\mathsf d/m}$ in place of $N^{2\mathsf d/m}$ and can take $m=2$ also in the plane. Here, we require confinement of both families of positions and a separate estimate of the exterior reference field.

\Needspace{24\baselineskip}
\begin{remark}[Expectation of the integrated local force]\label{rem:expected-local-force}
For any law $Q$ of the trajectories and $0<h_0\le H$, we obtain by Tonelli's theorem
\begin{align}
 \E_Q[J_{h_0}]&=\int_0^H\frac{\E_Q[H_{\loc}(s)]}{\max(s,h_0)}\dd s\notag\\
 &\le\left(\int_0^{h_0}\frac{\dd s}{h_0}+\int_{h_0}^H\frac{\dd s}s\right)
 \sup_{s\le H}\E_Q[H_{\loc}(s)]
 =\big(1+\log(H/h_0)\big)\sup_{s\le H}\E_Q[H_{\loc}(s)]\,.
\end{align}

Suppose now that the hypotheses of Proposition~\ref{prop:hierarchy} hold. We claim that $\sup_{s\le H}\E_{\widetilde\Pp}[H_{\loc}(s)]\le C_Ta$. Let $q=\max\{2\mathsf d,\lceil L_N\rceil\}$ and write $m_0>\mathsf d$ for the spatial weight exponent in~\eqref{eq:product-observables}. For each $i\ne j$, apply that estimate to the absolute force of the pair. Integrating the two velocities, bounding one spatial weight by one and using~\eqref{eq:local-force-lq} and~\eqref{eq:smooth-core-comparison}, we obtain
\begin{align}
 \E_{\widetilde\Pp}|\tilde\K_{\loc}(\widetilde x_i^s-\widetilde x_j^s)|
 &\le C_T\left(\int\la x\ra^{-m_0}\int|\tilde\K_{\loc}(x-y)|^{q'}\dd y\dd x\right)^{1/q'}\notag\\
 &\le C_T\|\tilde\K_{\loc}\|_{q'}\le C_Ta^{1-\mathsf d/q}\le C'_Ta\,.
\end{align}
Indeed, since $a\ge N^{-1/\mathsf d}$, we have $a^{-\mathsf d/q}\le N^{1/q}\le e$. Summing over $i\ne j$ and dividing by $N^2$ proves the claim.

Let $\mathcal G$ be any event on which the hypotheses of Corollary~\ref{prop:fixed-m-tracking}\textup{(i)} hold with fixed constants. Multiplying~\eqref{eq:integrated-local-response} by $\1_{\mathcal G}$ before taking expectations and using $J_{h_0}\ge0$, we obtain
\begin{align}
 \E_{\widetilde\Pp}\left[\1_{\mathcal G}\sup_{h_0\le h\le H}\frac{\widetilde D_N(h)}h\right]
 &\le C_T\left(r+a^2+\E_{\widetilde\Pp}[J_{h_0}]\right)\notag\\
 &\le C'_T\big(r+a[1+\log(H/h_0)]\big)\,.
\end{align}
Here, the constants depend on the data of Proposition~\ref{prop:hierarchy} and on $C_{\rm occ}$. To obtain a conditional expectation given $\mathcal G$ of positive probability, we divide by $\widetilde\Pp(\mathcal G)$.
\end{remark}

\clearpage

\section{The transition from Gaussian to nearest-neighbor tails in the plane}\label{app:planar-tails}

We return to the question in Section~\ref{ssec:force-tails}. Given that the force fluctuation has magnitude larger than~$u$, what is the probability that the nearest neighbor alone exerts a force of magnitude larger than~$u$, in the same units?

Up to a rotation and a constant, the velocity induced by a point vortex is the planar Coulomb force. For independent uniformly distributed vortices, Chavanis and Sire~\cite[(34), (49)--(50)]{ChavanisSire} match the Gaussian and algebraic parts of the density of the velocity vector. They find a transition at order~$\sqrt{\log\log N}$ in units of the Gaussian scale. We compare the tails obtained by integration over the exterior of a ball. The distinction matters when we locate the transition beyond leading order. For sums of real random variables, Rozovskii's theorem gives conditions under which the tail is asymptotic to the sum of a Gaussian tail and the contribution of one large summand (see~\cite[Theorem~2.1 and Example~2.2]{BergerBirknerYuan2024}). We need the tail of a vector norm and the probability that this norm and the largest individual force both exceed~$u$.

Let~$x_1^\circ,\ldots,x_N^\circ$ be independent with common probability density~$\rho$ on~$\R^2$. We fix a finite Lebesgue point~$x$ of~$\rho$ with~$\lambda=\rho(x)>0$. Under~$\Pp_x=\Pp(\,\cdot\mid x_i^\circ=x)$, the other positions remain independent with density~$\rho$. We write~$\E_x$ for the corresponding expectation. We set~$n=N-1$ and~$b=\sqrt{N\log N}$. For~$j\ne i$, set~$Y_j=\K(x-x_j^\circ)-E(x)$ and~$Z_j=Y_j/b$. In the notation of~\eqref{initial-path:initial-force} and Section~\ref{ssec:force-tails},
\begin{equation}
 Q_i=\sum_{j\ne i}Z_j-\frac{E(x)}b\,,\qquad L=\frac1b\max_{j\ne i}|\K(x-x_j^\circ)|\,.
\end{equation}
We write~$Y$ for a vector with the common law of the~$Y_j$. By~\eqref{eq:force-nearest-asymptotic},
\begin{equation}
 \Pp_x(L>u)\simeq\frac nN\frac{\pi\lambda}{u^2\log N}\qquad(u\to\infty)\,.
\end{equation}
To compare this probability with the contribution of many small forces, we need a Gaussian approximation with a relative error tending to zero at a diverging threshold. Convergence in law at fixed thresholds does not give such an estimate. We shall see that even the error in replacing the covariance by its limit can affect the answer.

\begin{theorem}[Planar force tails at diverging thresholds]\label{ext:critical-force-crossover}\label{ext:critical-covariance-tail}%
\label{ext:critical-nearest-tail}%
\label{ext:critical-supercritical-condition}%
\label{ext:critical-nearest-event}%
\label{ext:critical-large-force-tail}%
\label{ext:critical-subcritical-condition}%
\label{ext:critical-gaussian-moderate-tail}%
\label{ext:critical-nearest-shell}%
\label{ext:critical-centered-covariance}%
\label{ext:critical-window-small-cutoff}%
\label{eq:planar-truncated-force-moments}\label{ext:critical-relative-small}
Let~$\mathsf d=2$ and let~$x$ be a finite Lebesgue point of~$\rho$ with~$\lambda=\rho(x)>0$. We set~$\sigma^2=\pi\lambda/2$ and
\begin{equation}\label{ext:critical-truncated-covariance}
 \Sigma_N=\frac n{b^2}\operatorname{Cov}_x(Y\1_{|Y|\le b})\longrightarrow\sigma^2I_2\,,\qquad \law(G_N)=\mathcal N(0,\Sigma_N)\,.
\end{equation}
For any~$u=u_N\to\infty$ as~$N\to\infty$, we set~$A=1/(u^2\log N)$, $t=u^2/(\pi\lambda)$, and~$D=\log\log N$. Then
\begin{align}
 \Pp_x(|Q_i|>u)&=(1+o(1))\left(\Pp(|G_N|>u)+\frac{n\pi\lambda}N A\right)\,,\label{ext:critical-covariance-sum-tail}\\
 \Pp_x(|Q_i|>u,L>u)&\simeq\Pp_x(L>u)\simeq\frac{n\pi\lambda}N A\,.\label{ext:critical-joint-nearest-tail}
\end{align}
For~$t\le2D$, uniformly in~$u^{-12}\le y\le u^{-3}$,
\begin{equation}\label{ext:critical-window-no-jump}
 \Pp_x\Big(|Q_i|>u,\ \max_{j\ne i}|Z_j|\le y\Big)\simeq\Pp(|G_N|>u)\,.
\end{equation}
If~$\liminf_{N\to\infty}t/D>1$, then
\begin{equation}
 \Pp_x\big(\{|Q_i|>u\}\triangle\{L>u\}\big)=o(A)\,.
\end{equation}
If~$\limsup_{N\to\infty}t/D<1$, then
\begin{equation}
 \frac1{u^2}\log\Pp_x(|Q_i|>u)\longrightarrow-\frac1{\pi\lambda}\,,\qquad
 \frac{\Pp_x(|Q_i|>u)}{\Pp_x(L>u)}\longrightarrow\infty\,.
\end{equation}
\end{theorem}

We write~$p_N(t)=\Pp(|G_N|>\sqrt{\pi\lambda t})$. Dividing~\eqref{ext:critical-joint-nearest-tail} by~\eqref{ext:critical-covariance-sum-tail} and using~$\pi\lambda A=e^{-D}/t$, we obtain
\begin{equation}
 \Pp_x(L>u\mid |Q_i|>u)=\frac{1+o(1)}{1+\mathcal R_N(t)}\,,\qquad
 \mathcal R_N(t)=\frac Nn t e^D p_N(t)\,.
 \label{eq:planar-conditional-neighbor}
\end{equation}
By the last two assertions of the theorem, this probability tends to one if~$\liminf_{N\to\infty}t/D>1$ and to zero if~$\limsup_{N\to\infty}t/D<1$.

\Needspace{8\baselineskip}
\begin{proof}
As in the proof of Proposition~\ref{ext:holtsmark-nearest-neighbor}, we delete the summands~$Z_j$ of magnitude larger than a cutoff~$y$. Let~$H_y=\{\max_{j\ne i}|Z_j|>y\}$. On samples with a deletion, our aim is to show that
\begin{equation}
 \Pp_x\big((\{|Q_i|>u\}\cap H_y)\triangle\{L>u\}\big)=o(A)\,.
\end{equation}
This will give the joint probability in~\eqref{ext:critical-joint-nearest-tail} even when it is much smaller than the total probability in~\eqref{ext:critical-covariance-sum-tail}. In the plane, the samples with \emph{no} deletion may account for most of the tail. We begin with this contribution.

\emph{Truncation.} The covariance limit in~\eqref{ext:critical-truncated-covariance} is proved in Remark~\ref{rem:force-fixed-sample-plane}. More precisely, the annular integral in the proof of Theorem~\ref{ext:holtsmark-integrable-density} and the comparison of the two cutoffs in that remark give
\begin{equation}
 \operatorname{Cov}_x(Y\1_{|Y|\le R})=\pi\lambda I_2\log R+o_x(\log R)\qquad(R\to\infty)\,.
\end{equation}
By~\eqref{eq:force-one-source}, $F(r)=\Pp_x(|Y|>r)\le C_x\min(1,r^{-2})$. Thus, for~$R\ge2$,
\begin{subequations}\label{ext:critical-window-input}
\begin{align}
 \E_x[|Y|\1_{|Y|>R}]&=RF(R)+\int_R^\infty F(r)\dd r\le C_x/R\,,\\
 \E_x[|Y|^3\1_{|Y|\le R}]&\le3\int_0^R r^2 F(r)\dd r\le C_xR\,.
\end{align}
\end{subequations}
We set~$X_j=Z_j\1_{|Z_j|\le y}$ and~$\xi_j=X_j-\E_xX_j$. We work throughout under~$\Pp_x$, setting
\begin{equation}
 S=\sum_{j\ne i}\xi_j\,,\qquad m=\sum_{j\ne i}\E_xX_j-\frac{E(x)}b\,,\qquad
 B=\operatorname{Cov}_x(S)\,,\qquad V=\lambda_{\max}(B)\,.
\end{equation}
Then~$Q_i=S+m$ on~$H_y^c$. For~$by\ge2$, using~$\E_xY=0$ and~\eqref{ext:critical-window-input} at~$R=by$, we obtain
\begin{align}
 \mu\coloneqq n F(by)&\le\frac{C_x}{y^2\log N}\,,\\
 |m|&\le\frac nb\E_x[|Y|\1_{|Y|>by}]+\frac{|E(x)|}b\le\frac{C_x}{y\log N}+\frac{|E(x)|}b\,,\\
 \sum_{j\ne i}\E_x|\xi_j|^3&\le\frac{8n}{b^3}\E_x[|Y|^3\1_{|Y|\le by}]\le\frac{C_xy}{\log N}\,.
\end{align}
Here,~$\mu$ is the expected number of deletions.

\emph{An exponential bound.} We shall replace the~$\xi_j$ one at a time by independent centered Gaussian vectors~$g_j$ with the same covariance~$B/n$. We take the~$g_j$ independent of the sample. We need the same tail bound at each step. Let~$\widetilde S$ be a sum containing, for each~$j\ne i$, either~$\xi_j$, $g_j$ or neither, with the choice fixed in advance. For~$0<a<1$ and~$v>0$, we claim that
\begin{equation}\label{ext:critical-vector-Bernstein}
 \Pp_x(|\widetilde S|>v)\le C_a\exp\left(-\frac{a^2v^2}{2V+4yv/3}\right)\,.
\end{equation}
If~$V=0$, then~$\widetilde S=0$ almost surely. Suppose~$V>0$. For~$U=e\cdot\xi_j$ with~$|e|=1$, we have~$|U|\le2y$ and~$\E_x U=0$. Using~$k!\ge2\cdot3^{k-2}$ for~$k\ge2$, we find, for~$0<s<3/(2y)$,
\begin{equation}
 \log\E_x e^{sU}\le\sum_{k\ge2}\frac{s^k(2y)^{k-2}}{k!}\E_x U^2
 \le \frac{s^2\E_x U^2}{2(1-2ys/3)}\,.
\end{equation}
For~$U=e\cdot g_j$, the left-hand side equals~$s^2\E_xU^2/2$. Since the variances of the projections sum to at most~$V$, independence and Markov's inequality with~$s=av/(V+2yav/3)$ give
\begin{equation}
 \Pp_x(e\cdot \widetilde S>av)\le\exp\left(-\frac{a^2v^2}{2V+4yav/3}\right)\,.
\end{equation}
Summing over a finite set of directions such that~$\max_e e\cdot z\ge a|z|$ for all~$z\in\R^2$ proves~\eqref{ext:critical-vector-Bernstein}.

\Needspace{8\baselineskip}
\emph{The Gaussian contribution.} Suppose~$t\le2D$ and~$u^{-12}\le y\le u^{-3}$. Since~$u=O_x(\sqrt D)$, we have~$by\to\infty$ and~$u|m|=o(1)$. We compare the covariances at the two cutoffs~$by$ and~$b$. Bounding the second moment on the intervening shell and then the two squared means, we obtain
\begin{align}
 \norm{B-\Sigma_N}
 &\le\frac n{b^2}\left((by)^2F(by)+2\int_{by}^b rF(r)\dd r+2(\E_x|Y|)^2\right)\notag\\
 &\le C_x\frac{1+\log(1/y)}{\log N}=o(u^{-2})\,.
\end{align}
In particular, $V=\sigma^2+o(1)$.

To see the precision we need, let~$G$ be a standard Gaussian vector in~$\R^2$. Its direction is uniform on~$\mathbb S^1$, independent of its radius, and~$\Pp(|G|>r)=e^{-r^2/2}$ for~$r\ge0$. Conditioning on this direction, we obtain, for every positive definite matrix~$C$,
\begin{equation}\label{eq:force-polar-Gaussian}
 \Pp(|C^{1/2}G|>r)=\frac1{2\pi}\int_{\mathbb S^1}\exp\left(-\frac{r^2}{2\omega\cdot C\omega}\right)\dd\omega\,.
\end{equation}
At~$r=u$, $C=\Sigma_N$, the integrand in~\eqref{eq:force-polar-Gaussian} is at least~$e^{-9t/8}$ for large~$N$ by~\eqref{ext:critical-truncated-covariance}. On the other hand, with~$a=9/10$, the exponent in the bound~\eqref{ext:critical-vector-Bernstein} at~$v=u-2$ has magnitude~$(81/100+o(1))t$ since~$uy=o(1)$. Thus, for any of the sums~$\widetilde S$ considered there,
\begin{equation}
 p_N(t)\ge e^{-9t/8}\,,\qquad \Pp_x(|\widetilde S|>u-2)\le C e^{-3t/4}\,.
\end{equation}

We now compare the two tail probabilities by Lindeberg's replacement argument (see, e.g.~\cite[Section~2]{ChatterjeeLindeberg}). Near~$t=2D$, a bound on the Taylor remainder by the third moments alone would be too large after division by~$p_N(t)$. We gain a factor by observing that a small summand cannot affect the tail if the sum of the other terms lies well inside the ball.

Let~$\eta$ be a smooth probability density supported in~$B_1$ and put~$h=u^{-2}$, $\eta_h(z)=h^{-2}\eta(z/h)$. For~$r=u\pm(h+|m|)$, set~$f_r=\1_{\{|\cdot|>r\}}*\eta_h$. We have
\begin{equation}
 \1_{\{|z|>r+h\}}\le f_r(z)\le\1_{\{|z|>r-h\}}\,,\qquad
 \norm{D^3 f_r}_\infty\le\norm{D^3\eta_h}_{L^1}\le Ch^{-3}\,.
\end{equation}
We replace the~$\xi_j$ in increasing order of~$j$, skipping~$i$. When we replace~$\xi_j$, the sum of the other terms is
\begin{equation}
 R_j=\sum_{\substack{k<j\\k\ne i}}g_k+\sum_{\substack{k>j\\k\ne i}}\xi_k\,.
\end{equation}
It is independent of both~$\xi_j$ and~$g_j$. Telescoping, we obtain
\begin{equation}
 \E_x f_r(S)-\E_x f_r\Big(\sum_{j\ne i}g_j\Big)
 =\sum_{j\ne i}\E_x\big[f_r(R_j+\xi_j)-f_r(R_j+g_j)\big]\,.
\end{equation}
In the expansion
\begin{equation}
 f_r(R_j+w)=f_r(R_j)+Df_r(R_j)w+\tfrac12 D^2f_r(R_j)[w,w]+\mathcal E_j(w)\,,
\end{equation}
the first three terms have the same conditional expectations given~$R_j$ for~$w=\xi_j$ and~$w=g_j$, since both increments are centered with covariance~$B/n$. If~$|R_j|\le u-2$, then~$|R_j+s\xi_j|\le u-2+2y<r-h$ for all~$0\le s\le1$ and large~$N$. Hence,~$f_r$ vanishes along the whole segment. We obtain
\begin{equation}
 |\mathcal E_j(\xi_j)|\le Ch^{-3}|\xi_j|^3\1_{\{|R_j|>u-2\}}\,,\qquad
 |\mathcal E_j(g_j)|\le Ch^{-3}|g_j|^3\,.
\end{equation}
Since~$\sum_{j\ne i}\E_x|g_j|^3=n^{-1/2}\E|B^{1/2}G|^3=O_x(n^{-1/2})$, independence and the preceding estimates give
\begin{align}
 \frac{\left|\E_x f_r(S)-\E f_r(B^{1/2}G)\right|}{p_N(t)}
 &\le C_x u^6 e^{9t/8}\left(e^{-3t/4}\frac y{\log N}+\frac1{\sqrt n}\right)\notag\\
 &\le C_x u^6\left(y e^{-D/4}+\frac{e^{9D/4}}{\sqrt n}\right)=o(1)\,.
\end{align}
Here, we used~$-D+3t/8\le-D/4$. This is where the restriction~$t\le2D$ enters the relative error estimate.

To remove the smoothing and the mean, observe that
\begin{equation}
 \E_x f_{u+h+|m|}(S)\le\Pp_x(|S+m|>u)\le\E_x f_{u-h-|m|}(S)\,.
\end{equation}
Applying the replacement estimate and then the bounds on~$f_r$ gives
\begin{align}
 \Pp_x(|S+m|>u)&\ge\Pp(|B^{1/2}G|>u+2h+|m|)-o(p_N(t))\,,\\
 \Pp_x(|S+m|>u)&\le\Pp(|B^{1/2}G|>u-2h-|m|)+o(p_N(t))\,.
\end{align}
For either radius, the exponent in~\eqref{eq:force-polar-Gaussian} differs from that for~$p_N(t)$ by at most
\begin{equation}
 C_x\big(u(2h+|m|)+u^2\norm{B-\Sigma_N}\big)=o(1)
\end{equation}
uniformly in~$\omega$, since both smallest eigenvalues tend to~$\sigma^2>0$. Thus,~$\Pp_x(|S+m|>u)\simeq p_N(t)$.

It remains to exclude samples with a deletion. If~$|Z_j|>y$, then~$\xi_j=-\E_x X_j$, so~$|S+m|>u$ implies~$|\sum_{k\ne i,j}\xi_k|>u-2$ for large~$N$. By independence,
\begin{align}
 \Pp_x(|S+m|>u,H_y)
 &\le\sum_{j\ne i}\Pp_x(|Z_j|>y)\Pp_x\Big(\Big|\sum_{k\ne i,j}\xi_k\Big|>u-2\Big)\notag\\
 &\le C_x u^{24}e^{-D-3t/4}=o(p_N(t))\,,
\end{align}
again by~$-D+3t/8\le-D/4$. Since~$Q_i=S+m$ on~$H_y^c$, subtraction proves~\eqref{ext:critical-window-no-jump}.

\emph{Larger thresholds.} Suppose~$t>2D$. We only need to show that~$\Pp_x(|Q_i|>u,H_y^c)$ and~$p_N(t)$ are both~$o(A)$. To make the exponent in~\eqref{ext:critical-vector-Bernstein} larger in magnitude than~$\log(1/A)$, we choose~$y$ so that~$yu$ is small compared with~$u^2/\log(1/A)$. We set
\begin{equation}
 J=\log(1/A)=D+2\log u\,,\qquad y=u/J^2\,.
\end{equation}
For~$J>4$, both~$u/J^2$ and~$u^2/J$ are increasing in~$u$. At~$u=\sqrt{2\pi\lambda D}$, we have~$J=D+\log(2\pi\lambda D)$. Hence,~$by\to\infty$ and~$|m|/u\le C_x AJ^2+|E(x)|/(bu)=o(1)$.

For~$u\le e^{\sqrt{\log N}}$, we have~$\log(by)=(1/2+o(1))\log N$, whence~$V=\sigma^2+o(1)$ by the covariance computation at~$R=by$. It follows that
\begin{equation}
 \frac{2VJ}{u^2}\le\frac{(\pi\lambda+o(1))(D+\log(2\pi\lambda D))}{2\pi\lambda D}=\frac12+o(1)\,.
\end{equation}
For~$u>e^{\sqrt{\log N}}$, integration of the tail gives
\begin{equation}
 V\le\frac{2n}{b^2}\int_0^{by}rF(r)\dd r\le C_x\left(1+\frac{\log u}{\log N}\right)\,,
 \qquad \frac{VJ}{u^2}\le C_x\frac{(1+\log u)\log u}{u^2}=o(1)\,.
\end{equation}
Here, we used~$D\le2\log u$ in the last inequality. In both cases, since~$|m|=o(u)$ and~$yJ/u=1/J$, we have
\begin{equation}
 \frac{(9/10)^2(u-|m|)^2}{2V+4yu/3}
 =\frac{(81/100+o(1))J}{2VJ/u^2+4/(3J)}
 \ge\left(\frac{81}{50}+o(1)\right)J\ge\frac75J
\end{equation}
for all sufficiently large~$N$. By~\eqref{ext:critical-vector-Bernstein} with~$a=9/10$ and~$v=u-|m|$,
\begin{equation}
 \Pp_x(|Q_i|>u,H_y^c)\le\Pp_x(|S|>u-|m|)\le C e^{-7J/5}=o(A)\,.
\end{equation}
Also, by~\eqref{ext:critical-truncated-covariance} and~\eqref{eq:force-polar-Gaussian},
\begin{equation}
 \frac{p_N(t)}A\le\pi\lambda t e^{D-3t/4}\le2\pi\lambda D e^{-D/2}=o(1)\,,
\end{equation}
where we used that~$t e^{-3t/4}$ is decreasing for~$t\ge2D$ and large~$N$.

\emph{One large summand.} We now take~$y=u^{-3}$ for~$t\le2D$ and~$y=u/J^2$ for~$t>2D$. By independence,
\begin{equation}
 \frac1A\Pp_x\big(\#\{j\ne i:|Z_j|>y\}\ge2\big)
 \le\frac{\mu^2}{2A}\le C_x
 \begin{cases}
 u^{14}/\log N\,,& t\le2D\,,\\
 AJ^8\,,& t>2D\,.
 \end{cases}
\end{equation}
Both bounds tend to zero since~$u=O_x(\sqrt D)$ in the first case and~$A=e^{-J}$ in the second.

If~$j$ is the unique deleted index, then
\begin{equation}
 Q_i=\frac{\K(x-x_j^\circ)}b+W_j\,,\qquad
 W_j=\sum_{k\ne i,j}X_k-\frac{2E(x)}b\,.
\end{equation}
One copy of~$E(x)/b$ comes from centering the deleted term and the other from omitting the tagged particle. We define~$W_j$ by the same formula on the whole sample space. Dropping the conditions on the other summands before using independence, we obtain
\begin{align}
 \Pp_x\big(\exists j\ne i\colon |Z_j|>y,\ |W_j|>v\big)
 &\le\sum_{j\ne i}\Pp_x(|Z_j|>y)\Pp_x(|W_j|>v)\notag\\
 &\le\mu\max_{j\ne i}\Pp_x(|W_j|>v)\,.
\end{align}
How should we choose~$v$? To compare the events~$\{|Q_i|>u\}$ and~$\{L>u\}$ when there is one deletion, we need~$v=o(u)$. On the other hand, the last bound must be~$o(A)$. For this, it suffices that $|\E_xW_j|=o(v)$ and that the exponent in~\eqref{ext:critical-vector-Bernstein}, applied to~$W_j-\E_xW_j$ at~$v/2$, exceed~$\log(\mu/A)$ in magnitude by an amount tending to infinity. We take
\begin{equation}
 v=\begin{cases}2\sqrt u\,,& t\le2D\,,\\ u/J^{1/4}\,,& t>2D\,.\end{cases}
 \qquad
 \frac\mu A\le C_x\frac{u^2}{y^2}=C_x\begin{cases}u^8\,,& t\le2D\,,\\ J^4\,,& t>2D\,.\end{cases}
\end{equation}
In either case,~$v=o(u)$ and~$|\E_x W_j|\le C_x/(y\log N)+2|E(x)|/b=o(v)$. For~$t\le2D$, we have~$V=O_x(1)$ and~$yv=o(1)$. For~$t>2D$, we have~$V=O_x(u^2/J)$ and~$yv=u^2/J^{9/4}$. Hence, with~$a=9/10$,
\begin{equation}
 \frac{a^2(v/2)^2}{2V+2yv/3}\ge
 \begin{cases}
 c_x u\,,&t\le2D\,,\\
 c_x\dfrac{u^2/\sqrt J}{u^2/J}=c_x\sqrt J\,,&t>2D\,.
 \end{cases}
\end{equation}
It follows from~\eqref{ext:critical-vector-Bernstein} that
\begin{equation}
 \frac\mu A\max_{j\ne i}\Pp_x(|W_j|>v)
 \le C_x\begin{cases}
 u^8 e^{-c_xu}\,,&t\le2D\,,\\
 J^4 e^{-c_x\sqrt J}\,,&t>2D
 \end{cases}
 \quad\longrightarrow0\,.
\end{equation}

Each undeleted force divided by~$b$ has magnitude at most~$y+|E(x)|/b<u-v$. In particular, $\{L>u\}\subset H_y$. With one deletion and~$|W_j|\le v$, the inequality~$|Q_i|>u$ implies~$L>u-v$, while~$L>u+v$ implies~$|Q_i|>u$. By~\eqref{eq:force-nearest-asymptotic} with multipliers~$1\pm v/u\to1$,
\begin{equation}
 \frac{\Pp_x(u-v<L\le u+v)}A
 =\frac{n\pi\lambda}N\left(\frac1{(1-v/u)^2}-\frac1{(1+v/u)^2}\right)+o(1)=o(1)\,.
\end{equation}
We have thus proved
\begin{align}
 \Pp_x\big((\{|Q_i|>u\}\cap H_y)\triangle\{L>u\}\big)
 &\le\frac{\mu^2}2+\mu\max_{j\ne i}\Pp_x(|W_j|>v)\notag\\
 &\quad+\Pp_x(u-v<L\le u+v)=o(A)\,.
\end{align}

\emph{Conclusion.} Since~$\{L>u\}\subset H_y$, this comparison gives both
\begin{align}
 \Pp_x(|Q_i|>u,L>u)&=\Pp_x(L>u)+o(A)\,,\\
 \Pp_x(|Q_i|>u,H_y)&=\Pp_x(L>u)+o(A)\,.
\end{align}
The first equality proves~\eqref{ext:critical-joint-nearest-tail}. Adding the contribution on~$H_y^c$ to the second equality, we obtain
\begin{equation}
 \Pp_x(|Q_i|>u)=p_N(t)+\frac{n\pi\lambda}N A+o\big(p_N(t)+A\big)\,,
\end{equation}
by~\eqref{ext:critical-window-no-jump} for~$t\le2D$ and the two~$o(A)$ bounds for~$t>2D$. This proves~\eqref{ext:critical-covariance-sum-tail}.

By~\eqref{ext:critical-truncated-covariance} and~\eqref{eq:force-polar-Gaussian}, $\log p_N(t)=-t+o(t)$. As~$\pi\lambda A=e^{-D}/t$,
\begin{equation}
 \log\mathcal R_N(t)=\log\frac{p_N(t)}{n\pi\lambda A/N}=D+\log t-t+o(t)\,.
\end{equation}
If~$\liminf t/D>1$, the right-hand side tends to~$-\infty$. Hence,~$\Pp_x(|Q_i|>u,H_y^c)=o(A)$, and adding this probability to the symmetric difference estimate on~$H_y$ gives the asserted estimate on the whole space. If~$\limsup t/D<1$, the right-hand side tends to~$+\infty$. Thus,~$\Pp_x(|Q_i|>u)\simeq p_N(t)$, giving both remaining limits.
\end{proof}

In what sense does the nearest neighbor account for the fluctuation? Let~$j_*$ be its index. On~$\{L>u\}$, we delete~$Z_{j_*}$ since~$y+|E(x)|/b<u$. Outside a set of probability at most~$\mu^2/2+\mu\max_{j\ne i}\Pp_x(|W_j|>v)=o(A)$, this is the only deletion and
\begin{equation}
 \abs{Q_i-\frac{\K(x-x_{j_*}^\circ)}b}=|W_{j_*}|\le v=o(u)\,.
\end{equation}
In particular, the directions agree up to an error tending to zero. Indeed, by the triangle inequality,
\begin{equation}
 \abs{\frac{Q_i}{|Q_i|}-\frac{\K(x-x_{j_*}^\circ)}{bL}}
 \le\frac{\big||Q_i|-L\big|}{L}+\frac{|W_{j_*}|}{L}\le\frac{2v}u\,.
\end{equation}

We consider now the exceedances for which~$L\le u$. Suppose~$t\le2D$. Since~$L\le u^{-12}+|E(x)|/b<u$ on~$H_{u^{-12}}^c$, the events~$\{L>u\}$ and~$H_{u^{-12}}^c$ are disjoint. By~\eqref{ext:critical-covariance-sum-tail}--\eqref{ext:critical-window-no-jump},
\begin{align}
 \Pp_x(|Q_i|>u,L\le u,H_{u^{-12}})
 &=\Pp_x(|Q_i|>u)-\Pp_x(|Q_i|>u,L>u)\notag\\
 &\quad-\Pp_x(|Q_i|>u,H_{u^{-12}}^c)=o\big(p_N(t)+A\big)\,.
\end{align}
Dividing by~$\Pp_x(|Q_i|>u)$, we see that, apart from a fraction~$o(1)$ of the exceedances, either~$L>u$ and the preceding vector estimate holds, or every centered summand has magnitude at most~$u^{-12}$. For~$t>2D$, the first alternative alone accounts for a fraction tending to one by~\eqref{eq:planar-conditional-neighbor}.

\Needspace{9\baselineskip}
\newtheorem{projectionremark}{Remark}[theorem]
\renewcommand{\theprojectionremark}{\thetheorem\alph{projectionremark}}
\begin{projectionremark}[A lower bound at finite~$N$]\label{rem:planar-projection}
A projection gives a lower bound valid for every threshold, with an absolute error that can exceed the tail probability in the transition region. We write~$\Phi$ for the standard normal distribution function. For all sufficiently large~$N$, all~$u\ge0$ and every unit vector~$e$, we have, with~$r_N=C_x/\log N+|E(x)|/b$,
\begin{equation}\label{ext:critical-Gaussian-lower}
 \Pp_x(|Q_i|>u)\ge1-\Phi\left(\frac{u+r_N}{\sqrt{e\cdot\Sigma_N e}}\right)-\frac{C_x}{\log N}\,.
\end{equation}
Indeed, we take~$y=1$ in the proof above. Then~$B=\Sigma_N$, $|m|\le r_N$ and
\begin{equation}
 \Pp_x(H_1)+\sum_{j\ne i}\E_x|\xi_j|^3\le\frac{C_x}{\log N}\,,\qquad
 s_e^2\coloneqq e\cdot\Sigma_N e\ge\sigma^2/2
\end{equation}
for large~$N$. Since the projections~$e\cdot\xi_j$ are independent and identically distributed, the Berry--Esseen inequality~\cite[Theorem~2 and (27)]{Esseen1942} gives
\begin{align}
 \Pp_x(|Q_i|>u)&\ge\Pp_x(e\cdot S>u+r_N)-\Pp_x(H_1)\notag\\
 &\ge1-\Phi\left(\frac{u+r_N}{s_e}\right)
 -\frac C{s_e^3}\sum_{j\ne i}\E_x|e\cdot\xi_j|^3-\Pp_x(H_1)\,,
\end{align}
which proves~\eqref{ext:critical-Gaussian-lower}.

For~$u\to\infty$ and~$t\le(1-\varepsilon)D$ with~$0<\varepsilon<1$ fixed, this suffices for the logarithmic lower bound in Theorem~\ref{ext:critical-force-crossover}. Indeed, for~$z=(u+r_N)/s_e$, we have~$z^2/2=t(1+o(1))$ uniformly in~$e$ by~\eqref{ext:critical-truncated-covariance}. Integrating the Gaussian density over~$[z,z+1/z]$, we obtain
\begin{equation}
 1-\Phi(z)\ge\frac{c}{z}e^{-z^2/2}\quad(z\ge1)\,,\qquad
 \frac{C_x/\log N}{1-\Phi(z)}\le C_x\sqrt D\,e^{-\varepsilon D+o(D)}\longrightarrow0\,.
\end{equation}
Consequently,~$\liminf_{N\to\infty}u^{-2}\log\Pp_x(|Q_i|>u)\ge-1/(\pi\lambda)$. When the two terms in~\eqref{ext:critical-covariance-sum-tail} are comparable, however, $1-\Phi(z)\le p_N(t)=O_x(A)=o(1/\log N)$.
\end{projectionremark}

We locate the transition by equating the two terms in~\eqref{ext:critical-covariance-sum-tail}, i.e. by solving~$\mathcal R_N(t)=1$ with~$\mathcal R_N$ as in~\eqref{eq:planar-conditional-neighbor}. We seek the large solution. Indeed, for fixed~$c>0$ we have~$\mathcal R_N(ce^{-D})\to c$ by~\eqref{ext:critical-truncated-covariance}, so there is also a solution tending to zero, outside the range of Theorem~\ref{ext:critical-force-crossover}. If we replaced~$\Sigma_N$ by~$\sigma^2 I_2$, we would have~$p_N(t)=e^{-t}$, suggesting a transition at~$D+\log D+o(1)$. We first use~$\Sigma_N$ to locate the center and then estimate its displacement from~$D+\log D$.

\begin{corollary}[The planar transition window]\label{ext:critical-force-window}%
\label{ext:critical-window-scale}%
\label{ext:critical-window-sum-tail}%
\label{ext:critical-window-coefficient}%
\label{ext:critical-window-nearest-fraction}%
\label{ext:critical-window-ball-mass}%
\label{ext:critical-window-covariance}%
\label{eq:planar-truncated-force-covariance}%
\label{eq:planar-gaussian-force-limit}%
\label{eq:planar-conditional-force-mean}
Under the assumptions of Theorem~\ref{ext:critical-force-crossover}, for all sufficiently large~$N$ there is a unique~$t_N>D/2$ such that~$\mathcal R_N(t_N)=1$. We have~$t_N/D\to1$. For~$u^2/(\pi\lambda)=t_N+c_N$, uniformly for bounded~$c_N$,
\begin{equation}
 D\log N\,\Pp_x(|Q_i|>u)=1+e^{-c_N}+o(1)\,,\qquad
 \Pp_x(L>u\mid |Q_i|>u)=\frac1{1+e^{-c_N}}+o(1)\,.
\end{equation}

We set
\begin{equation}
 B_N=D\left(\frac{\Sigma_N}{\sigma^2}-I_2\right)\,,\qquad
 \mathcal I_N=\frac1{2\pi}\int_{\mathbb S^1}e^{\omega\cdot B_N\omega}\dd\omega\,.
\end{equation}
If~$\norm{B_N}=O(1)$, then~$t_N=D+\log D+\log\mathcal I_N+o(1)$. In particular, for~$u^2/(\pi\lambda)=D+\log D+c_N$, uniformly for bounded~$c_N$,
\begin{subequations}\label{eq:planar-anisotropic-window}
\begin{align}
 D\log N\,\Pp_x(|Q_i|>u)&=1+e^{-c_N}\mathcal I_N+o(1)\,,\\
 \Pp_x(L>u\mid |Q_i|>u)&=\frac1{1+e^{-c_N}\mathcal I_N}+o(1)\,.
\end{align}
\end{subequations}
The local Dini condition
\begin{equation}\label{ext:critical-window-dini}
 \int_{B_{r_x}}\frac{|\rho(x-z)-\lambda|}{|z|^2}\dd z<\infty\qquad\text{for some }r_x>0
\end{equation}
implies~$\norm{B_N}\to0$. Whenever~$\norm{B_N}\to0$, we have~$\mathcal I_N\to1$ and, for every~$u=u_N\to\infty$,
\begin{equation}\label{ext:critical-moderate-sum-tail}
 \Pp_x(|Q_i|>u)=(1+o(1))\left(e^{-u^2/(\pi\lambda)}+\frac{n\pi\lambda}N A\right)\,.
\end{equation}
\end{corollary}

\Needspace{8\baselineskip}
\begin{proof}
By~\eqref{eq:force-polar-Gaussian},
\begin{equation}
 p_N(t)=\frac1{2\pi}\int_{\mathbb S^1}e^{-t a_N(\omega)}\dd\omega\,,\qquad
 a_N(\omega)=\frac{\sigma^2}{\omega\cdot\Sigma_N\omega}\,.
\end{equation}
By~\eqref{ext:critical-truncated-covariance}, $a_N\to1$ uniformly. Thus, uniformly for~$t\ge D/2$,
\begin{equation}
 \frac{\dd}{\dd t}\log\mathcal R_N(t)
 =\frac1t-\frac{\int_{\mathbb S^1}a_N(\omega)e^{-ta_N(\omega)}\dd\omega}
 {\int_{\mathbb S^1}e^{-ta_N(\omega)}\dd\omega}=-1+o(1)\,,
\end{equation}
since the quotient lies between the minimum and maximum of~$a_N$. For fixed~$0<\varepsilon<1/2$, the bounds~$e^{-t\max a_N}\le p_N(t)\le e^{-t\min a_N}$ give
\begin{equation}
 \log\mathcal R_N((1\pm\varepsilon)D)=D+\log((1\pm\varepsilon)D)-(1\pm\varepsilon)D+o(D)
 =\mp\varepsilon D+o(D)\,.
\end{equation}
This proves existence and uniqueness of~$t_N$ in the stated range and~$t_N/D\to1$.

Integrating the logarithmic derivative from~$t_N$ to~$t=t_N+c_N$, we obtain~$\mathcal R_N(t)=e^{-c_N}(1+o(1))$ uniformly for bounded~$c_N$. By~\eqref{ext:critical-covariance-sum-tail} and~\eqref{ext:critical-joint-nearest-tail},
\begin{align}
 D\log N\,\Pp_x(|Q_i|>u)&=(1+o(1))\frac nN\frac Dt\big(1+\mathcal R_N(t)\big)\,,\\
 D\log N\,\Pp_x(|Q_i|>u,L>u)&=(1+o(1))\frac nN\frac Dt\,.
\end{align}
Since~$D/t\to1$, the first equality gives the total tail and division gives the conditional probability. The estimates are uniform for~$|c_N|\le M$ for each fixed~$M$, since they hold for every sequence in this interval.

\emph{The displacement of the center.} Suppose~$\norm{B_N}=O(1)$ and take~$t=D+\log D+c_N$ with~$c_N$ bounded. Writing~$q=\omega\cdot B_N\omega$, we have, uniformly in~$\omega$,
\begin{equation}
 -ta_N(\omega)=-\frac{t}{1+q/D}
 =-t+\frac{tq}{D+q}
 =-D-\log D-c_N+q+O\left(\frac{\log D}D\right)\,.
\end{equation}
After integration, this gives
\begin{equation}
 D\log N\,p_N(t)=e^{-c_N}\mathcal I_N+o(1)\,,\qquad
 \mathcal R_N(t)=\frac Nn\frac tD e^{-c_N}\mathcal I_N+o(1)\,.
\end{equation}
As~$|\log\mathcal I_N|\le\norm{B_N}$, we may take~$c_N=\log\mathcal I_N$. At this point,~$\log\mathcal R_N(t)=o(1)$ and its derivative is bounded away from zero throughout~$[D/2,\infty)$. Hence,~$t=t_N+o(1)$. Returning to an arbitrary bounded sequence of displacements, we conclude that $D+\log D+c_N=t_N+c_N-\log\mathcal I_N+o(1)$. Substituting this bounded displacement in the first part of the corollary, we obtain~\eqref{eq:planar-anisotropic-window}.

\emph{Replacing the covariance by its limit.} To see what~\eqref{ext:critical-window-dini} implies, set~$K=\K(x-x_j^\circ)$ and~$r_0=\min(1,r_x)$. Since~$|\K(z)|=1/|z|$ and~$\int_{\mathbb S^1}\omega^{\otimes2}\dd\omega=\pi I_2$, for~$R>1/r_0$, we have
\begin{align}
 &\E_x[K^{\otimes2}\1_{|K|\le R}]-\pi\lambda\log(Rr_0)I_2\notag\\
 &\qquad=\int_{1/R\le|z|<r_0}\K(z)^{\otimes2}\big(\rho(x-z)-\lambda\big)\dd z
   +\int_{|z|\ge r_0}\K(z)^{\otimes2}\rho(x-z)\dd z\,.
\end{align}
The norm of the first integral is bounded by the integral in~\eqref{ext:critical-window-dini} and that of the second by~$r_0^{-2}$. By Remark~\ref{rem:force-fixed-sample-plane}, passing to~$\operatorname{Cov}_x(Y\1_{|Y|\le R})$ costs~$O_x(1)$. As~$2\log b=\log N+D$, we obtain
\begin{equation}
 \Sigma_N=\frac n{N\log N}\big(\pi\lambda I_2\log b+O_x(1)\big)
 =\sigma^2I_2+O_x\left(\frac D{\log N}\right)\,,\qquad
 \norm{B_N}=O_x\left(\frac{D^2}{\log N}\right)=o(1)\,.
\end{equation}
If~$\norm{B_N}\to0$, then~$\mathcal I_N\to1$ and~$\sup_\omega|a_N(\omega)-1|=o(1/D)$. For~$t\le2D$, we obtain
\begin{equation}
 e^t p_N(t)=\frac1{2\pi}\int_{\mathbb S^1}e^{t(1-a_N(\omega))}\dd\omega=1+o(1)\,.
\end{equation}
For~$t>2D$, both~$p_N(t)$ and~$e^{-t}$ are~$o(A)$ by the estimate for larger thresholds in the proof of Theorem~\ref{ext:critical-force-crossover}. Substitution in~\eqref{ext:critical-covariance-sum-tail} proves~\eqref{ext:critical-moderate-sum-tail}.
\end{proof}

At~$t=t_N$, the two alternatives following the proof of Theorem~\ref{ext:critical-force-crossover} each account asymptotically for half the exceedances. How far is~$t_N$ from a threshold at which the conditional probability is \emph{exactly} one half? We set
\begin{equation}
 q_N(t)=\Pp_x\big(L>\sqrt{\pi\lambda t}\mid |Q_i|>\sqrt{\pi\lambda t}\big)\,.
\end{equation}
Under~$\Pp_x$, each~$\K(x-x_j^\circ)$ has a density, since~$z\mapsto z/|z|^2$ is a diffeomorphism of~$\R^2\setminus\{0\}$ onto itself. By independence,~$Q_i$ has a density as well. Thus, neither~$|Q_i|$ nor~$L$ has atoms, and both the joint and the marginal tail probabilities are continuous. The denominator is positive on~$[t_N-1,t_N+1]$ for large~$N$ by Corollary~\ref{ext:critical-force-window} at the right endpoint. Since~$q_N(t_N-1)<1/2<q_N(t_N+1)$, there exists~$s_N$ in this interval with~$q_N(s_N)=1/2$.

Conversely, suppose~$s_N\to\infty$ and~$q_N(s_N)=1/2+o(1)$. By~\eqref{eq:planar-conditional-neighbor}, $\mathcal R_N(s_N)=1+o(1)$. The limits following~\eqref{eq:planar-conditional-neighbor}, applied along subsequences, imply~$s_N/D\to1$. Since~$(\log\mathcal R_N)'=-1+o(1)$ uniformly on~$[D/2,\infty)$, we conclude that
\begin{equation}
 |s_N-t_N|\le 2\abs{\log\mathcal R_N(s_N)-\log\mathcal R_N(t_N)}=o(1)\,.
\end{equation}
The uniqueness in Corollary~\ref{ext:critical-force-window} concerns the large solution of~$\mathcal R_N(t)=1$. We make no assertion of uniqueness for~$q_N(t)=1/2$.

Under~\eqref{ext:critical-window-dini}, the center is~$D+\log D+o(1)$. This condition also ensures that~$x$ is a Lebesgue point with value~$\lambda$, since for~$0<r<r_x$,
\begin{equation}
 \frac1{\pi r^2}\int_{B_r}|\rho(x-z)-\lambda|\dd z
 \le\frac1\pi\int_{B_r}\frac{|\rho(x-z)-\lambda|}{|z|^2}\dd z\longrightarrow0\qquad(r\downarrow0)\,.
\end{equation}

\begin{remark}[H\"older and Lipschitz densities]
If~$\rho$ is H\"older continuous at~$x$ with exponent~$\alpha>0$, the integral in~\eqref{ext:critical-window-dini} is at most~$C_x\int_0^{r_x}r^{\alpha-1}\dd r$ for small~$r_x$. If~$\rho$ is globally Lipschitz, then
\begin{equation}
 \sup_{\substack{x\in\R^2\\ R\ge2}}\norm{\operatorname{Cov}_x(Y\1_{|Y|\le R})-\pi\rho(x)\log R\,I_2}\le C(\Lip(\rho))\,.
\end{equation}
Indeed, we can take~$r_0=1$ in the proof of Corollary~\ref{ext:critical-force-window}. The local error is at most~$2\pi\Lip(\rho)$ and the integral over~$|z|\ge1$ has norm at most one. Averaging~$\rho(x)\le\rho(x-z)+\Lip(\rho)$ over~$B_1$, we obtain~$\norm{\rho}_\infty\le1/\pi+\Lip(\rho)$. Consequently,
\begin{equation}
 |E(x)|\le\E_x|K|\le2\pi\norm{\rho}_\infty+1\,,\qquad
 R^2\Pp_x(|K|>R/2)\le4\pi\norm{\rho}_\infty\,.
\end{equation}
These are the bounds needed in Remark~\ref{rem:force-fixed-sample-plane} for~$R>2|E(x)|$. For~$2\le R\le2|E(x)|$, the truncated variables are uniformly bounded.

For globally Lipschitz~$\rho$, we obtain by Theorem~\ref{ext:holtsmark-integrable-density} convergence in~$W_1$ at every~$x$, including those with~$\rho(x)=0$. By~\eqref{ext:holtsmark-maximal-moments} and the mean radius of a standard planar Gaussian,
\begin{equation}
 \sup_{N\ge2,\,x\in\R^2}\E_x|Q_i|\le C\norm{\rho}_\infty^{1/2}\,,\qquad
 \lim_{N\to\infty}\E_x|Q_i|=\sqrt{\frac{\pi\rho(x)}2}\int_0^\infty e^{-r^2/2}\dd r
 =\frac\pi2\sqrt{\rho(x)}\,.
\end{equation}
\end{remark}

\begin{remark}[Continuous densities]\label{ext:critical-continuous-counterexample}%
\label{ext:critical-slow-density}%
\label{ext:critical-slow-covariance}%
\label{ext:critical-slow-coefficient}%
\label{ext:critical-slow-nearest-fraction}
How much can the center differ from~$D+\log D$ if~$\rho$ is merely continuous? We fix~$\lambda>0$, $\eta\ne0$, and~$\alpha>0$. We take a radial density given near the origin by
\begin{equation}
 \rho(r)=\lambda\left(1+\frac{\eta}{(\log\log(1/r))^\alpha}\right)\quad(r>0)\,,\qquad \rho(0)=\lambda\,.
\end{equation}
We multiply this function by a nonnegative continuous radial cutoff equal to one near the origin and supported in a ball sufficiently small that the function is positive there and the resulting integral is less than one. We then add a smooth nonnegative radial function of the missing mass supported in~$2<r<3$. We thus obtain a bounded continuous probability density. With~$s=\log(1/r)$, the local integral in~\eqref{ext:critical-window-dini} at zero becomes~$2\pi\lambda|\eta|\int_{s_0}^\infty(\log s)^{-\alpha}\dd s=\infty$ for some~$s_0>1$.

By radial symmetry,~$E(0)=0$ and every truncated mean at zero vanishes. We write~$\Sigma_N=\sigma^2 d_N I_2$. Polar integration gives, with~$T=\log b$,
\begin{equation}
 d_N=\frac{2n}{N\log N}\left(T+\eta\int_{s_0}^T\frac{\dd s}{(\log s)^\alpha}+O(1)\right)\,.
\end{equation}
Integrating by parts and splitting the last integral at~$\sqrt T$, we find
\begin{align}
 \int_{s_0}^T\frac{\dd s}{(\log s)^\alpha}
 &=\frac T{(\log T)^\alpha}-\frac{s_0}{(\log s_0)^\alpha}+\alpha\int_{s_0}^T\frac{\dd s}{(\log s)^{1+\alpha}}\notag\\
 &=\frac T{(\log T)^\alpha}+O\left(\sqrt T+\frac T{(\log T)^{1+\alpha}}\right)\,.
\end{align}
Since~$2T=\log N+D$ and~$\log T=D-\log 2+O(D/\log N)$, we obtain
\begin{equation}
 d_N=1+\eta D^{-\alpha}+O(D^{-1-\alpha})\,,\qquad
 B_N=\big(\eta D^{1-\alpha}+O(D^{-\alpha})\big)I_2\,.
\end{equation}
For~$\alpha<1$, the matrices~$B_N$ are unbounded, so we cannot use~\eqref{eq:planar-anisotropic-window}. We can, however, solve for the displacement directly. Since~$p_N(t)=e^{-t/d_N}$, the identity~$\mathcal R_N(t_N)=1$ gives
\begin{align}
 t_N&=d_N\big(D+\log t_N+\log(N/n)\big)\notag\\
 & =D+\log D+\eta D^{1-\alpha}+o(1)\,,
\end{align}
where we used~$\log(t_N/D)=o(1)$ and~$D^{-\alpha}\log D=o(1)$. Thus, for~$\alpha<1$, the displacement tends to~$+\infty$ or~$-\infty$ according to the sign of~$\eta$. For~$\alpha>1$, it tends to zero even though~\eqref{ext:critical-window-dini} fails. For~$\alpha=1$, it tends to the prescribed constant~$\eta$. In this last case~$\mathcal I_N=e^\eta+o(1)$, so at~$u^2/(\pi\lambda)=D+\log D+c_N$ with~$c_N$ bounded,~\eqref{eq:planar-anisotropic-window} becomes
\begin{equation}
 D\log N\,\Pp_0(|Q_i|>u)=1+e^{\eta-c_N}+o(1)\,,\qquad
 \Pp_0(L>u\mid |Q_i|>u)=\frac1{1+e^{\eta-c_N}}+o(1)\,.
\end{equation}

More generally, at any~$x$ with~$\rho(x)=\lambda>0$, the condition
\begin{equation}
 |\rho(x-z)-\lambda|=o\left(\frac1{\log\log(1/|z|)}\right)\qquad(z\to0)
\end{equation}
suffices for~$\norm{B_N}\to0$. Indeed, for any~$\varepsilon>0$, choose~$s_0>1$ so that the left-hand side is bounded by~$\varepsilon/\log\log(1/|z|)$ for~$0<|z|<e^{-s_0}$. The error in the second moment integral in the proof of Corollary~\ref{ext:critical-force-window}, with~$R=b$ and~$r_0=1$, is then bounded by
\begin{equation}
 C_{x,\varepsilon}+2\pi\varepsilon\int_{s_0}^T\frac{\dd s}{\log s}\,.
\end{equation}
The cost of centering is~$O_x(1)$ as before. Multiplication by~$D/\log N$ and the preceding calculation with~$\alpha=1$ give~$\limsup_{N\to\infty}\norm{B_N}\le C_x\varepsilon$. Letting~$\varepsilon\downarrow0$ proves the claim.

To see the effect of angular cancellation, we multiply the perturbation for~$\alpha=1$ by~$\cos(2\theta)$ or~$\cos(4\theta)$, where~$\theta$ is the polar angle. We use the same radial cutoff and adjust the mass of the outer bump. The truncated means still vanish by symmetry. For~$\omega=(\cos\theta,\sin\theta)$,
\begin{equation}
 \omega^{\otimes2}=\frac12
 \begin{pmatrix}1+\cos(2\theta)&\sin(2\theta)\\ \sin(2\theta)&1-\cos(2\theta)\end{pmatrix}\,.
\end{equation}
By orthogonality, the integral of this matrix against~$\cos(4\theta)\dd\theta$ over~$[0,2\pi]$ vanishes, so~$B_N\to0$ in that case. Against~$\cos(2\theta)\dd\theta$ the integral is~$(\pi/2)\operatorname{diag}(1,-1)$. Thus, in this case
\begin{equation}
 B_N\longrightarrow\frac\eta2\operatorname{diag}(1,-1)\,,\qquad
 \mathcal I_N\longrightarrow\frac1{2\pi}\int_0^{2\pi}e^{(\eta/2)\cos(2\theta)}\dd\theta>1
\end{equation}
by strict convexity. Thus, a traceless limit can give a positive displacement.
\end{remark}

\clearpage
\phantomsection
\section*{Supplement: Tracking in higher dimensions}

\markboth{M. Rosenzweig}{Tracking in higher dimensions}
\begin{quotation}\small
\noindent\textbf{Abstract.} 
We compare repulsive Coulomb particles in dimension~$\mathsf d\ge4$ with Vlasov characteristics on a regular reference interval. Each particle and its characteristic start at the same phase and share the same Brownian motion. We divide the average phase error by the elapsed time and take the supremum over the interval. For the exact force, independent initial phases, and diffusivity~$\nu=N^{-\delta}$, $\delta\ge0$, this supremum is~$o(\sqrt\nu/\log N)$ in probability for~$\delta<1/2$ in dimension four. We obtain the same bound in expectation for~$\delta<4/9$ in dimension four and for~$\delta<4/[\mathsf d(\mathsf d-2)]$ in higher dimensions.

We obtain the expectation bound throughout~$\delta<2/\mathsf d$ if we clip the smooth force discrepancy, regularize the Coulomb core, or start the exact dynamics from a local Gibbs law with the prescribed first marginal. The clipped dynamics attain the spacing rate~$N^{-1/\mathsf d}$ throughout their finite moment range. In dimension four, we also bound the mean squared field discrepancy and the relative entropy of the clipped path law with respect to the exact path law.

\end{quotation}

\setcounter{section}{0}
\setcounter{subsection}{0}
\setcounter{theorem}{0}
\setcounter{equation}{0}
\makeatletter
\def\sectionname{}
\makeatother
\renewcommand{\thesection}{S\arabic{section}}
\renewcommand{\theHsection}{S\arabic{section}}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\renewcommand{\theHtheorem}{\theHsection.\arabic{theorem}}
\renewcommand{\refname}{References for the supplement}
\noindent\emph{The error for independent initial phases.}
We use the model and notation of Section~\ref{sec:model} of the main paper. Numbered references with prefix S refer to this supplement. As in~\eqref{eq:particles} and~\eqref{eq:reference}, we couple each particle to its characteristic by using the same initial phase and Brownian motion. With $\Delta x_i=x_i-\bar x_i$ and $\Delta v_i=v_i-\bar v_i$, the two errors in~\eqref{eq:tracking} and~\eqref{eq:undivided-tracking} are
{\renewcommand{\theequation}{S\arabic{equation}}
\begin{equation}
 S_N=\sup_{0<t\le T}\frac1{Nt}\sum_i\big(|\Delta x_i(t)|+|\Delta v_i(t)|\big),\qquad
 D_N(h)=\sup_{0<t\le h}\frac1N\sum_i\big(|\Delta x_i(t)|+|\Delta v_i(t)|\big)\,.
\end{equation}}
We assume a regular reference interval as in Assumption~\ref{ass:reference}, uniformly in the diffusivities under consideration. We write~$L_N=\log(e+N)$. We use~$P_N$ for the joint law of the independent initial phases and the independent driving Brownian motions and also for its initial marginal~$(f^\circ)^{\otimes N}$.

For~$\nu=N^{-\delta}$, $\delta\ge0$, we compare both errors with~$\sqrt\nu/\log N$. In dimension four, Theorems~\ref{thm:probability} and~\ref{thm:moments} give~$S_N=o(\sqrt\nu/\log N)$ in probability for~$\delta<1/2$ and in expectation for~$\delta<4/9$. In dimensions~$\mathsf d\ge5$, we obtain both conclusions for~$\delta<4/[\mathsf d(\mathsf d-2)]$. By Corollary~\ref{prop:necessity} of the main paper, the initial force discrepancy gives~$S_N\ge cN^{-1/\mathsf d}$ with probability bounded away from zero. Thus, for~$\delta\ge2/\mathsf d$, the comparison of~$S_N$ with~$\sqrt\nu/\log N$ fails both in probability and in expectation. In particular, the range in probability in dimension four is sharp.

Since~$D_N(T)\le TS_N$, the upper bounds carry over to~$D_N(T)$. For this error, the momentum obstruction~\eqref{eq:fixed-horizon-momentum-probability} of Proposition~\ref{prop:fixed-horizon-momentum} gives a lower bound of order~$N^{-1/2}$ with probability bounded away from zero. It rules out both comparisons for~$\delta\ge1$. We specify the ranges left open by these estimates in Remark~\ref{rem:open-problem}.

\noindent\emph{Where we use the change of law.}
The auxiliary dynamics~\eqref{eq:aux}, denoted by a tilde, retain the singular force between nearby particles. We first estimate this force when the initial law penalizes close pairs. In Section~\ref{sec:supplement-preparation}, we construct a Gibbs law~$Q_N$ with first marginal~$f^\circ$ and estimate the likelihood ratio~$dP_N/dQ_N$. As for~$P_N$, we include the independent Brownian motions in~$Q_N$ when considering paths. In Section~\ref{sec:return}, we return to~$P_N$. The difficulty for the expectation is to bound the error on the exceptional paths where clipping may change the motion.

In Section~\ref{sec:comparison-models}, we obtain the estimate throughout the range $\delta<2/\mathsf d$ if we retain the clipping, modify the force near the origin, or retain the Gibbs initial law. In Appendix~\ref{sec:quadratic-field-theory}, we estimate the relative entropy of the auxiliary path law with respect to the original one in dimension four. Remark~\ref{rem:entropy-mixture-obstruction} explains why this estimate leaves the contribution after clipping undetermined.

We use the initial force estimates in Section~\ref{sec:initial-fluctuations}, the field estimates in Section~\ref{sec:hierarchy} and the local energy and Gibbs estimates in Appendix~\ref{sec:variants} of the main paper. Proposition~\ref{prop:moment-threshold} there gives the sharp moment thresholds for the exact dynamics.

\section{Gibbs preparation and tails}\label{sec:supplement-preparation}

\subsection{Exact marginal and entropy}
Weighting the product law by the exponential of minus the local interaction energy changes the first marginal. To keep the same reference density~$f^\circ$, we compensate for the average effect of inserting one more particle. We use the cavity laws of Appendix~\ref{sec:gibbs} of the main paper. Throughout the construction the interaction coefficient is~$1/N$, even when there are fewer than~$N$ particles. We write
\begin{equation}
 \mathcal U_N=\frac1N\sum_{i<j}\mathsf g_a(x_i-x_j),\qquad
 D=1-e^{-\mathsf g_a/N},\qquad J_a=\int_{\R^{\mathsf d}}\mathsf g_a D\,.
\end{equation}
The next proposition constructs the law in~\eqref{it:gibbs-law} and gives the bounds~\eqref{eq:given-gibbs-law} on its one-particle correction.

\begin{proposition}[Exact marginal and entropy]\label{prop:gibbs}
Let $\mathsf d\ge4$, $N\ge2$, $\rho^\circ\in L^\infty$. For $0<a\le a_0$, there is a positive
smooth correction $h_N$ with
\begin{align}
 \int h_N\rho^\circ&=1,\qquad e^{-Ca^2}\le h_N\le e^{Ca^2},\label{eq:h-bounds}\\
 Q_N(\dd Z_N)&=\mathcal Z_N^{-1}e^{-\mathcal U_N}\prod_i h_N(x_i)f^\circ(z_i)\dd Z_N,\qquad (Q_N)_1=f^\circ,\label{eq:comparison-gibbs}\\
 \Ent(P_N\mid Q_N)+\Ent(Q_N\mid P_N)&\le
 \begin{cases} C\log(e+Na^2),&\mathsf d=4,\\ C N^{(\mathsf d-4)/(\mathsf d-2)},&\mathsf d>4.\end{cases}\label{eq:entropy-bound}
\end{align}
For $m_a=\mathsf g_a*\rho^\circ$, one has
\begin{align}
 e_N&:=\log h_N-(1-1/N)m_a,\label{eq:onebody-remainder}\\
 \|\nabla e_N\|_\infty&\le C N^{-1/(\mathsf d-2)},\qquad \osc e_N\le C(J_a+a^4/N),\label{eq:initial-data-gibbs-lipschitz}\\
 \Lip(e_N)+\osc e_N&\le C N^{-1/(\mathsf d-2)},\label{eq:onebody-oscillation}\\
 \Var_{\rho^\circ}(e_N)&\le C N^{-2/(\mathsf d-2)}\int|x|^2\rho^\circ(x)\,dx .\label{eq:initial-data-gibbs-variance}
\end{align}
Only the last estimate uses the spatial second moment. All constants and $a_0$ depend
only on $\mathsf d,\|\rho^\circ\|_\infty,\psi$.
\end{proposition}
\begin{proof}
\emph{Prescribing the first marginal.}
For~$v\in C_b(\R^{\mathsf d})$ with~$\osc v\le1$, we set~$h=e^v/\int e^v\rho^\circ$ and~$\beta=hf^\circ$. Then~$\|\beta^x\|_\infty\le e\|\rho^\circ\|_\infty$, so Lemma~\ref{lem:cavity-gibbs-marginals} applies uniformly to the cavity laws~$Q_n$ with this base. For~$0\le n\le N-1$ and~$0\le u\le1$, write
\begin{equation}
 A_x=\prod_{j=1}^n(1-D(x-x_j)),\qquad I_{n,u}(x)=\E_{Q_n}A_x^u\,.
\end{equation}
By Jensen's inequality,~\eqref{eq:cavity-gibbs-ratios} and~\eqref{eq:local-kernel-bounds},
\begin{equation}
 0\le-\log I_{n,u}(x)\le \frac{u}{N}\sum_{j=1}^n\E_{Q_n}\mathsf g_a(x-x_j)
 \le C\|\beta^x\|_\infty\|\mathsf g_a\|_1\le Ca^2\,.
\end{equation}
For~$n=N-1$, the map~$[v]\mapsto[-\log I_{n,1}]$ therefore preserves the closed unit ball of~$C_b(\R^{\mathsf d})/\R$ in the oscillation norm when~$a_0$ is small. Along a line segment of representatives with derivative~$\dot v$, differentiating the normalized integral gives
\begin{equation}
 \frac{d}{dt}(-\log I_{n,1}(x))
 =\E_{Q_n}\sum_{j=1}^n\dot v(x_j)-\E_{Q_n^x}\sum_{j=1}^n\dot v(x_j)\,,
\end{equation}
where~$Q_n^x$ is the law with one particle fixed at~$x$. The terms from normalizing~$h$ cancel. The last estimate of Lemma~\ref{lem:cavity-gibbs-marginals} bounds the absolute value by~$2Ca^2\osc\dot v$. Taking the oscillation in~$x$ and integrating along the segment, we obtain a contraction for~$4Ca_0^2<1$.

For the normalized representative~$h_N$ at the fixed point, $h_N I_{N-1,1}$ is constant. Integrating out the other particles, we obtain
\begin{equation}
 (Q_N)_1(z)=\frac{\mathcal Z_{N-1}}{\mathcal Z_N}h_N(x)I_{N-1,1}(x)f^\circ(z)=f^\circ(z)\,.
\end{equation}
Here, the last equality follows by normalization. The bounds on~$I_{N-1,1}$ give~\eqref{eq:h-bounds}. For fixed~$N,a$, the factor~$e^{-\mathsf g_a/N}$ extends smoothly across zero, with all derivatives zero there and bounded on~$\R^{\mathsf d}$. Differentiation under the integral therefore gives smoothness of~$h_N$.

\Needspace{9\baselineskip}
\emph{Inserting a particle.}
We keep this base~$\beta=h_N f^\circ$ fixed and write~$\E_n=\E_{Q_n}$. We set~$\zeta=N\|\beta^x\|_\infty\|D\|_2^2\le C J_a$ and~$\epsilon=\zeta+a^2/N$. In the conditional variance at site~$j$, we may compare~$A_x^u$ with the product omitting that site. Since~$0\le1-(1-D)^u\le D$, equations~\eqref{eq:heatbath-variance} and~\eqref{eq:cavity-gibbs-ratios} give
\begin{equation}
 \Var_{Q_n}(A_x^u)\le C\sum_{j=1}^n\E_n D(x-x_j)^2\le C\zeta\,.
\end{equation}
For~$B=\int A_y\beta^x(y)\dd y$, we obtain by Jensen's inequality~$\Var_{Q_n}B\le C\zeta$ as well. Integrating the new particle first, for~$0\le n\le N-2$, we obtain
\begin{align}
 (\E_n B)\big(I_{n+1,u}(x)-I_{n,u}(x)\big)
 &=\operatorname{Cov}_{Q_n}(A_x^u,B)\notag\\
 &\quad-\E_n\left[A_x^u\int A_y(1-e^{-u\mathsf g_a(x-y)/N})\beta^x(y)\dd y\right]\,.
\end{align}
The covariance is bounded by~$C\zeta$ by Cauchy--Schwarz. The last term is at most~$\|\beta^x\|_\infty\|\mathsf g_a\|_1/N\le Ca^2/N$ in absolute value. Since~$\E_n B$ and~$I_{n,u}(x)$ are at least~$e^{-Ca^2}$, division and then integration at~$u=1$ against~$\beta^x(x)\dd x$ give
\begin{equation}
 \frac{I_{n+1,u}(x)}{I_{n,u}(x)}=1+O(\epsilon),\qquad
 \frac{\mathcal Z_{n+2}\mathcal Z_n}{\mathcal Z_{n+1}^2}=1+O(\epsilon)\,.
\end{equation}

We consider the probability measure on $(N-1)$ particles with density proportional to~$A_x^u$ with respect to~$Q_{N-1}$. Its first marginal has density at~$z=(y,v)$ given by
\begin{equation}
 \frac{\mathcal Z_{N-2}}{\mathcal Z_{N-1}}\,\beta(z)e^{-u\mathsf g_a(x-y)/N}
 \frac{\E_{N-2}[A_y A_x^u]}{I_{N-1,u}(x)}
 = f^\circ(z)e^{-u\mathsf g_a(x-y)/N}(1+O(\epsilon))\,.
\end{equation}
Indeed, by Cauchy--Schwarz and the variance bounds,
\begin{equation}
 \E_{N-2}[A_y A_x^u]=I_{N-2,1}(y) I_{N-2,u}(x)+O(\zeta)\,.
\end{equation} We apply the two ratios above at~$n=N-2$ and use the formula for~$(Q_N)_1$. This comparison holds also for~$x$ outside the support of~$\rho^\circ$. The choices~$u=1$ and~$u=0$ give, respectively,
\begin{equation}\label{eq:two-marginal-ratio}
 (Q_N)_2=(f^\circ)^{\otimes2}e^{-\mathsf g_a(x-y)/N}(1+O(\epsilon)),\qquad
 (Q_{N-1})_1^x=\rho^\circ(1+O(\epsilon)).
\end{equation}
\emph{Entropy.}
Since~$P_N$ and~$Q_N$ have the same first marginal, the one-particle terms cancel in the sum of the two entropies. By~\eqref{eq:two-marginal-ratio},
\begin{align}
 \Ent(P_N\mid Q_N)+\Ent(Q_N\mid P_N)
 &=\E_{P_N}\mathcal U_N-\E_{Q_N}\mathcal U_N\notag\\
 &\le CN\|\rho^\circ\|_\infty\int\mathsf g_a(z)(D(z)+\epsilon)\dd z
 \le CN(J_a+a^2\epsilon)\,.
\end{align}
Using~$D\le\min(1,\mathsf g_a/N)$ and splitting at~$N^{-1/(\mathsf d-2)}$ when this radius is less than~$a$, we find
\begin{equation}
 J_a\le C\int_0^a r\min(1,N^{-1}r^{2-\mathsf d})\dd r
 \le C\begin{cases}
 N^{-1}\log(e+Na^2)&\mathsf d=4,\\
 N^{-2/(\mathsf d-2)}&\mathsf d>4\,.
 \end{cases}
\end{equation}
This proves~\eqref{eq:entropy-bound}. The construction and the cavity estimates also apply in dimension three, where~$J_a\le Ca/N$.

We differentiate $-\log I_{N-1,u}(x)$ in $u$ and integrate from zero to one.
The derivative is $(1-1/N)$ times the expectation of $\mathsf g_a(x-y)$ with respect to the first marginal just computed.
The integrand is dominated by $C\mathsf g_a(x-y)\rho^\circ(y)$, including at $u=0$, so
\begin{equation}\label{eq:onebody-uniform-sharp-remainder}
 \|-\log I_{N-1,1}-(1-1/N)m_a\|_\infty\le C(J_a+a^2\epsilon)\le C(J_a+a^4/N).
\end{equation}
A spatial derivative at $u=1$ inserts $\nabla\mathsf g_a$ against the same law, giving
\begin{equation}
 |\nabla e_N|\le C\int_0^a\min(1,N^{-1}r^{2-\mathsf d})\,dr+Ca\epsilon\le CN^{-1/(\mathsf d-2)}.
\end{equation}
Normalization affects $\log h_N$ only by a constant. Comparison at two independent
positions now gives~\eqref{eq:initial-data-gibbs-variance}.
\end{proof}

\subsection{Likelihood and energy under product data}

\begin{proposition}[Likelihood and rare initial energies]\label{prop:likelihood}
Let $Q_N$ satisfy Proposition~\ref{prop:gibbs} in $\mathsf d\ge4$, put
$\ell_N=\log(dP_N/dQ_N)$, $Y=\ell_N-\E_{P_N}\ell_N$ and
\begin{equation}\label{eq:integrability-exponents}
 \alpha=\mathsf d/(\mathsf d-2),\qquad b=(\mathsf d-1)/(\mathsf d-2) .
\end{equation}
Uniformly in $0<a\le a_0$, $1<p_0\le p<\alpha$ with $p_0$ fixed, one has
\begin{align}
 P_N(|Y|>y)&\le CN^{2-\alpha}y^{-\alpha}
 \quad(y>0,\ y\ge L_N\1_{\{\mathsf d=4\}}),\label{eq:likelihood-weak-endpoint}\\
 \E_{P_N}|Y|^p&\le C
 \begin{cases}N^{p(2/\alpha-1)}/(\alpha-p),&\mathsf d>4,\\
 L_N^{p/2}+(2-p)^{-1},&\mathsf d=4,
 \end{cases}\label{eq:likelihood-moment}\\
 \E_{P_N}|Y|^p&\le C N^{2-p}/(\alpha-p),\label{eq:uniform-likelihood-moment}\\
 P_N(\ell_N>L)&\le C N^{2-p}L^{-p}/(\alpha-p)
 \quad(L\ge2\Ent(P_N\mid Q_N),\ L>0).\label{eq:likelihood-tail}
\end{align}
If $\int e^{\kappa |v|^2} f^\circ\,dz<\infty$ for some $\kappa>0$, then for fixed large $R_0$,
\begin{align}
 P_N(\mathsf H_N(0)>R_0+u)&\le C N^{2-2\alpha}u^{-\alpha}+Ce^{-cNu},\quad u\ge1,\label{eq:energy-weak-endpoint}\\
 \E_{P_N}\big[(1+\mathsf H_N(0))^r\1_{\{\mathsf H_N(0)>R_0+1\}}\big]&\le C_r N^{2-2\alpha},\quad 0<r<\alpha.\label{eq:rare-initial-energy}
\end{align}
More generally, for $u\ge1$ and $0<r<\alpha$,
\begin{equation}\label{eq:uniform-rare-energy}
 \E_{P_N}\big[(1+\mathsf H_N(0))^r\1_{\{\mathsf H_N(0)>R_0+u\}}\big]
 \le \frac{C}{\alpha-r}N^{2-2\alpha}u^{r-\alpha}.
\end{equation}
In particular, all interior estimates hold with a fixed constant at fixed exponents.
\end{proposition}
\begin{proof}
For $k=\mathsf g_a$ or $\mathsf g$, let $m=k*\rho^\circ$,
$h(x,y)=k(x-y)-m(x)-m(y)+\int m\rho^\circ$, and $T(k)=\sum_{i<j}h(x_i^\circ,x_j^\circ)$.
The Hoeffding decomposition gives
$Y=N^{-1}T(\mathsf g_a)-\sum_i(e_N(x_i^\circ)-\int e_N\rho^\circ)$.
By independence, the variance of the last sum is $O(N^{(\mathsf d-4)/(\mathsf d-2)})$ by~\eqref{eq:onebody-oscillation}. Hence, its $\alpha$th absolute moment is $O(N^{2-\alpha})$.

Conditionally on either endpoint, $P_N(k>v)\le C\min(1,v^{-\alpha})$ by the bounded density.
For $t\ge1$, we split $k=k_0+k_1$ at $t$, with $k_0=k\wedge t$. By the layer-cake representation, we obtain
$\E k_1\le Ct^{1-\alpha}$, $\E k_0^4\le Ct^{4-\alpha}$ and
$\E k_0^2\le C t^{2-\alpha}L_\alpha(t)$ conditionally, where $L_\alpha(t)=1$ if
$\alpha<2$ and $L_2(t)=\log(e+t)$. Up to a multiplicative constant, these estimates still hold after centering in each variable.
The centered kernels associated with distinct pairs of particles are orthogonal, even when the pairs have a particle in common. Thus,
$\E|T(k_0)|^2\le CN^2\E k_0^2$, whereas $\E|T(k_1)|\le2N^2\E k_1$.
Writing $U=N^2t^{-\alpha}$, we obtain
$P_N(|T(k)|>t)\le C U L_\alpha(t)$.

For $\alpha=2$, we write $h_{ij}$ for the centered kernel associated to $k_0$ in $T(k_0)$. Its conditional second and fourth moments are bounded by $C\log(e+t)$ and $Ct^2$, respectively, since the one-variable means are bounded. In the expansion of the fourth moment, any term in which a label occurs only once vanishes upon conditioning on the other particles. The sum of the degrees is eight, so at most four labels remain.

With two labels, the product is $h_{12}^4$. With three labels, the edge multiplicities are $(2,2,0)$ or $(2,1,1)$ up to permutation. Conditioning on $x_2^\circ$ bounds $\E[h_{12}^2h_{23}^2]$ by $C\log^2(e+t)$. The same bound holds for $\E|h_{12}^2h_{13}h_{23}|$ since $2|h_{13}h_{23}|\le h_{13}^2+h_{23}^2$. With four labels, every degree is two. Two disjoint doubled edges give the same bound by independence, and a four-cycle gives it by the Cauchy--Schwarz inequality applied to the two products of opposite edges. Each configuration on $j$ labels occurs at most $CN^j$ times. Summing and applying Markov's inequality to the truncated sum and the centered excess, we obtain
\begin{equation}
 \E|T(k_0)|^4\le C(N^2t^2+N^4\log^2(e+t)),\quad
 P_N(|T(k)|>t)\le C[U+U^2\log^2(e+t)].
\end{equation}
At $t\ge c N L_N$, this is $C_c U$. Taking $t=Ny/2$ and using Markov's inequality for the one-body sum, we obtain \eqref{eq:likelihood-weak-endpoint} (for~$t<1$, the bound is trivial).
In dimension four, the tail at $1\le y\le L_N$ is also at most $C(y^{-2}+L_N^2y^{-4})$.
We integrate the minimum with one, splitting the latter term at $\sqrt{L_N}$;
in higher dimensions, we integrate the endpoint tail starting at $N^{2/\alpha-1}$.
We thus obtain~\eqref{eq:likelihood-moment} and its stated consequences since
$p(2/\alpha-1)\le2-p$, $L_N\le C N^{2-p}/(2-p)$, and $\E_{P_N}\ell_N=\Ent(P_N\mid Q_N)$.

For $\mathsf H_N(0)$, the one-body potential $\mathsf g*\rho^\circ$ is bounded by splitting at one.
For $u\ge1$, applying the exponential Markov inequality with a sufficiently small fixed parameter, we obtain
$P_N(N^{-1}\sum_i |v_i^\circ|^2/2>C+u/2)\le C e^{-cNu}$.
We apply the pair bound with $t=N^2u/2$. The exponential term is bounded by $CN^{2-2\alpha}u^{-\alpha}$ for $u\ge1$. The boundary term in the layer-cake formula is thus at most $CN^{2-2\alpha}u^{r-\alpha}$ and the integral costs at most
$CrN^{2-2\alpha}\int_u^\infty v^{r-1-\alpha}\dd v$. We thus obtain~\eqref{eq:uniform-rare-energy} and hence~\eqref{eq:rare-initial-energy}. Adjoining the same independent Brownian law leaves
$\ell_N$ unchanged, so for every path event $A$ and $L>0$,
\begin{equation}\label{eq:likelihood-split}
 P_N(A)\le e^L Q_N(A)+P_N(\ell_N>L).\qedhere
\end{equation}
\end{proof}

\subsection{Force and high-velocity tails}

For the Gibbs law $Q_N$ with $\mathsf d\ge4$, we set
$J_N=N^{-(\mathsf d-3)/(\mathsf d-2)}$. We fix a smooth nondecreasing
$\chi$ equal to zero on $[0,1]$, one on $[2,\infty)$, and write
\begin{align}
 H_N(t)&=N^{-2}\sum_{i\ne j}|\mathsf K_{\loc,a}(\widetilde x_i^t-\widetilde x_j^t)|,\label{eq:positive-force-definition}\\
 Y_M(t)&=N^{-1}\sum_i\psi_M(\widetilde v_i^t),\qquad \psi_M(v)=|v|^2\chi(|v|/M).\label{eq:high-velocity-energy}
\end{align}
We write~$\bar Y_M$ for the same average with the reference velocities~$\bar v_i^t$ in place of~$\widetilde v_i^t$. A star denotes the supremum on~$[0,H]$.
\begin{proposition}[Force and high-velocity tails]\label{prop:positive-force}\label{prop:velocity-tail}
Assume~\eqref{eq:weighted-marginals} under the law~\eqref{it:gibbs-law} through time~$H$ with~$q=\max\{2\mathsf d,\lceil L_N\rceil\}$, $N^{-1/\mathsf d}\le a\le a_0$, and~$0\le B\le1$. Uniformly for~$0<H\le T$, $M\ge1$,
$L\ge CL_N$ and $N$ sufficiently large,
\begin{align}
 Q_N(H_N^*>Ca+CJ_N L^b)&\le Ce^{-cL},\label{eq:force-all-levels}\\
 Q_N(Y_M^*>Ce^{-cM^2}+CL/N)&\le Ce^{-cL}.\label{eq:velocity-all-levels}
\end{align}
Consequently,
\begin{equation}\label{eq:force-gibbs-moments}
 \|H_N^*\|_{L^p(Q_N)}\le Ca+CJ_N(p+L_N)^b\quad(p\ge1),\qquad
 \log\E_{Q_N}e^{\theta NY_M^*}\le CNe^{-cM^2}+CL_N
\end{equation}
for some sufficiently small fixed $\theta>0$ independent of $N,M,H$.
Under the product law,
\begin{equation}\label{eq:iid-high-velocity}
 \E_{P_N}\sup_{t\le H}N^{-1}\sum_i|\widetilde v_i^t|^2\1_{|\widetilde v_i^t|\ge2M}
 \le C\left(e^{-cM^2}+[\Ent(P_N\mid Q_N)+L_N]/N\right).
\end{equation}
\end{proposition}
\begin{proof}
We integrate velocities in~\eqref{eq:weighted-marginals} with H\"older's inequality, retaining the pair weight.
For the probability density~$w_x(x)$ proportional to~$\la x\ra^{-m}$ and some~$\beta>0$, every nonnegative measurable~$\Phi$ satisfies
\begin{equation}\label{eq:spatial-weighted-marginal}
 \E_{Q_N}\Phi(\widetilde x_1^t,\ldots,\widetilde x_k^t)
 \le C^k\|\Phi\exp[-(\beta/N)\sum_{i<j\le k}\mathsf g_a(x_i-x_j)]\|_{L^{q'}(w_x^{\otimes k})}.
\end{equation}
We cap the force at $r^{1-\mathsf d}$, $0<r\le c_1a$, writing $f_r$ for the capped kernel
and $H_r=N^{-2}\sum_{i<j}f_r(x_i-x_j)$. We set $A=a^{1-\mathsf d/q}\le Ca$.
By~\eqref{eq:capped-stability}, for $0\le\lambda\le cNr$ and
$h_{ij}=\lambda f_r(x_i-x_j)/N^2$, one has
$2\sum_{i<j\le k}h_{ij}\le(\beta/N)\sum_{i<j\le k}\mathsf g_a+Ck$.
We expand $e^{\lambda H_r}=\prod(1+(e^{h_{ij}}-1))$. Every connected graph contains a spanning tree. Summing over all subsets of the remaining edges and using $e^h-1\le he^h$ on the edges of the tree, we bound the sum over connected graphs on $k$ given vertices by~$e^{2\sum h_{ij}}\sum_{\mathcal T}\prod_{ij\in\mathcal T}h_{ij}$. By the preceding stability estimate, the weight in the marginal bound absorbs the exponential factor up to a constant raised to the number of vertices. Since the potential is nonnegative, we may discard the interactions between distinct components. Integrating successively in the variables corresponding to the leaves of the tree, we obtain a factor $C\lambda A/N^2$ at each step. Counting the $k^{k-2}$ trees, choosing the labels, and summing over unordered collections of components, we obtain
\begin{align}
 \E e^{\lambda H_r(t)}
 &\le\exp\left(\sum_{k\ge2}\frac{(CN)^k k^{k-2}}{k!}
                     (C\lambda A/N^2)^{k-1}\right)\notag\\
 &\le e^{C\lambda A},\qquad 0\le\lambda\le cNr ,\label{eq:capped-mgf}
\end{align}
since $\lambda A/N\le crA$. Applying the preceding bound on the two-particle marginal and summing over pairs, we bound the probability that two particles are at distance less than $r$ by
$CN^2 r^{\mathsf d/q'} e^{-c/(Nr^{\mathsf d-2})}$. We choose
$r=(N^2u)^{-1/(\mathsf d-1)}$. For $u\ge Ca$, we have $r\le c_1a$ since $N^2a^{\mathsf d}\ge N$. In the absence of gaps below $r$, $H_N(t)=2H_r$ because the sum in~\eqref{eq:positive-force-definition} is ordered. Increasing the constant in $u\ge Ca$ absorbs the mean term in~\eqref{eq:capped-mgf}. Chernoff's inequality with $\lambda=cNr$ gives
\begin{equation}
 Q_N(H_N(t)>u)\le Ce^{-cNru}+CN^2e^{-c/(Nr^{\mathsf d-2})},\qquad
 Nru=\frac1{Nr^{\mathsf d-2}}=(u/J_N)^{1/b}.
\end{equation}

For the velocities, we use the phase weight~$w(x,v)=\la x\ra^{-m}e^{-\lambda_*|v|^2}$ of~\eqref{eq:product-observables}. We expand~$\prod_i[1+(e^{\theta_0\psi_M(v_i)}-1)]$ over subsets of labels. For small fixed~$\theta_0>0$ the added factor has~$L^{q'}(w)$ norm at most~$Ce^{-cM^2}$, giving
\begin{equation}\label{eq:velocity-fixed-time-mgf}
 \E_{Q_N} e^{\theta_0 NY_M(t)}\le(1+Ce^{-cM^2})^N\le e^{CNe^{-cM^2}} .
\end{equation}
To pass both estimates to the time supremum, we use the Gibbs initial bound
$\E_{Q_N}e^{cN\mathsf H_{a,N}(0)}\le e^{CN}$ (retain a fixed fraction of the Gibbs
weight). The square-root energy and martingale estimates then give
\begin{equation}\label{eq:gibbs-maximal-energy}
 Q_N(\sup_{t\le T}\mathsf H_{a,N}(t)>R)\le Ce^{-cNR}\qquad(R\ge R_0).
\end{equation}
Below fixed $R_0$ the speeds are $O(\sqrt N)$ and inner gaps are
$\ge cN^{-2/(\mathsf d-2)}$. Hence, $H_N$ is polynomially Lipschitz.
For $Y_M$, $|\nabla\psi_M|\le C|v|$ and $|D^2\psi_M|\le C$ bound the stopped
drift by $N^{C_0}$ and bracket density by $C/N$, uniformly in $M$.
We choose a polynomial mesh fine enough for interpolation error $O(N^{-1})$
for both observables, except at probability $O(e^{-cN})$ by the exponential
martingale inequality on each mesh interval. The union costs $O(L_N)$ in the exponent.
For $Ca\le u\le u_*=Ca+CN^{2/(\mathsf d-2)}R_0^b$, we have $(u/J_N)^{1/b}\le C'N$. Thus, the mesh exception is absorbed by decreasing $c$. For $u>u_*$, with the constant in $u_*$ large, \eqref{eq:local-force-energy} of Lemma~\ref{lem:force-energy} requires energy at least $cN^{-2/(\mathsf d-1)}u^{1/b}\ge R_0$. Multiplication by $N$ in~\eqref{eq:gibbs-maximal-energy} gives the same exponent $(u/J_N)^{1/b}$ up to constants. Taking $u=C(a+J_NL^b)$ with $L\ge CL_N$ absorbs the mesh cost and proves~\eqref{eq:force-all-levels}.

For the velocity tail, we use~\eqref{eq:velocity-fixed-time-mgf} on the mesh up to level $4R_0$, where $Nu=O(N)$ absorbs the mesh exception after reducing $c$. Above that level, we use $Y_M^*\le2\sup_{t\le H}\mathsf H_{a,N}(t)$ and~\eqref{eq:gibbs-maximal-energy}. At $u=C(e^{-cM^2}+L/N)$, we obtain~\eqref{eq:velocity-all-levels}. Integrating this estimate, we obtain~\eqref{eq:force-gibbs-moments}, and entropy duality for $Y_M^*\wedge R$ as $R\uparrow\infty$ gives~\eqref{eq:iid-high-velocity}.
\end{proof}

\section{Tracking under the product law in higher dimensions}
\label{sec:return}

Assume~$\mathsf d\ge4$, the envelope~\eqref{eq:initial-data-polynomial-gaussian-envelope} and Assumption~\ref{ass:reference} on~$[0,T]$. We write~$s=\mathsf d-2$ and keep~$\alpha,b$ from~\eqref{eq:integrability-exponents}. We estimate the exact dynamics under~$P_N$. For the auxiliary system~\eqref{eq:aux}, put
\begin{equation}\label{eq:auxiliary-all-elapsed}
 \widetilde S_N^{(H)}=\sup_{0<h\le H}\widetilde D_N(h)/h,\qquad
 \widetilde S_N=\widetilde S_N^{(T)} .
\end{equation}

\begin{theorem}[Moment estimates for the exact system]\label{thm:moments}\label{thm:fixed-moments}
Let $0<r<2\alpha$. For $D_N(T)$, set
\begin{equation}\label{eq:delta-fixed-moment}
 \delta_r^{\rm fix}=\min\{4/(\mathsf d s),8/(\mathsf d^2+rs)\}.
\end{equation}
For $S_N$, we restrict to $0<r<\alpha/b$ and set
\begin{equation}\label{eq:delta-moment}
 \delta_r=\delta_r^{\rm fix}=
 \begin{cases}4/(8+r),&\mathsf d=4,\\4/(\mathsf d s),&\mathsf d\ge5.\end{cases}
\end{equation}
For constants $C,L$ depending only on
$r,\mathsf d,T$, the data and reference bounds, the window
\begin{equation}\label{eq:main-noise-window}
 N^{-\delta_r^{\rm fix}}\exp(4L{L_N}^{1/3})\le\nu\le1
\end{equation}
gives, for all sufficiently large $N$ and the respective moment ranges,
\begin{align}
 \|S_N\|_r&\le C N^{-\delta_r/2}{L_N},\label{eq:moment-main}\\
 \|D_N(T)\|_r&\le C N^{-\delta_r^{\rm fix}/2}{L_N}.\label{eq:fixed-moment-main}
\end{align}
The ratio to $\sqrt\nu$ is at most $Ce^{-L{L_N}^{1/3}}$. For $0\le\delta<\delta_r^{\rm fix}$ and
$0<\tau<(\delta_r^{\rm fix}-\delta)/2$, the bound is $C_{r,\delta,\tau}\sqrt\nu\,N^{-\tau}$
uniformly in $N^{-\delta}\le\nu\le1$, $N\ge2$. In particular,
\begin{align}
 \E_{P_N}S_N&\le C_{\delta,\tau}\sqrt\nu\,N^{-\tau}
          \le C'_{\delta,\tau}\sqrt\nu/\log N,\label{eq:expected-main}\\
 \delta_{\rm exp}(\mathsf d)&=\delta_1=
 \begin{cases}4/9,&\mathsf d=4,\\4/(\mathsf d s),&\mathsf d\ge5.\end{cases}\label{eq:delta-expected}
\end{align}
The fixed-horizon estimate also holds for the normalized position error
in~\eqref{eq:position-elapsed}, by the inequality there.
Both moment thresholds include divergence at equality for every fixed $N\ge2$
by Proposition~\ref{prop:moment-threshold}.
\end{theorem}

\begin{theorem}[Tracking in probability]\label{thm:probability}
For $0\le\delta<2\beta<4/(\mathsf d s)$, uniformly for $N^{-\delta}\le\nu\le1$, $N\ge2$,
\begin{align}
 P_N(S_N>CN^{-\beta})&\le C\big[{L_N}^{\mathsf d\alpha}N^{-(4-\mathsf d^2\beta)/s}
            +N^{-(2-\mathsf d\beta)/(\mathsf d-1)}\big]\le C N^{-c},\label{eq:probability-main}\\
 \E_{P_N} D_N(T)&\le C_T\big[N^{-\beta}+L_N^{\mathsf d\alpha}N^{-(4-\mathsf d^2\beta)/s}\big].\label{eq:fixed-horizon-main}
\end{align}
The same probability bound holds at the larger threshold
$C\sqrt\nu N^{-(\beta-\delta/2)}$.
\end{theorem}

\subsection{Transfer to independent initial data}
At each radius~$a$, let~$Q_N$ be the law in Proposition~\ref{prop:gibbs} for that radius. Changing the law of the inputs only involves their initial phases. To estimate the force and the high velocities along the auxiliary paths, we will also need the weighted marginal bound~\eqref{eq:weighted-marginals}. For the input law~\eqref{it:gibbs-law}, Proposition~\ref{prop:hierarchy} supplies it through~$H$ if, with~$q=\max\{2\mathsf d,\lceil L_N\rceil\}$,
\begin{gather}
 N^{-1/\mathsf d}\le a\le a_0,\quad 0<H\le T,\quad 0\le B\le1,\quad 0<\nu\le1,\\
 qa^2H/\nu\le\epsilon_0,\qquad qB^2H/\nu\le C_0\,.
\end{gather}
Here,~$C_0$ is fixed before~$\epsilon_0$ is chosen.

The probability of an exceptional event alone does not control the contribution of large velocities on that event. We estimate the two quantities together.
\begin{lemma}[Exit and joint velocity tails]\label{lem:joint-transfer}
Suppose~$Q_N(A)\le Ce^{-c\Lambda}$, $\Lambda\ge C(\Ent(P_N\mid Q_N)+L_N)$ with sufficiently large~$C$. The first estimate below holds for every such event. For the second, assume in addition the hypotheses of Proposition~\ref{prop:positive-force} through~$H$ and take~$M=C_1\sqrt{L_N}$ with~$C_1$ large. Then
\begin{align}
 P_N(A)&\le C N^{2-\alpha}\Lambda^{-\alpha},\label{eq:iid-exit}\\
 \E_{P_N}[(Y_M^*)^r\1_A]&\le C_r N^{2-\alpha-r}\Lambda^{r-\alpha},
             \qquad 0<r<\alpha .\label{eq:joint-velocity}
\end{align}
\end{lemma}
\begin{proof}
We set~$\mathcal D_N=\Ent(P_N\mid Q_N)$. We first record the transfer used below and in
Appendix~\ref{sec:quadratic-field-theory}. If $\lambda>0$ and
$Q_N(Z>z_0+u)\le Ce^{-c\lambda u}$ for $u\ge0$, then
\begin{equation}\label{eq:four-dimensional-moment-transfer}
 P_N(Z>z_0+u)\le C N^{2-\alpha}(\lambda u)^{-\alpha},\qquad
 \lambda u\ge C(\mathcal D_N+{L_N}).
\end{equation}
For $1<p_0\le p<\alpha$, the subendpoint version is
\begin{equation}\label{eq:transfer-tail}
 P_N(Z>z_0+u)\le Ce^{-c'\lambda u}
 +\frac C{\alpha-p}N^{2-p}(\lambda u)^{-p},\qquad \lambda u\ge C\mathcal D_N.
\end{equation}
Indeed, we split~\eqref{eq:likelihood-split} at $c\lambda u/2$, and apply
\eqref{eq:likelihood-weak-endpoint} or~\eqref{eq:uniform-likelihood-moment}.
For $W=(Z-z_0)_+\wedge U$, $U>0$, and $u_*=C(\mathcal D_N+{L_N})/\lambda$, we obtain by integration
\begin{equation}\label{eq:truncated-transfer-moments}
 \E_{P_N}W^r\le u_*^r+C_rN^{2-\alpha}\lambda^{-\alpha}
 \int_{u_*}^{U\vee u_*}u^{r-1-\alpha}\dd u,\qquad r>0.
\end{equation}
Since adjoining independent noises with the same law under both measures leaves the likelihood ratio unchanged, the preceding estimates still hold on the enlarged probability space.

For~\eqref{eq:iid-exit}, we split at~$c\Lambda/2$ and use~\eqref{eq:likelihood-weak-endpoint}. For the second estimate, $e^{-cM^2}\le N^{-1}$ for~$C_1$ sufficiently large. We apply the hypothesis on~$A$ when~$Ny\le C\Lambda$ and~\eqref{eq:velocity-all-levels} when~$Ny>C\Lambda$. We thus obtain
\begin{align}
 Q_N(A\cap\{Y_M^*>y\})&\le Ce^{-c\max(\Lambda,Ny)},\\
 P_N(A\cap\{Y_M^*>y\})&\le CN^{2-\alpha}\max(\Lambda,Ny)^{-\alpha},
\end{align}
where the second line follows from~\eqref{eq:iid-exit} at the larger level. Integrating against~$ry^{r-1}\dd y$, we obtain
\begin{align}
 \E_{P_N}[(Y_M^*)^r\1_A]
 &\le CN^{2-\alpha}\left[\Lambda^{-\alpha}(\Lambda/N)^r
   +rN^{-\alpha}\int_{\Lambda/N}^\infty y^{r-1-\alpha}\dd y\right]\notag\\
 &\le C\frac{\alpha}{\alpha-r}N^{2-\alpha-r}\Lambda^{r-\alpha}\,.
\end{align}
\end{proof}

For the force estimates, assume again the hypotheses of Proposition~\ref{prop:positive-force} through~$H$ at the comparison radius~$a$. We set~$J_N=N^{-(s-1)/s}$ and~$\Lambda_0=C(L_N+N^{(s-2)/s})$. By~\eqref{eq:entropy-bound}, this threshold dominates~$\Ent(P_N\mid Q_N)+L_N$. Applying~\eqref{eq:iid-exit} to the event in~\eqref{eq:force-all-levels}, we obtain
\begin{align}
 P_N(H_N^*>Ca+CJ_N L^b)&\le C N^{2-\alpha}L^{-\alpha},\qquad L\ge \Lambda_0,\label{eq:iid-force-tail-direct}\\
 \|(H_N^*-Ca)_+\|_t&\le C_t J_N \Lambda_0^b,\qquad 0<t<\alpha/b.\label{eq:iid-force-moment-direct}
\end{align}
Indeed, $N^{2-\alpha}\le C \Lambda_0^\alpha$ and $\int_{\Lambda_0}^\infty L^{bt-1-\alpha}dL
=\Lambda_0^{bt-\alpha}/(\alpha-bt)$. The excess is $O_t(N^{-1/2}{L_N}^{3/2})$ for $s=2$
and $O_t(N^{-2/s^2})$ otherwise. In dimensions four and five, this bound is smaller than $N^{-1/\mathsf d}$ by a power of the particle number, even at the scale of the interparticle distance. Integrating the equations for the differences between the synchronously coupled trajectories, we therefore obtain directly in these two dimensions the estimate of Theorem~\ref{thm:auxiliary-short-time} for the error divided by the elapsed time.

\begin{lemma}[Clipping cost]\label{lem:clipping-cost}
Suppose~\eqref{eq:general-concentration-scales} holds with $H=T$,
$\Lambda=c_0Na^{\mathsf d}\ge \Lambda_0$, and
$B\ge C_1a\log(2/a)\exp(L_*[\log(2/a)]^{1/3})$.
We choose $c_0$ small and $C_1,L_*$ large in terms of the full-horizon
concentration bounds. With constants independent of $N,a,B,\nu$,
\begin{align}
 \E_{P_N}S_N^r&\le C_r[(a\log(2/a))^r+N^{2-\alpha}\Lambda^{-\alpha}
                  +N^{2r/s+2-2\alpha}],&&0<r<\alpha/b,\label{eq:master}\\
 \E_{P_N}D_N(T)^r&\le C_r[(a\log(2/a))^r+N^{2-\alpha}\Lambda^{-\alpha}
                  +N^{2-2\alpha}],&&0<r<2\alpha.\label{eq:fixed-master}
\end{align}
\end{lemma}
\begin{proof}
Let $\mathcal E_N\ge1$ dominate the maximal exact energy and the maximal reference
mean kinetic energy. The initial bound~\eqref{eq:energy-weak-endpoint}, the conditional
maximal martingale bound~\eqref{eq:energy-martingale-tail}, and the exponential Markov inequality
for the iid squared maximal reference speeds give, above a fixed $R$,
\begin{equation}\label{eq:combined-rare-energy}
 \E_{P_N}[\mathcal E_N^z\1_{\{\mathcal E_N>R\}}]\le C_z N^{2-2\alpha},\qquad 0<z<\alpha.
\end{equation}
Indeed, the squared martingale and reference excesses have tails $Ce^{-cNu}$ at $u\ge1$.
We use $S_N\le C N^{2/s}\mathcal E_N^b$ and $D_N(T)\le C\sqrt{\mathcal E_N}$ on this
exception. On the remaining paths, $D_N(h)\le C_R$ and $S_N\le C_R N^{2/s}$.

\emph{Agreement up to time~$T$.}
We take~$\varepsilon=a$ and~$r_0=C_Ta\log(2/a)$ in Proposition~\ref{prop:general-field-concentration}, with~$C_T$ large enough for~\eqref{eq:general-concentration-height}. The exponent there is
\begin{equation}
 I=\min\{Na^{\mathsf d},Nr_0^2a^{\mathsf d-2},Nr_0a^{\mathsf d-1}\}=Na^{\mathsf d}\,.
\end{equation}
Let~$A=\mathcal G^c$, where~$\mathcal G$ is the event of Proposition~\ref{prop:general-field-concentration} on which both the occupation and remainder estimates hold. Since~$c_0Na^{\mathsf d}\ge\Lambda_0$, the exponential in~\eqref{eq:general-concentration-three-rates} absorbs the polynomial prefactor. Thus,~$Q_N(A)\le Ce^{-c\Lambda}$ and~\eqref{eq:iid-exit} gives~$P_N(A)\le CN^{2-\alpha}\Lambda^{-\alpha}$.

On~$\mathcal G$, Corollary~\ref{cor:field-agreement}, specifically~\eqref{eq:general-concentration}, gives
\begin{equation}
 \sup_{t\le T}\|D_a(t)\|_\infty
 \le C_T a\log(2/a)\exp\big(C_T[\log(2/a)]^{1/3}\big)\le B/2
\end{equation}
upon choosing~$L_*,C_1$ sufficiently large. Hence, the paths agree through~$T$. For the tracking error, we use~\eqref{eq:fixed-m-tracking} of Proposition~\ref{prop:label-response} to obtain~$S_N\le C_T(a\log(2/a)+H_N^*)$.
Since $a\gtrsim N^{-2/(s\mathsf d)}$, the excess in~\eqref{eq:iid-force-moment-direct}
is $O(a)$. This proves the required good-event bound for $r<\alpha/b$.
For $\alpha/b\le r<2\alpha$, we use $D_N(T)\le TS_N$ and integrate on bounded
energy only up to $C_R$. Above $Ca\log(2/a)$ the tail in~\eqref{eq:iid-force-tail-direct}
is $C N^{-2/(s+1)}u^{-\alpha/b}$, since
$N^{2-\alpha}J_N^{\alpha/b}=N^{-2/(s+1)}$. The cost, including equality, is
$C_rN^{-2/(s+1)}(1+\log(1/a))$. It is absorbed by
$a^r+N^{2-2\alpha}a^{-\mathsf d\alpha}$: balancing the summands gives the power
$(2\alpha-2)r/(\mathsf d\alpha+r)<2/(s+1)$ because $r<2\alpha\le\mathsf d$.
On $A$, the bounded fixed-horizon error costs $C_R^rP_N(A)$.

\emph{Large errors at short times.}
On~$\{\mathcal E_N\le R\}$, a value~$D_N(h)/h>u$ requires~$h<H_u=C_R/u$. We can therefore increase the comparison radius proportionally to~$\sqrt u$ until it reaches a fixed upper bound, keeping~$a_u^2H_u\le a^2T$. This makes the event of failure less likely at the larger levels. We choose~$u_0>C_R/T$ large enough to absorb the bounded deterministic terms below and exceed~$CJ_N\Lambda_0^b=O(a)$. We fix~$\bar a\le a_0$ so that~$B_u\le1$ for~$a_u\le\bar a$. For each~$u\ge u_0$, use the following parameters.
\begin{center}
\begin{tabular}{@{}p{.22\textwidth}p{.73\textwidth}@{}}
\toprule
Law and horizon & $Q_{N,a_u}$, $H_u=C_R/u$.\\
Radius & $a_u=\min\{\bar a,a\sqrt{u/u_0}\}$ if $a<\bar a$;
                  $a_u=a$ otherwise.\\
Clipping height & $B_u=C_1a_u\log(2/a_u)e^{L_*[\log(2/a_u)]^{1/3}}$.\\
Exceptional event & $A_u$ is $\mathcal G^c$ from Proposition~\ref{prop:general-field-concentration} with
$(a,T,B)$ replaced by $(a_u,H_u,B_u)$.\\
\bottomrule
\end{tabular}
\end{center}
Since~$B_u/a_u\le B/a$ and~$a_u^2H_u\le a^2T$, the concentration conditions persist. Also~$a_u\ge a$, so~$c_0Na_u^{\mathsf d}\ge\Lambda_0$. At each level, we apply Proposition~\ref{prop:general-field-concentration} under~$Q_{N,a_u}$ and transfer back to the same product law by~\eqref{eq:iid-exit}. We obtain
\begin{equation}\label{eq:scale-ladder-exit}
 P_N(A_u)\le C N^{2-2\alpha}a_u^{-\mathsf d\alpha}.
\end{equation}
On~$A_u^c$, we obtain by Corollary~\ref{cor:field-agreement} agreement through~$H_u$ as above. Synchronous integration bounds the normalized error through that time by~$C_T(a_u^2+B_u+H_N^*)$, with~$H_N^*$ evaluated at~$a_u$ through~$H_u$.
After absorbing the bounded terms, we obtain from~\eqref{eq:iid-force-tail-direct} with~$L=(cu/J_N)^{1/b}\ge \Lambda_0$
\begin{equation}
 P_N(A\cap\{\mathcal E_N\le R\}\cap\{S_N>u\})
 \le P_N(A_u)+C N^{-2/(s+1)}u^{-\alpha/b},\qquad u\ge u_0.
\end{equation}
The force bound is uniform in $a_u$ above its baseline $Ca_u$.
For $r<\alpha/b$, its layer integral is $O_r(N^{-2/(s+1)})=O_r(a^r)$,
since $a\gtrsim N^{-2/(s\mathsf d)}$ and $2r/(s\mathsf d)<2/(s+1)$.
Below $u_0$, we use $P_N(A)$. If $a<\bar a$, saturation occurs at
$u_{\rm sat}=u_0(\bar a/a)^2$, and
\begin{align}
 \int_{u_0}^{u_{\rm sat}}ru^{r-1}P_N(A_u)\dd u
 &\le C N^{2-2\alpha}a^{-\mathsf d\alpha}
       \int_{u_0}^{\infty}ru^{r-1}(u/u_0)^{-\mathsf d\alpha/2}\dd u\notag\\
 &\le C_rN^{2-2\alpha}a^{-\mathsf d\alpha},
\end{align}
since $r<\alpha/b<\mathsf d\alpha/2$. After saturation, starting at $u_0$
if $a\ge\bar a$, use $a_u\ge\bar a$ and $S_N\le C_RN^{2/s}$; the remaining
cost is $O_r(N^{2r/s+2-2\alpha})$. This proves~\eqref{eq:master}.
\end{proof}

\begin{corollary}[Limiting absolute rates]\label{cor:original-limiting-rate}
With $\beta_0=2/(s\mathsf d)$, $\beta_1=4/(\mathsf d^2+rs)$ and
$\beta_*=\min(\beta_0,\beta_1)$, suppose
\begin{equation}\label{eq:original-limiting-noise}
 N^{-2\beta_*}\exp(4L{L_N}^{1/3})\le\nu\le1.
\end{equation}
For each observable $Y$ in Theorem~\ref{thm:moments}, in its indicated moment range,
\begin{align}
 \|Y\|_r&\le C\max\{N^{-\beta_0}{L_N},
          N^{-\beta_1}{L_N}^{\mathsf d^2/(\mathsf d^2+rs)}\}\notag\\
 &\le C N^{-\beta_*}{L_N}.\label{eq:original-limiting-rate}
\end{align}
The sum of the two fixed-horizon and normalized-position norms obeys the same bound.

\end{corollary}
\begin{proof}[Proof of the corollary and the two theorems]
We choose $K$ large and set
\begin{equation}\label{eq:optimized-iid-radius}
 a=K\max\{N^{-\beta_0},N^{-\beta_1}{L_N}^{-r/(\mathsf d\alpha+r)}\},
 \qquad B=C_1 a{L_N} e^{L_*{L_N}^{1/3}}.
\end{equation}
For $s=2$, the inequality $\beta_1<1/\mathsf d$ implies that $Na^{\mathsf d}\gg{L_N}$.
For $s>2$, the first radius gives $c_0Na^{\mathsf d}\ge \Lambda_0$.
The noise window with $L$ large ensures~\eqref{eq:general-concentration-scales}.
The second radius gives $N^{2-2\alpha}a^{-\mathsf d\alpha}\lesssim(a{L_N})^r$
because $\beta_1(\mathsf d\alpha+r)=2\alpha-2$. The remaining powers
$(2r-4)/s$ and $-4/s$ are strictly below $-r/\mathsf d$ on their respective ranges.
Thus,~\eqref{eq:master} and~\eqref{eq:fixed-master} give the bound~$C_r aL_N$ after taking the $r$th root. This proves the corollary and the moment theorem. Strictness of the inequality for~$\tau$ absorbs~$L_N$ at a fixed noise power. The coarse moment bounds cover bounded~$N$.

For~\eqref{eq:probability-main} and~\eqref{eq:fixed-horizon-main}, we take $a=N^{-\beta}/L_N$ and use the formula for $B$ in~\eqref{eq:optimized-iid-radius}. For large $N$, we have $N^{-1/\mathsf d}\le a$ and $\log(2/a)\le L_N$. Moreover,
\begin{equation}
 1-\mathsf d\beta>(s-2)/s,\qquad
 qB^2T/\nu\le C_T L_N N^{\delta-2\beta}\exp(2L_*L_N^{1/3})\longrightarrow0.
\end{equation}
Thus, $c_0Na^{\mathsf d}\gg\Lambda_0$ and Lemma~\ref{lem:clipping-cost} applies. The exceptional event $A$ in its proof costs $CN^{2-2\alpha}a^{-\mathsf d\alpha}$. On $A^c$, use $S_N\le C_T(aL_N+H_N^*)$ and~\eqref{eq:iid-force-tail-direct} with $L=(N^{-\beta}/J_N)^{1/b}\gg\Lambda_0$. Indeed,
\begin{equation}
 N^{2-2\alpha}a^{-\mathsf d\alpha}
 =L_N^{\mathsf d\alpha}N^{-(4-\mathsf d^2\beta)/s},\qquad
 N^{2-\alpha}L^{-\alpha}=N^{-(2-\mathsf d\beta)/(\mathsf d-1)}.
\end{equation}
This proves~\eqref{eq:probability-main}.

For the expectation, we take $r=1$ directly in~\eqref{eq:fixed-master}. We obtain
\begin{align}
 \E_{P_N}D_N(T)
 &\le C_T\big[a\log(2/a)+N^{2-2\alpha}a^{-\mathsf d\alpha}+N^{2-2\alpha}\big]\notag\\
 &\le C_T\big[N^{-\beta}+L_N^{\mathsf d\alpha}N^{-(4-\mathsf d^2\beta)/s}\big].
\end{align}
For $\mathsf d\ge5$, the second term is $o(N^{-\beta})$ since
\begin{equation}
 4-(\mathsf d^2+s)\beta>
 \frac{2(\mathsf d^2-5\mathsf d+2)}{\mathsf d s}>0.
\end{equation}
In dimension four, the second exponent is $2-8\beta$, equal to $\beta$ at $2/9$. The energy bound covers the remaining bounded values of $N$.
\end{proof}

\begin{remark}[The expectation gap]\label{rem:open-problem}
For the exact force with independent initial phases, we take~$\nu=N^{-\delta}$. In dimension four, our bounds leave the comparison with~$\sqrt\nu/\log N$ undecided for~$\E_{P_N}S_N$ when~$4/9\le\delta<1/2$. For~$D_N(T)$, the undecided intervals are~$[1/2,1)$ in probability and~$[4/9,1)$ in expectation. In dimensions~$\mathsf d\ge5$, both modes of convergence remain undecided in the ranges
\begin{equation}
 \frac4{\mathsf d s}\le\delta<\frac2{\mathsf d}\quad\text{for }S_N,\qquad
 \frac4{\mathsf d s}\le\delta<1\quad\text{for }D_N(T).
\end{equation}
Indeed, at~$a=N^{-\delta/2+o(1)}$, the exponent of~$Na^{\mathsf d}$ is~$1-\mathsf d\delta/2$. To dominate the entropy bound of order~$N^{(s-2)/s}$ up to logarithms by a power of~$N$, we need~$1-\mathsf d\delta/2>(s-2)/s$, i.e.~$\delta<4/(\mathsf d s)$.

There is a further loss in dimension four. Let
\begin{equation}
 \tau_a=\inf\{t\in[0,T]:\|D_a(t)\|_\infty\ge B\},\qquad \inf\varnothing=\infty\,.
\end{equation}
This is the first exit of the field on the whole space. For~$\nu=N^{-\delta}$ with~$0\le\delta<1/2$, choose
\begin{equation}
 a=N^{-\delta/2}e^{-2L L_N^{1/3}},\qquad B=C_1 aL_N e^{L_*L_N^{1/3}}\,.
\end{equation}
We fix~$C_1,L_*$ large enough for the bound by~$B/2$ in the proof of Lemma~\ref{lem:clipping-cost}, then take~$2L>L_*$. We have
\begin{equation}
 \frac{Na^4}{L_N}=\frac{N^{1-2\delta}}{L_N}e^{-8L L_N^{1/3}}\longrightarrow\infty,\qquad
 \frac{qB^2T}{\nu}\le C_T L_N^3e^{-(4L-2L_*)L_N^{1/3}}\longrightarrow0\,.
\end{equation}
Thus,~\eqref{eq:general-concentration-scales} holds for large~$N$. By~\eqref{eq:general-concentration}, $\{\tau_a\le T\}\subset\mathcal G^c$ with the choice of~$\mathcal G$ in Lemma~\ref{lem:clipping-cost}. Taking~$\Lambda=c_0Na^4$ in~\eqref{eq:iid-exit}, we obtain
\begin{equation}\label{eq:open-interval-exponent}
 P_N(\tau_a\le T)\le CN^{-2}a^{-8}
 =CN^{4\delta-2}\exp(16L L_N^{1/3})\,.
\end{equation}
Dividing this upper bound by~$\sqrt\nu/\log N$, we obtain~$CN^{9\delta/2-2}\exp(16L L_N^{1/3})\log N$, which tends to zero precisely for~$\delta<4/9$. This calculation gives no lower bound on the probability of clipping or on the error after exit. The reverse entropy estimate also leaves that error undetermined, as explained in Remark~\ref{rem:entropy-mixture-obstruction}.

The initial-force obstruction concerns the error divided by the elapsed time. For comparison, in the plane at fixed diffusivity, including zero, Duerinckx and Jabin~\cite[Theorem~1.1]{supp-DJ} prove narrow convergence of fixed-order marginals at each prescribed time for symmetric weak duality solutions under their assumptions on the initial law and reference solution.
\end{remark}

\section{Auxiliary, core-regularized, and prepared-Gibbs systems}
\label{sec:comparison-models}

We keep $\mathsf d\ge4$, $s=\mathsf d-2$, the exponents~\eqref{eq:integrability-exponents}
and Assumption~\ref{ass:reference}. A star denotes the supremum through $H\le T$.

\subsection{Tracking with a clipped smooth force}

We first bound how early clipping can occur if the initial field discrepancy is small. Let~$\tau_a$ be the first exit defined in Remark~\ref{rem:open-problem}, now in any dimension~$\mathsf d\ge4$. We take~$H=T$ in the next estimate. If~$\|D_a(0)\|_\infty\le B/4$, $B/a\ge c\log(2/a)$, and~$M\ge1$, then
\begin{equation}\label{eq:inverse-exit-time}
 \tau_a^{-1}\le C_T(M/a+a^{-\mathsf d}Y_M^*/(MB)).
\end{equation}
Indeed, integrating $\operatorname{div}D_a$ on $B_{R+R_\phi a}(x)$,
where $R_\phi a$ bounds the mollifier support radius, bounds the smoothed empirical mass
there by the reference mass plus $CB R^{\mathsf d-1}$. By positivity, we obtain, until $\tau_a$,
\begin{align}
 \widetilde\mu_N^x(t)(B_R(x))&\le C(R^{\mathsf d}+BR^{\mathsf d-1}),\quad R\ge a,\label{eq:gauss-occupation}\\
 \sup_x N^{-1}\sum_i|D\mathsf K_a(x-\widetilde x_i^t)|
 &\le C(\log(2/a)+B/a).\label{eq:stopped-kernel-derivative}
\end{align}
The second line sums $C(1+B/(2^ja))$ over shells through radius one, bounding the
exterior by mass one. In $\partial_tD_a$, split the velocities at $2M$. The fast
part costs $Ca^{-\mathsf d}Y_M^*/M$ since $|v|\le\psi_M(v)/(2M)$ there; the rest,
including $\partial_t E^a$, costs $CMB/a$. A finite exit requires growth $3B/4$.

\begin{lemma}[Progressive marking]\label{lem:progressive-tracking}
We consider~\eqref{eq:aux} with $N^{-1/\mathsf d}\le a\le a_0$, $0\le B\le1$ and the
polynomial Gaussian envelope~\eqref{eq:initial-data-polynomial-gaussian-envelope}.
We set $b_{\rm c}=c_*N^{-1/s}$, $c_*>0$ fixed,
$U=N^{-2}\sum_{i<j}\mathsf g_{C_\phi b_{\rm c}}(\widetilde x_i-\widetilde x_j)$ and
$F_r=N^{-2}\sum_{i\ne j}\min(|\mathsf K_{\loc,a}(\widetilde x_i-\widetilde x_j)|,r^{1-\mathsf d})$.
We choose $C_\phi$ large enough that $\mathsf g_{C_\phi b_{\rm c}}\gtrsim b_{\rm c}^{-s}$ on $B_{2b_{\rm c}}$.
For $0<h\le H$, $M\ge1$,
\begin{equation}\label{eq:progressive-tracking}
 \frac{\widetilde D_N(h)}h\le C_T\left[a^2+B+F_{b_{\rm c}}^*+\frac{MU(0)}h+
 \frac{M^2U^*+Y_M^*}{b_{\rm c}}+\frac{Y_M^*+\overline Y_M^*}{Mh}\right].
\end{equation}
Under~\eqref{it:gibbs-law} and~\eqref{eq:weighted-marginals}, we have the following bounds uniformly in~$H$.
\begin{align}
 \log\E_{Q_N}e^{cNU^*}&\le CNb_{\rm c}^2+C{L_N},\qquad
 \log\E_{Q_N}e^{cNb_{\rm c}F_{b_{\rm c}}^*}\le CNb_{\rm c}a+C{L_N},\label{eq:progressive-maximal-mgf}\\
 \log\E_{Q_N}e^{cN\overline Y_M^*}&\le CNe^{-cM^2}.\label{eq:progressive-reference-maximal-mgf}
\end{align}
\end{lemma}
\begin{proof}
We write $e_i=|\widetilde v_i-\bar v_i|$ and let $m_i\in[0,1]$ be adapted right-continuous
weights of bounded variation. For any continuous semimartingale $z_i$,
\begin{equation}\label{eq:mark-product}
 d(m_i z_i)=m_i(t-)\,dz_i+z_i\,dm_i\quad\text{on }(0,t],
\end{equation}
with the initial product added separately. Where $m_i<1$, suppose the local row is
bounded by its $r$-capped row. Since the Brownian increments cancel in the velocity difference, we multiply the inequality for the absolute velocity difference by~$1-m_i$ and set $W_m=N^{-1}\sum_i m_i e_i$. By the product rule, the derivative, in the sense of measures, of the sum of the mean position error and the weighted mean velocity error is bounded above by~$C$ times that sum plus $F_r+B+Ca^2+W_m$ and the measure $N^{-1}\sum_i e_i(dm_i)_-$. Applying Gronwall's inequality and adding back the discarded part of the velocity error, we obtain
\begin{equation}\label{eq:shared-mark-tracking}
 \widetilde D_N(h)/h\le C_T\left[F_r^*+B+a^2+
 h^{-1}\sup_{t\le h}W_m(t)+(Nh)^{-1}\sum_i\int_{(0,h]}e_i(dm_i)_-\right].
\end{equation}
We mark each particle as soon as its nearest-neighbor distance $\delta_i$ is at most $b_{\rm c}$, including at time zero. A decrease from~$2b_{\rm c}$ to the marking threshold requires a total variation of at least $b_{\rm c}$. At almost every time, we may differentiate a distance attaining the minimum. By an angular packing argument, the nearest-neighbor graph has bounded indegree. Both endpoints of each edge of length at most $2b_{\rm c}$ have a neighbor within this distance. Since $Nb_{\rm c}^s=c_*^s$, the fraction of such particles is at most $CU$. Hence, the fraction of marked particles satisfies
\begin{equation}\label{eq:nearest-neighbour-crossing}
 \beta(h)\le N^{-1}\#\{\delta_i(0)\le2b_{\rm c}\}
 +\frac C{Nb_{\rm c}}\int_0^h\sum_i|\widetilde v_i|\1_{\delta_i\le2b_{\rm c}}\,dt
 \le CU(0)+\frac C{b_{\rm c}}\int_0^h(MU+Y_M/M)\,dt.
\end{equation}
We use $W_m\le4M\beta+(Y_M+\bar Y_M)/(2M)$ and $(dm_i)_-=0$ in~\eqref{eq:shared-mark-tracking}.

In the first inequality of~\eqref{eq:capped-mgf}, the potential weight absorbs the factor $c\mathsf g_{C_\phi b_{\rm c}}/N$, and the norm obtained by integration at each leaf is $O(b_{\rm c}^{2-\mathsf d/q})=O(b_{\rm c}^2)$. Using the second inequality in the same display, we obtain, for polynomial radii $r\le c_1a$,
\begin{equation}\label{eq:strong-core-energy-fixed-time}
 \log\E_{Q_N}e^{cNU(t)}\le CNb_{\rm c}^2,\qquad
 \log\E_{Q_N}e^{cNrF_r(t)}\le CNra .
\end{equation}
For $Z=U,rF_r$,~\eqref{eq:capped-stability} bounds $Z$ by $C(1+\mathsf H_{a,N})$.
At bounded energy, the speeds, inverse gaps, and Lipschitz constants of the kernels
on the path are polynomial; a polynomial mesh costs $O({L_N})$ in the log moment
and $O(1/N)$ in $Z$. Up to a fixed large level use the mesh tails and the energy
exception $Ce^{-cN}$; above it energy domination gives $Ce^{-cNu}$ at height $u$.
Integrating, we obtain~\eqref{eq:progressive-maximal-mgf}, also with $r$ in the force term.
For $J_i=\sup_{t\le H}\psi_M(\bar v_i^t)$, Gaussian velocity tails and Brownian reflection
give $\E_{f^\circ,W}(e^{cJ_i}-1)\le Ce^{-cM^2}$. We expand the product of
$1+(e^{cJ_i}-1)$ using the Gibbs insertion bound, or independence under $P_N$.
\end{proof}

\begin{theorem}[Auxiliary tracking at general scales]\label{thm:auxiliary-short-time}
For $0<H\le T$, let
\begin{equation}\label{eq:auxiliary-general-scales}
 N^{-1/\mathsf d}\le a\le a_0,\quad 0\le B\le1,\quad L{L_N}(a^2+B^2)H\le\nu\le1 ,
\end{equation}
with $a_0,L$ depending only on the reference, $\phi,\mathsf d,T$ and the data.
For the singular auxiliary dynamics under $P_N$, each $0<p<\alpha/b$ admits a nonnegative
remainder with
\begin{equation}\label{eq:auxiliary-short-time}
 \widetilde S_N^{(H)}\le C_p(a+B)+\mathcal R_N^{(H)},\qquad
 \|\mathcal R_N^{(H)}\|_p\le C_pN^{-1/\mathsf d-c_p}.
\end{equation}
At $H=T$, every $0<p<2\alpha$ satisfies
\begin{equation}\label{eq:auxiliary-all-finite-moments}
 \|\widetilde D_N(T)\|_p+
 \left\|\sup_{0<t\le T}\frac1{Nt}\sum_i|\widetilde x_i^t-\bar x_i^t|\right\|_p
 \le C_p(a+B).
\end{equation}
The constants $C_p,c_p>0$ are uniform in the admissible scales.
\end{theorem}
\begin{proof}
We first estimate the error divided by the elapsed time. The terms with a factor~$1/h$ in~\eqref{eq:progressive-tracking} are useful only when~$h$ is sufficiently large. For shorter times, we keep track of the groups of particles that were already close at time zero.

We take~$1<p<\alpha/b$. Monotonicity of the moments then gives the assertion for smaller orders. We choose
\begin{equation}
 1/s+1/\mathsf d<\sigma<2/s,\qquad 1/\mathsf d<\theta<1/s<\beta_0<\sigma-1/\mathsf d
\end{equation}
and put~$h_0=N^{-\beta_0}$ and~$M=C_p\sqrt{L_N}$. For the Gibbs law at radius~$a$,~\eqref{eq:auxiliary-general-scales} implies the hypotheses of Proposition~\ref{prop:hierarchy} for~$L$ large. We may therefore use~\eqref{eq:weighted-marginals} through~$H$.
For $Q_N(F>A+u)\le Ce^{-c\lambda u}$, we use~\eqref{eq:iid-exit} above
$\lambda u=N^{1-\sigma}\gg \Lambda_0$. By integration, we obtain
$\|(F-A)_+\|_p\lesssim N^{1-\sigma}/\lambda$, since $p<\alpha$ and
$N^{2-\alpha}(N^{1-\sigma})^{-\alpha}\le1$.
Thus,~\eqref{eq:velocity-all-levels} and~\eqref{eq:progressive-maximal-mgf}--\eqref{eq:progressive-reference-maximal-mgf} give
\begin{equation}\label{eq:short-time-input-moments}
 \|U^*+Y_M^*+\bar Y_M^*\|_p\lesssim_p N^{-\sigma}{L_N}^C,\qquad
 \|(F_{b_{\rm c}}^*-Ca)_+\|_p\lesssim_p N^{-\sigma+1/s}{L_N}^C .
\end{equation}
At $h\ge h_0$, the excess in~\eqref{eq:progressive-tracking} is bounded by
$(F_{b_{\rm c}}^*-Ca)_++CM^2h_0^{-1}(U^*+Y_M^*+\bar Y_M^*)$, of norm $O_p(N^{-1/\mathsf d-c_p})$.

\emph{The initial groups.}
For~$h\le h_0\wedge H$, we set~$R=N^{-\theta}$ and~$r=R/8$. Join two labels whose initial positions are within~$R$ of each other. The groups~$A$ are the connected components of this graph and are kept fixed. Whenever two particles from different groups come within~$r$ of one another, mark both groups from that time on. We stop the estimate for an unmarked group at its first such contact. For any fixed~$D$, we can choose~$K$ and the constant in~$M$ so that all groups have size at most~$K$ and all initial speeds are at most~$M$, except on an event of probability~$O(N^{-D})$. Indeed, a component of size greater than~$K$ contains a tree on~$K+1$ labels. Summing over the labels and integrating each successive leaf, we obtain
\begin{equation}
 P_N\big(\max_A |A|>K\big)\le C_K N(C_KNR^{\mathsf d})^K,\qquad
 NR^{\mathsf d}=N^{1-\theta\mathsf d}.
\end{equation}
Since $\theta>1/\mathsf d$, the right side is $O(N^{-D})$ for $K$ sufficiently large. The speed bound follows from~\eqref{eq:initial-data-polynomial-gaussian-envelope}.
Let $I_A(t)$ sum the stopped impulses of $N^{-1}|\mathsf K_r-\mathsf K_a|$ over
rows in $A$, and let $H_A$ be the sum of its kinetic energies and its internal
$N^{-1}\mathsf g_r$ potential, initially $U_A$ in the potential part.
Before the stop, internal work cancels. The drift of $\sqrt{|A|+H_A}$ is at most
$C_K(1+\dot I_A)$ and the bracket rate is at most $\nu$.
Require the stopped martingale of every subset of at most $K$ labels and every
Brownian velocity increment to have maximum at most one through $h_0\wedge H$.
Conditional on the phases the exception costs $O(N^Ke^{-c_K/h_0})$. Thereafter,
\begin{equation}\label{eq:short-time-impulse-energy}
 \sup_{u\le t}\sqrt{H_A(u)}\le C_K(M+\sqrt{U_A}+I_A(t))\qquad(t\text{ before contact}).
\end{equation}
We set $Z_A=C_KN^{-1}\sum_{i<j\in A}r_{ij}^{1-\mathsf d}\1_{r_{ij}<2r}$ for initial
distances $r_{ij}$. The sum $e_A(t)$ of the phase errors before contact satisfies
\begin{equation}\label{eq:short-time-unmerged-impulse}
 e_A(t)\le C_K[tZ_A+I_A(t)+t|A|(a^2+B)+\int_0^t e_A].
\end{equation}
Indeed, if $I_A(t)>M+\sqrt{U_A}$ use~\eqref{eq:short-time-impulse-energy} directly.
Otherwise, speeds are $O_K(M+\sqrt{U_A})$. For $U_A>M^2$, the hard force rows sum
to at most $C_KN^{1/s}U_A^b\le Z_A$, using $\mathsf g\le\mathsf g_r+Cr^{-s}$,
$Nr^s\ge1$, and convexity. For $U_A\le M^2$, all internal initial gaps are
at least $c_K N^{-1/s}M^{-2/s}$. The displacement $C_Kh_0M$ is smaller by a power
and is $o(r)$, so current hard forces are bounded by the same initial pair sum.
Integration of the synchronous equation proves~\eqref{eq:short-time-unmerged-impulse}.

\emph{The initial pair sum.}
We adapt the proof of Lemma~\ref{lem:positive-initial-pairs} of the main paper. We set
\begin{equation}
 g_{ij}=r_{ij}^{1-\mathsf d}\1_{\{r_{ij}<2r\}},\qquad G=\sum_{i<j}g_{ij}\,.
\end{equation}
Since the initial groups are disjoint, $N^{-1}\sum_{|A|\le K}Z_A\le C_K G/N^2$ pointwise. We may thus estimate~$G$ under~$P_N$ before conditioning on any information about the groups. For~$m_r=\sup_x\int_{|x-y|<2r}|x-y|^{1-\mathsf d}\rho^\circ(y)\dd y$, polar integration gives
\begin{equation}
 m_r\le Cr,\qquad \E_{P_N}g_{12}^p\le C\int_0^{2r}u^{\mathsf d-1-p(\mathsf d-1)}\dd u
 \le C_p r^{\mathsf d-p(\mathsf d-1)}\,.
\end{equation}
Given~$x_i^\circ,x_j^\circ$, every other pair has conditional mean at most~$m_r$, including the pairs with one of these two labels. Since~$0<p-1<1$, subadditivity and conditional Jensen's inequality give
\begin{align}
 \E_{P_N}[G^{p-1}\mid x_i^\circ,x_j^\circ]
 &\le g_{ij}^{p-1}+\big(\E_{P_N}[G-g_{ij}\mid x_i^\circ,x_j^\circ]\big)^{p-1}
 \le g_{ij}^{p-1}+(N^2m_r)^{p-1},\\
 \E_{P_N}G^p&=\sum_{i<j}\E_{P_N}\big[g_{ij}\E_{P_N}[G^{p-1}\mid x_i^\circ,x_j^\circ]\big]
 \le N^2\E_{P_N}g_{12}^p+(N^2m_r)^p\,.
\end{align}
Taking the $p$th root and dividing by~$N^2$, we obtain
\begin{equation}\label{eq:short-time-initial-force}
 \left\|N^{-1}\sum_{|A|\le K}Z_A\right\|_p
 \le C_{p,K}(r+N^{2/p-2}r^{\mathsf d/p-(\mathsf d-1)})
 \le C_pN^{-1/\mathsf d-c_p}.
\end{equation}

Indeed,~$\theta>1/\mathsf d$ and the exponent of decay in the second term is
\begin{equation}
 2-2/p+\theta(\mathsf d/p-\mathsf d+1)
 =1/\mathsf d+(1-1/p)+(\theta-1/\mathsf d)(\mathsf d/p-\mathsf d+1)>1/\mathsf d\,.
\end{equation}

\emph{The marked groups.}
Let~$\mathcal M(t)$ be the union of the groups marked by~$t$. Call a group mobile if at least one of its particles has traveled a distance of at least~$R/4$ along its path by~$t$. Two nonmobile groups cannot have met, since their initial separation exceeds~$R$. Between contacts with two distinct nonmobile groups, the same visiting particle must travel at least~$R-2(R/4+r)=R/4$. Thus, the number of nonmobile groups met by one mobile group is at most~$K$ plus~$4/R$ times the total path length of that group. The latter length is at least~$R/4$. Counting at most~$K$ labels per group, we obtain
\begin{align}
 R|\mathcal M(t)|&\le C_K\sum_{i\in\mathcal M(t)}\int_0^t|\widetilde v_i|,\label{eq:short-time-path-length}\\
 |\mathcal M(t)|&\le C_K(t/R)^2NY_M^*.\label{eq:short-time-merged-count}
\end{align}
For the second inequality, we split the speeds at~$2M$. The smaller speeds contribute at most $2Mt|\mathcal M(t)|$ to the sum in~\eqref{eq:short-time-path-length}. For the larger speeds, we have by the Cauchy--Schwarz inequality
\begin{equation}
 \sum_{i\in\mathcal M(t)}\int_0^t|\widetilde v_i^u|\1_{\{|\widetilde v_i^u|\ge2M\}}\dd u
 \le t\big(|\mathcal M(t)|NY_M^*\big)^{1/2}\,.
\end{equation}
Since~$Mt\le Mh_0=o(R)$, we absorb the slow part and square to get~\eqref{eq:short-time-merged-count}.
On the same set, we split the reference speeds as well. The slow part of its mean
speed is $O(M(t/R)^2Y_M^*)$, and the fast part is at most
$C(t/R)(Y_M^*+\bar Y_M^*)$. Integrating for the positions, we obtain
\begin{equation}\label{eq:short-time-merged-error}
 (Nt)^{-1}\sum_{i\in\mathcal M(t)}(|\widetilde x_i^t-\bar x_i^t|+
 |\widetilde v_i^t-\bar v_i^t|)\le C_K R^{-1}(Y_M^*+\bar Y_M^*).
\end{equation}
The shell formula gives $|\mathsf K_r-\mathsf K_a|\lesssim
\min(|\mathsf K_{\loc,a}|,(cr)^{1-\mathsf d})$ and $cr>b_{\rm c}$;
hence $\sum_A I_A(t)\lesssim Nt F_{b_{\rm c}}^*$. We sum
\eqref{eq:short-time-unmerged-impulse}, add~\eqref{eq:short-time-merged-error} and apply
Gronwall's inequality. Equations~\eqref{eq:short-time-input-moments} and~\eqref{eq:short-time-initial-force}
give the required excess on the common event. On the complement of this event, we take a strictly
larger $p_0<\alpha/b$, use $\|\widetilde S_N^{(H)}\|_{p_0}\lesssim N^{2/s}$
from~\eqref{eq:local-force-energy}, and choose $D(1/p-1/p_0)>2/s+1/\mathsf d+1$.

\emph{The fixed horizon.}
We take $H=T$, $M=C\sqrt{L_N}$, and $\lambda=Nb_{\rm c}/M^2$. By~\eqref{eq:progressive-tracking},
\begin{equation}
 \widetilde D_N(T)\le C_T\left[a^2+B+F_{b_{\rm c}}^*
    +\frac{M^2}{b_{\rm c}}(U^*+Y_M^*+\bar Y_M^*)\right].
\end{equation}
We apply H\"older's inequality and~\eqref{eq:progressive-maximal-mgf}--\eqref{eq:progressive-reference-maximal-mgf} together with~\eqref{eq:force-gibbs-moments}. For $F_{b_{\rm c}}^*$, use convexity of the logarithmic moment generating function between zero and $cNb_{\rm c}$. For sufficiently small $c>0$, we obtain
\begin{equation}
 \log\E_{Q_N}e^{c\lambda\widetilde D_N(T)}
 \le C\lambda(a+B)+CNb_{\rm c}^2+CNe^{-cM^2}+CL_N.
\end{equation}
We choose the constant in $M$ large. Since $M^2b_{\rm c}+L_N/\lambda=o(a)$ uniformly for $a\ge N^{-1/\mathsf d}$, we have, with $u_0=C(a+B)$ and $C$ sufficiently large,
\begin{equation}
 Q_N(\widetilde D_N(T)>u_0+u)\le Ce^{-c\lambda u}\qquad(u\ge0).
\end{equation}
For $u\ge U_0$, where $U_0$ is a sufficiently large fixed constant, we also have
$Q_N(\widetilde D_N(T)>u)\le Ce^{-cNu^2}$. Indeed, integrating the position equation and applying Cauchy--Schwarz bounds the squared error by
\begin{equation}
 C_T\left[\sup_{t\le T}\mathsf H_{a,N}(t)+N^{-1}\sum_i\sup_{t\le T}|\bar v_i^t|^2\right].
\end{equation}
We use~\eqref{eq:gibbs-maximal-energy} for the first term. For the second, the reference drift is bounded, and the Gaussian velocity and Brownian tails give a finite exponential moment of the squared maximal speed at a small fixed parameter. Expanding the product as in~\eqref{eq:progressive-reference-maximal-mgf} and applying~\eqref{eq:initial-marginal} bounds the exponential moment of the sum by $e^{CN}$.

Now, $\lambda a\gtrsim N^{1-1/s-1/\mathsf d}/L_N\gg\Lambda_0$ since
$1-1/s-1/\mathsf d-(s-2)/s=1/s-1/\mathsf d>0$. We apply~\eqref{eq:iid-exit} at levels proportional to $\lambda u$ and $Nu^2$, respectively. For $V=(\widetilde D_N(T)-u_0)_+$, we obtain
\begin{equation}
 P_N(V>u)\le C
 \begin{cases}
 N^{2-\alpha}(\lambda u)^{-\alpha},& a\le u<U_0,\\
 N^{2-2\alpha}u^{-2\alpha},&u\ge U_0.
 \end{cases}
\end{equation}
For $0<p<2\alpha$, integration against $pu^{p-1}\dd u$ gives
\begin{equation}
 \E_{P_N}V^p\le a^p+C_p N^{-(3s-2)/s^2}L_N^\alpha
 \int_a^{U_0}u^{p-1-\alpha}\dd u
 +C_p N^{-4/s}\frac{U_0^{p-2\alpha}}{2\alpha-p}.
\end{equation}
The integral is at most $a^{p-\alpha}/(\alpha-p)$ if $p<\alpha$, equals $\log(U_0/a)$ if $p=\alpha$, and is at most $U_0^{p-\alpha}/(p-\alpha)$ otherwise. Since
$(3s-2)/s^2\ge2/s>\max(p,\alpha)/\mathsf d$, the last two terms are $o(a^p)$. Thus, $\E_{P_N}\widetilde D_N(T)^p\le C_p(a+B)^p$. Integrating the position equation, we see that the position error divided by the elapsed time is at most $\widetilde D_N(T)$, which proves \eqref{eq:auxiliary-all-finite-moments}.
\end{proof}

\begin{corollary}[Spacing-scale auxiliary tracking]\label{thm:auxiliary-absolute-rate}
At
\begin{equation}\label{eq:absolute-auxiliary-scales}
 a=B=N^{-1/\mathsf d},\qquad LN^{-2/\mathsf d}{L_N}\le\nu\le1
\end{equation}
with $L$ independent of $p$,~\eqref{eq:auxiliary-short-time} at $H=T$ and Proposition~\ref{prop:prepared-gibbs-lower} give
\begin{equation}\label{eq:absolute-auxiliary-rate}
 c_pN^{-1/\mathsf d}\le\|\widetilde S_N\|_{L^p(P_N)}\le C_pN^{-1/\mathsf d},\qquad 0<p<\alpha/b.
\end{equation}
The lower estimate holds for every $p>0$ and $0\le\nu\le1$.
\end{corollary}

\begin{proposition}[Sharp auxiliary moment thresholds]\label{prop:auxiliary-moment-threshold}
For $N\ge2$, $a,T>0$, $0\le B<\infty$, and $0\le\nu\le1$, under $P_N$, the
supremum of the phase error divided by the elapsed time has a finite $p$th moment precisely for $0<p<\alpha/b$, and
\begin{equation}\label{eq:auxiliary-fixed-horizon-threshold}
 \E\widetilde D_N(T)^p<\infty\quad\Longleftrightarrow\quad 0<p<2\alpha .
\end{equation}
The latter threshold also holds for the normalized position error of~\eqref{eq:auxiliary-all-finite-moments}.
\end{proposition}
\begin{proof}
\emph{Finiteness.}
We fix~$N,a,B,T$ and suppress the tildes on the auxiliary phases in this proof. We set
\begin{equation}
 b_i=E^a(t,x_i)+c_i,\qquad
 H=\frac1{2N}\sum_i|v_i|^2+\frac1{N^2}\sum_{i<j}\mathsf g_a(x_i-x_j)\,.
\end{equation}
The accelerations~$b_i$ are bounded. Lemma~\ref{lem:local-dynamics} in Section~\ref{ssec:auxiliary} gives noncollision and the bounds~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail} of Lemma~\ref{lem:energy} for~$H$. These arguments apply at any fixed~$a>0$, since the local potential is nonnegative and diverges at zero. For~$0<q<\alpha$, the initial energy has finite $q$th moment. Indeed, the velocities have Gaussian tails and the contribution near zero of each pair is bounded by a constant times~$\int_0^1 u^{\mathsf d-1-sq}\dd u$. Consequently,~$H^*=\sup_{t\le T}H(t)$ has the same finite moments.

The velocity bound and the position equation give
\begin{equation}
 \widetilde D_N(T)\le (1+T)\left(\sqrt{2H^*}+\frac1N\sum_i\sup_{t\le T}|\bar v_i^t|\right)\,.
\end{equation}
The last term has all moments. Integrating the velocity difference also bounds the normalized position error by~$\widetilde D_N(T)$. For the supremum of the error divided by the elapsed time, use cancellation of the Brownian increments and~\eqref{eq:local-force-energy} to obtain~$\widetilde S_N\le C_{N,a,B,T}(1+(H^*)^b)$. This proves finiteness in the stated ranges.

\emph{Divergence from an initial pair.}
As in Proposition~\ref{prop:moment-threshold}, we restrict each phase to a bounded box of positive probability and normalize the restriction. Its spatial density~$\rho_0$ is bounded and has autocorrelation
\begin{equation}
 C_{\rho_0}(z)=\int\rho_0(x)\rho_0(x-z)\dd x
 \longrightarrow\int\rho_0^2>0\qquad(z\to0)
\end{equation}
by continuity of translations in~$L^2$. The reference field is kept fixed. Conditional on the first two phases, all other positions are outside a sufficiently small fixed ball about~$x_1^\circ$ with probability at least~$2^{2-N}$. On this event, the only unbounded term in the initial velocity difference quotient for label~$1$ comes from label~$2$. Since the smoothed force is bounded at fixed~$a$, for sufficiently small~$r_{12}=|x_1^\circ-x_2^\circ|$ we get~$\widetilde S_N\ge r_{12}^{1-\mathsf d}/(2N^2)$. By~\eqref{eq:restricted-pair-divergence}, the $p$th moment diverges for~$p(\mathsf d-1)\ge\mathsf d$.

\emph{Divergence at positive time.}
We fix distinct initial positions and the initial velocities in the box. We take the inertia about the origin as in~\eqref{eq:stochastic-virial},
\begin{equation}
 I(t)=\frac1N\sum_i|x_i^t|^2,\qquad J(t)=\frac1N\sum_i x_i^t\cdot v_i^t\,.
\end{equation}
We write~$m_a(r)$ here for the mass of the smoothing kernel in~$B_r$ as in~\eqref{eq:shell}. Since this mass is nondecreasing, for~$r=|z|>0$, we have
\begin{equation}
 s\mathsf g_a(z)\le s(1-m_a(r))\int_r^\infty u^{1-\mathsf d}\dd u
 =(1-m_a(r))r^{2-\mathsf d}=z\cdot\mathsf K_{\loc,a}(z)\,.
\end{equation}
The internal work cancels in~$\dd H$. By It\^o's formula, antisymmetry and~$s\ge2$,
\begin{align}
 \dd I&=2J\dd t,\qquad
 \dd H=\left(\mathsf d\nu+\frac1N\sum_i v_i\cdot b_i\right)\dd t+\dd M_H,\\
 \dd J-\dd M_J
 &=\left(\frac1N\sum_i(|v_i|^2+x_i\cdot b_i)
   +\frac1{N^2}\sum_{i<j}(x_i-x_j)\cdot\mathsf K_{\loc,a}(x_i-x_j)\right)\dd t\notag\\
 &\ge (2H-C\sqrt I)\dd t\,.
\end{align}
Here,~$\dd M_H=(\sqrt{2\nu}/N)\sum_i v_i\cdot\dd W_i$ and~$\dd M_J=(\sqrt{2\nu}/N)\sum_i x_i\cdot\dd W_i$. In particular,
\begin{equation}
 \dd\la M_H\ra_t\le\frac{4\nu}N H(t)\dd t,\qquad
 \dd\la M_J\ra_t=\frac{2\nu}N I(t)\dd t,\qquad
 \sup_{t\le T} I(t)\le2I(0)+4T^2H^*\,.
\end{equation}
At the fixed initial phases,~\eqref{eq:sqrt-energy}--\eqref{eq:energy-martingale-tail} give~$\E_W H^*\le C_T(1+H(0))$. The bracket bounds justify removing the stops in~$L^2$ under this conditioning. Since~$|N^{-1}\sum_i v_i\cdot b_i|\le C\sqrt H$, we obtain~$\E_WH(t)\ge H(0)-C_T\sqrt{1+H(0)}$. Thus,
\begin{align}
 \E_W I(T)&\ge I(0)+2TJ(0)+2\int_0^T(T-t)\big(2\E_WH(t)-C\E_W\sqrt{I(t)}\big)\dd t\notag\\
 &\ge 2T^2H(0)-C_T\sqrt{1+H(0)}-C_T\ge T^2H(0)-C'_T\,,
\end{align}
where we used the boundedness of the initial box.

We now integrate over the restricted initial phases. By~\eqref{eq:inner-potential}, $H(0)\ge cN^{-2}r_{12}^{-s}$ for small~$r_{12}$. For~$p\ge2\alpha$, conditional Jensen's inequality and the lower bound on~$C_{\rho_0}$ give, for sufficiently small~$\varepsilon>0$,
\begin{equation}
 \E I(T)^{p/2}\ge\E[(\E_W I(T))^{p/2}]
 \ge c_{N,T}\int_0^\varepsilon u^{\mathsf d-1-sp/2}\dd u=\infty\,.
\end{equation}
\Needspace{6\baselineskip}
On the other hand,
\begin{equation}
 \sqrt{I(T)}\le \left(\frac1N\sum_i|\bar x_i^T|^2\right)^{1/2}
    +\frac{\sqrt N}N\sum_i|x_i^T-\bar x_i^T|\,.
\end{equation}
The first term has all moments on the box. The second therefore has infinite $p$th moment even under the restriction, hence also under~$P_N$. Evaluating both errors at~$T$ proves the two remaining divergences, including equality.
\end{proof}

\subsection{Regularized and prepared particles}

In the regularized system with iid initial phases, the pair force is
$\mathsf K_{b_{\rm c}}=\mathsf K*\psi_{b_{\rm c}}$. Thus,
\begin{equation}\label{eq:regularized-core-system}
 dx_i^{b_{\rm c}}=v_i^{b_{\rm c}}\,dt,\qquad dv_i^{b_{\rm c}}=N^{-1}\sum_{j\ne i}\mathsf K_{b_{\rm c}}(x_i^{b_{\rm c}}-x_j^{b_{\rm c}})\,dt+\sqrt{2\nu}\,dW_i .
\end{equation}
We write $S_N^{b_{\rm c}}$ for the error $S_N$ with these trajectories. For $0<b_{\rm c}<a$, the shell formula gives
\begin{align}
 G_{b_{\rm c},a}&=\mathsf g*\psi_{b_{\rm c}}-\mathsf g*\psi_a=\mathsf g_a-\mathsf g_{b_{\rm c}},\;
 F_{b_{\rm c},a}=\mathsf K_{b_{\rm c}}-\mathsf K_a=-\nabla G_{b_{\rm c},a},\label{eq:regularized-local-potential}\\
 0\le G_{b_{\rm c},a}&\le\mathsf g_a,\; \|G_{b_{\rm c},a}\|_\infty\lesssim {b_{\rm c}}^{-s},\;
 \|G_{b_{\rm c},a}\|_1\lesssim a^2,\; |F_{b_{\rm c},a}|\le|\mathsf K_{\loc,a}|,\;
 \|DF_{b_{\rm c},a}\|_\infty\lesssim {b_{\rm c}}^{-\mathsf d}.\label{eq:regularized-local-bounds}
\end{align}
The potential vanishes outside $B_a$. At the radii in
\begin{equation}\label{eq:regularized-core-radius}
 {b_{\rm c}}=c_*N^{-1/s},\qquad c_*>0,
\end{equation}
write
\begin{equation}\label{eq:regularized-initial-event}
 A_R=\{\max_i N^{-1}\sum_{j\ne i}G_{b_{\rm c},a}(x_i^\circ-x_j^\circ)\le R\}.
\end{equation}

\begin{lemma}[Regularized rows and local force]\label{lem:regularized-initial-rows}\label{lem:regularized-positive-force}
Let~$b_{\rm c}$ be as in~\eqref{eq:regularized-core-radius} and~$b_{\rm c}<a\le N^{-\epsilon}$ for fixed~$\epsilon>0$. For every~$D>0$, one can fix~$R$ so that for all large~$N$ and each fixed~$0<\lambda_0<\kappa$,
\begin{align}
 P_N(A_R^c)&\le N^{-D},\label{eq:regularized-initial-failure}\\
 \|e^{\lambda_0 e_{k,b_{\rm c},a}}G_{N,k}^R(0)\|_{L^q(W_k)}&\le C_{R,\lambda_0}^k,
 \qquad q\ge2\mathsf d,\quad 1\le k\le N\,.\label{eq:regularized-initial-weighted}
\end{align}
Here,~$G_{N,k}^R(0)$ is the initial marginal under~$P_N(\cdot\mid A_R)$ and $e_{k,b_{\rm c},a},W_k$ are the energy and weight in~\eqref{eq:marginal-energy} with~$I=\{1,\ldots,k\}$ and potential~$G_{b_{\rm c},a}$. The constant can be chosen uniformly for~$0<\lambda_0\le\kappa/2$. Bounded initial velocities allow every fixed~$\lambda_0>0$.
Under~\eqref{eq:general-concentration-scales} with $H=T$, the corresponding auxiliary local force satisfies
\begin{equation}\label{eq:regularized-positive-moments}
 \left\|\sup_{t\le T}N^{-2}\sum_{i\ne j}|F_{b_{\rm c},a}(\widetilde x_i^t-\widetilde x_j^t)|\right\|_{L^p(P_N(\cdot\mid A_R))}
 \le C_{R,p}(a+{L_N}/(Nb_{\rm c})),\qquad p>0.
\end{equation}
\end{lemma}
\begin{proof}
Given its root, a row $Z$ is a sum of independent $[0,M]$ variables with
$M=Cc_*^{-s}$ and total mean at most $m=Ca^2$. The chord bound for $e^{tY}$ and
$t=M^{-1}\log(R/m)$ give
\begin{equation}\label{eq:regularized-row-bennett}
 P_N(Z>R\mid x_i^\circ)\le\exp\{[-R\log(R/m)+R-m]/M\}.
\end{equation}
Here,~$\log(R/m)\ge2\epsilon\log N-O_R(1)$. We choose~$R$ so that~$2\epsilon R/M>D+1$ and sum over the~$N$ roots to obtain~\eqref{eq:regularized-initial-failure}.

For large~$N$, $P_N(A_R)\ge1/2$, so~$G_{N,k}^R(0)\le2(f^\circ)^{\otimes k}$. On the support of this density,
\begin{equation}
 \frac2N\sum_{i<j\le k}G_{b_{\rm c},a}(x_i-x_j)
 \le\frac1N\sum_{i\le k}\sum_{\substack{j\le k\\j\ne i}}G_{b_{\rm c},a}(x_i-x_j)\le kR\,.
\end{equation}
By~\eqref{eq:initial-data-polynomial-gaussian-envelope} and the definition of~$W_k$,
\begin{equation}
 \|e^{\lambda_0 e_{k,b_{\rm c},a}}G_{N,k}^R(0)\|_{L^q(W_k)}
 \le 2\left[Ce^{\lambda_0(1+R)}
 \left(\int\la x\ra^{-m}\dd x\right)^{1/q}
 \left(\frac{\pi}{q(\kappa-\lambda_0)}\right)^{\mathsf d/(2q)}\right]^k\,.
\end{equation}
We thus obtain~\eqref{eq:regularized-initial-weighted}. For bounded initial velocities, one can integrate over their bounded support at any fixed weight. For the force, we repeat the proof of~\eqref{eq:strong-core-energy-fixed-time}
with potential $G_{b_{\rm c},a}$, force $|F_{b_{\rm c},a}|$, radius $b_{\rm c}$, and initialization \eqref{it:conditional-law}.
The same stability~\eqref{eq:capped-stability} absorbs the graph exponent and the
leaf costs $Ca$. At time $t$, the exponential moment is at most $e^{C_R\lambda a}$
for $0\le\lambda\le c_RNb_{\rm c}$. The same time mesh applies by~\eqref{eq:regularized-local-bounds};
\eqref{it:conditional-law} and~\eqref{eq:sqrt-energy} bound the maximal-energy tail by $C_Re^{-c_RNu}$
above a fixed level. Thus, failure at $C_R(a+L/(Nb_{\rm c}))$ costs $C_Re^{-c_RL}$ for
$L\ge C_R{L_N}$. Integration proves the last assertion.
\end{proof}

For the prepared particles, the force in~\eqref{eq:particles} remains exact and the initial law is
\begin{align}
 a_N&=({L_N}\log L_N/N)^{1/\mathsf d},\label{eq:prepared-gibbs-radius}\\
 Q_N(\dd Z_N)&=\mathcal Z_N^{-1}
 e^{-N^{-1}\sum_{i<j}\mathsf g_{a_N}(x_i-x_j)}
 \prod_i h_N(x_i)f^\circ(z_i)\dd Z_N\,,\label{eq:prepared-gibbs-law}
\end{align}
with exact one-body density $f^\circ$ by Proposition~\ref{prop:gibbs}.

\begin{theorem}[Tracking for regularized and prepared particles]\label{thm:regularized-core-tracking}\label{thm:prepared-gibbs-tracking}
We fix $0<p<\infty$. In~\eqref{eq:regularized-noise-window}, the constant $L_0$ may depend on $p$. In~\eqref{eq:prepared-gibbs-noise}, both $L_0$ and $Q_N$ are independent of $p$. Uniformly in the respective windows
\begin{align}
 N^{-2/\mathsf d}e^{L_0{L_N}^{1/3}}\le\nu\le1
 &\quad\text{for the regularized system},\label{eq:regularized-noise-window}\\
 N^{-2/\mathsf d}e^{L_0{L_N}^{1/3}}\le\nu\le1
 &\quad\text{for the exact prepared system},\label{eq:prepared-gibbs-noise}
\end{align}
one has for large $N$
\begin{align}
 \|S_N^{b_{\rm c}}\|_{L^p(P_N)}&\le C_p N^{-1/\mathsf d}{L_N}^{1+1/\mathsf d},\label{eq:regularized-core-tracking}\\
 \|S_N\|_{L^p(Q_N)}&\le C_p a_N{L_N}.\label{eq:prepared-gibbs-tracking}
\end{align}
The prepared estimate also holds with $a_N=({L_N} w_N/N)^{1/\mathsf d}$ for any deterministic $w_N\to\infty$,
$w_N\le\log L_N$.
\end{theorem}
\begin{proof}
For the regularized system, we fix~$p$ and choose~$D>p((\mathsf d-1)/s+1/\mathsf d)$. We take~$R$ from Lemma~\ref{lem:regularized-initial-rows} with~$\epsilon=1/(2\mathsf d)$. We use~\eqref{it:conditional-law} with this~$R$ and take~$a=(AL_N/N)^{1/\mathsf d}$, choosing the fixed constant~$A$ after the concentration constants. For the exact prepared system, we use~\eqref{it:gibbs-law} at~$a=a_N=(L_Nw_N/N)^{1/\mathsf d}$, including~$w_N=\log L_N$.

In the regularized case, the concentration and response constants are now fixed with this choice of~$R$ and may therefore depend on~$p$. In either case, we take~$\varepsilon=a$, $r=C_1aL_N$, $B=r\exp(L_*L_N^{1/3})$, and~$L_0=2L_*+2$. We choose~$C_1,L_*$ sufficiently large in terms of the concentration and response constants. The hypotheses of Proposition~\ref{prop:general-field-concentration} hold for large~$N$. Indeed, $Na^{\mathsf d}\le C L_N\log L_N$ and in the indicated noise window
\begin{equation}
 \frac{qB^2T}{\nu}\le C_T L_N^3(L_N\log L_N)^{2/\mathsf d}e^{-2L_N^{1/3}}\longrightarrow0\,.
\end{equation}
On the event~$\mathcal G$ of that proposition, we obtain by Corollary~\ref{cor:field-agreement} agreement with the auxiliary paths, since~\eqref{eq:general-concentration} bounds the field by~$B/2$. Then~\eqref{eq:fixed-m-tracking} of Proposition~\ref{prop:label-response} bounds the error by~$C_T(H_{\rm loc}^*+r+a^2)$.

In the regularized case, we choose~$A$ large enough that~\eqref{eq:general-concentration-three-rates} gives conditional failure probability at most~$N^{-D}$. Together with~\eqref{eq:regularized-initial-failure} this gives an exceptional event~$E$ of product probability at most~$2N^{-D}$. The uniform bound on~$\mathsf K_{b_{\rm c}}$ and synchronous integration give
\begin{equation}
 \|\1_E S_N^{b_{\rm c}}\|_{L^p(P_N)}
 \le C_T(1+{b_{\rm c}}^{1-\mathsf d})P_N(E)^{1/p}
 \le C_T N^{(\mathsf d-1)/s-D/p}=o(N^{-1/\mathsf d})\,.
\end{equation}
On~$E^c$, we use~\eqref{eq:regularized-positive-moments} and~$L_N/(Nb_{\rm c})=o(a)$ to get~\eqref{eq:regularized-core-tracking}.

For the exact prepared law,~\eqref{eq:force-gibbs-moments} bounds the local force in~$L^p$ by~$C_pa_N$ since~$(s-1)/s>1/\mathsf d$ (use the first moment for~$p<1$). The exception has probability at most~$C N^{C-cw_N}$, smaller than every fixed inverse power. The full initial potential exceeds the local one by at most~$Ca_N^{-s}$. Since the local energy has an exponential tail,~\eqref{eq:sqrt-energy} and~\eqref{eq:full-force-energy} give
\begin{equation}
 \|S_N\|_{L^{2p}(Q_N)}\le C_p N^{2/s}(1+a_N^{-s})^b
 \le C_pN^{2/s+(\mathsf d-1)/\mathsf d}\,.
\end{equation}
By Cauchy--Schwarz, the contribution of the exception to the $p$th moment is smaller than every fixed inverse power. This proves~\eqref{eq:prepared-gibbs-tracking} with~$Q_N$ and~$L_0$ independent of~$p$.
\end{proof}

\begin{proposition}[Initial spacing lower bounds]\label{prop:prepared-gibbs-lower}
Uniformly for $0\le\nu\le1$, every $p>0$ and large $N$,
\begin{align}
 \|S_N^{b_{\rm c}}\|_{L^p(P_N)}&\ge c_p N^{-1/\mathsf d},\label{eq:regularized-core-lower}\\
 \|S_N\|_{L^p(Q_N)}&\ge c_p N^{-1/\mathsf d}.\label{eq:prepared-gibbs-lower}
\end{align}
The same lower bound gives~\eqref{eq:absolute-auxiliary-rate}. These initial-force
arguments require only bounded spatial density and continuity of the self-consistent
reference force at zero.
\end{proposition}
\begin{proof}
We set $r=N^{-1/\mathsf d}$, $R=\eta r$, and $0<\varepsilon\le1/4$. We fix the initial position $x$ of the first particle in the set of positive mass given by Lemma~\ref{lem:initial-data-annuli}. We write $Z_A,Z_R$ for the numbers of other labels in $A_x=B_{\varepsilon R}(x)\setminus B_{\varepsilon R/2}(x)$ and $B_R(x)$, respectively. Thus, $\rho^\circ(A_x)\ge c(\varepsilon R)^{\mathsf d}$ and $\rho^\circ(B_R(x))\le CR^{\mathsf d}$.

\emph{One isolated partner.}
For product data, we take $\eta=1$. By independence,
\begin{equation}
 P_N(Z_A=Z_R=1\mid x)
 =(N-1)\rho^\circ(A_x)(1-\rho^\circ(B_R(x)))^{N-2}
 \ge c\varepsilon^{\mathsf d}.
\end{equation}
For prepared data, conditional on $x$, the remaining particles have the cavity law of Lemma~\ref{lem:cavity-gibbs-marginals} with base density proportional to
\begin{equation}
 h_N(z)f^\circ(z,v)\exp\big(-\mathsf g_{a_N}(x-z)/N\big).
\end{equation}
The normalizing constant is $1+O(a_N^2)$ by~\eqref{eq:h-bounds}, $1-e^{-u}\le u$ for $u\ge0$, and $\|\mathsf g_{a_N}\|_1\lesssim a_N^2$. On $A_x$, the exponent has absolute value at most $C(\varepsilon\eta)^{-s}r^2$. Thus, for fixed $\eta,\varepsilon$ and sufficiently large $N$ the base density is bounded above by $Cf^\circ$ everywhere and below by $cf^\circ$ on the annulus. By~\eqref{eq:initial-marginal}--\eqref{eq:cavity-gibbs-ratios},
\begin{align}
 \E_{Q_N}[Z_A\mid x]&\ge c\varepsilon^{\mathsf d}\eta^{\mathsf d},\\
 \E_{Q_N}[Z_A(Z_R-1)\mid x]&\le CN^2(\varepsilon R)^{\mathsf d}R^{\mathsf d}
 =C\varepsilon^{\mathsf d}\eta^{2\mathsf d}.
\end{align}
Since $Z_A\le Z_R$, the variable $Z_A-Z_A(Z_R-1)$ equals $\1_{\{Z_A=Z_R=1\}}$ when $Z_R\le1$ and is nonpositive otherwise. Hence,
\begin{equation}
 Q_N(Z_A=Z_R=1\mid x)\ge
 \varepsilon^{\mathsf d}\eta^{\mathsf d}(c-C\eta^{\mathsf d}).
\end{equation}
The constants are independent of $\eta,\varepsilon$. We fix $\eta$ small enough that $C\eta^{\mathsf d}\le c/2$ in the prepared case.

\emph{The force of the remaining particles.}
We condition also on isolation and the label and position $y$ of the partner. In the regularized and prepared systems, let
\begin{equation}
 \mathcal X=N^{-1}\sum_{j:\,x_j^\circ\notin B_R(x)}
 \mathsf K(x-x_j^\circ)-(\mathsf K*\rho^\circ)(x).
\end{equation}
For large $N$, $b_{\rm c}<R$, so the exterior regularized force equals $\mathsf K$ by~\eqref{eq:shell}. Under product data, the exterior positions are independent with density $\rho^\circ$ restricted to $B_R(x)^c$ and renormalized. The omitted ball costs at most $C\int_0^R\dd u=CR$ in the mean, and the normalization and the factor $(N-2)/N$ cost $O(N^{-1})$ since $|\mathsf K|*\rho^\circ$ is bounded.

For prepared data, the exterior particles again have a cavity law. We restrict the preceding base to $B_R(x)^c$, multiply by $\exp(-\mathsf g_{a_N}(y-z)/N)$ and normalize. Since $|z-y|\ge3R/4$, both exponential factors differ from one by at most $C/(NR^s)$. By~\eqref{eq:h-bounds} and~\eqref{eq:cavity-gibbs-ratios}, the ratio of the exterior first marginal to the normalized restriction of $f^\circ$ differs from one by at most $C(a_N^2+(NR^s)^{-1})$. We conclude that, conditionally,
\begin{equation}
 |\E\mathcal X|\le C(R+N^{-1})+
 \begin{cases}
 0 &\text{for product data},\\
 C(a_N^2+(NR^s)^{-1})&\text{for prepared data}.
 \end{cases}
\end{equation}
Independence in the first case and~\eqref{eq:cavity-gibbs-variance} applied componentwise in the second give
\begin{equation}
 \E|\mathcal X-\E\mathcal X|^2
 \le\frac CN\int_{|z-x|\ge R}|\mathsf K(x-z)|^2\rho^\circ(z)\dd z
 \le\frac{C}{NR^s}=C\eta^{-s}r^2.
\end{equation}
As $a_N^2=o(r)$, Chebyshev's inequality gives $|\mathcal X|\le C_\eta r$ with conditional probability at least $1/2$, uniformly in $\varepsilon$ for sufficiently large $N$.

For the auxiliary system at $a=B=r$, all other local forces vanish. The clipped term has magnitude at most $B$ and the reference bias satisfies
\begin{equation}
 |E^a(0,x)-E_\nu^0(x)|
 \le \|\rho^\circ\|_\infty\int_{B_a}|z|^{1-\mathsf d}\dd z\le Ca.
\end{equation}
In all three systems, the magnitude of the partner's contribution is at least $c(\varepsilon\eta)^{1-\mathsf d}r$ by~\eqref{eq:shell}. Indeed, $b_{\rm c}=o(r)$ and, for the auxiliary force, $1-m_a$ is bounded away from zero near the origin on the scale $a$. We choose $\varepsilon$ small enough that this contribution exceeds twice the respective error bounds, then take $N$ large. Thus, with probability bounded away from zero the initial force discrepancy of a given label is at least $cr$. Continuity at zero and the common Brownian motions identify this discrepancy with the magnitude of the initial derivative of the velocity difference. Applying~\eqref{eq:spacing-fraction-lower}, we obtain all three lower bounds for every $p>0$.
\end{proof}

\begin{corollary}[Prepared-Gibbs chaos]\label{cor:prepared-gibbs-chaos}
Let $F_{N,k}(t)$ be the $k$-particle marginal of the exact prepared system at time $t$ and $Q_{N,k}=F_{N,k}(0)$. We use $W_1$ with cost $\sum_{i=1}^k(|x_i-x'_i|+|v_i-v'_i|)$.
Assume in addition $M_1=\int(|x|+|v|)f^\circ\,dz<\infty$, as holds for the
stretched spatial envelope~\eqref{eq:initial-data-stretched-gaussian-envelope}.
Under~\eqref{eq:prepared-gibbs-noise}, the prepared system satisfies, for each fixed $k$,
\begin{equation}\label{eq:prepared-gibbs-chaos}
 \sup_{t\le T} W_1(F_{N,k}(t),(f_\nu^t)^{\otimes k})\le C_k a_N{L_N} .
\end{equation}
\end{corollary}
\begin{proof}
We write $p=(f^\circ)^{\otimes k}$, $q=Q_{N,k}$, and $r(Z)=\sum_{i\le k}(|x_i|+|v_i|)$.
By~\eqref{eq:initial-marginal} and~\eqref{eq:h-bounds}, $q\le e^{Cka_N^2}p$.
Since the one-particle marginals coincide, $\int r(q-p)=0$. We couple the common part identically and the remaining parts arbitrarily. Applying the triangle inequality to the latter coupling, we obtain
\begin{equation}\label{eq:initial-data-weighted-pinsker}
 W_1(q,p)\le\int r|q-p|=2\int r(q-p)_+\le 2kM_1(e^{Cka_N^2}-1)
 =O_k(a_N^2).
\end{equation}
The Lipschitz prescribed flow transports this bound, and synchronous coupling adds at
most $kT\E_{Q_N}S_N$. This proves~\eqref{eq:prepared-gibbs-chaos}.
\end{proof}

\appendix
\renewcommand{\thesection}{S\Alph{section}}
\renewcommand{\theHsection}{S\Alph{section}}

\section{Quadratic auxiliary fields and reverse entropy}\label{sec:quadratic-field-theory}

\subsection{Quadratic field estimates}
We write~$J=\widehat{\mathsf K}_a=\mathsf K*\phi_a$, with~$\phi$ as in~\eqref{eq:localization}. For a field, $\|\cdot\|_2$ denotes the spatial~$L^2$ norm. For scalar random variables such as the fraction of labels visiting the core, $\|\cdot\|_p$ denotes the root of order~$p$ of the corresponding absolute moment under the indicated law.

\begin{lemma}[Quadratic martingale bound]\label{lem:hilbert-quadratic-exponential}
We consider a continuous martingale in a separable real Hilbert space with initial value~$M_0=0$. Suppose its bracket density has operator norm at most $q(t)$ and trace at most $r(t)$, both deterministic, with integrals $Q,R<\infty$ on $[0,T]$. Then
$\E e^{\lambda\|M_T\|^2}\le e^{\lambda R/(1-2\lambda Q)}$ for $2\lambda Q<1$, and
$\Pp(\sup_{t\le T}\|M_t\|^2>x)\le e^{2\lambda R-\lambda x}$ for $4\lambda Q\le1$, $\lambda,x>0$.
\end{lemma}
\begin{proof}
For $k(t)=\lambda/(1-2\lambda\int_t^Tq)$, $k'=-2qk^2$. On every finite-dimensional projection, It\^o's formula makes $\exp(k(t)\|M_t\|^2-\int_0^tkr)$ a nonnegative local supermartingale. We stop at $T$ or the first crossing of $x$, use $\lambda\le k\le\lambda/(1-2\lambda Q)$, and increase the projections to the identity.
\end{proof}

\begin{proposition}[Martingale and initial fields]\label{prop:unconditional-martingale-field-energy}
Suppose $\mathsf d\ge3$, $N^{-1/\mathsf d}\le a\le1$, $0\le\nu\le1$, and the prescribed propagator $P_{u,t}$ has bounded $E,D_xE$, with $E$ continuous in time and $C^1$ in space. For arbitrary adapted continuous phases driven on a filtration with independent Brownian motions, assume
\begin{equation}\label{eq:martingale-velocity-assumption}
 \sup_{u\le T}\E N^{-1}\sum_i|v_i^u|^2\le C_T.
\end{equation}
Let $\mathcal M_t=(\sqrt{2\nu}/N)\sum_i\int_0^t\nabla_v P_{u,t}[J(\xi-\cdot)](z_i^u)\dd W_i(u)$. Let $\mathcal I_t$ denote the centered average of $P_{0,t}[J(\xi-\cdot)](z_i^\circ)$ for iid initial phases with finite second velocity moment. Then
\begin{align}
 \E\sup_{t\le T}\|\mathcal M_t\|_2^2&\le C_T L_N/(Na^{\mathsf d-2}),\label{eq:unconditional-martingale-field-energy}\\
 \E\sup_{t\le T}\|\mathcal I_t\|_2^2&\le C_T L_N/(Na^{\mathsf d-2}).\label{eq:quadratic-iid-initial}
\end{align}
\end{proposition}
\begin{proof}
We set~$v_a=(Na^{\mathsf d-2})^{-1}$. For fixed terminal time~$t$, view the integral defining~$\mathcal M_t$ as a martingale in the upper integration limit up to~$t$ with values in~$L^2(\R^{\mathsf d};\R^{\mathsf d})$. By~\eqref{eq:kinetic-kernel-L2-smoothing}, its trace bracket is bounded by~$C_T/N$ times
\begin{equation}
 \nu\int_0^t\frac{\tau^2\dd\tau}{(a+\sqrt\nu\,\tau^{3/2})^{\mathsf d}}
 =\frac23\int_0^{\sqrt\nu\,t^{3/2}}\frac{y\dd y}{(a+y)^{\mathsf d}}
 \le\frac{2a^{2-\mathsf d}}{3(\mathsf d-1)(\mathsf d-2)}\,.
\end{equation}
This proves the required version of~\eqref{eq:smoothing-integral-1} for the prescribed field in the statement, also when~$\nu=0$. The operator norm of the bracket density is bounded by its trace, so Lemma~\ref{lem:hilbert-quadratic-exponential} gives
\begin{equation}\label{eq:terminal-Hilbert-tail}
 \Pp(\|\mathcal M_t\|_2^2>u v_a)\le Ce^{-cu}.
\end{equation}
The same tail holds for~$\mathcal I_t$. Each uncentered summand has norm at most~$\|J\|_2$ by Jensen's inequality, and independence gives~$\E\|\mathcal I_t\|_2^2\le\|J\|_2^2/N=Cv_a$. Replacing one sample changes the norm of the average by at most~$2\|J\|_2/N$. We apply the bounded differences inequality~\cite{supp-McDiarmid}.

To take the supremum over terminal times, we write~$A(u,t)$ for the integrand of~$\mathcal M_t$, including~$\sqrt{2\nu}/N$, as an operator from~$\R^{\mathsf d N}$ to the spatial~$L^2$ space. Since the terminal test function depends only on position, $A(u,u)=0$. By~\eqref{eq:kinetic-kernel-terminal-derivative} and~\eqref{eq:martingale-velocity-assumption}, its derivative satisfies the Hilbert--Schmidt bound
\begin{equation}
 \E\int_0^T\!\int_0^t\|\partial_t A(u,t)\|_{\rm HS}^2\dd u\dd t
 \le\frac{C_T\nu}{Na^{\mathsf d+2}}\int_0^T\left(1+\E\frac1N\sum_i|v_i^u|^2\right)\dd u
 \le\frac{C_T\nu}{Na^{\mathsf d+2}}\,.
\end{equation}
Writing~$A(u,t)=\int_u^t\partial_v A(u,v)\dd v$ and using stochastic Fubini, we obtain the continuous version
\begin{equation}
 \mathcal M_t=\int_0^t\left(\int_0^v\partial_v A(u,v)\dd W_u\right)\dd v,\qquad
 \E\int_0^T\|\partial_t\mathcal M_t\|_2^2\dd t\le\frac{C_T\nu}{Na^{\mathsf d+2}}
\end{equation}
by the It\^o isometry. For~$\mathcal I_t$, the derivative of a prescribed terminal translate, averaged over its driving noise, has norm at most~$C_T(1+|v^\circ|)\|DJ\|_2$. Independence of the centered derivatives gives~$\E\int_0^T\|\partial_t\mathcal I_t\|_2^2\dd t\le C_T\|DJ\|_2^2/N\le C_T/(Na^{\mathsf d})$.

On a mesh of spacing at most~$a^4$ with~$O_T(1+a^{-4})$ points, integrating the union bound from~\eqref{eq:terminal-Hilbert-tail} gives an expected squared maximum at most~$C_Tv_aL_N$ for each field. Between successive points the squared increment is at most~$a^4\int_0^T\|\partial_t(\cdot)\|_2^2\dd t$, of expectation at most~$C_Tv_a$ by the two derivative estimates.
\end{proof}

\begin{proposition}[Averaged clipping]\label{prop:averaged-field-clipping}
Let $\mathsf d\ge3$, $a,B>0$, $\phi$ be even, smooth, compactly supported, nonnegative, of integral one, and $\mu,\rho$ probabilities with $\rho$ a bounded density. We set $F=J*(\mu-\rho)$, $E=\phi_a*F$, and let $D=\phi_a^{*2}*E=\mathsf K*\phi_a^{*4}*(\mu-\rho)$ be the field obtained with the fourfold convolution. We write $c_d=|\mathbb S^{\mathsf d-1}|$. Then
\begin{align}
 \|E\|_2&\le\|F\|_2,\qquad \|\nabla E\|_2\le a^{-1}\|\nabla\phi\|_1\|F\|_2,\label{eq:averaged-clipping-1}\\
 \int |D|\dd\mu&\le \|\rho\|_\infty^{1/2}\|F\|_2+C_a\|F\|_2^2,\label{eq:averaged-clipping-2}\\
 \int (|D|-B)_+\dd\mu&\le (\|\rho\|_\infty/(4B)+C_a)\|F\|_2^2,\label{eq:averaged-clipping-3}
\end{align}
where $C_a=\|\nabla\phi\|_1/(c_d a)$. For $B\ge a$ and uniformly bounded $\rho_t$, we obtain on any empirical path
\begin{equation}\label{eq:averaged-clipping-9}
 \sup_{0<h\le T}h^{-1}\int_0^h\!\int (|D_t|-B)_+\dd\mu_t\dd t\le C a^{-1}\sup_{t\le T}\|F_t\|_2^2 .
\end{equation}
\end{proposition}
\begin{proof}
The first line follows from Young's inequality. For either choice of the convex function $\Phi(z)=|z|,(|z|-B)_+$, we set $H=\Phi(E)$ and~$\zeta=\phi_a^{*2}$. By Jensen's inequality and the identity $\operatorname{div}E=c_d\zeta*(\mu-\rho)$, we have
\begin{equation}\label{eq:averaged-clipping-6}
 \int\Phi(D)\dd\mu\le\int H(\zeta*\rho)-c_d^{-1}\int\nabla H\cdot E .
\end{equation}
Indeed, $H\in H^1$ and $|\nabla H|\le|\nabla E|$, allowing spatial cutoffs to tend to one. In the first term, we use Cauchy--Schwarz or $(u-B)_+\le u^2/(4B)$. At iid initial positions $\E\|F\|_2^2=(\|J\|_2^2-\|J*\rho\|_2^2)/N\le C/(Na^{\mathsf d-2})$, so initial expected clipping costs $C/(Na^{\mathsf d-1})$.
\end{proof}

One might try to transfer the independent estimate by entropy duality at parameter $\lambda N$. Even at time zero the logarithmic moment below, divided by $\lambda N$, is at least of order $a^{2-\mathsf d}$ for fixed $\lambda>0$. This loses a factor $N$ compared with the independent second moment.
\begin{proposition}[Quadratic tilt at the initial time]\label{prop:iid-quadratic-tilt-obstruction}
For the same iid empirical field and every $\lambda>0$, there are $a_\lambda,c_\lambda>0$ such that
\begin{equation}\label{eq:iid-quadratic-tilt-lower}
 \log\E e^{\lambda N\|F\|_2^2}\ge c_\lambda Na^{2-\mathsf d}\qquad(N\ge1,\ 0<a\le a_\lambda).
\end{equation}
\end{proposition}
\begin{proof}
We fix a Lebesgue point $x$ at which the density is positive. Then all the particles are in $B_{\epsilon a}(x)$ with probability at least $(c_\epsilon a^{\mathsf d})^N$. Their average translate is within $\epsilon a\|DJ\|_2$ of $J(\cdot-x)$. Since $\|J\|_2\sim a^{1-\mathsf d/2}$, $\|DJ\|_2\sim a^{-\mathsf d/2}$, and $\|J*\rho\|_2=O(1)$ (split $\mathsf K$ into its unit-ball $L^1$ and exterior $L^2$ parts), choose $\epsilon$ and then $a_\lambda$ small. The tilt gains $c\lambda Na^{2-\mathsf d}$ at logarithmic cost $O(N\log(2/a))$.
\end{proof}

\subsection{Deletion at prescribed terminal positions and near the core}
We return to the singular auxiliary system~\eqref{eq:aux} on a regular reference interval as in Assumption~\ref{ass:reference}, with~\eqref{eq:initial-data-polynomial-gaussian-envelope}, $0\le\nu\le1$, and~$0\le B\le1$. For the remainder of this appendix, we take $\phi\in C_c^\infty(B_{1/4})$ radial, nonnegative, positive near zero, and of integral one. We allow either of the two smooth forces
\begin{equation}
 \mathsf K_a=\chi_a*J,\qquad \chi_a=\phi_a*\eta_a,\qquad
 \eta_a=\delta_0\quad\text{or}\quad\phi_a^{*2}\,.
\end{equation}
From each auxiliary phase $\widetilde z_i^u$, let~$Y_i^{u,t}$ be the terminal position under~$P^a_{u,t}$, driven by fresh independent Brownian motions. We write~$\E'$ for their expectation and~$J_i^{u,t}=D_vY_i^{u,t}$. Suppose weights~$0\le\alpha_i(u),\gamma_i(u,t)\le1$ satisfy
\begin{equation}\label{eq:retained-density-contract}
 N^{-1}\sum_i\alpha_i\phi_a(\cdot-\widetilde x_i^u)\le L,\qquad N^{-1}\sum_i\E'[\gamma_i\phi_a(\cdot-Y_i^{u,t})]\le L .
\end{equation}
We denote by~$b_{u,t}$ the latter average with~$\gamma_i$ replaced by~$1-\alpha_i\gamma_i$ and put~$\mathcal B_a=\sup_{t\le T}\int_0^t(t-u)\|b_{u,t}\|_2\dd u$. We write~$\mathcal J_a$ for the signed local-force integral in~\eqref{eq:field-remainder} with terminal test function~$J$, and~$\mathcal C$ for the response to the clipped drift in~\eqref{eq:field-identity}.

\noindent\emph{The spatial identity at all terminal times.}
We explain why we may use~\eqref{eq:field-remainder} in spatial~$L^2$ simultaneously for~$0\le t\le T$. We fix~$N,a$. The velocity condition~\eqref{eq:martingale-velocity-assumption} follows under~$P_N$ from Lemma~\ref{lem:local-dynamics}, since the initial mean kinetic energy is bounded and~$\E_{P_N}N^{-2}\sum_{i<j}\mathsf g_a(x_i^\circ-x_j^\circ)\le C\|\rho^\circ\|_\infty a^2$. For each fixed~$t$, the spatial stochastic integral in Proposition~\ref{prop:unconditional-martingale-field-energy} agrees almost surely at almost every center with the pointwise stochastic integral. Indeed, this holds for simple integrands and passes to the limit by the It\^o isometry and approximation in~$L^2(\dd\Pp\dd u\dd\xi)$, using~\eqref{eq:kinetic-kernel-L2-smoothing}. Fubini's theorem and Lemma~\ref{lem:remainder-representation} thus give the identity in spatial~$L^2$ at every rational time and at~$T$ on a single event of probability one.

We use the continuous version of~$\mathcal M$ constructed above. For the other terms, translations of~$J,DJ$ are continuous in~$L^2$, and the prescribed position and its first variation are continuous in the terminal time. The variation is bounded by~$C_T(t-u)$. On every collision-free path, the finitely many gaps have positive minimum on~$[0,T]$. Thus, the local forces are bounded on that path and dominated convergence gives continuity of all remaining terms in~$L^2$. This extends the identity to every time.

\begin{proposition}[Response after deletion]\label{lem:density-defect-response}\label{prop:conditional-field-energy-reduction}
For $\mathsf d\ge3$, the response satisfies
\begin{equation}\label{eq:density-defect-response}
 \|\mathcal C(t)\|_2\le C\int_0^t(t-u)(L\|\widehat D_a(u)\|_2+B\|b_{u,t}\|_2)\dd u .
\end{equation}
At $N^{-1/\mathsf d}\le a\le1$, the auxiliary system under $P_N$ satisfies
\begin{equation}\label{eq:conditional-field-energy-reduction}
 \E\sup_{t\le T}\|\widehat D_a(t)\|_2^2\le C_{T,L}\big[L_N/(Na^{\mathsf d-2})+a^4+\E\sup_{t\le T}\|\mathcal J_a(t)\|_2^2+B^2\E\mathcal B_a^2\big].
\end{equation}
\end{proposition}
\begin{proof}
We adapt the proof of Proposition~\ref{prop:label-response}. We decompose the response flux
\begin{equation}
 \frac1N\sum_i\E'\big[\phi_a(y-Y_i^{u,t})J_i^{u,t}c_i(u)\big]
\end{equation}
by inserting~$\alpha_i\gamma_i+(1-\alpha_i\gamma_i)$. By Cauchy--Schwarz and~\eqref{eq:retained-density-contract}, the retained part has squared spatial norm at most~$C_T(t-u)^2 L N^{-1}\sum_i\alpha_i|c_i(u)|^2$. Since~$|c_i|\le|(\chi_a*\widehat D_a)(\widetilde x_i)|$, we obtain by Jensen's inequality
\begin{equation}
 \frac1N\sum_i\alpha_i|c_i|^2
 \le\int|\eta_a*\widehat D_a(y)|^2\frac1N\sum_i\alpha_i\phi_a(y-\widetilde x_i)\dd y
 \le L\|\widehat D_a\|_2^2\,.
\end{equation}
The omitted flux is bounded pointwise by~$C_T B(t-u)b_{u,t}$. Applying the~$L^2$ bound for convolution with~$D\mathsf K$ and integrating, we obtain~\eqref{eq:density-defect-response}. For the reference bias, the same argument uses mass one, bounded prescribed terminal density, and~\eqref{eq:reference-bias}, giving a norm at most~$C_Ta^2$. Applying the spatial identity above, iterating the kernel~$C_TL(t-u)$ and using~\eqref{eq:unconditional-martingale-field-energy}--\eqref{eq:quadratic-iid-initial} for the martingale and initial terms, we obtain~\eqref{eq:conditional-field-energy-reduction}.
\end{proof}

In what follows~$\mathsf d\ge4$, $s=\mathsf d-2$, $\alpha=\mathsf d/s$, and~$\mathcal D_N=\Ent(P_N\mid Q_N)$. We use~$Q_N$ at the radius and for the local potential of the chosen dynamics. In the fourfold case, we set~$\varphi=\phi*\phi$. Since~$\phi$ has support in~$B_{1/4}$,
\begin{equation}
 \varphi\in C_c^\infty(B_{1/2}),\qquad
 \varphi_a=\phi_a*\phi_a,\qquad \varphi_a*\varphi_a=\phi_a^{*4}\,.
\end{equation}
Thus,~$\varphi$ satisfies the assumptions of~\eqref{eq:localization}. Applying Section~\ref{sec:supplement-preparation} with~$\varphi$ at the same radius~$a$, we obtain exactly the fourfold potential, force, prescribed field, and clipped dynamics. We take~$a_0$ small enough and the constants large enough for both choices. In the field identity and in~\eqref{eq:signed-mgf}, we keep the original terminal kernel~$J=\mathsf K*\phi_a$. Proposition~\ref{prop:hierarchy} permits this test function for either choice of the dynamics.
We use the tail and truncated-moment transfer
\eqref{eq:four-dimensional-moment-transfer}--\eqref{eq:truncated-transfer-moments},
including their versions with independent fresh paths.
In dimension four, $\mathcal D_N=O(L_N)$. For $W,\lambda,U$ as in~\eqref{eq:truncated-transfer-moments}, with $\lambda U\le N^C$, we obtain
\begin{equation}\label{eq:four-dimensional-energy-likelihood}
 \E W\le CL_N/\lambda,\qquad \E W^2\le CL_N^2/\lambda^2,\qquad
 \E W^3\le C[(L_N/\lambda)^3+U/\lambda^2].
\end{equation}
Indeed, at $r=1,2,3$, the integrands are $u^{-2},u^{-1},1$, respectively, and the logarithm in the second integral is at most $CL_N$.

For the count estimates, we include independent fresh paths in~$\E_{Q_N}$ when present. Assume~\eqref{eq:weighted-marginals} with~$q=\max(2\mathsf d,\lceil L_N\rceil)$ and put~$q'=q/(q-1)$. For disjoint cubes~$C$ of side comparable to~$R$, between a fixed inverse power of~$N$ and~$2$, let~$n_C$ count either the actual or the fresh terminal positions in~$C$ at fixed times. With~$(n)_j=n(n-1)\cdots(n-j+1)$ and~$(n)_0=1$, we have
\begin{align}
 \E_{Q_N}\prod_C(n_C)_{k_C}&\le\prod_C\lambda_C^{k_C},\qquad
 \max_C\lambda_C\le CNR^{\mathsf d},\quad\sum_C\lambda_C\le CN,\label{eq:auxiliary-core-factorial}\\
 \log\E_{Q_N}e^{\theta\sum_C n_C\1_{n_C\ge k}}&\le\sum_C\sum_{j\ge k}(e^\theta\lambda_C)^j/j!\qquad(\theta\ge0).\label{eq:auxiliary-core-overload}
\end{align}
For the actual positions, we expand the product of falling factorials over distinct labels and apply~\eqref{eq:product-observables}. Each prescribed cube contributes a factor at most~$\lambda_C=C_0N(\int_C\la x\ra^{-m}\dd x)^{1/q'}$, where~$N$ bounds the number of choices of the label.

For the fresh positions, we need the same spatial decay after transport by~$E^a$. We give the prescribed-field version of the argument of Lemma~\ref{lem:reference-gaussian-envelope}. We fix the fresh Brownian path on~$[u,t]$. Subtracting the Brownian velocity translation leaves an ordinary differential equation with divergence-free phase vector field. The flow from~$(x,v)$ to~$(X,V)$ therefore preserves volume. We set
\begin{equation}
 U=T\|E^a\|_\infty+\sqrt2\sup_{u\le r\le T}|W'_r-W'_u|\,.
\end{equation}
Since~$\nu\le1$, $|V-v|\le U$ and~$|X-x|\le T(|v|+U)$. For~$0<c\le\lambda_*/4$, we obtain
\begin{align}
 \la X\ra^m e^{c|V|^2}\la x\ra^{-m}e^{-\lambda_*|v|^2}
 &\le C_T(1+|v|+U)^m e^{-(\lambda_*-2c)|v|^2+2cU^2}\notag\\
 &\le C_{T,m}(1+U)^m e^{2cU^2}\,.
\end{align}
By Brownian reflection, the last quantity has bounded expectation uniformly in~$u,t$ for sufficiently small~$c$. Changing variables pathwise and averaging proves that the image of the weight~$w(x,v)\dd x\dd v$ in~\eqref{eq:product-observables} has density bounded by~$C\la X\ra^{-m}e^{-c|V|^2}$. We apply Jensen's inequality with respect to the independent Brownian paths before taking the~$L^{q'}$ norm. Independence for distinct labels and integration in~$V$ then give the same~$\lambda_C$.

If~$x_C$ is the center of~$C$, then~$\lambda_C\le C_0'NR^{\mathsf d}R^{-\mathsf d/q}\la x_C\ra^{-m/q'}$. Here,~$R^{-\mathsf d/q}=O(1)$ and~$m/q'\ge(m+\mathsf d)/2>\mathsf d$ for all large~$N$. Integrating on the disjoint cubes, we obtain the sum in~\eqref{eq:auxiliary-core-factorial}. For~\eqref{eq:auxiliary-core-overload}, expand the product over cubes using~$e^{\theta n}\1_{\{n\ge k\}}\le\sum_{j\ge k}\binom nj e^{\theta j}$. We apply~\eqref{eq:auxiliary-core-factorial}, then~$1+x\le e^x$ and monotone convergence.

Both count estimates below extend to all times by the same construction. Outside $Ce^{-cN}$ the local energy and all actual and fresh Brownian maxima are bounded by $C$ and $C\sqrt N$, respectively, by \eqref{eq:gibbs-maximal-energy} and reflection. Speeds and inverse gaps in the singular interaction region are then polynomial in $N$. We use the same fresh Brownian path for all start and terminal times of each label. On a sufficiently fine polynomial time mesh, all increments of every Brownian path on adjacent intervals are $o(R)$ except at cost $Ce^{-cN}$ by reflection. Bounded acceleration of the prescribed flow, its Lipschitz dependence on initial phase, and the polynomial actual accelerations now move each position by at most $R/100$ from its mesh value. Enlarge the counting cubes by $R/100$ and divide their lattice into finitely many disjoint classes. Applying H\"older's inequality introduces a fixed factor in the exponential parameter; the time mesh adds $O({L_N})$ to the log moment. An exceptional probability $Ce^{-cN}$ is harmless for an exponential of $c'N$ times a bounded fraction upon reducing $c'$.

\begin{proposition}[Prescribed terminal deletion]\label{prop:virtual-crowd-deletion}\label{cor:response-defect-from-deletion}
Suppose \eqref{eq:weighted-marginals} and \eqref{eq:gibbs-maximal-energy} hold under $Q_N$ on $[0,T]$, $N^{-C_*}\le a\le a_0$, $Na^{\mathsf d}\ge1$. There exist zero-one weights in \eqref{eq:retained-density-contract} for which the sum $\beta_*$ of the two maximal omitted label fractions satisfies
\begin{align}
 \log\E_{Q_N\otimes W'}e^{cN\beta_*}&\le CN e^{-cNa^{\mathsf d}}+C{L_N},\label{eq:virtual-deletion-exponential}\\
 \E_{P_N\otimes W'}\beta_*^2&\le C(e^{-cNa^{\mathsf d}}+N^{-4/s}{L_N}^2),\label{eq:virtual-deletion-second-moment}\\
 B^2\E_{P_N}\mathcal B_a^2&\le CB^2a^{-\mathsf d}(e^{-cNa^{\mathsf d}}+N^{-4/s}{L_N}^2).\label{eq:response-defect-second-moment}
\end{align}
Thus, $B^2\E\mathcal B_a^2=o(B^2)$ by a power for $a=N^{-x}$, $0<x<\min(1/\mathsf d,4/(s\mathsf d))$, including every $0<x<1/\mathsf d$ if $4\le\mathsf d\le6$.
\end{proposition}
\begin{proof}
Delete every label in an $a$-cube with at least $k=\lceil C_0Na^{\mathsf d}\rceil$ points. The undeleted counts imply both density bounds after convolution and fresh expectation. In \eqref{eq:auxiliary-core-overload} Stirling bounds the inner tail by $C\lambda_C e^{-ck}$ for large $C_0$, giving the first estimate by the time mesh. For the second, apply~\eqref{eq:truncated-transfer-moments} with $r=2$, $U=2$, $\lambda=N$, and $z_0=Ce^{-cNa^{\mathsf d}}+C{L_N}/N$. Its bound is $C[z_0^2+(\mathcal D_N+{L_N})^2/N^2+N^{2-2\alpha}(1+{L_N})]$, since the integral of $u^{1-\alpha}$ is bounded for $\alpha<2$ and costs $O({L_N})$ for $\alpha=2$. We use \eqref{eq:entropy-bound} and $\mathcal B_a\le C_T\|\phi_a\|_2\E'\beta_*$.
\end{proof}

We write~$D_*=e^{-cNa^{\mathsf d}}+N^{-4/s}L_N^2$ for the bound in~\eqref{eq:virtual-deletion-second-moment} up to a constant. Theorem~\ref{thm:four-dimensional-auxiliary-energy} below uses Proposition~\ref{prop:virtual-crowd-deletion} and a direct second-moment estimate for the tracking error. We first give additional estimates on the labels which come close to another particle, distinguishing those close at a prescribed time from those which have visited the core by that time.

\begin{lemma}[Current-time core deletion and weighted velocities]\label{lem:auxiliary-core-deletion}\label{lem:auxiliary-core-weighted-variation}\label{lem:auxiliary-core-comparison}
Assume a regular reference interval and \eqref{eq:weighted-marginals} under $Q_N$ on $[0,H]$, $0<H\le T$, $N^{-1/\mathsf d}\le a\le a_0$, $0\le B\le1$. We set
\begin{equation}\label{eq:auxiliary-core-radius}
 r_*=({L_N}^2/N)^{1/s},\qquad r_0=c_0r_*,\qquad \epsilon_*=Nr_*^{\mathsf d}.
\end{equation}
There is a label set $\mathcal B(t)$ measurable in the current positions with $b_*=\sup_{t\le H}|\mathcal B(t)|/N$ such that
\begin{align}
 \min_{j\ne i}|x_i-x_j|&\ge r_*,\quad N^{-1}\sum_{j\ne i}\mathsf g(x_i-x_j)\le C\quad(i\notin\mathcal B(t)),\label{eq:auxiliary-core-retained}\\
 \log\E_{Q_N}e^{cNb_*/{L_N}}&\le CN\epsilon_*+C{L_N} .\label{eq:auxiliary-core-deletion-mgf}
\end{align}
Here, $x_i,v_i$ are auxiliary phases at $t$. For small fixed $c_0$, set
\begin{equation}\label{eq:auxiliary-core-weights}
 n_i=\sum_{j\ne i}\zeta((x_i-x_j)/r_0),\quad \zeta(z)=[2/(1+|z|^2)]^{(\mathsf d+1)/2},\quad w_i=\xi(n_i),
\end{equation}
where $\xi$ is smooth and nondecreasing, zero below $1/4$ and one above $1/2$. Denoting by~$Y_M,\bar Y_M$ the auxiliary and reference averages of~\eqref{eq:high-velocity-energy}, respectively, we have, for~$M\ge1$,
\begin{align}
 w_i>0&\Rightarrow i\in\mathcal B(t),\qquad w_i<1\Rightarrow\min_{j\ne i}|x_i-x_j|>r_0,\label{eq:auxiliary-core-weight-support}\\
 N^{-1}\sum_i|\dot w_i|(|v_i|+|\bar v_i|)&\le C r_0^{-1}(M^2|\mathcal B(t)|/N+Y_M+\bar Y_M).\label{eq:auxiliary-core-weighted-variation}
\end{align}
We write $H_{\rm cap}$ for the sum over ordered pairs of distinct particles, divided by~$N^2$, of $|\mathsf K_{\loc,a}|\wedge r_0^{1-\mathsf d}$, and use a star to denote a supremum in time (for~$\bar Y_M^*$, we may take the supremum up to~$T$). Denoting by~$\mathcal X_N$ the mean position error and by~$\mathcal V_N$ the mean velocity error weighted by~$1-w_i$, we set
\begin{equation}\label{eq:auxiliary-core-comparison-variables}
 \mathcal Z_N^{\rm cap}=C_T[H_{\rm cap}^*+B+a^2+(M^2b_*+Y_M^*+\bar Y_M^*)/r_0],\quad
 \mathcal W_N=4Mb_*+(Y_M^*+\bar Y_M^*)/(2M).
\end{equation}
Then, for $0<t,h\le H$,
\begin{align}
 (\mathcal X_N(t)+\mathcal V_N(t))/t&\le\mathcal Z_N^{\rm cap},\label{eq:auxiliary-core-weighted-tracking}\\
 \widetilde D_N(h)/h&\le\mathcal Z_N^{\rm cap}+\mathcal W_N/h.\label{eq:auxiliary-core-pathwise-comparison}
\end{align}
\end{lemma}
\begin{proof}
We use open cubes of side $4R$ centered on $R\mathbb Z^{\mathsf d}$, so every $R$-ball fits in a cube. We can partition the cubes into $4^{\mathsf d}$ disjoint families. At $R=r_*$, delete the occupants of cubes containing at least two labels. At dyadic $R=t'r_*$, $t'=2,4,\ldots$, up to and including the first scale at least one, delete the occupants when the count is at least
\begin{equation}
 k=\lceil C_0(NR^{\mathsf d}+(t')^s)\rceil.
\end{equation}
We take $\mathcal B(t)$ to be the union of the deleted sets. The counts for open cubes are lower semicontinuous in time, so the supremum defining $b_*$ is measurable.

We fix $\theta>0$. At the first scale $\epsilon_*=N^{-2/s}L_N^{2\mathsf d/s}\to0$. In each disjoint family, the right side of~\eqref{eq:auxiliary-core-overload} is bounded by
\begin{equation}
 C\sum_C\lambda_C^2\le C\max_C\lambda_C\sum_C\lambda_C
 \le CN\epsilon_*.
\end{equation}
At a larger scale, $\lambda_C\le C\epsilon_*(t')^{\mathsf d}$, so
\begin{equation}
 \frac{\lambda_C}{k}\le\frac C{C_0}\min\{1,\epsilon_*(t')^2\}
\end{equation}
since $\mathsf d-s=2$. We take $C_0$ so large that $e^{1+\theta}\lambda_C/k\le1/2$. Bounding the tail by twice its first term and using $k!\ge(k/e)^k$, we obtain
\begin{align}
 \sum_{j\ge k}\frac{(e^\theta\lambda_C)^j}{j!}
 &\le 2(e^{1+\theta}\lambda_C/k)^k\notag\\
 &\le C\lambda_C(\lambda_C/k)2^{-(k-2)}
 \le C\lambda_C\epsilon_*(t')^2e^{-c(t')^s}.
\end{align}
We sum over cubes using~\eqref{eq:auxiliary-core-factorial} and then over scales using $\sum_{j\ge1}2^{2j}e^{-c2^{js}}<\infty$. List all families at all scales as $j=1,\ldots,m$, with $m\le CL_N$, and let $Z_j$ count deletions in family $j$. Since $|\mathcal B(t)|\le\sum_j Z_j$, H\"older's inequality yields
\begin{equation}
 \log\E_{Q_N}\exp\left(\frac{\theta}{m}\sum_{j=1}^m Z_j\right)
 \le\frac1m\sum_{j=1}^m\log\E_{Q_N} e^{\theta Z_j}\le CN\epsilon_*.
\end{equation}
For the time supremum, we use the preceding mesh with cubes enlarged by $R/100$ at each scale. The neighboring mesh count in the enlarged cube dominates the original count, and $n\mapsto n\1_{\{n\ge k\}}$ is nondecreasing. We partition the enlarged cubes into a bounded number of disjoint families per scale and apply the same estimates. The mesh adds $O(L_N)$ to the logarithm, and $b_*\le1$ absorbs the exceptional probability $Ce^{-cN}$ after decreasing the exponential parameter. This proves~\eqref{eq:auxiliary-core-deletion-mgf}.

Every retained row has
\begin{equation}\label{eq:auxiliary-core-row-count}
 N^{-1}\#\{j\ne i:|x_i-x_j|<R\}\le C(R^{\mathsf d}+R^s/{L_N}^2),\qquad r_*\le R\le1 .
\end{equation}
Integrating against $R^{-s-1}\dd R$ bounds its potential. Dyadic summation gives $n_i\le Cc_0^{\mathsf d+1}<1/4$ on these rows, and $\zeta\ge1$ on $B_1$ proves the second implication. Rows with $\xi'(n_i)\ne0$ are mutually $r_0$-separated since $n_i\le1/2$. Their column sums of $\zeta$ are bounded by packing and their row sums by $1/2$. We differentiate $n_i$, using $|\nabla\zeta|\le C\zeta$, $2uv\le u^2+v^2$, and $|v|^2\le4M^2+\psi_M(v)$, to obtain \eqref{eq:auxiliary-core-weighted-variation}. The weighted product rule \eqref{eq:mark-product} now gives the assertion by Gronwall: its variation costs the displayed bound, its surviving force is capped, and the discarded velocity costs at most $\mathcal W_N$. At bounded $N$, one can delete all labels and enlarge constants.
\end{proof}

For use with this pathwise estimate, \eqref{eq:capped-mgf}, \eqref{eq:capped-stability} and the maximal version of \eqref{eq:strong-core-energy-fixed-time} give
\begin{align}
 \log\E_{Q_N}e^{\lambda H_{\rm cap}(t)}&\le C\lambda a\quad(0\le\lambda\le cNr_0),\qquad
 H_{\rm cap}(t)\le C\mathsf H_{a,N}(t)/r_0+Ca,\label{eq:auxiliary-core-capped-input}\\
 \log\E_{Q_N}e^{cNr_0 H_{\rm cap}^*}&\le CNr_0a+C{L_N}.\label{eq:auxiliary-core-capped-sup}
\end{align}
For each $p>0$, Gaussian initial velocity and Brownian tails and the bounded reference force give
\begin{equation}\label{eq:auxiliary-reference-velocity-moment}
 \|\bar Y_M^*\|_{L^p(P_N)}\le C_pe^{-c_pM^2},\qquad P_N(\bar Y_M^*>0)\le CNe^{-cM^2};
\end{equation}
use a larger moment for $p<1$ and Jensen's inequality in the particle labels.

\subsection{Core visits and fields of marked particles}
Assume \eqref{eq:weighted-marginals} under $Q_N$ through $T$, $N^{-1/\mathsf d}\le a\le a_0$. Let $b=c_* N^{-1/s}$. We denote by~$\tau_i$ the first time at which the distance to the nearest neighbor is at most $b$ for particle~$i$, with the convention that this time is infinite if the particle never comes within this distance of another particle during the interval under consideration. We set $\beta=N^{-1}|\mathcal V_b|$ for $\mathcal V_b=\{i:\tau_i\le T\}$.

\begin{proposition}[Visits to the strong interaction core]\label{prop:auxiliary-core-visits}\label{prop:core-visits-second-moment}\label{cor:integrated-capped-force-iid}
Under $P_N$, for $0<p<\alpha$,
\begin{align}
 \|\beta\|_2&\le C_T\begin{cases}N^{-1/2}{L_N}^{3/2}&\mathsf d=4,\\N^{-1/s}{L_N}^{1/2}&\mathsf d>4,\end{cases}\label{eq:core-visits-second-moment}\\
 \|\beta\|_p&\le\|\beta\|_2\qquad(0<p<\alpha),\label{eq:auxiliary-core-visits-power}\\
 \E\beta&\le C_T\frac{\sqrt{L_N}}{b}(b^2+\mathcal D_N/N),\label{eq:auxiliary-core-visits-entropy}\\
 \left\|\int_0^T H_{b,a}(t)\dd t\right\|_p&\le C_{T,p}a,\qquad
 H_{b,a}=N^{-2}\sum_{i<j}\big(|\mathsf K_{\loc,a}(x_i-x_j)|\wedge b^{1-\mathsf d}\big).\label{eq:integrated-capped-force-iid}
\end{align}
\end{proposition}
\begin{proof}
We take $M=C_0\sqrt{L_N}$. By \eqref{eq:nearest-neighbour-crossing}, $\beta\le1\wedge(C_TMZ/b)$, where $Z=U(0)+\int_0^T(U+M^{-2}Y_M)\dd t$ and $U$ is the strong-core energy in \eqref{eq:strong-core-energy-fixed-time}. Jensen's inequality in time and H\"older's inequality applied there and in \eqref{eq:velocity-fixed-time-mgf} give
\begin{equation}\label{eq:core-visits-integrated-mgf}
 \log\E_{Q_N}e^{c_TNZ}\le C_TNb^2 .
\end{equation}
Entropy duality gives~\eqref{eq:auxiliary-core-visits-entropy}. By~\eqref{eq:iid-exit} at level proportional to $Nu$, we have
\begin{equation}\label{eq:core-visits-Z-tail}
 P_N(Z>u)\le C N^{2-2\alpha}u^{-\alpha},\qquad
 u\ge C_T\big[b^2+(\mathcal D_N+L_N)/N\big].
\end{equation}
For the second moment, we apply~\eqref{eq:truncated-transfer-moments} to $C_TMZ/b$ with $r=2$ and $U=1$. The squared baseline is $O((M/b)^2[b^2+(\mathcal D_N+{L_N})/N]^2)$. In dimension four, the additional integral is $O((M/b)^2N^{-2}{L_N})$; for $\mathsf d>4$ it is $O((M/b)^\alpha N^{2-2\alpha}/(2-\alpha))=O(M^2N^{-2/s})$, since $2-2\alpha+\alpha/s\le-2/s$. This proves all the visit moments at once by \eqref{eq:entropy-bound}. Finally, Jensen's inequality in \eqref{eq:capped-mgf} gives $\log\E_{Q_N}\exp(c_TNb\int_0^T H_{b,a})\le C_TNba$. At $\lambda=Nb$, $\lambda a\gg \mathcal D_N+{L_N}$ uniformly for $a\ge N^{-1/\mathsf d}$, and $N^{2-\alpha}(\lambda a)^{-\alpha}\le C$. We integrate \eqref{eq:four-dimensional-moment-transfer} above $Ca$ at order $p<\alpha$.
\end{proof}

\begin{lemma}[Field of the marked labels]\label{lem:progressive-mark-identity}
For $\eta_a=\delta_0$, we set
\begin{equation}
 m_i(t)=\1_{\{\tau_i\le t\}},\qquad
 \mu_t^m=N^{-1}\sum_i m_i(t)\delta_{\widetilde x_i^t}\,,
\end{equation}
and define the measure $\zeta_t^m$ by
\begin{equation}\label{eq:mixed-birth-measure}
 \langle\zeta_t^m,\varphi\rangle=N^{-1}\sum_{\tau_i\le t}P^a_{\tau_i,t}\varphi(\widetilde z_i^{\tau_i}).
\end{equation}
We write $\mathcal M^m,\mathcal C^m$ for the terminal martingale and response with weights $m_i(u-),m_i(u)$ in their integrands. Then
\begin{equation}\label{eq:progressive-mark-identity}
 \mathcal J_a=J*(\mu_t^m-\zeta_t^m)-\mathcal M^m-\mathcal C^m+\mathcal J_{b,a}^{0}.
\end{equation}
Here,~$\mathcal J_{b,a}^{0}$ is the contribution of the unmarked rows. More precisely, write the pair sum in~\eqref{eq:signed-observable} as an ordered sum over~$i\ne j$ with the velocity derivative only at~$i$. In row~$i$, multiply the summand by~$1-m_i$ and replace~$\mathsf K_{\loc,a}$ by~$\mathsf K_b-\mathsf K_a$. The sum over~$j$ includes marked labels.
\end{lemma}
\begin{proof}
We apply~\eqref{eq:mark-product} to the product of~$m_i$ and the backward test function. The initial marks and the jumps of~$m_i$ give exactly~\eqref{eq:mixed-birth-measure}. On an unmarked row all gaps exceed~$b$, so~$\mathsf K_b=\mathsf K$ there by~\eqref{eq:shell}. Summing the marked and unmarked rows proves~\eqref{eq:progressive-mark-identity} for each fixed terminal time. The factor~$m_i(u-)$ is predictable, bounded by one and independent of the terminal time, so the continuity argument of Proposition~\ref{prop:unconditional-martingale-field-energy} applies to~$\mathcal M^m$. When label~$i$ is marked, $\mu_t^m$ and~$\zeta_t^m$ acquire the same atom since~$P^a_{t,t}$ is the identity. Hence,~$J*(\mu_t^m-\zeta_t^m)$ is continuous in spatial~$L^2$. As in the proof of the spatial identity, we conclude on a single event for all times.
\end{proof}
The identity also controls the Coulomb energies of the measure of marked particles and of the measure obtained by evolving each such particle under the prescribed dynamics from the time it is marked.
With~$\E=\E_{P_N}$ and~$D_*$ as above, we have
\begin{align}
 \E\sup_t\|J*\mu_t^m\|_2^2&\le C[N^{-(1+2/\mathsf d)/s}{L_N}^C+a^{2-\mathsf d}D_*],\label{eq:marked-terminal-energy}\\
 \E\sup_t\|\mathcal C^m(t)\|_2^2&\le C_T B^2[\E\beta+a^{-\mathsf d}D_*],\qquad
 \E\sup_t\|\mathcal M^m_t\|_2^2\le C_T{L_N}/(Na^s),\label{eq:marked-clipped-response-energy}\\
 \E\sup_t\|J*\zeta_t^m\|_2^2&\le C a^{-s}\begin{cases}N^{-1}{L_N}^3&\mathsf d=4,\\N^{-2/s}{L_N}&\mathsf d>4.\end{cases}\label{eq:birth-cloud-mass-energy}
\end{align}
Indeed, the deleted part of $J*\mu_t^m$ costs $\|J\|_2\beta_*$, while its retained mollified density has mass at most $\beta$ and is bounded by $L$. For such a density $\sigma$, $\|\mathsf K*\sigma\|_2^2=c_d\int(\mathsf g*\sigma)\sigma\le C L^{s/\mathsf d}\beta^{1+2/\mathsf d}$ by splitting at $(\beta/L)^{1/\mathsf d}$. We apply the visit estimate at order $1+2/\mathsf d<\alpha$. For the response, the retained squared flux costs $C(t-u)^2 L B^2\beta$ and the omitted one costs $C(t-u)^2 B^2a^{-\mathsf d}\E'\beta_*^2$ by \eqref{eq:retained-density-contract}. Predictable weights independent of terminal time preserve the trace and derivative estimates for $\mathcal M$. For the estimate~\eqref{eq:birth-cloud-mass-energy}, $\zeta_t^m$ has mass at most $\beta$; combine the visit second moment~\eqref{eq:core-visits-second-moment} with Minkowski's bound $\|J*\zeta_t^m\|_2^2\le\|J\|_2^2\beta^2$.

\subsection{Four-dimensional auxiliary field and path entropy}

\begin{theorem}[Auxiliary field and clipping in dimension four]\label{thm:four-dimensional-auxiliary-energy}\label{cor:four-dimensional-averaged-clipping}\label{prop:squared-clipping-reverse-entropy}
Assume \eqref{eq:initial-data-stretched-gaussian-envelope} and Assumption~\ref{ass:reference} on $[0,T]$, $\mathsf d=4$. We set $\theta_0=\max(1/\gamma_0,1/2)$ and $q=\max(8,\lceil{L_N}\rceil)$. For fixed $A,C_0$ sufficiently large and $a_0$ sufficiently small, let
\begin{equation}\label{eq:four-dimensional-energy-scales}
 0<a\le a_0,\qquad Na^4\ge A{L_N},\qquad B=a,\qquad C_0qa^2\le\nu\le1 .
\end{equation}
We use $\mathsf K_a=\mathsf K*\phi_a^{*2}$ or $\mathsf K*\phi_a^{*4}$ and singular local force. Let $\mathsf A_N,\mathsf O_N$ be the auxiliary and exact phase-path laws on $C([0,T];\R^{8N})$ with the same iid initial law $P_N$. We define $F=J*(\widetilde\mu_N^x-\rho_\nu)$ and $R_i=D_a(t,\widetilde x_i^t)-\proj_{\overline B_a}D_a(t,\widetilde x_i^t)$. Then
\begin{align}
 \E_{\mathsf A_N}\sup_{t\le T}\|F(t)\|_2^2&\le Ca^2{L_N}^{2+4\theta_0},\label{eq:four-dimensional-auxiliary-energy}\\
 \E_{\mathsf A_N}\sup_{t\le T}\|\mathcal J_a(t)\|_2^2&\le Ca^2{L_N}^{2+4\theta_0},\label{eq:four-dimensional-signed-field-energy}\\
 \E_{\mathsf A_N}\sup_{t\le T}N^{-1}\sum_i|D_a(t,\widetilde x_i^t)|^2&\le Ca^2{L_N}^{2+4\theta_0},\label{eq:squared-smooth-field-on-particles}\\
 N^{-1}\Ent(\mathsf A_N\mid\mathsf O_N)
 = (4\nu N)^{-1}\E_{\mathsf A_N}\int_0^T\sum_i |R_i|^2\dd t
 &\le C a^2{L_N}^{2+4\theta_0}/\nu .\label{eq:reverse-path-entropy}
\end{align}
The same squared bound holds for $R_i$. For the fourfold kernel,
\begin{equation}
\E_{\mathsf A_N}\sup_{0<h\le T}(Nh)^{-1}\int_0^h\sum_i|R_i(t)|\dd t\le Ca{L_N}^{2+4\theta_0}.\end{equation}
The logarithmic power is four for $\gamma_0\ge2$, including compactly supported data.
\end{theorem}
\begin{proof}
We apply Proposition~\ref{prop:hierarchy} with the upper bound on $qB^2T/\nu$ in that proposition fixed at one. Let $\epsilon_0$ be the smaller of the resulting constants for the two choices of convolution. We choose $C_0\ge\max\{T,T/\epsilon_0\}$ in~\eqref{eq:four-dimensional-energy-scales}. Since $Na^4\ge AL_N$ and $B=a$, we have
\begin{equation}
 a\ge N^{-1/4},\qquad
 \frac{qa^2T}{\nu}=\frac{qB^2T}{\nu}\le\frac T{C_0}\le\min\{1,\epsilon_0\}.
\end{equation}
Hence,~\eqref{eq:weighted-marginals} and~\eqref{eq:signed-mgf} hold through $T$ for the Gibbs law at radius $a$. For the fourfold dynamics, we use the reduction to $\varphi=\phi*\phi$ above, keeping $J=\mathsf K*\phi_a$ as the terminal test function in both cases.

For the independent field $G=J*(\bar\mu_N^x-\rho_\nu)$, it follows from~\eqref{eq:free-prefix} that $\E\sup_{t\le T}\|G(t)\|_2^2\le C/(Na^2)$. We apply the spatial identity~\eqref{eq:field-identity}--\eqref{eq:field-remainder} to~$F$ with prescribed field~$E^a$. By~\eqref{eq:unconditional-martingale-field-energy}--\eqref{eq:quadratic-iid-initial}, the initial and martingale terms have expected squared supremum at most~$C L_N/(Na^2)$. The squared bias is~$O(a^4)$. For the response, we use the flux decomposition in Proposition~\ref{prop:conditional-field-energy-reduction} with the deletion of Proposition~\ref{prop:virtual-crowd-deletion}. Since~$|c_i|\le a$, the retained flux has norm at most~$C_T(t-u)a$. By~\eqref{eq:response-defect-second-moment}, the omitted part contributes at most~$C_Ta^2a^{-4}D_*$ to the expected squared supremum. This is~$O(a^2)$ since~$D_*=e^{-cNa^4}+N^{-2}L_N^2\le Ca^4$ for~$A$ large.

For the signed term, we take a mesh $\mathcal T$ of spacing at most $a^6$ with $O_T(1+a^{-6})$ points. At each $\xi$, use~\eqref{eq:signed-mgf} with both signs and each of the four components at $\lambda=cNa^3$. Since $\log|\mathcal T|\le C_TL_N$ and $\lambda aL_N\ge cAL_N^2$, the union bound gives
\begin{equation}
 Q_N\Big(\max_{t\in\mathcal T}|\mathcal J_a(t,\xi)|>u\Big)
 \le Ce^{-c'\lambda u}\qquad(u\ge CaL_N).
\end{equation}
As $\mathcal D_N=O(L_N)$, applying~\eqref{eq:four-dimensional-moment-transfer} with baseline $CaL_N$ and increasing the threshold by a fixed factor gives
\begin{equation}\label{eq:four-dimensional-signed-grid-tail}
 P_N(\max_{t\in\mathcal T}|\mathcal J_a(t,\xi)|>u)\le C(\lambda u)^{-2}\qquad(u\ge Ca{L_N}).
\end{equation}
For $u\ge C_1a^{-3}$, the uncentered backward identity bounds $|\mathcal J_a|$ by $Ca^{-3}+|\mathcal M_t(\xi)|$ using $|c_i|\le a$, $\|\nabla_vP^a_{u,t}J\|_\infty\le C(t-u)a^{-4}$. The pointwise bracket is $C/(Na^6)$ by \eqref{eq:smoothing-integral-2}; the contribution above $C_1a^{-3}$ is $O(N^Ce^{-cN})$ by scalar martingale tails. Between $CaL_N$ and this cutoff the contribution to the layer-cake integral is at most
\begin{equation}
 C\lambda^{-2}\left(\log\frac{C_1a^{-3}}{CaL_N}\right)_+
 \le\frac{Ca^2 L_N}{(Na^4)^2}.
\end{equation}
Thus, $\E\max_{t\in\mathcal T}|\mathcal J_a(t,\xi)|^2\le Ca^2{L_N}^2$. Hence, for $R=C_R{L_N}^{\theta_0}$,
\begin{equation}\label{eq:four-dimensional-signed-interior}
 \E\max_{t\in\mathcal T}\|\mathcal J_a(t)\|_{L^2(B_R)}^2\le C R^4 a^2{L_N}^2 .
\end{equation}

Let $\beta_R,\bar\beta_R$ be the fractions of auxiliary and reference paths leaving $B_{R/4}$ by $T$. The initial fraction outside $B_{R/16}$ and $\bar\beta_R$ have second moments $O(N^{-2})$ by the initial tails, bounded reference drift and Brownian reflection, taking large $C_R$. An auxiliary exit starting inside $B_{R/16}$ requires $\int_0^T\psi_{c_TR}(v_i)\dd t\ge cR^2$, since $|v|\le2c_TR+\psi_{c_TR}(v)/(2c_TR)$. Jensen's inequality in \eqref{eq:velocity-fixed-time-mgf} gives $Q_N(R^{-2}\int_0^T Y_{c_TR}\dd t>u)\le C e^{-cNR^2u}$, using $Ne^{-cR^2}\le1$. The quadratic transfer at $\lambda=NR^2,U=1$ gives
\begin{equation}\label{eq:four-dimensional-outside-fraction}
 \E(\beta_R^2+\bar\beta_R^2)\le CN^{-2}.
\end{equation}
\emph{Tracking for the exterior field.}
We only need the second moment of $\widetilde D_N(T)$. Here, $\mathsf H_{a,N}$ is the auxiliary energy in~\eqref{eq:planar-local-positive-energy}. Since the position differences are integrals of the velocity differences,
\begin{equation}
 \widetilde D_N(T)\le (1+T)\left[
  \left(2\sup_{t\le T}\mathsf H_{a,N}(t)\right)^{1/2}
  +N^{-1}\sum_i\sup_{t\le T}|\bar v_i^t|\right].
\end{equation}
For $u\ge U_0$, where $U_0$ is a large fixed constant, we use~\eqref{eq:gibbs-maximal-energy} for the auxiliary energy and transfer by~\eqref{eq:iid-exit} at level $cNu^2$. Under $P_N$, the squared maximal reference speeds are independent with uniformly bounded exponential moments at a small fixed parameter by the initial envelope, the bound on the reference drift, and the reflection principle for Brownian motion. Cauchy--Schwarz and the exponential Markov inequality therefore give
\begin{equation}
 P_N(\widetilde D_N(T)>u)\le CN^{-2}u^{-4}+Ce^{-cNu^2}
 \le CN^{-2}u^{-4}\qquad(u\ge U_0).
\end{equation}
For smaller levels, the common Brownian motions cancel. By~\eqref{eq:reference-bias} and the Lipschitz bound on the reference force,
\begin{equation}
 \widetilde D_N(t)\le C_T(H_N^*+B+a^2)+C_T\int_0^t\widetilde D_N(u)\dd u.
\end{equation}
We apply Gronwall's inequality and use $B=a$. For $u\ge Ca$, $J_N=N^{-1/2}$ and $\mathsf d=4$ give $(u/J_N)^{2/3}\gtrsim N^{1/6}\gg L_N$. Taking $L=(cu/J_N)^{2/3}$ in~\eqref{eq:iid-force-tail-direct} yields
\begin{equation}
 P_N(\widetilde D_N(T)>u)\le CN^{-2/3}u^{-4/3}.
\end{equation}
Integrating the trivial bound up to $Ca$, the force bound from $Ca$ to $U_0$, and the energy bound thereafter, we obtain, since $a\ge N^{-1/4}$,
\begin{equation}
 \E_{P_N}\widetilde D_N(T)^2
 \le Ca^2+CN^{-2/3}\int_0^{U_0}u^{-1/3}\dd u
       +CN^{-2}\int_{U_0}^\infty u^{-3}\dd u\le C_Ta^2.
\end{equation}

For labels whose two paths remain in $B_{R/4}$, we use the argument of~\eqref{eq:exterior-transport}. The segment joining their positions lies in the same ball and $\||x|^{-4}\1_{|x|>R}\|_2=CR^{-2}$. Thus, the $L^2(B_R^c)$ norm of the difference of the two translates of $J$ is at most $CR^{-2}|\widetilde x_i^t-\bar x_i^t|$. For each remaining label, use $2\|J\|_2\le C/a$. Averaging over labels, we obtain
\begin{equation}
 \sup_{t\le T}\|F(t)-G(t)\|_{L^2(B_R^c)}
 \le CR^{-2}\widetilde D_N(T)+Ca^{-1}(\beta_R+\bar\beta_R).
\end{equation}
Combining this with~\eqref{eq:four-dimensional-outside-fraction} and the bound for~$G$, we obtain
\begin{equation}\label{eq:four-dimensional-exterior-field}
 \E\sup_t\|F(t)\|_{L^2(B_R^c)}^2\le C[R^{-4}a^2+(Na)^{-2}+1/(Na^2)]\le Ca^2 .
\end{equation}
The field identity now controls~$F$ globally on the mesh. The continuity equations, Jensen's inequality and the bounded expected mean kinetic energy give~$\E\int_0^T\|\partial_tF\|_2^2\dd t\le C_T\|DJ\|_2^2\le Ca^{-4}$. Hence, the expected squared increment from the preceding mesh point is bounded uniformly by~$a^6 C_T a^{-4}=C_Ta^2$, even after taking the supremum. This proves~\eqref{eq:four-dimensional-auxiliary-energy}. Since the spatial identity holds simultaneously in time, solving it for~$\mathcal J_a$ and applying the preceding estimates gives~\eqref{eq:four-dimensional-signed-field-energy}.

For the maximal omitted fraction in~\eqref{eq:virtual-deletion-exponential}, we apply \eqref{eq:truncated-transfer-moments} with~$\lambda=N$ and~$U=2$. We obtain $\E\beta_*\le C{L_N}/N$ and~$\E\beta_*^3\le C[({L_N}/N)^3+N^{-2}]$, provided that we take $A$ in~\eqref{eq:four-dimensional-energy-scales} sufficiently large. Jensen's inequality yields $\int|D_a|^2\dd\mu^{\rm ret}\le C\|F\|_2^2$ by \eqref{eq:retained-density-contract}. In the field $D_a$, the smoothed retained density and reference density are bounded and of mass at most one, so their force is bounded by splitting at radius one. The omitted field has supremum $Ca^{-3}\beta_*$. Consequently, the omitted integral is $O(\beta_*+a^{-6}\beta_*^3)$, whose mean is $O(a^2)$ by \eqref{eq:four-dimensional-energy-scales}. By Equation~\eqref{eq:averaged-clipping-9}, we obtain the fourfold assertion.

\emph{The change of path law.}
The exact acceleration minus the auxiliary acceleration evaluated on the same path is~$R_i$. It is bounded for fixed~$N,a$ since~$\mathsf K_a$ is bounded. As~$\nu>0$, the exponential martingale of Girsanov's theorem~\cite{supp-Girsanov} has conditional expectation one given the initial phases. On auxiliary paths, it gives
\begin{equation}
 \frac{\dd\mathsf O_N}{\dd\mathsf A_N}
 =\exp\left(\frac1{\sqrt{2\nu}}\sum_i\int_0^T R_i\cdot\dd W_i
       -\frac1{4\nu}\int_0^T\sum_i|R_i|^2\dd t\right)\,.
\end{equation}
Indeed, under the tilt the initial law is unchanged and~$W_i-(2\nu)^{-1/2}\int_0^\cdot R_i\dd t$ are independent Brownian motions. Substituting them adds~$R_i$ to the auxiliary drift, so uniqueness identifies the exact law. The velocity equations recover the driving motions from the collision-free phase paths, which gives the displayed density on phase-path space. Taking the negative logarithm in auxiliary expectation and using~$|R_i|\le|D_a(t,\widetilde x_i^t)|$ in~\eqref{eq:squared-smooth-field-on-particles}, we obtain~\eqref{eq:reverse-path-entropy}.
\end{proof}

\begin{remark}[Entropy, agreement and instantaneous variance]\label{rem:entropy-mixture-obstruction}
In dimension four, we take~$\nu=N^{-\delta}$, $0\le\delta<1/2$, and~$a=\sqrt\nu L_N^{-K}$ with~$K>1+2\theta_0$ ($K>2$ when~$\gamma_0\ge2$). The conditions~\eqref{eq:four-dimensional-energy-scales} hold eventually. The upper bound~$CN L_N^{2+4\theta_0-2K}$ on the total entropy diverges sublinearly, while the upper bound per particle tends to zero. The change of Brownian motions also changes the synchronous reference coupling. Even on a common probability space, the following two difficulties remain. For probability densities $q,r$ with disjoint supports, we have
\begin{equation}\label{eq:mixture-marginal-obstruction}
 \Ent(q^{\otimes N}\mid(q^{\otimes N}+r^{\otimes N})/2)=\log2,\qquad
 \|q-(q+r)/2\|_{\rm TV}=1/2
\end{equation}
with total variation defined as the supremum over events.

For a second example, let~$\mathsf A'_N$ and~$\mathsf R_N$ be any two laws on a common space of pairs of particle and reference paths. Let~$D$ be a nonnegative observable of the pair with~$\E_{\mathsf R_N}D\ge c>0$. For~$4/9\le\delta<1/2$, put
\begin{equation}\label{eq:mixture-expectation-obstruction}
 \epsilon_N=N^{4\delta-2},\qquad \mathsf O'_N=(1-\epsilon_N)\mathsf A'_N+\epsilon_N \mathsf R_N\,.
\end{equation}
A mixture coupling agrees with a sample from~$\mathsf A'_N$ with probability at least~$1-\epsilon_N$. On the other hand, $\mathsf O'_N\ge(1-\epsilon_N)\mathsf A'_N$ and~$\mathsf O'_N\ge\epsilon_N \mathsf R_N$, so
\begin{equation}\label{eq:mixture-expectation-comparison}
 \Ent(\mathsf A'_N\mid \mathsf O'_N)\le-\log(1-\epsilon_N)\longrightarrow0,\qquad
 \frac{\E_{\mathsf O'_N}D}{N^{-\delta/2}/\log N}\ge cN^{9\delta/2-2}\log N\longrightarrow\infty\,.
\end{equation}
At~$\delta=4/9$, the logarithm alone gives divergence. These examples show why the entropy and agreement estimates do not imply the desired expectation bound. They give no lower bound on the post-exit error for the exact Coulomb dynamics.

For $\mathsf d\ge5$, we fix a Lebesgue point $x$ of the initial spatial density at which this density is positive and set $b=N^{-1/s}$ and~$J_b=\mathsf K\1_{b<|\cdot|<2b}$. Conditional on $x_i^\circ=x$ under $P_N$, $F_{N,b}=N^{-1}\sum_{j\ne i}J_b(x-x_j^\circ)$ has covariance
\begin{equation}\label{eq:core-annulus-variance}
 \frac{N-1}{N^2}[(J_b\otimes J_b)*\rho^\circ(x)-(J_b*\rho^\circ)(x)^{\otimes2}]
 \ \longrightarrow\ \rho^\circ(x)\frac{|\mathbb S^{\mathsf d-1}|(1-2^{-s})}{\mathsf d s}\mathrm{Id}_{\mathsf d}.
\end{equation}
Indeed, $|J_b*\rho^\circ(x)|=O(b)$, the replacement of $\rho^\circ(x-z)$ by $\rho^\circ(x)$ costs $o(b^{-s})$ in the unnormalized matrix by Lebesgue differentiation, and angular integration gives $|\mathbb S^{\mathsf d-1}|\mathrm{Id}/\mathsf d$. The radial integral is $b^{-s}(1-2^{-s})/s$ and $Nb^s=1$. Thus, $N^{-1}\int |J_b(x-y)|^2\rho^\circ(y)\dd y\sim1$, yet the probability of an occupied annulus is $O(Nb^{\mathsf d})=O(b^2)$. Both the force and its centered version vanish in probability. This instantaneous variance leaves cancellation in time undetermined.
\end{remark}

\end{document}